\documentclass[11pt,oneside,openany]{book}
\usepackage[paperwidth=7.4in,paperheight=10.4in,margin=.75in,headheight=20pt]{geometry}
\usepackage[LGR,T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern}
\usepackage{textcomp}
\usepackage[latin,german,ngerman,english]{babel}
\usepackage{textalpha}
\usepackage{amsmath}
\usepackage{amssymb}
\usepackage{microtype}
\usepackage{fancyhdr}
\usepackage{needspace}
\usepackage{tikz}
\usepackage{array}
\usepackage{ragged2e}
\usepackage{newunicodechar}
\usepackage{environ}
\usepackage{yfonts}
\usepackage{adjustbox}
\makeatletter\@ifpackageloaded{microtype}{\microtypesetup{expansion=false}}{}\makeatother
\usepackage{xcolor}
\usepackage[unicode,colorlinks=true,linkcolor={blue!50!black},urlcolor={blue!50!black},bookmarksnumbered=false,bookmarksopen=true,bookmarksopenlevel=-1,pdfpagemode=UseOutlines,hypertexnames=false,hyperfootnotes=false]{hyperref}
\usepackage[user,abspage]{zref}
\makeatletter\newcommand{\DepositEntry}[3]{\par\begingroup\parindent=0pt\rightskip=2.6em plus 1fil\parfillskip=-\rightskip\hangindent=1.6em\hangafter=1\ifnum#1<0 \medskip\leftskip=0pt\textbf{\hyperlink{#3}{#2}}\else\leftskip=1.6em\hyperlink{#3}{#2}\fi\nobreak\leaders\hbox{$\m@th\mkern4.5mu\hbox{.}\mkern4.5mu$}\hfill\nobreak\hb@xt@2.6em{\hss\zref[abspage]{#3}}\par\endgroup}\makeatother
\hypersetup{pdftitle={Carl Friedrich Gauss, Collected Works (Werke), Volume XI, Part 1 (1927). Selected Texts on Physics, Chronology and Astronomy. AI-transcribed German and Latin with English AI translation},pdfauthor={Carl Friedrich Gauss}}
\newcommand{\EdPrefix}{}
\makeatletter\NewCommandCopy\Gauss@pdfbookmark*{\pdfbookmark}[3][0]{\begingroup\def\ {-}\def~{-}\let\protect\@empty\edef\x{\endgroup\noexpand\Gauss@pdfbookmark[#1]{\unexpanded{#2}}{#3}}\x}\makeatother
\makeatletter\newcommand{\GaussNewcommand}{\@ifstar{\Gauss@nc{*}}{\Gauss@nc{}}}\def\Gauss@nc#1#2{\let#2\@undefined\newcommand#1{#2}}\makeatother

\makeatletter\@ifpackageloaded{graphicx}{}{\usepackage{graphicx}}\@ifpackageloaded{microtype}{}{\usepackage{microtype}}\@ifpackageloaded{adjustbox}{}{\usepackage{adjustbox}}\@ifpackageloaded{environ}{}{\usepackage{environ}}\makeatother
\providecommand{\addfontfeatures}[1]{\lsstyle}\providecommand{\addfontfeature}[1]{\lsstyle}
\providecommand{\OtherRightsOmittedText}[1]{[\textit{A passage by #1 is left out of this deposit: its rights belong to its author or heirs. It is in our edition on GitHub.}]}
\newif\ifOmitOtherRights\OmitOtherRightstrue
\NewEnviron{OtherRights}[1]{\ifOmitOtherRights\par\noindent\OtherRightsOmittedText{#1}\par\else\par\BODY\par\fi}
\providecommand{\OtherRightsInput}[2]{\ifOmitOtherRights\par\noindent\OtherRightsOmittedText{#1}\par\else\input{#2}\fi}
\RequirePackage[normalem]{ulem}
\newsavebox{\GaussFitBox}
\newif\ifGaussFitTables
\NewCommandCopy{\GaussOrigTabular}{\tabular}
\NewCommandCopy{\GaussOrigEndtabular}{\endtabular}
\renewenvironment{tabular}
  {\ifGaussFitTables\begin{lrbox}{\GaussFitBox}\fi\GaussOrigTabular}
  {\GaussOrigEndtabular\ifGaussFitTables\end{lrbox}\GaussPutFit{\linewidth}\fi}
\newcommand{\GaussPutFit}[1]{\ifdim\wd\GaussFitBox>#1\relax\resizebox{#1}{!}{\usebox{\GaussFitBox}}\else\usebox{\GaussFitBox}\fi}
\AtBeginDocument{\NewCommandCopy{\GaussOrigLBr}{\[}\NewCommandCopy{\GaussOrigRBr}{\]}}
\def\GaussFitDisplay#1\]{\GaussOrigLBr\sbox{\GaussFitBox}{$\displaystyle #1$}\GaussPutFit{\displaywidth}\GaussOrigRBr}
\NewCommandCopy{\GaussOrigUnderline}{\underline}
\newcommand{\GaussBreakUnderline}[1]{\ifmmode\GaussOrigUnderline{#1}\else\uline{#1}\fi}
\makeatletter
\newcommand{\GaussContentsRow}[5]{\par\begingroup\leftskip=#1\relax\rightskip=5em plus 1fil\relax\parfillskip=-\rightskip
  \parindent=0pt\hangindent=1.5em\hangafter=1\relax #2\nobreak\hskip.4em\leaders\hbox{$\m@th\mkern4.5mu\hbox{.}\mkern4.5mu$}\hfill
  \nobreak\hb@xt@5em{\hss\mbox{#4\quad #5}}\par\endgroup}
\makeatother
\DeclareFontFamily{U}{wasy}{}
\DeclareFontShape{U}{wasy}{m}{n}{<-5.5> wasy5 <5.5-6.5> wasy6 <6.5-7.5> wasy7 <7.5-8.5> wasy8 <8.5-9.5> wasy9 <9.5-> wasy10}{}
\DeclareFontShape{U}{wasy}{b}{n}{<-> ssub * wasy/m/n}{}
\DeclareFontShape{U}{wasy}{bx}{n}{<-> ssub * wasy/m/n}{}
\newcommand{\GaussWasy}[1]{{\usefont{U}{wasy}{m}{n}\char#1\relax}}
\input{glyphtounicode}% Unicode for the astronomical signs of the wasy fonts.
\pdfglyphtounicode{tfm:wasy5/ascnode}{260A}
\pdfglyphtounicode{tfm:wasy5/descnode}{260B}
\pdfglyphtounicode{tfm:wasy5/aries}{2648}
\pdfglyphtounicode{tfm:wasy5/female}{2640}
\pdfglyphtounicode{tfm:wasy5/male}{2642}
\pdfglyphtounicode{tfm:wasy5/leftmoon}{263E}
\pdfglyphtounicode{tfm:wasy5/rightmoon}{263D}
\pdfglyphtounicode{tfm:wasy5/earth}{2641}
\pdfglyphtounicode{tfm:wasy5/mercury}{263F}
\pdfglyphtounicode{tfm:wasy5/conjunction}{260C}
\pdfglyphtounicode{tfm:wasy5/opposition}{260D}
\pdfglyphtounicode{tfm:wasy5/jupiter}{2643}
\pdfglyphtounicode{tfm:wasy5/saturn}{2644}
\pdfglyphtounicode{tfm:wasy5/uranus}{2645}
\pdfglyphtounicode{tfm:wasy6/ascnode}{260A}
\pdfglyphtounicode{tfm:wasy6/descnode}{260B}
\pdfglyphtounicode{tfm:wasy6/aries}{2648}
\pdfglyphtounicode{tfm:wasy6/female}{2640}
\pdfglyphtounicode{tfm:wasy6/male}{2642}
\pdfglyphtounicode{tfm:wasy6/leftmoon}{263E}
\pdfglyphtounicode{tfm:wasy6/rightmoon}{263D}
\pdfglyphtounicode{tfm:wasy6/earth}{2641}
\pdfglyphtounicode{tfm:wasy6/mercury}{263F}
\pdfglyphtounicode{tfm:wasy6/conjunction}{260C}
\pdfglyphtounicode{tfm:wasy6/opposition}{260D}
\pdfglyphtounicode{tfm:wasy6/jupiter}{2643}
\pdfglyphtounicode{tfm:wasy6/saturn}{2644}
\pdfglyphtounicode{tfm:wasy6/uranus}{2645}
\pdfglyphtounicode{tfm:wasy7/ascnode}{260A}
\pdfglyphtounicode{tfm:wasy7/descnode}{260B}
\pdfglyphtounicode{tfm:wasy7/aries}{2648}
\pdfglyphtounicode{tfm:wasy7/female}{2640}
\pdfglyphtounicode{tfm:wasy7/male}{2642}
\pdfglyphtounicode{tfm:wasy7/leftmoon}{263E}
\pdfglyphtounicode{tfm:wasy7/rightmoon}{263D}
\pdfglyphtounicode{tfm:wasy7/earth}{2641}
\pdfglyphtounicode{tfm:wasy7/mercury}{263F}
\pdfglyphtounicode{tfm:wasy7/conjunction}{260C}
\pdfglyphtounicode{tfm:wasy7/opposition}{260D}
\pdfglyphtounicode{tfm:wasy7/jupiter}{2643}
\pdfglyphtounicode{tfm:wasy7/saturn}{2644}
\pdfglyphtounicode{tfm:wasy7/uranus}{2645}
\pdfglyphtounicode{tfm:wasy8/ascnode}{260A}
\pdfglyphtounicode{tfm:wasy8/descnode}{260B}
\pdfglyphtounicode{tfm:wasy8/aries}{2648}
\pdfglyphtounicode{tfm:wasy8/female}{2640}
\pdfglyphtounicode{tfm:wasy8/male}{2642}
\pdfglyphtounicode{tfm:wasy8/leftmoon}{263E}
\pdfglyphtounicode{tfm:wasy8/rightmoon}{263D}
\pdfglyphtounicode{tfm:wasy8/earth}{2641}
\pdfglyphtounicode{tfm:wasy8/mercury}{263F}
\pdfglyphtounicode{tfm:wasy8/conjunction}{260C}
\pdfglyphtounicode{tfm:wasy8/opposition}{260D}
\pdfglyphtounicode{tfm:wasy8/jupiter}{2643}
\pdfglyphtounicode{tfm:wasy8/saturn}{2644}
\pdfglyphtounicode{tfm:wasy8/uranus}{2645}
\pdfglyphtounicode{tfm:wasy9/ascnode}{260A}
\pdfglyphtounicode{tfm:wasy9/descnode}{260B}
\pdfglyphtounicode{tfm:wasy9/aries}{2648}
\pdfglyphtounicode{tfm:wasy9/female}{2640}
\pdfglyphtounicode{tfm:wasy9/male}{2642}
\pdfglyphtounicode{tfm:wasy9/leftmoon}{263E}
\pdfglyphtounicode{tfm:wasy9/rightmoon}{263D}
\pdfglyphtounicode{tfm:wasy9/earth}{2641}
\pdfglyphtounicode{tfm:wasy9/mercury}{263F}
\pdfglyphtounicode{tfm:wasy9/conjunction}{260C}
\pdfglyphtounicode{tfm:wasy9/opposition}{260D}
\pdfglyphtounicode{tfm:wasy9/jupiter}{2643}
\pdfglyphtounicode{tfm:wasy9/saturn}{2644}
\pdfglyphtounicode{tfm:wasy9/uranus}{2645}
\pdfglyphtounicode{tfm:wasy10/ascnode}{260A}
\pdfglyphtounicode{tfm:wasy10/descnode}{260B}
\pdfglyphtounicode{tfm:wasy10/aries}{2648}
\pdfglyphtounicode{tfm:wasy10/female}{2640}
\pdfglyphtounicode{tfm:wasy10/male}{2642}
\pdfglyphtounicode{tfm:wasy10/leftmoon}{263E}
\pdfglyphtounicode{tfm:wasy10/rightmoon}{263D}
\pdfglyphtounicode{tfm:wasy10/earth}{2641}
\pdfglyphtounicode{tfm:wasy10/mercury}{263F}
\pdfglyphtounicode{tfm:wasy10/conjunction}{260C}
\pdfglyphtounicode{tfm:wasy10/opposition}{260D}
\pdfglyphtounicode{tfm:wasy10/jupiter}{2643}
\pdfglyphtounicode{tfm:wasy10/saturn}{2644}
\pdfglyphtounicode{tfm:wasy10/uranus}{2645}
\newcommand{\GaussGlyph}[2]{\leavevmode\pdfliteral page{/Span<</ActualText<FEFF#1>>>BDC}%
\ifnum\pdfstrcmp{#1}{03D0}=0 \raisebox{-0.0100em}{\includegraphics[height=0.7260em]{#2}}%
\else\raisebox{-0.1255em}{\includegraphics[height=0.8569em]{#2}}\fi\pdfliteral page{EMC}}
\newcommand{\GaussActual}[2]{\leavevmode\pdfliteral page{/Span<</ActualText<FEFF#1>>>BDC}#2\pdfliteral page{EMC}}
\newcommand{\GaussLbBar}{\GaussActual{2114}{\mbox{l\kern-.02em b\llap{\rule[.56em]{.42em}{.045em}\kern.35em}}}}
\newcommand{\GaussResponse}{\GaussActual{211F}{\mbox{R\llap{\raisebox{-.2em}{/}\kern.04em}}}}
\makeatletter
\newcommand{\GaussSignCode}[1]{\ifcsname Gauss@sign@#1\endcsname\csname Gauss@sign@#1\endcsname\else\PackageError{hexform}{no pdfLaTeX form for the sign U+#1}{}\fi}
\@namedef{Gauss@sign@2609}{\GaussActual{2609}{\ensuremath{\odot}}}
\@namedef{Gauss@sign@263D}{\GaussWasy{37}}
\@namedef{Gauss@sign@263E}{\GaussWasy{36}}
\@namedef{Gauss@sign@263F}{\GaussWasy{39}}
\@namedef{Gauss@sign@2640}{\raisebox{.2ex}{\GaussWasy{25}}}
\@namedef{Gauss@sign@2641}{\GaussWasy{38}}
\@namedef{Gauss@sign@2642}{\raisebox{-.2ex}{\GaussWasy{26}}}
\@namedef{Gauss@sign@2643}{\GaussWasy{88}}
\@namedef{Gauss@sign@2644}{\GaussWasy{89}}
\@namedef{Gauss@sign@2645}{\GaussWasy{90}}
\@namedef{Gauss@sign@260A}{\GaussWasy{19}}
\@namedef{Gauss@sign@260B}{\GaussWasy{20}}
\@namedef{Gauss@sign@260C}{\GaussWasy{86}}
\@namedef{Gauss@sign@260D}{\GaussWasy{87}}
\@namedef{Gauss@sign@2648}{\GaussWasy{23}}
\@namedef{Gauss@sign@26B3}{\GaussGlyph{26B3}{GaussCeres.pdf}}
\@namedef{Gauss@sign@26B4}{\GaussGlyph{26B4}{GaussPallas.pdf}}
\@namedef{Gauss@sign@26B5}{\GaussGlyph{26B5}{GaussJuno.pdf}}
\makeatother
\providecommand{\AstroFont}{}\providecommand{\GreekFont}{}\providecommand{\SignSerif}{}
\providecommand{\CyrFont}{\fontencoding{OT2}\fontfamily{wncyr}\selectfont}
\DeclareUnicodeCharacter{2114}{\GaussLbBar}\DeclareUnicodeCharacter{211F}{\GaussResponse}
\DeclareUnicodeCharacter{03D0}{\GaussGlyph{03D0}{GaussBetaSymbol.pdf}}
\usetikzlibrary{calc}
\newunicodechar{☉}{\AstroSign{2609}}
\newunicodechar{☽}{\AstroSign{263D}}
\newunicodechar{☾}{\AstroSign{263E}}
\newunicodechar{☿}{\AstroSign{263F}}
\newunicodechar{♀}{\AstroSign{2640}}
\newunicodechar{♁}{\AstroSign{2641}}
\newunicodechar{♂}{\AstroSign{2642}}
\newunicodechar{♃}{\AstroSign{2643}}
\newunicodechar{♄}{\AstroSign{2644}}
\newunicodechar{♅}{\AstroSign{2645}}
\newunicodechar{⚳}{\AstroSign{26B3}}
\newunicodechar{⚴}{\AstroSign{26B4}}
\newunicodechar{⚵}{\AstroSign{26B5}}
\newunicodechar{⚶}{\AstroSign{26B6}}
\newunicodechar{☊}{\AstroSign{260A}}
\newunicodechar{☋}{\AstroSign{260B}}
\newunicodechar{☌}{\AstroSign{260C}}
\newunicodechar{☍}{\AstroSign{260D}}
\newunicodechar{♈}{\AstroSign{2648}}
\newunicodechar{☛}{\AstroSign{261B}}
\newunicodechar{☞}{\AstroSign{261E}}
\def\GaussFigure#1{}
\pdfglyphtounicode{tfm:lmex10/parenleftbig}{0028}
\pdfglyphtounicode{tfm:lmex10/parenrightbig}{0029}
\pdfglyphtounicode{tfm:lmex10/bracketleftbig}{005B}
\pdfglyphtounicode{tfm:lmex10/bracketrightbig}{005D}
\pdfglyphtounicode{tfm:lmex10/braceleftbig}{007B}
\pdfglyphtounicode{tfm:lmex10/bracerightbig}{007D}
\pdfglyphtounicode{tfm:lmex10/radicalbig}{221A}
\pdfglyphtounicode{tfm:lmex10/parenleftBig}{0028}
\pdfglyphtounicode{tfm:lmex10/parenrightBig}{0029}
\pdfglyphtounicode{tfm:lmex10/bracketleftBig}{005B}
\pdfglyphtounicode{tfm:lmex10/bracketrightBig}{005D}
\pdfglyphtounicode{tfm:lmex10/braceleftBig}{007B}
\pdfglyphtounicode{tfm:lmex10/bracerightBig}{007D}
\pdfglyphtounicode{tfm:lmex10/radicalBig}{221A}
\pdfglyphtounicode{tfm:lmex10/parenleftbigg}{0028}
\pdfglyphtounicode{tfm:lmex10/parenrightbigg}{0029}
\pdfglyphtounicode{tfm:lmex10/bracketleftbigg}{005B}
\pdfglyphtounicode{tfm:lmex10/bracketrightbigg}{005D}
\pdfglyphtounicode{tfm:lmex10/braceleftbigg}{007B}
\pdfglyphtounicode{tfm:lmex10/bracerightbigg}{007D}
\pdfglyphtounicode{tfm:lmex10/radicalbigg}{221A}
\pdfglyphtounicode{tfm:lmex10/parenleftBigg}{0028}
\pdfglyphtounicode{tfm:lmex10/parenrightBigg}{0029}
\pdfglyphtounicode{tfm:lmex10/bracketleftBigg}{005B}
\pdfglyphtounicode{tfm:lmex10/bracketrightBigg}{005D}
\pdfglyphtounicode{tfm:lmex10/braceleftBigg}{007B}
\pdfglyphtounicode{tfm:lmex10/bracerightBigg}{007D}
\pdfglyphtounicode{tfm:lmex10/radicalBigg}{221A}
\pdfglyphtounicode{tfm:lmex10/summationtext}{2211}
\pdfglyphtounicode{tfm:lmex10/producttext}{220F}
\pdfglyphtounicode{tfm:lmex10/integraltext}{222B}
\pdfglyphtounicode{tfm:lmex10/summationdisplay}{2211}
\pdfglyphtounicode{tfm:lmex10/productdisplay}{220F}
\pdfglyphtounicode{tfm:lmex10/integraldisplay}{222B}
\pdfglyphtounicode{tfm:lmex10/tildewide}{0303}
\pdfglyphtounicode{tfm:lmex10/vextendsingle}{23D0}
\pdfglyphtounicode{tfm:lmex10/vextenddouble}{2016}
\pdfglyphtounicode{tfm:lmex10/radicalbt}{23B7}
\pdfglyphtounicode{tfm:lmex10/radicaltp}{250C}
\pdfglyphtounicode{tfm:lmex10/radicalvertex}{2502}
\pdfglyphtounicode{tfm:lmex10/bracehtipdownleft}{256D}
\pdfglyphtounicode{tfm:lmex10/bracehtipdownright}{256E}
\pdfglyphtounicode{tfm:lmex10/bracehtipupleft}{2570}
\pdfglyphtounicode{tfm:lmex10/bracehtipupright}{256F}
\usepackage{array,longtable,needspace}
\definecolor{GPink}{HTML}{20536B}
\hypersetup{linkcolor=GPink,urlcolor=GPink}
\newcommand{\GPedition}{Contents}
\newcommand{\GPlang}{orig}
\newcommand{\GPgoto}[1]{\hyperlink{#1}{\strut\zref[abspage]{#1}}}
\makeatletter
\newcommand{\GPRec}[6]{%
  \@ifundefined{GPmap#1}{\expandafter\gdef\csname GPmap#1\endcsname{}}{}%
  \expandafter\g@addto@macro\csname GPmap#1\endcsname{\GPdraw{#2}{#3}{#4}{#5}}}
\newcommand{\GPway}[2]{%
  \ifcsname GPother\GPhere-\GPkey-#1\endcsname
    \edef\GPout{\csname GPother\GPhere-\GPkey-#1\endcsname}%
    \ifx\GPout\@empty\else\hyperlink{#1-native-\GPout}{\strut#2}\fi
  \else\hyperlink{#1-native-\GPkey}{\strut#2}\fi}
\newcommand{\GPmislink}{\ifcsname GPmis-\GPkey\endcsname\hskip4pt\hyperlink{mis-\GPkey}{\strut M}\fi}

\newdimen\GPtop
\newdimen\GPprev
\newdimen\GPportraitwidth
\AtBeginDocument{\global\GPportraitwidth=\dimexpr\pdfpagewidth+1pt\relax}
\newcommand{\GPdraw}[4]{\begingroup\def\GPkey{#3}\def\GPhere{#2}%
  \ifdim\pdfpagewidth>\GPportraitwidth
    \put(0,0){\makebox[0pt][l]{\pdfdest name {#2-native-#3} fit}}%
  \else
    \put(0,0){\makebox[0pt][l]{\kern8pt\raisebox{\dimexpr#1sp-\pdfpageheight+18pt\relax}[0pt][0pt]{%
      \pdfdest name {#2-native-#3} xyz}}}%
  \fi
  \GPtop=\dimexpr#1sp-\pdfpageheight+5pt\relax
  \ifdim\GPtop>-47pt\GPtop=-47pt\fi
  \ifdim\GPtop<\dimexpr-\pdfpageheight+70pt\relax\GPtop=\dimexpr-\pdfpageheight+70pt\relax\fi
  \ifdim\GPtop>\dimexpr\GPprev-23pt\relax\GPtop=\dimexpr\GPprev-23pt\relax\fi
  \global\GPprev=\GPtop
  \put(0,0){\makebox[0pt][l]{\kern19pt\raisebox{\GPtop}[0pt][0pt]{%
    \vtop{\hsize=28pt\offinterlineskip\normalfont\sffamily\fontsize{7.5}{9}\selectfont
    \hbox to28pt{\hfil{\color{black!66}\strut#4}\hfil}\kern1pt
    \hbox to28pt{\hss\csname GPkeys#2\endcsname\GPmislink\hss}}}}}%
  \endgroup}
\AddToHook{shipout/foreground}{%
  \global\GPprev=0pt
  \csname GPmap\number\ReadonlyShipoutCounter\endcsname
  \ifnum\ReadonlyShipoutCounter>1
    \put(0,0){\makebox[0pt][l]{\kern.75in\raisebox{\dimexpr-\pdfpageheight+26pt\relax}[0pt][0pt]{%
    \normalfont\small\hbox to\dimexpr\pdfpagewidth-1.5in\relax{%
    \rlap{\hyperlink{paired-list}{\strut Contents}}\hfil
    {\color{black!73}\textsc{\GPedition}}\enspace\textperiodcentered\enspace\number\ReadonlyShipoutCounter
    \hfil\llap{\hyperlink{editorial-end}{\strut Glossary}}}}}}%
  \fi}
\newcommand{\GPleaf}[2]{%
  \begingroup\edef\GPprinted{\csname GPfol#1-#2\endcsname}%
  \ifx\GPprinted\@empty
    \hypertarget{#1-native-#2}{}\csname GPref#1-native-#2\endcsname%
  \else
    \ifvmode\Needspace{3\baselineskip}\fi
    \csname GPref#1-native-#2\endcsname%
    \pdfsavepos
    \edef\GPnext{\noexpand\write\noexpand\@auxout{%
      \string\GPRec{\noexpand\number\noexpand\ReadonlyShipoutCounter}{\noexpand\the\noexpand\pdflastypos}{#1}{#2}{\GPprinted}{\noexpand\the\noexpand\pdflastxpos}}}\GPnext
    \ifvmode\nobreak\fi
  \fi\endgroup}
\AddToHook{cmd/@outputpage/before}{\global\@specialpagefalse
 \let\@oddhead\@empty\let\@evenhead\@empty\let\@oddfoot\@empty\let\@evenfoot\@empty}
\makeatother

\expandafter\def\csname GPfolorig-2\endcsname{s2}
\expandafter\def\csname GPfolorig-3\endcsname{s3}
\expandafter\def\csname GPfolorig-4\endcsname{s4}
\expandafter\def\csname GPfolorig-6\endcsname{1}
\expandafter\def\csname GPfolorig-8\endcsname{3}
\expandafter\def\csname GPfolorig-9\endcsname{4}
\expandafter\def\csname GPfolorig-10\endcsname{5}
\expandafter\def\csname GPfolorig-11\endcsname{6}
\expandafter\def\csname GPfolorig-12\endcsname{7}
\expandafter\def\csname GPfolorig-13\endcsname{8}
\expandafter\def\csname GPfolorig-14\endcsname{9}
\expandafter\def\csname GPfolorig-15\endcsname{10}
\expandafter\def\csname GPfolorig-16\endcsname{11}
\expandafter\def\csname GPfolorig-17\endcsname{12}
\expandafter\def\csname GPfolorig-18\endcsname{13}
\expandafter\def\csname GPfolorig-19\endcsname{14}
\expandafter\def\csname GPfolorig-20\endcsname{15}
\expandafter\def\csname GPfolorig-21\endcsname{16}
\expandafter\def\csname GPfolorig-22\endcsname{17}
\expandafter\def\csname GPfolorig-23\endcsname{18}
\expandafter\def\csname GPfolorig-24\endcsname{19}
\expandafter\def\csname GPfolorig-25\endcsname{20}
\expandafter\def\csname GPfolorig-25b\endcsname{20}
\expandafter\def\csname GPfolorig-26\endcsname{21}
\expandafter\def\csname GPfolorig-27\endcsname{22}
\expandafter\def\csname GPfolorig-28\endcsname{23}
\expandafter\def\csname GPfolorig-29\endcsname{24}
\expandafter\def\csname GPfolorig-29b\endcsname{24}
\expandafter\def\csname GPfolorig-30\endcsname{25}
\expandafter\def\csname GPfolorig-31\endcsname{26}
\expandafter\def\csname GPfolorig-31b\endcsname{26}
\expandafter\def\csname GPfolorig-32\endcsname{27}
\expandafter\def\csname GPfolorig-32b\endcsname{27}
\expandafter\def\csname GPfolorig-33\endcsname{28}
\expandafter\def\csname GPfolorig-34\endcsname{29}
\expandafter\def\csname GPfolorig-34b\endcsname{29}
\expandafter\def\csname GPfolorig-35\endcsname{30}
\expandafter\def\csname GPfolorig-35b\endcsname{30}
\expandafter\def\csname GPfolorig-36\endcsname{31}
\expandafter\def\csname GPfolorig-37\endcsname{32}
\expandafter\def\csname GPfolorig-38\endcsname{33}
\expandafter\def\csname GPfolorig-39\endcsname{34}
\expandafter\def\csname GPfolorig-40\endcsname{35}
\expandafter\def\csname GPfolorig-41\endcsname{36}
\expandafter\def\csname GPfolorig-41b\endcsname{36}
\expandafter\def\csname GPfolorig-42\endcsname{37}
\expandafter\def\csname GPfolorig-43\endcsname{38}
\expandafter\def\csname GPfolorig-43b\endcsname{38}
\expandafter\def\csname GPfolorig-44\endcsname{39}
\expandafter\def\csname GPfolorig-44b\endcsname{39}
\expandafter\def\csname GPfolorig-45\endcsname{40}
\expandafter\def\csname GPfolorig-46\endcsname{41}
\expandafter\def\csname GPfolorig-47\endcsname{42}
\expandafter\def\csname GPfolorig-47b\endcsname{42}
\expandafter\def\csname GPfolorig-48\endcsname{43}
\expandafter\def\csname GPfolorig-49\endcsname{44}
\expandafter\def\csname GPfolorig-49b\endcsname{44}
\expandafter\def\csname GPfolorig-49c\endcsname{44}
\expandafter\def\csname GPfolorig-50\endcsname{45}
\expandafter\def\csname GPfolorig-51\endcsname{46}
\expandafter\def\csname GPfolorig-52\endcsname{47}
\expandafter\def\csname GPfolorig-53\endcsname{48}
\expandafter\def\csname GPfolorig-53b\endcsname{48}
\expandafter\def\csname GPfolorig-54\endcsname{49}
\expandafter\def\csname GPfolorig-54b\endcsname{49}
\expandafter\def\csname GPfolorig-55\endcsname{50}
\expandafter\def\csname GPfolorig-56\endcsname{51}
\expandafter\def\csname GPfolorig-57\endcsname{52}
\expandafter\def\csname GPfolorig-57b\endcsname{52}
\expandafter\def\csname GPfolorig-58\endcsname{53}
\expandafter\def\csname GPfolorig-58b\endcsname{53}
\expandafter\def\csname GPfolorig-58c\endcsname{53}
\expandafter\def\csname GPfolorig-59\endcsname{54}
\expandafter\def\csname GPfolorig-60\endcsname{55}
\expandafter\def\csname GPfolorig-61\endcsname{56}
\expandafter\def\csname GPfolorig-62\endcsname{57}
\expandafter\def\csname GPfolorig-63\endcsname{58}
\expandafter\def\csname GPfolorig-64\endcsname{59}
\expandafter\def\csname GPfolorig-65\endcsname{60}
\expandafter\def\csname GPfolorig-66a\endcsname{61}
\expandafter\def\csname GPfolorig-66b\endcsname{61}
\expandafter\def\csname GPfolorig-67a\endcsname{62}
\expandafter\def\csname GPfolorig-67b\endcsname{62}
\expandafter\def\csname GPfolorig-67c\endcsname{62}
\expandafter\def\csname GPfolorig-68a\endcsname{63}
\expandafter\def\csname GPfolorig-68b\endcsname{63}
\expandafter\def\csname GPfolorig-69a\endcsname{64}
\expandafter\def\csname GPfolorig-69b\endcsname{64}
\expandafter\def\csname GPfolorig-70\endcsname{65}
\expandafter\def\csname GPfolorig-71a\endcsname{66}
\expandafter\def\csname GPfolorig-71b\endcsname{66}
\expandafter\def\csname GPfolorig-72a\endcsname{67}
\expandafter\def\csname GPfolorig-72b\endcsname{67}
\expandafter\def\csname GPfolorig-73a\endcsname{68}
\expandafter\def\csname GPfolorig-73b\endcsname{68}
\expandafter\def\csname GPfolorig-73c\endcsname{68}
\expandafter\def\csname GPfolorig-74\endcsname{69}
\expandafter\def\csname GPfolorig-75\endcsname{70}
\expandafter\def\csname GPfolorig-76\endcsname{71}
\expandafter\def\csname GPfolorig-77a\endcsname{72}
\expandafter\def\csname GPfolorig-77b\endcsname{72}
\expandafter\def\csname GPfolorig-78a\endcsname{73}
\expandafter\def\csname GPfolorig-78b\endcsname{73}
\expandafter\def\csname GPfolorig-79\endcsname{74}
\expandafter\def\csname GPfolorig-80\endcsname{75}
\expandafter\def\csname GPfolorig-81\endcsname{76}
\expandafter\def\csname GPfolorig-82a\endcsname{77}
\expandafter\def\csname GPfolorig-82b\endcsname{77}
\expandafter\def\csname GPfolorig-83a\endcsname{78}
\expandafter\def\csname GPfolorig-83b\endcsname{78}
\expandafter\def\csname GPfolorig-84a\endcsname{79}
\expandafter\def\csname GPfolorig-84b\endcsname{79}
\expandafter\def\csname GPfolorig-85\endcsname{80}
\expandafter\def\csname GPfolorig-86\endcsname{81}
\expandafter\def\csname GPfolorig-87\endcsname{82}
\expandafter\def\csname GPfolorig-88a\endcsname{83}
\expandafter\def\csname GPfolorig-88b\endcsname{83}
\expandafter\def\csname GPfolorig-89\endcsname{84}
\expandafter\def\csname GPfolorig-90a\endcsname{85}
\expandafter\def\csname GPfolorig-90b\endcsname{85}
\expandafter\def\csname GPfolorig-91\endcsname{86}
\expandafter\def\csname GPfolorig-92a\endcsname{87}
\expandafter\def\csname GPfolorig-92b\endcsname{87}
\expandafter\def\csname GPfolorig-93\endcsname{88}
\expandafter\def\csname GPfolorig-94\endcsname{89}
\expandafter\def\csname GPfolorig-95\endcsname{90}
\expandafter\def\csname GPfolorig-96\endcsname{91}
\expandafter\def\csname GPfolorig-97a\endcsname{92}
\expandafter\def\csname GPfolorig-97b\endcsname{92}
\expandafter\def\csname GPfolorig-98a\endcsname{93}
\expandafter\def\csname GPfolorig-98b\endcsname{93}
\expandafter\def\csname GPfolorig-99a\endcsname{94}
\expandafter\def\csname GPfolorig-99b\endcsname{94}
\expandafter\def\csname GPfolorig-100\endcsname{95}
\expandafter\def\csname GPfolorig-101\endcsname{96}
\expandafter\def\csname GPfolorig-102a\endcsname{97}
\expandafter\def\csname GPfolorig-102b\endcsname{97}
\expandafter\def\csname GPfolorig-103\endcsname{98}
\expandafter\def\csname GPfolorig-104\endcsname{99}
\expandafter\def\csname GPfolorig-105a\endcsname{100}
\expandafter\def\csname GPfolorig-105b\endcsname{100}
\expandafter\def\csname GPfolorig-106a\endcsname{101}
\expandafter\def\csname GPfolorig-106b\endcsname{101}
\expandafter\def\csname GPfolorig-107a\endcsname{102}
\expandafter\def\csname GPfolorig-107b\endcsname{102}
\expandafter\def\csname GPfolorig-108\endcsname{103}
\expandafter\def\csname GPfolorig-109\endcsname{104}
\expandafter\def\csname GPfolorig-110\endcsname{105}
\expandafter\def\csname GPfolorig-111\endcsname{106}
\expandafter\def\csname GPfolorig-112\endcsname{107}
\expandafter\def\csname GPfolorig-113\endcsname{108}
\expandafter\def\csname GPfolorig-114\endcsname{109}
\expandafter\def\csname GPfolorig-114b\endcsname{109}
\expandafter\def\csname GPfolorig-115\endcsname{110}
\expandafter\def\csname GPfolorig-115b\endcsname{110}
\expandafter\def\csname GPfolorig-116\endcsname{111}
\expandafter\def\csname GPfolorig-116b\endcsname{111}
\expandafter\def\csname GPfolorig-117\endcsname{112}
\expandafter\def\csname GPfolorig-118\endcsname{113}
\expandafter\def\csname GPfolorig-118b\endcsname{113}
\expandafter\def\csname GPfolorig-119\endcsname{114}
\expandafter\def\csname GPfolorig-119b\endcsname{114}
\expandafter\def\csname GPfolorig-120\endcsname{115}
\expandafter\def\csname GPfolorig-121\endcsname{116}
\expandafter\def\csname GPfolorig-122\endcsname{117}
\expandafter\def\csname GPfolorig-123\endcsname{118}
\expandafter\def\csname GPfolorig-124\endcsname{119}
\expandafter\def\csname GPfolorig-125\endcsname{120}
\expandafter\def\csname GPfolorig-126\endcsname{121}
\expandafter\def\csname GPfolorig-127\endcsname{122}
\expandafter\def\csname GPfolorig-127b\endcsname{122}
\expandafter\def\csname GPfolorig-128\endcsname{123}
\expandafter\def\csname GPfolorig-129\endcsname{124}
\expandafter\def\csname GPfolorig-130\endcsname{125}
\expandafter\def\csname GPfolorig-131\endcsname{126}
\expandafter\def\csname GPfolorig-132\endcsname{127}
\expandafter\def\csname GPfolorig-133\endcsname{128}
\expandafter\def\csname GPfolorig-136\endcsname{131}
\expandafter\def\csname GPfolorig-137\endcsname{132}
\expandafter\def\csname GPfolorig-140\endcsname{135}
\expandafter\def\csname GPfolorig-141\endcsname{136}
\expandafter\def\csname GPfolorig-142\endcsname{137}
\expandafter\def\csname GPfolorig-143\endcsname{138}
\expandafter\def\csname GPfolorig-148\endcsname{143}
\expandafter\def\csname GPfolorig-149\endcsname{144}
\expandafter\def\csname GPfolorig-150\endcsname{145}
\expandafter\def\csname GPfolorig-151\endcsname{146}
\expandafter\def\csname GPfolorig-152\endcsname{147}
\expandafter\def\csname GPfolorig-153\endcsname{148}
\expandafter\def\csname GPfolorig-154\endcsname{149}
\expandafter\def\csname GPfolorig-155\endcsname{150}
\expandafter\def\csname GPfolorig-156\endcsname{151}
\expandafter\def\csname GPfolorig-157\endcsname{152}
\expandafter\def\csname GPfolorig-158\endcsname{153}
\expandafter\def\csname GPfolorig-159\endcsname{154}
\expandafter\def\csname GPfolorig-160\endcsname{155}
\expandafter\def\csname GPfolorig-161\endcsname{156}
\expandafter\def\csname GPfolorig-162\endcsname{157}
\expandafter\def\csname GPfolorig-163\endcsname{158}
\expandafter\def\csname GPfolorig-164\endcsname{159}
\expandafter\def\csname GPfolorig-165\endcsname{160}
\expandafter\def\csname GPfolorig-166\endcsname{161}
\expandafter\def\csname GPfolorig-167\endcsname{162}
\expandafter\def\csname GPfolorig-168\endcsname{163}
\expandafter\def\csname GPfolorig-169\endcsname{164}
\expandafter\def\csname GPfolorig-170\endcsname{165}
\expandafter\def\csname GPfolorig-171\endcsname{166}
\expandafter\def\csname GPfolorig-172\endcsname{167}
\expandafter\def\csname GPfolorig-173\endcsname{168}
\expandafter\def\csname GPfolorig-174\endcsname{169}
\expandafter\def\csname GPfolorig-175\endcsname{170}
\expandafter\def\csname GPfolorig-176\endcsname{171}
\expandafter\def\csname GPfolorig-177\endcsname{172}
\expandafter\def\csname GPfolorig-178\endcsname{173}
\expandafter\def\csname GPfolorig-179\endcsname{174}
\expandafter\def\csname GPfolorig-180\endcsname{175}
\expandafter\def\csname GPfolorig-181\endcsname{176}
\expandafter\def\csname GPfolorig-182\endcsname{177}
\expandafter\def\csname GPfolorig-183\endcsname{178}
\expandafter\def\csname GPfolorig-184\endcsname{179}
\expandafter\def\csname GPfolorig-185\endcsname{180}
\expandafter\def\csname GPfolorig-186\endcsname{181}
\expandafter\def\csname GPfolorig-187\endcsname{182}
\expandafter\def\csname GPfolorig-188\endcsname{183}
\expandafter\def\csname GPfolorig-189\endcsname{184}
\expandafter\def\csname GPfolorig-190\endcsname{185}
\expandafter\def\csname GPfolorig-191\endcsname{186}
\expandafter\def\csname GPfolorig-192\endcsname{187}
\expandafter\def\csname GPfolorig-193\endcsname{188}
\expandafter\def\csname GPfolorig-194\endcsname{189}
\expandafter\def\csname GPfolorig-195\endcsname{190}
\expandafter\def\csname GPfolorig-196\endcsname{191}
\expandafter\def\csname GPfolorig-197\endcsname{192}
\expandafter\def\csname GPfolorig-198\endcsname{193}
\expandafter\def\csname GPfolorig-199\endcsname{194}
\expandafter\def\csname GPfolorig-202\endcsname{197}
\expandafter\def\csname GPfolorig-204\endcsname{199}
\expandafter\def\csname GPfolorig-205\endcsname{200}
\expandafter\def\csname GPfolorig-206\endcsname{201}
\expandafter\def\csname GPfolorig-207\endcsname{202}
\expandafter\def\csname GPfolorig-208\endcsname{203}
\expandafter\def\csname GPfolorig-209\endcsname{204}
\expandafter\def\csname GPfolorig-210\endcsname{205}
\expandafter\def\csname GPfolorig-211\endcsname{206}
\expandafter\def\csname GPfolorig-212\endcsname{207}
\expandafter\def\csname GPfolorig-213\endcsname{208}
\expandafter\def\csname GPfolorig-214\endcsname{209}
\expandafter\def\csname GPfolorig-215\endcsname{210}
\expandafter\def\csname GPfolorig-216\endcsname{211}
\expandafter\def\csname GPfolorig-217\endcsname{212}
\expandafter\def\csname GPfolorig-218\endcsname{213}
\expandafter\def\csname GPfolorig-219\endcsname{214}
\expandafter\def\csname GPfolorig-220\endcsname{215}
\expandafter\def\csname GPfolorig-221\endcsname{216}
\expandafter\def\csname GPfolorig-222\endcsname{217}
\expandafter\def\csname GPfolorig-223\endcsname{218}
\expandafter\def\csname GPfolorig-224\endcsname{219}
\expandafter\def\csname GPfolorig-226\endcsname{221}
\expandafter\def\csname GPfolorig-227\endcsname{222}
\expandafter\def\csname GPfolorig-228\endcsname{223}
\expandafter\def\csname GPfolorig-229\endcsname{224}
\expandafter\def\csname GPfolorig-230\endcsname{225}
\expandafter\def\csname GPfolorig-231\endcsname{226}
\expandafter\def\csname GPfolorig-232\endcsname{227}
\expandafter\def\csname GPfolorig-233\endcsname{228}
\expandafter\def\csname GPfolorig-234\endcsname{229}
\expandafter\def\csname GPfolorig-235\endcsname{230}
\expandafter\def\csname GPfolorig-236\endcsname{231}
\expandafter\def\csname GPfolorig-237\endcsname{232}
\expandafter\def\csname GPfolorig-238\endcsname{233}
\expandafter\def\csname GPfolorig-239\endcsname{234}
\expandafter\def\csname GPfolorig-240\endcsname{235}
\expandafter\def\csname GPfolorig-241\endcsname{236}
\expandafter\def\csname GPfolorig-242\endcsname{237}
\expandafter\def\csname GPfolorig-243\endcsname{238}
\expandafter\def\csname GPfolorig-244\endcsname{239}
\expandafter\def\csname GPfolorig-245\endcsname{240}
\expandafter\def\csname GPfolorig-246\endcsname{241}
\expandafter\def\csname GPfolorig-247\endcsname{242}
\expandafter\def\csname GPfolorig-248\endcsname{243}
\expandafter\def\csname GPfolorig-249\endcsname{244}
\expandafter\def\csname GPfolorig-250\endcsname{245}
\expandafter\def\csname GPfolorig-251\endcsname{246}
\expandafter\def\csname GPfolorig-252\endcsname{247}
\expandafter\def\csname GPfolorig-253\endcsname{248}
\expandafter\def\csname GPfolorig-254\endcsname{249}
\expandafter\def\csname GPfolorig-255\endcsname{250}
\expandafter\def\csname GPfolorig-256\endcsname{251}
\expandafter\def\csname GPfolorig-257\endcsname{252}
\expandafter\def\csname GPfolorig-258\endcsname{253}
\expandafter\def\csname GPfolorig-259\endcsname{254}
\expandafter\def\csname GPfolorig-260\endcsname{255}
\expandafter\def\csname GPfolorig-261\endcsname{256}
\expandafter\def\csname GPfolorig-262\endcsname{257}
\expandafter\def\csname GPfolorig-264\endcsname{259}
\expandafter\def\csname GPfolorig-266\endcsname{261}
\expandafter\def\csname GPfolorig-267\endcsname{262}
\expandafter\def\csname GPfolorig-268\endcsname{263}
\expandafter\def\csname GPfolorig-269\endcsname{264}
\expandafter\def\csname GPfolorig-270\endcsname{265}
\expandafter\def\csname GPfolorig-271\endcsname{266}
\expandafter\def\csname GPfolorig-272\endcsname{267}
\expandafter\def\csname GPfolorig-273\endcsname{268}
\expandafter\def\csname GPfolorig-274\endcsname{269}
\expandafter\def\csname GPfolorig-275\endcsname{270}
\expandafter\def\csname GPfolorig-276\endcsname{271}
\expandafter\def\csname GPfolorig-277\endcsname{272}
\expandafter\def\csname GPfolorig-278\endcsname{273}
\expandafter\def\csname GPfolorig-279\endcsname{274}
\expandafter\def\csname GPfolorig-280\endcsname{275}
\expandafter\def\csname GPfolorig-281\endcsname{276}
\expandafter\def\csname GPfolorig-282\endcsname{277}
\expandafter\def\csname GPfolorig-283\endcsname{278}
\expandafter\def\csname GPfolorig-284\endcsname{279}
\expandafter\def\csname GPfolorig-285\endcsname{280}
\expandafter\def\csname GPfolorig-286\endcsname{281}
\expandafter\def\csname GPfolorig-287\endcsname{282}
\expandafter\def\csname GPfolorig-288\endcsname{283}
\expandafter\def\csname GPfolorig-289\endcsname{284}
\expandafter\def\csname GPfolorig-290\endcsname{285}
\expandafter\def\csname GPfolorig-291\endcsname{286}
\expandafter\def\csname GPfolorig-292\endcsname{287}
\expandafter\def\csname GPfolorig-293\endcsname{288}
\expandafter\def\csname GPfolorig-294\endcsname{289}
\expandafter\def\csname GPfolorig-295\endcsname{290}
\expandafter\def\csname GPfolorig-296\endcsname{291}
\expandafter\def\csname GPfolorig-297\endcsname{292}
\expandafter\def\csname GPfolorig-298\endcsname{293}
\expandafter\def\csname GPfolorig-299\endcsname{294}
\expandafter\def\csname GPfolorig-300\endcsname{295}
\expandafter\def\csname GPfolorig-301\endcsname{296}
\expandafter\def\csname GPfolorig-302\endcsname{297}
\expandafter\def\csname GPfolorig-303\endcsname{298}
\expandafter\def\csname GPfolorig-304\endcsname{299}
\expandafter\def\csname GPfolorig-305\endcsname{300}
\expandafter\def\csname GPfolorig-306\endcsname{301}
\expandafter\def\csname GPfolorig-307\endcsname{302}
\expandafter\def\csname GPfolorig-308\endcsname{303}
\expandafter\def\csname GPfolorig-309\endcsname{304}
\expandafter\def\csname GPfolorig-310\endcsname{305}
\expandafter\def\csname GPfolorig-311\endcsname{306}
\expandafter\def\csname GPfolorig-312\endcsname{307}
\expandafter\def\csname GPfolorig-313\endcsname{308}
\expandafter\def\csname GPfolorig-314\endcsname{309}
\expandafter\def\csname GPfolorig-315\endcsname{310}
\expandafter\def\csname GPfolorig-316\endcsname{311}
\expandafter\def\csname GPfolorig-317\endcsname{312}
\expandafter\def\csname GPfolorig-318\endcsname{313}
\expandafter\def\csname GPfolorig-319\endcsname{314}
\expandafter\def\csname GPfolorig-320\endcsname{315}
\expandafter\def\csname GPfolorig-321\endcsname{316}
\expandafter\def\csname GPfolorig-322\endcsname{317}
\expandafter\def\csname GPfolorig-323\endcsname{318}
\expandafter\def\csname GPfolorig-324\endcsname{319}
\expandafter\def\csname GPfolorig-325\endcsname{320}
\expandafter\def\csname GPfolorig-326\endcsname{321}
\expandafter\def\csname GPfolorig-327\endcsname{322}
\expandafter\def\csname GPfolorig-328\endcsname{323}
\expandafter\def\csname GPfolorig-329\endcsname{324}
\expandafter\def\csname GPfolorig-330\endcsname{325}
\expandafter\def\csname GPfolorig-331\endcsname{326}
\expandafter\def\csname GPfolorig-332\endcsname{327}
\expandafter\def\csname GPfolorig-333\endcsname{328}
\expandafter\def\csname GPfolorig-334\endcsname{329}
\expandafter\def\csname GPfolorig-335\endcsname{330}
\expandafter\def\csname GPfolorig-336\endcsname{331}
\expandafter\def\csname GPfolorig-337\endcsname{332}
\expandafter\def\csname GPfolorig-338\endcsname{333}
\expandafter\def\csname GPfolorig-339\endcsname{334}
\expandafter\def\csname GPfolorig-340\endcsname{335}
\expandafter\def\csname GPfolorig-341\endcsname{336}
\expandafter\def\csname GPfolorig-342\endcsname{337}
\expandafter\def\csname GPfolorig-343\endcsname{338}
\expandafter\def\csname GPfolorig-344\endcsname{339}
\expandafter\def\csname GPfolorig-345\endcsname{340}
\expandafter\def\csname GPfolorig-346\endcsname{341}
\expandafter\def\csname GPfolorig-347\endcsname{342}
\expandafter\def\csname GPfolorig-348\endcsname{343}
\expandafter\def\csname GPfolorig-349\endcsname{344}
\expandafter\def\csname GPfolorig-350\endcsname{345}
\expandafter\def\csname GPfolorig-351\endcsname{346}
\expandafter\def\csname GPfolorig-352\endcsname{347}
\expandafter\def\csname GPfolorig-353\endcsname{348}
\expandafter\def\csname GPfolorig-354\endcsname{349}
\expandafter\def\csname GPfolorig-355\endcsname{350}
\expandafter\def\csname GPfolorig-356\endcsname{351}
\expandafter\def\csname GPfolorig-357\endcsname{352}
\expandafter\def\csname GPfolorig-358\endcsname{353}
\expandafter\def\csname GPfolorig-359\endcsname{354}
\expandafter\def\csname GPfolorig-360\endcsname{355}
\expandafter\def\csname GPfolorig-361\endcsname{356}
\expandafter\def\csname GPfolorig-362\endcsname{357}
\expandafter\def\csname GPfolorig-363\endcsname{358}
\expandafter\def\csname GPfolorig-364\endcsname{359}
\expandafter\def\csname GPfolorig-365\endcsname{360}
\expandafter\def\csname GPfolorig-366\endcsname{361}
\expandafter\def\csname GPfolorig-367\endcsname{362}
\expandafter\def\csname GPfolorig-368\endcsname{363}
\expandafter\def\csname GPfolorig-369\endcsname{364}
\expandafter\def\csname GPfolorig-370\endcsname{365}
\expandafter\def\csname GPfolorig-371\endcsname{366}
\expandafter\def\csname GPfolorig-372\endcsname{367}
\expandafter\def\csname GPfolorig-373\endcsname{368}
\expandafter\def\csname GPfolorig-374\endcsname{369}
\expandafter\def\csname GPfolorig-375\endcsname{370}
\expandafter\def\csname GPfolorig-376\endcsname{371}
\expandafter\def\csname GPfolorig-377\endcsname{372}
\expandafter\def\csname GPfolorig-378\endcsname{373}
\expandafter\def\csname GPfolorig-379\endcsname{374}
\expandafter\def\csname GPfolorig-380\endcsname{375}
\expandafter\def\csname GPfolorig-381\endcsname{376}
\expandafter\def\csname GPfolorig-382\endcsname{377}
\expandafter\def\csname GPfolorig-383\endcsname{378}
\expandafter\def\csname GPfolorig-384\endcsname{379}
\expandafter\def\csname GPfolorig-385\endcsname{380}
\expandafter\def\csname GPfolorig-386\endcsname{381}
\expandafter\def\csname GPfolorig-387\endcsname{382}
\expandafter\def\csname GPfolorig-388\endcsname{383}
\expandafter\def\csname GPfolorig-389\endcsname{384}
\expandafter\def\csname GPfolorig-390\endcsname{385}
\expandafter\def\csname GPfolorig-391\endcsname{386}
\expandafter\def\csname GPfolorig-392\endcsname{387}
\expandafter\def\csname GPfolorig-393\endcsname{388}
\expandafter\def\csname GPfolorig-394\endcsname{389}
\expandafter\def\csname GPfolorig-395\endcsname{390}
\expandafter\def\csname GPfolorig-396\endcsname{391}
\expandafter\def\csname GPfolorig-397\endcsname{392}
\expandafter\def\csname GPfolorig-398\endcsname{393}
\expandafter\def\csname GPfolorig-399\endcsname{394}
\expandafter\def\csname GPfolorig-400\endcsname{395}
\expandafter\def\csname GPfolorig-401\endcsname{396}
\expandafter\def\csname GPfolorig-402\endcsname{397}
\expandafter\def\csname GPfolorig-403\endcsname{398}
\expandafter\def\csname GPfolorig-404\endcsname{399}
\expandafter\def\csname GPfolorig-405\endcsname{400}
\expandafter\def\csname GPfolorig-406\endcsname{401}
\expandafter\def\csname GPfolorig-512\endcsname{507}
\expandafter\def\csname GPfolorig-513\endcsname{508}
\expandafter\def\csname GPfolorig-514\endcsname{509}
\expandafter\def\csname GPfolorig-515\endcsname{510}
\expandafter\def\csname GPfolorig-516\endcsname{511}
\expandafter\def\csname GPfolorig-517\endcsname{512}
\expandafter\def\csname GPfolorig-518\endcsname{513}
\expandafter\def\csname GPfolorig-519\endcsname{514}
\expandafter\def\csname GPfolorig-520\endcsname{515}
\expandafter\def\csname GPfolorig-521\endcsname{516}
\expandafter\def\csname GPfolorig-522\endcsname{517}
\expandafter\def\csname GPfolorig-523\endcsname{518}
\expandafter\def\csname GPfolorig-524\endcsname{s524}
\expandafter\def\csname GPfolen-2\endcsname{s2}
\expandafter\def\csname GPfolen-3\endcsname{s3}
\expandafter\def\csname GPfolen-4\endcsname{s4}
\expandafter\def\csname GPfolen-6\endcsname{1}
\expandafter\def\csname GPfolen-8\endcsname{3}
\expandafter\def\csname GPfolen-9\endcsname{4}
\expandafter\def\csname GPfolen-10\endcsname{5}
\expandafter\def\csname GPfolen-11\endcsname{6}
\expandafter\def\csname GPfolen-12\endcsname{7}
\expandafter\def\csname GPfolen-13\endcsname{8}
\expandafter\def\csname GPfolen-14\endcsname{9}
\expandafter\def\csname GPfolen-15\endcsname{10}
\expandafter\def\csname GPfolen-16\endcsname{11}
\expandafter\def\csname GPfolen-17\endcsname{12}
\expandafter\def\csname GPfolen-18\endcsname{13}
\expandafter\def\csname GPfolen-19\endcsname{14}
\expandafter\def\csname GPfolen-20\endcsname{15}
\expandafter\def\csname GPfolen-21\endcsname{16}
\expandafter\def\csname GPfolen-22\endcsname{17}
\expandafter\def\csname GPfolen-23\endcsname{18}
\expandafter\def\csname GPfolen-24\endcsname{19}
\expandafter\def\csname GPfolen-25\endcsname{20}
\expandafter\def\csname GPfolen-25b\endcsname{20}
\expandafter\def\csname GPfolen-26\endcsname{21}
\expandafter\def\csname GPfolen-27\endcsname{22}
\expandafter\def\csname GPfolen-28\endcsname{23}
\expandafter\def\csname GPfolen-29\endcsname{24}
\expandafter\def\csname GPfolen-29b\endcsname{24}
\expandafter\def\csname GPfolen-30\endcsname{25}
\expandafter\def\csname GPfolen-31\endcsname{26}
\expandafter\def\csname GPfolen-31b\endcsname{26}
\expandafter\def\csname GPfolen-32\endcsname{27}
\expandafter\def\csname GPfolen-32b\endcsname{27}
\expandafter\def\csname GPfolen-33\endcsname{28}
\expandafter\def\csname GPfolen-34\endcsname{29}
\expandafter\def\csname GPfolen-34b\endcsname{29}
\expandafter\def\csname GPfolen-35\endcsname{30}
\expandafter\def\csname GPfolen-35b\endcsname{30}
\expandafter\def\csname GPfolen-36\endcsname{31}
\expandafter\def\csname GPfolen-37\endcsname{32}
\expandafter\def\csname GPfolen-38\endcsname{33}
\expandafter\def\csname GPfolen-39\endcsname{34}
\expandafter\def\csname GPfolen-40\endcsname{35}
\expandafter\def\csname GPfolen-41\endcsname{36}
\expandafter\def\csname GPfolen-41b\endcsname{36}
\expandafter\def\csname GPfolen-42\endcsname{37}
\expandafter\def\csname GPfolen-43\endcsname{38}
\expandafter\def\csname GPfolen-43b\endcsname{38}
\expandafter\def\csname GPfolen-44\endcsname{39}
\expandafter\def\csname GPfolen-44b\endcsname{39}
\expandafter\def\csname GPfolen-45\endcsname{40}
\expandafter\def\csname GPfolen-46\endcsname{41}
\expandafter\def\csname GPfolen-47\endcsname{42}
\expandafter\def\csname GPfolen-47b\endcsname{42}
\expandafter\def\csname GPfolen-48\endcsname{43}
\expandafter\def\csname GPfolen-49\endcsname{44}
\expandafter\def\csname GPfolen-49b\endcsname{44}
\expandafter\def\csname GPfolen-49c\endcsname{44}
\expandafter\def\csname GPfolen-50\endcsname{45}
\expandafter\def\csname GPfolen-51\endcsname{46}
\expandafter\def\csname GPfolen-52\endcsname{47}
\expandafter\def\csname GPfolen-53\endcsname{48}
\expandafter\def\csname GPfolen-53b\endcsname{48}
\expandafter\def\csname GPfolen-54\endcsname{49}
\expandafter\def\csname GPfolen-54b\endcsname{49}
\expandafter\def\csname GPfolen-55\endcsname{50}
\expandafter\def\csname GPfolen-56\endcsname{51}
\expandafter\def\csname GPfolen-57\endcsname{52}
\expandafter\def\csname GPfolen-57b\endcsname{52}
\expandafter\def\csname GPfolen-58\endcsname{53}
\expandafter\def\csname GPfolen-58b\endcsname{53}
\expandafter\def\csname GPfolen-58c\endcsname{53}
\expandafter\def\csname GPfolen-59\endcsname{54}
\expandafter\def\csname GPfolen-60\endcsname{55}
\expandafter\def\csname GPfolen-61\endcsname{56}
\expandafter\def\csname GPfolen-62\endcsname{57}
\expandafter\def\csname GPfolen-63\endcsname{58}
\expandafter\def\csname GPfolen-64\endcsname{59}
\expandafter\def\csname GPfolen-65\endcsname{60}
\expandafter\def\csname GPfolen-66a\endcsname{61}
\expandafter\def\csname GPfolen-66b\endcsname{61}
\expandafter\def\csname GPfolen-67a\endcsname{62}
\expandafter\def\csname GPfolen-67b\endcsname{62}
\expandafter\def\csname GPfolen-67c\endcsname{62}
\expandafter\def\csname GPfolen-68a\endcsname{63}
\expandafter\def\csname GPfolen-68b\endcsname{63}
\expandafter\def\csname GPfolen-69a\endcsname{64}
\expandafter\def\csname GPfolen-69b\endcsname{64}
\expandafter\def\csname GPfolen-70\endcsname{65}
\expandafter\def\csname GPfolen-71a\endcsname{66}
\expandafter\def\csname GPfolen-71b\endcsname{66}
\expandafter\def\csname GPfolen-72a\endcsname{67}
\expandafter\def\csname GPfolen-72b\endcsname{67}
\expandafter\def\csname GPfolen-73a\endcsname{68}
\expandafter\def\csname GPfolen-73b\endcsname{68}
\expandafter\def\csname GPfolen-73c\endcsname{68}
\expandafter\def\csname GPfolen-74\endcsname{69}
\expandafter\def\csname GPfolen-75\endcsname{70}
\expandafter\def\csname GPfolen-76\endcsname{71}
\expandafter\def\csname GPfolen-77a\endcsname{72}
\expandafter\def\csname GPfolen-77b\endcsname{72}
\expandafter\def\csname GPfolen-78a\endcsname{73}
\expandafter\def\csname GPfolen-78b\endcsname{73}
\expandafter\def\csname GPfolen-79\endcsname{74}
\expandafter\def\csname GPfolen-80\endcsname{75}
\expandafter\def\csname GPfolen-81\endcsname{76}
\expandafter\def\csname GPfolen-82a\endcsname{77}
\expandafter\def\csname GPfolen-82b\endcsname{77}
\expandafter\def\csname GPfolen-83a\endcsname{78}
\expandafter\def\csname GPfolen-83b\endcsname{78}
\expandafter\def\csname GPfolen-84a\endcsname{79}
\expandafter\def\csname GPfolen-84b\endcsname{79}
\expandafter\def\csname GPfolen-85\endcsname{80}
\expandafter\def\csname GPfolen-86\endcsname{81}
\expandafter\def\csname GPfolen-87\endcsname{82}
\expandafter\def\csname GPfolen-88a\endcsname{83}
\expandafter\def\csname GPfolen-88b\endcsname{83}
\expandafter\def\csname GPfolen-89\endcsname{84}
\expandafter\def\csname GPfolen-90a\endcsname{85}
\expandafter\def\csname GPfolen-90b\endcsname{85}
\expandafter\def\csname GPfolen-91\endcsname{86}
\expandafter\def\csname GPfolen-92a\endcsname{87}
\expandafter\def\csname GPfolen-92b\endcsname{87}
\expandafter\def\csname GPfolen-93\endcsname{88}
\expandafter\def\csname GPfolen-94\endcsname{89}
\expandafter\def\csname GPfolen-95\endcsname{90}
\expandafter\def\csname GPfolen-96\endcsname{91}
\expandafter\def\csname GPfolen-97a\endcsname{92}
\expandafter\def\csname GPfolen-97b\endcsname{92}
\expandafter\def\csname GPfolen-98a\endcsname{93}
\expandafter\def\csname GPfolen-98b\endcsname{93}
\expandafter\def\csname GPfolen-99a\endcsname{94}
\expandafter\def\csname GPfolen-99b\endcsname{94}
\expandafter\def\csname GPfolen-100\endcsname{95}
\expandafter\def\csname GPfolen-101\endcsname{96}
\expandafter\def\csname GPfolen-102a\endcsname{97}
\expandafter\def\csname GPfolen-102b\endcsname{97}
\expandafter\def\csname GPfolen-103\endcsname{98}
\expandafter\def\csname GPfolen-104\endcsname{99}
\expandafter\def\csname GPfolen-105a\endcsname{100}
\expandafter\def\csname GPfolen-105b\endcsname{100}
\expandafter\def\csname GPfolen-106a\endcsname{101}
\expandafter\def\csname GPfolen-106b\endcsname{101}
\expandafter\def\csname GPfolen-107a\endcsname{102}
\expandafter\def\csname GPfolen-107b\endcsname{102}
\expandafter\def\csname GPfolen-108\endcsname{103}
\expandafter\def\csname GPfolen-109\endcsname{104}
\expandafter\def\csname GPfolen-110\endcsname{105}
\expandafter\def\csname GPfolen-111\endcsname{106}
\expandafter\def\csname GPfolen-112\endcsname{107}
\expandafter\def\csname GPfolen-113\endcsname{108}
\expandafter\def\csname GPfolen-114\endcsname{109}
\expandafter\def\csname GPfolen-114b\endcsname{109}
\expandafter\def\csname GPfolen-115\endcsname{110}
\expandafter\def\csname GPfolen-115b\endcsname{110}
\expandafter\def\csname GPfolen-116\endcsname{111}
\expandafter\def\csname GPfolen-116b\endcsname{111}
\expandafter\def\csname GPfolen-117\endcsname{112}
\expandafter\def\csname GPfolen-118\endcsname{113}
\expandafter\def\csname GPfolen-118b\endcsname{113}
\expandafter\def\csname GPfolen-119\endcsname{114}
\expandafter\def\csname GPfolen-119b\endcsname{114}
\expandafter\def\csname GPfolen-120\endcsname{115}
\expandafter\def\csname GPfolen-121\endcsname{116}
\expandafter\def\csname GPfolen-122\endcsname{117}
\expandafter\def\csname GPfolen-123\endcsname{118}
\expandafter\def\csname GPfolen-124\endcsname{119}
\expandafter\def\csname GPfolen-125\endcsname{120}
\expandafter\def\csname GPfolen-126\endcsname{121}
\expandafter\def\csname GPfolen-127\endcsname{122}
\expandafter\def\csname GPfolen-127b\endcsname{122}
\expandafter\def\csname GPfolen-128\endcsname{123}
\expandafter\def\csname GPfolen-129\endcsname{124}
\expandafter\def\csname GPfolen-130\endcsname{125}
\expandafter\def\csname GPfolen-131\endcsname{126}
\expandafter\def\csname GPfolen-132\endcsname{127}
\expandafter\def\csname GPfolen-133\endcsname{128}
\expandafter\def\csname GPfolen-136\endcsname{131}
\expandafter\def\csname GPfolen-137\endcsname{132}
\expandafter\def\csname GPfolen-140\endcsname{135}
\expandafter\def\csname GPfolen-141\endcsname{136}
\expandafter\def\csname GPfolen-142\endcsname{137}
\expandafter\def\csname GPfolen-143\endcsname{138}
\expandafter\def\csname GPfolen-148\endcsname{143}
\expandafter\def\csname GPfolen-149\endcsname{144}
\expandafter\def\csname GPfolen-150\endcsname{145}
\expandafter\def\csname GPfolen-151\endcsname{146}
\expandafter\def\csname GPfolen-152\endcsname{147}
\expandafter\def\csname GPfolen-153\endcsname{148}
\expandafter\def\csname GPfolen-154\endcsname{149}
\expandafter\def\csname GPfolen-155\endcsname{150}
\expandafter\def\csname GPfolen-156\endcsname{151}
\expandafter\def\csname GPfolen-157\endcsname{152}
\expandafter\def\csname GPfolen-158\endcsname{153}
\expandafter\def\csname GPfolen-159\endcsname{154}
\expandafter\def\csname GPfolen-160\endcsname{155}
\expandafter\def\csname GPfolen-161\endcsname{156}
\expandafter\def\csname GPfolen-162\endcsname{157}
\expandafter\def\csname GPfolen-163\endcsname{158}
\expandafter\def\csname GPfolen-164\endcsname{159}
\expandafter\def\csname GPfolen-165\endcsname{160}
\expandafter\def\csname GPfolen-166\endcsname{161}
\expandafter\def\csname GPfolen-167\endcsname{162}
\expandafter\def\csname GPfolen-168\endcsname{163}
\expandafter\def\csname GPfolen-169\endcsname{164}
\expandafter\def\csname GPfolen-170\endcsname{165}
\expandafter\def\csname GPfolen-171\endcsname{166}
\expandafter\def\csname GPfolen-172\endcsname{167}
\expandafter\def\csname GPfolen-173\endcsname{168}
\expandafter\def\csname GPfolen-174\endcsname{169}
\expandafter\def\csname GPfolen-175\endcsname{170}
\expandafter\def\csname GPfolen-176\endcsname{171}
\expandafter\def\csname GPfolen-177\endcsname{172}
\expandafter\def\csname GPfolen-178\endcsname{173}
\expandafter\def\csname GPfolen-179\endcsname{174}
\expandafter\def\csname GPfolen-180\endcsname{175}
\expandafter\def\csname GPfolen-181\endcsname{176}
\expandafter\def\csname GPfolen-182\endcsname{177}
\expandafter\def\csname GPfolen-183\endcsname{178}
\expandafter\def\csname GPfolen-184\endcsname{179}
\expandafter\def\csname GPfolen-185\endcsname{180}
\expandafter\def\csname GPfolen-186\endcsname{181}
\expandafter\def\csname GPfolen-187\endcsname{182}
\expandafter\def\csname GPfolen-188\endcsname{183}
\expandafter\def\csname GPfolen-189\endcsname{184}
\expandafter\def\csname GPfolen-190\endcsname{185}
\expandafter\def\csname GPfolen-191\endcsname{186}
\expandafter\def\csname GPfolen-192\endcsname{187}
\expandafter\def\csname GPfolen-193\endcsname{188}
\expandafter\def\csname GPfolen-194\endcsname{189}
\expandafter\def\csname GPfolen-195\endcsname{190}
\expandafter\def\csname GPfolen-196\endcsname{191}
\expandafter\def\csname GPfolen-197\endcsname{192}
\expandafter\def\csname GPfolen-198\endcsname{193}
\expandafter\def\csname GPfolen-199\endcsname{194}
\expandafter\def\csname GPfolen-202\endcsname{197}
\expandafter\def\csname GPfolen-204\endcsname{199}
\expandafter\def\csname GPfolen-205\endcsname{200}
\expandafter\def\csname GPfolen-206\endcsname{201}
\expandafter\def\csname GPfolen-207\endcsname{202}
\expandafter\def\csname GPfolen-208\endcsname{203}
\expandafter\def\csname GPfolen-209\endcsname{204}
\expandafter\def\csname GPfolen-210\endcsname{205}
\expandafter\def\csname GPfolen-211\endcsname{206}
\expandafter\def\csname GPfolen-212\endcsname{207}
\expandafter\def\csname GPfolen-213\endcsname{208}
\expandafter\def\csname GPfolen-214\endcsname{209}
\expandafter\def\csname GPfolen-215\endcsname{210}
\expandafter\def\csname GPfolen-216\endcsname{211}
\expandafter\def\csname GPfolen-217\endcsname{212}
\expandafter\def\csname GPfolen-218\endcsname{213}
\expandafter\def\csname GPfolen-219\endcsname{214}
\expandafter\def\csname GPfolen-220\endcsname{215}
\expandafter\def\csname GPfolen-221\endcsname{216}
\expandafter\def\csname GPfolen-222\endcsname{217}
\expandafter\def\csname GPfolen-223\endcsname{218}
\expandafter\def\csname GPfolen-224\endcsname{219}
\expandafter\def\csname GPfolen-226\endcsname{221}
\expandafter\def\csname GPfolen-227\endcsname{222}
\expandafter\def\csname GPfolen-228\endcsname{223}
\expandafter\def\csname GPfolen-229\endcsname{224}
\expandafter\def\csname GPfolen-230\endcsname{225}
\expandafter\def\csname GPfolen-231\endcsname{226}
\expandafter\def\csname GPfolen-232\endcsname{227}
\expandafter\def\csname GPfolen-233\endcsname{228}
\expandafter\def\csname GPfolen-234\endcsname{229}
\expandafter\def\csname GPfolen-235\endcsname{230}
\expandafter\def\csname GPfolen-236\endcsname{231}
\expandafter\def\csname GPfolen-237\endcsname{232}
\expandafter\def\csname GPfolen-238\endcsname{233}
\expandafter\def\csname GPfolen-239\endcsname{234}
\expandafter\def\csname GPfolen-240\endcsname{235}
\expandafter\def\csname GPfolen-241\endcsname{236}
\expandafter\def\csname GPfolen-242\endcsname{237}
\expandafter\def\csname GPfolen-243\endcsname{238}
\expandafter\def\csname GPfolen-244\endcsname{239}
\expandafter\def\csname GPfolen-245\endcsname{240}
\expandafter\def\csname GPfolen-246\endcsname{241}
\expandafter\def\csname GPfolen-247\endcsname{242}
\expandafter\def\csname GPfolen-248\endcsname{243}
\expandafter\def\csname GPfolen-249\endcsname{244}
\expandafter\def\csname GPfolen-250\endcsname{245}
\expandafter\def\csname GPfolen-251\endcsname{246}
\expandafter\def\csname GPfolen-252\endcsname{247}
\expandafter\def\csname GPfolen-253\endcsname{248}
\expandafter\def\csname GPfolen-254\endcsname{249}
\expandafter\def\csname GPfolen-255\endcsname{250}
\expandafter\def\csname GPfolen-256\endcsname{251}
\expandafter\def\csname GPfolen-257\endcsname{252}
\expandafter\def\csname GPfolen-258\endcsname{253}
\expandafter\def\csname GPfolen-259\endcsname{254}
\expandafter\def\csname GPfolen-260\endcsname{255}
\expandafter\def\csname GPfolen-261\endcsname{256}
\expandafter\def\csname GPfolen-262\endcsname{257}
\expandafter\def\csname GPfolen-264\endcsname{259}
\expandafter\def\csname GPfolen-266\endcsname{261}
\expandafter\def\csname GPfolen-267\endcsname{262}
\expandafter\def\csname GPfolen-268\endcsname{263}
\expandafter\def\csname GPfolen-269\endcsname{264}
\expandafter\def\csname GPfolen-270\endcsname{265}
\expandafter\def\csname GPfolen-271\endcsname{266}
\expandafter\def\csname GPfolen-272\endcsname{267}
\expandafter\def\csname GPfolen-273\endcsname{268}
\expandafter\def\csname GPfolen-274\endcsname{269}
\expandafter\def\csname GPfolen-275\endcsname{270}
\expandafter\def\csname GPfolen-276\endcsname{271}
\expandafter\def\csname GPfolen-277\endcsname{272}
\expandafter\def\csname GPfolen-278\endcsname{273}
\expandafter\def\csname GPfolen-279\endcsname{274}
\expandafter\def\csname GPfolen-280\endcsname{275}
\expandafter\def\csname GPfolen-281\endcsname{276}
\expandafter\def\csname GPfolen-282\endcsname{277}
\expandafter\def\csname GPfolen-283\endcsname{278}
\expandafter\def\csname GPfolen-284\endcsname{279}
\expandafter\def\csname GPfolen-285\endcsname{280}
\expandafter\def\csname GPfolen-286\endcsname{281}
\expandafter\def\csname GPfolen-287\endcsname{282}
\expandafter\def\csname GPfolen-288\endcsname{283}
\expandafter\def\csname GPfolen-289\endcsname{284}
\expandafter\def\csname GPfolen-290\endcsname{285}
\expandafter\def\csname GPfolen-291\endcsname{286}
\expandafter\def\csname GPfolen-292\endcsname{287}
\expandafter\def\csname GPfolen-293\endcsname{288}
\expandafter\def\csname GPfolen-294\endcsname{289}
\expandafter\def\csname GPfolen-295\endcsname{290}
\expandafter\def\csname GPfolen-296\endcsname{291}
\expandafter\def\csname GPfolen-297\endcsname{292}
\expandafter\def\csname GPfolen-298\endcsname{293}
\expandafter\def\csname GPfolen-299\endcsname{294}
\expandafter\def\csname GPfolen-300\endcsname{295}
\expandafter\def\csname GPfolen-301\endcsname{296}
\expandafter\def\csname GPfolen-302\endcsname{297}
\expandafter\def\csname GPfolen-303\endcsname{298}
\expandafter\def\csname GPfolen-304\endcsname{299}
\expandafter\def\csname GPfolen-305\endcsname{300}
\expandafter\def\csname GPfolen-306\endcsname{301}
\expandafter\def\csname GPfolen-307\endcsname{302}
\expandafter\def\csname GPfolen-308\endcsname{303}
\expandafter\def\csname GPfolen-309\endcsname{304}
\expandafter\def\csname GPfolen-310\endcsname{305}
\expandafter\def\csname GPfolen-311\endcsname{306}
\expandafter\def\csname GPfolen-312\endcsname{307}
\expandafter\def\csname GPfolen-313\endcsname{308}
\expandafter\def\csname GPfolen-314\endcsname{309}
\expandafter\def\csname GPfolen-315\endcsname{310}
\expandafter\def\csname GPfolen-316\endcsname{311}
\expandafter\def\csname GPfolen-317\endcsname{312}
\expandafter\def\csname GPfolen-318\endcsname{313}
\expandafter\def\csname GPfolen-319\endcsname{314}
\expandafter\def\csname GPfolen-320\endcsname{315}
\expandafter\def\csname GPfolen-321\endcsname{316}
\expandafter\def\csname GPfolen-322\endcsname{317}
\expandafter\def\csname GPfolen-323\endcsname{318}
\expandafter\def\csname GPfolen-324\endcsname{319}
\expandafter\def\csname GPfolen-325\endcsname{320}
\expandafter\def\csname GPfolen-326\endcsname{321}
\expandafter\def\csname GPfolen-327\endcsname{322}
\expandafter\def\csname GPfolen-328\endcsname{323}
\expandafter\def\csname GPfolen-329\endcsname{324}
\expandafter\def\csname GPfolen-330\endcsname{325}
\expandafter\def\csname GPfolen-331\endcsname{326}
\expandafter\def\csname GPfolen-332\endcsname{327}
\expandafter\def\csname GPfolen-333\endcsname{328}
\expandafter\def\csname GPfolen-334\endcsname{329}
\expandafter\def\csname GPfolen-335\endcsname{330}
\expandafter\def\csname GPfolen-336\endcsname{331}
\expandafter\def\csname GPfolen-337\endcsname{332}
\expandafter\def\csname GPfolen-338\endcsname{333}
\expandafter\def\csname GPfolen-339\endcsname{334}
\expandafter\def\csname GPfolen-340\endcsname{335}
\expandafter\def\csname GPfolen-341\endcsname{336}
\expandafter\def\csname GPfolen-342\endcsname{337}
\expandafter\def\csname GPfolen-343\endcsname{338}
\expandafter\def\csname GPfolen-344\endcsname{339}
\expandafter\def\csname GPfolen-345\endcsname{340}
\expandafter\def\csname GPfolen-346\endcsname{341}
\expandafter\def\csname GPfolen-347\endcsname{342}
\expandafter\def\csname GPfolen-348\endcsname{343}
\expandafter\def\csname GPfolen-349\endcsname{344}
\expandafter\def\csname GPfolen-350\endcsname{345}
\expandafter\def\csname GPfolen-351\endcsname{346}
\expandafter\def\csname GPfolen-352\endcsname{347}
\expandafter\def\csname GPfolen-353\endcsname{348}
\expandafter\def\csname GPfolen-354\endcsname{349}
\expandafter\def\csname GPfolen-355\endcsname{350}
\expandafter\def\csname GPfolen-356\endcsname{351}
\expandafter\def\csname GPfolen-357\endcsname{352}
\expandafter\def\csname GPfolen-358\endcsname{353}
\expandafter\def\csname GPfolen-359\endcsname{354}
\expandafter\def\csname GPfolen-360\endcsname{355}
\expandafter\def\csname GPfolen-361\endcsname{356}
\expandafter\def\csname GPfolen-362\endcsname{357}
\expandafter\def\csname GPfolen-363\endcsname{358}
\expandafter\def\csname GPfolen-364\endcsname{359}
\expandafter\def\csname GPfolen-365\endcsname{360}
\expandafter\def\csname GPfolen-366\endcsname{361}
\expandafter\def\csname GPfolen-367\endcsname{362}
\expandafter\def\csname GPfolen-368\endcsname{363}
\expandafter\def\csname GPfolen-369\endcsname{364}
\expandafter\def\csname GPfolen-370\endcsname{365}
\expandafter\def\csname GPfolen-371\endcsname{366}
\expandafter\def\csname GPfolen-372\endcsname{367}
\expandafter\def\csname GPfolen-373\endcsname{368}
\expandafter\def\csname GPfolen-374\endcsname{369}
\expandafter\def\csname GPfolen-375\endcsname{370}
\expandafter\def\csname GPfolen-376\endcsname{371}
\expandafter\def\csname GPfolen-377\endcsname{372}
\expandafter\def\csname GPfolen-378\endcsname{373}
\expandafter\def\csname GPfolen-379\endcsname{374}
\expandafter\def\csname GPfolen-380\endcsname{375}
\expandafter\def\csname GPfolen-381\endcsname{376}
\expandafter\def\csname GPfolen-382\endcsname{377}
\expandafter\def\csname GPfolen-383\endcsname{378}
\expandafter\def\csname GPfolen-384\endcsname{379}
\expandafter\def\csname GPfolen-385\endcsname{380}
\expandafter\def\csname GPfolen-386\endcsname{381}
\expandafter\def\csname GPfolen-387\endcsname{382}
\expandafter\def\csname GPfolen-388\endcsname{383}
\expandafter\def\csname GPfolen-389\endcsname{384}
\expandafter\def\csname GPfolen-390\endcsname{385}
\expandafter\def\csname GPfolen-391\endcsname{386}
\expandafter\def\csname GPfolen-392\endcsname{387}
\expandafter\def\csname GPfolen-393\endcsname{388}
\expandafter\def\csname GPfolen-394\endcsname{389}
\expandafter\def\csname GPfolen-395\endcsname{390}
\expandafter\def\csname GPfolen-396\endcsname{391}
\expandafter\def\csname GPfolen-397\endcsname{392}
\expandafter\def\csname GPfolen-398\endcsname{393}
\expandafter\def\csname GPfolen-399\endcsname{394}
\expandafter\def\csname GPfolen-400\endcsname{395}
\expandafter\def\csname GPfolen-401\endcsname{396}
\expandafter\def\csname GPfolen-402\endcsname{397}
\expandafter\def\csname GPfolen-403\endcsname{398}
\expandafter\def\csname GPfolen-404\endcsname{399}
\expandafter\def\csname GPfolen-405\endcsname{400}
\expandafter\def\csname GPfolen-406\endcsname{401}
\expandafter\def\csname GPfolen-512\endcsname{507}
\expandafter\def\csname GPfolen-513\endcsname{508}
\expandafter\def\csname GPfolen-514\endcsname{509}
\expandafter\def\csname GPfolen-515\endcsname{510}
\expandafter\def\csname GPfolen-516\endcsname{511}
\expandafter\def\csname GPfolen-517\endcsname{512}
\expandafter\def\csname GPfolen-518\endcsname{513}
\expandafter\def\csname GPfolen-519\endcsname{514}
\expandafter\def\csname GPfolen-520\endcsname{515}
\expandafter\def\csname GPfolen-521\endcsname{516}
\expandafter\def\csname GPfolen-522\endcsname{517}
\expandafter\def\csname GPfolen-523\endcsname{518}
\expandafter\def\csname GPfolen-524\endcsname{s524}
\expandafter\def\csname GPrefen-native-2\endcsname{\zlabel{en-native-2}}
\expandafter\def\csname GPreforig-native-2\endcsname{\zlabel{orig-native-2}}

\makeatletter
\newenvironment{GPsheet}{%
 \clearpage\paperwidth=10.4in\paperheight=7.4in
 \pdfpagewidth=\paperwidth\pdfpageheight=\paperheight
 \textwidth=\dimexpr\paperwidth-1.5in\relax
 \textheight=\dimexpr\paperheight-1.5in\relax
 \columnwidth=\textwidth\linewidth=\textwidth\hsize=\textwidth
 \global\@colht=\textheight\global\@colroom=\textheight\global\vsize=\textheight
 \def\@pdfview{Fit}}{\clearpage\aftergroup\GPrestore}
\def\GPrestore{\global\@colht=\textheight\global\@colroom=\textheight\global\vsize=\textheight}
\makeatother

\expandafter\def\csname GPmis-8\endcsname{}
\expandafter\def\csname GPmis-15\endcsname{}
\expandafter\def\csname GPmis-18\endcsname{}
\expandafter\def\csname GPmis-29\endcsname{}
\expandafter\def\csname GPmis-54b\endcsname{}
\expandafter\def\csname GPmis-56\endcsname{}
\expandafter\def\csname GPmis-57b\endcsname{}
\expandafter\def\csname GPmis-68a\endcsname{}
\expandafter\def\csname GPmis-72a\endcsname{}
\expandafter\def\csname GPmis-76\endcsname{}
\expandafter\def\csname GPmis-77a\endcsname{}
\expandafter\def\csname GPmis-80\endcsname{}
\expandafter\def\csname GPmis-81\endcsname{}
\expandafter\def\csname GPmis-83b\endcsname{}
\expandafter\def\csname GPmis-94\endcsname{}
\expandafter\def\csname GPmis-141\endcsname{}
\expandafter\def\csname GPmis-142\endcsname{}
\expandafter\def\csname GPmis-143\endcsname{}
\expandafter\def\csname GPmis-150\endcsname{}
\expandafter\def\csname GPmis-159\endcsname{}
\expandafter\def\csname GPmis-163\endcsname{}
\expandafter\def\csname GPmis-170\endcsname{}
\expandafter\def\csname GPmis-174\endcsname{}
\expandafter\def\csname GPmis-190\endcsname{}
\expandafter\def\csname GPmis-192\endcsname{}
\expandafter\def\csname GPmis-193\endcsname{}
\expandafter\def\csname GPmis-195\endcsname{}
\expandafter\def\csname GPmis-196\endcsname{}
\expandafter\def\csname GPmis-197\endcsname{}
\expandafter\def\csname GPmis-198\endcsname{}
\expandafter\def\csname GPmis-199\endcsname{}
\expandafter\def\csname GPmis-235\endcsname{}
\expandafter\def\csname GPmis-239\endcsname{}
\expandafter\def\csname GPmis-241\endcsname{}
\expandafter\def\csname GPmis-243\endcsname{}
\expandafter\def\csname GPmis-244\endcsname{}
\expandafter\def\csname GPmis-249\endcsname{}
\expandafter\def\csname GPmis-253\endcsname{}
\expandafter\def\csname GPmis-261\endcsname{}
\expandafter\def\csname GPmis-273\endcsname{}
\expandafter\def\csname GPmis-280\endcsname{}
\expandafter\def\csname GPmis-290\endcsname{}
\expandafter\def\csname GPmis-294\endcsname{}
\expandafter\def\csname GPmis-309\endcsname{}
\expandafter\def\csname GPmis-355\endcsname{}
\expandafter\def\csname GPmis-358\endcsname{}
\expandafter\def\csname GPmis-368\endcsname{}
\expandafter\def\csname GPmis-369\endcsname{}
\expandafter\def\csname GPmis-372\endcsname{}
\expandafter\def\csname GPmis-376\endcsname{}
\expandafter\def\csname GPmis-381\endcsname{}
\expandafter\def\csname GPmis-383\endcsname{}
\expandafter\def\csname GPmis-390\endcsname{}
\expandafter\def\csname GPmis-391\endcsname{}
\expandafter\def\csname GPmis-392\endcsname{}
\expandafter\def\csname GPmis-396\endcsname{}
\expandafter\def\csname GPmis-397\endcsname{}
\expandafter\def\csname GPmis-398\endcsname{}
\expandafter\def\csname GPmis-406\endcsname{}
\begin{document}\frenchspacing
\frontmatter\pagenumbering{arabic}
\pdfbookmark[-1]{Title page}{deposit-title}
% Title page, contents and account of the edition.
\begin{titlepage}
\centering
\vspace*{1cm}
{\Large Carl Friedrich Gauss\par}
\vspace{1.2em}
{\Huge Collected Works\par}
\vspace{0.4em}
{\large\itshape Werke\par}
\vspace{1.4em}
{\LARGE Volume XI, Part 1\par}
\vspace{0.6em}
{\large G\"ottingen, 1927\par}
\vspace{2em}
{\large Supplements to physics, chronology and astronomy: mechanics, measures\\ and weights; magnetism and galvanism; dioptrics; chronology; orbit\\ determination, observations and instruments\par}
\vfill
{\small\scshape Read the text\par}\medskip
{\Large\hyperlink{part-orig}{\strut AI-transcribed original}\par}
\medskip
{\Large\hyperlink{part-en}{\strut AI-translated English text}\par}
\bigskip
\hyperlink{paired-list}{Contents}\qquad\hyperlink{deposit-about}{About the edition}\qquad\hyperlink{misprints}{Misprints}\qquad\hyperlink{editorial-end}{Glossary}
\vfill
{\small A selection excluding the portrait, Schaefer's editorial matter and Birck's section on the solar system.\par}\bigskip
{\small\bfseries Generated under the coordination of Floris Alderliefste\par}
\end{titlepage}
\setcounter{page}{2}
\chapter*{Contents}
\pdfbookmark[-1]{Contents}{deposit-contents}
\hypertarget{paired-list}{}\zlabel{paired-list}
\noindent Choose a column to open a passage. The numbers in this guide and at the foot of each page count PDF pages from the title page.\par
\medskip\noindent The margin gives the printed page number. A number prefixed by \emph{s} identifies a scan leaf. The letter below it leads to the same passage in the other text (\textbf{O} original, \textbf{E} English). An \textbf{M} leads to the misprints of the page.\par
\begingroup\small\setlength{\tabcolsep}{0pt}\renewcommand{\arraystretch}{1.32}
\begin{longtable}{@{}>{\raggedright\arraybackslash}p{.70\linewidth}>{\raggedleft\arraybackslash}p{.15\linewidth}>{\raggedleft\arraybackslash}p{.15\linewidth}@{}}
\textbf{Passage} & \textbf{Original} & \textbf{English}\\[2pt]\hline\endhead
Title pages & \GPgoto{part-orig} & \GPgoto{part-en}\\
Physics & \GPgoto{orig-div-6-0} & \GPgoto{en-div-6-0}\\
Mechanics, measure and measurement & \GPgoto{orig-div-8-0} & \GPgoto{en-div-8-0}\\
Magnetism and galvanism & \GPgoto{orig-div-60-0} & \GPgoto{en-div-60-0}\\
Dioptrics & \GPgoto{orig-div-122-0} & \GPgoto{en-div-122-0}\\
Miscellany on physics & \GPgoto{orig-div-176-0} & \GPgoto{en-div-176-0}\\
Chronology & \GPgoto{orig-div-202-0} & \GPgoto{en-div-202-0}\\
Theoretical astronomy & \GPgoto{orig-div-224-0} & \GPgoto{en-div-224-0}\\
Practical and spherical astronomy & \GPgoto{orig-div-264-0} & \GPgoto{en-div-264-0}\\
Motion of the solar system (omitted) & \GPgoto{orig-div-410-0} & \GPgoto{en-div-410-0}\\
Corrections and additions & \GPgoto{orig-div-512-0} & \GPgoto{en-div-512-0}\\
Remarks on this volume & \GPgoto{orig-div-514-0} & \GPgoto{en-div-514-0}\\
Historical contents & \GPgoto{orig-div-515-0} & \GPgoto{en-div-515-0}\\
Edition notices & \GPgoto{orig-notice} & \GPgoto{en-translation-notice}\\
\end{longtable}\endgroup
\medskip
\DepositEntry{0}{Misprints and slips of the print}{misprints}
\chapter*{About this edition}\gdef\GPedition{About the edition}
\pdfbookmark[-1]{About this edition}{deposit-about}\hypertarget{deposit-about}{}\zlabel{deposit-about}
\markboth{About this edition}{About this edition}

\section*{This volume}
The first part of Volume~XI of Gauss's collected works (\emph{Carl Friedrich Gauss Werke, Elften Bandes erste Abteilung}, Gesellschaft der Wissenschaften zu G\"ottingen, in Kommission bei Julius Springer in Berlin, 1927), headed \emph{Nachtr\"age zur Physik, Chronologie und Astronomie} in its contents, holds supplements to Gauss's work in physics, chronology and astronomy: the official reports on the Hannover standard foot and pound and the letters on mechanics, measures and weights and the proof of the earth's rotation; the report on a building for magnetic observations, the notes on the calculation of magnetic forces and the magnetic correspondence; the notes and letters on dioptrics; miscellaneous pieces on physics, among them the letters to Wilhelm Weber and the reduction of the interactions of galvanic currents and magnetism to absolute measures; the papers and notes on chronology, among them the rule for the date of Easter; orbit determination, the observations of the Brunswick years and in G\"ottingen, the circular micrometer, the heliometer, the instruments of the G\"ottingen observatory, the diameter of the sun, the Reichenbach meridian circle and pieces on spherical and practical astronomy. The volume ends with corrections and a table of contents. The same selection appears in both texts.
\begin{itemize}
\item Part I, the original text, German and Latin, transcribed from the scan;
\item Part II, an English translation.
\end{itemize}
The \hyperlink{paired-list}{contents} link corresponding sections across the texts. Printed references retain the pagination of the historical edition.

\section*{Source}
The text follows the copy of the 1927 volume at the G\"ottinger Digitalisierungszentrum, PPN236020595 (\url{https://gdz.sub.uni-goettingen.de/id/PPN236020595}), scan leaves 2--4, 6, 8--133, 136--137, 140--143, 148--199, 202, 204--224, 226--262, 264, 266--406 and 512--524 (leaves 407--409 are blank). The \href{https://lbezone.hkust.edu.hk/obj/4/o/b761099/v11,1/pg00011.jpg}{\mbox{second copy}} at the Hong Kong University of Science and Technology Library was consulted where the principal scan is cut off or unclear. The readings on pp.~343 and 515 use leaves 351 and 523 of that copy.

\section*{Who made it}
The transcription, the translation, the corrections and the typesetting are AI-produced:
\begin{itemize}\setlength{\itemsep}{1.2pt}\setlength{\parsep}{0pt}
\item the original-language transcription up to scan leaf 342, its editable drawings and its typesetting: OpenAI GPT-6 Astra at reasoning effort max, as the repository's credits for the original-language editions give it (October--November 2026); the edition's own notice says that text, formulas and figures were transcribed into editable LaTeX and typeset by an AI;
\item leaf 4 (the general title, here without its portrait) and leaves 343--406 and 512--524, added on 9~December 2026: transcribed on 8~December 2026 by Claude Opus~5.5 (Anthropic) at effort high over the Message Batches API, one request per scan leaf; assembled, typeset and checked against the scan on single leaves on 9~December 2026 by Claude Opus~5.5 at effort max;
\item the English translation: OpenAI GPT-6.2 Sol at reasoning effort max, over the OpenAI Batch API on 24~December 2026. It takes the place of a first translation by OpenAI GPT-6.2 Sol and GPT-6.1 Sol at reasoning effort max (8~December 2026) and Claude Opus~5.5 (Anthropic) at efforts high and xhigh (15~December 2026), which remains in the headings, the contents, the tables and the words inside displayed formulas. Some passages of two letters of 1842 on artillery trials (pp.~49--52), which were missing there, were translated by Claude Opus~5.6 (Anthropic) at effort max;
\item the preparation of this English, its corrections and the decisions about them: Claude Opus~5.6 (Anthropic) at effort max; its comparison with the original, sentence by sentence: Claude Opus~5.6 at effort high (24~December 2026);
\item this one-document form for Hexagon, which accepts pdfLaTeX sources only: Claude Opus~5.5 (Anthropic) at effort max, 15~December 2026. The separate books of the repository are set with XeLaTeX. Corrections to the transcription, the first translation, the tables, the notation and the figures by OpenAI GPT-6.3 Astra (reasoning effort max and ultra). The astronomical signs, which the editions take from a system font, are set from the wasy fonts of the TeX distribution, and the curled beta from a separate drawing with its Unicode value; the pound sign (\,{\small\GaussLbBar}\,) is made of the letters l and b with a bar, as no font of the TeX distribution has it; each copies as its Unicode character.
\item Anthropic Claude Opus~5.5 (high effort) surveyed mathematical type sizes. Google Gemini~4 Neon (extra high effort) checked the layout of tables and formulas. OpenAI GPT-6.3 Astra (max and ultra) edited the layout.
\end{itemize}
\nolinkurl{TRANSLATED_BY.tsv} in the repository names, for the first translation, the model and its setting for every part file.

\section*{How the editions were made}
\emph{Transcription.} The prose, formulas, tables and historical notes are set in editable LaTeX. The drawings use TikZ. The title portrait is omitted. Original spellings, punctuation and mathematical irregularities are kept, and the readings that stay doubtful are described in the edition's notice or marked in the source.

\emph{The new English.} On 24~December 2026 the running text and its notes, 71,027 words of German, Latin and French, were translated anew from the original, so that you can hear the people who speak: Gauss in official reports, in letters and in notes for himself, the people he wrote to, and the editors. The translator was asked to imagine each of them speaking today: the voice stays theirs, a reader of today understands every sentence at once, the English is exactly as formal as they meant to sound, their images stay, and nothing is added. A program carried the displayed formulas over from the original and compared the formulas inside the sentences. Then all of it was read beside the original. To test that reading, changes of meaning had been planted in the copies that were read; it found 32 of the 35.

\emph{Translation.} The English text follows the divisions of Part~I, including the tables, diagrams, notes and page references.

\section*{Comparison with the print}
On 24~December 2026 a program read every page of the scan, and the words it read were compared with the transcription. Claude Opus~5.6 (Anthropic), at effort high and at effort max, looked at the scan wherever they differed by more than the letters that such programs commonly confuse. 133 words and signs were corrected, mostly older spellings, endings and misprints that the transcription had smoothed over. The readers of the new English and the translator had also marked places in formulas, numbers and words that looked suspicious to them; 188 such places were compared with the scan, and 24 were wrong in the transcription and are corrected. Misprints of the printed edition stay as they are printed. The English has what is meant where a word is misprinted and in a few plain cases of dates and numbers, and for the rest keeps the print. The \hyperlink{misprints}{list of misprints and slips} at the end has all the places that were found, with the right reading. Worn commas, specks and lost dots over letters are not copied. Formulas that nobody had marked were not compared again.

The original-language edition of 9~December 2026 records the readings in its source notes. Of the leaves added to that edition in December, six were checked line by line and twelve more were inspected as whole pages. The English was read whole beside the transcription. Readings still in doubt are marked in the editable text.

\section*{Human work used}
The volume's editors and the authors of its remarks keep their attributions: Clemens Schaefer, who credits M.~von Rohr and H.~Boegehold, for physics; Alfred Loewy for chronology; M.~Brendel for astronomy; O.~Birck for the motion of the solar system; and L.~Schlesinger. So do the correspondents whose letters the volume prints, among them Gerling, Olbers, Bessel, Schumacher, Encke, M\"obius, Alexander von Humboldt and Wilhelm Weber. Our translation is not attributed to them.

\section*{Rights}
We dedicate all rights we hold in our AI-produced transcription, translation, corrections and typesetting under CC0~1.0 (\url{https://creativecommons.org/publicdomain/zero/1.0/}).

The section on the motion of the solar system edited by O.~Birck (printed pp.~405--506, scan leaves 410--511) is omitted in both texts. The omission includes the letters, drawings and tables as arranged there and the detailed contents entries on pp.~517--518. The corrections and cross-references in the historical volume retain their original page numbers.\par\medskip
The following further omissions apply to the transcription and the translation. The printed page numbers refer to the 1927 volume. Each group of omitted remarks carries a short notice. The repository named below contains the full editions.
\begin{itemize}
\item Schaefer's remark on the two official reports on the Hannover standard foot and pound (page 15);
\item Schaefer's closing remark on the letters on the proof of the earth's rotation, after Gauss's letter to Alexander von Humboldt (page 45);
\item Schaefer's remarks on the notes on the calculation of magnetic forces [2.], [3.], [5.], [6.] and [7.], [8.], [9.], [11.] and [12.] (pages 61--71);
\item the explanations of the dioptrical notes [I.] to [III.], by Schaefer with contributions from M.~von Rohr and H.~Boegehold (pages 128--130);
\item Schaefer's explanations of [IV.], \emph{Aufgabe aus der Dioptrik} (pages 132--134);
\item Schaefer's explanations of [V.], \emph{Achromatische Doppelobjective, ohne R\"ucksicht auf Dicke und Abstand}, based on a written communication from Boegehold (pages 138--142);
\item Schaefer's explanations of [VI.], \emph{Reflexion von der hintern Fl\"ache einer Linse} (page 144);
\item Schaefer's remark on the reduction of the interactions of galvanic currents and magnetism to absolute measures (page 195);
\item the 106 bracketed editorial footnotes in the physics section (pages 1--195), with their reference signs, including the stars on page 71. The notes belonging to the historical documents remain, including those in the letter from Schumacher to Gauss of 12~October 1840.
\item editorial insertions on pages 63, 68 and 194 and explanatory text, notation and calculations in the optical notes on pages 120--128, 135 and 137. In particular, Gauss's two values for the third hypothesis on page 127 and his three lines about the eye, aperture and field on page 128 remain. The calculation supplied between them by the editor is omitted. In these optical calculations \(\ldots\) in place of a factor or result marks an omission. Short factual labels, abbreviation expansions, reference numbers and cross-references retain their brackets.
\end{itemize}

\section*{The XeLaTeX editions}
The separate books with their PDFs, a modern German translation among them, and the other volumes are at \url{https://github.com/KokunoYumeto/gauss-collected-works}.

\clearpage
\markboth{}{}

\renewcommand{\EdPrefix}{orig-}\gdef\GPlang{orig}\gdef\GPedition{Original}
\pdfbookmark[-1]{Part I. Original text}{orig-edition}
\hypertarget{part-orig}{}\zlabel{part-orig}
\begingroup
% Part I. Original text, from the edition original-language/volume-XI1/edition-20261209/source.tex in the repository gauss-collected-works. See the edition notice for scope and credits.
%% the edition's own definitions, from its preamble, set inside its part
% the edition's language
\selectlanguage{german}
\setlength{\parindent}{1.2em}
\setlength{\parskip}{0pt plus .3pt}
\setlength{\emergencystretch}{1.4em}
\widowpenalty=10000\clubpenalty=10000\displaywidowpenalty=10000
\pagestyle{fancy}\fancyhf{}\fancyfoot[C]{\thepage}
\GaussNewcommand{\headrulewidth}{0pt}\raggedbottom
\GaussNewcommand{\SourceLeaf}[1]{\GPleaf{\GPlang}{#1}\label{\EdPrefix native-#1}}
\GaussNewcommand{\NoSourceHead}{}
\GaussNewcommand{\HistoricalHead}[3]{}
\GaussNewcommand{\HistoricalFoot}[2]{}

\providecommand{\SourceUncertain}[2]{#1}
\providecommand{\AstroFont}{}
\providecommand{\GreekFont}{}
\providecommand{\CyrFont}{}
\providecommand{\SignSerif}{}
\GaussNewcommand{\AstroSign}[1]{\ensuremath{\mathord{\text{\GaussSignCode{#1}}}}}
\providecommand{\Sun}{\AstroSign{2609}}\providecommand{\SunSign}{\AstroSign{2609}}\providecommand{\SignSun}{\AstroSign{2609}}
\providecommand{\Sunsign}{\AstroSign{2609}}\providecommand{\AstroSun}{\AstroSign{2609}}
\providecommand{\MoonSign}{\AstroSign{263E}}\providecommand{\Moon}{\AstroSign{263E}}\providecommand{\SignMoon}{\AstroSign{263E}}
\providecommand{\AstroMoon}{\AstroSign{263E}}
\providecommand{\SignEarth}{\AstroSign{2641}}\providecommand{\AstroEarth}{\AstroSign{2641}}
\providecommand{\Mercury}{\AstroSign{263F}}\providecommand{\PlanetMercury}{\AstroSign{263F}}
\providecommand{\Venus}{\AstroSign{2640}}\providecommand{\PlanetVenus}{\AstroSign{2640}}
\providecommand{\Mars}{\AstroSign{2642}}\providecommand{\PlanetMars}{\AstroSign{2642}}\providecommand{\mars}{\AstroSign{2642}}
\providecommand{\Jupiter}{\AstroSign{2643}}\providecommand{\PlanetJupiter}{\AstroSign{2643}}\providecommand{\jupiter}{\AstroSign{2643}}
\providecommand{\Saturn}{\AstroSign{2644}}\providecommand{\PlanetSaturn}{\AstroSign{2644}}\providecommand{\Saturnsign}{\AstroSign{2644}}
\providecommand{\Uranus}{\AstroSign{2645}}
\providecommand{\Ceres}{\AstroSign{26B3}}\providecommand{\Pallas}{\AstroSign{26B4}}\providecommand{\PallasSign}{\AstroSign{26B4}}
\providecommand{\PlanetPallas}{\AstroSign{26B4}}\providecommand{\Juno}{\AstroSign{26B5}}\providecommand{\Vesta}{\AstroSign{26B6}}
\providecommand{\AscNode}{\AstroSign{260A}}\providecommand{\AscendingNode}{\AstroSign{260A}}\providecommand{\Node}{\AstroSign{260A}}
\providecommand{\Knoten}{\AstroSign{260A}}\providecommand{\DescNode}{\AstroSign{260B}}
\providecommand{\Conjunction}{\AstroSign{260C}}\providecommand{\Opposition}{\AstroSign{260D}}
\providecommand{\VernalEquinox}{\AstroSign{2648}}
\providecommand{\PointingHand}{\AstroSign{261B}}
\providecommand{\Thaler}{{\GaussResponse}}
\providecommand{\Reichsthaler}{\raisebox{.3ex}{\scriptsize.}\kern-.05em\textit{\textflorin{}}}
\providecommand{\ThalerSign}{\raisebox{.3ex}{\scriptsize.}\kern-.05em\textit{\textflorin{}}}
\providecommand{\UprightNeq}{\mathrel{\ooalign{$=$\cr\hidewidth$\vert$\hidewidth\cr}}}
\providecommand{\varbeta}{\text{\GaussGlyph{03D0}{GaussBetaSymbol.pdf}}}
\providecommand{\GreekText}[1]{{\GreekFont #1}}
\providecommand{\CyrText}[1]{{\CyrFont #1}}
\providecommand{\cyrillicfont}{\CyrFont}
\providecommand{\TextFraktur}[1]{\textfrak{#1}}
\providecommand{\SourcePlate}[2]{\begin{center}\includegraphics[width=\linewidth]{#1}\end{center}}

\providecommand{\OtherRightsOmittedText}[1]{[\textit{A passage by #1 is left out of this deposit: its rights belong to its author or
  heirs. It is in our edition on GitHub.}]}
\ifcsname OtherRights\endcsname\expandafter\RenewEnviron\else\expandafter\NewEnviron\fi{OtherRights}[1]{%
  \ifOmitOtherRights\par\noindent\OtherRightsOmittedText{#1}\par
  \else\par\BODY\par\fi}
\GaussNewcommand{\SourceScope}{2--4, 6, 8--133, 136--137, 140--143, 148--199, 202, 204--224, 226--262, 264, 266--406, 512--524}
\GaussNewcommand{\SourceLeaf}[1]{\GPleaf{\GPlang}{#1}}
\OmitOtherRightstrue

%% the text

%% ---- begin parts/opening_titles_002_003.tex (inlined; the line after its last line continues the line that input it)
\clearpage\begingroup\NoSourceHead\SourceLeaf{2}
\begin{center}
\vspace*{.65in}
{\Large CARL FRIEDRICH GAUSS}\\[.4in]
{\Huge WERKE}\\[.5in]
{\large ELFTEN BANDES ERSTE ABTEILUNG}\\[.55in]
{\small HERAUSGEGEBEN}\\[.3in]
{\small VON DER}\\[.3in]
GESELLSCHAFT DER WISSENSCHAFTEN\\[.3in]
{\small ZU}\\[.3in]
{\Large\textls[120]{GÖTTINGEN}}
\vfill
IN KOMMISSION BEI JULIUS SPRINGER IN BERLIN\\[.15in]
1927.
\end{center}
\clearpage\SourceLeaf{3}\NoSourceHead
\begin{center}
\vspace*{2.3in}
{\Large CARL FRIEDRICH GAUSS WERKE}\\[.5in]
{\large BAND XI\,{\normalsize 1}.}
\end{center}
\par\endgroup

%% ---- begin parts/general_title_004.tex (inlined; the line after its last line continues the line that input it)
\clearpage\begingroup\setlength{\emergencystretch}{3em}\tolerance=1000
\SourceLeaf{4}\NoSourceHead
\null\vfill\begin{center}
{\Huge CARL FRIEDRICH GAUSS}\\[.45in]
{\fontsize{40}{46}\selectfont\bfseries WERKE}\\[.6in]
{\large \textls[100]{ELFTEN BANDES ERSTE ABTEILUNG.}}\\[1.2in]
{\footnotesize HERAUSGEGEBEN}\\[.12in]
{\scriptsize VON DER}\\[.12in]
{\large GESELLSCHAFT DER WISSENSCHAFTEN}\\[.12in]
{\scriptsize ZU}\\[.12in]
{\Large \textls[400]{GÖTTINGEN.}}\\[.15in]
{\large IN KOMMISSION BEI JULIUS SPRINGER IN BERLIN.}\\[.15in]
{\large 1927.}
\end{center}\vfill\null
\par\endgroup

%% ---- begin parts/physics_title_006.tex (inlined; the line after its last line continues the line that input it)
\clearpage\begingroup\NoSourceHead\pdfbookmark[0]{PHYSIK. NACHTRÄGE ZUM BANDE V.}{orig-div-6-0}\hypertarget{orig-div-6-0}{}\zlabel{orig-div-6-0}\SourceLeaf{6}
\begin{center}
\vspace*{2.5in}
{\Large PHYSIK.}\\[.45in]
{\large NACHTRÄGE ZUM BANDE V.}
\end{center}
\HistoricalFoot{XI.}{1}
\par\endgroup

%% ---- begin parts/report_I_008_011.tex (inlined; the line after its last line continues the line that input it)
\clearpage\begingroup\NoSourceHead\pdfbookmark[0]{[MECHANIK, MASS UND MESSEN.]}{orig-div-8-0}\hypertarget{orig-div-8-0}{}\zlabel{orig-div-8-0}\SourceLeaf{8}
\begin{center}
{\Large [MECHANIK, MASS UND MESSEN.]}\\[1.3em]
{\large [AMTLICHE BERICHTE.]}\\[1.3em]
[I.]\\[.7em]
BERICHT ÜBER DIE DARSTELLUNG DER HANNOVERSCHEN\\
NORMALFUSSE.
\end{center}\nopagebreak[4]
\noindent\hspace*{\parindent}Da ein einfacher Fuss eine gar zu kleine Länge ist, um sich zu einem
Normal-Maasse zu eignen, so habe ich vorgezogen, die Länge von zwei Fuss
darzustellen, wobei zugleich der Umstand, dass diese Länge nach der gesetzlichen
Bestimmung genau 23 englischen Zollen gleich sein soll, eine nicht
unbedeutende Erleichterung gewährte.

Das englische Maass war gegeben durch einen von \textsc{Dollond} in London
1828 aus geschlagenem Messing verfertigen Yard, mit 6 überzähligen Zollen,
also zusammen \(3\frac{1}{2}\) englische Fuss haltend. Vor der Ablieferung war dieser
Maassstab durch den Capitaine \textsc{Kater} mit dem englischen Standard-Yard
verglichen, welcher bekanntlich seitdem in dem Brande des englischen Parliamentshauses
vernichtet ist, von welchem aber mehrere in grösster Schärfe
verglichene Copien noch vorhanden sind. Jene Vergleichung bezog sich aber
nur auf die ganze Länge des Yard auf dem \textsc{Dollond}schen Maassstabe, d. i. auf
das Stück zwischen dem 0 Strich und dem 36 Zoll-Strich, welches Stück
um \(\frac{27}{100{,}000}\) des englischen Zolls kleiner gefunden wurde, als der Standard-Yard.
In solchen Einhunderttausend-Theilen des englischen Zolls werde ich
auch alle in gegenwärtigem Berichte vorkommenden Angaben ausdrücken.
\HistoricalFoot{}{1\textsuperscript{*}}

\par\Needspace{4\baselineskip}\SourceLeaf{9}\HistoricalHead{4}{L}{PHYSIK, AMTLICHE BERICHTE.}
In Beziehung auf den erwähnten Unterschied von 27 Theilen wird es
nöthig sein, hier noch eine Erläuterung beizufügen. Er beträgt etwa die Dicke
eines feinen Spinnefadens und bezeichnet zugleich ungefähr den Grad von
Genauigkeit, womit ein geschickter Künstler vermittelst des Reisserwerks ein
gegebenes Maass zu copiren vermag, während die nachherige \textls[120]{Prüfung}, oder
was dasselbe ist, die Vergleichung zweier fertig vorliegender Maasse, vermittelst
eines guten Comparators allerdings einer bedeutend grösseren Schärfe
fähig ist, ohne jedoch jemahls \textls[120]{Einen einzelnen Theil} verbürgen zu können.
Bei dem \textls[120]{ersteren} Geschäfte hingegen (der mechanischen Arbeit) kann der
Künstler nur dadurch eine grössere Schärfe erreichen, dass er nicht ermüdet,
die noch nicht genügend genau befundenen Endstriche so lange wieder wegzuschleifen
und durch neue Versuche zu ersetzen, bis endlich ein Versuch
zur Zufriedenheit gelingt: allein der grosse Zeitaufwand, welchen eben die
jedesmahligen Prüfungen selbst kosten, muss natürlich hierbei eine Grenze
setzen, zumahl da in Beziehung auf die gewöhnlichen Zwecke dergleichen
kleine Unterschiede für Nichts zu achten sind, in Beziehung auf die allerfeinsten
Bedürfnisse hingegen die genaue \textls[120]{Kenntniss der Grösse} des zurückgebliebenen
Unterschiedes eben so gut ist, wie eine ganz vollkommene Gleichheit.

Wären nun die einzelnen Zölle, in welche der \textsc{Dollond}sche Yard eingetheilt
ist, unter sich vollkommen gleich, so würde zur Darstellung des genauen
Hannoverschen Doppelfusses nichts weiter erforderlich gewesen sein, als ihn
um \(17\frac{1}{4}\) Theile grösser zu machen, als die Länge von 23 solcher Zollabtheilungen,
und mir selbst würde dann bloss die Beaufsichtigung der erwähnten
Prüfungen vermittelst des Comparators obgelegen haben. Da aber jene vollkommene
Gleichheit eine ganz unzulässige Voraussetzung war, so musste ich
zuvor mich der langwierigen Arbeit unterziehen, die stattfindenden Ungleichheiten
in den einzelnen Zollen mit möglichster Schärfe auszumitteln, deren
Hauptresultate ich hierhersetze.

1. Die Entfernung zwischen dem 0 Strich und dem 4 Zoll-Strich fand
sich 25,5 Theile kleiner, die Entfernung zwischen dem 32 Zoll-Strich hingegen
und dem Endstrich, oder dem 36 Zoll-Strich, um 13,6 Theile grösser
als der neunte Theil des ganzen Yard von 0 bis 36 Zoll.

2. Der Abstand zwischen dem 0 Strich und dem 9 Zoll-Strich fand
sich 19,1 Theile kleiner, hingegen der Abstand zwischen dem 27 Zoll-Strich \HistoricalHead{5}{R}{ÜBER DIE HANNOVERSCHEN NORMALFUSSE.}\SourceLeaf{10}und dem Endstrich um 11,5 Theile grösser, als der vierte Theil des ganzen
Yard.

Hieraus ergibt sich die Folge, dass

1. der Abstand zwischen dem 4 Zoll-Strich und dem 27 Zoll-Strich um
14 Theile,

2. der Abstand zwischen dem 9 Zoll-Strich und dem 32 Zoll-Strich um
5,5 Theile grösser ist, als \(\frac{23}{36}\) vom ganzen Yard, oder als 23 Zoll desselben
sein würden, wenn alle 36 vollkommen gleich wären.

Es muss mithin der wahre Hannoversche Doppelfuss um 3,25 Theile
grösser gemacht werden, als der erstere Abstand (von 4\textsuperscript{z}—27\textsuperscript{z}) oder um 11,75
Theile grösser, als der zweite Abstand (von 9\textsuperscript{z}—32\textsuperscript{z}).

Diese beiden Arten, unter denen man die Wahl hatte, oder auch beide
zugleich bei den Prüfungen benutzen konnte, sind die einfachsten unter allen
den Combinationen, welche sich sonst noch hätten machen lassen.

Der Mechanikus \textsc{Meyerstein} unternahm hierauf die Anfertigung der Normal-Maassstäbe,
zuerst aus gegossenem Messing; es mussten aber dieselben
wieder cassirt werden, da sich ergab, dass sie auf ihrer Oberfläche keine so
feine Arbeit verstatteten, wie hier erforderlich war. Es wurden daher andere
aus geschlagenem Messing angefertigt, die, weil solches in der zu einem Maassstabe
nöthigen Dicke nicht vorkommt, in stärkere Stücke aus gegossenem
Messing mit einer Nuth eingefügt werden mussten; diese Einrichtung, welche
durch den Augenschein deutlicher erkannt wird, als durch eine Beschreibung,
ist übrigens ganz eben so bei dem \textsc{Dollond}schen Yard, und gewährte daher
auch den Vortheil, dass die Ausdehnung durch die Wärme bei allen drei
Maassstäben wie verhältnissmässig gleich betrachtet werden durfte, wenn man
nur gehörig dafür sorgte, dass jene bei allen Operationen sich immer in
gleicher Temperatur erhielten. Ohne diesen Umstand sorgfältigst zu berücksichtigen,
würde an harmonische Resultate bei diesen delicaten Operationen
gar nicht zu denken gewesen sein.

Der Mechanikus \textsc{Meyerstein} bemühte sich nun, obigen Bedingungen bei
der Fixirung der Endstriche so genau zu entsprechen, wie es die mechanische
Kunst vermag, und nach mehreren noch nicht ganz genügenden Versuchen
gelang endlich bei jedem Maassstabe einer so genau, dass ich glaubte, dabei
stehen bleiben zu müssen. Die nachmaligen definitiven, bei jedem der beiden \HistoricalHead{6}{L}{PHYSIK, AMTLICHE BERICHTE.}\SourceLeaf{11}Maassstäbe auf 40—50 Vergleichungen beruhenden Prüfungen ergaben, dass
der als zur Absendung nach Hannover bestimmte und deshalb \textls[120]{schon vorher}
mit No. I bezeichnete um 5 Theile, der andere, zur Hinterlegung bei der
Societät bestimmte und im voraus mit No. II bezeichnete um \(2\frac{1}{2}\) Theile
zu gross gerathen ist, Unterschiede, welche nach dem, was oben bemerkt
ist, als ganz verschwindend betrachtet werden dürfen. Wäre die Numerirung
nicht schon im voraus gravirt gewesen, so würde ich, da zufällig der zweite
noch etwas genauer gerathen ist, die Bestimmungen vertauscht haben. Es ist
mir übrigens kein Beispiel bekannt, wo ein Künstler bei einer ähnlichen Arbeit
eine grössere oder nur eine eben so grosse Uebereinstimmung erreicht
hätte.

Schliesslich ist noch zu bemerken, dass auf die Halbirungen und auf die
Unterabtheilung des ersten Fusses in einfache Zolle eine eben so grosse Sorgfalt
von dem Mechanikus \textsc{Meyerstein} verwandt ist,

und dass bei dem Hannoverschen Normalmaasse eben so wie bei dem
englischen die Temperatur von \(62^{0}\) \textsc{Fahrenheit} oder \(13\frac{1}{3}^{0}\) \textsc{Reaumur} als die
Normaltemperatur zu betrachten ist, d. i., dass unter dem Hannoverschen Fuss
die Hälfte derjenigen Länge verstanden wird, welche der materielle Maassstab
in jener Temperatur darstellt.

\medskip\noindent\hspace*{\parindent}Göttingen 27. Januar 1841.\hfill /: unterz. :/\quad C. F. \textsc{Gauss}.

\bigskip\noindent\hfill\begin{minipage}{.66\linewidth}
\small\setlength{\parindent}{1.2em}
\indent Die Uebereinstimmung dieser Abschrift mit dem Original
wird hiermit bescheinigt.

Hannover, den 13. April 1841.

\begin{center}gez. \textsc{Bening}, Kanzleirath.\end{center}
\end{minipage}
\vspace{2em}
\nopagebreak[4]\begin{center}\rule{1.25in}{.3pt}\end{center}
\par\endgroup

%% ---- begin parts/report_II_012_015.tex (inlined; the line after its last line continues the line that input it)
\par\begingroup\NoSourceHead\par\Needspace{13\baselineskip}\SourceLeaf{12}
\begin{center}
[II.]\\[.7em]
BERICHT ÜBER DIE ART, WIE DIE HANNOVERSCHEN NORMAL-\\
PFUNDE DARGESTELLT SIND.\\[1em]
\textbf{Allgemeine Vorerinnerung.}
\end{center}\nopagebreak[4]
\noindent\hspace*{\parindent}Zwei Gewichtsstücke sind nur insofern als gleich zu betrachten, als sie
gleiche Quantitäten ponderabler Masse enthalten; wäre es thunlich, Abwägungen
im leeren Raume auszuführen, so würden dann zwei gleiche Gewichtsstücke
auf der Waage einander das Gleichgewicht halten. Bei der
Wägung in der Luft, wo bekanntlich jeder Körper soviel am Gewicht verliert,
als er Luft verdrängt, würde dieser Gewichtsverlust auf das Gleichgewicht
keinen Einfluss haben, wenn jedes der beiden Gewichtsstücke gleichviel verlöre.
Allein da dieser Gewichtsverlust von dem Raumvolumen, welches jeder
Körper einnimmt, mithin bei gleichem Masseninhalt von der specifischen
Schwere abhängt, so \textls[120]{erscheinen} wirklich gleiche aber an specifischer Schwere
ungleiche Körper auf der Waage als ungleich; und umgekehrt, aus dem Gleichgewicht
auf der Waage folgt noch nicht die Gleichheit der Gewichte, oder
vielmehr, es folgt daraus die Ungleichheit der Gewichte, wenn man weiss,
dass sie von verschiedener specifischer Schwere sind. Es erhellt daraus, dass
alle Wägungsvergleichungen, wobei eine grosse Schärfe verlangt wird, erst
einer \textls[120]{Reduction} auf den leeren Raum bedürfen, wozu die Kenntniss der
specifischen Schweren der gewogenen Körper das erste Erforderniss ist; auch
muss, wo es irgend genau genommen werden soll, der jedesmalige Dichtigkeitszustand
der Luft, nach Barometer- und Thermometer-Stand gehörig berücksichtigt
werden.

Für die Bedürfnisse des gewöhnlichen Verkehrs sind zwar diese Unter\HistoricalHead{8}{L}{PHYSIK, AMTLICHE BERICHTE.}\SourceLeaf{13}schiede als ganz unerheblich zu betrachten: allein für feinere wissenschaftliche
Zwecke, oder für Darstellung von Normal-Gewichten darf von einer Ignorirung
dieser Unterschiede nicht die Rede sein: sie müssen, so scharf wie es die zu
Gebote stehenden Hülfsmittel verstatten, berücksichtigt werden. Zwei an
Masseninhalt ganz gleiche Pfunde, eines aus Platin, das andere aus Messing,
müssen auf der Waage in der Luft als ungleich erscheinen, das erstere um
40—45 Milligramme schwerer als das letztere: umgekehrt, ein Platinpfund,
welches einem Messingpfunde auf der Waage genau das Gleichgewicht hält,
ist der Wahrheit nach um 40—45 Milligramme leichter; ja, es ist klar, dass
dasselbe Platinpfund, welches in Luft von einer bestimmten Dichtigkeit dem
Messingpfunde gleich erschien, diesem ungleich erscheinen wird, wenn die
Wägung in Luft von einer anderen Dichtigkeit geschieht. Die Waage für
sich allein, ohne Reduction auf den leeren Raum, gibt also, wenn die gewogenen
Körper von ungleicher specifischer Schwere sind, ungleiche Resultate,
andere an einem höher, andere an einem tiefer liegenden Orte u.s.w., und
jene Reduction auf den leeren Raum wird daher allgemein, wo auf Schärfe
Anspruch gemacht wird, wie eine sich von selbst verstehende Bedingung betrachtet.
Dies gilt aber natürlich nicht bloss, wenn von Gewichtsstücken aus
ungleichem Metall, sondern auch, wenngleich in geringerem Maasse, wenn von
solchen die Rede ist, die aus einerlei oder vielmehr aus gleichnamigem Metall
bestehen. Messing z. B. variirt in der specifischen Schwere so sehr, dass zwei
Messingpfunde von gleichem Gewichtsinhalt auf der Waage um 5 Milligramme
verschieden erscheinen können. Bei Messing ist dies desto weniger auffallend,
da es eine Mischung aus zwei Metallen ist; ähnliches zeigt aber die Erfahrung
auch bei Gewichtsstücken aus Platin, vermuthlich nur in Folge der ungleichen
chemischen Reinheit.

Wenn demnach zu einer genauen Copirung eines gegebenen Gewichtsstückes
nach seinem wahren Masseninhalt, oder zu einer genauen Vergleichung
zweier Gewichtsstücke untereinander, die Reduction der gemachten Wägungen
auf den leeren Raum durch Calcül nothwendig ist, so ist klar, dass dazu
eine genaue Kenntniss der specifischen Schwere unumgänglich erfordert wird;
zur Gewinnung dieser Kenntniss ist das Abwägen in destillirtem Wasser das
einzige Mittel, welches nur unter selten vorkommenden Bedingungen durch
ein anderes Verfahren theilweise ersetzt werden kann.

\par\Needspace{4\baselineskip}\SourceLeaf{14}\HistoricalHead{9}{R}{ÜBER DIE HANNOVERSCHEN NORMALPFUNDE.}
Es darf nun hier nicht verschwiegen werden, dass in dieser Beziehung
sowohl der französischen Commission, die das französische, als der preussischen,
die das preussische Gewichts-System regulirt hat, der Vorwurf zur Last fällt,
dass sie versäumt haben, von denjenigen Gewichtsstücken, die als die gesetzlichen
Normal-Einheiten deponirt sind, vorher die specifische Schwere direct
und scharf zu bestimmen. Hinterher ist dies nicht mehr zulässig wegen der
Besorgniss, dass diese Urgewichte durch Abwägen im Wasser eine wenn auch
geringe dauernde Veränderung erleiden könnten: man hätte dieses \textls[120]{vorher}
thun sollen, ehe sie fertig regulirt und ihnen ein gesetzlicher Charakter beigelegt
war. Als eine Entschuldigung mag angesehen werden, dass man in
jener Zeit, wo das französische Maass- und Gewicht-System regulirt wurde,
noch nicht ganz so hohe Anforderungen stellte, wie gegenwärtig: dass die
Waagen, die man in Paris und Berlin gebrauchte, das einzelne Milligramm
schwerlich mit \textls[120]{Zuverlässigkeit} ergaben, und dass man sich dabei beruhigte,
Platin sei Platin, und Messing Messing. Es entstehen aber aus jenem Umstande
gegenwärtig eigenthümliche Schwierigkeiten für denjenigen, der ganz
dem heutigen Zustande der Hülfsmittel Genüge leisten will, Schwierigkeiten,
die mir selbst erst im Fortgange des Geschäfts ganz fühlbar geworden sind,
während es mir gelang, der dabei gebrauchten an sich schon vortrefflichen
\textsc{Repsold}schen Waage durch eigenthümliche Verbesserungen und eigenthümliche
Behandlungsart eine Vollkommenheit zu geben, wobei selbst kleine
Bruchtheile des Milligramms noch mit Zuverlässigkeit festgestellt werden.

In dem nachfolgenden Bericht über die Darstellung der Hannoverschen
Normalpfunde habe ich zur Abkürzung, und um Verwirrung zu vermeiden,
die verschiedenen darin erwähnten Gewichtsstücke mit Buchstaben bezeichnet,
die ich hier in Einer Uebersicht zusammenstelle.
\begin{list}{}{\setlength{\leftmargin}{2.4em}\setlength{\labelwidth}{1.6em}\setlength{\labelsep}{.5em}\setlength{\itemsep}{0pt}\setlength{\parsep}{0pt}\setlength{\topsep}{0pt}}
\item[A.] das französische gesetzliche Normalkilogramm aus Platin, welches seit
22. Junius 1799 im Reichsarchiv unter vier Schlössern aufbewahrt
und nur in ganz ausserordentlichen Fällen zugänglich gemacht wird.
Hiervon stammen alle andern Kilogramme als Copien, oder Copien
von Copien, oder in noch mehreren gar nicht mehr nachzuweisenden
Zwischenstufen, ab; mittelbarer Weise auch das preussische Pfund.
\item[B.] ein Kilogramm aus Platin von \textsc{Gambey} verfertigt, im Besitz des Conferenzraths
\textsc{Schumacher} in Altona. Diess ist, wie weiter unten er\HistoricalFoot{XI.}{2}\HistoricalHead{10}{L}{PHYSIK, AMTLICHE BERICHTE.}\SourceLeaf{15}wähnt werden wird, die zuverlässigste Copie, die in der ganzen Welt
existirt.
\item[C.] ein Kilogramm aus Messing (in zwei Halbkilogrammenstücken), welches
ich durch \textsc{Repsold} in Hamburg nach B habe machen lassen.
\item[D.] das preussische Urpfund, welches, wenn ich nicht irre, bei dem Ministerium
des Handels und der Finanzen aufbewahrt wird.
\item[E.] eine Copie von D, welche ich 1836 durch den Oberbergrath \textsc{Schaffrinsky}
in Berlin habe machen lassen.
\item[F.] ein preussisch-hannoversches Pfund von \textsc{Repsold} im Besitz des Conferenzrathes
\textsc{Schumacher}.
\item[G.] und H. die beiden von \textsc{Meyerstein} angefertigten Normalpfunde, und
zwar H dasjenige, welches jetzt nach Hannover abgesandt wird, G das
andere, welches in Göttingen verbleiben und früherer Bestimmung
zufolge bei der Societät der Wissenschaften hinterlegt werden soll.
\end{list}
\HistoricalHead{10}{L}{PHYSIK, AMTLICHE BERICHTE.}
\noindent\hspace*{\parindent}Die Gewichte D—H sind alle von Messing und vergoldet.

Mit denselben Buchstaben sind diese Gewichte in den Kostenrechnungen,
soweit sie darin vorkommen, bezeichnet.
\begin{center}\rule{1.35in}{.35pt}\end{center}
\noindent\hspace*{\parindent}Das preussische Urpfund D ist nach dem ausführlichen von \textsc{Eytelwein}
in den Abhandlungen der Berliner Akademie der Wissenschaften für 1825 gegebenen
Berichte\ so angefertigt, dass man, so genau es mit den vorhandenen
Hülfsmitteln möglich war, 467711 Milligramme, d. i. Milliontheile der französischen
Gewichtseinheit darzustellen sich bestrebt hat. Es waren dazu zwei
Kilogramme, eines aus Platin, das andere aus Messing, benutzt, zwischen
denen sich (nach Reduction der Wägungen auf den leeren Raum) eine Differenz
von einem Milligramm fand; der Berichterstatter erklärt selbst, dass die
in Paris gemachten Vergleichungen zwischen jenen beiden Copien und dem
Original ein einzelnes Milligramm verbürgende Schärfe nicht gehabt haben
möchten. Jener Werth von 467711 Milligrammen für das ganze, oder von
\(238855\frac{1}{2}\) Milligrammen für das halbe preussische Pfund (die cölnische Münzmark)
ist als officiell zu betrachten.
\par\endgroup

%% ---- begin parts/report_II_016_020.tex (inlined; the line after its last line continues the line that input it)
\par\begingroup\par\Needspace{4\baselineskip}\SourceLeaf{16}\HistoricalHead{11}{R}{ÜBER DIE HANNOVERSCHEN NORMALPFUNDE.}
Ich hatte also die Wahl unter zwei Wegen, um das Hannoversche Normalpfund
darzustellen; entweder es so genau wie möglich dem preussischen Urpfunde
D an Masseninhalt gleich zu machen, oder so genau wie möglich
467711 Milliontheile der Grundeinheit A darzustellen.

Um zuvörderst den \textls[120]{ersten} Weg zu versuchen, hatte ich durch den Oberbergrath
\textsc{Schaffrinsky} in Berlin das Pfund E anfertigen lassen, welches vor
der Absendung von jenem und dem Professor \textsc{Encke} vermittelst wiederholter
Wägungen am 21. und 23. März 1836 mit dem preussischen Urpfunde D verglichen
[wurde]; das Resultat davon war, dass im Mittel E auf der Waage um
ein halbes Milligramm schwerer erschien als D. Obgleich die mir in extenso
mitgetheilten Protokolle auch den Barometer- und Thermometerstand während
der Wägungen enthielten, so fehlten doch nun noch die wesentlichern Elemente
behufs der Reduction auf den leeren Raum, nemlich die specifischen
Gewichte von D und E. Das letztere konnte ich nun freilich durch Abwägen
im Wasser selbst bestimmen, sobald mir die nöthigen Hülfsmittel zu Gebote
standen, und es ist diess auch später zu wiederhohlten mahlen geschehen.
Allein in Beziehung auf das preussische Urpfund D erfuhr ich nun erst mit
Bestimmtheit, dass dessen specifische Schwere gar nicht durch Versuche ausgemittelt,
also genau zu reden, dass sie \textls[120]{unbekannt} ist. Es folgt daraus, dass
unter diesen Umständen unmöglich ist, von D eine Copie zu machen, bei
welcher nicht eine Ungewissheit über die Gleichheit des wahren Inhalts zurückbleibt,
die bis auf 5 Milligramme gehen kann. Ich musste folglich entweder
auf eine grössere Schärfe Verzicht leisten, oder auf dem zweiten Wege zur
ersten Quelle zurückgehen.

Bei dem französischen Kilogramm A tritt nun zwar, wie schon oben bemerkt
ist, dieselbe ursprüngliche Unbestimmtheit des specifischen Gewichts ein: allein
diesem Uebelstande hat der Conferenzrath \textsc{Schumacher}, welcher sich mehr als
irgend ein anderer Gelehrte mit der schärfsten Vergleichung der verschiedenen
Normalgewichte beschäftigt hat, durch eine schätzbare Arbeit abgeholfen.
Sein eigenes Kilogramm B wurde in Paris, wohin zu dem Ende zweimahl
eine Reise unternommen ist, mit dem Originalkilogramm auf das sorgfältigste
verglichen, und zwar nicht bloss nach dem Gewichte auf der Waage, sondern
zugleich nach dem Raumvolumen\textsuperscript{*})\begingroup\GaussNewcommand{\thefootnote}{}\footnotetext{\textsuperscript{*}) Die Anwendbarkeit dieses Verfahrens beruht auf dem Umstande, dass die Kilogramme A und B sehr nahe vollkommene Cylinder sind, und fällt ganz weg bei Gewichtsstücken, die wie das preussische Urpfund D keine so einfache Gestalt haben.}\endgroup\ vermittelst eines künstlichen besonders \HistoricalFoot{}{2\textsuperscript{*}}\HistoricalHead{12}{L}{PHYSIK, AMTLICHE BERICHTE.}\SourceLeaf{17}dazu verfertigten Apparats. Durch diese zum Theil in \textsc{Schumachers} Jahrbuch
für 1836 beschriebenen Arbeiten\ ist nun sowohl das bis dahin unbekannt
gewesene specifische Gewicht des französischen Normalkilogramms A, als das
Verhältniss von \textsc{Schumachers} Kilogramm B zu jenem auf das schärfste ausgemittelt.

Ich liess durch \textsc{Repsold} in Hamburg zwei Halbkilogramme C aus Messing
anfertigen, welche der Conferenzrath \textsc{Schumacher} die Gefälligkeit hatte, vor
der Absendung durch eine grosse Anzahl von Wägungen mit seinem Kilogramm
B zu vergleichen, und mir die Protokolle darüber in extenso mitzutheilen.

Es ist leicht zu erachten, dass die bei der Wahl des zweiten Weges zu
lösende Aufgabe, nemlich]

ein Gewichtsstück so zu reguliren, dass es nach seinem wahren Inhalte
\(\frac{467711}{1000000}\) von einem andern gegebenen werde, viel schwieriger und zeitraubender
ist, als die, wo es bloss darauf ankommt, ein Gewicht einem andern gleich
zu machen. Den grössten Zeitaufwand erfordern bei der ersten Aufgabe die
Vorbereitungen, insofern man erst sich selbst ein ganzes System von Hülfsgewichten
bilden und diese sämmtlich, vom grössten bis zum kleinsten herab,
mit einem viel grössern Grade von Schärfe bestimmen muss, als bei irgendwelchen
andern Gelegenheiten nöthig ist.

Meine auf jenen Zweck bezüglichen Arbeiten, die mich während des
Herbstes 1836 beschäftigt hatten, musste ich, ehe ich noch zu definitiven
Resultaten gelangt war, abbrechen, um zunächst meine ganze Zeit auf diejenigen
Arbeiten zu wenden, die sich auf die Darstellung der Hohlmaasse,
imgleichen auf die Darstellung der Medicinal- und Juweelengewichte bezogen.
Diese Umstände, nachher vielfache andere Arbeiten, endlich auch die Erwägung,
dass es angemessen sei, die Bildung der Normalgewichte bis zuletzt
ausstehen zu lassen, um dabei auch alle inzwischen eingesammelten Erfahrungen
benutzen zu können — war die Ursache, dass jene Arbeiten erst im Sommer
1839 wieder aufgenommen werden konnten. Es ergab sich dann aber bald \HistoricalHead{13}{R}{ÜBER DIE HANNOVERSCHEN NORMALPFUNDE.}\SourceLeaf{18}das eben so unerwartete als unangenehme Resultat, dass die Halbkilogramme
C (obwohl stets unter Verschluss auf das sorgfältigste aufbewahrt und auch
im äussern Ansehen gar keine Veränderung zeigend) an ihrem Gewichtsinhalt
\textls[120]{Veränderungen} in den \(2\frac{1}{2}\) Jahren erlitten hatten, die zwar in jeder sonstigen
praktischen Beziehung als unerheblich gelten möchten, aber den hier
in Rede stehenden delicaten Zweck insofern vereitelten, als sie mich nöthigten,
die Arbeit vom Herbst 1836 ganz zu cassiren. Die Ursache jener Erscheinung
kann übrigens nur in dem Umstande gesucht werden, dass jene
Halbkilogramme C nicht vergoldet sind; eben deswegen aber konnte ich mich
nun auch auf die völlige Unveränderlichkeit des Systems von Hülfsgewichten,
welches ich 1836 gebildet hatte, nicht mehr verlassen, weil auch diese Hülfsgewichte
von Messing und unvergoldet waren, und so war ich gezwungen, mir
erst wieder ein neues Hülfssystem zu formiren.

Es bleibt mir nun noch übrig, die Art und Weise, wie ich durch die
vom August-November 1839 ausgeführten Arbeiten die Hannoverschen Normalpfunde
definitiv dargestellt habe, zu berichten. Das Kilogramm C hätte unter
den erwähnten Umständen, um als Zwischenglied zu dienen, erst von neuem
mit dem Kilogramm B verglichen werden müssen; anstatt dessen zog ich vor,
nunmehr das Pfund F als Zwischenglied zu gebrauchen. Für den Conferenzrath
\textsc{Schumacher} war die Arbeit ziemlich dieselbe, ob er C von neuem mit
B vergleichen, oder F in Bruchtheilen von C bestimmen sollte, da er im Besitz
eines von ihm selbst mit grösster Sorgfalt gebildeten Systems von Hülfsgewichten
ist, welches aus Platin verfertigt ist, also die möglich grösste Unveränderlichkeit
verbürgt. Ich selbst gewann aber dadurch den Vortheil, dass
ich das, wie eben erwähnt, neu gebildete System messingner Hülfsgewichte
nur behufs meiner Abwägungen im destillirten Wasser anzuwenden nöthig
hatte.

Zuerst wurde also vermittelst wiederhohlter Abwägungen in destillirtem
Wasser die specifische Schwere der verschiedenen hier zur Vergleichung kommenden
Gewichtsstücke bestimmt, und solche gefunden
\begin{center}
\begin{tabular}{@{}rlcl@{}}
für & E & .\quad.\quad. & 8,401109\\
    & F & .\quad.\quad. & 8,074584\\
    & G & .\quad.\quad. & 8,085009\\
    & H & .\quad.\quad. & 8,057088.
\end{tabular}
\end{center}

\par\Needspace{4\baselineskip}\SourceLeaf{19}\HistoricalHead{14}{L}{PHYSIK, AMTLICHE BERICHTE.}
Hiernächst wurden diese vier Pfundstücke durch eine sehr grosse Anzahl
von Wägungen unter einander verglichen, und dann F nach Altona gesandt,
wo der Conferenzrath \textsc{Schumacher} dessen Gewichtsinhalt in Theilen des Kilogramms
B gleichfalls durch zahlreiche Wägungen auf das schärfste bestimmte.
Um nun aber alle Zweifel zu heben, ob nicht der Transport den Gewichtsinhalt
von F irgend wie verändern könne, wurde die Versendung mehreremale
wiederholt, und neue eben so zahlreiche Wägungen sowohl in Göttingen wie
in Altona angestellt; auf diese Weise hat das Pfund F die Reise zwischen
beiden Orten sechsmal gemacht und ist in drei verschiedenen Zeitperioden in
Göttingen mit E, G und H und eben so oft in Altona mit B verglichen.

Das Resultat aus 158 Wägungen in Göttingen war, dass (im leeren Raume)
\[
\left.\begin{array}{@{}lrl l@{}}
\text{E um}&0{,}025&\text{Milligramm}&\text{leichter}\\
\text{G um}&1{,}483&\text{»}&\text{leichter}\\
\text{H um}&2{,}989&\text{»}&\text{schwerer}
\end{array}\right\}\ \text{ist als F.}
\]
\noindent Dagegen war das Resultat der Wägungen in Altona, nach allen Reductionen,
dass das wahre Gewicht F 467706,310 Milliontheile des französischen Urkilogramms
A beträgt. Die wahren Gewichte von E, G, H sind folglich
\begin{center}
\begin{tabular}{@{}lrlr@{}}
E & 467706,285 & Milligramme & ,\\
G & 467704,827 & » & ,\\
H & 467709,299 & » & .
\end{tabular}
\end{center}
\noindent\hspace*{\parindent}Durch Hineinlegen sorgfältig abgeglichener Drahtstückchen, die respective
6,173 und 1,701 Milligramme betragen, sind endlich G und H auf den gesetzlichen
Inhalt von 467711 Milligrammen gebracht, so genau also normirt,
wie es heut zu Tage die Kunst vermag. Es wird natürlich vorausgesetzt, dass
künftig die Köpfe nicht wieder abgeschraubt werden. Um eine anschauliche
Vorstellung von der Kleinheit der letzten Correction zu geben, welche das
nach Hannover geschickte Pfund H erhalten hat, habe ich meinem Bericht
ein eben so grosses also 1,701 [Milligramm] schweres Drahtstückchen beigelegt

Es wird nicht ohne Interesse sein, hier noch anzuführen, was sich über
das Verhältniss der Hannoverschen beschriebenermaassen corrigirten Normalpfunde
zu dem preussischen Urpfunde D sagen lässt. Das Pfund E ist zwar,
nach seinem wahren Inhalt um 4,715 Milligramme leichter als G oder H
(nach der Correction durch die Drahtstücke): allein wegen seiner bedeutend
grössern specifischen oben angeführten Schwere verliert es beim Wägen in der \HistoricalHead{15}{R}{ÜBER DIE HANNOVERSCHEN NORMALPFUNDE.}\SourceLeaf{20}Luft weniger als jene, und zwar im Durchschnitt aus allen vorgekommenen
Wägungen E um 4,027 Milligramme weniger als G und 4,397 Milligramme
weniger als H; oder mit andern Worten, bei einem mittleren Zustande der
Atmosphäre \textls[120]{erscheint} auf der Waage E um 0,688 Milligramm leichter als
G und um 0,318 Milligramm leichter als H. Da nun E um 0,5 Milligramm
schwerer auf der Waage erschien als D, so kann man, so weit man sich auf
die in Berlin gemachte Abwägung verlassen und absolute Unveränderlichkeit
von E seit fast 5 Jahren voraussetzen kann, schliessen, dass auf der Waage
G etwa um 1,2 und H etwa 0,8 Milligramm schwerer erscheinen würde,
als das Berliner Urpfund D. Also auch von dieser Seite ist die Uebereinstimmung
so gross, wie sie nur gewünscht oder erwartet werden dürfte.

\medskip
\noindent\hspace*{\parindent}Göttingen 27. Januar 1841.\hfill /: unterz. :/\quad C. F. \textsc{Gauss}.
\par\bigskip
\begin{flushright}\begin{minipage}{.66\textwidth}\small
\setlength{\parindent}{1.2em}
Die Uebereinstimmung dieser Abschrift mit dem Original wird hiermit bescheinigt.

\medskip Hannover, den 13. April 1841.
\begin{center}gez. \textsc{Bening}, Kanzleirath.\end{center}
\end{minipage}\end{flushright}
\bigskip
\par\noindent[\textit{Redaktioneller Beitrag von Clemens Schaefer ausgelassen.}]\par
\nopagebreak[4]\begin{center}\rule{1.35in}{.35pt}\end{center}
\par\endgroup

%% ---- begin parts/letter_A1_021.tex (inlined; the line after its last line continues the line that input it)
\par\begingroup\NoSourceHead\par\Needspace{13\baselineskip}\SourceLeaf{21}
\begin{center}
{\Large\textls[150]{BRIEFWECHSEL.}}\\[1.5em]
[A.]\\[.8em]
[PRINZIPIEN DER MECHANIK.]\\[1.2em]
[1.]\\[.7em]
\textsc{Gauss} an \textsc{Gerling}.\quad Göttingen, 27. Januar 1834.
\end{center}\nopagebreak[4]
\noindent .\enspace.\enspace.\enspace.\enspace.\enspace.\enspace.\enspace.\enspace.\enspace.\enspace.\enspace.\enspace.\enspace.\enspace.\enspace.\enspace.
\par\noindent\hspace*{\parindent}Meine Ansicht ist stets gewesen:
\begin{list}{}{\setlength{\leftmargin}{1.5em}\setlength{\labelwidth}{1.2em}\setlength{\labelsep}{.3em}\setlength{\itemsep}{0pt}\setlength{\parsep}{0pt}\setlength{\topsep}{0pt}}
\item[1)] Dass durch das Ausgehen von \textsc{d’Alemberts} Grundprincip alle Dunkelheit
vollkommen wegfällt.
\item[2)] Dass ohne dieses Grundprincip genügende Klarheit überall nicht zu erhalten
steht.
\end{list}
\noindent Das Grundprincip selbst lässt sich aber wohl treffender einkleiden, als in den
mechanischen Lehrbüchern gewöhnlich geschieht. Ich würde es etwa so aussprechen:
»Wenn ein System von Kräften einem andern System von Kräften
in Beziehung auf ein wie immer verknüpftes System von Materiellem \textls[120]{statisch}
aequivalent ist, so ist es ebendemselben, in derselben Beziehung, auch \textls[120]{mechanisch}
aequivalent«.
\par\noindent .\enspace.\enspace.\enspace.\enspace.\enspace.\enspace.\enspace.\enspace.\enspace.\enspace.\enspace.\enspace.\enspace.\enspace.\enspace.\enspace.
\par\endgroup

%% ---- begin parts/letter_A2_022_025a.tex (inlined; the line after its last line continues the line that input it)
\par\begingroup\par\Needspace{10\baselineskip}\SourceLeaf{22}\HistoricalHead{17}{R}{GAUSS AN MÖBIUS.}
\begin{center}
[2.]\\[.7em]
\textsc{Gauss} an \textsc{Möbius}.
\par\medskip\rule{\textwidth}{.35pt}\par
{\small [Berichte der mathematisch\,-\,physischen Classe der Königl. Sächsischen Gesellschaft der Wissenschaften zu Leipzig \textbf{31}, 1879, S. 61—64.]}\par
\rule{\textwidth}{.35pt}
\end{center}\nopagebreak[4]
\noindent\hspace*{.2\textwidth}Hochgeschätztester Freund!
\par\noindent\hspace*{\parindent}Für Ihr so schätzbares Werk über die Statik, sowie für Ihr gütiges
Schreiben sage ich Ihnen meinen verbindlichsten Dank. Unter den ununterbrochenen
Zerstreuungen unserer Festwoche habe ich gar keine, und in den
nächstfolgenden Tagen habe ich nur erst wenige Stunden frei gehabt, und
Ihr Werk eigentlich nur erst ein wenig durchblättern können. Indessen genug,
um Ihre gewohnte Gründlichkeit und Gediegenheit zu erkennen; mich
verlangt nach der Zeit, wo ich es mit Musse werde lesen können.

Anmerkungen \textls[120]{über Ihr Werk} kann ich Ihnen demnach jetzt noch gar
keine geben. Ich will jedoch, Ihnen mein Interesse an dem Gegenstande
selbst zu zeigen, eine kleine Bemerkung über das Princip der virtuellen Geschwindigkeiten,
oder wie ich lieber spreche, das Princip der virtuellen Bewegungen
beifügen, welcher Sie aber das Flüchtige und Ungeordnete der
Einkleidung nachsehen müssen.

Ich kann nicht leugnen, dass ich mit der Art, wie dieses Princip gewöhnlich
dargestellt wird, nicht ganz zufrieden bin; selbst der Begriff der
virtuellen Geschwindigkeiten oder besser der virtuellen Bewegungen, scheint
mir nicht alle zu wünschende Präcision und Rundung zu haben.

Ich habe ein Paarmahl Veranlassung genommen, das herrliche Princip
in derjenigen Gestalt, wie ich es wohl bei mündlichen Vorträgen darzustellen
pflege, auszusprechen, z. B. im ersten Artikel meiner \textit{Theoria generalis figurae
fluidorum}. Es scheint dies aber wenig beachtet zu sein, vermuthlich, weil
es nur so beiläufig vorkommt, ohne das Unterscheidende besonders hervorzuheben
oder umständlich zu motiviren. Nur einmal erinnere ich, mit Herrn
Prof. \textsc{Dirksen} aus Berlin über \textls[120]{meine} Fassung gesprochen zu haben, wobei \HistoricalFoot{XI{\scriptsize 1}.}{3}\HistoricalHead{18}{L}{PHYSIK. BRIEFWECHSEL.}\SourceLeaf{23}ich die Satisfaction hatte ihn zu überzeugen, was freilich durch eine mündliche
Discussion leichter geschieht, als durch ein Paar in der Eile geschriebene
Zeilen.

Der Name \textls[120]{virtuelle} Bewegung scheint mir etwas ungeschickt gewählt
zu sein; indessen ist er einmal recipirt. Am a. O. finden Sie meine scharfe
Bestimmung des Begriffs. Wäre der Name nicht einmal da, so wäre vielleicht
\textls[120]{facultative} Bewegungen ein schicklicherer, und das \textls[120]{worauf es eigentlich
ankommt}, bestimmter bezeichnender. Doch in \textls[120]{verbis simus faciles}.

Wichtiger aber erscheint mir, dass alle Schriftsteller, auch \textsc{Lagrange}, das
Princip enger gefasst haben als nöthig ist. Allen Schriftstellern sieht man
die Fessel anhängen, die sie in den engern Raum festbannt, wo nur von
solchen Fällen die Rede ist, die Einer analytischen Formel vollständig unterworfen
sind.

Dies aber ist nicht die Erschöpfung der Fälle der \textls[120]{Natur}. Diese bietet
ebenso oft Fälle dar, wo die Eine analytische Formel [nicht] ausreicht. Ist
es dann nicht ein grosser Gewinn, wenn man das höchste Princip der Statik
\textls[120]{so} ausspricht, dass es die wirklichen Fälle der Natur in Einem Schlage unter
sich hat?

Ich erkläre mich etwas deutlicher.

Unter den Bedingungen, denen die facultative Bewegung eines Systems
materieller Punkte unterworfen ist, führt man z. B. wohl an, dass einer der
materiellen Punkte sich nur in einer bestimmten Fläche bewegen kann, setzt
dies in Gleichung u.s.w. Allein in der Natur ist dies fast nie so; vielmehr
gewöhnlich so, dass die Fläche \textls[120]{quaest.} nur die Oberfläche eines materiellen
Solidum ist, dessen Impenetrabilität den materiellen Punkt \textls[120]{nur} hindert, \textls[120]{in}
das Solidum einzudringen, aber nicht, sich davon zu entfernen.

Ein zweites Beispiel wäre, dass zwei materielle Punkte eine unveränderliche
Distanz von einander behalten müssen. Aber in der Natur ist es
äusserst häufig nur so (wenn z. B. die Verbindung durch einen biegsamen
Faden geschieht), dass die Distanz nicht grösser werden kann, während nichts
sie hindert, dass sie kleiner werde.

Es liessen sich noch andere Beispiele aufführen, wobei ich mich aber
nicht aufhalten will.

Die gewöhnliche Einkleidung schliesst nun, für sich betrachtet, alle solche \HistoricalHead{19}{R}{GAUSS AN MÖBIUS.}\SourceLeaf{24}in der Natur so häufigen Fälle aus; \textls[120]{meine} Einkleidung umfasst sie auf einmal
alle mit.

Ich muss mich heute auf diese wenigen \textls[120]{Andeutungen} beschränken, aber
\textls[120]{sapienti sat}.

Es liessen sich noch mehrere andere Umstände, betreffend die ersten
Gründe der Statik und Bewegungslehre namhaft machen, die mir bei den
üblichen Behandlungen nicht tief genug aufgefasst zu sein scheinen. Allerdings
muss man dabei aber immer bedenken, für welchen Zweck und für
welche Leser geschrieben ist, und dass wo die Leser, für welche man schreibt,
keinen Anstoss nehmen, es vielleicht gar nicht wohlgethan wäre, tiefer einzudringen,
als ihnen frommt.

Aber für diejenigen, die gern Alles aus dem höchsten und allgemeinsten
Gesichtspunkt betrachten, scheint mir in allen Schriften zu wenig auf die
Unterscheidung des absoluten und der relativen Räume eingegangen zu werden.
Man hält sich von vornherein immer nur an die Phänomene auf unserer als
ruhend betrachtet werdenden kleinen Erde, ohne sich darüber zu rechtfertigen.
Ich gebe übrigens gern zu, dass es nicht ganz leicht ist, \textls[120]{gleich von vornherein}
Alles aus dem höheren Standpunkt eines über der materiellen Welt
stehenden Geistes darzustellen, und dass die Hülfe, welche die Haarspaltereien
der sogenannten Metaphysiker geben, nur eine sehr ungenügende sein möchte.

Sehen Sie alles Dieses nur so an, dass ich eine mit Mühe herausgerissene
halbe Stunde habe verwenden wollen, mich mit Ihnen über einige Ideenanregungen
etwas zu besprechen, wofür so wenige Menschen nur den Sinn
haben.

Unser Septembertermin wird morgen oder übermorgen wie gewöhnlich
abgewartet werden. Aber der nächste Novembertermin soll, da ich Herrn
\textsc{von Humboldt} damit einen Gefallen zu thun glaube, etwas versetzt und etwas
früher gehalten werden, etwa vom 13.—14. November oder 14.—15. November,
um zu sehen, ob in den berichtigten Sternschnuppenzeiten bedeutende Magnetische
Bewegungen vorkommen. Die \textls[120]{genaue} Bestimmung des Tages (übrigens
nach gewöhnlicher Art 0\textsuperscript{h} bis 24\textsuperscript{h} Göttinger M. Z.) habe ich Herrn
\textsc{von Humboldt} \textls[120]{überlassen}, der sie nächstens durch die \textls[120]{Zeitungen} publiciren
wird. \textls[120]{In omnem eventum} wird es auch noch besonders brieflich den
Cooperatoren angezeigt werden.
\HistoricalFoot{}{3\textsuperscript{*}}

\par\Needspace{4\baselineskip}\SourceLeaf{25}\HistoricalHead{20}{L}{PHYSIK. BRIEFWECHSEL.}
Erhalten Sie Ihr freundliches Andenken
\begin{flushright}Ihrem ergebensten\\C. F. \textsc{Gauss}.\end{flushright}
Göttingen den 29. September 1837.
\par\endgroup
%% ---- begin parts/letter_A3_025b_027.tex (inlined; the line after its last line continues the line that input it)
\begingroup\par\Needspace{10\baselineskip}\SourceLeaf{25b}\HistoricalHead{20}{L}{PHYSIK. BRIEFWECHSEL.}
\begin{center}
[3.]\\[.7em]
\textsc{Gauss} an \textsc{Olbers}. Göttingen, 31. Januar 1829.
\par\medskip\rule{\textwidth}{.35pt}\par
{\small [\textsc{Wilhelm Olbers}, Sein Leben und seine Werke II, 2, 1910, S. 517 ff.]}\par
\rule{\textwidth}{.35pt}
\end{center}\nopagebreak[4]
\noindent .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\quad Ich bin dabei auf die Theorie der Capillaraction
zurückgekommen, zu deren Behandlung aus einem neuen Gesichtspunkte sich
mir schon vor mehrern Jahren eigenthümliche Ideen dargeboten hatten. Die
Theorie scheint mir dadurch an Einfachheit bedeutend zu gewinnen und die
Mangelhaftigkeit der \textsc{Laplace}schen Theorie gehoben zu werden. Letztere
ist uns den Beweis des Hauptsatzes, dass der Berührungswinkel der Flüssigkeit
an der Wand des Gefässes constant [ist], d. i. bloss von dem Verhältnisse
der Anziehungskraft, die die Theile des Gefässes auf die Flüssigkeit ausüben,
zu der Anziehungskraft der ersteren gegen einander abhängt, schuldig
geblieben.

Von der erwähnten Eigenschaft habe ich schon seit Jahr und Tag einen
Gebrauch in der praktischen Astronomie gemacht. Sie wissen, dass ich schon
seit mehreren Jahren den Nullpunkt des Meridiankreises durch Einrichten auf
das Nadir bestimme, wo das Bild des Fadennetzes von einer Quecksilberfläche
reflectirt gesehen wird. Ist hier das Gefäss kleiner als das Objectiv, so geht
offenbar ein Theil des Lichts schon deshalb verloren, allein ein noch grösserer
Theil dadurch, dass vermöge der Capillaraction das Quecksilber selbst in einer
bedeutenden Entfernung vom Rande merklich von der Plangestalt abweicht
(Figur 1 [auf S. 21]). Ich vermeide diess, indem ich mich eines Gefässes bediene,
dessen innere Fläche oben conisch, nach oben zu sich verengend, ich
habe ausdrehen lassen, ungefähr unter einem Winkel von \(45^{0}\).

In diesem Gefäss ist die Oberfläche des Quecksilbers ohne die geringste
merkliche Convexität. Man könnte von dieser Idee auch in manchen anderen
Fällen vortheilhaften Gebrauch machen. Man kann übrigens jenen Zweck \HistoricalHead{21}{R}{GAUSS AN OLBERS.}\SourceLeaf{26}auch ziemlich erreichen, wenn man das Quecksilber in eine sehr flache goldene
Schale schüttet, oder in eine andere anquickungsfähige.
\begin{center}
\GaussFigure{o-001}{\begin{tikzpicture}[x=.0075cm,y=-.0075cm,line width=.55pt,line cap=round,line join=round]
\draw (123,490)--(136,26)--(147,38)--(164,52)--(178,50)--(193,66)--(210,95)--(227,120)--(238,127)--(250,118)--(263,132)--(274,144)--(295,126)--(318,105)--(334,90)--(343,94)--(369,81)--(391,71)--(402,63)--(412,77)--(432,64)--(449,56)--(460,64)--(489,40)--(479,503);
\draw (142,333)..controls (243,369) and (348,380)..(466,345)--(462,439)..controls (349,408) and (238,412)..(138,437)--cycle;
\draw (138,458)..controls (251,428) and (353,433)..(463,463)--(461,496)..controls (338,534) and (244,515)..(138,487)--cycle;
\begin{scope}
\clip (79,605)..controls (220,555) and (350,555)..(522,611)--(501,676)--(91,667)--cycle;
\foreach \y in {574,594,614,634,654,674}{\foreach \x in {65,87,...,535}{\draw[line width=.35pt] (\x,\y)--++(12,-11);}}
\end{scope}
\draw (79,605)..controls (220,555) and (350,555)..(522,611);
\draw (78,681)--(58,583)..controls (55,572) and (68,567)..(74,579)--(91,667)--(501,676)--(527,592)..controls (531,580) and (543,580)..(543,592)--(515,692)--cycle;
\begin{scope}
\clip (745,681)--(745,638)..controls (745,622) and (753,614)..(761,605)--(1182,605)..controls (1197,615) and (1204,629)..(1205,643)--(1205,681)--cycle;
\foreach \y in {614,634,654,674,694}{\foreach \x in {731,753,...,1220}{\draw[line width=.35pt] (\x,\y)--++(12,-11);}}
\end{scope}
\draw (761,605)--(1182,605);
\draw (731,695)--(730,642)..controls (730,613) and (744,600)..(764,583)..controls (774,577) and (780,585)..(772,594)--(755,613)..controls (745,625) and (745,632)..(745,643)--(745,681)--(1205,681)--(1205,643)..controls (1204,626) and (1192,613)..(1173,594)..controls (1164,585) and (1175,575)..(1184,584)..controls (1207,605) and (1217,617)..(1217,646)--(1217,695)--cycle;
\node[font=\small,anchor=north] at (300,735) {Fig. 1.};
\node[font=\small,anchor=north] at (975,735) {Fig. 2.};
\end{tikzpicture}}
\end{center}
\noindent\hspace*{\parindent}Bei Gelegenheit jener Untersuchungen, die nicht wohl einen Auszug hier
zulassen, bin ich neulich auf ein neues mechanisches Grundprincip gekommen,
welches ich Ihnen doch anzeigen will. Bekanntlich verwandelt zwar schon
das Princip der virtuellen Geschwindigkeiten die ganze Statik in eine mathematische
Aufgabe, und durch d’\textsc{Alemberts} Princip für die Mechanik ist diese
wieder auf die Statik zurückgeführt. Es liegt daher in der Natur der Sache,
dass es kein neues Grundprincip geben kann, das nicht der Materie nach in
jenen beiden enthalten und aus ihnen abzuleiten wäre. Inzwischen scheint
mir doch durch diesen Umstand nicht jedes neue Grundprincip werthlos zu
werden. Das Princip der virtuellen Geschwindigkeiten ist allerdings unschätzbar,
allein mir deucht, es hat das Eigenthümliche, dass es sich den Beifall
erst bei näherer Bekanntschaft erwirbt, und dass es jedem, wenn er es zum
\textls[120]{erstenmahl kennen lernt}, den Eindruck von Verwunderung macht, dass die
Natur sich ein Gesetz aufgelegt hat, an dem man sein Creditiv gewiss
nicht gleich erkennt. Zweitens ist es zwar allerdings dem natürlichen historischen
Gange der Ausbildung der Wissenschaft selbst und der Ausbildung
des Individuums (Anfängers) ganz angemessen, dass die Statik der Mechanik
vorangehe, und diese auf jene begründet werde; aber aus einem \textls[120]{höhern}
Standpunkte betrachtet sollte es, meine ich, doch gerade umgekehrt sein,
indem die Statik nichts ist als ein ganz specieller Fall der Mechanik.

Ich finde nun, dass alles sich in ein höchst einfaches Gesetz zusammen\HistoricalHead{22}{L}{PHYSIK. BRIEFWECHSEL.}\SourceLeaf{27}fassen lässt, oder wenn Sie lieber wollen in zwei, indem ich Ein triviales
vorausschicke:
\par\noindent\hspace*{\parindent}1) Die Bewegung eines \textls[120]{freien} materiellen Punktes in jedem unendlich
kleinen Zeittheilchen ist aus den einzelnen Bewegungen, die er theils in Folge
der Trägheit nach seiner im Anfang des Zeittheilchens Statt findenden Geschwindigkeit
und Richtung, theils in Folge der einzelnen auf ihn einwirkenden
Kräfte haben wird, zusammengesetzt.
\par\noindent\hspace*{\parindent}2) Wenn die Bewegung eines Systems von materiellen Punkten nicht
frei, sondern durch gegenseitige Relationen oder durch äussere Hindernisse
beschränkt ist, so liegen die Plätze, wo sie nach einem unendlich kleinen
Zeittheilchen wirklich sich befinden, denen, wo sie [sich] in Folge einer freien
Bewegung befinden müssten, \textls[120]{so nahe wie möglich}. Dies so nahe wie
möglich ist gerade eben so zu verstehen, wie bei der Darstellung von Erfahrungen,
die zufällige Fehler involviren. Nemlich: Es sein \(m,m',m''\) u.s.w.
die materiellen Punkte; \(p,p',p''\) u.s.w. die Plätze des Raums, wo sie zu Anfang
eines unendlichkleinen Zeitraums sich befinden; \(q,q',q''\) u.s.w. die Plätze,
wo sie sich am Ende des Zeitraums befinden würden, falls sie sich alle frei
bewegen könnten; \(r,r',r''\) u.s.w. die Plätze, wo sie sich am Ende des Zeitraums
wirklich befinden; \(R,R',R''\) u.s.w. \textls[120]{indefinite} Plätze, wo sie sich
unbeschadet der beschränkenden Bedingungen gleichzeitig befinden können
(so dass \(p,p',p''\) u.s.w. wie auch \(r,r',r''\) u.s.w. sich unter dem allgemeinen
\(R,R',R''\) u.s.w. befinden, nicht aber \(q,q',q''\) u.s.w.); dann ist das Aggregat
\[
 m(qr)^2+m'(q'r')^2+m''(q''r'')^2+\text{u.s.w.}
\]
\noindent ein Minimum, d. i. das kleinste aus allen
\[
 m(qR)^2+m'(q'R')^2+m''(q''R'')^2+\text{u.s.w.}
\]

Dieser vollkommene Parallelismus zwischen den Auswegen, welche einerseits
die Natur und andererseits der rechnende Geometer — jedes bei seinem
eigenthümlichen Geschäft — in Collisionsfällen einschlagen, hat mir viel Vergnügen
gemacht. Es bedarf keiner Bemerkung, dass im Fall des Gleichgewichts
\[
 m(qp)^2+m'(q'p')^2+m''(q''p'')^2+\text{u.s.w.}
\]
\noindent selbst das Minimum ist.
\par\noindent\makebox[\textwidth][s]{.\hfill .\hfill .\hfill .\hfill .\hfill .\hfill .\hfill .\hfill .\hfill .\hfill .\hfill .\hfill .\hfill .\hfill .\hfill .\hfill .\hfill .\hfill .\hfill .\hfill .\hfill .\hfill .\hfill .\hfill .\hfill .\hfill .}
\nopagebreak[4]\begin{center}\rule{.25\textwidth}{.35pt}\end{center}
\par\endgroup

%% ---- begin parts/letter_B1_028.tex (inlined; the line after its last line continues the line that input it)
\par\begingroup\par\Needspace{13\baselineskip}\SourceLeaf{28}\NoSourceHead
\begin{center}
[B.]\\[.8em]
[MAASS UND MESSEN.]\\[1.3em]
[1.]\\[.7em]
\textsc{Gauss} an \textsc{Olbers}. [Göttingen, 8. Dezember 1817].
\par\medskip\rule{.78\textwidth}{.35pt}\par
{\small [\textsc{Wilhelm Olbers}, Sein Leben und seine Werke, II, 1, 1900, S. 674, 675.]}\par
\rule{.78\textwidth}{.35pt}
\end{center}\nopagebreak[4]
\noindent .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .
\par\noindent\hspace*{\parindent}Gleichfalls sehr interessant ist mir die Aussicht einer vielleicht allgemeinen
Einführung des französischen Maasssystems. Höchst bequem finde
ich dieses System und ich bediene mich desselben gern überall, und glaube,
dass alles oder das Meiste, was man gegen allgemeine Einführung gesagt hat,
auf Vorurtheilen beruhet. Nur bei den allerfeinsten Messungen, glaube ich,
entstehen grosse Inconvenienzen aus der Einführung eines \textls[120]{natürlichen} Maasssystems,
und man muss daneben immer irgend ein Maassindividuum haben.
Wenn z. B. im Jahr 1900 in irgend einem Welttheile eine neue Gradmessung
ausgeführt wird, so darf man den Werth des Grades nicht nach Meters angeben,
weil jede Gradmessung direct oder indirect den Zweck hat, den Meter
zu suchen; giebt man ihn nach Meters an, so bedeutet der Meter nicht
\(\frac{1}{10000000}\) Erdquadrant, sondern die Länge desjenigen Stückes Eisen, bei der
und der Temperatur, welche man im Jahr NN dafür hielt, und an dem Ort
NN in dieser Meinung deponirte. Es ist also ein nie aufhörendes Schwanken.
\par\noindent .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .
\par\endgroup

%% ---- begin parts/letter_B2_029a.tex (inlined; the line after its last line continues the line that input it)
\par\begingroup\par\Needspace{10\baselineskip}\SourceLeaf{29}\HistoricalHead{24}{L}{PHYSIK. BRIEFWECHSEL.}
\begin{center}
[2.]\\[.7em]
\textsc{Gauss} an \textsc{Bessel}. Göttingen, 1. April 1827.
\par\medskip\rule{.78\textwidth}{.35pt}\par
{\small [Briefwechsel zwischen \textsc{Gauss} und \textsc{Bessel}, Berlin 1880, S. 470.]}\par
\rule{.78\textwidth}{.35pt}
\end{center}\nopagebreak[4]
\noindent .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .
\par\noindent\hspace*{\parindent}Mit ungemein grossem Interesse habe ich die mir mitgetheilten Nachrichten
über Ihre Pendelversuche gelesen. Wie gross ist doch die Schwierigkeit,
sich der absoluten Grösse einer Constante, die die Naturphaenomene
enthalten, zu versicheren! Solange wir dies nicht können, nemlich nicht mit
derselben Schärfe können, scheint es mir höchst unpassend, ein Naturmaass
\textls[120]{ins Leben einführen zu wollen}, und \textls[120]{so lange müssen} alle unsere Maasse
von einem Irgendwo deponirten Individuum abhängig bleiben. Der \textls[120]{französische}
Meter \textls[120]{sollte} ein Naturmaass seyn; allein er hörte auf, es zu seyn,
sobald man festsetzte, er solle \(493^{\mathrm{l}}{,}296\) etc. seyn; von dem Augenblick an
war er ein eben so willkürliches Maass, wie jedes andere, man hat dadurch
die Zahl der willkürlichen Maasse bloss um eins vermehrt, und man hätte
voraussehen können, dass die Zeit kommen würde (wie in \textsc{Puissant} \textit{Instruction
sur l’usage des tables de projection}, 1821, pag. 47), der Erdquadrant sey \textls[120]{nicht}
10000000 Meter sondern 10000724 Meter. Um so grössere Sorgfalt sollte
man aber auf die Conservation der gebrauchten Maasse bei Gradmessungen
und Pendellängen wenden.
\par\noindent .\ .\ .\ .\ .\hspace{.75em} .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .
\par\endgroup
%% ---- begin parts/letter_B3_029b_031a.tex (inlined; the line after its last line continues the line that input it)
\begingroup\par\Needspace{10\baselineskip}\SourceLeaf{29b}\HistoricalHead{24}{L}{PHYSIK. BRIEFWECHSEL.}
\begin{center}
[3.]\\[.7em]
\textsc{Gauss} an \textsc{Schumacher}. Göttingen, 23. April 1836.
\par\medskip\rule{.78\textwidth}{.35pt}\par
{\small [Briefwechsel zwischen \textsc{Gauss} und \textsc{Schumacher}, III, Altona 1860, S. 51.]}\par
\rule{.78\textwidth}{.35pt}
\end{center}\nopagebreak[4]
\noindent .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .
\par\noindent\hspace*{\parindent}Da Sie selbst an Ihrer Waage keine Libelle angebracht haben (auch
nach Ihren Mittheilungen in der That keiner bedürfen), so ist Ihnen vielleicht
nicht uninteressant, wenn ich auf einen, wie mir deucht, wesentlichen Umstand,
in Beziehung auf Verbindung der Libelle mit der Waage, aufmerksam \HistoricalHead{25}{R}{GAUSS AN SCHUMACHER.}\SourceLeaf{30}mache. Sollten Sie denselben schon früher in Erwägung genommen haben,
so bitte ich das folgende zu überschlagen und zu entschuldigen.

Findet eine solche Verbindung Statt, und entspricht also einer auch nur
äusserst wenig veränderten Neigung des Waagbalkens eine \textls[120]{vergleichungsweise}
beträchtliche Verrückung der Blase, so entsteht dadurch eine \textls[120]{erhebliche
Veränderung des Moments}; die Waage bekommt dadurch also
selbst eine vergrösserte Empfindlichkeit, die leicht so sehr vergrössert werden
kann, dass sie ganz umschlägt, oder gar kein stabiles Gleichgewicht mehr
möglich ist. Natürlich werden Sie mir nicht entgegensetzen, dass bei dem
so geringen Gewicht der Luftblase eine Veränderung ihres Moments ganz
unmerklich sein müsse; denn genau betrachtet ist es nicht das Moment des
Luftkörpers, sondern eines gleich grossen Spiritusvolumens, von dem hier die
Rede ist.

\noindent\begin{minipage}[t]{.69\textwidth}\setlength{\parindent}{1.2em}\indent
Wenn nemlich die Blase von \(A\) nach \(B\) fortgerückt
ist, so ist nicht das Product \(AB\times\) Gewicht der Luft
in der Blase das worauf es ankommt, sondern dieses
\end{minipage}\hfill
\begin{minipage}[t]{.28\textwidth}\vspace{-1.4ex}\centering
\GaussFigure{o-002}{\begin{tikzpicture}[x=.0048cm,y=-.0048cm,line width=.5pt,line cap=round]
\begin{scope}
\clip (32,72)--(115,72)..controls (138,128) and (214,128)..(245,72)--(376,72)..controls (407,128) and (468,128)..(499,72)--(592,72)--(592,283)--(32,283)--cycle;
\foreach \y in {76,96,...,296}{\foreach \x in {22,44,...,616}{\draw[line width=.3pt] (\x,\y)--++(12,-11);}}
\end{scope}
\draw (32,72) rectangle (592,283);
\draw (115,72)..controls (138,128) and (214,128)..(245,72);
\draw (376,72)..controls (407,128) and (468,128)..(499,72);
\node[anchor=south,font=\small] at (180,66) {\(A\)};
\node[anchor=south,font=\small] at (438,66) {\(B\)};
\end{tikzpicture}}
\end{minipage}\par\noindent
Gewicht mag man ganz ignoriren und nur bedenken, dass durch jene Veränderung
so viel Spiritus als vorher in \(B\) war, nach \(A\) gekommen ist. Eine solche
Momentsveränderung ist aber wie gesagt vergleichungsweise etwas sehr beträchtliches.
Es wird dadurch ceteris paribus um so leichter das Umschlagen
(also völlige Unbrauchbarkeit der Waage in diesem Zustande) erfolgen,
\par\noindent\hspace*{\parindent}1) je empfindlicher die Waage ohne Libelle für sich war,
\par\noindent\hspace*{\parindent}2) je kleiner ihre Belastung,
\par\noindent\hspace*{\parindent}3) je empfindlicher (kleinkrümmiger) die Libelle,
\par\noindent\hspace*{\parindent}4) je grösser die Blase.
\par\noindent\hspace*{\parindent}Es folgt hieraus, dass jenes Mittel zwar bei Waagen für grosse Belastung
(z. B. à 50 {℔}) herrliche Dienste thun kann. Soll aber eine Libelle bei einer
Waage für geringe Belastungen angewandt werden, so darf jene nicht sehr
empfindlich sein, muss eine kleine Blase haben, und die übrige Einrichtung
der Waage muss so sein, dass sie vor Anbringung der Libelle nur sehr geringe
Empfindlichkeit hat. Bei meiner eignen Waage, obgleich gerade ihre
Empfindlichkeit zu klein ist, bringt\ doch das Anbringen der kleinsten und \HistoricalFoot{XI{\scriptsize 1}.}{4}\HistoricalHead{26}{L}{PHYSIK. BRIEFWECHSEL.}\SourceLeaf{31}am wenigsten empfindlichen Libellenröhre, über die ich disponiren kann, und
trotz der sehr kleinen Blase, noch selbst bei Belastung mit 500 Grammen in
jeder Schale die Waage zum Ueberschlagen. (Ich hatte die Libelle unter
dem Waagbalken angebracht; \textls[120]{darüber}, ist natürlich das Umschlagen noch
\textls[120]{leichter}.) Da nun ohnehin die Blase durch Temperaturveränderung im Lauf
des Geschäfts sich ändern kann, und jede Aenderung der Blase auch den
Ausschlagswerth ändern muss, so ist mir noch zweifelhaft, ob bei Waagen
für mässige Belastung das Anbringen einer Libelle überhaupt zu rathen ist.
Jedenfalls würde es sehr schwierig sein, die Einrichtung so zu treffen, dass
man die Waage à deux mains, heute mit, morgen ohne Libelle brauchen
könnte.\quad .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .
\par\endgroup
%% ---- begin parts/letter_B4_031b_032a.tex (inlined; the line after its last line continues the line that input it)
\begingroup\par\Needspace{10\baselineskip}\SourceLeaf{31b}\HistoricalHead{26}{L}{PHYSIK. BRIEFWECHSEL.}
\begin{center}
[4.]\\[.7em]
\textsc{Gauss} an \textsc{Schumacher}. Göttingen, 14. Mai 1836.
\par\medskip\rule{.78\textwidth}{.35pt}\par
{\small [Briefwechsel zwischen \textsc{Gauss} und \textsc{Schumacher} III, Altona 1860, S. 57, 58.]}\par
\rule{.78\textwidth}{.35pt}
\end{center}\nopagebreak[4]
\noindent .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .
\par\noindent\hspace*{\parindent}Kann ich es demnächst möglich machen, so würde es mir sehr erwünscht
sein, wenn die Waage ganz hier bleiben könnte, obwohl ich in diesem Augenblick
hierüber noch nichts bestimmt sagen kann. Sehr lieb würde es mir
aber in diesem Fall sein, wenn die Waagebalken eine Eintheilung, wenn auch
nicht in einzelne Millimeter, doch etwa von 5 zu 5, oder von 10 zu 10 Millimeter
hätten. Würden solche durch die Art der Striche kenntlich gemacht,
z. B. dass etwa von 50 zu 50 Millimeter in die Augen fallende Unterschiede
das Zählen erleichtern, so könnten gravirte Zahlen wegbleiben, die ohnehin
sich wohl nicht mehr gut anbringen lassen. Der Vortheil, eine Eintheilung
zu besitzen, ist besonders, dass man von dem Besitz sehr scharfer ganz kleiner
Gewichtssätze unabhängig wird. Herr Prof. \textsc{Weber} hat in diesen Tagen
einen nur sehr rohen Versuch an einem hölzernen Waagbalken gemacht, den
er auf einer Theilmaschine getheilt, an die Theilungsstellen Nadeln eingefügt
hat, worüber mit Coconfäden ein etwa \(\frac{1}{3}\) Gramm schweres Laufgewicht gehängt,
und die Ausschläge wurden nach dem Reflexionsprincip (wie bei meinen
Magnetometern) mit einem Fernrohr an dem Spiegelbilde einer verticalen Scale \HistoricalHead{27}{R}{GAUSS AN SCHUMACHER.}\SourceLeaf{32}aus einem Spiegel, der am Waagbalken befestigt war, beobachtet. Hier zeigte
sich die Wirkung des veränderten Moments, je nachdem das Laufgewicht von
einer oder von einer andern Nadel hing etc., mit äusserster Regelmässigkeit
fortschreitend, so dass Veränderungen, die (bei Belastung von \(\frac{1}{2}\) Kilogramm
in jeder Schale) nur dem Auflegen eines kleinen Bruchs eines Milligramms
in der Schale äquivalirten, mit Sicherheit zu erkennen waren, obgleich das
Ganze noch gar nicht einmahl gegen Luftzug durch einen Kasten geschützt
war, sondern frei hing.

Ohne Herrn \textsc{Repsolds} Waage gesehen zu haben, kann ich freilich nicht
beurtheilen, welche Schwierigkeiten der Anbringung einer Eintheilung etwa
im Wege stehen können. Schwerlich wird der Waagebalken Metall für Eine
einzige gerade Linie darbieten, dann würde man freilich zufrieden sein müssen
\begin{center}
\GaussFigure{o-003}{\begin{tikzpicture}[x=.008cm,y=-.008cm,line width=.6pt,line cap=round]
\draw (195,712)--(339,604)--(491,713)--(340,826)--cycle;
\draw (188,705)--(204,717) (219,680)--(234,692) (248,660)--(263,672) (276,639)--(291,651) (304,617)--(319,629);
\draw (358,628)--(374,616) (387,648)--(403,636) (414,668)--(430,656) (444,690)--(460,678) (472,712)--(488,700);
\node at (640,713) {oder besser};
\draw (789,713)--(934,600)--(1089,708)--(942,825)--cycle;
\draw (805,737)--(821,725) (833,758)--(849,746) (860,779)--(876,767) (887,800)--(903,788) (914,821)--(930,809);
\draw (949,809)--(965,821) (977,787)--(993,799) (1006,765)--(1022,777) (1034,742)--(1050,754) (1062,720)--(1078,732);
\end{tikzpicture}}
\end{center}
\noindent zwei gebrochene gerade Linien zu haben, wo man dann suchen muss den
stumpfen Winkel zwischen beiden Linien anderweitig auszumitteln. Ist aber
Anbringung einer brauchbaren Theilung nicht praktikabel, so muss ich freilich
darauf (i. e. auf die Theilung) renonciren, und sehen, wie ich mir auf andere
Weise helfe, etwa durch Anbringung einer Scale auf einem polirten Glasstreifen
hinter der Waage.\quad .\ .\ .\ .
\par\endgroup
%% ---- begin parts/letter_B5_032b_034a.tex (inlined; the line after its last line continues the line that input it)
\begingroup\par\Needspace{10\baselineskip}\SourceLeaf{32b}\HistoricalHead{27}{R}{GAUSS AN SCHUMACHER.}
\begin{center}
[5.]\\[.7em]
\textsc{Gauss} an \textsc{Schumacher}. Göttingen, 1. Julius 1836.
\par\medskip\rule{.78\textwidth}{.35pt}\par
{\small [Briefwechsel zwischen \textsc{Gauss} und \textsc{Schumacher} III, Altona 1860, S. 83, 84.]}\par
\rule{.78\textwidth}{.35pt}
\end{center}\nopagebreak[4]
\noindent\hspace*{\parindent}Bei \textsc{Olufsens} Wägungen in Ihrem J[ahr] B[uch, 1836, S. 244 ff.] habe ich
den M[ittleren] F[ehler] Einer Wägung \(=0^{\mathrm{P}}{,}119=0^{\mathrm{mgr.}}{,}565\); die gegen\HistoricalFoot{}{4\textsuperscript{*}}\HistoricalHead{28}{L}{PHYSIK. BRIEFWECHSEL.}\SourceLeaf{33}wärtigen 6 würden, obgleich die Belastung nicht einmahl halb so gross ist,
etwa \(0^{\mathrm{mgr.}}{,}8\) geben! Ist nun die Pariser Waage so viel besser\textsuperscript{*})\begingroup\GaussNewcommand{\thefootnote}{}\footnotetext{\textsuperscript{*}) Ich setze jedoch nicht in Abrede, dass der M. F. aus so wenigen Wägungen gar nicht mit Sicherheit bestimmt werden kann.}\endgroup, oder handelt
es sich um einen mir noch entgangenen Umstand in der Behandlung? Ich
brauche wohl nicht zu sagen, dass ich die Operation mit äusserster Vorsicht
mache, namentlich
\begin{list}{}{\setlength{\leftmargin}{2.5em}\setlength{\labelwidth}{1.3em}\setlength{\labelsep}{.4em}\setlength{\itemsep}{0pt}\setlength{\parsep}{0pt}\setlength{\topsep}{0pt}}
\item[1)] wird die Waage, oder der Tisch, worauf sie steht, gar nicht von der
Sonne beschienen, oder von irgend einer unregelmässigen Wärmequelle
benachbart.
\item[2)] Abheben und Aufsetzen der Gewichte geschieht sehr vorsichtig mit
einer Gabel, während die Waage gestützt ist.
\item[3)] Hinauf- und Herunterschrauben der Stütze mache ich \textls[120]{sehr} langsam.
\item[4)] Thüren, sowohl der Waage als des Zimmers, natürlich auch Fenster
sind verschlossen.
\item[5)] Ich beobachte in einem \textls[120]{andern} Zimmer mit Fernrohr, wozu ich mir
eine ganz bequeme Einrichtung getroffen habe (Entfernung etwa 20
p[ariser] Fuss).
\end{list}
\par\noindent\hspace*{\parindent}Bis jetzt sehe ich nun keinen andern Erklärungsgrund als folgende:
\begin{list}{}{\setlength{\leftmargin}{2.5em}\setlength{\labelwidth}{1.3em}\setlength{\labelsep}{.4em}\setlength{\itemsep}{0pt}\setlength{\parsep}{0pt}\setlength{\topsep}{0pt}}
\item[1)] Die nach der Aushebung wieder gesenkte Waage kommt nicht in absoluter
Schärfe wieder auf die nämliche Stelle der Agatplatte; dies
kann freilich nur insofern einen Unterschied machen, als die Agatfläche
kein \textls[120]{vollkommenes Planum} ist (selbst eine Inclination,
wenn jene wirklich ein Planum ist, könnte \textls[120]{keinen} Unterschied
machen), und \textls[120]{vollkommen} ist freilich kein Menschenwerk.
\item[2)] Mehr Wahrscheinlichkeit hat aber wohl eine zweite Ursache: die
beiden Tragstücke setzen sich beim Niederlassen nicht in absoluter
Schärfe wieder auf die nemlichen Stellen der beiden äussern Schneiden.
Dies macht aber einen Unterschied, wenn die Schneiden nicht absolut
genau gerade, mit der mittlern Schneide parallele Linien sind, und
selbst eine \textls[120]{sehr kleine} Abweichung in dieser Beziehung könnte doch
wohl im vorliegenden Fall merklich werden. Das Mittel, welches (wie
schon gesagt, nach \textsc{Webers} Autorität) die Künstler zu diesem Zweck \HistoricalHead{29}{R}{GAUSS AN SCHUMACHER.}\SourceLeaf{34}anwenden, ist doch wahrlich nur ein sehr rohes, und man muss sich
daher fast wundern, dass demungeachtet die Waagen noch so viel
leisten. Ich habe mir die Sache etwas hin und her überlegt, und
möchte für das durchschlagendste Prüfungsmittel halten, wenn man
die Einrichtung träfe, dass jene Drahtstücke \textls[120]{behuf der Prüfung}
zuerst einen beträchtlichen Spielraum längs der Schneide hätten, indem
man sie z. B. \textls[120]{einmahl} weit nach vorne, und dann auch weit nach
hinten zu aufliegen lassen könnte, und so lange corrigirte, bis bei
beiden Auflagen kein merklich verschiedenes Resultat käme, nachher
aber, für den wirklichen Gebrauch, den Spielraum in sehr enge
Grenzen einschlösse. Was ist Ihre Meinung darüber?\quad .\ .\ .\ .\ .\ .\ .\ .\ .
\end{list}
\HistoricalHead{29}{R}{GAUSS AN SCHUMACHER.}
\par\endgroup
%% ---- begin parts/letter_B6_034b.tex (inlined; the line after its last line continues the line that input it)
\begingroup\par\Needspace{10\baselineskip}\SourceLeaf{34b}\HistoricalHead{29}{R}{GAUSS AN SCHUMACHER.}
\begin{center}
[6.]\\[.7em]
\textsc{Gauss} an \textsc{Schumacher}. Göttingen, 12. Julius 1836.
\par\medskip\rule{.78\textwidth}{.35pt}\par
{\small [Briefwechsel zwischen \textsc{Gauss} und \textsc{Schumacher} III, Altona 1860, S. 87.]}\par
\rule{.78\textwidth}{.35pt}
\end{center}\nopagebreak[4]
\noindent .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .
\par\noindent\hspace*{\parindent}Hätte ich übrigens eine neue Waage machen zu lassen, so würde ich
wie eine Verbesserung betrachten, wenn die Tragstücke (woran die Schalen,
oder genauer die Haken mit den Schalen hängen) in ihrem unteren Oehr
eine ziemlich scharfe (dem Waagebalken parallele) \textls[120]{Schneide} hätten, während
sie jetzt abgerundet sind. Dies würde bewirken, dass die beiden äussern
Schneiden immer an denselben Stellen trügen. So wie die Sache jetzt ist,
wird bei einiger Drehung der Schalen mit den Haken, zuweilen eine etwas
mehr nach vorne, zuweilen eine etwas mehr nach hinten liegende Stelle als
wahrer Tragepunkt zu betrachten sein, was insofern relevant ist, als man
nicht darauf rechnen kann, dass die drei Schneiden \textls[120]{genau} parallel und senkrecht
gegen den Waagebalken sind.\quad .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .
\par\endgroup

%% ---- begin parts/letter_B7_035a.tex (inlined; the line after its last line continues the line that input it)
\par\begingroup\par\Needspace{10\baselineskip}\SourceLeaf{35}\HistoricalHead{30}{L}{PHYSIK. BRIEFWECHSEL.}
\begin{center}
[7.]\\[.7em]
\textsc{Gauss} an \textsc{Schumacher}. Göttingen, 24. Julius 1836.
\par\medskip\rule{.78\textwidth}{.35pt}\par
{\small [Briefwechsel zwischen \textsc{Gauss} und \textsc{Schumacher} III, Altona 1860, S. 100.]}\par
\rule{.78\textwidth}{.35pt}
\end{center}\nopagebreak[4]
\noindent .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .
\par\noindent\hspace*{\parindent}Eine Hauptabweichung bei meiner Wägungsart von der gewöhnlichen
ist, dass ich \textsc{Bordas} Manier habe fahren lassen. Ich begreife in der That
nicht, warum man sich an diese gehalten hat, in den Fällen, wo man die
grösste Genauigkeit verlangt, also \textls[120]{oft} wiederhohlte Wägungen macht. Es ist
sehr klar, dass wenn Sie gar nicht tariren, sondern die beiden zu vergleichenden
Gewichte auf den Schalen umtauschen, ihre Ungleichheit einen doppelt
so grossen Ausschlag gibt, wie bei \textsc{Bordas} Art, und dass man also mit einer
gegebenen Waage bei meiner Wägungsart mit 20 Wägungen gerade eben so
weit kommt, wie mit 80 Wägungen nach \textsc{Bordas} Art (eine doppelt so scharfe
Operation hat nemlich bekanntlich das 4fache Gewicht). Welch enormer Gewinn!
Freilich müssen noch einige Nebenumstände dabei berücksichtigt werden
(die zu erwähnen hier zu weitläuftig sein würde), die aber nicht die geringste
Schwierigkeit haben. Bei 32 Wägungen des {℔}, die ich nach \textls[120]{dieser} Art
gemacht habe, war der mittlere Fehler \textls[120]{Einer} Wägung nur 0,2 Milligramm,
und es ist mir noch keine einzige vorgekommen, die ein halbes Milligramm
vom Mittel differirt hätte.\quad .\ .\ .\ .\ .\ .\ .
\par\endgroup
%% ---- begin parts/letter_B8_035b_037.tex (inlined; the line after its last line continues the line that input it)
\begingroup\par\Needspace{10\baselineskip}\SourceLeaf{35b}\HistoricalHead{30}{L}{PHYSIK. BRIEFWECHSEL.}
\begin{center}
[8.]\\[.7em]
\textsc{Gauss} an \textsc{Schumacher}. Göttingen, 4. Februar 1837.
\par\medskip\rule{.78\textwidth}{.35pt}\par
{\small [Briefwechsel zwischen \textsc{Gauss} und \textsc{Schumacher} III, Altona 1860, S. 142, 143.]}\par
\rule{.78\textwidth}{.35pt}
\end{center}\nopagebreak[4]
\noindent .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .
\par\noindent\hspace*{\parindent}In Beziehung auf die Waagen von der gewöhnlichen Einrichtung mit drei
Schneiden, möchte ich mir wohl noch Ihre und eventuell Herrn \textsc{Repsolds}
Belehrung über einen Umstand ausbitten, den ich geneigt bin für sehr wichtig,
und wie eine Hauptursache [anzusehen], warum bei sonst vortrefflichen Waagen
die \textls[120]{wiederhohlten} Wägungen oft viel grössere Unterschiede geben, als man \HistoricalHead{31}{R}{GAUSS AN SCHUMACHER.}\SourceLeaf{36}nach den regelmässigen Schwingungen und der Schärfe, womit sich jedesmal
deren Mittel bestimmen lässt, erwarten sollte.

Diese ist der \textls[120]{Parallelismus der Schneiden}. Fehlt daran etwas, so
wird daraus, dass nach dem Auslösen das Tragstück\textsuperscript{*})\begingroup\GaussNewcommand{\thefootnote}{}\footnotetext{\begin{minipage}{.94\linewidth}\noindent\begin{minipage}[t]{.80\linewidth}\vspace{0pt}\textsuperscript{*}) So nenne ich die Stahlplatte, die auf der Schneide schwebt. Hat
dieses Stück einen bei den Künstlern recipirten Namen, so verbinden Sie
mich \textls[120]{sehr} durch Anzeige desselben.\end{minipage}\hfill
\begin{minipage}[t]{.17\linewidth}\vspace{0pt}\centering
\GaussFigure{o-004}{\begin{tikzpicture}[x=.0023in,y=-.0023in,line width=.55pt,line cap=round,line join=round]
\draw (30,30)--(280,37)--(280,75)--(50,68)--(50,190)
 .. controls (52,252) and (88,279) .. (128,306)
 .. controls (171,334) and (215,355) .. (220,398)
 --(204,400)
 .. controls (201,369) and (157,345) .. (119,320)
 .. controls (68,291) and (31,248) .. (30,188)--cycle;
\draw (221,73)--(205,134)--(238,134)--cycle;
\draw (212,408) circle [radius=10];
\draw (189,421) .. controls (192,402) and (215,389) .. (228,409)
 .. controls (248,433) and (217,453) .. (203,471)
 .. controls (188,496) and (200,503) .. (215,498)
 .. controls (226,513) and (235,503) .. (239,486);
\draw (192,547)--(205,507)
 .. controls (212,482) and (223,493) .. (225,518)--(233,552);
\end{tikzpicture}}\end{minipage}\end{minipage}}\endgroup\ sich nie wieder \textls[120]{genau
so} wie vorher, auflegt, ein abgeändertes Moment, also ein anderes Resultat
erfolgen.

Die \textls[120]{gewöhnlichen} Mittel, womit die Mechanici solchen Parallelismus
prüfen, sind aber meiner Meinung nach sehr roh. \textsc{Weber} und \textsc{Meierstein}
sagen mir, dass sie bloss längs den Schneiden nach Einem entfernten Object
visiren, und daraus auf etwaige Divergenz schliessen. Ich würde dem Augenmaass
keinen Vorwurf machen, wenn man bei einem so rohen Verfahren über
einen Grad fehlte.

Es ist mir so, als hätten Sie mir schon voriges Jahr einmahl über diesen
Umstand geschrieben und gesagt, dass \textsc{Repsold} diesen Parallelismus durch
Messung der Distanzen der Schneiden prüfte. Ich habe alle Ihre aufbewahrten
Briefe vom vorigen Jahre wieder durchgemustert, kann aber die betreffende
Stelle nicht wieder finden. Vielleicht ist der Brief bei mir verlegt oder verloren.
Jedenfalls verstehe ich die Art, wie die Messungen, und mit welchen
Mitteln sie gemacht sind, so noch nicht. Ich bitte recht dringend, mir
darüber vollständigen Aufschluss zu geben.

Ich bin nemlich vor 8 Tagen auf eine eigenthümliche Methode gekommen,
solchen Parallelismus zu prüfen. Um sie \textls[120]{genau} auszuführen, muss ich erst
einiges dazu machen lassen. Ein roher Versuch gab mir aber an \textsc{Repsolds}
Waage eine Divergenz von \(\tfrac{1}{4}\) Grad zwischen der mittleren und linken Schneide.
Unter Anwendung der gehörigen Vorkehrungen glaube ich diese Grösse auf
einen kleinen Bruchtheil Einer Minute bestimmen zu können.

Ich würde gern geneigt sein mein Verfahren, sobald ich etwas reifere \HistoricalHead{32}{L}{PHYSIK. BRIEFWECHSEL.}\SourceLeaf{37}Versuche damit gemacht habe, in unsern g[elehrten] A[nzeigen] bekannt zu
machen. In der Societät habe ich vor 8 Tagen, bei Gelegenheit einer Vorlesung
von \textsc{Weber} über Waagen von verschiedenen neuen Einrichtungen, einen
Vortrag gehalten. Allein ich möchte gern vorher die Mittel, deren \textsc{Repsold}
sich bedient, vollständig kennen.\quad .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .
\par\endgroup

%% ---- begin parts/letter_C1_038_039.tex (inlined; the line after its last line continues the line that input it)
\par\begingroup\par\Needspace{13\baselineskip}\SourceLeaf{38}\NoSourceHead
\begin{center}
[C.]\\[.8em]
[NACHWEIS DER ERDROTATION.]\\[1.2em]
[1.]\\[.7em]
\textsc{Gerling} an \textsc{Gauss}. Marburg, 31. December 1851.
\end{center}\nopagebreak[4]
\noindent .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .
\par\noindent\hspace*{\parindent}\{Der zweite Gegenstand waren die Pendel-Beobachtungen hinsichtlich der
\textsc{Foucault}schen Beobachtungen. Die Thatsache an sich war hier an meinem
langen Pendel natürlich gleich constatirt, und ich ärgerte mich nur, dass ich
nicht schon 1842 gleich zwei Visire angebracht hatte; damals, wo ich viele
präparatorische Versuche (mit \textsc{Börsch}, der dann gleich abging) machte, liess
ich das Pendel im Meridian schwingen und beobachtete im ersten Vertical.
Hätte ich zugleich ein Visir im Meridian angebracht, so würde ich die fragliche
Abweichung damals schon bemerkt haben (die ja auch vor 150 Jahren
im Fallen schon in Italien gesehen ist, ohne dass jemand den Grund angab).

Nun habe ich mit \textsc{Knoblauch} zusammen zwar eine Menge von Beobachtungen
gemacht in meinem Verliess (während \textsc{Knobl.} in einer Kirche
noch ein zweites Pendel vorgerichtet, dem Publicum gezeigt und grösstentheils
durch seinen Bedienten hat beobachten lassen). Ich habe aber zu
dieser Art von Beobachtungen, wo man so nahe dabei ist, nie ein rechtes
Zutrauen gehabt, und habe deshalb nichts dagegen, diese Art von Beobachtung
aufzugeben, wozu \textsc{Knobl.} Lust zu haben scheint, weil er seit Ende August
nie mehr mit in den Keller gewollt, und wiederholt geklagt hat, dass das
jetzt Beobachtungen geworden, mit denen sich jedermann schon abgegeben. \HistoricalFoot{XI1.}{5}\HistoricalHead{34}{L}{PHYSIK. BRIEFWECHSEL.}\SourceLeaf{39}Dagegen habe ich eine andere, meine ursprüngliche Beobachtungsweise für
die bessere Jahreszeit, und für den zu hoffenden Fall, dass ich unter meinen
Zuhörern einen tauglichen Helfer finde, oder dass endlich mein 10jähriges
Sollicitiren um einen verpflichteten Gehülfen erhört wird, vorbereitet. — Ich
habe nämlich in dem oberen Zimmer (etwa die Mitte der Länge) zwei Visire
und genaue Maassstäbe an den Wänden angebracht, wodurch also Gestalt
und Lage der Ellipse, sogar noch mit einer Controle für die Güte der Beobachtungen
sich ergeben muss. Dass nämlich die Ellipse hier \textls[120]{regelmässig}
entstehen muss, scheint mir klar schon aus meinen bisherigen Beobachtungen.
Dass sie gegen den Sinn der täglichen Bewegung regelmässig \textls[120]{gehen muss},
scheint mir auch klar. Inwiefern sich aber dies letztere durch Beobachtungen
nachweisen lässt, ist mir noch nicht deutlich. — Ebenso behauptet \textsc{Möbius}
\textls[120]{gesehen} zu haben, dass die Bewegung eine andere gewesen, wenn die erste
Anregung im Meridian gewesen, eine andere, wenn im ersten Vertical angeregt
war. \textsc{Knoblauch} behauptet, immer dasselbe \textls[120]{gesehen} zu haben, also das
Gegentheil von \textsc{Möbius}. — Möglich also, dass Nebenumstände sich dabei der
Haupterscheinung beimengen, und deshalb scheinen mir fernere Beobachtungen,
die aber erst zu Worte kommen, wenn die jetzigen tumultuarischen sich ausgetobt
haben, allerdings noch immer nützlich. — Ich habe m[eines] W[issens]
ziemlich fleissig gelesen, was darüber in den Zeitschriften vorgekommen, und
hat mir noch am meisten Befriedigung gewährt, was \textsc{Coombe} im Philosophical
magazine Juni II 1851\ sagt; auch \textsc{Dufour}\ scheint zu glauben, dass
solide Beobachtungen noch fehlen. Von \textsc{Secchi}s Beobachtungen habe ich seit
jener Notiz in den Astron. Nachr.\ nichts mehr gelesen. Aber bei allem
scheint mir noch immer eine klare Definition dessen zu fehlen, was bei der
s[o] g[enannten] Pendel-Ebene das eigentlich \textls[120]{bleibende} ist.\}
\par\noindent .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .
\par\endgroup

%% ---- begin parts/letter_C2_040.tex (inlined; the line after its last line continues the line that input it)
\par\begingroup\par\Needspace{10\baselineskip}\SourceLeaf{40}\HistoricalHead{35}{R}{GAUSS AN GERLING.}
\begin{center}
[2.]\\[.7em]
\textsc{Gauss} an \textsc{Gerling}. Göttingen, 17. Januar 1852.
\end{center}\nopagebreak[4]
\noindent .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .
\par\noindent\hspace*{\parindent}Es würde mich sehr freuen, wenn Sie Ihre Pendelschwingungsbeobb.
irgendwo ausführlich bekannt machen und dann zugleich eine historisch literarische
Zusammenstellung von allem \textls[120]{erheblichen}, was bisher darüber gearbeitet
ist, geben wollten. Ich habe nur hie und da einige dürftige Notizen
gesehen, bin also in der Sache nur wenig bekannt, und scheue die Mühe des
Zusammensuchens, oder vielmehr, es ist mir unmöglich, auf solches Zusammensuchen
Zeit zu verwenden. Es wollte mir scheinen, dass jede theoretische
Behandlung durchaus unbefriedigend sein müsse, wo nicht \textls[120]{der Hergang an
der Aufhängungsstelle} gründlich mit berücksichtigt wird, was nicht leicht
sein möchte, ausgenommen den einfachsten Fall, wo das Pendel oben mit
einer conischen Spitze auf einer harten Unterlage aufsitzt. Eine solche Spitze
ist aber im streng mathem[atischen] Sinn durch die Kunst nicht herzustellen.
Nehmen Sie zunächst anstatt der Spitze eine prismatische Schneide, so ist kein
Zweifel, dass wenn dieselbe eine gewisse Länge hat, die Schwingungen unverändert
in Einer unveränderl[ichen] Azimuthalebene geschehen werden. Fragt
sich nur, wenn man die Länge der Schneide immer kürzer nimmt, bei welcher
Länge derselben die Rotation der Erde die Wirkung haben wird, dass diese
Schneide an einem Ende sich in die Höhe hebt, so dass das Pendel eine
Zeitlang bloss auf dem andern Endpunkte der Schneide ruht?\textsuperscript{*})\begingroup\GaussNewcommand{\thefootnote}{}\footnotetext{\textsuperscript{*}) Denn eine Azimuthaländerung der Schwingung kann nur entweder auf diese Weise oder durch eine mit Reibung verbundene Schiebung der Schneide möglich werden. Es ist daher auch die Frage zu beantworten, oder vielmehr es ist die Hauptfrage, bei welcher Schneidenlänge die zur Schiebung nöthige Ueberwindung der Reibung möglich wird.}\endgroup\ Mir scheinen
die damit zusammenhängenden Probleme nicht ganz leicht, wenigstens ihre
Erledigung eines Zeitaufwandes bedürftig, welchen ich ihnen jetzt nicht widmen
kann.
\par\noindent .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .
\HistoricalFoot{}{5\textsuperscript{*}}
\par\endgroup

%% ---- begin parts/letter_C3_041a.tex (inlined; the line after its last line continues the line that input it)
\par\begingroup\par\Needspace{10\baselineskip}\SourceLeaf{41}\HistoricalHead{36}{L}{PHYSIK. BRIEFWECHSEL.}
\begin{center}
[3.]\\[.7em]
\textsc{Gerling} an \textsc{Gauss}. Marburg, 15. Februar 1852.
\end{center}\nopagebreak[4]
\noindent .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .
\par\noindent\hspace*{\parindent}\{Wegen des Pendels schreibe ich ein andermal, so Gott will, weitläuftiger.
Vor der Hand will ich nur die \textls[120]{sichere Thatsache} bemerken, dass ein \textls[120]{gehörig}
eingeklemmter Metalldraht die Kugel durch seine Torsion immer so
dreht, dass ihre eigenen Verticalkreise immer in ihren ursprünglichen Azimuthen
bleiben. Ich habe dieses in allen Azimuthen der Schwingungs-Ebene,
die sich mitunter 20, ja 30 Grad während der Versuche änderte, bewährt
gefunden.\}\quad .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .
\par\endgroup
%% ---- begin parts/letter_C4_041b_043a.tex (inlined; the line after its last line continues the line that input it)
\begingroup\par\Needspace{10\baselineskip}\SourceLeaf{41b}\HistoricalHead{36}{L}{PHYSIK. BRIEFWECHSEL.}
\begin{center}
[4.]\\[.7em]
\textsc{Gauss} an \textsc{Gerling}. Göttingen, 28. Februar 1852.
\end{center}\nopagebreak[4]
\noindent .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .
\par\noindent\hspace*{\parindent}Die mathematische Behandlung der Pendelschwingungen auf der rotirenden
Erde ist, wie Sie aus den A. N. wissen werden, von der Danziger Naturf. Gesellschaft
zum Gegenstande einer Preisfrage gemacht. Mir will das Programm
nicht recht gefallen. Erstlich ist die Frist zu kurz. Nicht jeder, der etwa
befähigt wäre, ist in solchem Maasse Herr seiner Zeit, um eine in keiner
Weise mechanische Arbeit so schnell zu vollenden, dass sie schon vor Ende
September d. J. eingesandt sein kann. Dann sieht man nicht bestimmt genug,
wieviel eigentlich gefordert wird. Wenn nur eine Behandlung, wie die \textsc{Lagrange}sche,
bloss unter Zusatz der Wirkungen der Erdrotation gefordert wird,
so lässt schon die \textsc{Plana}sche Arbeit nichts zu wünschen übrig, und enthält
so feine Mathematik, dass es leicht möglich wäre, dass ein gekrönter Bewerber,
der erst hinterher die \textsc{Plana}sche Arbeit kennen lernte, nur den
bittersten Aerger fühlte. Die \textsc{Plana}sche Abhandlung ist im 13. Bande der \HistoricalHead{37}{R}{GAUSS AN GERLING.}\SourceLeaf{42}Turiner Denkschriften 2. Serie enthalten. Ich habe \textsc{Weber} gebeten,
\textsc{Poggendorff} zu einer möglichst baldigen Uebersetzung für seine Annalen zu
veranlassen.

In Beziehung auf die Anstellung der Versuche habe ich auf eine andere
Methode gedacht, wobei das Reflexionsprincip benutzt werden kann. Ich bin
aber nach genauerer Ueberlegung davon zurückgekommen, das Pendel mit
einer konischen Spitze auf einer harten Fläche \(S\) aufsitzen zu lassen.

\noindent\begin{minipage}[t]{.74\textwidth}\vspace{0pt}\setlength{\parindent}{1.2em}\hspace*{\parindent}Ich denke mir, das Pendel hängt an einem eingeklemmten
Draht, der aber nur etwa 1 Zoll lang und an
seinem untern Ende in eine steife Stange encastrirt ist.
Diese Stange, von mässiger Stärke und Länge, trägt unten
das Gewicht, eine Kugel oder vielleicht noch besser eine
Linse mit horizontalem Aequator. Oben an der Stange ist
ein Planspiegel, dessen Ebne im Augenblick des freien Herabhängens
des Pendels vertical ist, und um die Ideen zu
fixiren im Meridian gedacht werden mag, die reflektirende
Fläche nach Ost gerichtet. Als eine Verbesserung würde
ich noch ansehen, den Spiegel nicht unmittelbar an der
\end{minipage}\hfill\begin{minipage}[t]{.23\textwidth}\vspace{0pt}\centering
\GaussFigure{o-005}{\begin{tikzpicture}[x=.004in,y=-.004in,line width=.55pt,line cap=round,line join=round]
\draw (113,353)--(112,276)
 .. controls (111,213) and (83,178) .. (49,155)
 .. controls (13,130) and (7,94) .. (24,56)
 .. controls (53,-2) and (196,-3) .. (231,49)
 .. controls (267,96) and (246,133) .. (213,157)
 .. controls (178,184) and (153,218) .. (151,277)
 --(150,357)--(144,347)--(139,350)--(136,330)--(128,345)--(122,339)--cycle;
\draw (132,242)
 .. controls (121,196) and (98,169) .. (65,144)
 .. controls (32,119) and (34,88) .. (49,65)
 .. controls (72,32) and (117,39) .. (132,82)
 .. controls (147,39) and (191,35) .. (212,65)
 .. controls (237,99) and (226,125) .. (199,148)
 .. controls (166,176) and (145,204) .. (132,242);
\draw (132,82)--(132,85);
\draw (108,85) rectangle (158,111);
\begin{scope}\clip (108,85) rectangle (158,111);
\foreach \x in {100,110,120,130,140,150,160}{\draw (\x,111)--(\x+22,85);}
\end{scope}
\draw (114,441)--(114,400)--(119,396)--(123,404)--(129,395)--(133,398)--(138,384)--(144,402)--(149,399)--(151,442);
\draw (71,458) .. controls (105,435) and (149,435) .. (194,460)
 .. controls (153,480) and (107,479) .. (71,458);
\draw (71,458) .. controls (111,454) and (158,457) .. (194,460);
\end{tikzpicture}}\end{minipage}
\par\noindent Stange anzubringen, sondern an einem Arme, so dass die Mitte des Spiegels
mit dem Aufhängungspunkte in Einer Höhe ist. Im Osten in schicklicher
Entfernung ist ein gegen den Spiegel gerichtetes Fernrohr, worin man das
Bild einer \textls[120]{verticalen} Scale sieht.

Versetzt man nun das Pendel in Schwingungen, und zwar so, dass die
Schwingungsebene der Meridian[ebene] (allgemein der Spiegelebene) parallel
ist, so dreht letztere sich nur in sich selbst und das Scalenbild bleibt völlig
ruhig. Hat aber nach einiger Zeit das Azimuth der Schwingungsebene sich
geändert (von SW nach NO), so steigt das Scalenbild im Fernrohr auf und
nieder, oder was dasselbe ist, das Fadenkreuz scheint sich auf der Scala auf
und nieder zu bewegen.

\textsc{Weber} hat einen, allerdings nur erst sehr rohen Versuch der Ausführung
gemacht. Ich habe aber seine Einrichtung noch nicht selbst gesehen. Denn
meine Mobilität zu Fuss erstreckt sich seit \(\tfrac{1}{2}\) Jahre nicht weiter als von der \HistoricalHead{38}{L}{PHYSIK. BRIEFWECHSEL.}\SourceLeaf{43}Sternwarte zum Museum und zurück. Nur Einmahl bin ich bis zum Universitätshause
gegangen, wobei ich meinen Athem ganz verlor. Inzwischen, nach dem
was er mir berichtet, werden bei einer solchen Einrichtung, wenn sie mit
aller Sorgfalt in angemessenen Dimensionen und Localität ausgeführt wird,
die Versuche eine Eleganz erhalten, wovon andere Einrichtungen weit entfernt
bleiben müssen. Schon bei \textsc{Webers} roher Einrichtung, Fernrohr in kleiner
Entfernung, nicht fester, oft durch fahrende Wagen gestörter Aufstellung, betrug
die Amplitude der Bildbewegung schon nach \textls[120]{einer Minute} etwa
3 Scalentheile oder Millimeter. Es versteht sich, dass wenn die ursprüngliche
Bewegung in einem etwas kleinern Azimuth (SO nach NW) geschieht,
gleich Anfangs eine auf- und abgehende Bildbewegung vorhanden ist, die nach
und nach schwächer wird, bis sie in die entgegengesetzte übergeht. Ich
zweifle nicht, dass auf diese Art es möglich sein wird, die Erdrotation schon
nach wenigen Secunden erkennbar zu machen.\quad .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .
\par\endgroup
%% ---- begin parts/letter_C5_043b_044a.tex (inlined; the line after its last line continues the line that input it)
\begingroup\par\Needspace{10\baselineskip}\SourceLeaf{43b}\HistoricalHead{38}{L}{PHYSIK. BRIEFWECHSEL.}
\begin{center}
[5.]\\[.7em]
\textsc{Gerling} an \textsc{Gauss}. Marburg, 6. October 1852.
\end{center}\nopagebreak[4]
\noindent .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .
\par\noindent\hspace*{\parindent}\{Mein desiderium hinsichtlich des \textsc{Foucault}schen Experiments besteht
aber noch fort. Ich denke mir nämlich unter dem Erdpol die Pendel-Ebene
im Raume ruhend und scheinbar auf dem Horizont bis in \(24^{\mathrm{h}}\) um \(360^{0}\) sich
fortdrehend, weil sich die Erde um die Verticale darunter wegdreht. —
Unter der Breite \(\varphi\) dreht sich scheinbar die Ebene (quasi-Ebene) des Pendelschwungs
um \(360^{0}\mathbin{.}\sin\varphi\). — Zwischen beiden Fällen besteht aber der Unterschied,
dass ich im ersten Falle mir evident \textls[120]{elementar} Rechenschaft geben
kann, warum es so seyn muss (weil die Schwingungs-Ebene, oder die gerade
Linie, welche den Bogen im tiefsten Punkt tangirt \textls[120]{constant im Raume}
bleibt) und dagegen im zweiten, da die Schwingungsebene sich theilweise
mitdreht, mir nicht beantworten kann: was bleibt hier constant, damit das
scheinbare Zurückbleiben der betreffenden Berührungslinie \(360^{0}\mathbin{.}\sin\varphi\) betragen
könne? — Ich weiss nicht, ob ich Ihnen erzählt oder schon einmal geschrieben
habe, dass die \textsc{Foucault}schen Experimente mich schon im vorigen Jahre veranlassten
zu fragen, ob nicht die in allen mir bekannten Fallversuchen vor\HistoricalHead{39}{R}{GERLING AN GAUSS.}\SourceLeaf{44}kommende Abweichung nach \textls[120]{Süden}, von welcher die Theorie dieser Versuche
keine Rechenschaft giebt, ihren Grund in der während der Zeit des Fallens
vorgehenden Drehung des auf dem Horizont beschriebenen Orientirungs-Kreuzes
haben könnte? Ich berechnete mir für die Fallzeit den Winkel dieser Drehung,
und multiplicirte mit dessen Tangente die östliche Abweichung, fand
aber die auf diese Weise berechnete südliche Abweichung viel kleiner (wenn
ich mich recht erinnere nur \(\tfrac{1}{5}\) bis \(\tfrac{1}{3}\) der beobachteten).\}\quad .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .
\par\endgroup
%% ---- begin parts/letter_C6_044b_047a.tex (inlined; the line after its last line continues the line that input it)
\begingroup\par\Needspace{10\baselineskip}\SourceLeaf{44b}\HistoricalHead{39}{R}{GERLING AN GAUSS.}
\begin{center}
[6.]\\[.7em]
\textsc{Gauss} an \textsc{Gerling}. Göttingen, 30. December 1852.
\end{center}\nopagebreak[4]
\noindent .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .
\par\noindent\hspace*{\parindent}Den Apparat für den \textsc{Foucauld}schen Versuch, wovon ich Ihnen früher
geschrieben habe, denke ich ausführen zu lassen. Ich hoffe, dass dadurch
das Phänomen in jedem Local allemahl schon nach sehr kurzer Zeit bestimmt
hervortretend gemacht werden kann. Die Fallversuche nach \textsc{Guglielmini}\
u. a. sind eigentlich wenig geeignet, die Drehungsbewegungen der Erde erkennbar
zu machen, da sie nach den kostspieligsten Zurüstungen doch immer
nur höchst rohe Resultate geben können. Die Versuche von \textsc{Hook}\ und
selbst die von \textsc{Guglielmini} beweisen eigentlich gar nichts, da bei letzteren
das Loth erst \(\tfrac{1}{2}\) Jahr nach den Fallversuchen angewandt wurde. Wenn Sie
übrigens sagen, alle Versuche hätten eine Bewegung nach Süden ergeben,
wofür die Theorie keine Rechenschaft hätte, so verstehe ich diess nicht.
\textsc{Benzenbergs} Versuche in Hamburg gaben zwar eine solche, aber \textit{so}, dass
dieses Resultat gar keinen Werth hatte, wie er selbst \textit{nicht} verkannte, und
deshalb unternahm er ja eben die neuen Versuche in einem Schacht im
Bergischen und diese gaben keine Abweichung nach Süden, sondern nur
nach \textls[120]{Norden} (s. sein Buch\ p. 425). Bei Veranlassung Ihrer obigen \HistoricalHead{40}{L}{PHYSIK. BRIEFWECHSEL.}\SourceLeaf{45}Aeusserung habe ich übrigens die \textsc{Reich}schen Versuche\ wieder angesehen.
Derselbe findet nach \textls[120]{seiner} Rechnung (p. 46) eine Abweichung nach Süden
von \(4{,}374\) Millimeter mit einem wahrscheinlichen Fehler von \(2^{\mathrm{mm}}{,}700\). Auch
diess als richtig angenommen, würde ich doch seine folgenden Zeilen »Was
die letztere betrifft .\ .\ .\ .\ .\ .\ .\ nach Süden« nicht billigen können. Von einem
Resultate, dessen absolute Grösse nur \(1\tfrac{1}{2}\)mahl so gross ist als der wahrscheinliche
Fehler, darf man nicht sagen, dass sie »noch nicht ausser allen Zweifel
gesetzt sei«, sondern nur 1) in dem Fall, wo man gar nichts weiter davon
weiss, als den Ausfall der Versuche, — dass daraus für die Realität der Grösse
nur erst eine mässige Wahrscheinlichkeit resultire, hingegen 2) in dem Fall,
wo \textls[120]{andere} gewichtige Gründe gegen die Realität sprechen, würde ich sagen,
dass auf den Ausfall nur wenig zu geben sei, und 3) wenn wie hier seit 50
Jahren durch strenge Theorie \textls[120]{bewiesen} ist, dass eine Abweichung nach Süden
gar nicht stattnehmig sei, würde man sagen müssen, dass gar \textls[120]{nichts} darauf
zu geben sei. Was den letzten Theil von \textsc{Reichs} Phrasen betrifft, so finde
ich die Sache ungefähr eben so sonderbar, wie den Umstand, dass alle 3 jetzigen
Kaiser am 2. December ihren Thron bestiegen haben, und zwar \textsc{Franz Josef}
4 Jahr, \textsc{Nicolaus} 27 Jahre früher als \textsc{Nap[oleon]} III (ein Mathematiker könnte
die Sonderbarkeit noch erhöhen, wenn er die Zahlen so schriebe \(4=2^2\),
\(27=3^3\)). Mit solchen Phantasiespielen belustigt man sich wohl, aber niemand
legt ihnen eine ernsthafte Bedeutung bei.

Nun aber kommt noch ein Hauptpunkt. Ich finde \textsc{Reichs} Rechnung
\textls[120]{falsch}. Wie er es angefangen hat, obige Zahlen herauszubringen, weiss ich
nicht: aber eine richtige Rechnung giebt anstatt der Zahlen p. 45
\begin{center}
\begin{tabular}{rr}
28,282 & 2,703\\
5,061 & 2,700
\end{tabular}
\end{center}
\noindent folgende:
\par\smallskip\noindent\hspace*{\parindent}Hauptresultat für die \textls[120]{östliche} Abweichung
\begin{center}
\(28^{\mathrm{mm}}{,}527\),\quad wahrscheinlicher Fehler\quad \(3{,}481\),
\end{center}
\noindent\hspace*{\parindent}Hauptresultat für die südliche Abweichung
\begin{center}
\(3^{\mathrm{mm}}{,}540\),\quad [wahrscheinlicher Fehler]\quad \(3{,}400\).
\end{center}
\par\Needspace{4\baselineskip}\SourceLeaf{46}\HistoricalHead{41}{R}{GAUSS AN GERLING.}
\noindent Nach Correction der falschen Orientirung erhalte ich hieraus:
\begin{center}
\begin{tabular}{@{}lr@{\,}r@{}l@{}l@{}}
Abweichung nach & Osten & 28 & \({}^{\mathrm{mm}}\) & ,605,\\
 & Süden & 2 & \(\phantom{{}^{\mathrm{mm}}}\) & ,874,
\end{tabular}
\end{center}
\noindent also die vermeintliche Abweichung nach Süden noch kleiner als der wahrscheinliche
Fehler darin.

Wenn Ihrem Briefe zufolge Ihr »Desiderium wegen des \textsc{Foucauld}schen
Versuches noch immer fortbesteht«, so kann ich darauf nur erwiedern, dass
meiner Ueberzeugung nach der Grund der für Sie Statt findenden Dunkelheit
darin liegt, dass Sie die Aufgabe für leichter ansehen, als sie ist, und erwarten,
dass sie sich durch ein Aperçu (um ein Wort zu gebrauchen, was
\textsc{Göthe} so oft zu seinem cheval de bataille machte) beantworten lasse, zu
welcher Erwartung Sie gar kein Recht haben. Es gibt sehr viele Fälle, wo
sich durch ein Aperçu in eine intricate Frage ein helles Licht bringen lässt,
aber auch andere, wo dies Licht nur ein Irrlicht ist, und höchstens die Wirkung
hat, dass mancher sich einbildet, nun die Sache zu verstehen, obwohl
er eigentlich sich darin bloss täuscht. Ich rechne dahin den Versuch des
p. \textsc{Schaub} in den A. N. Nro. 838, der kein elementarer Beweis ist, sondern
gar kein Beweis. Der Hergang der Sache im absoluten Raume kann so gedacht
werden. Ein materieller Punkt \(A\) wird nach einem festen Punkte \(C\) zu
angezogen, zugleich aber ist er genöthigt, von einem dritten Punkt \(B\) immer
in einer unveränderlichen Entfernung zu bleiben: man sucht die Bewegung
des Punktes \(A\) im Raum. Ist nun \(B\) gleichfalls fest und nimmt [man] die
Stärke der Anziehung nach \(C\) zu wie constant an, auch überhaupt \(AB\) wie
verschwindend gegen \(AC\), so ist die Aufgabe eine sehr leichte und zusammenfallend
mit der Aufgabe der Pendelschw[ingungen] auf nicht rotirender Erde.
Sobald man aber \(B\) nach gegebenem Gesetz als beweglich betrachtet, so
verhält es sich ganz anders, die Aufgabe ist eine gleichsam specifisch verschiedene
und sehr schwer. Erleichtert wird sie allerdings sehr, wenn man
die Art der Bewegung von \(B\) so annimmt, dass sie gleichförmig in einem
Kreise geschieht, dessen Planum durch eine von \(C\) dagegen gezogene Normale
im Centrum des Kreises getroffen wird. Das erstere ist der Fall, wo der \HistoricalFoot{XI1.}{6}\HistoricalHead{42}{L}{PHYSIK. BRIEFWECHSEL.}\SourceLeaf{47}\textsc{Foucauld}sche Versuch unter dem Pole gemacht wird, das andere unter jeder
anderen Breite. Wer aus dem Umstande, dass im ersteren Falle die Auflösung
so leicht ist, sich zu der Erwartung verleiten lässt, auch im zweiten
(specifisch ganz verschiedenen) Fall eben so leicht oder fast eben so leicht fertig
werden zu können, täuscht sich. Es gibt keinen andern Rath, als in einer
oder der anderen Form die strenge Behandlung durchzumachen. \textsc{Planas} Abhandlung
habe ich leider allen Suchens ungeachtet noch immer nicht wieder
finden können. Eine andere, im ganzen ähnliche Behandlung der Aufgabe,
gestützt auf meine Grundformeln in \textsc{Benzenbergs} Buch, hat \textsc{Clausen} in
den Bulletins der Petersburger Akademie gegeben, die ich aber auch in
diesem Augenblicke nicht genauer nachweisen kann.\quad .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .
\par\endgroup
%% ---- begin parts/letter_C7_047b_049a.tex (inlined; the line after its last line continues the line that input it)
\begingroup\par\Needspace{10\baselineskip}\SourceLeaf{47b}\HistoricalHead{42}{L}{PHYSIK. BRIEFWECHSEL.}
\begin{center}
[7.]\\[.7em]
\textsc{Gerling} an \textsc{Gauss}. Marburg, 28. Januar 1853.
\end{center}\nopagebreak[4]
\noindent .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .
\par\noindent\hspace*{\parindent}\{Sehr hat es mich erfreut zu lesen, dass Sie einen Apparat für die \textsc{Foucault}schen
Versuche wollen ausführen lassen. Hoffentlich wird dann auch
mehr Ernst und Genauigkeit in die Versuche selbst kommen, als mir bisher
dabei angewandt zu seyn scheint. Was ich für diesen Zweck früher, und wie
ich mir schmeichle gut, vorbereitet hatte, hat nun schon über ein Jahr geruht,
da die beiden Bedingungen der wirklichen Anwendung, ein ständiger Gehülfe,
den ich zu jeder Zeit zur Assistenz herbeicitiren könnte, und die eigene,
seit längerer Zeit mehr oder weniger gestörte, im letzten Jahr aber fast gänzlich
absorbirte Geistesruhe, die zu soliden Arbeiten unumgänglich nöthig ist,
mir fehlten.

Vielen Dank sage ich Ihnen für die ausführliche Auseinandersetzung,
weshalb sich die Theorie dieser Versuche nicht in ein Aperçu bringen lässt. —
Sie beantworten eigentlich meine Frage: »Was ist dabei als constant vorauszusetzen?«
dahin: »Es ist nichts constant zu setzen als die Anziehung nach \HistoricalHead{43}{R}{GERLING AN GAUSS.}\SourceLeaf{48}dem Mittelpunkte der Erde und die Entfernung von dem im Kreise gleichförmig
umlaufenden Aufhängepunkt«. Die Entstehung meiner Frage schreibt
sich eigentlich aus einer ziemlichen Anzahl von Auseinandersetzungen her, die
mehr oder weniger Aehnlichkeit mit der von Ihnen gerügten \textsc{Schaub}schen in
No. 838 [der Astronomischen Nachrichten] darbieten. Dieselben gehen denn
darauf aus, dass bewiesen werden soll, der Winkel, den die successiven Lagen
der Mittagslinien durchlaufen, verhalte sich zu dem Winkel, den die correspondirenden
successiven Lagen der Meridianebene machen, wie \(\sin\varphi:1\).
Da dies aber ein bloss geometrischer Elementarsatz ist, so fragte ich: wie
das mit dem \textls[120]{Pendel} zusammenhänge, und weil die specifische Verschiedenheit
von dem Fall \(\varphi=90^0\) mir nicht klar war, so drückte ich das so aus:
»Für \(\varphi=90^0\) sagt ihr, die Pendel-Ebene sey constant, was ist aber nun constant
zu setzen, wenn \(\varphi<90^0\)? Ehe ihr mir dies erklärt, kann ich nicht
einsehen, dass jener geometrische Satz für die Aufgabe genügt«. — Auf \textsc{Hansens}
wie ich sehe inzwischen in Danzig gekrönte Abhandlung\ bin ich sehr
neugierig. Er hat im Herbst 1851 in Gotha mit meinem Kollegen \textsc{Stegmann},
wie ich höre, über den Gegenstand gestritten; und letzterer konnte mir damals,
als ich ihm die obige Frage einwarf, auch keine Auskunft geben. H.
wird also wohl den von Ihnen angegebenen specifischen Unterschied gehörig
herausheben. — \textsc{Clausens} Abhandlung habe ich bis jetzt nicht gesehen, werde
aber, sobald ich wieder ausgehen kann, einmal auf der Bibliothek danach
suchen.

Der andere Gegenstand, über den Sie mich belehren, verpflichtet mich
zu nicht minderem Dank, obwohl ich beschämt fühle, dass ich bei grösserer
Aufmerksamkeit (namentlich auf die Schlebuscher Versuche) doch vielleicht
noch selbst dazu gekommen seyn würde einzusehen, wie wenig Grund vorhanden
sey, in die bewussten Scrupel einzustimmen. Dies ist mir besonders
klar geworden, als ich in Folge Ihres Briefes die betreffenden Stellen in \textsc{Benzenberg}
und \textsc{Reich} wieder nachschlug. — Ganz überraschend war aber der Umstand,
dass \textsc{Reichs} Rechnungs-Resultat sogar falsch befunden wurde. — Ich
stelle mir vor, dass es von Nutzen seyn würde, wenn Sie auch dieses gelegent\HistoricalFoot{}{6\textsuperscript{*}}\HistoricalHead{44}{L}{PHYSIK. BRIEFWECHSEL.}\SourceLeaf{49}lich veröffentlichen liessen, denn es ist gar leicht möglich, dass Viele, die mit
mir auf denselben falschen Weg geraten seyn können, dadurch gewarnt werden.
— Bei der Gelegenheit erlaube ich mir noch die Frage, ob es auf einem
Fehler meines Gedächtnisses (das leider sehr abgenommen hat) beruht, wenn
ich meine, vor ca. 8 Jahren gelesen zu haben, dass auch \textsc{Baily} diese Versuche
wiederholt oder ihre Wiederholung veranlasst habe? — Die Wiederholung der
anderen Versuche von \textsc{Reich} über Dichtigkeit der Erde durch \textsc{Baily} ist mir
ganz deutlich in der Erinnerung. — Jenes aber schwebt mir nur ganz dunkel
vor.\quad .\ .\ .\ .\ .\ .\ .\ \hspace{.6em}.\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\}
\par\endgroup
%% ---- begin parts/letter_C8_049b.tex (inlined; the line after its last line continues the line that input it)
\begingroup\par\Needspace{10\baselineskip}\SourceLeaf{49b}\HistoricalHead{44}{L}{PHYSIK. BRIEFWECHSEL.}
\begin{center}
[8.]\\[.7em]
\textsc{Gauss} an \textsc{Gerling}. Göttingen, 21. April 1853.
\end{center}\nopagebreak[4]
\noindent .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .
\par\noindent\hspace*{\parindent}Mein Apparat für die \textsc{Foucauld}schen Pendelschwingungen ist in den
Haupttheilen fertig; man wird damit in jedem Local die Einwirkungen der
Axendrehung der Erde schon in wenigen Secunden erkennbar machen
können. Es müssen freilich noch mehrere andere Theile hinzukommen.
\par\noindent .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .
\par\endgroup
%% ---- begin parts/letter_C9_049c_050.tex (inlined; the line after its last line continues the line that input it)
\begingroup\par\Needspace{10\baselineskip}\SourceLeaf{49c}\HistoricalHead{44}{L}{PHYSIK. BRIEFWECHSEL.}
\begin{center}
[9.]\\[.7em]
\textsc{Gauss} an \textsc{Alexander von Humboldt}. Göttingen, 10. Mai 1853.
\par\smallskip\rule{.72\textwidth}{.35pt}\\
{\small [Briefe zwischen A. v. \textsc{Humboldt} und \textsc{Gauss}, Leipzig 1877, S. 66.]}\\
\rule{.72\textwidth}{.35pt}
\end{center}\nopagebreak[4]
\noindent .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ \hspace{.6em}.\ .\ .\ .\ .\ .\ .\ .
\par\noindent\hspace*{\parindent}In der letzten Zeit habe ich mich mit der Ausführung eines Apparates
beschäftigt, um die \textsc{Foucauld}schen Versuche in anderer Gestalt auszuführen.
Ich habe es bei diesen, so wie \textsc{Foucauld} selbst, \textsc{Secchi} u. a. sie ausgeführt
haben, wie einen grossen Mangel betrachtet, dass dazu ein Local erforderlich
wird, wie es an wenig Orten zu Gebote steht. \textsc{Secchi} hat, wenn ich nicht
irre, eine Höhe von mehr als 100 Fuss, \textsc{Foucauld} eines von mehr als 200,
\textsc{Garthe}\ 134 u.s.w. Höhe. Mein Apparat ist in jedem Local anwendbar, \HistoricalHead{45}{R}{GAUSS AN ALEXANDER V. HUMBOLDT.}\SourceLeaf{50}und zeigt schon jetzt die Einwirkung der Erdrotation nach kurzer Zeit auf
das schlagendste, ich hoffe aber (da er jetzt noch unvollständig ist) die noch
fehlenden Stücke, vielleicht successive, dahin zu bringen, dass alles in höchster
Eleganz und Präcision erscheint.\quad .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .

\par\noindent[\textit{Redaktioneller Beitrag von Clemens Schaefer ausgelassen.}]\par
\nopagebreak[4]\begin{center}\rule{.18\textwidth}{.35pt}\end{center}
\par\endgroup

%% ---- begin parts/letter_D1_051_053a.tex (inlined; the line after its last line continues the line that input it)
\par\begingroup\par\Needspace{13\baselineskip}\SourceLeaf{51}\NoSourceHead
\begin{center}
[D.]\\[.7em]
\textbf{[VERMISCHTES.]}\\[1.2em]
[1.]\\[.7em]
\textsc{Gauss} an \textsc{Bessel}. Göttingen, 27. Januar 1829.
\par\smallskip\rule{.72\textwidth}{.35pt}\\
{\small [Briefwechsel zwischen \textsc{Gauss} und \textsc{Bessel}, Berlin 1880, S. 488.]}\\
\rule{.72\textwidth}{.35pt}
\end{center}\nopagebreak[4]
\noindent .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .
\par\noindent\hspace*{\parindent}Erst ganz seit Kurzem habe ich endlich einmahl wieder anfangen können,
an eine wissenschaftliche Arbeit zu denken. Ich habe verschiedene schon vor
langer Zeit gehabte Ideen wieder aufgenommen, die sich auf eine von der
\textsc{Laplace}schen ganz verschiedene Behandlung der Theorie der Capillaraction
beziehen, und es ist mir bereits gelungen, das Meiste von dem, was mir früher
nur als möglich vorschwebte, zu verwirklichen. Ich hoffe auch mit dem noch
fehlenden Theile schon fertig zu werden, und wenn ich nur nicht zu früh
wieder anderweitige Störungen erfahre, diesen Gegenstand schriftlich auszuführen,
und schmeichle mir, dass Sie die Ausbeute nicht ohne Interesse demnächst
lesen werden.

Bei dieser Veranlassung habe ich nun aber auch die beiden Abhandlungen
von \textsc{Laplace} \textit{Th. de l’act. cap.}\ und \textit{Suppl. à la th. de l’act. cap.}\ 
sorgfältiger studirt, als früher von mir geschehen war. Dabei bin ich aber
zu meiner Verwunderung auf etwas gestossen, worüber ich gern Ihre Ansicht
erfahren möchte, wenn Sie anders diesen Gegenstand selbst auch zu einem
Gegenstand Ihres Studiums gemacht haben.
\par\Needspace{4\baselineskip}\SourceLeaf{52}\HistoricalHead{47}{R}{GAUSS AN BESSEL.}
\noindent\hspace*{\parindent}Im Grunde hat \textsc{Laplaces} Theorie zwei Cardinalpuncte:
\begin{list}{}{\setlength{\leftmargin}{2.5em}\setlength{\labelwidth}{1.5em}\setlength{\labelsep}{.5em}\setlength{\itemsep}{0pt}\setlength{\topsep}{0pt}}
\item[1)] die Wirkung eines Meniskus auf eine unendlich enge Röhre, welche
er auf eine sehr schöne Art entwickelt hat, und woraus leicht die
Fundamentalgleichung für die Oberfläche folgt;
\end{list}
\noindent\begin{minipage}[t]{.80\textwidth}\setlength{\parindent}{1.2em}
\begin{list}{}{\setlength{\leftmargin}{2.5em}\setlength{\labelwidth}{1.5em}\setlength{\labelsep}{.5em}\setlength{\itemsep}{0pt}\setlength{\topsep}{0pt}}
\item[2)] den Satz, dass der Winkel der Oberfläche der Flüssigkeit
mit der Gefäss-Wand constant ist (bei einerlei Flüssigkeit
und einerlei Gefäss-Materie).
\end{list}
\noindent\hspace*{\parindent}Dieser zweite Satz wird überall in der Abhandlung vorausgesetzt.
\end{minipage}\hfill
\begin{minipage}[t]{.17\textwidth}\vspace{0pt}\centering
\GaussFigure{o-006}{\begin{tikzpicture}[x=1cm,y=1cm,line width=.55pt]
\draw (0,2.1) .. controls (.4,1.99) and (.8,1.99) .. (1.2,2.1) -- (1.2,1.94) -- (0,1.94) -- cycle;
\draw (.60,1.94) -- (.60,0);
\end{tikzpicture}}
\end{minipage}
\par\smallskip
\begin{list}{}{\setlength{\leftmargin}{5.2em}\setlength{\labelwidth}{4em}\setlength{\labelsep}{.5em}\setlength{\itemsep}{.3em}\setlength{\topsep}{0pt}}
\item[pag. 20] »inclinaison qui, \textls[120]{comme on l’a vu}, doit être la même pour
tous les plans«
\item[pag. 23] »et \(\theta'\) est, \textls[120]{comme on l’a vu}, une quantité indépendante de ce
demi-diamètre«
\item[pag. 14] in der zweiten Abh[andlung] »l’angle \(\tilde\omega\) est constant, comme je
\textls[120]{l’ai fait voir} dans la théorie citée«.
\end{list}
\noindent Allein in der ganzen ersten Abhandlung \textls[120]{selbst} finde ich kein Wort, was
dienen kann dies \textls[120]{zu beweisen}. Es kann also wol nichts gemeint sein als
die Stelle in der Einleitung pag. 5, wo ich aber den Schluss, dass die »plans
(en question) sont également inclinés à leur parois« keinesweges auf eine befriedigende
Art begründet finde. Ich gestehe, dass mir dieser \textls[120]{Haupttheil}
von \textsc{Laplaces} Theorie der präcisen mathematischen Begründung des übrigen
keinesweges würdig zur Seite zu stehen, sondern mehr den Charakter der vagen
Aperçus, die man früher von dem ganzen Phänomene hatte, zu tragen scheint.

Freilich könnte man sagen, dass \textsc{Laplace} diese Lücke einigermaassen in
der zweiten Abhandlung ausgefüllt hat. Das Rapprochement der ersten Methode
die Haarröhrchen zu behandeln mit der anderen in der zweiten Abhandlung
(die doch wohl im Grunde nichts weiter ist als die \textsc{Lalande}sche)
führt zu einer Bestimmung des Winkels quaestionis pag. 18. Allein erstlich
ist dies doch wol ein unwürdiger Umweg, und zweitens folgt\textsuperscript{*})\begingroup\GaussNewcommand{\thefootnote}{}\footnotetext{\textsuperscript{*}) Auch möchte sich gegen diesen Beweis wol sonst noch allerlei erinnern lassen.}\endgroup\ das Constantsein
des Winkels daraus nur für den ganz speciellen Fall, dass die Gefässwände
einen \textls[120]{senkrechten} Cylinder bilden.

Sie würden mich sehr verpflichten, wenn Sie mir Ihre Ansicht hierüber
gefälligst bald mittheilen wollten. Es ist aber nicht die Rede davon, in wie \HistoricalHead{47}{R}{GAUSS AN BESSEL.}\HistoricalHead{48}{L}{PHYSIK. BRIEFWECHSEL.}\SourceLeaf{53}fern man dies vage Räsonnement pag. 5 der Einleitung durch tiefere Untersuchung
zu der Würde eines Beweises erheben kann (denn das ist meine eigene
Meinung sogar), sondern ob nach Ihrem Gefühl jenes \textls[120]{wie es da steht} die
gerechten Forderungen, die der Geometer macht, befriedigt. Die Untersuchungen
pag. 44 sqq. geben eigentlich für den beabsichtigten Zweck gar
kein Resultat.\quad .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .
\par\endgroup
%% ---- begin parts/letter_D2_053b_054a.tex (inlined; the line after its last line continues the line that input it)
\begingroup\par\Needspace{10\baselineskip}\SourceLeaf{53b}\HistoricalHead{48}{L}{PHYSIK. BRIEFWECHSEL.}
\begin{center}
[2.]\\[.7em]
\textsc{Gauss} an \textsc{Olbers}. Göttingen, 14. Juni 1830.
\par\smallskip\rule{.72\textwidth}{.35pt}\\
{\small [\textsc{Wilhelm Olbers}, Sein Leben und seine Werke II 2, 1909, S. 544.]}\\
\rule{.72\textwidth}{.35pt}
\end{center}\nopagebreak[4]
\noindent .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .
\par\noindent\hspace*{\parindent}Von dem \textsc{Herzog von Sussex} hat die Sternwarte vor einiger Zeit ein von
\textsc{Hardy} verfertigtes verkehrtes Pendel erhalten, in einer etwa 4 mal so grossen
Dimension wie das früher von demselben geschenkte (G.G.A., 1820, S. 1866).
Es hat eine bedeutende Empfindlichkeit, wenn gleich \textsc{Hardys} Hoffnung, dass
man damit die Attraction der Sonne, des Mondes und der Berge soll messen
oder augenfällig machen können, theils viel zu sanguinisch, theils ohne Sinn
ist. Bei einer mittleren Stellung der Kugel entspricht ein Ausschlag des
Zeigers von 1 Linie einer Neigung von 24 Secunden, oder die Empfindlichkeit
ist so gross, wie die eines 34 mal so langen gewöhnlichen Pendels. Was mich
dabei am meisten interessirt, ist die Schärfe, mit der man die Dauer der
Vibrationen bestimmen kann, und die Regelmässigkeit, mit welcher die Ungleichheit
derselben der Temperatur folgt. Ich werde meine Versuche damit
vervielfältigen. Hier einige, wobei das Th[ermometer] sorgfältig notirt ist:
\begin{center}
\begin{tabular}{c|c}
\hline\hline
Therm. & Dauer einer\\
Centes. & Vibration\\
\hline\hline
\(15^0{,}8\) & \(3^{\mathrm{s}}{,}352\)\\
\(16\phantom{^0}{,}8\) & \(3\phantom{^{\mathrm{s}}}{,}364\)\\
\(18\phantom{^0}{,}2\) & \(3\phantom{^{\mathrm{s}}}{,}378\)\\
\(19\phantom{^0}{,}4\) & \(3\phantom{^{\mathrm{s}}}{,}395\)
\end{tabular}
\end{center}
\par\Needspace{4\baselineskip}\SourceLeaf{54}\HistoricalHead{49}{R}{ENCKE AN GAUSS.}
\noindent\hspace*{\parindent}Natürlich ist die Temperaturänderung nicht, insofern sie die Länge der
Stange oder die Dichtigkeit der Luft afficirt (dieser Einfluss ist so gut wie
unmerklich), sondern insofern sie die Elasticität der Feder verändert, das
Agens, und ich glaube, dass man diesen, so viel ich weiss, bisher noch nie
quantitativ untersuchten Umstand zur Darstellung einer ganz neuen Art äusserst
empfindlicher Thermometer müsse benutzen können.\quad .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .
\par\endgroup
%% ---- begin parts/letter_D3_054b_057a.tex (inlined; the line after its last line continues the line that input it)
\begingroup\par\Needspace{10\baselineskip}\SourceLeaf{54b}\HistoricalHead{49}{R}{ENCKE AN GAUSS.}
\begin{center}
[3.]\\[.7em]
\textsc{Encke} an \textsc{Gauss}. Berlin, 24. Mai 1842.
\end{center}\nopagebreak[4]
\noindent .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .
\par\noindent\hspace*{\parindent}\{Vor einigen Monaten erhielt ich von dem Chef der Artillerie eine Aufforderung
mich über die Art zu äussern, wie die Versuchsresultate der Artillerie
zu behandeln seyen, um sowohl einestheils Schusstafeln zu erhalten, welche
auch die möglichen Abweichungen geben, anderentheils bei künftigen Versuchen
eine Leitung zu haben und die Theorie zu vervollkommnen. Es war
dabei ausdrücklich bemerkt, dass man wünsche, ich solle von der bisherigen
ballistischen Theorie wo möglich keinen Gebrauch machen, da sie sich ungenügend
erwiesen. Als ein Beispiel waren folgende Zahlen gegeben, welche,
wie ich später erfuhr, zu einem 50 pf. Mörser, wo die Bombe etwa \(8\frac12\) Zoll
im Durchmesser hatte und das Geschoss etwa 6 Caliber lang war, gehörte.
\begin{center}\small\setlength{\tabcolsep}{3pt}\GaussNewcommand{\arraystretch}{1.15}
\begin{tabular}{c@{\quad}c@{}lrrrrr}
&&&\multicolumn{5}{c}{Elevation}\\
Ladung && \multicolumn{1}{c}{(in Schritten)} & \(1^0\) & \(5^0\) & \(10^0\) & \(15^0\) & \(20^0\)\\
&\smash{\raisebox{-\normalbaselineskip}{\(\left\{\rule{0pt}{3\normalbaselineskip}\right.\)}}& Mittl. Schussweite & \(91{,}2\)&\(290{,}9\)&\(510{,}2\)&\(707{,}6\)&\(864{,}0\)\\
2 {℔} && »\quad Längenabweichung & \(4{,}5\)&\(14{,}7\)&\(14{,}5\)&\(21{,}1\)&\(23{,}5\)\\
&& »\quad Seitenabweichung & \(0{,}5\)&\(1{,}0\)&\(1{,}9\)&\(3{,}7\)&\(3{,}9\)\\[.6em]
&\smash{\raisebox{-\normalbaselineskip}{\(\left\{\rule{0pt}{3\normalbaselineskip}\right.\)}}& Mittl. Schussweite & \(201{,}7\)&\(754{,}2\)&\(1303{,}1\)&\(1729{,}9\)&\(2212{,}0\)\\
5 {℔} && »\quad Längenabweichung & \(14{,}8\)&\(22{,}7\)&\(34{,}3\)&\(26{,}5\)&\(41{,}4\)\\
&& »\quad Seitenabweichung & \(0{,}8\)&\(2{,}9\)&\(12{,}1\)&\(12{,}2\)&\(17{,}2\)\\[.6em]
&\smash{\raisebox{-\normalbaselineskip}{\(\left\{\rule{0pt}{3\normalbaselineskip}\right.\)}}& Mittl. Schussweite & \(358{,}0\)&\(1026{,}8\)&\(1716{,}8\)&\(2319{,}7\)&\(2832{,}4\)\\
{} && »\quad Längenabweichung & \(22{,}1\)&\(19{,}7\)&\(30{,}9\)&\(45{,}9\)&\(38{,}1\)\\
&& »\quad Seitenabweichung & \(0{,}9\)&\(5{,}0\)&\(11{,}3\)&\(17{,}0\)&\(31{,}9\)
\end{tabular}
\end{center}
\HistoricalFoot{XI 1.}{7}
\par\Needspace{4\baselineskip}\SourceLeaf{55}\HistoricalHead{50}{L}{PHYSIK. BRIEFWECHSEL.}
\noindent Bei jeder Elevation und Ladung wurden 15 Schuss gethan. In allem 225
Schuss.

Die mittlere Längenabweichung ist so zu verstehen, dass die Differenz
eines einzelnen Schusses vom Mittel aus allen ohne Rücksicht auf das Zeichen
genommen ist und daraus das Mittel gebildet. Ebenso die mittlere Seitenabweichung,
wo die wirkliche Richtung angenommen ist als mit der mittleren
Schusslinie gleichartiger Schüsse zusammenfallend.

Diese beobachteten Fehler schienen mir verhältnissmässig gering und sie
sind es auch wahrscheinlich nur dadurch geworden, dass auf die Lage des
Schwerpunktes des Geschosses genau Rücksicht genommen ist. Man bestimmt
jetzt die Lage des Schwerpunktes, indem man die Kugeln auf Quecksilber
schwimmen lässt. Wahrscheinlich hat man bei diesen Versuchen den Schwerpunkt
so gelegt, dass die Linie Schwerpunkt der äussern Figur und der
Masse mit der Axe des Rohrs zusammenfällt. Bei anderen Lagen ist die
Differenz der Schussweiten ungeheuer. Mir sind Versuche mitgetheilt, wo
unter ähnlichen Verhältnissen die Schussweite bei Schwerpunkt unten 838,0
Schritt betrug, bei Schwerpunkt oben aber 1362,1 Schritt.

Der Versuch, die bisher bekannten ballistischen Formeln mit diesen
Zahlen in Uebereinstimmung zu bringen, ist mir nicht geglückt. Wenn man
die Constante des Widerstandes und die Anfangsgeschwindigkeit aus irgend
zwei Werthen bestimmt, so weichen die übrigen viel zu stark ab. Ich habe
auch eine andere Hypothese versucht nämlich die Annahme, welche mir in
der Natur der Sache zu liegen scheint, dass bei dem Herausfahren der
Kugel aus der Mündung der Widerstand geringer ist als in den entfernteren
Theilen der Bahn, in so fern man annehmen kann, dass die Luft in gleichem
Sinne wie die Kugel in Bewegung gesetzt wird und sonach nicht als ein
ruhendes Medium zu betrachten sey. Indessen hat auch dieses nicht zu einem
erwünschten Ziele geführt.

Sonach habe ich durch die gewöhnlichen Interpolationsformeln die Bahn
für die zwischenliegenden Elevationsgrade ergänzt und, um von den Längenabweichungen
einigermassen Rechenschaft zu geben, die Differentialquotienten
in Bezug auf geänderte Elevation und Ladung numerisch aus den Interpolationsformeln
bestimmt und die mittlere Aenderung dieser beiden Elemente bestimmt,
welche hinreichen würde, um die Längenabweichungen wieder zu geben. In der \HistoricalHead{51}{R}{ENCKE AN GAUSS.}\SourceLeaf{56}That findet sich dabei, dass man sehr nahe die Längenabweichungen erhält,
wenn man eine mittlere Variation von etwa 3 Minuten bei der Elevation um
\(\frac1{50}\) der Ladung annimmt. Die Seitenabweichungen sind fast ganz der Schussweite
proportional. Ausserdem habe ich empfohlen, sich womöglich an die
ballistischen Formeln anzuschliessen, um aus ihnen eine Form zu erhalten,
welche die Interpolation sicherer mache als die allgemeine Form der \textsc{Taylor}schen
Reihe.

Dieselbe Aufforderung war auch an \textsc{Bessel} ergangen und sein Gutachten
ist mir jetzt mitgetheilt worden. \textsc{Bessel} verwirft ganz alle Interpolation, so
lange man nicht aus der theoretischen Behandlung der Aufgabe eine bestimmte
Form erhalten hat, und spricht sich so aus, dass die grössten Fehler durch
die Interpolation auf dem gewöhnlichen Wege stattfinden würden, so dass man
bis zur Erhaltung der theoretischen Form jeden Versuch nur als ein einzelnes
isolirtes Faktum betrachten müsse.

Obgleich ich nun glaube, dass dieser Ausspruch vielleicht etwas scharf
abgefasst ist, um die Nothwendigkeit die Theorie zu verstehen eindringlich
zu machen, da \textsc{Bessel} doch auch als die möglicherweise anzuwendende Form,
wenn man sich diesen Fehlern aussetzen wolle, die gewöhnliche Interpolation
anführt und entwickelt, so hat mich doch der Ausspruch befremdet, weil ich
in der That nicht glaube, dass die Gefahr sehr grosser Fehler vorhanden
ist, wenn man die Versuche gehörig ausdehnt, auf die Intervalle an den
Grenzen des Anfangs und Endes weniger Gewicht legt und nicht ausserhalb
der Versuchswerthe hinausgeht. Namentlich ist mir aufgefallen, dass er sagt,
die Form der \textsc{Taylor}schen Reihe sei strenge nur bei unendlich kleinen Intervallen
anzuwenden.

Da wahrscheinlich der Gegenstand noch mehrfach gegen mich erwähnt
werden wird und da es mir in der That scheint, als wenn die Praxis hier der
Theorie vorgeeilt ist und die bisherigen Formeln nicht vermögen, innerhalb
der vorkommenden Fehlergrenzen die beobachteten Werthe wieder zu geben,
so möchte ich fast Sie ersuchen, Hochgeehrtester Herr Hofrath, diesem Gegenstande
einige Augenblicke zuzuwenden und mir gefälligst gelegentlich Ihre
Ansicht darüber mitzutheilen. Es werden grosse Summen auf die Versuche
gewendet und es wäre nicht unmöglich, dass, wenn eine befriedigende Theorie \HistoricalFoot{}{7\textsuperscript{*}}\HistoricalHead{}{L}{PHYSIK. BRIEFWECHSEL.}\SourceLeaf{57}aufgestellt würde, die Versuche so geordnet werden könnten, dass das Gesetz
des Widerstandes dadurch ein neues Licht erhielte.\quad .\ .\ .\ .\ .\ .\ .\ .\}
\par\endgroup
%% ---- begin parts/letter_D4_057b_058a.tex (inlined; the line after its last line continues the line that input it)
\begingroup\par\Needspace{10\baselineskip}\SourceLeaf{57b}\HistoricalHead{}{L}{PHYSIK. BRIEFWECHSEL.}
\begin{center}
[4.]\\[.7em]
\textsc{Gauss} an \textsc{Encke}. Göttingen, 15. August 1842.
\end{center}\nopagebreak[4]
\noindent .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .
\par\noindent\hspace*{\parindent}Für Ihre Mittheilung der Artillerie Versuche bin ich Ihnen sehr dankbar.
\textsc{Bessels} Aburtheilung ist unstreitig zu schroff. Es giebt ohne Zweifel viele
Fälle, wo man Beobachtungszahlen, auch ohne sie mit einer Theorie bemeistert
zu haben, mit Nutzen einer Interpolation unterwerfen kann, in so fern
man von der wirklichen Zuverlässigkeit aller jener Beobachtungszahlen eine
völlige Ueberzeugung hat. Von der anderen Seite ist nicht zu leugnen, dass
gerade dieser Ueberzeugung zumahl bei etwas verwickeltern Gegenständen
die volle Lebendigkeit fehlen kann, wenn man nicht ihren Zusammenhang unter
sich mit einer Einsicht in ihre Theorie durchdringt. Ich bekenne, dass die
mir mitgetheilten Zahlen mir doch vielen Zweifel an der Zuverlässigkeit, trotz
der Uebereinstimmung unter sich, zurücklassen, namentlich scheint es mir gar
nicht denkbar, dass die Schussweite von \(15^0\) bis \(20^0\) Elevation mehr zunehmen
sollte als von \(10^0\) bis \(15^0\), wie bei 5 Pfund Ladung die mir mitgetheilten
Zahlen ergeben: 1303,1 1729,9 2212,0.

Um sich darüber ein Urtheil zu bilden, müsste man alle Details der Versuche
genau kennen. Uebrigens gestehe ich, dass mir scheint, aus Versuchen,
bie \textls[120]{dloss} auf diese Art angestellt werden, könne nicht viel herauskommen.
\par\noindent\begin{minipage}[t]{.42\textwidth}\vspace{0pt}\centering
\GaussFigure{o-007}{\begin{tikzpicture}[x=.008cm,y=-.008cm,line width=.55pt]
\draw (99,382) .. controls (215,237) and (327,85) .. (546,43);
\draw (159,330) -- (211,246);
\draw (250,184) -- (291,139);
\draw (50,426) -- (90,376) -- (105,388) -- (65,439) -- cycle;
\draw (33,451) -- (50,430) -- (59,438) -- (42,459) -- cycle;
\draw (27,465) -- (35,454) -- (41,459) -- (32,470);
\draw (24,465) -- (33,461) -- (37,470) -- (30,476) -- cycle;
\end{tikzpicture}}
\end{minipage}\hfill
\begin{minipage}[t]{.55\textwidth}\vspace{0pt}\setlength{\parindent}{1.2em}
\noindent Man sollte, meine ich, auf Mittel denken,
jedem Schuss \textls[120]{mehrere} Resultate abzugewinnen,
als bloss die Schussweite. Ich
dächte z. B., dass es wohl thunlich wäre,
mehrere Tangenten der Trajectorie mit
grosser Schärfe zu erhalten, wenn hinterwerts
in schicklicher Entfernung Beobachter
mit Höhenmessungsinstrumenten aufgestellt
wären.
\end{minipage}\par\smallskip\noindent Vielleicht liessen sich sogar von
der Seite her brauchbare Beobachtungen \HistoricalHead{53}{R}{GAUSS AN ENCKE.}\SourceLeaf{58}machen, wenn die Aufstellung der Beobachter und Instrumente schicklich
arrangirt wäre. \textsc{Schumacher} schrieb mir vor 2 Jahren, dass in der Sammlung
des russischen Generalstabs in St. Petersburg 155 \textsc{Ertel}sche Theodolithen
sind. Ich weiss nicht, ob der preussische eben so viel besitzt. Aber
mit einem oder ein \textls[120]{Paar Dutzend} Theodolithen würde ich jeden Schuss
verfolgen lassen, und ich dächte, dass wenn man es recht anfinge, die Trajectorie
in vielen Punkten sich müsse ergreifen lassen. Ich würde nur
stärkere Elevationen gebrauchen. Ist man einmahl Herr der Curven und
der Bewegungsgesetze, so kann man das nöthige für kleine Elevationen besser
durch Rechnung als durch Versuch finden.\quad .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .
\par\endgroup
%% ---- begin parts/letter_D5_058b.tex (inlined; the line after its last line continues the line that input it)
\begingroup\par\Needspace{10\baselineskip}\SourceLeaf{58b}\HistoricalHead{53}{R}{GAUSS AN ENCKE.}
\begin{center}
[5.]\\[.7em]
\textsc{Gauss} an \textsc{Schumacher}.
\par\smallskip\rule{.78\textwidth}{.35pt}\\
{\small [Briefwechsel zwischen \textsc{Gauss} und \textsc{Schumacher} II, Altona 1860, S. 220.]}\\
\rule{.78\textwidth}{.35pt}
\end{center}\nopagebreak[4]
\noindent .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .
\par\noindent\hspace*{\parindent}Vor einiger Zeit zeigten Sie in den A[stronomischen] N[achrichten]\ an, dass Sie aus England eine Linse erhalten hätten, um die \textsc{Brown}schen
Versuche über das Leben der Materie zu wiederhohlen. Was ist wol das Resultat
dieser Wiederhohlung gewesen.\quad .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .
\par\endgroup
%% ---- begin parts/letter_D6_058c.tex (inlined; the line after its last line continues the line that input it)
\begingroup\par\Needspace{10\baselineskip}\SourceLeaf{58c}\HistoricalHead{53}{R}{GAUSS AN ENCKE.}
\begin{center}
[6.]\\[.7em]
\textsc{Schumacher} an \textsc{Gauss}. [Altona,] 30. Dezember 1829.
\par\smallskip\rule{.78\textwidth}{.35pt}\\
{\small [Briefwechsel zwischen \textsc{Gauss} und \textsc{Schumacher} II, Altona 1860, S. 221.]}\\
\rule{.78\textwidth}{.35pt}
\end{center}\nopagebreak[4]
\noindent .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .
\par\noindent\hspace*{\parindent}\{Die \textls[120]{Bewegung} aller Materie, d. h. der feinst möglich zerriebenen Materie
habe ich \textls[120]{allerdings} gesehen, und ich will Ihnen das Microscop dazu
mit nächster Post senden, da ich zu dieser nicht mit dem Einpacken fertig
werden kann.\quad \mbox{.\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\}}
\par\endgroup

%% ---- begin parts/letter_D7_059.tex (inlined; the line after its last line continues the line that input it)
\par\begingroup\par\Needspace{10\baselineskip}\SourceLeaf{59}\HistoricalHead{54}{L}{PHYSIK. BRIEFWECHSEL.}
\begin{center}
[7.]\\[.7em]
\textsc{Schumacher} an \textsc{Gauss}. Altona, 1830, Januar 5.
\par\smallskip\rule{.78\textwidth}{.35pt}\\
{\small [Briefwechsel zwischen \textsc{Gauss} und \textsc{Schumacher} II, Altona 1860, S. 221.]}\\
\rule{.78\textwidth}{.35pt}
\end{center}\nopagebreak[4]
\noindent\hspace*{\parindent}\{Anbei erhalten Sie, mein theuerster Freund!
\begin{list}{}{\setlength{\leftmargin}{1.8em}\setlength{\labelwidth}{1.3em}\setlength{\labelsep}{.5em}\setlength{\listparindent}{1.2em}\setlength{\itemsep}{.3em}\setlength{\topsep}{0pt}}
\item[1)] \textsc{Pritshards} Saphirlinse. Sie ist durch einen übergeschraubten Messingdeckel
verwahrt.
\item[2)] \textsc{Dollonds} Stand dazu, dessen einfacher Mechanismus keiner Erklärung
bedarf, nebst einem Planglas, um darauf ein Tröpfchen irgend einer feinst
möglich zerriebenen in Wasser aufgelösten Materie zu thun.
\item[3)] Ein Test-Object, was zu den schwierigsten Proben der Microscope gehört.
Es ist eine Schuppe von den Flügeln des gelben Kohlschmetterlings zwischen
Glas und Marienglas. Die Seite mit Marienglas muss natürlich
gegen das Microscop gewandt seyn, weil man sonst nicht wegen der Dicke
des Glases nahe genug kommen kann.

Sie erscheint \raisebox{-.6em}{%% ---- begin parts/figure_D7_scale.tex (inlined; the line after its last line continues the line that input it)
\GaussFigure{o-008}{
}
} aus Langstreifen zusammengesetzt, die Punkte
haben.
\item[4)] In einer blechernen Büchse eine Auflösung von Gummigutt in Wasser
zwischen Glas und Marienglas, und durch Oelfirniss luftdicht verschlossen,
den \textsc{Nehus} vor etwa 3 Monaten in London gekauft hat (bei \textsc{Cary}). Es
soll dadurch bewiesen werden, dass durch das Verdunsten des Wassers die
Bewegung der Atome \textls[120]{nicht} hervorgebracht wird, und es hält auch den
Einfluss localer Bewegungen durch Temperaturveränderungen mehr ab, als
wenn der Tropfen offen wäre. Obgleich man in London glaubte, diese
Vorrichtung könne die Bewegung der Atome auf 14 Tage sichern, so ist
sie noch jetzt an mehreren Stellen ebenso lebhaft darin, wie im Anfange.
An anderen Stellen hingegen, die wahrscheinlich aufgetrocknet sind, ist
alles todt. Sie werden leicht die lebendigen (oder besser beweglichen)
Atome ausfinden.\quad \mbox{.\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\}}
\end{list}
\begin{center}\rule{.18\textwidth}{.35pt}\end{center}
\HistoricalHead{54}{L}{PHYSIK. BRIEFWECHSEL.}\par\endgroup

%% ---- begin parts/report_magnetism_060_063.tex (inlined; the line after its last line continues the line that input it)
\par\begingroup\par\Needspace{13\baselineskip}\pdfbookmark[0]{[MAGNETISMUS UND GALVANISMUS.]}{orig-div-60-0}\hypertarget{orig-div-60-0}{}\zlabel{orig-div-60-0}\SourceLeaf{60}\NoSourceHead
\begin{center}
{\Large [MAGNETISMUS UND GALVANISMUS.]}\\[1.5em]
{\large [AMTLICHER BERICHT.]}\par
\end{center}\nopagebreak[4]
\noindent\hspace*{3em}An
\begin{center}Königliches Universitäts-Curatorium.\end{center}
\begin{center}\textls[80]{Vortrag des Hofraths \textsc{Gauss} in Göttingen, das Bedürfniss eines
besonderen Locals für magnetische Beobachtungen betreffend.}\end{center}\nopagebreak[4]
\noindent\hspace*{\parindent}Unter den Gegenständen, welchen die Naturforscher des gegenwärtigen
Jahrhunderts das lebhafteste Interesse widmen, nimmt die Lehre vom Magnetismus,
wenn nicht die erste, doch eine der ersten Stellen ein, und seit den
letzten zwölf Jahren ist durch die grossen Entdeckungen von \textsc{Oersted}, \textsc{Ampère},
\textsc{Arago} und \textsc{Faraday} in Beziehung auf das wunderbare Band, welches
jene Lehre mit der von der Electricität und dem Galvanismus verknüpft,
jenes Interesse noch viel mehr gesteigert worden. Fast noch wichtiger aber,
als der glänzende Zuwachs unerwarteter Thatsachen, die in diesen Gebieten
entdeckt sind, ist der Umstand, dass auch hier die Versuche einer alles frühere
weit überflügelnden Schärfe, und ihre einfachen Grundgesetze einer wahrhaft
mathematischen Präcision fähig werden, so dass die Scheidewand zwischen
eigentlich sogenannter Physik und angewandter Mathematik auch hier (wie
längst in der Bewegungslehre und Optik) zu sinken, und die tiefer eingreifende
Bearbeitung dem Mathematiker anheim zu fallen anfängt.

Am meisten ist das letztere in Beziehung auf die den Erdmagnetismus
angehenden Beobachtungen der Fall, worüber die feinsten Beobachtungen \HistoricalHead{56}{L}{PHYSIK, AMTLICHER BERICHT.}\SourceLeaf{61}eigentlich nur von solchen Mathematikern, die mit den feinsten Beobachtungsmitteln
vertraut sind, also von den praktischen Astronomen, erwartet werden
können. Immer kann jedoch der Einzelne nur durch seinen Standpunkt beschränktes
liefern, und eine kräftige Förderung unserer Einsichten in diesem
höchst interessanten Felde kann nur durch die vereinten Bemühungen vieler,
an \textls[120]{vielen Punkten} unseres Erdkörpers, erreicht werden. Hr. \textsc{von Humboldt}
hat hiezu bereits einen grossartigen Impuls gegeben, und eine Vereinbarung
zu begründen angefangen, welcher zum Besten der Wissenschaft die
ausgedehnteste Verbreitung zu wünschen ist. Er hat auf eigne Kosten in
Berlin ein besonderes Gebäude für magnetische Beobachtungen errichtet, in
welchem beim Bau durchaus gar kein Eisen gebraucht ist, und dasselbe mit
kostbaren von \textsc{Gambey} in Paris verfertigten Instrumenten ausgerüstet: hier
werden fortwährende Beobachtungen, besonders über die magnetische Declination
und ihre höchst merkwürdige, man kann sagen räthselhafte, tägliche
und stündliche Aenderung angestellt. Allein diese Beobachtungen gewinnen
erst dadurch ihre grösste Wichtigkeit, dass Hr. \textsc{von Humboldt} seine ausgebreiteten
Verbindungen benutzt hat und noch benutzt, um ähnliche correspondirend
gleichzeitige Beobachtungen mit eben solchen Hilfsmitteln an einer
Menge anderer Oerter an den entlegensten Punkten der Erde zu veranlassen.
Gegenwärtig finden solche Statt in Freiberg in Sachsen, in Paris, an vielen
Punkten des russischen Reichs, z. B. Petersburg, Moskwa, Nicolajew; selbst
in Peking und Südamerika, und schon jetzt sind mehrere interessante Resultate
aus dieser Vereinbarung hervorgegangen.

Vor ungefähr einem Jahre machte Hr. \textsc{von Humboldt} in einem Schreiben
an unsern Prof. \textsc{Weber} hierüber einige Mittheilungen, mit der Aufforderung,
auch Göttingen an diesem Plan Theil nehmen zu lassen, dessen Curatorium
stets gern, was den Wissenschaften erspriesslich ist, befördert. Es waren jenem
Briefe zugleich die Preise der Instrumente, wie \textsc{Gambey} in Paris sie liefert
und wie sie an den andern genannten Oertern angewandt werden, beigefügt:
diese Preise beliefen sich auf etwa 4000 Francs. Als Prof. \textsc{Weber} mir damals
diesen Brief mittheilte, konnte ich zwar nicht verkennen, wie sehr wünschenswerth
es sei, dass auch Göttingen an diesen rühmlichen Bestrebungen Theil
nehme, musste jedoch für rathsam halten, einen Antrag darauf einstweilen
noch zu verschieben, da ich selbst eben damals mit Versuchen beschäftigt \HistoricalHead{57}{R}{ÜBER EIN LOKAL FÜR MAGNETISCHE BEOBACHTUNGEN.}\HistoricalFoot{XI1.}{8}\SourceLeaf{62}war, die magnetischen Apparate in ihrer ersten Grundlage wesentlich zu vervollkommnen.

Diese meine Bemühungen, bei welchen ich von dem Prof. \textsc{Weber} vielfältig
unterstützt bin, habe ich im Laufe des Jahres 1832 zur Reife zu bringen
gesucht: meine Erwartungen sind nicht bloss erfüllt, sondern weit übertroffen,
und ich habe die eingerichteten Apparate bereits zu einer Arbeit über die
Intensität des Erdmagnetismus angewandt, die den Gegenstand einer von mir
in der königl. Societät am 15. Dec. v. J. gehaltenen Vorlesung ausmacht.
Einen Bericht über diese Vorlesung in den hiesigen gelehrten Anzeigen\begingroup\GaussNewcommand{\thefootnote}{**)}\footnote{Wie ich soeben erfahre, hat Hr. \textsc{von Humboldt} dieser Anzeige die Ehre erzeigt, sie zu schnellerer Verbreitung in Frankreich selbst ins Französische zu übersetzen.}\endgroup\ beehre
ich mich, beizulegen, da derselbe sowohl einen allgemeinen Begriff von
den neuen Apparaten und deren Leistungen zu geben dienen kann, als auch
die Umstände andeutet, die in dem gegenwärtigen --- wie in \textls[120]{jedem andern}
Local, welches nicht besonders für ähnliche Zwecke angelegt ist --- unmöglich
machen, zu ganz reinen und der Schärfe der Hülfsmittel würdigen Resultaten
zu gelangen.

Ich glaube nunmehro, meine Arbeiten zu derjenigen Reife gebracht zu
haben, um bei dem Königl. Universitäts-Curatorium auf Errichtung eines besonderen
Gebäudes für die verschiedenen auf den Erdmagnetismus sich beziehenden
Beobachtungen antragen zu können. Ich würde eine Pflicht gegen
die hiesige gelehrte Anstalt versäumen, wenn ich nicht jetzt auf die Gelegenheit
aufmerksam machte, wo Göttingen nicht allein auf eine rühmliche Art
in die Reihe anderer schon bestehender und sich immer mehr vervielfältigender
ähnlicher Anlagen eintreten, sondern durch ganz neue Methoden und Hülfsmittel
den andern vorleuchten kann.

In einem solchen Local würden zunächst und hauptsächlich diejenigen
Beobachtungen zu machen sein, für welche die von Hrn. \textsc{von Humboldt} errichteten
und veranlassten Etablissements dienen, also

1. die currenten jeden Tag einigemahl zu bestimmten Stunden anzustellenden
Beobachtungen der Variation der magnetischen Abweichung. Diese
würde in der Regel Prof. \textsc{Harding} gern auf sich nehmen.
\par\Needspace{4\baselineskip}\SourceLeaf{63}\HistoricalHead{58}{L}{PHYSIK, AMTLICHER BERICHT.}\HistoricalFoot{}{}
\noindent\hspace*{\parindent}2. Ähnliche Beobachtungen an bestimmten, unter allen Beobachtern in
den verschiedenen Welttheilen verabredeten Tagen (acht im Jahre) von Viertelstunde
zu Viertelstunde, oder wenigstens von Stunde zu Stunde. Da diese
jedesmahl zwei Tage und eine Nacht en suite befassen, so sind sie nur durch
eine Vertheilung unter mehrere Personen ausführbar; ausser Prof. \textsc{Harding}
und mir wird Prof. \textsc{Weber} stets gern Theil daran nehmen, auch wird dabei
immer auf die Beihülfe dieses und jenes talentvollen Studirenden gerechnet
werden können.

Ausserdem würde ich selbst von Zeit zu Zeit die erst jetzt möglich
werdende viel delicatere Bestimmung der absoluten magnetischen Intensität
vornehmen.

Endlich würde diese Einrichtung zu fast unzähligen andern magnetischen,
galvano-magnetischen und elektromagnetischen Beobachtungen und Messungen
dienen, und gewiss manche bisher noch dunkle Partie in diesen Lehren dadurch
aufgehellet werden können.

Die von mir eingerichteten Apparate empfehlen sich übrigens auch dadurch,
dass sie vergleichungsweise nur geringe Kosten verursachen. Der oben
angegebene Preis der von Herrn \textsc{von Humboldt} und an den andern Orten
gebraucht werdenden Instrumente fällt mithin hier ganz weg, und es handelt
sich bloss um das Gebäude. Zwar würde eines besondern, ganz zu diesem
Zweck eingerichteten Locals nur ein Apparat von beträchtlich grössern Dimensionen,
als die bisher von mir gebrauchten, ganz würdig sein; allein auch
Apparate von solchen beträchtlich grössern Dimensionen würden nur geringe
Kosten machen, die hier gar nicht in Anschlag zu kommen brauchen, sondern
füglich unter den currenten kleinen Ausgaben für die Sternwarte verrechnet
werden könnten. Von den bisher schon vorhandenen beiden Apparaten
könnte etwa der eine demnächst an das physikalische Cabinet abgegeben
werden, während der andere für allerlei erforderliche comparative Messungen
vor wie nach seine Dienste leisten würde.\quad .\ .\ .\ .\hspace{1.1em}.\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .

Göttingen, den 29. Januar 1833.
\nopagebreak[4]\begin{center}\rule{.18\textwidth}{.35pt}\end{center}
\par\endgroup

%% ---- begin parts/magnetic_N1_064.tex (inlined; the line after its last line continues the line that input it)
\par\begingroup\par\Needspace{25\baselineskip}\SourceLeaf{64}\NoSourceHead\HistoricalFoot{}{8\textsuperscript{*}}
\begin{center}
{\Large NACHLASS.}\\[1.3em]
{\large [BERECHNUNG MAGNETISCHER KRÄFTE.]}\par\medskip
\rule{.86\textwidth}{.35pt}\\
{\small [Aus Handbuch 15, Ba, Opuscula varii argumenti.\quad Volumen primum.\quad Brunovici 1800.]}\\
\rule{.86\textwidth}{.35pt}\\[.8em]
[1.]
\end{center}\nopagebreak[4]
\noindent{\small [S. 174]}
\begin{center}\textbf{Zierliche Construction für die magnetische Ablenkung.}\end{center}
\begin{center}
\GaussFigure{o-009}{\begin{tikzpicture}[x=.022cm,y=.022cm,line width=.55pt]
\coordinate (B) at (0,0);\coordinate (C) at (67,126);
\coordinate (D) at (198,0);\coordinate (A) at (301,0);
\draw (B)--(C)--(A);\draw (C)--(D);\draw (B)--(339,0);
\draw (263,10)--(263,-7)--(339,-7)--(339,10);
\node[below left,inner sep=1pt] at (B) {$B$};
\node[above,inner sep=1pt] at (C) {$C$};
\node[below,inner sep=1pt] at (D) {$D$};
\node[below,inner sep=2pt] at (301,-7) {$A$};
\node[below,inner sep=1pt] at (263,-7) {$\scriptstyle N$};
\node[below right,inner sep=1pt] at (339,-7) {$\scriptstyle S$};
\end{tikzpicture}}
\end{center}
\noindent\hspace*{\parindent}\begin{tabular}{@{}ll@{}}
\(A\)&Centrum eines Magnets\\
\(SN\)&Richtung seiner Axe\\
\(AB\)&deren Fortsetzung\\
\(C\)&ein Element freien Magnetismus\\
\(CB\)&senkrecht auf \(AC\)\\
\multicolumn{2}{@{}l@{}}{\(AD=\frac{1}{3}AB\)}
\end{tabular}\par
Dann wird, wenn der Magnetismus in \(C\) südlicher ist, solcher in der
Richtung \(CD\) angezogen; ist er nördlicher, in der entgegengesetzten abgestossen
mit einer Intensität
\[
=\frac{DC}{AD\mathpunct{.}AC^3}\times M,
\]
\noindent wo \(M\) das statische Moment des freien Magnetismus des Magnets in \(A\) ist.
\par\endgroup

%% ---- begin parts/magnetic_N2_065_066a.tex (inlined; the line after its last line continues the line that input it)
\par\begingroup\par\Needspace{10\baselineskip}\SourceLeaf{65}\HistoricalHead{60}{L}{PHYSIK. NACHLASS.}
\begin{center}[2.]\end{center}\nopagebreak[4]
\noindent{\small [S. 185]}
\begin{center}\textbf{Rechnung für die Wirkung eines Magnets \(SN\) in grosser Ferne \(AP=r\).}\end{center}
\begin{center}
\GaussFigure{o-010}{
}
\end{center}
\noindent\begin{tabular}{@{}p{.10\textwidth}p{.86\textwidth}@{}}
\(u\)&Winkel zwischen \(AN\) und \(AP\)\\
\(PQ\)&Richtung der Kraft, welche in \(P\) auf positives magn. Fluidum wirkt\\
\(v\)&Winkel zwischen der Fortsetzung von \(AP\) und \(PQ\)
\end{tabular}\par
\noindent \(u\) und \(v\) werden nach einerlei Seite (beide von der linken nach der rechten
\begin{center}oder beide umgekehrt) gezählt\end{center}
\noindent\begin{tabular}{@{}p{.10\textwidth}p{.86\textwidth}@{}}
\(m\)&Moment des Magnetismus des Magnets \(SN\)\\
\(SN\)&seine magn[etische] Axe
\end{tabular}\par
\indent Dann ist
\[\operatorname{tang}v=\tfrac12\operatorname{tang}u\]
\noindent Stärke der Kraft
\[
\begin{aligned}
&\frac{m}{r^3}\surd(4\cos u^2+\sin u^2)\\
={}&\frac{m}{r^3}\surd(3\cos u^2+1)\\
={}&\frac{m}{r^3}\surd(4-3\sin u^2)\\
={}&\frac{m}{r^3}\surd(\tfrac52+\tfrac32\cos2u).
\end{aligned}
\]
\noindent Man kann diese Kraft auf drei verschiedene Arten in zwei zerlegen.
\par\medskip
\noindent\begin{tabular}{@{}p{.06\textwidth}cp{.66\textwidth}@{}}
I.&\(\dfrac{m}{r^3}\)&parallel mit \(NS\),\\[.6em]
&\(\dfrac{3m\cos u}{r^3}\)&nach Richtung \(AP\).
\end{tabular}\par\smallskip
\Needspace{12\baselineskip}\noindent{\small [S. 186]}\par\nobreak\smallskip
\noindent\begin{tabular}{@{}p{.06\textwidth}cp{.66\textwidth}@{}}
II.&\(\dfrac{2m}{r^3}\cos u\)&nach \(AP\),\\[.6em]
\leavevmode\SourceLeaf{66a}\HistoricalHead{61}{R}{BERECHNUNG MAGNETISCHER KRÄFTE.}&\(\dfrac{m}{r^3}\sin u\)&nach der darauf senkrechten Richtung oder der Richtung, die
mit \(AN\) den Winkel \(u+90^0\) macht.\\[.6em]
III.&\(\dfrac{3m}{2r^3}\)&nach \(AP'\), wo \(NAP=PAP'\),\\[.6em]
&\(\dfrac{m}{2r^3}\)&parallel mit \(SN\).
\end{tabular}
\par\smallskip\noindent[\textit{Redaktioneller Beitrag von Clemens Schaefer ausgelassen.}]\par
\par\endgroup
%% ---- begin parts/magnetic_N3_066b_067a.tex (inlined; the line after its last line continues the line that input it)
\begingroup\par\Needspace{10\baselineskip}\SourceLeaf{66b}\HistoricalHead{61}{R}{BERECHNUNG MAGNETISCHER KRÄFTE.}
\begin{center}
[3.]\par\medskip\rule{.86\textwidth}{.35pt}\\
{\small [Aus Handbuch 19, Be, Kleine Aufsätze aus verschiedenen Theilen der Mathematik.\\
Angefangen im März 1809, S. 185.]}\\
\rule{.86\textwidth}{.35pt}
\end{center}\nopagebreak[4]
\noindent\hspace*{\parindent}Die eine Bedingung zwischen Declinationen und Intensitäten kann am
einfachsten analytisch so dargestellt werden.

Es sein die Coordinaten von drei Orten \(x,y;\ x',y';\ x'',y''\); die partiellen
horizontalen magnetischen Kräfte an denselben \(\xi,\eta;\ \xi',\eta';\ \xi'',\eta''\). Dann ist
\[
\begin{aligned}
0={}&\xi x'+\xi'x''+\xi''x-\xi x''-\xi'x-\xi''x'\\
&{}+\eta y'+\eta'y''+\eta''y-\eta y''-\eta'y-\eta''y'.
\end{aligned}
\]
\noindent Geometrisch so:
\par\indent Es sein beim Durchschreiten des Umfangsdreiecks, welches die drei
Punkte 0, 1, 2 bilden, die Drei Seiten \(r'',r,r'\), deren Azimuthe \(A'',A,A'\); die
Drei Declinationen \(\delta,\delta',\delta''\); die Drei horizontalen Intensitäten \(h,h',h''\), so ist
\[
0=rh\cos(A-\delta)+r'h'\cos(A'-\delta')+r''h''\cos(A''-\delta'').
\]
\noindent NB. die Declinationen sind gegen Einen bestimmten Meridian zu nehmen.
\par\Needspace{5\baselineskip}\SourceLeaf{67a}\par\noindent[\textit{Redaktioneller Beitrag von Clemens Schaefer ausgelassen.}]\par
\par\endgroup
%% ---- begin parts/magnetic_N4_067b.tex (inlined; the line after its last line continues the line that input it)
\begingroup\par\Needspace{10\baselineskip}\SourceLeaf{67b}\HistoricalHead{62}{L}{PHYSIK. NACHLASS.}
\begin{center}
\rule{.25\textwidth}{.35pt}\\
{\small [Aus Handbuch 15, Ba.]}\\
\rule{.25\textwidth}{.35pt}\\[.8em]
[4.]
\end{center}\nopagebreak[4]
\noindent{\small [S. 191]}
\begin{center}\textbf{Stärke eines Inductionsstosses.}\end{center}
\noindent\hspace*{\parindent}Es sei \(a\) die Elongation, auf welche die Nadel getrieben werden würde,
wenn keine Dämpfung vorhanden wäre. \(\varphi,\theta\) in der Bedeutung der Res. 1837.

Es wird dann
\begin{center}
\GaussNewcommand{\arraystretch}{2.5}
\begin{tabular}{ll}
erste wirkliche Elongation&\( +a\theta^{\frac12-\frac{\varphi}{\pi}}\),\\
zweite&\( -a\theta^{\frac32-\frac{\varphi}{\pi}}\),\\
dritte&\( +a\theta^{\frac52-\frac{\varphi}{\pi}}\)
\end{tabular}\\
u.s.w.\par\medskip
\begin{tabular}{ll}
also erster Schwingungsbogen&\(a(1+\theta)\theta^{\frac12-\frac{\varphi}{\pi}}\),\\
zweiter&\(a(1+\theta)\theta^{\frac32-\frac{\varphi}{\pi}}\).
\end{tabular}
\end{center}
\par\endgroup
%% ---- begin parts/magnetic_N5_067c_068a.tex (inlined; the line after its last line continues the line that input it)
\begingroup\par\Needspace{10\baselineskip}\SourceLeaf{67c}\HistoricalHead{62}{L}{PHYSIK. NACHLASS.}
\begin{center}[5.]\end{center}\nopagebreak[4]
\noindent{\small [S. 187]}
\begin{center}\textbf{Ruhige Hinüberführung zu einem andern Gleichgewichtszustand.}\end{center}
\noindent\hspace*{\parindent}\begin{tabular}{@{}l@{}}
Zwei Zeitintervalle \(t,t'\)\\
Schwingungsdauer \(T\)\\
Logarithmisches Decrement \(\lambda\)\\
\(R\) Quadrant
\end{tabular}
\par\Needspace{4\baselineskip}\SourceLeaf{68a}\HistoricalHead{63}{R}{BERECHNUNG MAGNETISCHER KRÄFTE.}
\indent Es sei
\[
P=\frac{2Rt}{T},\quad Q=\frac{2Rt'}{T},
\]
\[
\log p=-\frac{\lambda}{[2R]}P,\quad\log q=+\frac{\lambda}{[2R]}Q,
\]
\noindent Gleichungen:
\[
\begin{aligned}
p\cos P+q\cos Q&=1,\\
p\sin P&=q\sin Q.
\end{aligned}
\]
\begin{center}
\GaussFigure{o-011}{\begin{tikzpicture}[x=.018cm,y=.018cm,line width=.55pt]
\draw (0,0)--(133,82)--(193,4)--cycle;
\node[above left,inner sep=1pt] at (67,45) {$q$};
\node[above right,inner sep=1pt] at (164,48) {$p$};
\node[below,inner sep=1pt] at (99,2) {$1$};
\node at (34,15) {$Q$};\node at (174,16) {$P$};
\end{tikzpicture}}
\end{center}
\noindent Daraus
\[
\frac{1+pp-qq}{2p}=\cos P,\quad
\frac{1+qq-pp}{2q}=\cos Q,
\]
\[
\cos(P+Q)=\frac{pp+qq-1}{2pq}.
\]
\noindent{\small [S. 186]}\par
\noindent Die auf der folgenden Seite stehende
Aufgabe wird auf folgende Gleichung mit \textls[120]{Einer} unbekannten Grösse \((P)\) gebracht
(weil \(p=10^{-\lambda P}\))
\[
\frac{\log(1-2p\cos P+pp)}{\operatorname{Arc\,tg}\dfrac{p\sin P}{1-p\cos P}}=\frac{\lambda}{R}.
\]
\par\noindent[\textit{Redaktioneller Beitrag von Clemens Schaefer ausgelassen.}]\par
\par\endgroup
%% ---- begin parts/magnetic_N6_068b_069a.tex (inlined; the line after its last line continues the line that input it)
\begingroup\par\Needspace{10\baselineskip}\SourceLeaf{68b}\HistoricalHead{63}{R}{BERECHNUNG MAGNETISCHER KRÄFTE.}
\begin{center}
\rule{.25\textwidth}{.4pt}\\
\textbf{[Aus Handbuch 19, Be.]}\\[-.3ex]
\rule{.25\textwidth}{.4pt}
\end{center}\nopagebreak[4]
\begin{center}[6.]\end{center}\nopagebreak[4]
\noindent{\small [S. 199]}
\begin{center}\textbf{Aufgabe.}\end{center}
\indent Fünf Commutationen des galvanischen Stromes so anzuordnen, dass zwei
in der Kette befindliche Nadeln nachher eben so grosse Schwingungen haben,
wie vorher.

Es sein \(\dfrac{180^0}{n},\ \dfrac{180^0}{n'}\) die Schwingungszeiten der beiden Nadeln,
\[
T-t,\ T-u,\ T,\ T+u',\ T+t'
\]
\par\Needspace{4\baselineskip}\SourceLeaf{69a}\HistoricalHead{64}{L}{PHYSIK. NACHLASS.}
\noindent die Augenblicke der fünf Commutationen. Die vorgeschriebene Bedingung
erfordert, dass
\[
\begin{array}{r@{}c@{}l}
\cos nt-\cos nu&{}+1{}&-\cos nu'+\cos nt'=0,\\
\sin nt-\sin nu&&+\sin nu'-\sin nt'=0,\\
\cos n't-\cos n'u&{}+1{}&-\cos n'u'+\cos n't'=0,\\
\sin n't-\sin n'u&&+\sin n'u'-\sin n't'=0.
\end{array}
\]
\noindent Der zweiten und vierten Gleichung wird Genüge geleistet, indem man \(u'=u,\)
\(t'=t\) setzt. Wir haben demnach
\[
\begin{aligned}
\cos nu-\cos nt&=\tfrac12,\\
\cos n'u-\cos n't&=\tfrac12,
\end{aligned}
\]
\noindent woraus sich \(t\) und \(u\) leicht durch Versuche bestimmen lassen. So findet sich
für die Schwingungsdauern \(20^{\prime\prime}6\) und \(43^{\prime\prime}1\)
\[
t=21^{\prime\prime}00,\quad u=13^{\prime\prime}72.
\]
\noindent Die Zeiten der Commutationen folgen also so aufeinander
\[
0;\ 7^{\prime\prime}28;\ 21^{\prime\prime}00;\ 34^{\prime\prime}72;\ 42^{\prime\prime}00.
\]
\par\endgroup
%% ---- begin parts/magnetic_N7_069b_071a.tex (inlined; the line after its last line continues the line that input it)
\begingroup\par\Needspace{10\baselineskip}\SourceLeaf{69b}\HistoricalHead{64}{L}{PHYSIK. NACHLASS.}
\begin{center}[7.]\end{center}\nopagebreak[4]
\noindent{\small [S. 214]}
\begin{center}\textbf{Inducirte gemischte Bewegung.}\end{center}
\noindent\hspace*{\parindent}\begin{tabular}{@{}l@{\quad}l@{}}
Schwingungsdauer des inducirenden Stabes&\(\dfrac{180^0}{n}=60^{\prime\prime}4\)\\[1ex]
Schwingungsdauer des passiven Stabes&\(\dfrac{180}{N}=20^{\prime\prime}6\)
\end{tabular}\par
\indent Dadurch wird die gemischte Bewegung inducirt, wenn die Verbindung
zur Zeit \(\theta\) anfängt, und für die Zeit \(0\) der inducirende Stab mit positiver
Bewegung durch die Mitte geht:
\[
\begin{aligned}
&(N\cos n\theta\sin N\theta-n\sin n\theta\cos N\theta)\sin Nt\\
&+(N\cos n\theta\cos N\theta+n\sin n\theta\sin N\theta)\cos Nt\\
&-N\cos nt.
\end{aligned}
\]
\noindent Hebt man die Verbindung zur Zeit \(\theta'\) auf und schliesst sie wieder zur Zeit
\(\theta''\), so ist die gemischte Bewegung hernach\SourceLeaf{70}\HistoricalHead{65}{R}{BERECHNUNG MAGNETISCHER KRÄFTE.}\HistoricalFoot{XI1.}{9}
\[
\begin{aligned}
&\left\{\begin{aligned}
&N\cos n\theta\sin N\theta-n\sin n\theta\cos N\theta\\
&-N\cos n\theta'\sin N\theta'+n\sin n\theta'\cos N\theta'\\
&+N\cos n\theta''\sin N\theta''-n\sin n\theta''\cos N\theta''
\end{aligned}\right\}\sin Nt\\[1ex]
&+\left\{\begin{aligned}
&N\cos n\theta\cos N\theta+n\sin n\theta\sin N\theta\\
&-N\cos n\theta'\cos N\theta'-n\sin n\theta'\sin N\theta'\\
&+N\cos n\theta''\cos N\theta''+n\sin n\theta''\sin N\theta''
\end{aligned}\right\}\cos Nt\\[1ex]
&-N\cos nt.
\end{aligned}
\]
\noindent Um die Coefficienten von \(\sin Nt\) und \(\cos Nt\) verschwinden zu machen, ist
am einfachsten
\[
\begin{aligned}
\theta&=-u,\\
\theta'&=0,\\
\theta''&=+u
\end{aligned}
\]
\noindent zu setzen, wodurch der ersten Bedingung von selbst Genüge geschieht, und
die zweite noch erfordert:
\[
N(2\cos nu\mathpunct{.}\cos Nu-1)+n\mathpunct{.}2\sin nu\mathpunct{.}\sin Nu=0
\]
\noindent oder
\[
(N+n)\cos(N-n)u+(N-n)\cos(N+n)u=N.
\]
\noindent Für unsere Zahlen ergiebt sich
\[
\begin{alignedat}{2}
(N+n)u&=0^{\mathrm R}{,}977766\qquad&Nu&=0^{\mathrm R}{,}729095\\
(N-n)u&=0^{\phantom{\mathrm R}}{,}480425&nu&=0^{\phantom{\mathrm R}}{,}248671\\
&&u&=7^{\prime\prime}5096.
\end{alignedat}
\]
\par\Needspace{5\baselineskip}\SourceLeaf{71a}\par\noindent[\textit{Redaktioneller Beitrag von Clemens Schaefer ausgelassen.}]\par\endgroup
%% ---- begin parts/magnetic_N8_071b_072a.tex (inlined; the line after its last line continues the line that input it)
\begingroup\par\Needspace{10\baselineskip}\SourceLeaf{71b}\HistoricalHead{66}{L}{PHYSIK. NACHLASS.}
\begin{center}[8.]\end{center}\nopagebreak[4]
\noindent{\small [S. 207]}
\begin{center}\textbf{[Zurückwerfungsmethode.]}\end{center}\nopagebreak[4]
\indent Der Lauf der Elongationen, bei abwechselnd angebrachten Inductionsstössen
kann am übersichtlichsten so dargestellt werden:
\par\noindent\hspace*{\parindent}\(\log\dfrac1{\mu\mu}=\text{Decrem. Logarithm.}\)
\par\noindent\hspace*{\parindent}\(x\) Wirkung eines Elongationsstosses
\par\noindent\hspace*{\parindent}Elongationen (zum natürlichen Ruhestand hinzuzusetzen):
\[
\begin{aligned}
&-\frac{\mu^3}{1+\mu^4}x+e\\[1ex]
&-\frac{\mu}{1+\mu^4}x-e\mu\mu\\[1ex]
&+\frac{\mu^3}{1+\mu^4}x+e\mu^4\\[1ex]
&+\frac{\mu}{1+\mu^4}x-e\mu^6\\[1ex]
&-\frac{\mu^3}{1+\mu^4}x+e\mu^8\\[1ex]
&-\frac{\mu}{1+\mu^4}x-e\mu^{10}
\end{aligned}
\]
\begin{center}etc.\end{center}
\par\Needspace{5\baselineskip}\SourceLeaf{72a}\HistoricalHead{67}{R}{BERECHNUNG MAGNETISCHER KRÄFTE.}
\par\noindent[\textit{Redaktioneller Beitrag von Clemens Schaefer ausgelassen.}]\par\endgroup
%% ---- begin parts/magnetic_N9_072b_073a.tex (inlined; the line after its last line continues the line that input it)
\begingroup\par\Needspace{10\baselineskip}\SourceLeaf{72b}\HistoricalHead{67}{R}{BERECHNUNG MAGNETISCHER KRÄFTE.}\HistoricalFoot{}{9\textsuperscript{*}}
\begin{center}[9.]\end{center}\nopagebreak[4]
\noindent{\small [S. 217]}
\begin{center}\textbf{Berechnung gedämpfter Bewegungen der Magnetnadel.}\end{center}
\noindent\hspace*{\parindent}\begin{tabular}{@{}l@{}}
\(T\) Schwingungsdauer (vergrösserte)\\
\(a:b\) Abnahme-Verhältniss der Bogen\\
\(t,t+T\) Beobachtungszeiten\\
\(A,A+\Delta\) Stand\\
\(k\) Modulus der brigg. Log.
\end{tabular}\par
\indent Dann gilt der Stand \(A+\dfrac{a}{a+b}\Delta\) für die Zeit
\[
t+\left(\frac{a}{a+b}-\frac{2\log\left(\dfrac ab\right)}{k\left(\pi^2+\left[\dfrac1{k^2}\right]\left(\log\dfrac ab\right)^2\right)}\right)
\]
\noindent oder, wenn man
\[
\frac{\log\dfrac ab}{k\pi}=\operatorname{tg}\varphi
\]
\par\Needspace{4\baselineskip}\SourceLeaf{73a}\HistoricalHead{68}{L}{PHYSIK. NACHLASS.}
\noindent setzt, wo dann \(T\cos\varphi\) die ungedämpfte Schwingungsdauer wird,
\[
t+\left(\frac{a}{a+b}-\frac{\sin2\varphi}{\pi}\right)T.
\]
\noindent{\small\itshape [Redaktioneller Zusatz ausgelassen.]}\par
\par\noindent[\textit{Redaktioneller Beitrag von Clemens Schaefer ausgelassen.}]\par
\par\endgroup
%% ---- begin parts/magnetic_N10_073b.tex (inlined; the line after its last line continues the line that input it)
\begingroup\par\Needspace{10\baselineskip}\SourceLeaf{73b}\HistoricalHead{68}{L}{PHYSIK. NACHLASS.}
\begin{center}[10.]\end{center}\nopagebreak[4]
\noindent{\small [S. 207]}
\begin{center}\textbf{Rotationscommutatoren mit drei Gleisen.}\end{center}
\begin{center}
\GaussFigure{o-012}{\begin{tikzpicture}[x=.011cm,y=.011cm,line width=.55pt]
\draw (0,140)--(1020,140);
\draw (0,70)--(1020,70);
\draw (68,3)--(938,3);
\draw (73,140)--(73,70) (377,140)--(377,70) (661,140)--(661,70);
\draw (241,70)--(241,3) (519,70)--(519,3) (804,70)--(804,3);
\foreach \x/\y in {158/140,91/70,268/70,158/3}{\draw[fill=white] (\x,\y) circle[radius=7];}
\node[above,inner sep=1pt] at (158,147) {$a$};
\node[below,inner sep=1pt] at (91,63) {$b$};
\node[below,inner sep=1pt] at (268,63) {$c$};
\node[below,inner sep=1pt] at (158,-4) {$d$};
\foreach \x/\y in {239/140,518/140,802/140,155/70,307/70,447/70,588/70,730/70,874/70,377/3,659/3}{
  \draw[white,line width=2pt] (\x,\y-7)--(\x,\y+7);
  \draw (\x-2.4,\y-8)--(\x-2.4,\y+8) (\x+2.4,\y-8)--(\x+2.4,\y+8);
}
\end{tikzpicture}}
\end{center}
\indent Die rothen Linien bedeuten metallene Gleise, auf welchen gleichzeitig
die Enden von vier Metalldrähten \(a,b,c,d\) sich bewegen; die schwarzen Einschnitte
sind Unterbrechungen des metallischen Zusammenhanges.
\par\endgroup
%% ---- begin parts/magnetic_N11_073c_075.tex (inlined; the line after its last line continues the line that input it)
\begingroup\par\Needspace{10\baselineskip}\SourceLeaf{73c}\HistoricalHead{68}{L}{PHYSIK. NACHLASS.}
\begin{center}[11.]\end{center}\nopagebreak[4]
\noindent{\small [S. 209]}
\begin{center}\textbf{Induktionsversuche.}\end{center}
\noindent\begin{tabular}{@{}l@{\quad}l@{}}
\multicolumn{1}{c}{\textls[120]{Widerstand}}&\multicolumn{1}{c}{\textls[120]{Erregungskraft}}\\[1ex]
\(1\) im Multiplikator.&\(e\) durch den ersten Erreger.\\
\(r\) im ersten Erreger, Induktionsrolle.&\(E\) durch den zweiten Erreger.\\
\(R\) im zweiten Erreger, Induktionsrad.&
\end{tabular}
\par\medskip\noindent\textls[120]{Wirkungen}
\[
\left.\begin{array}{l}a,\ b,\ c\\A,\ B,\ C\end{array}\right\}
\left.\begin{array}{l}\text{durch ersten}\\\text{durch zweiten}\end{array}\right\}
\text{Erreger}\left\{\begin{array}{l}\text{je nachdem der andere ausgeschlossen, oder}\\
\text{ohne oder mit Theilung in der Kette ist.}\end{array}\right.
\]
\par\Needspace{4\baselineskip}\SourceLeaf{74}\HistoricalHead{69}{R}{BERECHNUNG MAGNETISCHER KRÄFTE.}
\indent Es ist dann
\[
\begin{alignedat}{2}
a&=\frac{e}{1+r}\qquad&A&=\frac{E}{1+R}\\[1ex]
b&=\frac{e}{1+r+R}&B&=\frac{E}{1+r+R}\\[1ex]
c&=\frac{eR}{r+R+rR}&C&=\frac{Er}{r+R+Rr}.
\end{alignedat}
\]
\noindent Ferner
\[
\begin{aligned}
aB+bA-aA=h\ \text{gesetzt, also}\ h&=\frac{eE}{(1+r)(1+R)(1+r+R)}\\
h&=bB-(a-b)(A-B)
\end{aligned}
\]
\[
\begin{alignedat}{2}
e&=\frac{abA}{h}\qquad&E&=\frac{ABa}{h}\\[1ex]
r&=\frac{a(A-B)}h&R&=\frac{A(a-b)}h\\[1ex]
1+r&=\frac{bA}h&1+R&=\frac{aB}h\\[1ex]
1+r+R&=\frac{aA}h.
\end{alignedat}
\]
\begin{center}Bedingungsgleichungen\end{center}
\[
\begin{aligned}
0&=abA+acA-abC-acB-bcA\\
0&=aAB+bAC-cAB-bAC-aBC
\end{aligned}
\]
\begin{center}oder\end{center}
\[
\begin{aligned}
ab(A-C)&=ch\\
AB(a-c)&=Ch
\end{aligned}
\]
\begin{center}oder einfacher\end{center}
\[
\begin{aligned}
0&=\frac Aa+\frac Bb+\frac Cc-\frac Ab-\frac Ac\\[1ex]
0&=\frac aA+\frac bB+\frac cC-\frac aB-\frac aC
\end{aligned}
\]
\begin{center}oder\end{center}
\[
\begin{aligned}
0&=\frac Aa-\frac{A-B}b-\frac{A-C}c\\[1ex]
0&=\frac aA-\frac{a-b}B-\frac{a-c}C.
\end{aligned}
\]
\noindent Am besten
\[
\frac Rr=\frac aA\frac{A-C}{a-c}=\frac Aa\frac{a-b}{A-B}=\frac{Bc}{Cb}.
\]
\begin{center}\rule{.23\textwidth}{.4pt}\end{center}
\noindent{\small [S. 210]}
\par\indent Die umstehenden Relationen stellen sich auch so dar.
\begin{center}(\(\mu\) Widerstand im Multiplicator)\end{center}
\[
\begin{aligned}
(1)&=\frac E{\mu+R}\\[1ex]
(2)&=\frac E{\mu+r+R}\\[1ex]
(3)&=\frac{Er}{\mu r+\mu R+rR}\\[1ex]
(4)&=(1)-(2)=\frac{Er}{(\mu+R)(\mu+r+R)}\\[1ex]
(5)&=(1)-(3)=\frac{E\mu R}{(\mu+R)(\mu r+\mu R+rR)}
\end{aligned}
\]
\[
\begin{aligned}
(6)&=\frac e{\mu+r}\\[1ex]
(7)&=\frac e{\mu+r+R}\\[1ex]
(8)&=\frac{eR}{\mu r+\mu R+rR}\\[1ex]
(9)&=(6)-(7)=\frac{eR}{(\mu+r)(\mu+r+R)}\\[1ex]
(10)&=(6)-(8)=\frac{e\mu r}{(\mu+r)(\mu r+\mu R+rR)}.
\end{aligned}
\]
\par\Needspace{10\baselineskip}\SourceLeaf{75}\HistoricalHead{70}{L}{PHYSIK. NACHLASS.}
\begin{center}Bedingungsgleichungen.\end{center}
\[
\begin{aligned}
\frac{(1)\mathpunct{.}(1)}{(4)\mathpunct{.}(5)}&=\frac{(6)\mathpunct{.}(6)}{(9)\mathpunct{.}(10)}\\[1ex]
\frac{(1)\mathpunct{.}(2)}{(3)\mathpunct{.}(5)}&=\frac{(6)\mathpunct{.}(7)}{(8)\mathpunct{.}(10)}\\[1ex]
\frac{(1)\mathpunct{.}(3)}{(2)\mathpunct{.}(4)}&=\frac{(6)\mathpunct{.}(8)}{(7)\mathpunct{.}(9)}
\end{aligned}
\]
\noindent oder
\[
\begin{aligned}
(1)\mathpunct{.}(1)\mathpunct{.}(9)\mathpunct{.}(10)&=(4)\mathpunct{.}(5)\mathpunct{.}(6)\mathpunct{.}(6)\\
(1)\mathpunct{.}(2)\mathpunct{.}(8)\mathpunct{.}(10)&=(3)\mathpunct{.}(5)\mathpunct{.}(6)\mathpunct{.}(7)\\
(1)\mathpunct{.}(3)\mathpunct{.}(7)\mathpunct{.}(9)&=(2)\mathpunct{.}(4)\mathpunct{.}(6)\mathpunct{.}(8)
\end{aligned}
\]
\[
\begin{aligned}
\frac Rr&=\frac{(1)\mathpunct{.}(9)}{(6)\mathpunct{.}(4)}=\frac{(5)\mathpunct{.}(6)}{(10)\mathpunct{.}(1)}=\frac{(2)\mathpunct{.}(8)}{(7)\mathpunct{.}(3)}\\[1ex]
\frac r\mu&=\frac{(4)\mathpunct{.}(8)}{(5)\mathpunct{.}(7)}=\frac{(3)\mathpunct{.}(4)\mathpunct{.}(6)}{(1)\mathpunct{.}(2)\mathpunct{.}(10)}=\frac{(1)\mathpunct{.}(3)\mathpunct{.}(9)}{(2)\mathpunct{.}(5)\mathpunct{.}(6)}\\[1ex]
\frac R\mu&=\frac{(3)\mathpunct{.}(9)}{(2)\mathpunct{.}(10)}=\frac{(1)\mathpunct{.}(8)\mathpunct{.}(9)}{(5)\mathpunct{.}(6)\mathpunct{.}(7)}=\frac{(4)\mathpunct{.}(6)\mathpunct{.}(8)}{(1)\mathpunct{.}(7)\mathpunct{.}(10)}
\end{aligned}
\]
\[
\begin{alignedat}{2}
\frac Er&=\frac{(1)\mathpunct{.}(2)}{(4)}\qquad&\frac eR&=\frac{(6)\mathpunct{.}(7)}{(9)}\\[1ex]
\frac ER&=\frac{(2)\mathpunct{.}(6)}{(9)}&\frac er&=\frac{(1)\mathpunct{.}(7)}{(4)}\\[1ex]
\frac{Er}{\mu R}&=\frac{(1)\mathpunct{.}(3)}{(5)}&\frac{eR}{\mu r}&=\frac{(6)\mathpunct{.}(8)}{(10)}.
\end{alignedat}
\]
\par\noindent[\textit{Redaktioneller Beitrag von Clemens Schaefer ausgelassen.}]\par\endgroup

%% ---- begin parts/magnetic_N12_076.tex (inlined; the line after its last line continues the line that input it)
\par\begingroup\par\Needspace{10\baselineskip}\SourceLeaf{76}\HistoricalHead{71}{R}{BERECHNUNG MAGNETISCHER KRÄFTE.}
\begin{center}[12.]\end{center}\nopagebreak[4]
\noindent\rule{\textwidth}{.4pt}\par
\begin{center}\small [Aus Handbuch 21, Bg. Aufsätze, Notizen und Rechnungen zur Mathematik und Astronomie gehörig.\\
Angefangen September 1813, S. 19.]\end{center}
\noindent\rule{\textwidth}{.4pt}
\begin{center}\textbf{Theorem über die Anziehung.}\end{center}
\indent Ein Körper von irgend einer beliebigen Gestalt und Zusammensetzung
übt in jedem Punkte des Raum’s eine bestimmte Anziehung aus. Sobald
man überall deren \textls[120]{Richtung} angeben kann, ist man auch im Stande ihre
Intensität anzugeben, ohne die Gestalt des Körpers selbst zu kennen. Denkt
man sich nemlich eine unendlich enge Röhre deren Wände eine solche Gestalt
haben, dass sie überall von der Richtung der Anziehung tangiert werden,
so ist die Anziehung überall der Weite proportional.

NB. Der Satz ist nicht allgemein zu verstehen; bloss die Intensitäten
in \textls[120]{derselben} Röhre kann man so unter sich vergleichen, nicht aber in verschiedenen
Röhren.

Die Vergleichung wird vollständig, indem man zugleich die Systeme
der Flächen betrachtet, gegen welche die Richtung normal ist.
\par\noindent[\textit{Redaktioneller Beitrag von Clemens Schaefer ausgelassen.}]\par
\bigskip\nopagebreak[4]\begin{center}\rule{.23\textwidth}{.4pt}\end{center}
\par\endgroup

%% ---- begin parts/magnetic_letter1_077a.tex (inlined; the line after its last line continues the line that input it)
\par\begingroup\par\Needspace{13\baselineskip}\SourceLeaf{77a}\NoSourceHead
\begin{center}\Large\textls[160]{BRIEFWECHSEL.}\end{center}\nopagebreak[4]
\bigskip\begin{center}[1.]\end{center}\nopagebreak[4]
\begin{center}\textsc{Gauss} an \textsc{Gerling}.\quad Göttingen, 14. Februar 1832.\end{center}\nopagebreak[4]
\noindent . . . . . . . . . . . . . . . . . . . .\par
\indent Ich habe mich in der letzten Zeit etwas mit dem Magnetismus überhaupt
beschäftigt, namentlich auch die Intensität des Erdmagnetismus auf eine absolute,
klar verständliche Einheit zu bringen gesucht. Ich finde, dass sie
immer die Form hat \(\dfrac{\sqrt g}{r}\), wo \(g\) eine Gewicht und \(r\) eine Linie ist. Nach
einigen Versuchen ist in Göttingen, wenn \(r\) ein Zoll ist, \(g\) nur \textls[120]{wenige
Milligramme} gross. Die Zeit ist heute zu kurz, mich weiter darüber zu
erklären, zumahl da meine Rechnungen noch nicht reif sind. . . . . . . . . .
\par\endgroup
%% ---- begin parts/magnetic_letter2_077b_078a.tex (inlined; the line after its last line continues the line that input it)
\begingroup\par\Needspace{10\baselineskip}\SourceLeaf{77b}\NoSourceHead
\begin{center}[2.]\end{center}\nopagebreak[4]
\begin{center}\textsc{Gauss} an \textsc{Olbers}.\quad Göttingen, 18. Februar 1832.\end{center}\nopagebreak[4]
\begin{center}
\rule{.70\textwidth}{.4pt}\\
{\small [\textsc{Wilhelm Olbers}, Sein Leben und seine Werke II, 2, 1909, S. 584.]}\\[-.3ex]
\rule{.70\textwidth}{.4pt}
\end{center}
\noindent . . . . . . . . . . . . . . . . . . . . .\par
\indent Ich beschäftige mich jetzt mit dem Erdmagnetismus, namentlich mit einer
\textls[120]{absoluten} Bestimmung von dessen Intensität. Freund \textsc{Weber} macht nach
meiner Angabe die Versuche. So wie man z. B. von Geschwindigkeit nur
durch Ansetzung einer Zeit und eines Raums einen klaren Begriff geben kann,
so, finde ich, muss zur vollständigen Bestimmung der Intensität des Erdmagnetismus
angegeben werden 1) ein Gewicht \(=p\), 2) eine Linie \(=r\), und dann
kann man den Erdmagnetismus durch \(\dfrac{\sqrt p}{r}\) ausdrücken, d. i. ein doppelt ge\HistoricalHead{73}{R}{GAUSS AN OLBERS.}\SourceLeaf{78a}wordener Erdmagnetismus, würde bei gleichem \(r\) ein viermahl so grosses Gewicht,
oder bei gleichem Gewicht ein halbsogrosses \(r\) herbeiführen. Es
scheint, dass, wenn man für \(r\) einen Zoll nimmt, \(p\) wohl nur wenige Milligramm
beträgt. Die Versuche sind aber noch nicht vollständig. Ich werde,
wenn es Sie interessirt, Ihnen gern demnächst etwas Näheres mittheilen und
bemerke nur, dass man dabei \textls[120]{zwei} Nadeln \(A\) und \(B\) nöthig hat (die eine ist
übrigens ein Stab), dass die Wirkung des Erdmagnetismus auf \(B\) mit der
Wirkung von \(A\) auf \(B\) vergleichbar ist, insofern man letztere in bestimmter
nicht zu kleiner Entfernung spielen lässt, deren Cubus die letztere Wirkung
umgekehrt proportional ist; die Wirkung des Erdmagnetismus auf \(A\) hingegen
ist mit dem Momente eines Gewichts, Produkt des Letzteren in eine Linie,
vergleichbar, was dann entweder durch die Wage, indem man ein kleines
Gewicht jene Wirkung aufheben lässt, oder durch Beobachtung der Schwingungszeiten
ausgemittelt werden kann.

Auch für Declination und Inclination hoffe ich, mehrere neue Verbesserungen
mit \textsc{Webers} Hilfe angeben zu können. . . . . . . . . . . . . . . .
\par\endgroup
%% ---- begin parts/magnetic_letter3_078b_082a.tex (inlined; the line after its last line continues the line that input it)
\begingroup\par\Needspace{10\baselineskip}\SourceLeaf{78b}\HistoricalHead{73}{R}{GAUSS AN OLBERS.}\HistoricalFoot{XI1.}{10}
\begin{center}[3.]\end{center}\nopagebreak[4]
\begin{center}\textsc{Gauss} an \textsc{Schumacher}.\quad Göttingen, den 3. März 1832.\end{center}\nopagebreak[4]
\begin{center}
\rule{.70\textwidth}{.4pt}\\
{\small [Briefwechsel zwischen \textsc{Gauss} und \textsc{Schumacher} II, S. 295.]}\\[-.3ex]
\rule{.70\textwidth}{.4pt}
\end{center}\nopagebreak[4]
\noindent . . . . . . . . . . . . . . . . . . . . .\par
\indent Ich bin, wie Sie leicht denken können, zu wissenschaftlichen Arbeiten lange
Zeit wenig aufgelegt gewesen, habe aber doch in der letzten Zeit ein ziemlich
lebhaftes Interesse für einen Gegenstand gewonnen, oder vielmehr erneuert,
denn von jeher habe ich denselben als einen sehr reichhaltigen betrachtet,
aber erst jetzt ist mir alles, was mir früher darin dunkel war, in grosse Klarheit
getreten. Dies ist der Erdmagnetismus, und ich möchte wohl Ihre Verwendung
ansprechen, um einen Wunsch in Erfüllung gehen zu sehen. Der
vortreffliche \textsc{Hansteen}
\ hat uns vor einiger Zeit eine Karte der isodynamischen
Linien geliefert, und hoffentlich haben wir von demselben auch bald neue \HistoricalHead{74}{L}{PHYSIK. BRIEFWECHSEL.}\SourceLeaf{79}Declinations- und Inclinationskarten zu erwarten. Dadurch werden dann die
magnetischen Erscheinungen vollständig dargestellt, und für die meisten Personen
wird die Darstellung in dieser Form am angenehmsten sein. Allein
— was Ihnen vielleicht anfangs paradox scheinen wird — für denjenigen, der
versuchen will, das \textls[120]{Ganze der Erscheinungen} einer möglichst einfachen
Theorie unterwürfig zu machen, ist diese Darstellung nicht die zweckmässigste,
sondern eine andere wäre zu diesem Zweck von viel unmittelbarerer Brauchbarkeit.
Nemlich durch drei Karten, die die drei partiellen Intensitäten vor
Augen legten. Es sei \(m\) die ganze magnetische Kraft, \(i\) die Neigung, \(\delta\) die
Abweichung; dann werden die drei partiellen Kräfte:
\[
\begin{array}{@{}l@{\qquad}lllll@{}}
\xi=m\sin i & \text{in}&\text{verticaler}&\text{Richtung}&&\\
\eta=m\cos i\cos\delta &
\text{in}&\text{horizontaler}&\text{Richtung}&\text{nach}&\text{Norden}\\
\zeta=m\cos i\sin\delta &
\text{»}&\text{»}&\text{»}&\text{»}&\text{Westen.}
\end{array}
\]

\indent Wären die drei Karten für \(\xi,\eta,\zeta\) vorhanden, so wäre ich geneigt, einen
Versuch der oben angedeuteten Art zu machen; vielleicht entschlösse sich
Herr \textsc{Hansteen} dazu solche zu liefern, oder allenfalls auch nur Eine derselben.
Meine theoretische Untersuchung zeigt sogar, dass eine vollständige
Darstellung Einer partiellen Kraft an sich zureichend ist die andere a priori
abzuleiten. Selbst solche Karten erst zu entwerfen, werde ich mich nicht entschliessen,
da dazu eine längere innige critische Bekanntschaft mit den Quellen
erforderlich ist. Die Zurückführung auf eine kleine Anzahl von Polen z. B. 4,
halte ich übrigens für nicht naturgemäss; solche Pole sind nur Symptome in
den Erscheinungen, die keine scharfe Bedeutung haben, und wenn wir erst im
Besitz der allgemeinen alles auf einmahl umfassenden Formel sind, ergeben
sich diese sogenannten Pole, wenn man sie wissen will, von selbst mit. Vielleicht
wird Ihnen, was ich sagen will, durch ein analoges Beispiel deutlicher.
Die Zeitgleichung bietet im Jahre mehrere Maxima und Minima dar, aber
man würde Unrecht haben, diesen eine ganz besondere Bedeutung beizulegen.

Mit einer anderen und wohl an sich nicht viel weniger wichtigen Seite
des Gegenstandes habe ich mich in den letzten Wochen viel und wie mir
deucht nicht ohne Erfolg beschäftigt, nemlich mit einem Mittel, die Intensität \HistoricalHead{75}{R}{GAUSS AN SCHUMACHER.}\HistoricalFoot{}{10\textsuperscript{*}}\SourceLeaf{80}des Erdmagnetismus auf eine absolute Einheit zurückzuführen. Wenn ich
nicht irre, hat \textsc{Poisson}
\ zuerst ein Verfahren angegeben, und ich finde auch
in \textsc{Poggendorfs} Annalen,
\ einen Versuch, solches zur Anwendung zu bringen.
Allein ich finde dabei verschiedenes, was ich durchaus für unzulässig halten
muss, und halte mich überzeugt, dass durch solche Behandlung auch nicht
einmahl ein grob genähertes Resultat erhalten werden kann. Ich habe mehrere
Reihen Versuche, aber unter andern Umständen, gemacht, deren schärfere
Berechnung, wie ich schon jetzt erkenne, eine ziemliche Annäherung geben
werden, deren Resultat aber weit von dem in \textsc{Poggendorfs} Annalen verschieden
ist (etwa \(\frac{1}{20}\) so gross\textsuperscript{***})).\begingroup\GaussNewcommand{\thefootnote}{}
\footnotetext{\textsuperscript{***}) Der Unterschied erscheint noch viel greller, wenn man erwägt, daß die
Größe eigentlich aus ihrem Quadrate bestimmt wird, welches also dort 400mal zu
gross gefunden ist.}
\endgroup\ Allein ich bin auf ein anderes Verfahren gekommen,
welches ein viel reineres Resultat geben kann, und ich halte es für möglich,
selbst die Genauigkeit des Resultats, wenn man alle nöthigen Vorkehrungen
macht, so weit zu treiben, dass sie derjenigen, die durch vergleichende Beobachtungen
mit Einer Nadel [erzielt wird], an die Seite gestellt werden kann,
oder sie vielleicht noch überbietet. Schon jetzt geben die Versuche, die hauptsächlich
Freund \textsc{Weber} nach meinen Angaben gemacht hat, eine Genauigkeit,
worin wohl schwerlich mehr, als einige Procent Ungewissheit zurückbleiben;
man wird es aber viel weiter treiben können. Es ist gewiss in zwiefacher
Rücksicht sehr wichtig, dass wir hierin ins Klare kommen. Ist die Möglichkeit
erst da, wenn auch unter Anwendung von einigen Vorkehrungen, die
absolute Grösse des Erdmagnetismus zu bestimmen, so soll man sich dies an
einer Anzahl Örter über der ganzen Erde angelegen sein lassen; reisende
Beobachter führen invariable Nadeln bei sich, womit sie die Verhältnisse anderer
Örter unter sich bestimmen, und indem sie von Zeit zu Zeit solche Punkte
berühren, wo die absolute Intensität ausgemittelt ist, versichern sie sich der
bleibenden Invariabilität ihrer Nadeln, und führen ihre Resultate auf absolutes
Maass. Aber noch wichtiger ist es für künftige Jahr\HistoricalHead{76}{L}{PHYSIK. BRIEFWECHSEL.}\SourceLeaf{81}hunderte, in denen eben so bedeutende Änderungen in der absoluten Intensität
zu erwarten sind, wie wir lange bei der Declination und Neigung kennen.
Ich habe immer diese ungeheuren Änderungen, wie etwas höchst merkwürdiges
betrachtet. Ohne Zweifel ist die magnetische Erdkraft nicht das Resultat
von ein Paar grossen Magneten in der Nähe des Erdmittelpunkts,
die nach und nach viele Meilen weit sich von ihrem Platze bewegen, sondern
das Resultat aller in der Erde enthaltenen polarisirten Eisentheile, und zwar
mehr derjenigen, die der Oberfläche, als der, die dem Mittelpunkte näher liegen.
Allein was soll man von den ungeheuren Änderungen, die seit ein Paar Jahrhunderten
Statt gefunden haben, denken? Mir hat immer diese Erscheinung
eine besondere Gunst für die von \textsc{Cordier}
\ besonders hervorgehobene Hypothese
zu erwecken geschienen, wonach die feste Erdrinde vergleichungsweise nur
dünn ist. Natürlich können dann nur in dieser die magnetischen Kräfte ihren
Sitz haben, und die allmähliche Verdickung dieser Rinde durch Erstarren vorher
flüssig gewesener Schichten erklärt dann die eintretende grosse Veränderung
in dem Erdmagnetismus auf das ungezwungenste, die sonst ein grosses Räthsel
bleibt. Auch der Umstand, dass die sogenannten magnetischen Hauptpole
der Erde in die kältesten Gegenden fallen, wo vermutlich die Erdrinde am
dicksten ist, scheint darauf hinzudeuten.

Doch ich breche hier ab und bitte Sie, recht bald wieder mit einigen
Zeilen zu erfreuen
\begin{flushright}
Ihren ganzen eigenen\hspace{2em}\\[.5ex]
C. F. G[\textsc{auss}].
\end{flushright}
\noindent . . . . . . . . . . . . . . . . . . . . . . . . . . .\par
\indent Was in der ex post roth eingeklammerten Stelle
\ gesagt ist, bedarf
\textls[120]{vielleicht} einer Berichtigung; es ist in dem fraglichen Aufsatze nicht klar
ausgesprochen, was die Einheit eigentlich bedeutet, womit die magnetische
Intensität gemessen werden soll; ich vermuthe aber (ich habe jetzt nicht Zeit
dies gleich genauer zu untersuchen), dass, um die dortige Zahl mit der meinigen
\textls[120]{vergleichbar} zu machen, meine erst noch mit \(\surd\) (doppelte Fallzeit \HistoricalHead{77}{R}{GAUSS AN GERLING}\SourceLeaf{82a}in Einer Secunde in der gewählten Einheit) multiplicirt werden muss; dieser
Factor ist nun nahe \(=99\), wonach dann mein Resultat gegen 5mahl so gross
ist, wie das dortige. Eine kleine Ungewissheit wird bei der Übersetzung immer
bleiben, da die Herren \textsc{Rieser} und \textsc{Moser}
\ ihre Nadeln nicht gewogen haben.
Eine freilich auch nur flüchtige Reduction meiner Messungen gibt, die Dichtigkeit
des Wassers \(=1\) gesetzt,
\begin{center}
\begin{tabular}{@{}l@{\quad}r@{\,}l@{}}
Intensität im horizontalen Sinn & 1,\textsuperscript{millim.}&72 aus den Schwingungsversuchen\\
&1,&59 aus den Versuchen nach der andern\\
&&\quad Methode.
\end{tabular}
\end{center}
\noindent\hspace*{\parindent}\textsc{Rieser} und \textsc{Moser} geben \(0{,}13017\), welches aber erst noch mit \(\surd\) Dichtigkeit
des Stahls multiplicirt werden muss; nehme ich diese \(=7{,}8163\), so kommt
\[
0{,}364.
\]
\par\endgroup
%% ---- begin parts/magnetic_letter4_082b.tex (inlined; the line after its last line continues the line that input it)
\begingroup\par\Needspace{10\baselineskip}\SourceLeaf{82b}\HistoricalHead{77}{R}{GAUSS AN GERLING}
\begin{center}[4.]\end{center}\nopagebreak[4]
\begin{center}\textsc{Gauss} an \textsc{Gerling}.\quad Göttingen, 2. April 1832.\end{center}\nopagebreak[4]
\noindent . . . . . . . . . . . . . . . . . . . . .\par
\indent Ich habe seit etwa einem Monat mich recht viel mit dem Magnetismus
beschäftigt, und angefangen, nicht bloss diejenigen Ideen, die ich Ihnen Weihnachten
mittheilte, selbst (unter vielfachem Beistande von Freund \textsc{Weber}) auszuführen,
sondern alles noch viel weiter auszudehnen. Ich komme fast täglich
noch auf eine neue Idee, und muss nur bedauern, dass die Ausführung, wobei
anfangs bald dies bald jenes erst weitläuftig herbeigeschafft werden muss, nicht
so schnell damit Schritt halten kann. Aber auch wie es jetzt steht, ist meine
Erwartung weit übertroffen. Die tägliche Variation kann ich schon fast von
Minute zu Minute verfolgen und wenige Bogensekunden (sage z. B. 2 oder 3)
\textls[120]{sicher} sichtbar machen. Ich hoffe in allen einzelnen Momenten, nemlich
Intensität, Declination, Inclination und Variation dieser drei Elemente die bisherige
Schärfe weit überbieten zu können. Die Schwingungsdauer bestimme
ich schon jetzt mit fast unglaublicher Schärfe. . . . . . . . . . . . . . . . . . .
\par\endgroup

%% ---- begin parts/magnetic_letter5_083a.tex (inlined; the line after its last line continues the line that input it)
\par\begingroup\par\Needspace{10\baselineskip}\SourceLeaf{83a}\HistoricalHead{78}{L}{PHYSIK. BRIEFWECHSEL.}
\begin{center}[5.]\end{center}\nopagebreak[4]
\begin{center}\textsc{Gauss} an \textsc{Encke}.\quad Göttingen, 12. Mai 1832.\end{center}\nopagebreak[4]
\noindent . . . . . . . . . . . . . . . . . . . . .\par
\indent Seit Anfang dieses Jahres habe ich mich sehr viel mit dem Erdmagnetismus
beschäftigt, sowohl von theoretischer als praktischer Seite. In letzterer
Beziehung ist es mir schon jetzt gelungen, durch Anwendung neuer Einrichtungen,
die sich durch Einfachheit, Sicherheit, Schärfe — und Wohlfeilheit
empfehlen — meine Erwartungen nicht bloss erfüllt, sondern weit übertroffen
zu sehen; die Messungen, die sich auf die absolute Declination, deren Intensität,
und die täglichen und stündlichen Variationen von beiden beziehen,
erhalten eine Genauigkeit, die der der astronomischen Beobachtungen fast
gleich kommt. Auch die Zurückführung der Intensität auf eine absolute Einheit
denke ich zu einer vergleichungsweise grossen Schärfe zu bringen und
späterhin mich auch mit der Inclination zu beschäftigen, wozu aber sehr gut
gearbeitete Aufhängungsaxen (\textls[120]{aber sonst nichts}) erforderlich sein werden.
Bald hoffe ich diese Dinge zu einer solchen Reife zu bringen, dass ich öffentlich
etwas darüber bekannt machen kann. Einstweilen habe ich am 4. u. 5.
Mai viele Aufzeichnungen der täglichen Variation gemacht; in Zukunft soll
diess aber vollständiger geschehen.

Aus den Zeitungen sehe ich, dass H[err] von \textsc{Humboldt} aus Paris zurückgerufen
sei; ist dies gegründet und ist er schon in Berlin angekommen? Ich
würde dann mit Vergnügen ihm einige vorläufige Mittheilungen von jenen
Beschäftigungen machen. . . . . . . . . . . . . . . . . . . . . .
\par\endgroup
%% ---- begin parts/magnetic_letter6_083b_084a.tex (inlined; the line after its last line continues the line that input it)
\begingroup\par\Needspace{10\baselineskip}\SourceLeaf{83b}\HistoricalHead{78}{L}{PHYSIK. BRIEFWECHSEL.}
\begin{center}[6.]\end{center}\nopagebreak[4]
\begin{center}\textsc{Gauss} an \textsc{Gerling}.\quad Göttingen, 20. Junius 1832.\end{center}\nopagebreak[4]
\noindent . . . . . . . . . . . . . . . . . . . . .\par
\indent Meine Zurückführung der Intensität auf absolute Einheit, wozu ich
schon mehrere, obwohl erst als vorläufig anzusehende Versuche gemacht habe,
gelingen ganz unvergleichlich. Aber das von \textsc{Moser} und \textsc{Rieser}
\ aus der
Beobachtung in Berlin berechnete Resultat ist nur \(\frac{1}{5}\) des meinigen, also ganz \HistoricalHead{79}{R}{GAUSS AN OLBERS.}\SourceLeaf{84a}unbrauchbar (mein Resultat bestätigt sich auch durch Versuche an Nadeln
von den verschiedensten Dimensionen, obwohl kleine Nadeln wenig Genauigkeit
geben können). Jener enorme Fehler hat übrigens seinen Grund hauptsächlich
in einer ganz unzulässigen Berechnungsweise: nach richtigen Principien
finden sich, so gut es geht, Resultate, die wenigstens Annäherungen
sind und sogar mein Resultat zwischen sich haben. . . . . . . . . . . . . . . .
\par\endgroup
%% ---- begin parts/magnetic_letter7_084b_088a.tex (inlined; the line after its last line continues the line that input it)
\begingroup\par\Needspace{14\baselineskip}\SourceLeaf{84b}\HistoricalHead{79}{R}{GAUSS AN OLBERS.}
%% ---- begin parts/letter7_currency_symbol.tex (inlined; the line after its last line continues the line that input it)
\GaussNewcommand{\HistoricalCurrencyLSeven}{%
\GaussFigure{o-013}{
}%
}

\par\Needspace{7\baselineskip}\begin{center}[7.]\end{center}\nopagebreak[4]
\begin{center}\textsc{Gauss} an \textsc{Olbers}.\quad Göttingen, 2. August 1832.\end{center}\nopagebreak[4]
\begin{center}
\rule{.74\textwidth}{.4pt}\\
{\small [\textsc{Wilhelm Olbers}, Sein Leben und seine Werke II, 2, 1910, S. 587 ff.]}\\[-.3ex]
\rule{.74\textwidth}{.4pt}
\end{center}
\noindent . . . . . . . . . . . . . . . . . . . . .\par
\indent Von jeher schien mir, dass die Apparate, deren man sich für die magnetischen
Bestimmungen bedient, sehr unvollkommen, und in einem schreienden
Misverhältnisse gegen die Schärfe unserer astronomischen und geodätischen
Messungen sind. Ich habe mir seit etwa 5 Monaten angelegen sein lassen,
diesem Übelstande abzuhelfen, wobei ich gleich anfangs von einigen schon
seit vielen Jahren gehabten Ideen ausging, aber freilich fast jede Woche noch
auf etwas Neues gekommen bin. Gegenwärtig habe ich zwei Apparate fertig
(ganz gleiche), womit absolute Declination und ihre Änderungen, Schwingungsdauer
etc. mit einer Schärfe gemessen werden können, die gar nichts zu wünschen
übrig lässt, angenommen für mich ein angemesseneres Local, wo kein
Eisen in der Nähe ist und jeder Luftzug abgehalten ist. Beides fehlt mir in
der Sternwarte und in meinem Hause, obwohl man den Einfluss davon auch
nicht überschätzen darf; auch so wie es jetzt ist, überbieten, meine ich, meine
Messungen alles Frühere \textls[120]{sehr} weit. Es ist hier aber eine sehr grosse Erndte
zu halten, und da ich, wenn der Himmel mir Leben und Kraft erhält, nicht
abgeneigt wäre, diesen Gegenständen ein eigenes Werk zu widmen, so wird
es damit, da ich stets alles Eilen mit Unreifem gehasst habe, wohl nicht so
ganz schnell gehen. Inzwischen habe ich die Absicht doch gleich eine Anwendung,
und zwar die allerwichtigste, in einer Societätsvorlesung bekannt zu
machen, nämlich die Bestimmung der absoluten Intensität des Erdmagnetis\HistoricalHead{80}{L}{PHYSIK. BRIEFWECHSEL.}\SourceLeaf{85}mus.
\ Ich habe schon, so wie meine Apparate sich nach und nach vervollkommneten,
eine beträchtliche Anzahl vorläufiger Versuche gemacht, und die
letzten werden der Wahrheit, soweit es in meinem Local möglich ist, schon
sehr nahe kommen; doch habe ich erst neulich wieder neue Vervollkommnungen
hinzugesetzt, nämlich Vorkehrungen, um alle Distanzmessungen dabei
mit \textls[120]{mikroskopischer} Schärfe auszuführen. Auch hierbei ist mir Freund
\textsc{Weber} durch Mittheilung seiner Hülfsmittel äusserst hilfreich gewesen.

Jene Vorlesung hoffe ich binnen einigen Monaten ausarbeiten zu können,
und einen kleinen Anfang habe ich bereits damit gemacht, indem ich eine
Einleitung aufgeschrieben habe, die das Wesentliche der Grundideen in einer
mehr populären Darstellung entwickelt. Es scheint, dass wenige Personen
hiervon bisher eine klare Vorstellung haben. Da es Sie vielleicht interessirt,
diese Einleitung zu lesen, so habe ich mein Brouillon abschreiben lassen
(\textsc{Harding} hat die Gefälligkeit gehabt), und ich lege solche Abschrift
\ hier
bei. Bei der Bestimmung, welche der Aufsatz, wozu diese Einleitung gehört,
haben soll, ist es unnöthig zu bemerken, dass ich diese Mittheilung als \textls[120]{bloss}
\textls[120]{für Sie} bestimmt betrachten muss. Finden Sie, mein theurer \textsc{Olbers}, sich
aufgelegt, diesem Aufsatz Ihre Aufmerksamkeit zu schenken, und wünschen
über eines oder anderes darin weitere Aufklärung, so wird es mir die grösste
Freude sein, jeden Wink zu befolgen. Dieses Mal noch ein paar Worte über
die Schärfe meines Apparates.

Die absolute Declination wird mit grösster Leichtigkeit erhalten. Zwei
Secunden sind eine bestimmt sichtbar gemachte Grösse. Luftzug kann allerdings
bedeutend grössere Anomalien hineinbringen. Die tägliche Variation
kann man besonders in den Vormittagsstunden, wo sie am schnellsten ist,
schon nach einigen Zeitminuten sicher erkennen.

Bei Beobachtung der Schwingungsdauer einer Nadel lässt sich eine Schärfe
erreichen, die ich selbst früher für unglaublich gehalten haben würde. Die
Momente, wo eine Dauer zu Ende ist, haben nie einen Fehler von \(\frac{1}{10}\) Secunde,
sondern stets nur einige Hunderttheile. Ich beobachte nur kleine
Schwingungen, d. i. ich fange ungefähr da an, wo man sonst aufhörte, und
doch schwingt meine Nadel so, dass ich nach 6 oder 8 Stunden noch die \HistoricalHead{81}{R}{GAUSS AN OLBERS.}\HistoricalFoot{XI1.}{11}\SourceLeaf{86}Momente mit grosser Sicherheit observire; habe ich eine neue Nadel eingehängt,
deren Schwingungsdauer noch unbekannt ist, so observire ich nur einige
wenige Schwingungen zu Anfang und kann dann getrost auf einige Stunden
in die Stadt gehen, wo nach meiner Zurückkunft von einer Ungewissheit,
wie \textls[120]{viele} Schwingungen unterdessen gemacht sind, gar keine Rede sein kann.
Ich habe sogar schon zuweilen bei Nacht etwas grössere Schwingungen eingeleitet,
aber nicht wie Herr \textsc{Quetelet} von \(60^{0}\), sondern z. B. von \(10^{0}\), wo
ich die Nadel bei Nacht ihrem Schicksal überlassen habe, und nach dem
Aufstehen am andern Morgen mit Sicherheit habe angeben können, wie viele
Schwingungen unterdessen gemacht sind.

Nichts desto weniger ist der modus prior (pag. 3) der Anlage dem
zweiten \textls[120]{bei weitem} nachzusetzen, und zwar deswegen, weil jener eine viel
längere Zeit erfordert, während welcher die \textls[120]{Veränderlichkeit} des Erdmagnetismus
sich auf das Entschiedenste bemerklich macht. Ich habe zwar
auch mehrere Versuche nach dem modus prior gemacht (die nahezu dieselben
Resultate geben), werde aber bei denen, die \textls[120]{gelten} sollen, mich nur
auf den zweiten Modus beschränken. Vielleicht interessirt es Sie, die Resultate
meiner letzten Versuche, obwohl solche immer erst als vorläufige zu betrachten
sind, kennen zu lernen.

Als Einheiten angenommen:
\begin{list}{}{\setlength{\leftmargin}{2.6em}\setlength{\labelwidth}{1.4em}\setlength{\labelsep}{.6em}\setlength{\itemsep}{0pt}\setlength{\parsep}{0pt}\setlength{\topsep}{.2ex}}
\item[1)] das Gewicht (i. e. die \textls[120]{Masse}), die man ein Milligramm nennt,
\item[2)] den Millimeter,
\item[3)] diejenige beschleunigende Kraft, die in der Zeitsekunde einen doppelten
Fall von 1 Millimeter hervorbringt (wobei also die Schwere in
Göttingen \(=9812\) ist),
\end{list}
\par\Needspace{9\baselineskip}\noindent ist die Intensität des horizontalen Theils des Erdmagnetismus in Göttingen
\begin{center}
nach Versuchen vom 22.—26. Juli mit\\[.4ex]
\begin{tabular}{@{}r@{\quad}c@{\quad}l@{}}
Nadel 1 & . . . . . & \(=1{,}7762\)\\
mit Nadel A & . . . . . & \(=1.7780\)\\[-.5ex]
&\multicolumn{2}{r@{}}{\rule{8em}{.4pt}}\\[-.5ex]
&im Mittel&\(1{,}7771\)\textsuperscript{*}),\\
\end{tabular}
\end{center}
\begingroup\GaussNewcommand{\thefootnote}{}
\footnotetext{\textsuperscript{*}) Die Zahl bleibt dieselbe, wenn man respective das Gramm und den Meter als
Einheit ansieht.}\endgroup
\noindent wovon also die beiden einzelnen Resultate nicht viel mehr als den \(2000^{\text{ten}}\) Theil \HistoricalHead{82}{L}{PHYSIK. BRIEFWECHSEL.}\SourceLeaf{87}abweichen. Die \textls[120]{Veränderung} der Intensität während eines Tages ist öfter
4mahl so gross.

Ein früherer Versuch, mit fast gleichen Attentionen gemacht, gab
\[
1{,}7650
\]
\noindent aber in einem anderen Local, wo eben die Localität sehr gut \(\frac{1}{2}\) p[ro]c[ent]
Unterschied leicht erklärt, da überall Eisen nicht zu vermeiden war. Ich werde
demnächst auch das Verhältniss der Intensität am ersteren Local zu der ganz
im Freien zu bestimmen versuchen.

Noch frühere Versuche, wobei aber manche Cautelen\textsuperscript{*})\begingroup\GaussNewcommand{\thefootnote}{}
\footnotetext{\textsuperscript{*}) Z. B. auch wegen Torsion der Fäden.}\endgroup\ noch nicht genug
berücksichtigt waren, mit anderen Nadeln und in \textls[120]{andern Localen} gaben
\begin{center}
\begin{tabular}{@{}r@{\quad}c@{\quad}l@{}}
am 21. Mai & . . . . . & \(1{,}788\)\\
24. Mai & . . . . . & \(1{,}777\)\\
4. Juni & . . . . . & \(1{,}779\).
\end{tabular}
\end{center}
\noindent\hspace*{\parindent}Eine Menge von Untersuchungen habe ich mir noch vorgesetzt, die aber
einen grossen Aufwand von Zeit kosten werden, z. B. über den Einfluss der
Temperatur auf die Nadeln, über das allmähliche Abnehmen der magnetischen
Kraft in den Nadeln, wenn sie anfangs so stark wie möglich magnetisirt sind
und dann \textls[120]{theils mit, theils ohne} Armatur aufbewahrt werden, über das
Verhalten anderer Körper, ganz besonders des Argentans pp. Bei allen diesen
Geschäften wird mir die Hülfe des trefflichen \textsc{Weber} äusserst schätzbar sein. —
Vielleicht wird unser Gouvernement, wenn die Geldklemme nicht zu gross ist,
demnächst nicht abgeneigt sein, ein eigenes magnetisches Häuschen, worin gar
kein Eisen ist, zu errichten. Ich werde aber nicht eher darauf antragen, als
bis alle meine Vorarbeiten gehörig \textls[120]{reif} sind.

Noch durch einen Umstand empfehlen sich meine Einrichtungen. Meine
beiden ganz gleichen Apparate, die für \textls[120]{alle} Fragen, bloss die Inclination
ausgenommen, zureichen und die oben bezeichnete Schärfe geben, kosten
inclusive von 6 Stahlstäben, jeder fast 1 {℔} schwer, zusammen nur 81 \HistoricalCurrencyLSeven;
\textsc{Gambey}sche Apparate für absolute Declination, tägliche Variation, Schwingungsdauer,
während sie alles nur sehr unvollkommen leisten, würden vielleicht
zusammen, \textls[120]{jeder einfach}, fast 20mahl so viel kosten. Ich werde zunächst \HistoricalHead{83}{R}{GAUSS AN ENCKE}\SourceLeaf{88a}noch eine Anzahl Stäbe aus Englischem Gussstahl verfertigen lassen, die, wie
meine Erfahrungen zeigen, nicht bloss stärkern Magnetismus annehmen, sondern
ihn auch zäher an sich halten, als Nadeln aus Cementstahl. . . . . . . . . . .
\par\endgroup
%% ---- begin parts/magnetic_letter8_088b_090a.tex (inlined; the line after its last line continues the line that input it)
\begingroup\par\Needspace{10\baselineskip}\SourceLeaf{88b}\HistoricalHead{83}{R}{GAUSS AN ENCKE}\HistoricalFoot{}{11\textsuperscript{*}}
\begin{center}[8.]\end{center}\nopagebreak[4]
\begin{center}\textsc{Gauss} an \textsc{Encke}.\quad Göttingen, 18. August 1832.\end{center}\nopagebreak[4]
\noindent . . . . . . . . . . . . . . . . . . . . .\par
\indent Meine Beschäftigungen mit dem Magnetismus haben seit meinem letzten
Briefe fortgedauert; meine Apparate, die ich in Duplo fertigen zu lassen für
nöthig gehalten habe, sind in sehr vielen Stücken weiter vervollkommnet, und
es bleibt jetzt eigentlich gar nichts weiter zu wünschen übrig, als ein gegen
Eisennähe und Luftzug ganz geschütztes Local. Mein Hauptaugenmerk ist
noch auf die absolute Intensität gerichtet, und ich habe die Absicht, über
diesen Theil der Untersuchungen zuerst etwas öffentlich zu sagen, wahrscheinlich
in einer Societätsvorlesung. Binnen einigen Monaten wird sich vielleicht
die Ausarbeitung, mit der ich bereits einen kleinen Anfang gemacht habe,
vollenden lassen. Bestimmt kann ich aber darüber nichts sagen. Ich hasse
alles übereilte Publiciren und wünsche immer nur reifes zu geben, und da
trifft es sich denn nicht selten, dass wegen dieses oder jenen Umstandes, der,
\textls[120]{nachdem} er erledigt ist, wenige Zeilen füllt, ein wochen- oder monatelanger
Aufenthalt entsteht. In dem bisherigen Vortrag der Lehre vom Magnetismus
findet sich aber so viel Vages, Nichtssagendes, Unlogisches (auch selbst bei
\textsc{Biot}),
\ dass hier erst ganz von vorne an aufgebauet werden muss. Es gehört
dahin der \textls[120]{Begriff} der Pole. Dann der schreiende Widerspruch, dass man
einmahl annimmt, \textls[120]{in jedem Theilchen} einer Nadel sei eben so viel nördlicher
als südlicher Magnetismus, und nachher doch immer so spricht als sei
an einem Ende der Nadel bloss der Eine am andern der andere Magnetismus.
Mich hat diese Verworrenheit bei \textsc{Biot} im vorigen Herbst, als ich anfing mich
mit diesen Dingen zu beschäftigen, erst lange gequält. Ich konnte mit \textls[120]{seinem}
freien Magnetismus gar keinen Sinn verbinden. Durch die Beziehung auf die
Electricität hat \textsc{Biot} die Sache nur verwirrter gemacht. Ich bin nun freilich \HistoricalHead{84}{L}{PHYSIK. BRIEFWECHSEL.}\SourceLeaf{89}in diesen Dingen schon lange zu völliger Klarheit gekommen, allein es gehören
dazu mehrere neue höchst interessante Lehrsätze die \textls[120]{sehr tief} liegen, deren
\textls[120]{Entwicklung} die Grenzen der mir zunächst vorgesetzten Abhandlung weit,
sehr weit überschreiten würden, und die ich daher \textls[120]{in dieser} nur mit wenigen
Zeilen anzudeuten haben werde. Allein es ist von jeher mein gewissenhaft
befolgter Grundsatz gewesen, solche Andeutungen, die aufmerksame Leser in
jeder meiner Schriften in grosser Menge finden (sehen Sie z. B. meine \textit{Disquis.
Arithmet.} pag. 593)
\ stets dann erst zu machen, wenn ich den Gegenstand
für mich selbst ganz abgemacht habe, und so werden Sie übersehen, dass der
oben erwähnte Fall öfters vorkommen kann, wo um mit gutem Gewissen Eine
Zeile schreiben zu können, eine Monate erfordernde Meditation erfordert wird.
Diese Art zu arbeiten kann zuweilen die Folge haben, und hat sie zuweilen
gehabt, dass auf Dinge, die ich schon seit vielen Jahren besessen habe, später
ihrerseits auch andere kommen, und in der Bekanntmachung mir zuvorkommen;
sie wird vielleicht auch die Folge haben können, dass manches einmahl mit mir
ganz untergeht, und ich weiss, dass einige meiner Freunde wünschen, dass ich
weniger in diesem Geiste arbeiten möchte: das wird aber nie geschehen; ich
kann einmahl an lückenhaftem keine rechte Freude haben, und eine Arbeit,
an der ich keine Freude habe, ist mir nur eine Qual. Möge auch jeder in
\textls[120]{dem} Geiste arbeiten, der ihm am meisten zusagt. Was übrigens den gegenwärtigen
speciellen Fall betrifft, so hoffe ich, dass sich bei der Ausarbeitung
nicht so sehr viel finden wird, was noch lange aufhält.

Nach Vollendung dieser ersten Arbeit bin ich nicht abgeneigt, an ein
ausführlicheres Werk in deutscher Sprache über alle mit meinen Apparaten
anzustellenden Beobachtungen zu denken, worin denn auch diese Apparate
selbst vollständig beschrieben werden würden, was in der That allein schon
ein kleines Werkchen nöthig macht und von jener Abhandlung ausgeschlossen
bleiben muss, zumahl da es ohne Zeichnungen gar nicht geschehen könnte.
Alle Beobachtungen dieser Art gehören übrigens zu den reizendsten, die ich
kenne, sie übertreffen in dieser Beziehung auch die astronomischen, denen sie
an Praecision fast gleichkommen, ja in einiger Rücksicht noch übertreffen. Bei
der Winkelmessung kann man \(2''\) entschieden sichtbar machen, und es ist \HistoricalHead{85}{R}{GAUSS AN ENCKE.}\SourceLeaf{90a}hauptsächlich nur der schwer ganz zu vermeidende Luftzug, welcher hindert,
dass man von dieser Genauigkeit entfernt bleibt, was indessen durch Vervielfältigung
wieder ersetzt werden kann. Bei allen Zeitansetzungen in Beziehung
auf Schwingungen hingegen ist die Schärfe entschieden weit grösser, als an
Beobachtungen am Pass[age] Instr[ument]. Es handelt sich immer nur von
Hunderttheilen der Secunde, nie, bei einiger Einübung, von Zehntheilen. Ich
würde selbst diese Schärfe für unglaublich halten, wenn ich sie nicht seit Monaten,
täglich vor mir sähe. Ich glaube, Sie würden es nicht bereuen, um
dies selbst zu sehen, eine Reise nach Göttingen gemacht zu haben, was man
ja jetzt in 40 Stunden kann. Wie sehr Sie mich durch einen solchen Besuch
erfreuen würden, brauche ich Ihnen nicht zu sagen. Mit dem Wunsche, bald
wieder durch einige Zeilen von Ihnen erfreut zu werden stets
\begin{flushright}
\begin{tabular}{c}
Ihr freundschaftlich ergebenster\\[.8ex]
C. F. \textsc{Gauss}.
\end{tabular}
\end{flushright}
\par\endgroup
%% ---- begin parts/magnetic_letter9_090b.tex (inlined; the line after its last line continues the line that input it)
\begingroup\par\Needspace{10\baselineskip}\SourceLeaf{90b}\HistoricalHead{85}{R}{GAUSS AN ENCKE.}
\begin{center}[9.]\end{center}\nopagebreak[4]
\begin{center}\textsc{Gauss} an \textsc{Encke}.\quad Göttingen, 20. August 1833.\end{center}\nopagebreak[4]
\noindent . . . . . . . . . . . . . . . . . . . . .\par
\indent Unsere grosse galvanische Kette (6000—7000 Fuss Draht) ist schon lange
ungestört bestehend und schon oft haben wir mit bestem Erfolg ganze kleine
Phrasen einander telegraphisch signalisirt. Ganz besonders merkwürdig und
anfangs für mich überraschend (obwohl es nach richtiger Theorie hätte vorhergesehen
werden können) war der Umstand, dass es dabei gar keiner grossen
Platten oder starken Säuren bedarf; \textls[120]{eine} Kupfer- und Zinkplatte, etwa wie
ein preussischer Thaler gross, und Tuchscheibe mit \textls[120]{reinem Brunnenwasser}
genetzt, ja sogar \textls[120]{destillirtes} Wasser ist vollkommen hinreichend, ja sogar
für die bisherigen Einrichtungen (die ursprünglich nicht \textls[120]{diesen} Zweck hatten)
noch zu stark; die grösste Platte (in sofern man \textls[120]{nur Ein Paar} nimmt) und
starke Säure würde nur etwa eine doppelt so grosse Wirkung geben. . . . . .
\par\endgroup

%% ---- begin parts/magnetic_letter10_091_092a.tex (inlined; the line after its last line continues the line that input it)
\par\begingroup\par\Needspace{10\baselineskip}\SourceLeaf{91}\HistoricalHead{86}{L}{PHYSIK. BRIEFWECHSEL.}
\begin{center}[10.]\end{center}\nopagebreak[4]
\begin{center}\textsc{Gauss} an \textsc{Encke}.\quad Göttingen, 21. März 1834.\end{center}\nopagebreak[4]
\noindent . . . . . . . . . . . . . . . . . . . . .\par
\indent Gestern und heute bin ich zum ersten male in die Betrachtung der stündlichen
Variationen eingetreten. Meistens ist (während der 44 Stunden) von
10 zu 10 Minuten aufgezeichnet, so jedoch dass jeder Ansatz ein Mittel aus
den 5 nächsten runden Minuten ist; z. B. für \(8^{\mathrm{h}}\,50'\) ist beobachtet bei
\(8^{\mathrm{h}}\,48'\,0''\), \(49'\,0''\), \(50'\,0''\), \(51'\,0''\), \(52'\,0''\) an einer Uhr, die genau die M. Z. zeigt.
Der Verlauf am ersten Tage ist eben der gewöhnliche gewesen, allein in der
vorigen Nacht von \(3^{\mathrm{h}}\) bis \(8^{\mathrm{h}}\) haben grosse Anomalien Statt gefunden, auf deren
Parallelismus mit anderen Beobb. ich sehr neugierig bin. Es haben unser 5
die Wachen geteilt und in diesem Augenblick, 21. März \(11^{\mathrm{h}}\) Abends, ist noch
ein Beobachter an der Arbeit. Reisete Hr. \textsc{Höfer} einen Tag später, so würde
ich ihm sogleich die Abschrift mitschicken, die nun später an H[errn] \textsc{Poggendorff}
eingeschickt werden wird.

Eine \textls[120]{vorläufige} Intensitätsbestimmung (mehreres Zubehör dazu ist erst
vor kurzem fertig geworden) in diesen Tagen hat \(1{,}769\) gegeben, fällt also
zwischen die älteren Bestimmungen.

Der Gebrauch grosser Nadeln hat etwas überaus angenehmes. Die Amplitude
der Schwingung nimmt so langsam ab, dass sie erst nach 2 oder \(2\frac{1}{4}\)
Stunden auf die Hälfte kommt.

Die Scala misst einen (ganzen) Bogen von \(7\frac{1}{2}\) Grad; fängt man also mit
so kleinen Schwingungen an, die noch innerhalb der Scala fallen, so sind
die Schwingungen selbst nach 12 Stunden noch gross genug, um sicher beobachtet
zu werden. Hänge ich eine neue Nadel auf von noch unbekannter
Schwingungsdauer, so ist die Beobachtung von einem halben Dutzend Schwingungen
zureichend, um nach 4 oder 5 Stunden, über die Zahl der verflossenen
Schwingungen nicht ungewiss zu sein. Die gegenwärtig aufgehängte Nadel
braucht \(21''\), sie ist aber noch keine der stärksten, die kräftigste würde circa
\(19''\) gebrauchen.

Eine Hauptschwierigkeit ist sich gute Spiegel zu verschaffen. Ein von
\textsc{Repsold} verfertigter fand sich \textls[120]{ganz unbrauchbar}. Es ist jetzt ein Spiegel
50 mm hoch, 75 breit eingesetzt, den wir durch Zerschneidung und Foliirung \HistoricalHead{87}{R}{GAUSS AN ENCKE.}\SourceLeaf{92a}eines \textsc{Troughton}schen Glasdachs gewonnen haben. Dieser ist recht gut, es
ist aber ausserordentlich schwer, \textls[120]{gute} Spiegel von solcher Grösse zu machen.
Ein Künstler in Braunschweig beschäftigt sich jetzt mit dieser Aufgabe. Ein
Paar kleinere, die er als Probe hierher gebracht hat, werde ich morgen versuchen.
Der, wie gesagt ganz misrathene von \textsc{Repsold} hatte nur 40 mm bis
60 mm. Noch kleinere, aber für meinen Zweck \textls[120]{viel} zu kleine, haben wir
früher aus München erhalten, die sehr gut sind, allein die Schwierigkeit
wächst mit der Grösse. . . . . . . . . . . . . . . . . . . . . .
\par\endgroup
%% ---- begin parts/magnetic_letter11_092b_097a.tex (inlined; the line after its last line continues the line that input it)
\begingroup\par\Needspace{10\baselineskip}\SourceLeaf{92b}\HistoricalHead{87}{R}{GAUSS AN ENCKE.}
\begin{center}[11.]\end{center}\nopagebreak[4]
\begin{center}\textsc{Gauss} an \textsc{Encke}.\quad Göttingen, 14. Juni 1834.\end{center}\nopagebreak[4]
\noindent\hspace*{\parindent}Für die gewogentliche Mittheilung der Berliner magnetischen Beobachtungen
vom 21. und 22. März habe ich Ihnen, mein theuerster Freund, noch
meinen verbindlichsten Dank abzustatten. Man erkennt darin, wie Sie auch
selbst schon bemerkt haben, die Spur der in den Frühstunden des zweiten
Tages hier wahrgenommenen Anomalien, aber auch zugleich die Notwendigkeit
\textls[120]{viel} engerer Zwischenzeiten, wenn man dergleichen Anomalien und ihren
Parallelismus an verschiedenen Orten vollkommen übersehen will. Die Zahlen
der hiesigen Beobachtungen würden Ihnen gern zu Dienst stehen; allein
ihre öffentliche Bekanntmachung würde wohl nur \textls[120]{in dem} Fall von Interesse
sein können, wenn in irgend einem dritten Orte viel detaillirtere Beobachtungen
gemacht sind, als in Berlin.

Am 4. und 5. Mai sind hier die Beobachtungen noch viel detaillirter gemacht
als das erste mahl, nämlich durchweg von 10 zu 10 Minuten, ja wenigstens
zur Hälfte noch enger, nämlich von 5 zu 5 Min. und bei besonderen
Vorkommnissen anhaltend von Minute zu Minute. Beim Beobachten von 10
zu \(10'\) würden also die Aufzeichnungen so stehen
\par\Needspace{14\baselineskip}\SourceLeaf{93}\HistoricalHead{88}{L}{PHYSIK. BRIEFWECHSEL.}
\GaussNewcommand{\LTimePair}[6]{\begin{array}{@{}r@{\;}r@{\;}r@{}}#1&#2&#3\\#4&#5&#6\end{array}}
\begin{center}\small
\(\text{Schema A.}\quad
\left.\begin{array}{@{}r@{\;}l@{\quad}l@{}}
\left.\LTimePair{8^{\mathrm{h}}}{57'}{49''}{}{58}{10}\right\}&\text{Mittel}&\text{. . .}\quad\text{gilt für }8^{\mathrm{h}}\,58'\\[.7ex]
\left.\LTimePair{}{58}{49}{}{59}{10}\right\}&\text{Mittel}&\text{. . . . . .}\quad8\;59\\[.7ex]
\left.\LTimePair{}{59}{49}{9}{0}{10}\right\}&\text{Mittel}&\text{. . . . . .}\quad9\;0\\[.7ex]
\left.\LTimePair{}{0}{49}{}{1}{10}\right\}&\text{Mittel}&\text{. . . . . .}\quad9\;1\\[.7ex]
\left.\LTimePair{}{1}{49}{}{2}{10}\right\}&\text{Mittel}&\text{. . . . . .}\quad9\;2\\[-.5ex]
\cline{1-1}
9\quad2\;49\quad&&\\
\text{etc. etc.}\quad&&
\end{array}\right\}\quad
\begin{gathered}\text{Mittel aus allen}\\\text{als für }9^{\mathrm{h}}\,0'\text{ gültig}\\\text{betrachtet.}\end{gathered}\)
\end{center}
\par\Needspace{14\baselineskip}\noindent\hspace*{\parindent}Bei Aufzeichnungen von 5 zu 5 Min. ist wohl mit halben Minuten beobachtet,
namentlich von H[errn] \textsc{Listing} und H[errn] Prof. \textsc{Weber}. Z. B.
\begin{center}\small
\(\text{Schema B.}\quad
\begin{array}{@{}r@{\quad}c@{\quad}r@{}}
\LTimePair{10^{\mathrm{h}}}{58'}{49''}{}{59}{10}&\text{. . . . . . . .}&10^{\mathrm{h}}\;59'\;0''\\[-.5ex]\cline{1-1}
\LTimePair{}{59}{19}{}{59}{40}&\text{. . . . . . . .}&10\;59\;30\\[-.5ex]\cline{1-1}
\LTimePair{}{59}{49}{11}{0}{10}&\text{. . . . . . . .}&11\;0\;0\\[-.5ex]\cline{1-1}
\LTimePair{}{0}{19}{}{0}{40}&\text{. . . . . . . .}&11\;0\;30\\[-.5ex]\cline{1-1}
\LTimePair{}{0}{49}{}{1}{10}&\text{. . . . . . . .}&11\;1\;0
\end{array}\)
\end{center}
\noindent Ich selbst habe gewöhnlich nur von 10 zu \(10'\) nach A, zuweilen von 5 zu \(5'\)
theils nach A theils nach B beobachtet.

In diesen Tagen, besonders am zweiten (5. Mai), haben sich nun merkwürdige
Anomalien gezeigt, von denen man bei Aufzeichnungen von Stunde
zu Stunde kaum eine Idee bekommen haben würde. Ich muss es daher als
etwas sehr interessantes betrachten, dass diesmahl correspondirende Beobachtungen
mit beinahe eben so viel Detail da sind. H[err] \textsc{Sartorius} hat nemlich
in Waltershausen unter Beistand von zwei Gehülfen an einem zwar kleineren \HistoricalHead{89}{R}{GAUSS AN ENCKE.}\HistoricalFoot{XI1.}{12}\SourceLeaf{94}aber dem hiesigen ähnlichen Apparat beobachtet, und die Mittel von 10 zu
\(10'\), wie sie aus dem Schema A sich ergeben, mir mitgetheilt. Der Beobachtungsort
zwischen Meinungen und Münnerstadt liegt ein paar Zeit-Minuten
östlich von Göttingen.

H[err] \textsc{Sartorius} hat in den ersten Stunden versäumt, wieder nach der
Marke zu sehen, welche er dann um \(10^{\mathrm{h}}\,40'\) zu seinem Schrecken bedeutend
verstellt fand. Von da an hat er jede Stunde mehreremahle nachgesehen und
nöthigenfalls nachgeholfen. Die ersten Beobachtungen sind mithin zu cassieren;
ich habe sie jedoch punctirt mitgezeichnet.

Sie werden nun gewiss mit freudiger Ueberraschung die graphische Darstellung
der Göttinger und Waltershauser Beobachtungen (jene schwarz, diese
roth) nach gleichem Maassstabe gezeichnet in dem anliegenden Blatt,
\ untere
Hälfte, betrachten. Die grossen schnell wechselnden Anomalien erkennt man
alle wieder und selbst an den meisten kleinern findet man die kenntliche Spur.
Ja ich halte für wahrscheinlich, dass die Harmonie noch frappanter ausfallen
würde, wenn die Waltershauser Beobachtungen in den kritischen Stunden
auch anstatt von 10 zu 10 Min. (wo sich kleinere Krausheiten verwischen)
von 5 zu 5 Minuten gemacht wären. Ich habe H[errn] \textsc{Sartorius} aufgefordert
mir noch die Resultate für jede einzelne Minute, die vorhanden sind, anstatt
der extrahirten Mittel, zu schicken, und hoffe, dass sich dann auch die Spur
der \textls[120]{hier mit entschiedenster Gewissheit} den 5. Mai Morgens \(8^{\mathrm{h}}\text{—}8^{\mathrm{h}}\,20'\)
bemerkten Einsenkung finden wird. Ich bemerke nur noch, dass die Göttinger
Zahlen \textls[120]{nicht} nach Mitteln aus je 5 Werthen, sondern direkt nach den \textls[120]{einzelnen}
vorhandenen Minuten zuerst in eine Zeichnung mit 5mahl grösserem
Maassstabe, und danach nach dem Augenmaasse verjüngt (in die correspondirenden
Quadrate) eingetragen sind.

Zur Vergleichung habe ich in der oberen Hälfte des Blattes nun auch
noch die hiesigen Beobachtungen vom 21. 22. März nach \textls[120]{demselben} Maassstabe
gezeichnet und darunter die mir von Ihnen mitgetheilten Berliner Zahlen,
ohne jedoch letztere Punkte durch Linien zu verbinden, wobei zu viel Willkürlichkeit
sich hätte einmischen müssen.

Ich glaube, dass durch die erwähnten Thatsachen sich ganz unzweifelbar \HistoricalHead{90}{L}{PHYSIK. BRIEFWECHSEL.}\SourceLeaf{95}herausstellt, dass nicht bloss die grösseren Ausschweifungen, sondern selbst die
kleineren und in kurzen Fristen wechselnden Fluctuationen \textls[120]{nicht} local, sondern
durch Kräfte, welche bis in sehr grosse Entfernungen hinaus wirken,
hervorgebracht sind, und das Interesse für die gleichzeitig an vielen Orten
anzustellenden Beobachtungen wird mithin umsomehr gesteigert. Am 21. u.
22. Juni soll hier wieder fleissig beobachtet werden, obwohl ich dabei den
Abgang des H[errn] Dr. \textsc{Weber} schmerzlich vermissen werde. H[err] \textsc{Listing}
wird wahrscheinlich diesmahl noch theilnehmen können; auch ein anderer Zuhörer
von mir hat sich bisher einzuüben versucht. H[err] Hofr. \textsc{Harding} hat
solches aber noch zu sehr versäumt, um diesmahl schon auf seinen Beistand
zählen zu können.

Unsre grosse galvanische Kette ist seit 6 Wochen wieder ganz in Ordnung,
\textsc{Schumacher} hat sie noch spielen sehen. Eine daneben gehängte Glasglocke
tönen zu machen, einen daneben gestellten auf etwas schmaler Basis
stehenden Körper umzuwerfen, einen Wecker auszulösen u. dergl., ist ganz
leicht.
\ Der Multiplicator hat 200 Umwindungen, und die ganze Drahtlänge
der Kette wird gegen 9000 pariser Fuss sein. Dennoch ist die Wirkung
noch zu stark für alphabetische Telegraphie, selbst wenn man nur Ein Plattenpaar
wie 1 pr[eussischer] Thaler gross und \textls[120]{reines Brunnenwasser} nimmt,
was anfangs Bewunderung erregt, aber doch ganz in der Ordnung ist.

Eine recht accurate Wiederholung der Intensitätsbestimmung hoffe ich
nun bald vornehmen zu können. Ich muss dann nur einmahl anhaltend 4—5 Tage
ganz dabei bleiben können, und leider ist meine Zeit durch mancherlei
Geschäfte sehr zersplittert.

Die Stäbe, in Uslar bestellt, sind nunmehr alle fertig, obwohl noch nicht
hier und noch nicht gehärtet. Die 8 grossen (jeder à 25 {℔}) sind aber hier
und schon gehärtet und gestrichen. Zusammengesetzt werden sie ein schönes
Streichmittel bilden.

Herrn \textsc{von Humboldt} bitte ich unter meiner gehorsamsten Empfehlung
die graphische Darstellung mitzutheilen, wobei ich nur zu entschuldigen bitte,
dass sie nicht schön ist. Ich hatte sie zunächst bloss für meinen eigenen Gebrauch
gezeichnet, glaubte aber, dass es Ihnen interessant sein würde, davon \HistoricalHead{91}{R}{GAUSS AN ENCKE.}\HistoricalFoot{}{12\textsuperscript{*}}\SourceLeaf{96}Kenntniss zu nehmen, und die Zeit fehlte, um eine saubere Zeichnung anzufertigen.
Finden Sie es angemessen, so können Sie auch der K. Akademie
von dem Inhalt dieses Briefes, was Sie wollen, communiciren.

\textsc{Schumacher} zeigt mir an, dass \textsc{Oerstedt} die Absicht habe, im Laufe des
Sommers, vielleicht in Gesellschaft von \textsc{Hansteen} auch hieher zu kommen.
\textsc{Schumacher} hat hier für sich einstweilen einen Apparat wie der kleinere
(mit 1 {℔}diger Nadel) bestellt; ein anderer von \textls[120]{derselben} Dimension wie
der hiesige grosse ist vor einigen Tagen für Leipzig fertig geworden, und bereits
dahin abgeschickt. Wenn ich H[errn] \textsc{Weber} recht verstanden habe, ist
auch einer für Dresden bestellt.

Ich muss in Beziehung auf die Zeichnungen noch bemerken, dass sie
überall nur nach der nominellen Zeit (Uhrzeit) gemacht sind. In Göttingen
war dies auf ein Paar Secunden genau mittlere Zeit; in Waltershausen war
die Uhr etwa 1—2 Minuten voraus, was mit dem Meridianunterschied zusammen
eine Verschiebung von etwa 3—4 Minuten nöthig machen würde, um die
dortigen Beobachtungen den Göttinger gleichzeitig zu machen. Mir deucht,
dass man dieses selbst in der Zeichnung an den hervortretenden Stellen wieder
erkennt. Ich möchte behaupten, dass
\begin{list}{}{\setlength{\leftmargin}{\parindent}\setlength{\rightmargin}{0pt}\setlength{\topsep}{0pt}\setlength{\partopsep}{0pt}}
\item[] wenn in Waltershausen an einem eben so feinen Apparat beobachtet
wäre, wie der hiesige ist (an dem dortigen entspricht 1 Scalentheil oder
Millimeter \(52''\,5\), also \(\frac{5}{2}\)mal so viel wie hier), und die Aufzeichnungen in
den letzten 6 Stunden von Minute zu Minute gemacht wären, man daraus
den Meridianunterschied bis auf einen \textls[120]{kleinen Bruchtheil einer Minute}
würde ableiten können, vorausgesetzt, dass die dabei thätigen
Kräfte den hiebei in Frage kommenden Raum in unmerklicher Zeit
durchdringen.
\end{list}
\noindent\hspace*{\parindent}Ob diese Voraussetzung wahr ist oder nicht, ist freilich noch unbekannt;
allein ich lebe der Hoffnung, dass wenn vielleicht in nicht langer Zeit ähnliche
Etablissements wie das hiesige in Altona, Copenhagen, Christiania, Berlin
und Russland (vielleicht auch Nord-Amerika) bestehen, wir über diese transscendent-interessante
Frage bald ins Reine kommen werden.

Erhalten Sie Ihr freundschaftliches Andenken
\begin{flushright}Ihrem treu ergebenen\end{flushright}
\noindent\hspace*{\parindent}Göttingen, 14. Juni 1834.\hfill C. F. \textsc{Gauss}.\hspace*{3em}
\par\Needspace{4\baselineskip}\SourceLeaf{97a}\HistoricalHead{92}{L}{PHYSIK. BRIEFWECHSEL.}
\noindent\hspace*{\parindent}P. S. Damit Sie mich nicht missverstehen, muss ich noch eine Bemerkung
beifügen. Ich erwarte gar nicht, dass die Waltershauser Beobachtungen,
wären sie ebenso detaillirt wie die hiesigen, genau die Copie von letzteren
darbieten würden, sondern finde vielmehr sehr natürlich, wenn die Wirkungen,
je entfernter vom eigentlichen Heerd (den wir doch der Wahrscheinlichkeit
nach weit im Norden von Göttingen zu suchen haben) sich desto mehr verflachen.
Die Zukunft wird uns darüber schon Licht geben.
\par\endgroup
%% ---- begin parts/magnetic_letter12_097b_098a.tex (inlined; the line after its last line continues the line that input it)
\begingroup\par\Needspace{10\baselineskip}\SourceLeaf{97b}\HistoricalHead{92}{L}{PHYSIK. BRIEFWECHSEL.}
\begin{center}[12.]\end{center}\nopagebreak[4]
\begin{center}\textsc{Gauss} an \textsc{Encke}.\quad Göttingen, 8. August 1834.\end{center}\nopagebreak[4]
\noindent\hspace*{\parindent}Beigehend übersende ich Ihnen, mein theuerster Freund, die am 6. und
7. d. hier gemachten Magnetischen Beobachtungen, die für sich selbst sprechen
werden, und von denen Sie beliebigen Gebrauch machen können. Mir selbst
hat mein leider noch fortdauerndes Uebelbefinden eine unmittelbare Theilnahme
diesmahl nicht erlaubt, ich habe mich darauf beschränkt, zuweilen einen kleinen
Satz genau gleichzeitig correspondirender Beobachtungen in der Sternwarte
mit der 25 pfündigen Nadel zu machen, welche, so wie ähnliche an früheren
Tagen, eine höchst merkwürdige Harmonie zeigen und beweisen, dass auch
die kleinen Sprünge innerhalb weniger Minuten, die uns früher öfters beunruhigt
haben, durchaus reell sind, obwohl erst künftig Vergleichung mit
scharfen entferntern Beobachtungen ausweisen wird, ob auch diese \textls[120]{sehr weit}
entlegene Ursachen haben. Jedenfalls sind die Intervalle von 5 zu 5 Minuten
keinesweges zu enge, sondern, zu Zeiten starker oder sprudelnder Anomalien
eher noch zu gross. Allein ohne ein sehr zahlreiches Personal würde es nicht
wohl thunlich sein, 44 Stunden hindurch jede Minute aufzuzeichnen, allein
wenn die scharfen Apparate erst noch mehr verbreitet sein werden, möchte
es nützlich sein, zuweilen solche correspondirende Beobachtungen mit sehr
engen Intervallen für eine kleine Anzahl von Stunden zu verabreden. Wir
haben hier schon zuweilen solche Aufzeichnungen gleichzeitig an beiden Apparaten,
5 bis 6 Resultate in der Minute, gemacht; versuchsweise sogar einmal
\textls[120]{dadurch} die Uhren verglichen, was sich hinterdrein auf 12 Sekunden richtig
fand. Ich bin geneigt zu glauben, dass durch die Erscheinung am 7. August \HistoricalHead{93}{R}{GAUSS AN ENCKE.}\SourceLeaf{98a}\(7\frac{3}{4}\) Uhr Abends der Längenunterschied zwischen Göttingen und anderen Orten
wohl viel genauer als durch Monds oder Trabanten Finsternisse bestimmt
werden könnte. \textsc{Webers} Aufzeichnungen für \(7^{\mathrm{h}}\,40'\) gaben immer für jede
Schwingungsdauer \((20'')\) zwei Scalentheile Wachsthum.

Alle hiesigen Theilnehmer erwarten nun mit Verlangen die correspondirenden
Beobachtungen, besonders von Ihnen. Der Leipziger Apparat scheint
am 22. Junius noch nicht hinlänglich gegen den Luftzug geschützt gewesen
zu sein, hoffentlich diesmahl besser. \textsc{Sartorius} und \textsc{Listing} werden in München
beobachtet haben. \mbox{. . . . . . . . . . . . . . . . . . . . .}
\par\endgroup
%% ---- begin parts/magnetic_letter13_098b_099a.tex (inlined; the line after its last line continues the line that input it)
\begingroup\par\Needspace{10\baselineskip}\SourceLeaf{98b}\HistoricalHead{93}{R}{GAUSS AN ENCKE.}
\begin{center}[13.]\end{center}\nopagebreak[4]
\begin{center}\textsc{Gauss} an \textsc{Encke}.\quad Göttingen, 14. September 1834.\end{center}\nopagebreak[4]
\noindent .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .
\par\noindent\hspace*{\parindent}Es sind schon mehreremale durch meinen Sohn und Dr. \textsc{Goldschmidt}
gleichzeitige Beobachtungen in der Sternwarte und dem M[agnetischen] O[bservatorium]
gemacht, die eine bewundernswürdige Uebereinstimmung geben,
selbst in den Zehnteln der Scalentheile. Versuchsweise wurden dadurch einmahl
die Uhren verglichen, und obwohl durchaus keine grösseren Anomalien
der magn[etischen] Decl[ination] dabei Statt gefunden hatten, fand sich doch
das Resultat bei hinterdrein gemachter Vergleichung durch den Chronometer
auf wenige Zeitsecunden richtig. Also eine neue Methode der Längenbestimmung.

Es sind hier bereits einige Versuche mit den Beobachtungen gemacht,
wo ein 4 {℔}diger Stab durch ein kleines an einem Ende aufgelegtes Gewicht
horizontal gemacht wurde und nachher, nach Umkehrung der Pole, am anderen
Ende. Also die \textsc{Coulombsche} Methode, unter Anwendung des Princips, die
Horizontalstellung durch Spiegel, Scale und Fernrohr zu ermitteln.

Das Fernrohr in der oberen Etage, die Scale an der Decke. Eine vollständige
Beschreibung würde für einen Brief zu weitläuftig sein, und die Entwicklung
mehrerer dabei zu berücksichtigenden Momente erfordern. Aber
einige Idee wird umstehende Figur geben. Dieser Versuch ist gar nicht in
der Absicht gemacht, die Inclination selbst zu bestimmen, da das Local im
phys. Cabinet dazu gar nicht taugt, indem Eisen und andere Magnetstäbe in \HistoricalHead{94}{L}{PHYSIK. BRIEFWECHSEL.}\SourceLeaf{99a}der Nähe waren, daher ich auch das Resultat noch gar nicht berechnet habe,
\par\noindent\begin{minipage}[t]{.29\linewidth}\vspace{0pt}\centering
%% ---- begin parts/magnetic_letter13_instrument.tex (inlined; the line after its last line continues the line that input it)
\GaussFigure{o-014}{\begin{tikzpicture}[x=.002in,y=-.002in,line width=.7pt,line cap=round,line join=round]
\draw (35,210)--(675,218);
\draw (213,213)--(365,215)--(365,228)--(212,227)--cycle;
\fill (212,227)--(366,228)--(365,239)--(362,243)--(359,246)
 --(354,244)--(349,241)--(340,241)--(336,243)--(329,242)
 --(324,244)--(319,242)--(313,243)--(308,241)--(302,242)
 --(296,240)--(291,242)--(286,241)--(280,240)--(275,242)
 --(269,239)--(265,241)--(260,240)--(255,239)--(249,240)
 --(244,238)--(239,239)--(233,238)--(228,239)--(223,237)
 --(217,239)--(214,236)--cycle;
\draw (475,195)--(536,79)--(564,92)--(501,209)--cycle;
\draw (543,82)--(575,24)--(587,29)--(555,88);
\draw (482,227)--(477,241);
\draw (470,249)--(466,263);
\draw (458,269)--(452,283);
\draw (447,290)--(442,303);
\draw (437,310)--(430,324);
\draw (427,331)--(421,346);
\draw (417,350)--(413,362);
\draw (406,369)--(401,377);
\draw (239,531)--(90,806)--(139,806)--(270,531);
\draw (340,532)--(336,805)--(384,808)--(390,532);
\draw (454,532)--(576,809)--(625,810)--(480,533);
\draw (165,474)--(559,475)--(557,532)--(165,530)--cycle;
\draw (270,473)--(358,310)--(450,473);
\draw (297,470)--(360,335)--(425,469);
\draw (360,337)--(360,466);
\draw[fill=white] (306,467)--(418,470)--(418,491)--(308,489)--cycle;
\end{tikzpicture}}

\end{minipage}\hfill\begin{minipage}[t]{.67\linewidth}\vspace{0pt}
\noindent sondern bloss zunächst zu prüfen, wie genau auf
diese Weise die Einstellung beobachtet werden
kann. Dieser Versuch ist sehr befriedigend ausgefallen;
man wird gewiss die Entfernung der
beiden Auflagestellen auf weniger als \(\frac{1}{1000}\) bestimmen
können. Ich bin daher überzeugt, dass
durch diese Methode die Inclination genauer als
mit irgend einem Inclinatorium bestimmt werden
kann, und in Zukunft werden wir gewiss diese
Operation im M[agnetischen] O[bservatorium] ausführen.
Wenn H[err] v[on] \textsc{H[umboldt]} behauptet,
\textsc{Biot} habe die Methode unbrauchbar gefunden,
\end{minipage}\par\noindent
so vermuthe ich, dass jener solche mit einer anderen Methode verwechselt
hat, denn \textsc{Biot} selbst urtheilt schon in seiner Physik\ III, p. 35, dass sie
die genaueste von allen sei. Hätte aber \textsc{Biot} ein anderes Urtheil später ausgesprochen,
so würde ich vorerst daraus weiter nichts schliessen, als dass er
ein schlechter Beobachter sein müsse. \mbox{.\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .}
\par\endgroup
%% ---- begin parts/magnetic_letter14_099b_100.tex (inlined; the line after its last line continues the line that input it)
\begingroup\par\Needspace{10\baselineskip}\SourceLeaf{99b}\HistoricalHead{94}{L}{PHYSIK. BRIEFWECHSEL.}
\begin{center}[14.]\end{center}\nopagebreak[4]
\begin{center}\textsc{Gauss} an \textsc{Encke}.\quad Göttingen, 13. Oktober 1834.\end{center}\nopagebreak[4]
\noindent .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .
\par\noindent\hspace*{\parindent}Wenn Sie die 4 Suiten zeichnen, was auf dem carrirten Papier sehr schnell
geht, werden Sie bemerken, dass der Gang an allen vier Orten derselbe ist,
ohne eine erhebliche Störung. Inzwischen bemerkt man doch einige obwohl
sehr kleine Störungen, die umso interessanter sind, da bei denselben die
Gleichheit an allen vier Orten und mit Rücksicht auf den Meridianunterschied
unverkennbar ist. Besonders die kleine Vertiefung in der Nacht, die für
Göttingen etwa \(2^{\mathrm h}\,50'\), für Braunschweig \(2^{\mathrm h}\,52\frac{1}{2}'\), für Leipzig \(3^{\mathrm h}\,0'\) und Berlin
\(3^{\mathrm h}\,5'\) eingetreten ist; auch das gleichzeitige steile Herabgehen am ersten Vormittage
um \(11^{\mathrm h}\) ist frappant. Endlich hat meine Aufmerksamkeit erregt die \HistoricalHead{95}{R}{GAUSS AN ENCKE.}\SourceLeaf{100}Ausschweifung an demselben Vormittag \(8^{\mathrm h}\,40'\) im M[agnetischen] O[bservatorium],
wobei ich gerade correspondirend beobachtete und bewunderungswürdig
genau dieselbe Figur erhielt; die Figur in Berlin ist ziemlich ähnlich, während
in Leipzig sich nur eine schwache Andeutung zeigt.

Auf Einladung von \textsc{Weber} hat mein Sohn in mehreren verabredeten
Stunden am 1. u. 2. Oktober beobachtet; hier war das Glück günstiger. Besonders
am 1. Oktober Abends \(8\text{---}10^{\mathrm h}\) waren überaus grosse Anomalien, die
ich in der Sternwarte ganz übereinstimmend hatte. \textsc{Weber} wird wahrscheinlich
in diesen Tagen zurückkommen und die Leipziger Beobachtungen mitbringen,
auf die ich sehr neugierig bin.

Die Beobachtungen vom 23. 24. September zeigen aufs neue wie nothwendig
und wichtig es ist, in kleinen Zeitintervallen zu beobachten. Da jedoch
besonders an den Orten, wo nicht zahlreiche Gehilfen sind, solche Beobachtungen
44 Stunden, und 8mahl im Jahre zu machen, gar zu ermüdend
ist, so ist es wohl am besten, künftig eine andere Terminbestimmung zu
machen, und die bisherigen ganz fahren zu lassen. Ohnehin können die mit
\textsc{Gambeyschen} Apparaten und in grossen Zeitintervallen gemachten, für unsere
Zwecke als ziemlich unnütz betrachtet werden. Ich dächte 24 Stunden und
6mahl im Jahre wäre genug, und würden gewiss, wenn auch nicht jedesmal
doch oft genug, interessante Erscheinungen zu erwarten sein. Nach allen bisherigen
Erfahrungen kommen grosse Anomalien mehr bei Nacht vor; um also
solche nicht zu zerschneiden, würde am rathsamsten sein, von einem Mittag
bis zum folgenden zu beobachten; ausserdem hat dies den Vorteil, dass das
beschwerliche Beleuchtungs Arrangement nur einmahl getroffen zu werden
braucht. Sobald \textsc{Weber} zurück ist, werden wir das Nöthige deshalb concertiren,
und Ihnen anzeigen. Auch Prof. \textsc{Rosenberger} wünscht in Halle Theil
zu nehmen, und wird in Kurzem hierher kommen, um die Beobachtungsart
einzulernen.
\par\noindent .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .
\par\noindent\hspace*{\parindent}Durch einen dichten Kasten hat meine 25 pfündige Nadel noch bedeutend
gewonnen. Ich werde bald scharfe Bestimmungen zur Ausmittlung des Temperatureinflusses
machen. Einen Multiplicator für die grosse Nadel von 250---300 Umwindungen lasse ich jetzt anfertigen. \mbox{.\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ \raisebox{.6ex}{.}}
\par\endgroup

%% ---- begin parts/magnetic_letter15_101_102a.tex (inlined; the line after its last line continues the line that input it)
\par\begingroup\par\Needspace{10\baselineskip}\SourceLeaf{101}\HistoricalHead{96}{L}{PHYSIK. BRIEFWECHSEL.}
\begin{center}[15.]\end{center}\nopagebreak[4]
\begin{center}\textsc{Gauss} an \textsc{Gerling}.\quad Göttingen, 4. December 1834.\end{center}\nopagebreak[4]
\noindent .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .
\par\noindent\hspace*{\parindent}Einer der früheren Apparate von 1832 (einpfündige Nadel) ist jetzt im
Phys. Kabinet aufgestellt, nebst dem Multiplicator von 68 Windungen, 300
Fuss Drahtlänge. Der Apparat im M[agnetischen] O[bservatorium] hat einen
Multiplicator von 200 Windungen, 1100 Fuss Drahtlänge. Seit Julius habe
ich in der Sternwarte eine \textls[120]{25pfündige} Nadel aufgehängt, woran die Beobb.
eine bewundernswürdige Harmonie geben; seit 6 Wochen hat auch diese Nadel
ihren Multiplicator von 270 Windungen, 2700 Fuss Drahtlänge. Alle drei Apparate
sind in Einer galvanischen Kette verbunden; ganze Drahtlänge die Multiplicatoren
mitgerechnet 11000---12000 Fuss. Die Versuche damit öffnen ein
ganz neues Feld zu Resultaten in scharfen quantitativen Verhältnissen. Die
Unmessbarkeit der Zeit, in der der Strom durchlaufen wird, ist bereits oft
constatirt; wir vergleichen die Uhren dadurch auf einen kleinen Bruch der
Secunde genau. Die Stärke des Stroms ist an allen Stellen dieselbe, ein
höchst wichtiges Resultat, dessen Zulässigkeit \textls[120]{während Regens} jedoch erst
noch geprüft werden wird. Am allerinteressantesten sind mir die Inductionsversuche,
wozu eine Rolle mit 1026 Drahtumwindungen da ist (die ich vielleicht
voriges Jahr Ihnen schon gezeigt habe). Ein Wechsel von
\par\nopagebreak\begin{center}%% ---- begin parts/magnetic_letter15_diagrams.tex (inlined; the line after its last line continues the line that input it)
\GaussFigure{o-015}{\begin{tikzpicture}[x=.0095in,y=-.0095in,line width=.65pt]
\draw (90,22)--(50,22)--(50,44)--(90,44) (110,22)--(158,22)--(158,44)--(110,44);
\draw (90,10) rectangle (110,58);
\draw (278,23) rectangle (386,45);
\draw (423,11) rectangle (443,60);
\draw (50,104) rectangle (158,126);
\draw (191,94) rectangle (210,142);
\draw (315,105)--(278,105)--(278,127)--(315,127) (335,105)--(386,105)--(386,127)--(335,127);
\draw (315,95) rectangle (335,143);
\foreach \a/\b in {90/10,423/11,191/94,315/95}{
  \begin{scope}[shift={(\a,\b)}]
  \clip (1,1) rectangle (19,47);
  \draw[line width=.3pt]
  (0,4)--(3,1) (6,4)--(9,1) (12,4)--(15,1) (18,4)--(21,1)
  (2,8)--(5,5) (8,8)--(11,5) (14,8)--(17,5)
  (0,12)--(3,9) (6,12)--(9,9) (12,12)--(15,9) (18,12)--(21,9)
  (2,16)--(5,13) (8,16)--(11,13) (14,16)--(17,13)
  (0,20)--(3,17) (6,20)--(9,17) (12,20)--(15,17) (18,20)--(21,17)
  (2,24)--(5,21) (8,24)--(11,21) (14,24)--(17,21)
  (0,28)--(3,25) (6,28)--(9,25) (12,28)--(15,25) (18,28)--(21,25)
  (2,32)--(5,29) (8,32)--(11,29) (14,32)--(17,29)
  (0,36)--(3,33) (6,36)--(9,33) (12,36)--(15,33) (18,36)--(21,33)
  (2,40)--(5,37) (8,40)--(11,37) (14,40)--(17,37)
  (0,44)--(3,41) (6,44)--(9,41) (12,44)--(15,41) (18,44)--(21,41)
  (2,48)--(5,45) (8,48)--(11,45) (14,48)--(17,45);
  \end{scope}}
\foreach \a/\b/\c in {86/5/A,115/5/B,49/51/S,160/51/N,421/5/A,447/5/B,278/51/S,390/51/N,49/133/S,161/133/N,190/149/B,213/149/A,277/134/S,389/134/N,313/150/B,339/150/A}
  \node[inner sep=0pt,font=\small\itshape] at (\a,\b) {\c};
\node[font=\small\itshape] at (220,36) {durch};
\node[anchor=west,inner sep=0pt] at (-31,77) {dann};
\node[font=\small\itshape] at (242,119) {bis zu};
\end{tikzpicture}}
\end{center}
\noindent den man in \(1''\) bis \(2''\) machen kann, bringt einen galvanischen Strom in die mit
den Enden des Rollendrahtes verbundene Kette, der, wenn er durch die \textls[120]{ganze}
Kette geht, eine Bewegung von 11 Scalentheilen hervorbringt; und da mit
dem Commutator (alias Gyrotrop) die entgegengesetzte Bewegung der Rolle \textls[120]{zu}
\textls[120]{gleichem} Strom verwandt werden kann, so bringt man in kurzer Zeit die \HistoricalHead{97}{R}{GAUSS AN GERLING UND OLBERS.}\SourceLeaf{102a}ganze Scale aus dem Felde. Am Apparat der 4 pf. Nadel des M[agnetischen]
O[bservatoriums] beträgt die Wirkung desselben Manövers \(2\frac{1}{2}\)mahl so viel.
Diese Versuche, womit ich jetzt beschäftigt bin, sind um so interessanter, da
sie sehr scharfe Resultate zu geben fähig sind, was bei rein galvanischen,
wegen der Veränderlichkeit der electromotorischen Kraft und des Widerstandes
nur bedingungsweise der Fall ist. Doch habe ich auch in Beziehung auf
letztere schon überaus interessante Resultate gefunden. Ein Commutator von
einer anderen Einrichtung ist jetzt bei \textsc{Meierstein} in Bestellung gegeben und
wird in Kürze fertig sein. Mit diesen und einigen andern Abänderungen
hoffe ich binnen Einer Secunde \textls[120]{zwei vollständige} Wechsel machen und
dadurch die betreffenden Zahlen mit äusserster Schärfe bestimmen zu können.
\par\noindent .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .
\par\endgroup
%% ---- begin parts/magnetic_letter16_102b_105a.tex (inlined; the line after its last line continues the line that input it)
\begingroup\par\Needspace{10\baselineskip}\SourceLeaf{102b}\HistoricalHead{97}{R}{GAUSS AN GERLING UND OLBERS.}\HistoricalFoot{XI1.}{13}
\begin{center}[16.]\end{center}\nopagebreak[4]
\begin{center}\textsc{Gauss} an \textsc{Olbers}.\quad [Göttingen, Februar 1835].\end{center}\nopagebreak[4]
\begin{center}\begin{minipage}{.88\linewidth}\centering\hrule\vspace{3pt}
\small [\textsc{Wilhelm Olbers}, Sein Leben und seine Werke, II, 2, S. 617.]
\par\vspace{3pt}\hrule\end{minipage}\end{center}\nopagebreak[4]
\noindent\hspace*{\parindent}.\ .\ .\ .\ .\ .\ .\ Ueber das, was seit Juli 1834 hier Neues hinzugekommen, werde
ich vielleicht bald eine Notiz in den G. A.\, geben.
\ Die 25pfündige Nadel in
der Sternwarte, mit ihrem Multiplicator von 270 Windungen unter 2700 Fuss
Drahtlänge, in der grossen bis zum phys. Cabinet gehenden Kette, worin der
Strom eine Drahtlänge von fast \(\frac{1}{2}\) Meile zu durchlaufen hat, bietet zu vielen
interessanten Versuchen Gelegenheit, die noch auf lange Zeit Beschäftigung
geben, und noch umfassendere geben könnten, wenn die Geldmittel nicht so
beschränkt wären! Ein Versuch gehört aber zu den schönsten, die in diesem
Fach je gemacht sind, und wird wohl den meisten Naturforschern sehr überraschend
sein, obwohl ich nicht durch Zufall, sondern durch Prämeditation
darauf gekommen bin und des Erfolgs schon gewiss war, noch ehe ich ihn
gemacht hatte. Es ist folgender:

Wenn die 25 {℔} Nadel in beträchtliche Schwingungen gesetzt wird, z. B.
so grosse, wie der Kasten verstattet, etwa \(27^0\), so können dabei die Nadeln im \HistoricalHead{98}{L}{PHYSIK. BRIEFWECHSEL.}\SourceLeaf{103}m[agnetischen] O[bservatorium] und im phys. C[abinet] vollkommen in Ruhe sein
und bleiben darin, wenn die Kette nicht geschlossen ist oder eine der Nadeln
davon abgesperrt ist. Ist oder wird aber die Kette geschlossen, so dass die
Multiplicatoren im magn[etischen] Obs[ervatorium] und im Ph[ysicalischen]
C[abinet] mit darin sind, so fangen diese beiden Nadeln augenblicklich an
mitzuschwingen. Aber am merkwürdigsten ist die Art der Schwingungen.
Die natürliche Schwingungsdauer der Nadeln ist
\begin{center}\begin{tabular}{r@{\ }l@{\ }r}
25 {℔}&in der Sternwarte\quad .\quad .\quad .\quad .\quad .\quad .\quad .\quad .&\(42''{,}3\)\\
4 {℔}&im m[agnetischen] O[bservatorium]\ .\quad .\quad .&\(20{,}5\)\\
1 {℔}&im ph[ysikalischen] C[abinet]\quad .\quad .\quad .\quad .&\(13{,}8\)
\end{tabular}\end{center}
\noindent so dass z. B. für die Nadel im m[agnetischen] O[bservatorium] die Stellung auf
der Scale in jedem Augenblick \(t\) durch die Formel
\[
A+R\cos\left(\tfrac{t-T}{20''{,}5}\cdot180^0\right)
\]
\noindent ausgedrückt wird, wenn \(A\) die Stellung der Nadel in Ruhe, \(R\) die an sich
willkürliche halbe Schwingungsgrösse, \(T\) eine Epoche bedeutet, wo die Nadelstellung
im Maximum war. Allein wenn die sympathetischen Schwingungen
eintreten, so sind diese, allgemein zu reden, immer gemichte, nemlich eine
natürliche von willkürlicher und eine inducirte von bestimmter Grösse, z. B.
unter obigen Voraussetzungen die Formel
\[
A+R\cos\left(\tfrac{t-T}{20''{,}5}\cdot180^0\right)+r\cos\left(\tfrac{t-T'}{42''{,}3}\cdot180^0\right).
\]
\par\noindent\hspace*{\parindent}Dieses \(r\) ist dem Schwingungsbogen der grossen Nadel proportional und,
wenn dieser am grössten ist, etwa \(=20\) Scalentheile. Fast noch merkwürdiger
ist der a priori vorausgesehene und in der Erfahrung auf das Vollkommenste
bestätigte Umstand, dass die inducirten Schwingungen, welche mit
den inducirenden von gleicher Dauer sind, mit diesen nicht gleichen Anfang
haben, sondern eine halbe Schwingungsdauer (das Bogenargument \(90^0\)) davon
abstehen. Die gezeichneten Figuren sehen allerliebst aus, und ich habe es
in meiner Gewalt, das \(R\) oder die natürliche Schwingung unmerklich zu
machen, wo dann die Nadel also rein eine ihr nicht natürliche Schwingung
zu machen gezwungen ist; sobald die Kette geöffnet wird, nimmt die Nadel
sogleich wieder ihre natürliche Schwingung allein an.
\par\Needspace{4\baselineskip}\SourceLeaf{104}\HistoricalHead{99}{R}{GAUSS AN OLBERS.}\HistoricalFoot{}{13\textsuperscript{*}}
\noindent\hspace*{\parindent}Ganz ähnliche Erscheinungen im phys. C[abinet], nur dass aus den Statt
habenden Grössenverhältnissen das \(r\) kleiner wird als im m[agnetischen] O[bservatorium].

Am allermerkwürdigsten aber ist der gleichfalls genau vorausgesehene
Fall, wo in der Kette eine zweite Nadel ist, deren natürliche Schwingungsdauer
der der grossen gleich ist. Ich hatte dies nicht sofort realisiren können,
aber jetzt ist dies auch geschehen, genau mit dem erwarteten Erfolg. Im
phys. C[abinet] wurde die Nadel, wie man es nennt, astatisch gemacht,
d. i. zwei Nadeln mit entgegengesetzten Polen verbunden, wovon die eine
etwas weniges stärker ist als die andere. Auf diese wirkt der
\par\noindent\begin{minipage}[t]{.78\linewidth}
Erdmagnetismus schwächer, daher längere Schwingungsdauer,
während der Multiplicator nicht bloss ebenso stark wie vorher,
sondern noch fast 50 p[ro]c[ent] stärker einwirkt. So wurde
die Schwingungsdauer dieser Doppelnadel auch genau auf \(42''{,}3\)
gebracht. Der Erfolg ist, dass für den Augenblick, wo die
Kette geschlossen wird, indem die 25 {℔}dige schon vorher
schwang, die im ph[ysikalischen] C[abinet] sofort auch anfängt
\end{minipage}\hfill\begin{minipage}[t]{.19\linewidth}\vspace{0pt}\centering
\GaussFigure{o-016}{\begin{tikzpicture}[x=.0065in,y=-.0065in,line width=.65pt]
\draw (69,0)--(69,65);
\draw (12,65) rectangle (125,85);
\draw (65,85)--(65,138) (69,85)--(69,138);
\draw (12,138) rectangle (125,158);
\node[font=\small\itshape,inner sep=0pt] at (16,45) {N};
\node[font=\small\itshape,inner sep=0pt] at (122,45) {S};
\node[font=\small\itshape,inner sep=0pt] at (12,175) {S};
\node[font=\small\itshape,inner sep=0pt] at (124,175) {N};
\end{tikzpicture}}\end{minipage}
\par\noindent zu schwingen, und diese Schwingungen, anfangs mässig, nahmen beständig an
Grösse zu, so dass sie nach \(\frac{1}{2}\) Stunde auf 300 angewachsen waren. Hier sind
nun aber die Elongationen mit denen der grossen Nadel \textls[120]{gleichzeitig}, obwohl
nach Lage der Umstände entweder gleichnamig (d. i. Maximum mit
Maximum) oder ungleichnamig (Maximum mit Minimum). Das ganze Phänomen
ist eine Art von Abspiegelung dessen, was im Sonnensystem vorgeht,
nämlich der periodischen Störungen im ersten Fall, der Säcularstörungen im
zweiten, nur haben sie den Vorzug, dass, während wir bei den Planetenstörungen
bloss müssige Zuschauer sind, wir hier die \textls[120]{eben so scharf} oder zum
Theil \textls[120]{noch viel schärfer} zu messenden Wirkungen selbst nach Gefallen
hervorbringen. Ueberhaupt ist die Schärfe in allen diesen Dingen bewundernswürdig.
Wir vergleichen z. B. durch derartige Manövers die Uhren in der
Sternwarte, dem m[agnetischen] O[bservatorium] und ph[ysicalischen] C[abinet]
jeden Augenblick auf \(0''{,}1\) genau, und ich bin vollkommen überzeugt, dass
wir auf dieselbe Art eben so sicher die Uhren in Göttingen und Bremen ohne
Zwischenstation direkt vergleichen könnten, wenn nur jemand das Geld dazu
hergeben wollte, eine \(\frac{1}{2}\) fingersdicke Kette von Kupferdraht von Göttingen \HistoricalHead{100}{L}{PHYSIK. BRIEFWECHSEL.}\SourceLeaf{105a}nach Bremen zu führen. Vielleicht kann ich in Zukunft die Gleise von
Eisenbahnen zu analogen Zwecken benutzen.

Ich muss noch bemerken, dass freilich genau betrachtet, ebensogut die
Schwingungen der zweiten oder dritten Nadel, Schwingungen in den beiden
anderen erzeugen müssen; allein ich habe durch die Rechnung gefunden, dass
solche \textls[120]{unmerklich} sind, was auch die Versuche bestätigen. Vor der Hand,
d. i. so lange man sich nicht auch Nadeln von ähnlicher Kraft, wie meine
25 {℔}dige, oder stärkere verschafft, wird also dieser interessante Versuch der
sympathetischen Schwingungen in grosser Ferne anderwerts nicht nachgemacht
werden können. Ein paar solcher 25 {℔}diger Nadeln kommen übrigens
nach Copenhagen. Hier bleiben vorerst noch 12 oder 14. Eine etwas beträchtliche
Zahl muss man nothwendig besitzen, um in ihnen durch wiederhohlte
gegenseitige Verstärkung ihre volle Kraft hervorzurufen. \mbox{.\ .\ .\ .\ .\ .\ .\ .}
\par\endgroup
%% ---- begin parts/magnetic_letter17_105b_106a.tex (inlined; the line after its last line continues the line that input it)
\begingroup\par\Needspace{14\baselineskip}\SourceLeaf{105b}\HistoricalHead{100}{L}{PHYSIK. BRIEFWECHSEL.}
%% ---- begin parts/letter17_currency_symbol.tex (inlined; the line after its last line continues the line that input it)
\GaussNewcommand{\HistoricalCurrencyLSeventeen}{%
\GaussFigure{o-017}{
}%
}

\par\Needspace{7\baselineskip}\begin{center}[17.]\end{center}\nopagebreak[4]
\begin{center}\textsc{Gauss} an \textsc{Schumacher}.\quad Göttingen, 6. August 1835.\end{center}\nopagebreak[4]
\begin{center}\begin{minipage}{.82\linewidth}\centering\hrule\vspace{3pt}
\small [Briefwechsel zwischen \textsc{Gauss} und \textsc{Schumacher} II, S. 411.]
\par\vspace{3pt}\hrule\end{minipage}\end{center}\nopagebreak[4]
\noindent .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\par
\indent Darf ich aber Ihnen vertraulich sagen, was mir selbst bei meinen Arbeiten
die meiste Satisfaction giebt, so sind es viel mehr die \textls[120]{theoretischen}
Eroberungen im Gebiet des Electromagnetismus, als die in dem des \textls[120]{reinen}
Magnetismus. In andern äussern Verhältnissen als die meinigen sind, liessen
sich wahrscheinlich auch für die Societät wichtige und in Augen des grossen
Haufens glänzende praktische Anwendungen daran knüpfen. Bei einem Budget
von 150 \HistoricalCurrencyLSeventeen\ jährlich für Sternwarte und magnetisches Observatorium zusammen
(dies nur im engsten Vertrauen für Sie) lassen sich freilich wahrhaft
grossartige Versuche nicht anstellen. Könnte man darauf aber Tausende von
Thalern wenden, so glaube ich, dass z. B. die Electromagnetische Telegraphie
zu einer Vollkommenheit und zu einem Maassstabe gebracht werden könnte,
vor der die Phantasie fast erschrickt. Der Kaiser von Russland könnte seine
Befehle ohne Zwischenstation in derselben Minute von Petersburg nach Odessa,
ja vielleicht nach Kiachta geben, wenn nur der Kupferdraht von gehöriger \HistoricalHead{101}{R}{GAUSS AN SCHUMACHER UND GERLING.}\SourceLeaf{106a}(im Voraus \textls[120]{scharf} zu bestimmender) Stärke \textls[120]{gesichert} hingeführt, und an
beiden Endpunkten mächtige Apparate und gut eingeübte Personen wären.
Ich halte es nicht für unmöglich, eine Maschinerie anzugeben, wodurch eine
Depesche fast so mechanisch abgespielt würde, wie ein Glockenspiel ein Musikstück
abspielt, das einmahl auf eine Walze gesetzt ist. Aber bis eine solche
Maschinerie allmählig zur Vollkommenheit gebracht würde, müssten natürlich
erst viele kostspielige Versuche gemacht werden, die freilich z. B. für
das K[önigreich] Hannover keinen Zweck haben. Um eine solche Kette in
\textls[120]{Einem} Schlage bis zu den \textls[120]{Antipoden} zu haben, wäre für 100 Millionen
Thaler Kupferdraht vollkommen zureichend, für eine halb so grosse Distanz
nur \(\frac{1}{4}\) so viel, und so im Verhältniss des \textls[120]{Quadrats} der Strecke. Vergleichen
Sie dazu eine Andeutung, die ich in meinem Aufsatz\, gegeben habe.

Dass wenigstens das erste ABC leicht zu lernen ist, können Sie daraus
abnehmen, dass neulich meine Tochter mehrere Buchstaben sogleich ohne
allen Unterricht sicher gelesen hat.

Auf ein ganz neues Verfahren die Zeichen durch Induction zu geben,
bin ich vor einigen Wochen gekommen, was sich in der Ausführung als ganz
vortrefflich bewährt, wenn gleich zur höchsten Vollkommenheit erst ganz
andere Apparate und gehörig eingeübte Personen erforderlich sind. Erst
wenn unter \textls[120]{solchen} Umständen Versuche in grossem Maassstabe gemacht
sein werden, kann man urtheilen, wie schnell sich manövriren lassen wird.
Ich glaube aber, dass es möglich sein wird, in jeder Minute 5—6 Buchstaben
zu signalisiren, wobei also nur die Länge der Depesche, aber gar nicht die
Entfernung in Betracht kommt. \mbox{.\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .}
\par\endgroup
%% ---- begin parts/magnetic_letter18_106b_107a.tex (inlined; the line after its last line continues the line that input it)
\begingroup\par\Needspace{10\baselineskip}\SourceLeaf{106b}\HistoricalHead{101}{R}{GAUSS AN SCHUMACHER UND GERLING.}
\begin{center}[18.]\end{center}\nopagebreak[4]
\begin{center}\textsc{Gauss} an \textsc{Gerling}.\quad Göttingen, 26. August 1835.\end{center}\nopagebreak[4]
\noindent .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\par
\indent In Beziehung auf die magnetogalvanische Telegraphie bin ich vor einigen
Wochen auf eine ganz neue Art die Induction dazu zu verwenden gekommen, \HistoricalHead{102}{L}{PHYSIK. BRIEFWECHSEL.}\SourceLeaf{107a}die sich in der Anwendung ungemein zierlich macht. Es lassen sich, wie die
Erfahrung gelehrt hat, in der Minute 6 bis 8 Buchstaben transmittiren. Sollte
jedoch dergleichen Telegraphie für bürgerliche Zwecke im Ernst und als bestehende
Staatseinrichtung benutzt werden, so würde es vortheilhafter sein,
anstatt \textls[120]{zweier} Stränge (Einer Kette) ihrer mehrere z. B. 7 zwischen den
beiden Orten gehen zu lassen. Freilich werden dann die Kosten für Metall
in demselben Verhältniss höher, dagegen kann man dann aber die Einrichtungen
leicht so machen, dass erstlich die Transmission noch viel geschwinder vor
sich geht, und zweitens, was noch wichtiger sein möchte, dass die currente
Handhabung durch ganz ordinäre Personen geschehen kann. Ich bin überzeugt,
dass auf solche Weise die elektromagnetische Telegraphie theils vollkommen
eben so schnell wie die optische, wo nicht schneller, ausgeführt
werden kann, theils mit \textls[120]{viel} geringeren Kosten, da man bei jener ohne Frage
Zwischenräume von 20 und mehreren Meilen nehmen kann, und drittens mit
anderen Vortheilen, deren man bei der optischen entbehrt, z. B. der Unabhängigkeit
von Wetter und Tageszeit, dem völligen Unbemerktbleiben, dass
correspondirt wird etc. \mbox{.\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .}

Da übrigens bei derartigen Ausführungen die Wissenschaft eigentlich gar
nicht interessirt ist, so scheint mir in der Ordnung, dass jene, obwohl bona
officia zu leisten bereit, doch solche nicht aufdrängt, sondern wartet, bis solche
gesucht werden. \mbox{.\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .}
\par\endgroup
%% ---- begin parts/magnetic_letter19_107b_110.tex (inlined; the line after its last line continues the line that input it)
\begingroup\par\Needspace{10\baselineskip}\SourceLeaf{107b}\HistoricalHead{102}{L}{PHYSIK. BRIEFWECHSEL.}
\begin{center}[19.]\end{center}\nopagebreak[4]
\begin{center}\textsc{Gauss} an \textsc{Encke}.\end{center}\nopagebreak[4]
\noindent .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\par
\indent Ich bin nicht abgeneigt, künftig eine Schrift etwa \textit{Zum Gebrauch des
Magnetometers} abzufassen, welche ohne sich in tiefe Theorie einzulassen, alle
für den Liebhaber und den feinern Beobachter erforderliche Anleitung enthielte.
Vielleicht wäre eine Briefform am angemessensten. Läugnen kann
ich freilich nicht, dass dergleichen populäre Schriftstellerei nicht gerade meine
Liebhaberei ist, dass ich sie vielmehr als ein Opfer ansehe, welches zu bringen
nur die Nützlichkeit mich bewegen kann, zumal da mir soetwas, nach dem
ersten Versuch dieser Art, welchen ich in \textsc{Schumachers} Jahrbuch gemacht \HistoricalHead{103}{R}{GAUSS AN ENCKE.}\SourceLeaf{108}habe\,, viel mehr Zeit kostet, als Sie ihm vielleicht ansehen. Ich werde
nun zuerst erwarten, ob unser Publicum solche Opfer zu erkennen weiss.

Mehr sagen meinem Geschmack \textls[120]{zwei} andere damit nahe zusammenhängende
Arbeiten zu, wovon auch bereits einiges niedergeschrieben ist. Das
eine, über allgemeine Theoreme die im verkehrten Verhältniss des Quadrats
der Entfernungen wirkende Kräfte betreffend, wo u. a. das Theorem (\textit{Intensitas
etc.} p. [7]) bewiesen werden würde; das zweite über die Grundgesetze der
Galvanischen Ströme und der Induction und deren Zurückführung auf absolute
Maasse.
\ Beides sind aber keine Arbeiten, die man nur aus dem Aermel schütteln
könnte. Ich könnte noch eine vierte Arbeit nennen, nemlich die Allgemeine
Theorie des Erdmagnetismus, die ich auszuführen mich anheischig machen
wollte, wenn die Thatsachen reichlich genug und in der \textls[120]{nothwendigen
Form} vorlägen. Diese Form muss aber eine ganz andere sein, als die gewöhnliche,
wonach die drei Elemente so gefasst werden: Declination, Inclination
und \textls[120]{ganze Intensität}. Diese Form ist für meinen Zweck ganz unbrauchbar.
Ich würde aber die Arbeit unternehmen, wenn wir nur noch eine Intensitäts-Karte
hätten, die die \textls[120]{horizontale Intensität} allein darstellte, obwohl auch
dann erst noch eine Umschmelzung nöthig wäre. \textsc{Hansteen} hatte mir Hoffnung
gemacht, mir die drei Karten in der gewünschten Form zu liefern,
scheint aber sein Versprechen vergessen zu haben.

Schon vor einigen Jahren hatte ich eine besondere Methode erdacht, die
Inclination zu bestimmen, wozu eine Nadel mit einer feinen Axe etwas ausserhalb
des Schwerpunktes nöthig ist, und wo man bloss Schwingungsdauern beobachtet.
Ein damals von mir gemachter ganz roher Versuch liess die Brauch\HistoricalHead{104}{L}{PHYSIK. BRIEFWECHSEL.}\SourceLeaf{109}barkeit dieser Methode schon erkennen, aber die Herren \textsc{Sartorius} und \textsc{Listing}
haben sie mit einem besser gearbeiteten Apparat in Neapel recht glücklich
ausgeführt\,, sodass ich diese Methode für die allergenaueste halten möchte.
\ Ihr Resultat ist aber noch nicht definitiv, da sie ein Element der Nadel noch
nicht scharf bestimmt haben, was sie sich vorbehalten, nach ihrer Rückkehr
zu thun. Auch absolute Declination und Intensität haben sie mit vieler Sorgfalt
bestimmt; der erste Versuch nach Göttingen. Den dritten wird vermuthlich
\textsc{Svanberg} machen, falls Sie ihm nicht zuvorkommen.

Auch hier in Göttingen ist im Laufe des verflossenen Jahres manches
Neue experimentirt. Wir haben die Reibungselectricität durch die ganze
Kette vom physikalischen Cabinet zur Sternwarte getrieben, ihre magnetische
Wirkung gemessen, und gefunden, dass unter gewissen Vorsichtsregeln nur
wenig unterwegs verloren geht. Die magnetische Telegraphie durch Inductionsstösse
haben wir oft so ausgeführt, dass 7 und mehr Buchstaben in der Minute
transmittirt werden. Dass anstatt des früheren Inductors von 1050 Umwindungen
einer von 3537 angeschafft ist, haben Sie schon aus dem oben angeführten
Aufsatz [Werke V, S. 340] ersehen. Im Sept[ember] erhielten wir zuerst damit
physiologische Wirkungen, von denen Ihnen vielleicht H[err] \textsc{Poggendorf} erzählt
hat, da er gerade bei den allerersten Versuchen gegenwärtig war und selbst
Theil daran nahm. Aber was ich erst später fand, hat wie mir deucht eine
grosse Merkwürdigkeit, nemlich dass man, wenn man den Strom mit den Lippen
auffängt, d. i. an einer Lippe den Strom einströmen, an der anderen ausströmen
lässt, man die Richtung des Stromes jedesmahl bestimmt unterscheidet.
Immer empfindet man nemlich an der Lippe, wo der negative einströmt,
\textls[120]{allein}, wenn der Strom nicht zu stark ist, oder im entgegengesetzten Fall
doch ganz überwiegend. Dieser Versuch, den wir viele hundertmahl gemacht,
und selbst scherzweise zum Telegraphieren gebraucht haben, schlägt nie fehl.

Seit ein Paar Monaten habe ich nun aber den Inductor abermahls fast
auf das doppelte verstärken lassen, sodass er gegen 7000 Umwindungen hat.
Hier sind die physiologischen Wirkungen weit stärker; man kann den Strom
selbst durch die nur wenig befeuchteten \textls[120]{Hände} gehend sehr fühlbar machen,
was bei dem schwächern Inductor nicht anging. Das allermerkwürdigste \HistoricalHead{105}{R}{GAUSS AN ENCKE.}\HistoricalFoot{XI1.}{14}\SourceLeaf{110}aber scheint zu sein, dass (seit etwa 8—10 Tagen) es mir gelingt Funken
hervorzubringen, und dass diese Funken, nach der Richtung des Stromes eine
verschiedene Farbe haben. Ich lasse die Funken von einer feinen Nadel
gegen eine \textls[120]{feste} Metallfläche (nicht Quecksilber) überschlagen, wo der positive
Strom einen hellgelben Funken mit einem Stich ins \textls[120]{Grüne} giebt, der negative
einen \textls[120]{violetten} oder zuweilen \textls[120]{roth}gelben Funken. Mehreremale hat der letztere
die Spitze der Nadel geschmolzen. Die Entfernung muss dabei aber sehr
klein sein, vermuthlich unter \(\frac{1}{1000}\) Zoll, und ich bediene mich zur Stellung
einer sehr feinen Schraube (etwa 80 Gewinde auf den Zoll). Mit einer anderen
viel grobern Schraube hat der Versuch bisher noch nicht gelingen wollen.
Die Funken erfolgen selbst, wenn der Strom durch die \textls[120]{ganze} Kette geht,
jetzt fast eine Meile lang. Es werden sich hieran noch eine Menge höchst
interessanter Versuche knüpfen lassen, besonders wenn ich meine Vorrichtungen
erst etwas bequemer eingerichtet habe.

Herzlich wünsche ich Ihnen Glück zur Vollendung Ihrer Sternwarte. Der
Besitz so reicher Hilfsmittel muss Ihnen grossen Genuss gewähren.

Stets mit unwandelbarer Freundschaft
\begin{flushright}der Ihrige\par\medskip C. F. \textsc{Gauss}.\end{flushright}
\par\indent Göttingen den  Januar 1836.
\par
\indent Herrn von \textsc{Humboldt}, der jetzt vermuthlich nach Berlin zurückgekehrt
sein wird, bitte ich angelegentlich mich bestens zu empfehlen. In den letzten
Tagen haben wir auch angefangen, uns mit den Thermogalvanischen Strömen
zu beschäftigen. Vermittelst einer einfachen Vorrichtung können wir solche
durch die ganze 1 Meile lange Kette treiben, sodass z. B. von der Sternwarte
aus sämmtliche 4 Magnetometer (worunter jetzt zwei mit 25 pf.Stäben, da
\textsc{Weber} sich auch einen solchen aufgehängt hat) in sehr bedeutende Bewegungen
gesetzt werden können. Die Natur dieser Ströme ist durchaus nicht
von der auf andere Art hervorgebrachten verschieden.
\par\endgroup

%% ---- begin parts/magnetic_letters20_21_111.tex (inlined; the line after its last line continues the line that input it)
\par\begingroup\par\Needspace{10\baselineskip}\SourceLeaf{111}\HistoricalHead{106}{L}{PHYSIK. BRIEFWECHSEL.}
\begin{center}[20.]\end{center}\nopagebreak[4]
\begin{center}\textsc{Gauss} an \textsc{Schumacher}.\quad Göttingen, 17. Januar 1836.\end{center}\nopagebreak[4]
\begin{center}\begin{minipage}{.82\linewidth}\centering\hrule\vspace{3pt}
\small [Briefwechsel zwischen \textsc{Gauss} und \textsc{Schumacher} II, S. 435.]
\par\vspace{3pt}\hrule\end{minipage}\end{center}\nopagebreak[4]
\noindent .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\par
\indent Aus dem reichen Gebiet des Electromagnetismus habe ich seit Anfang
dieses Jahrs noch eine schöne Provinz unsern Apparaten unterworfen, nemlich
die Thermogalvanische Erregung. Vermittelst einer besondern einfachen Vorrichtung
bringe ich auch \textls[120]{diese} Ströme in solcher Stärke hervor, dass von
der Sternwarte aus eine 24pfündige Nadel im physikalischen Cabinett in grosse
Bewegung gesetzt wird. Ich denke, dies wird ein höchst wichtiges Mittel sein,
um in der physikalischen Theorie der Wärme die interessantesten und feinsten
Experimente zu machen. — Einige andere damit verwandte Versuche, habe
ich mir auf die nächste Zeit vorgesetzt. \mbox{.\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .}

\par\medskip\Needspace{10\baselineskip}
\begin{center}[21.]\end{center}\nopagebreak[4]
\begin{center}\textsc{Gauss} an \textsc{Olbers}.\quad Göttingen, 1. März 1836.\end{center}\nopagebreak[4]
\begin{center}\begin{minipage}{.88\linewidth}\centering\hrule\vspace{3pt}
\small [\textsc{Wilhelm Olbers}, Sein Leben und seine Werke II, 2, S. 633.]
\par\vspace{3pt}\hrule\end{minipage}\end{center}\nopagebreak[4]
\noindent .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\par
\indent Seit Jan[uar] habe ich auch einige Versuche über den sogenannten Thermomagnetismus,
richtiger Thermogalvanismus angefangen; wir haben neue
Apparate angeordnet, womit man die Wirkung ganz ausserordentlich verstärken
kann. Vielleicht kann man davon für die Pyrometrie (Hochöfen,
Porzellanöfen, Schmelzöfen etc.) sehr wichtige Anwendungen machen. Meine
eigenen Versuche bleiben freilich bei den mesquinen, mir zu Gebote stehenden
Mitteln immer nur auf einen kleinen Maassstab beschränkt. \mbox{.\ .\ .\ .\ .\ .\ .\ .\ .\ .}
\par\endgroup

%% ---- begin parts/magnetic_letter22_112_114a.tex (inlined; the line after its last line continues the line that input it)
\par\begingroup\par\Needspace{10\baselineskip}\SourceLeaf{112}\HistoricalHead{107}{R}{GAUSS AN OLBERS.}\HistoricalFoot{}{14\textsuperscript{*}}
\begin{center}[22.]\end{center}\nopagebreak[4]
\begin{center}\textsc{Gauss} an \textsc{Olbers}.\quad Göttingen, 18. März 1836.\end{center}\nopagebreak[4]
\begin{center}\begin{minipage}{.88\linewidth}\centering\hrule\vspace{3pt}
\small [\textsc{Wilhelm Olbers}, Sein Leben und seine Werke II, 2, S. 635.]
\par\vspace{3pt}\hrule\end{minipage}\end{center}\nopagebreak[4]
\noindent .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\par
\indent Herzlichen Dank für die Unterstützung, die Sie der Reise meines Sohnes
durch Empfehlungsschreiben verschafft haben. — Mit einiger Ängstlichkeit
horche ich dem Sturm, der hier diese ganze Woche ununterbrochen getobt hat.

Die weite Verbreitung solcher Stürme gewahr zu werden, geben unsre
magnetischen Beobachtungen zuweilen Gelegenheit. Während des letzten Termins,
30/31. Januar, stürmte es hier sehr stark: aus \textls[120]{allen} Orten, von wo
correspondirende Beobachtungen eingelaufen sind (Haag, Leipzig, Marburg,
München, Mailand, Catanea) erschallen zugleich die Klagen über den heftigen
störenden Sturm.

Demungeachtet ist dieser Termin der merkwürdigste von allen bisher
abgewarteten gewesen. Mehrere grosse und schnelle Bewegungen sind vorgekommen;
allein nicht bloss bei diesen, sondern auch bei den kleinern findet
sich für alle Oerter die frappanteste Harmonie, nur auch hier wieder, je weiter
nach Süden, desto kleiner die Bewegungen, und zwar die Abnahme der Grösse
der Bewegungen in einem \textls[120]{viel} stärkern Verhältnisse, als die horizontale
Intensität grösser wird (vgl. A. N. No. 276, S. 186 ganz unten).
\ 
Wir haben also, wie es scheint, die Sitze der Magnetischen Gewitter fast immer vorzugsweise
im hohen Norden zu suchen. Aber um die Sitze in einzelnen Fällen
auszumitteln, muss unsere Association erst \textls[120]{viel weiter} verbreitet sein, als
sie bis jetzt ist, und auch dann wird die Arbeit keineswegs eine leichte sein,
aus einem Grunde, den ich Ihnen, wie ich hoffe, leicht werde klar machen
können. Schon jetzt weisen viele Erfahrungen darauf hin, dass in einem Tage
eine fast unzählbare Menge solcher magnetischen Gewitter oder Eruptionen
Statt finden, die an \textls[120]{sehr verschiedenen Orten} sein mögen. Nehmen Sie
z. B. an, es sei bloss Eine Eruption bei Island, die in Göttingen etwa eine \HistoricalHead{108}{L}{PHYSIK. BRIEFWECHSEL.}\HistoricalFoot{}{}\SourceLeaf{113}solche Figur für die Bewegung der Magnetnadel geben würde, und in Sicilien
\par\noindent\begin{minipage}[t]{.19\linewidth}\vspace{0pt}\centering
\GaussFigure{o-018}{\begin{tikzpicture}[x=.0075in,y=.0075in,line cap=round,line join=round]
\draw[line width=1pt] (0,0) .. controls (20,5) and (45,22) .. (59,47)
.. controls (70,65) and (78,102) .. (87,103)
.. controls (92,104) and (96,97) .. (96,92)
.. controls (96,64) and (94,33) .. (105,15)
.. controls (116,-3) and (126,-1) .. (143,1);
\end{tikzpicture}}
\end{minipage}\hfill\begin{minipage}[t]{.78\linewidth}\vspace{0pt}
eine ganz ähnliche nur viel kleinere. Es sei eine halbe Stunde
nachher eine ähnliche über (oder unter\textsuperscript{*)}) Arabien. Diese für
sich allein wird auch eine ähnliche Figur hervorbringen, aber
für Sicilien die grössere, für Göttingen die kleinere. Nach Maass-
\end{minipage}\par\noindent
gabe des Verhältnisses der Stärke der beiden Eruptionen können sich nun
daraus die Formen der zusammengesetzten Erscheinungen sehr ungleich werden
und, wie bei einigem Nachdenken klar ist, die Zeiten der Maxima und Minima
an verschiedenen Orten auch sehr ungleich ausfallen. Schon oft sind Fälle
vorgekommen, wo man ganz von selbst einen solchen Hergang anzunehmen
veranlasst wird. Sehen Sie z. B. in den A[stronomischen] N[achrichten] Stück
276 in der Zeichnung die Stunde von 15\textsuperscript{h}—16\textsuperscript{h}.
\begingroup\GaussNewcommand{\thefootnote}{}\footnotetext{*) Denn \textls[120]{darüber} wissen wir jetzt noch gar nichts, und wo aller Boden fehlt, hasse ich alles Hypothesiren.}
\endgroup\ 
Aber offenbar wird es \textls[120]{sehr vieler, sehr weit auseinanderliegender und sehr zuverlässiger und
scharfer} Beobachtungen bedürfen, um solche gemengten Wirkungen in ihre
einzelnen Bestandtheile aufzulösen, und aus diesen Gründen ist allerdings eine
recht grosse Verbreitung der Apparate und der Kenntniss, sie zu behandeln,
sehr wünschenwerth; vor allem aber auch eine gehörige gründliche Einsicht
in das, was damit geleistet werden kann, verglichen mit den ehemals gebrauchten
Apparaten, wobei, meine ich, gar nicht von \textls[120]{solchen} Problemen
hätte die Rede sein können.

Uebrigens breitet sich der Verein schon immer mehr aus. \textsc{Meierstein}
hat Apparate nach Halle, Freiberg, Wien und Bonn geliefert (wo sie freilich
noch nicht in Thätigkeit sind), nach Haag und München, wo trefflich beobachtet
wird, nach Upsala, wo nächstens angefangen werden soll. In Arbeit
hat er Apparate für Greenwich und Dublin. Nach Breslau sind von hier
Stäbe gesandt. Nach Krakau liefert \textsc{Breithaupt} in Cassel einen Apparat etc.

Bloss mit Berlin will es nicht vorwärts.

Die Beobachtungen des letzten Termins werden wohl auch noch lithographirt
werden. Es entsteht jedoch die Schwierigkeit, wie für künftige regelmässige \HistoricalHead{109}{R}{GAUSS AN OLBERS UND SCHUMACHER.}\SourceLeaf{114}Lithographirung die \textls[120]{Kosten} gedeckt werden sollen. \textsc{Weber} meinte, dass
diess vielleicht durch Zusammentreten der Theilnehmer und Freunde geschehen
könnte, wo dann der Aufwand für einen einzelnen nicht so gar gross sein
und er dafür ein halbes Dutzend Abdrücke erhalten könnte. Ich zweifle aber,
dass diess ausführbar ist, denn natürlich kann H[err] Prof. W[\textsc{eber}] sich nicht
auf das Versenden und Einkassiren einlassen, das müsste durch Vermittlung
etwa eines Kunst- oder Buchhändlers geschehen, was sich aber schwerlich
hier in Göttingen einrichten lässt, zumahl da das Geschäft bei seiner Zersplitterung
doch zu unbedeutend sein würde.

Ich habe dagegen H[errn] Prof. \textsc{Weber} vorgeschlagen, in Göttingen ein
allgemeines eigenes physikalisches Journal zu begründen, welches ausser
vielem anderen Nutzen auch zur Magazinirung der magnetischen Beobachtungen
ein bequemes Mittel darbieten würde. Ich weiss aber noch nicht, ob seine
grosse Bescheidenheit ihm erlauben wird, so etwas zu unternehmen. Ich selbst
kann freilich Nichts dabei thun, als zu Zeiten einmahl einen kleinen Beitrag
geben. Denn meine ganze Art zu arbeiten hat eine ganz entgegengesetzte
Richtung; meine Arbeiten sind nicht zum \textls[120]{Raumfüllen}, und ein Paar Bogen
erfordern jahrelange Vorarbeit. Auch ist mir die grösste Quaal, zu bestimmter
Zeit eine Arbeit vollenden zu \textls[120]{müssen}.\quad .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .
\par\endgroup
%% ---- begin parts/magnetic_letter23_114b_115a.tex (inlined; the line after its last line continues the line that input it)
\begingroup\par\Needspace{4\baselineskip}\SourceLeaf{114b}\HistoricalHead{109}{R}{GAUSS AN OLBERS UND SCHUMACHER.}
%% ---- begin parts/letters23_26_currency_symbols.tex (inlined; the line after its last line continues the line that input it)
\GaussNewcommand{\HistoricalCurrencyTwentyThreeA}{%
\GaussFigure{o-019}{
}

\par\Needspace{7\baselineskip}\begin{center}[23.]\end{center}\nopagebreak[4]
\begin{center}\textsc{Gauss} an \textsc{Schumacher}.\quad Göttingen, 24. Juni 1836.\end{center}\nopagebreak[4]
\begin{center}\begin{minipage}{.82\linewidth}\centering\hrule\vspace{3pt}
\small [Briefwechsel zwischen \textsc{Gauss} und \textsc{Schumacher} III, S. 73.]
\par\vspace{3pt}\hrule\end{minipage}\end{center}\nopagebreak[4]
\noindent .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\par
\indent \textsc{Steinheil} führt jetzt (als Probeversuch für künftig weiter zu erstreckende
magnetische Telegraphie) eine Drahtleitung von München nach Bogenhausen,
bei welcher Gelegenheit er schon eine interessante Bemerkung gemacht hat —
meinem Vermuthen nach in der atmosphärischen Electricität begründet, welche
sich also an den Magnetometern ausserordentlich stark sichtbar machen lässt.
\par\Needspace{4\baselineskip}\SourceLeaf{115}\HistoricalHead{110}{L}{PHYSIK. BRIEFWECHSEL.}
\indent Für die magnetische Telegraphie zwischen Leipzig und Dresden sind dem
Vernehmen nach 8000 \HistoricalCurrencyTwentyThreeA\ ausgesetzt, namentlich zuerst 2000 \HistoricalCurrencyTwentyThreeB\ für die Bahnstrecke
von Leipzig nach Wurzen. Ich höre dies von \textsc{Weber}, bin aber ungewiss,
ob die Notiz schon bekannt werden darf.
\begin{flushright}Stets der Ihrige\hspace*{.18\linewidth}\\[6pt]
C. F. G.\hspace*{.12\linewidth}\end{flushright}
\par\endgroup
%% ---- begin parts/magnetic_letters24_25_115b_116a.tex (inlined; the line after its last line continues the line that input it)
\begingroup\par\Needspace{10\baselineskip}\SourceLeaf{115b}\HistoricalHead{110}{L}{PHYSIK. BRIEFWECHSEL.}
\begin{center}[24.]\end{center}\nopagebreak[4]
\begin{center}\textsc{Gauss} an \textsc{Olbers}.\quad Göttingen, 23. Juli 1836.\end{center}\nopagebreak[4]
\begin{center}\begin{minipage}{.88\linewidth}\centering\hrule\vspace{3pt}
\small [\textsc{Wilhelm Olbers}, Sein Leben und seine Werke II, 2, S. 642.]
\par\vspace{3pt}\hrule\end{minipage}\end{center}\nopagebreak[4]
\noindent .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\par
\indent Unter meinen jetzigen magnetischen Experimenten ist das merkwürdigste
eines, wo die Inductionswirkung des Erdmagnetismus auf einen 700fachen
Drahtring, übersponnen und zusammen über 13000 Fuss lang, bestimmt wird.
Dieser Ring oder dieses Rad wird um eine Axe gedrehet, die einen horizontalen
Diameter des Rades bildet. Diese Drehungsaxe macht genau einen rechten
Winkel mit dem magnetischen Meridian, und die beiden Enden des Drahts
sind bis zum Multiplicator des grossen Magnetometers der Sternwarte fortgeführt,
welcher Multiplicator \textls[120]{jetzt} aus 610 Umwindungen übersponnenen
Drahts besteht. Die Drehung geschieht tactmässig nach der Uhr, alle 2 Secunden
Eine Umdrehung, und nach jeder halben Umdrehung wechselt vermöge eines
eigenthümlichen Mechanismus die Verbindung der Drahtendungen des Rades mit
ihren Fortsetzungen. Die Einrichtung ist nach Vorschrift der Theorie so, dass
dieser Wechsel genau Statt findet, wenn das Rad dem magnetischen Aequator
parallel ist, oder einfacher gesagt, normal gegen die Richtung der Erdmagnetischen
Kraft. So wirkt der durch die Induction erzeugte Strom immer in
Einerlei Sinn auf das Magnetometer und bewirkt, obgleich die ganze Drahtlänge
so gegen 20000 Fuss lang ist, doch noch Ausweichung von mehreren
hundert Scalentheilen an der 25pfündigen Nadel. Bei einigen Versuchen
wird auch noch der Draht des Inductors (\textsc{Schumachers} J. B. 1836, S. 41), \HistoricalHead{111}{R}{GAUSS AN GERLING UND OLBERS.}\SourceLeaf{116}der aber jetzt nicht mehr 3537, sondern 7000 Umwindungen hat, mit in die
Kette aufgenommen, wo also der Strom gegen 27000 pariser Fuss sehr dünnen
Drahts zu durchlaufen hat und dann noch immer 325 Scalentheile Ausschlag
gibt. Diese Versuche machen einen Theil von denjenigen aus, die zum
Zweck haben, alles was sich auf die Wechselwirkung zwischen Magnetismus
und galvanischen Strömen bezieht, auf absolute Maasse zu bringen. Genäherte
Zahlenbestimmungen geben schon meine früheren Versuche. Die gegenwärtigen
werden aber die Genauigkeit noch sehr vergrössern.\quad .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .

\par\medskip\Needspace{10\baselineskip}
\begin{center}[25.]\end{center}\nopagebreak[4]
\begin{center}\textsc{Gauss} an \textsc{Gerling}.\quad Göttingen, 19. December 1836.\end{center}\nopagebreak[4]
\noindent .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\par
\indent Mein Sohn ist jetzt wieder in Stade; er hat sich 3 Wochen in Paris
aufgehalten und hat von den dortigen Gelehrten viel Gefälligkeit erfahren,
besonders von \textsc{Poisson} und \textsc{Libri}. Auch mit \textsc{Arago} ist er bekannt geworden,
welcher ihm erklärt hat, er ziehe doch die \textsc{Gambey}schen Apparate den
meinigen vor, weil letztere \textls[120]{zu viel} Anomalien zeigten. \textsc{Airy-Christis} Bedenklichkeiten
bestanden hingegen, wie Sie sich erinnern, darin, dass sie
meinten, meine Apparate zeigten \textls[120]{zu wenig} Anomalien.\quad .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .
\par\endgroup
%% ---- begin parts/magnetic_letters26_27_116b_118a.tex (inlined; the line after its last line continues the line that input it)
\begingroup\par\Needspace{4\baselineskip}\SourceLeaf{116b}\HistoricalHead{111}{R}{GAUSS AN GERLING UND OLBERS.}
%% ---- begin parts/letters23_26_currency_symbols.tex (inlined; the line after its last line continues the line that input it)
\GaussNewcommand{\HistoricalCurrencyTwentyThreeA}{%
}}

\par\Needspace{7\baselineskip}\begin{center}[26.]\end{center}\nopagebreak[4]
\begin{center}\textsc{Gauss} an \textsc{Olbers}.\quad Göttingen, 2. September 1837.\end{center}\nopagebreak[4]
\begin{center}\begin{minipage}{.88\linewidth}\centering\hrule\vspace{3pt}
\small [\textsc{Wilhelm Olbers}, Sein Leben und seine Werke II, 2, S. 649.]
\par\vspace{3pt}\hrule\end{minipage}\end{center}\nopagebreak[4]
\noindent .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\par
\indent In der Sitzung der Societät im Jubiläum (19. September) werde ich eine
Vorlesung halten über ein neues Mittel für die Magnetischen Beobachtungen.
Es bezieht sich auf einen neuen Apparat, der für die (horizontale) Intensität \HistoricalHead{112}{L}{PHYSIK. BRIEFWECHSEL.}\SourceLeaf{117}ganz dasselbe leistet, was das Magnetometer für die Declination, wodurch
also die Aufgabe (Resultate, S. 12), soweit von dem horizontalen Theile der
Erdmagnetischen Kraft die Rede ist, erledigt wird. Von einer rohen Probe
der Grundidee finden Sie eine Andeutung in \textsc{Schumachers} Jahrbuch 1836,
S. 19, woraus freilich nicht zu erkennen ist, \textls[120]{in was} das Mittel besteht,
sondern nur ein secundärer Theil von dem, was \textls[120]{damit} geschieht. In diesem
Sommer habe ich aber den Apparat ordentlich ausführen lassen, und es sind
sogar die beiden letzten Termine (der Haupttermin vom 29. Juli und der
Extratermin vom 31. August) vollständig damit beobachtet, während ebenso
vollständig in beiden auch im M[agnetischen] O[bservatorium] der Verlauf
der Declination beobachtet ist.

Der horizontale Theil des Erdmagnetismus kann also jetzt so scharf beobachtet
werden, wie die Sterne am Himmel. Aber mit dem verticalen
Theile wird eine ähnliche Genauigkeit \textls[120]{niemals} erreicht werden können;
wer die Stelle der \textit{Intensitas vis etc.} p. 15 »Ex hoc rem — requiratur« gehörig
studirt und beherzigt hat, wird diess leicht von selbst einsehen. Wenn
man aber auch nicht die gleiche Genauigkeit wie bei dem horizontalen Theil
erreichen kann, so bin ich doch überzeugt, dass man viel mehr erreichen
kann, als bis jetzt erreicht ist. Das ist aber etwas, worauf ich mich nicht
einlassen kann. Bei den Instrumental-Hülfsmitteln für die beiden Elemente
des horizontalen Theils konnten geistige Mittel ausreichen, d. i. durch eine
\textls[120]{gehörige Einrichtung} konnte man Apparate zur Erreichung der höchsten
Genauigkeit darstellen, die eigentlich keine übermässig feine mechanische Arbeit
erfordern, und mit geringen Kosten angefertigt werden können. (Der
neue Apparat kommt nicht auf 50 \HistoricalCurrencyTwentySix, natürlich alles schon vorhandene, was
dabei gebraucht wird, ungerechnet, namentlich Uhr, Theodolith und Magnetstab.)
Dagegen sind bei allem, wobei der verticale Theil der magnetischen
Kraft auf irgend eine Art mit ins Spiel kommt, sei es als Inclination oder
anders, sehr fein, sehr vollkommen ausgearbeitete, also auch am Ende kost\HistoricalHead{113}{R}{GAUSS AN OLBERS UND ENCKE.}\SourceLeaf{118}bare Instrumente unentbehrlich, unerlässlich und können durch Nichts anderes
ersetzt werden. Ein Inclinationsapparat von der gewöhnlichen Einrichtung,
der nur so weit befriedigen soll, als wir jetzt wirklich sind, also wobei man
noch weit, sehr weit zurück ist gegen das, was man wünschen muss, kostet
schon mehr, als ich in einem oder zwei Jahren für Sternwarte und Magnetische
Anlagen \textls[120]{zusammen} zu verausgaben habe.\quad .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .

\par\medskip\Needspace{10\baselineskip}
\begin{center}[27.]\end{center}\nopagebreak[4]
\begin{center}\textsc{Gauss} an \textsc{Olbers}.\quad Göttingen, 20. November 1838.\end{center}\nopagebreak[4]
\begin{center}\begin{minipage}{.88\linewidth}\centering\hrule\vspace{3pt}
\small [\textsc{Wilhelm Olbers}, Sein Leben und seine Werke II, 2, S. 697.]
\par\vspace{3pt}\hrule\end{minipage}\end{center}\nopagebreak[4]
\noindent .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\par
\indent Ich gehe jetzt damit um, den Apparat, dessen in den »Resultaten für
1837« p. 7—8 erwähnt ist, auf eine eigenthümliche Art ausführen zu lassen.
Die Abänderung, welche \textsc{Weber} unter dem Namen Inductions-Inclinatorium
gemacht hat, ist zwar \textls[120]{im höchsten Grade sinnreich}; ich glaube aber
nicht, dass man auf diese Art jemals sehr \textls[120]{scharfe} Resultate erhalten kann.
Ich komme auf meine alte Art zurück (wobei ein von dem Drehungsapparat
ganz getrenntes Magnetometer gebraucht wird), lasse aber an jenem zwei getheilte
Kreise und Vorkehrungen zum scharfen Nivelliren anbringen. Ich
bin geneigt zu glauben, dass man damit ziemlich scharfe Inclinationen, wenigstens
so scharfe, wie mit den gewöhnlichen Inclinatorien, erhalten kann, ja,
wenn man noch anderes damit verbinden will, auch absolute Declination.
Doch werde ich erst den Erfolg abwarten, ehe ich mich weiter darüber äussere.
\par\noindent .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .
\par\endgroup
%% ---- begin parts/magnetic_letter28_118b_119a.tex (inlined; the line after its last line continues the line that input it)
\begingroup\par\Needspace{10\baselineskip}\SourceLeaf{118b}\HistoricalHead{113}{R}{GAUSS AN OLBERS UND ENCKE.}\HistoricalFoot{XI1.}{15}
\begin{center}[28.]\end{center}\nopagebreak[4]
\begin{center}\textsc{Gauss} an \textsc{Encke}.\quad Göttingen, 8. September 1839.\end{center}\nopagebreak[4]
\noindent .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\par
\indent Das gütige Interesse, welches Sie an meiner allgemeinen Theorie des
Erdmagnetismus bezeigen, ist mir sehr erfreulich gewesen. Wenn diese Ar\HistoricalHead{114}{L}{PHYSIK. BRIEFWECHSEL.}\HistoricalFoot{}{}\SourceLeaf{119}beit ein Verdienst hat, so besteht es meiner Meinung nach darin, dass man
früher nicht wusste, wie man überhaupt die Sache anzufassen habe, und dass
jetzt der Weg dazu offen ist. Ich habe insofern eine numerische Anwendung
ungern gemacht, als ich die Ueberzeugung hatte und habe, dass die groben
Data jetzt eine so grosse mechanische Arbeit, wie ich habe aufwenden müssen,
kaum verdienen, und dass bei guten Datis eine \textls[120]{nicht längere} Arbeit ganz
anders befriedigende Resultate hätte liefern können und müssen. Indessen
war ich eben so sehr überzeugt, dass eine \textls[120]{blosse} Auseinandersetzung der
Theorie gar keinen Eingang gefunden haben würde.

In Beziehung auf Ein Moment scheinen Sie übrigens sich nicht ganz in
den eigentlichen Standpunkt gesetzt zu haben, nämlich dass Sie pag. 47 einen
\textls[120]{Anstoss} gefunden haben. Sie scheinen dieses nur wie einen kleinen Nebenpunkt
zu betrachten, wo Ihnen nicht gleich gelungen sei die Lücke zu suppliren.
Es ist aber gar nicht meine Meinung gewesen, dass die Sache aus
\textls[120]{diesem} Gesichtspunkt betrachtet werden soll. Vielmehr ist diess nur Ein
Hauptsatz aus einer grösseren theoretischen Untersuchung, auf die ich selbst
nach meinem eigenen Maassstabe, einen viel grösseren Werth lege, als auf
die ganze Abhandlung, die jetzt gedruckt ist, insofern in \textls[120]{jener} Arbeit 10mahl
mehr \textls[120]{geistige von einander unabhängige} Schritte zu machen sind, als
in dieser, wo eigentlich nach der einmahl gefassten Grund-Idee alles sich von
selbst macht.\quad .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .
\par\endgroup
%% ---- begin parts/magnetic_letter29_119b_120.tex (inlined; the line after its last line continues the line that input it)
\begingroup\par\Needspace{10\baselineskip}\SourceLeaf{119b}\HistoricalHead{114}{L}{PHYSIK. BRIEFWECHSEL.}
\begin{center}[29.]\end{center}\nopagebreak[4]
\begin{center}\textsc{Gauss} an \textsc{Herger}.\end{center}\nopagebreak[4]
\noindent\hspace*{.18\linewidth}Wohlgeborener\par
\noindent\hspace*{.25\linewidth}Hochzuehrender Herr.\par\medskip
\indent Für das gütige Geschenk, welches Sie mir mit der ersten Lieferung Ihres
schätzbaren auch in seinem Aeusseren so elegant ausgestatteten Werkes ge\HistoricalHead{115}{R}{GAUSS AN HERGER.}\SourceLeaf{120}macht haben, verfehle ich nicht, Ihnen meinen schuldigen verbindlichsten
Dank abzustatten. Der von Ihnen dabei bewiesene ausdauernde Fleiss, sowie
die Accuratesse und Nettigkeit der Ausführung gereichen Ihnen zur Ehre und
verdienen alle Anerkennung. Ihre Curven sind in der That nichts anderes
als die rechtwinklichten Trajectorien (denn so wird ohne Zweifel das unleserlich
geschriebene Wort in Herrn von \textsc{Humboldts} Briefe gelesen werden müssen)
zu denjenigen Curven, welche nach meiner Theorie gleiche Potentiale vorstellen.
Aber die Gestaltung des einen wie des andern Curvensystems in
\textls[120]{der Nähe} von künstlichen Magneten lässt sich theoretisch oder a priori nicht
bestimmen, ohne die Vertheilung des Magnetismus im Innern von diesen vorher
zu kennen, und so bieten, wie Hr. Pr[ofessor] \textsc{Ermann} richtig bemerkt, Ihre
Curven ein sehr schätzbares Material dar, wonach jede vorgebrachte oder vorzubringende
Hypothese über solche Vertheilung wird geprüft werden können.
Dürfte ich mir erlauben, noch einen Wunsch auszusprechen, so wäre es der,
dass in der Einleitung über die Versuche selbst, auf welche die gezeichneten
Curven sich gründen, ein vollständigeres Detail mitgetheilt würde, ein Wunsch,
den Sie vielleicht schon selbst im Fortgange der Einleitung zu erfüllen sich
vorgesetzt haben, da dies in der That das am meisten geeignete Mittel ist,
das Zutrauen zu Ihren Resultaten zu befestigen und zu erhöhen.

Genehmigen Sie die Bezeugung der besonderen Hochachtung womit ich
beharre Ewr. Wohlgeboren
\begin{flushright}ergebenster Diener\hspace*{.12\linewidth}\\[6pt]
C. F. \textsc{Gauss}.\hspace*{.16\linewidth}\end{flushright}
\indent Göttingen, 11. Februar 1845.
\par\endgroup

%% ---- begin parts/magnetic_letter30_121.tex (inlined; the line after its last line continues the line that input it)
\par\begingroup\par\Needspace{10\baselineskip}\SourceLeaf{121}\HistoricalHead{116}{L}{PHYSIK. BRIEFWECHSEL.}
\begin{center}[30.]\end{center}\nopagebreak[4]
\begin{center}\textsc{Gauss} an \textsc{Bessel}.\quad Göttingen, 31. December 1831.\end{center}\nopagebreak[4]
\begin{center}\begin{minipage}{.88\linewidth}\centering\hrule\vspace{3pt}
\small [Briefwechsel zwischen \textsc{Gauss} und \textsc{Bessel}, Berlin 1880, S. 504.]
\par\vspace{3pt}\hrule\end{minipage}\end{center}\nopagebreak[4]
\noindent .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\par
\indent Bei der Lectüre von \textsc{Poissons} älterer Abhandlung über die Electricität
(1812) bin ich neulich auf einen meines Wissens neuen und wie mir scheint
artigen Satz gekommen. Er geht [a. a. O. S. 3] davon aus, dass die freie Electricität
sich unter der Oberfläche eines Isolirten Leiters sammelt, und meint, es
sei nicht zureichend, dass die Resultante aller Abstossungen in jedem Punkte
der inneren Oberfläche jener Electricitätsschicht auf diese senkrecht sei, sondern
die physische Aufgabe fordere ausserdem noch die Bedingung, dass die Resultante
in jedem Punkte des innern eingeschlossenen Raums \(=0\) werde, weil sich
sonst neue Electricität zersetzen würde. Man mag diese Behauptung an sich
zugeben, allein ich \textls[120]{beweise}, dass, unter Voraussetzung der Repulsion im
verkehrten doppelten Verhältniss des Abstandes, die zweite Bedingung schon
von selbst in der ersten enthalten ist. Dann wird es offenbar ein Fehler, da
von neuem an die physische Natur zu appelliren, wo die Mathematik den
Gegenstand schon von selbst darreicht. Mein Satz gilt eben so gut von anziehenden
Kräften und heisst dann: Wenn ein wie immer gestalteter homogener
oder nicht homogener Körper aus Theilen besteht, die eine Anziehungskraft
im verkehrten doppelten Verhältniss des Abstandes ausüben, und dieser
Körper einen hohlen Raum umschliesst, an dessen Begrenzung in keinem
Punkte eine schiefe Resultante Statt hat, so ist die Resultante an jedem Punkte
dieser Begrenzung sowohl als in jedem Punkte des hohlen Raums \(=0\). —
Sobald man den Satz einmahl aufgefasst hat, ist die Beweisführung eben nicht
schwer zu finden.\quad .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .
\par\bigskip\nopagebreak[4]\begin{center}\rule{.24\linewidth}{.4pt}\end{center}
\par\endgroup

%% ---- begin parts/dioptrik_I_122_124.tex (inlined; the line after its last line continues the line that input it)
\par\begingroup
\NoSourceHead\par\Needspace{13\baselineskip}\pdfbookmark[0]{[DIOPTRIK.]}{orig-div-122-0}\hypertarget{orig-div-122-0}{}\zlabel{orig-div-122-0}\SourceLeaf{122}
\makeatletter\tagsleft@true\let\veqno\@@leqno\makeatother
\begin{center}
{\Large [DIOPTRIK.]}\par\bigskip
{\large\textls[150]{NACHLASS.}}\par\bigskip
[I.]\par\medskip
NEUER ALGORITHMUS.\par\medskip
\rule{\linewidth}{.4pt}\par
{\small [Aus Handbuch 21, Bg, Aufsätze, Notizen und Rechnungen zur Mathematik und Astronomie gehörig; Angefangen September 1813, S. 27, 28.]}\par
\rule{\linewidth}{.4pt}
\end{center}\nopagebreak[4]
\noindent\hspace*{\parindent}Die Grössen $A, B, C, D$ etc. entstehen aus $a, b, c, d$ etc. so, dass
\[
A=a,\quad B=bA-1,\quad C=cB-A,\quad D=dC-B\quad\text{etc.}
\]
\noindent Wir bezeichnen dann
\[
A\text{ mit }(a,a),\quad B\text{ mit }(a,b),\quad
C\text{ mit }(a,c),\quad D\text{ mit }(a,d)\quad\text{etc.},
\]
\noindent wo also bei $a, b, c, d$ etc. die Ordnung als bestimmt betrachtet wird.

Dieser Algorithmus bietet die interessante Eigenschaft, dass man\ \textls[120]{vier} oder mehr aufeinander folgende Elemente immer durch \textls[120]{drei} ersetzen kann.

Man hat dann folgende schöne Lehrsätze (Ordn[un]g $a,b,c,\, .\, .\, .\ g,h,i,\, .\, .\, .\ p,q,r,\, .\, .\, .\ z$)
\begin{equation}
(a,p)\mathbin{.}(i,z)-(i,p)\mathbin{.}(a,z)=(a,g)\mathbin{.}(r,z),,
\tag*{I.}
\end{equation}
\begin{equation}
\begin{aligned}
\partial(a,z)={}&(b,z)\partial a+(a,a)(c,z)\partial b\mathbin{+}{}\\
& (a,b)(d,z)\partial c+(a,c)(e,z)\partial d+\text{etc.}
\end{aligned}
\tag*{II.}
\end{equation}

\par\Needspace{4\baselineskip}\SourceLeaf{123}\HistoricalHead{118}{L}{PHYSIK.\quad NACHLASS.}
Diese Formeln werden noch eleganter, wenn man die Bezeichnung\ modificirt und
\[
\begin{gathered}
(a,a)=0,\quad (a,b)=1,\quad (a,c)=b,\\
(a,d)=c(a,c)-(a,b),\quad (a,e)=d(a,d)-(a,c)\quad\text{etc.}
\end{gathered}
\]
\noindent setzt. Alsdann hat man nemlich:
\begin{equation}
(a,p)\mathbin{.}(i,z)-(i,p)\mathbin{.}(a,z)=(a,i)\mathbin{.}(p,z),
\tag*{I[a].}
\end{equation}
\begin{equation}
\begin{aligned}
\partial(a,z)={}&(a,b)(b,z)\partial b+(a,c)(c,z)\partial c\mathbin{+}{}\\
& (a,d)(d,z)\partial d+\text{etc.}
\end{aligned}
\tag*{II[a].}
\end{equation}

Auf Einer Axe seyn $\mu+1$ Gläser geordnet, deren Brennweiten $\frac{1}{f},\frac{1}{f'},\frac{1}{f''},\frac{1}{f'''}$ etc. $\frac{1}{f^\mu}$, die Distanzen von einander $h,h',h'',\, .\, .\, .\ h^{\mu-1}$ sind. Man mache, indem obigen Elementen $a,b,c$ etc. jetzt die Grössen $f,h,f',h',f'',h''$ etc. entsprechen:
\[
\begin{array}{cc}
[\mathrm{III.}]\left\{\begin{aligned}
\alpha&=1,\\ \alpha'&=(f,h),\\ \alpha''&=(f,h'),\\ \alpha'''&=(f,h''),
\end{aligned}\right.
&[\mathrm{IV.}]\left\{\begin{aligned}
\beta&=f,\\ \beta'&=(f,f'),\\ \beta''&=(f,f''),\\ \beta'''&=(f,f'''),
\end{aligned}\right.\\[1em]
{}[\mathrm{V.}]\left\{\begin{aligned}
\gamma&=0,\\ \gamma'&=h,\\ \gamma''&=(h,h'),\\ \gamma'''&=(h,h''),
\end{aligned}\right.
&[\mathrm{VI.}]\left\{\begin{aligned}
\delta&=1,\\ \delta'&=(h,f'),\\ \delta''&=(h,f''),\\ \delta'''&=(h,f''')
\end{aligned}\right.
\end{array}
\]
\begin{center}etc.\end{center}
\par\Needspace{17\baselineskip}\noindent\hspace*{\parindent}Die Bedeutung dieser Grössen versinnlicht folgende Figur:
%% ---- begin parts/dioptrik_I_figures.tex (inlined; the line after its last line continues the line that input it)
\begin{center}
\GaussFigure{o-025}{%
}
\end{center}

\par\Needspace{4\baselineskip}\SourceLeaf{124}\HistoricalHead{119}{R}{NEUER ALGORITHMUS.}
Hier wird nun:
\par\smallskip\noindent
\begin{tabular}{@{}p{.29\linewidth}@{\hspace{1em}}p{\dimexpr.71\linewidth-1em\relax}@{}}
\multicolumn{2}{@{}p{\linewidth}@{}}{$\delta^\mu$ die Vergrösserung; bei geradem $\mu$ ist $\delta^\mu$ positiv bei aufrechtem Bilde, negativ bei verkehrtem,}\\[.5em]
$\frac{g}{\beta},\ \frac{g}{\beta'},\ \frac{g}{\beta''}$ etc.&Grösse der einzelnen Bilder, wenn $g$ das Gesichtsfeld,\\[.5em]
$g\gamma',\ g\gamma'',\ g\gamma'''$ etc.&Oeffnungen der Gläser wegen des Gesichtsfeldes,\\[.5em]
$\frac{\omega}{\delta},\ \frac{\omega}{\delta'},\ \frac{\omega}{\delta''}$ etc.&Durchmesser der Stralenkegel,\\[.5em]
$\omega\alpha',\ \omega\alpha'',\ \omega\alpha'''$ etc.&Oeffnungen der Gläser wegen der Helligkeit.
\end{tabular}
\par\medskip
Für weitsichtige Augen muss $\beta^\mu=0$ werden; für kurzsichtige, deren Augenweite $=k$, muss $\beta^\mu\delta^\mu k=-1$ seyn.

Die Breite des farbigen Saumes um das Gesichtsfeld wird
\begin{equation}
\tfrac{1}{2}\delta^\mu g(\alpha^\mu\partial\delta^\mu-\beta^\mu\partial\gamma^\mu)
\tag*{[VII]}
\end{equation}
\noindent und zwar ist der Saum, wenn diese Grösse positiv wird, blau; roth, wenn sie negativ ist
\begin{equation}
\begin{aligned}
={}&\frac{1}{2}\delta^\mu g\frac{\partial n}{n-1}\{\alpha'\gamma'f'+\alpha''\gamma''f''\mathbin{+}{}\\
&\alpha'''\gamma'''f'''+\alpha^{\mathrm{IV}}\gamma^{\mathrm{IV}}f^{\mathrm{IV}}+\text{etc.}+\alpha^\mu\gamma^\mu f^\mu\},
\end{aligned}
\tag*{[VIIa]}
\end{equation}
\begin{equation}
\begin{aligned}
={}&\frac{1}{2}\delta^\mu g\frac{\partial n}{n-1}\{\alpha'(\delta+\delta')+\alpha''(\delta'+\delta'')\mathbin{+}{}\\
&\alpha'''(\delta''+\delta''')+\text{etc.}+\alpha^\mu(\delta^{\mu-1}+\delta^\mu)\},
\end{aligned}
\tag*{[VIIb]}
\end{equation}
\begin{equation}
\begin{aligned}
={}&\frac{1}{2}\delta^\mu g\frac{\partial n}{n-1}\{\gamma'(\beta+\beta')+\gamma''(\beta'+\beta'')\mathbin{+}{}\\
&\gamma'''(\beta''+\beta''')+\text{etc.}+\gamma^\mu(\beta^{\mu-1}+\beta^\mu)\}.\!
\end{aligned}
\tag*{[VIIc]}
\end{equation}
\nopagebreak[4]\begin{center}\rule{.25\linewidth}{.4pt}\end{center}
\par\endgroup

%% ---- begin parts/dioptrik_IIA_125_127a.tex (inlined; the line after its last line continues the line that input it)
\par\begingroup
\NoSourceHead\par\Needspace{13\baselineskip}\SourceLeaf{125}
\begin{center}
[II.]\par\medskip
{\large [ANALYSE VON FERNROHREN.]}\par\medskip
\rule{.55\linewidth}{.4pt}\par
{\small [Aus Handbuch 20, Bf, S. 306, 308, 309.]}\par
\rule{.55\linewidth}{.4pt}\par\bigskip
[A.]\par\medskip
\textbf{Dimensionen des Baumannschen Kometensuchers.}
\end{center}\nopagebreak[4]
\begin{center}\small
\setlength{\tabcolsep}{5pt}\GaussNewcommand{\arraystretch}{1.45}
\begin{tabular}{l|r|c|c|c}
\hline\hline
{}[Linsen]&Brennweite&Durchmesser&Dicke&Distanzen\\
\hline\hline
Objectiv&$862$&$52$&$15$&$772{,}7$\\
{}[Okular] 1&$5576=181{,}8$&$60{,}8$&$6{,}5$&\raisebox{-.5\normalbaselineskip}[0pt][0pt]{$94{,}2$}\\
\hfill 2&$2984=97{,}3$&$45{,}4$&$5{,}4$&\raisebox{-.5\normalbaselineskip}[0pt][0pt]{$14{,}2$}\\
\hfill 3&$2065=67{,}3$&$38$&$5{,}0$&
\end{tabular}
\end{center}
\noindent\rule{\linewidth}{.4pt}
\[
\begin{aligned}
&\ 1:862\\
{}&\ 1:181{,}8\\
{}&\ 1:\phantom{1}97{,}3\\
{}&\ 1:\phantom{1}67{,}3
\end{aligned}
\]
\noindent\rule{\linewidth}{.4pt}
\[
\begin{aligned}
\alpha&=+1\\
{}\alpha'&=-0{,}103596\\
{}\alpha''&=-0{,}059363\\
{}\alpha'''&=+0{,}075266
\end{aligned}
\]

\par\Needspace{7\baselineskip}\SourceLeaf{126}\HistoricalHead{121}{R}{ANALYSE VON FERNROHREN.}\HistoricalFoot{XI$_1$.}{16}
\[
\begin{aligned}
\beta&=+0{,}00116009\\
{}\beta'&=-0{,}00172993\\
{}\beta''&=+0{,}00111983\\
{}\beta'''&=-0{,}00000146
\end{aligned}
\]
\noindent\rule{\linewidth}{.4pt}
\[
\begin{aligned}
\gamma&=0\\
\gamma'&=+772{,}7\\
\gamma''&=-466{,}52\\
\gamma'''&=+352{,}28
\end{aligned}
\]
\noindent\rule{\linewidth}{.4pt}
\[
\begin{aligned}
\delta&=+1\\
\delta'&=+3{,}2503\\
\delta''&=-8{,}0450\\
\delta'''&=+13{,}27952
\end{aligned}
\]
\noindent\rule{\linewidth}{.4pt}\par\medskip
Für ein kurzsichtiges Auge, dessen Weite $k=147\ \mathrm{mm}$\par
\noindent{\small\itshape [Redaktionelle Rechnung ausgelassen.]}\par
\[
x=29{,}6\ \mathrm{mm};
\]
\noindent{\small\itshape [Redaktioneller Zusatz ausgelassen.]}\par
\begin{center}Farbiger Rand\end{center}
\[
\begin{array}{r@{\;}r@{\;}r@{\;}r}
&+4{,}2503-0{,}103596&=&-0{,}440\\
{}&-4{,}7947-0{,}059363&=&+0{,}285\\
{}&+5{,}0859+0{,}075266&=&+0{,}382\\\cline{4-4}
&&&+0{,}227
\end{array}
\]

\par\Needspace{5\baselineskip}\SourceLeaf{127}\HistoricalHead{122}{L}{PHYSIK.\quad NACHLASS.}
\[
\begin{aligned}
0{,}227\mathbin{.}7500''&=1702''{,}5\\
&\ldots\quad 35''{,}7.
\end{aligned}
\]
\nopagebreak[4]\begin{center}\rule{.2\linewidth}{.4pt}\end{center}
\par\endgroup
%% ---- begin parts/dioptrik_IIB_127b_128.tex (inlined; the line after its last line continues the line that input it)
\begingroup
\par\Needspace{10\baselineskip}\SourceLeaf{127b}\HistoricalHead{122}{L}{PHYSIK.\quad NACHLASS.}
\begin{center}[B.]\end{center}\nopagebreak[4]
\noindent{\small [S. 308]}
\begin{center}\textbf{Analyse meines Fraunhoferschen Zugfernrohres.}\end{center}
\begin{center}\small
\setlength{\tabcolsep}{3.5pt}\GaussNewcommand{\arraystretch}{1.5}
\begin{tabular}{l|c|c|c|c}
\hline\hline
&Brennweite&Oeffnung&Distanz von 4&\shortstack{[Distanzen der Gläser\\von einander]}\\
\hline\hline
Objectiv&$444\ \mathrm{mm}$&$35$&$629{,}09-x$&\raisebox{-.55\normalbaselineskip}[0pt][0pt]{$452{,}28-x$}\\
1 Ocular&$30{,}7$&$17$&$176{,}8$&\raisebox{-.55\normalbaselineskip}[0pt][0pt]{$46{,}2$}\\
2&$38{,}9$&$15$&$130{,}0$&\raisebox{-.55\normalbaselineskip}[0pt][0pt]{$78{,}0$}\\
3&$44{,}0$&$21$&$52{,}6$&\raisebox{-.55\normalbaselineskip}[0pt][0pt]{$52{,}6$}\\
4&$31{,}1$&$14$&$0$&
\end{tabular}
\end{center}
\noindent\rule{\linewidth}{.4pt}
\[
\begin{aligned}
\alpha&=+1{,}0000\\
\alpha'&=+0{,}01864-0{,}002252x\\
\alpha''&=-0{,}09462-0{,}001137x\\
\alpha'''&=+0{,}03330+0{,}004580x\\
\alpha^{\mathrm{IV}}&=+0{,}04797-0{,}001427x
\end{aligned}\qquad
\begin{aligned}
\beta&=+0{,}002252\\
\beta'&=-0{,}001644-0{,}00007335x\\
\beta''&=-0{,}000786+0{,}00004414x\\
\beta'''&=+0{,}001543+0{,}00005995x\\
\beta^{\mathrm{IV}}&=+0{,}000000-0{,}0001584x
\end{aligned}
\]
\noindent\rule{\linewidth}{.4pt}
\[
\begin{aligned}
\gamma&=0\\
\gamma'&=+452{,}28-1{,}0000x\\
\gamma''&=+182{,}14-0{,}5048x\\
\gamma'''&=-888{,}04+2{,}0335x\\
\gamma^{\mathrm{IV}}&=+302{,}44-0{,}6336x
\end{aligned}\qquad
\begin{aligned}
\delta&=+1\\
\delta'&=+13{,}732-0{,}03257x\\
\delta''&=-9{,}050+0{,}01960x\\
\delta'''&=-11{,}133+0{,}02662x\\
\delta^{\mathrm{IV}}&=+20{,}861-0{,}04699x
\end{aligned}
\]

\par\Needspace{4\baselineskip}\SourceLeaf{128}\HistoricalHead{123}{R}{ANALYSE VON FERNROHREN.}
Gesichtsweite eines myopischen Auges $=k$.\par
\noindent\hspace*{\parindent}Muss seyn
\[
\beta^{\mathrm{IV}}\delta^{\mathrm{IV}}k+1=0.
\]
\noindent\hspace*{\parindent}Für $k=147\ \mathrm{mm}$,
\[
x=2{,}05.
\]
\begin{center}Vergrösserung durch einen Versuch:\end{center}
\[
\frac{3^{0}\,40'\,25''}{10'\,35''}=20{,}83.
\]
\begin{center}Aperturen der Oculare\end{center}
\begin{center}
\GaussNewcommand{\arraystretch}{1.35}\setlength{\tabcolsep}{1em}
\begin{tabular}{c|c}
wegen Gesichtsfeld&[wegen] Helligkeit\\
$10{,}7$&$0{,}7$\\
$4{,}3$&$3{,}4$\\
$21{,}0$&$1{,}2$\\
$7{,}2$&$1{,}7.$
\end{tabular}
\end{center}
\noindent\begin{minipage}[t]{.47\linewidth}
\begin{center}Farbiger Rand\end{center}
\[
\begin{array}{l}
+0{,}2746\\
-0{,}4430\\
-0{,}6721\\
+0{,}4675\\\hline
{}\ldots
\end{array}
\]
\end{minipage}\hfill\begin{minipage}[t]{.51\linewidth}
\begin{center}Gesichtsfeld $=1^{0}\,21'\,25''$\end{center}
\end{minipage}
\[
-0{,}3748\times40'\,45''=-917''
\]
\[
917''\times\frac{0{,}0108}{0{,}515}=19''
\]
\noindent{\small\itshape [Redaktionelle Rechnung ausgelassen.]}\par
\nopagebreak[4]\begin{center}\rule{.2\linewidth}{.4pt}\end{center}
\par\endgroup

%% ---- begin parts/dioptrik_IIC_129_130.tex (inlined; the line after its last line continues the line that input it)
\par\begingroup
\par\Needspace{10\baselineskip}\SourceLeaf{129}\HistoricalHead{124}{L}{PHYSIK.\quad NACHLASS.}
\begin{center}[C.]\end{center}\nopagebreak[4]
\noindent{\small [S. 309]}
\begin{center}
\textbf{Analyse meines kleinen Ramsdenschen Fernrohrs.}\par\medskip
(Einheit sind Zehntel des Fuss.)
\end{center}
\begin{center}
\GaussNewcommand{\arraystretch}{1.4}\setlength{\tabcolsep}{9pt}
\begin{tabular}{r|c|c|c}
\hline\hline
&[Brennw.]&[Distanzen]&Oeffn[ung]\\
\hline\hline
Obj.&$7{,}866$&\raisebox{-.5\normalbaselineskip}[0pt][0pt]{$8{,}097$}&$0{,}96$\\
{}[Ocul. 1]&$0{,}702$&\raisebox{-.5\normalbaselineskip}[0pt][0pt]{$0{,}857$}&$0{,}35$\\
{}[2]&$0{,}837$&\raisebox{-.5\normalbaselineskip}[0pt][0pt]{$1{,}407$}&$0{,}31$\\
{}[3]&$0{,}842$&\raisebox{-.5\normalbaselineskip}[0pt][0pt]{$1{,}104$}&$0{,}41$\\
{}[4]&$0{,}585$&&$0{,}29$
\end{tabular}\par\medskip
Blendung $10\ \mathrm{mm}=0{,}306$ [Zehntelfuss]
\end{center}
\noindent\rule{\linewidth}{.4pt}
\[
\begin{aligned}
\alpha&=+1{,}0000\\
\alpha'&=+0{,}02937\\
\alpha''&=-0{,}10247\\
\alpha'''&=+0{,}05023\\
\alpha^{\mathrm{IV}}&=+0{,}05661
\end{aligned}\qquad\qquad
\begin{aligned}
\beta&=+0{,}12713\\
\beta'&=-0{,}08530\\
\beta''&=-0{,}03712\\
\beta'''&=+0{,}09678\\
\beta^{\mathrm{IV}}&=0
\end{aligned}
\]
\[
\begin{aligned}
\gamma&=0\\
\gamma'&=+8{,}097\\
\gamma''&=+0{,}931\\
\gamma'''&=-14{,}188\\
\gamma^{\mathrm{IV}}&=+5{,}725
\end{aligned}\qquad\qquad
\begin{aligned}
\delta&=+1\\
\delta'&=+10{,}534\\
\delta''&=-9{,}422\\
\delta'''&=-7{,}666\\
\delta^{\mathrm{IV}}&=+17{,}453.
\end{aligned}
\]
\begin{center}
[Aperturen der Ocularlinsen]\par\medskip
\setlength{\tabcolsep}{1em}\GaussNewcommand{\arraystretch}{1.3}
\begin{tabular}{lc|c}
&wegen Helligkeit&[wegen] Gesichtsfeld\\
I.&$0{,}0282$&$0{,}2491$\\
II.&$0{,}0984$&$0{,}0303$\\
III.&$0{,}0482$&$0{,}4366$\\
IV.&$0{,}0543$&$0{,}1762.$
\end{tabular}\par\medskip
$1^{0}\,45'\,50''$\par\medskip
\end{center}

\par\Needspace{10\baselineskip}\SourceLeaf{130}\HistoricalHead{125}{R}{ANALYSE VON FERNROHREN.}
\begin{center}[Farbiger Rand]\end{center}\nopagebreak[4]
\[
\begin{array}{r@{\;}r@{\;}r@{\;}r}
&+0{,}02937+11{,}534&=&+0{,}3385\\
{}&-0{,}10247+1{,}112&=&-0{,}1140\\
{}&+0{,}05023-17{,}088&=&-0{,}8583\\
{}&+0{,}05661+9{,}787&=&+0{,}5540\\\cline{3-4}
&&=&\ldots
\end{array}
\]
\[
-0{,}0798\mathbin{.}3175''=254''
\]
\[
254''\times\frac{0{,}0108}{0{,}515}=5''.
\]
\nopagebreak[4]\begin{center}\rule{.25\linewidth}{.4pt}\end{center}
\par\endgroup

%% ---- begin parts/dioptrik_III_131_133a.tex (inlined; the line after its last line continues the line that input it)
\par\begingroup
\par\Needspace{13\baselineskip}\SourceLeaf{131}\NoSourceHead
\begin{center}
[III.]\par\medskip
\Large DIOPTRIK.\par\medskip
\rule{.25\linewidth}{.4pt}\par\medskip
{\normalsize [Aus Scheda An, Cereri, Palladi, Iunoni sacrum, Febr. 1805, S. 70, 71.}\par\medskip
\rule{.25\linewidth}{.4pt}
\end{center}\nopagebreak[4]
\noindent\hspace*{\parindent}Drei Gläser, deren Brennweiten [in Fuss]
\[
2{,}090,\quad 0{,}353,\quad 0{,}152
\]
\noindent [sind,] sollen für ein kurzsichtiges Auge, dessen Gesichtsweite $=0{,}4$ ist, zu einem Fernrohre arrangirt werden in welchem der farbige Rand gehoben ist.
\begin{center}[I\textsuperscript{te} Hypothese.]\end{center}\nopagebreak[4]
\[
h=1{,}937,\qquad h'=0{,}2079
\]
\[
\begin{aligned}
\alpha&=1\\
\beta&=0{,}47847\\
\alpha'&=-0{,}07321\\
\beta'&=-0{,}68584\\
\alpha''&=-0{,}06938\\
\beta''&=+0{,}22939
\end{aligned}\qquad\qquad
\begin{aligned}
\gamma&=0\\
\delta&=1\\
\gamma'&=1{,}937\\
\delta'&=4{,}4867\\
\gamma''&=-1{,}0042\\
\delta''&=-11{,}0933.
\end{aligned}
\]
\[
\partial\delta'
=5{,}4867\mathbin{.}\ldots,
\]
\[
\partial\gamma''
=1{,}1407\mathbin{.}\ldots,
\]
\[
\partial\delta''
=-4{,}5887\mathbin{.}\ldots,
\]
\par\Needspace{6\baselineskip}\SourceLeaf{132}\HistoricalHead{127}{R}{DIOPTRIK.}
\[
\begin{array}{r@{\quad}l}
{}&+0{,}31836\mathbin{.}\ldots\\[5pt]
{}&\phantom{+}0{,}26166\mathbin{.}\ldots\\[5pt]\hline
{}&+0{,}0567\mathbin{.}\ldots.
\end{array}
\]
\begin{center}[II\textsuperscript{te} Hypothese.]\end{center}\nopagebreak[4]
\[
h=1{,}947,\qquad h'=0{,}2036
\]
\[
\begin{aligned}
\alpha&=1\\
\beta&=0{,}47847\\
\alpha'&=-0{,}06842\\
\beta'&=-0{,}67230\\
\alpha''&=-0{,}06846\\
\beta''&=+0{,}22190
\end{aligned}\qquad\qquad
\begin{aligned}
\gamma&=0\\
\delta&=1\\
\gamma'&=1{,}947\\
\delta'&=4{,}5156\\
\gamma''&=-1{,}0276\\
\delta''&=-11{,}2781.
\end{aligned}
\]
\[
\begin{aligned}
\partial\delta'&=5{,}5156\mathbin{.}\ldots,\\[4pt]
\partial\gamma''&=1{,}1230\mathbin{.}\ldots,\\[4pt]
\partial\delta''&=-4{,}8899\mathbin{.}\ldots,\\[4pt]
{}&\ +0{,}33476\mathbin{.}\ldots,\\[4pt]
{}&\ -0{,}24919\mathbin{.}\ldots,\\[4pt]
{}&\ +0{,}0856\mathbin{.}\ldots.
\end{aligned}
\]
\begin{center}III\textsuperscript{te} Hypothese.\end{center}\nopagebreak[4]
\[
1{,}917,\qquad 0{,}2165
\]
\noindent{\small\itshape [Redaktionelle Rechnung ausgelassen.]}\par
\par\Needspace{4\baselineskip}\SourceLeaf{133}\HistoricalHead{128}{L}{PHYSIK.\quad NACHLASS.}
\noindent\hspace*{\parindent}Ort des Auges $0{,}089$\par
\noindent\hspace*{\parindent}Blendung v[om] Objectiv $0{,}116$\par
\noindent\hspace*{\parindent}Gesichtsfeld $4^{0}\,18'$.
\nopagebreak[4]\begin{center}\rule{.25\linewidth}{.4pt}\end{center}
\par\endgroup

\par\noindent[\textit{Redaktioneller Beitrag von Clemens Schaefer und Hans Boegehold ausgelassen.}]\par
%% ---- begin parts/dioptrik_IV_136_137a.tex (inlined; the line after its last line continues the line that input it)
\par\begingroup
\par\Needspace{13\baselineskip}\SourceLeaf{136}\NoSourceHead
\GaussNewcommand{\IVpoint}{\mathpunct{\vcenter{\hbox{.}}}}
\par\Needspace{7\baselineskip}\begin{center}
[IV.]\par\bigskip
\textbf{AUFGABE [AUS DER DIOPTRIK].}\par\medskip
\rule{.40\linewidth}{.4pt}\par
[Aus Handbuch 19, Be, S. 90.]\par
\rule{.40\linewidth}{.4pt}
\end{center}\nopagebreak[4]
\noindent\hspace*{\parindent}Ein Lichtstral fällt auf eine Kugelfläche, deren Halbmesser $=r$, Brechungsverhältniss $n:1$ ist. Abscissen $x$ werden vom Centrum gezählt. Vor der Brechung sind die Gleichungen der Lichtbahn
\[
\begin{aligned}
y&=\alpha+\mu x\\
z&=\beta+\nu x,
\end{aligned}
\]
\noindent nach der Brechung hingegen
\[
\begin{aligned}
y&=\alpha'+\mu'x\\
z&=\beta'+\nu'x.
\end{aligned}
\]
\noindent Man soll $\alpha',\beta',\mu',\nu'$ aus $\alpha,\beta,\mu,\nu$ bestimmen.

Ist $\mu=0$, $\nu=0$, so trifft der gebrochene Stral die Axe in
\[
x=\frac{\surd(nnrr-\alpha\alpha-\beta\beta)+\surd(rr-\alpha\alpha-\beta\beta)}{nn-1}
\]
\noindent und man hat
\[
\begin{aligned}
\alpha'&=\alpha\mathbin{.}\frac{\surd(nnrr-\alpha\alpha-\beta\beta)+\surd(rr-\alpha\alpha-\beta\beta)}{\surd(nnrr-\alpha\alpha-\beta\beta)+nn\surd(rr-\alpha\alpha-\beta\beta)}\\[6pt]
\mu'&=-\frac{\alpha(nn-1)}{\surd(nnrr-\alpha\alpha-\beta\beta)+nn\surd(rr-\alpha\alpha-\beta\beta)}\IVpoint
\end{aligned}
\]

Ist $\beta=0$, $\nu=0$, so hat man,
\[
\begin{aligned}
\surd((1+\mu\mu)rr-\alpha\alpha)&=P\\
\surd((1+\mu\mu)nnrr-\alpha\alpha)&=Q\\
nnP+Q+\alpha\mu(nn-1)&=N
\end{aligned}
\]
\noindent gesetzt,\HistoricalFoot{}{17\textsuperscript{*}}\SourceLeaf{137}\HistoricalHead{132}{L}{PHYSIK.\quad NACHLASS.}
\[
\begin{aligned}
\alpha'&=\frac{\alpha(P+Q)}N=\alpha-\frac{\alpha(nn-1)(P+\alpha\mu)}N\\[6pt]
\mu'&=\mu-\frac{\alpha(1+\mu\mu)(nn-1)}N\IVpoint
\end{aligned}
\]
\noindent\hspace*{\parindent}Macht man
\[
\alpha=\lambda\surd(1+\mu\mu),\qquad \alpha'=\lambda'\surd(1+\mu'\mu'),
\]
\noindent so wird
\[
\begin{aligned}
\lambda'&=\frac\lambda n\\[6pt]
\mu'&=\mu-\frac{\lambda(1+\mu\mu)(nn-1)}{nn\surd(rr-\lambda\lambda)+\surd(nnrr-\lambda\lambda)+(nn-1)\lambda\mu}\IVpoint
\end{aligned}
\]
\nopagebreak[4]\begin{center}\rule{.25\linewidth}{.4pt}\end{center}
\par\endgroup

\par\noindent[\textit{Redaktioneller Beitrag von Clemens Schaefer ausgelassen.}]\par
%% ---- begin parts/dioptrik_V_140_143a.tex (inlined; the line after its last line continues the line that input it)
\par\begingroup
\par\Needspace{13\baselineskip}\SourceLeaf{140}\NoSourceHead
\makeatletter\tagsleft@true\let\veqno\@@leqno\makeatother
\GaussNewcommand{\Vroot}{\mathord{\vcenter{\hbox{\Large$\surd$}}}}
\GaussNewcommand{\Vpoint}{\mathpunct{\vcenter{\hbox{.}}}}
\par\Needspace{7\baselineskip}\begin{center}
[V.]\par\bigskip
\textbf{ACHROMATISCHE DOPPELOBJECTIVE, OHNE RÜCKSICHT\\
AUF DICKE UND ABSTAND.}\par\medskip
\rule{.44\linewidth}{.4pt}\par
[Aus Handbuch 21, Bg, S. 29, 30.]\par
\rule{.44\linewidth}{.4pt}
\end{center}\nopagebreak[4]
\begin{center}
\begingroup\fontsize{9}{12}\selectfont\setlength{\tabcolsep}{2pt}
\begin{tabular}{lcccccccl}
$(1+m):1$&Brechungsverhältniss&der&rothen&Strahlen&in&der&ersten&Linse;\\
$(1+m'):1$&»&»&»&»&»&»&zweiten&»\quad;\\
$(1+M):1$&»&»&violetten&»&»&»&ersten&»\quad;\\
$(1+M'):1$&»&»&»&»&»&»&zweiten&»\quad;
\end{tabular}\endgroup
\end{center}
\noindent $\frac1\rho,\frac1\sigma,\frac1{\rho'},\frac1{\sigma'}$ Halbmesser der Flächen, positiv, wenn convex;\par
\noindent $p,P$ erste Vereinigungsweite für rothe und violette Strahlen;\par
\noindent\hspace*{.5em}$\omega$\quad Brennweite.

\noindent{\small\itshape [Redaktioneller Zusatz ausgelassen.]}\par
\begin{align}
\rho+\sigma&=\frac1{mp}\tag*{[1]}\\[4pt]
\rho-\sigma&=\frac{2m+4}{m+3}\mathbin{.}\frac1p+\frac{(m+1)\surd(4m+3)}{m(m+3)}\mathbin{.}\frac1p\surd(l-1)\tag*{[2]}\\[4pt]
\rho'+\sigma'&=\frac1{m'}\left(\frac1\omega-\frac1p\right)\tag*{[3]}\\[4pt]
\rho'-\sigma'&=\frac{2m'+4}{m'+3}\left(\frac1\omega+\frac1p\right)+\frac{(m'+1)\surd(4m'+3)}{m'(m'+3)}\left(\frac1\omega-\frac1p\right)\surd(l'-1);\tag*{[4]}
\end{align}
\noindent{\small\itshape [Redaktioneller Zusatz ausgelassen.]}\par
\begin{equation}
\begin{aligned}
0={}&\frac{(m+1)(4m+3)}{mm(m+3)}\mathbin{.}\frac l{p^3}
+\frac{(m'+1)(4m'+3)}{m'm'(m'+3)}l'\left(\frac1\omega-\frac1p\right)^3\\
&-\frac{4(m'+1)}{m'+3}\mathbin{.}\frac1{\omega p}\left(\frac1\omega-\frac1p\right)\Vpoint
\end{aligned}\tag*{[5]}
\end{equation}

Man setze
\begin{equation}
a=\frac{m(m+1)(4m+3)}{(m+3)(M-m)^3}\tag*{[6]}
\end{equation}
\par\Needspace{6\baselineskip}\SourceLeaf{141}\HistoricalHead{136}{L}{PHYSIK.\quad NACHLASS.}
\begin{align}
b&=\frac{m'(m'+1)(4m'+3)}{(m'+3)(M'-m')^3}\tag*{[7]}\\[5pt]
c&=\frac{m'(m'+1)}{m'+3}\mathbin{.}\frac{4m(mM'-m'M)}{(M-m)^2(M'-m')^2}\tag*{[8]}\\[5pt]
e&=\frac{2m(m+2)}{m+3}\tag*{[9]}\\[5pt]
f&=\frac{(m+1)\surd(4m+3)}{m+3}\Vroot\frac{a-b+c}{a}\tag*{[10]}\\[5pt]
e'&=\frac{2(m'+2)}{m'+3}\mathbin{.}\frac{2mM'-m'M-mm}{m-M}\tag*{[11]}\\[5pt]
f'&=\frac{(m'+1)\surd(4m'+3)}{m'+3}\Vroot\frac{a-b+c}{b}\Vpoint\tag*{[12]}
\end{align}
\noindent So wird
\begin{align}
\frac{\rho-\sigma}{\rho+\sigma}&=e+f\operatorname{tang}\psi\tag*{[Ia]}\\[5pt]
\frac{\rho'-\sigma'}{\rho'+\sigma'}&=e'+f'\sec\psi,\tag*{[Ib]}
\end{align}
\noindent wo $\psi$ willkürlich angenommen werden kann, wenn bloss die rothen Strahlen genau vereinigt werden sollen.

Will man bloss die violetten Strahlen vereinigen, so setze man
\begin{align}
\frac{\rho-\sigma}{\rho+\sigma}&=E+F\operatorname{tang}\Psi,\tag*{[IIa]}\\[5pt]
\frac{\rho'-\sigma'}{\rho'+\sigma'}&=E'+F'\sec\Psi,\tag*{[IIb]}
\end{align}
\noindent wo die Formeln für $E,F,E',F'$ aus denen für $e,f,e',f'$ entstehen, wenn bloss alle kleinen Buchstaben mit den grossen vertauscht werden. Bestimmt man $\psi$ und $\Psi$ so, dass allen vier Gleichungen zugleich Genüge geschieht, so werden alle Strahlen vereinigt;
\[
\frac{\rho'+\sigma'}{\rho+\sigma}=-\frac{M-m}{M'-m'}\Vpoint
\]
\begin{center}\rule{.25\linewidth}{.4pt}\end{center}
\noindent\hspace*{\parindent}Noch einfacher wird folgendes Verfahren seyn
\[
\frac{M-m}{M'-m'}=\theta,\qquad p=\omega\left(1-\frac{m'}m\theta\right)
\]
\[
\begin{aligned}
a&=\frac{m(m+1)(4m+3)}{m+3}\\[5pt]
b&=\frac{m'(m'+1)(4m'+3)\theta^3}{m'+3}\\[5pt]
c&=\frac{m'(m'+1)}{m'+3}\mathbin{.}4mm\theta\left(1-\frac{m'\theta}m\right)
\end{aligned}
\]
\par\Needspace{8\baselineskip}\SourceLeaf{142}\HistoricalHead{137}{R}{ACHROMATISCHE DOPPELOBJECTIVE, OHNE RÜCKSICHT AUF DICKE UND ABSTAND.}
\[
\begin{aligned}
e&=\frac{2m(m+2)}{m+3}\\[5pt]
f&=\frac{(m+1)\surd(4m+3)}{m+3}\Vroot\frac{a-b+c}{a}\\[5pt]
e'&=-\frac{2(m'+2)}{m'+3}\mathbin{.}\frac{2m-m'\theta}{\theta}\\[5pt]
f'&=\frac{(m'+1)\surd(4m'+3)}{m'+3}\Vroot\frac{a-b+c}{b}
\end{aligned}
\]
\[
\begin{aligned}
\frac{\rho-\sigma}{\rho+\sigma}&=\frac{2m(m+2)}{m+3}+\frac{(m+1)\surd(4m+3)}{m+3}\Vroot\frac{a-b+c}{a}\mathbin{.}\operatorname{tg}\psi\\[6pt]
\frac{\rho'+\sigma'}{\rho+\sigma}&=-\theta\\[6pt]
\frac{\rho'-\sigma'}{\rho+\sigma}&=+\frac{2(m'+2)}{m'+3}\mathbin{.}m\left(2-\frac{m'}m\theta\right)\\
&\qquad+\frac{(m'+1)\surd(4m'+3)}{m'+3}\mathbin{.}\Vroot\frac{a-b+c}{b}\mathbin{.}\theta\sec\psi
\end{aligned}
\]
\[
1-\frac{M'\theta}M=\frac mM\left(1-\frac{m'}m\theta\right)\Vpoint
\]
\noindent{\small\itshape [Redaktioneller Zusatz ausgelassen.]}\par
\[
\begin{array}{r@{\qquad}r@{\;}c@{\;}l}
m=0{,}504348&M-m&.\,.\,.\,.\,.&8{,}3350164\\
M=0{,}525976&M'-m'&.\,.\,.\,.\,.&8{,}6011905\\
m'=0{,}581810&\theta&.\,.\,.\,.\,.\,.\,.&9{,}7338259\\
M'=0{,}621730&m'&.\,.\,.\,.\,.\,.\,.&9{,}7647812
\end{array}
\]
\[
\begin{array}{r@{\;}l}
\theta m'=&0{,}31521514\\
m-\theta m'=&0{,}18913286\\
{}&9{,}2767670
\end{array}
\]
\noindent{\small\itshape [Redaktioneller Zusatz ausgelassen.]}\par

Also
\[
\begin{aligned}
\frac{\rho-\sigma}{\rho+\sigma}&=0{,}7208547+0{,}8859269\operatorname{tg}\psi\\
&=0{,}7536083+0{,}8974447\operatorname{tg}\Psi\\[5pt]
\frac{\rho'-\sigma'}{\rho+\sigma}&=0{,}9974386+1{,}1353112\sec\psi\\
&=1{,}0353119+1{,}1407444\sec\Psi.
\end{aligned}
\]
\noindent Dieser Gleichung geschieht Genüge, wenn man setzt\HistoricalFoot{XI1.}{18}\SourceLeaf{143}\HistoricalHead{138}{L}{PHYSIK.\quad NACHLASS.}
\[
\begin{aligned}
\frac{\rho-\sigma}{\rho+\sigma}&=+1{,}8334367\\[4pt]
\psi&=321^{0}\,28'\,13''{,}40\\
\Psi&=320^{0}\,16'\,8''{,}79\\[4pt]
\frac{\rho'-\sigma'}{\rho+\sigma}&=+2{,}8200047.
\end{aligned}
\]
\nopagebreak[4]\begin{center}\rule{.25\linewidth}{.4pt}\end{center}
\par\endgroup

\par\noindent[\textit{Redaktioneller Beitrag von Clemens Schaefer und Hans Boegehold ausgelassen.}]\par
%% ---- begin parts/dioptrik_VI_148_149.tex (inlined; the line after its last line continues the line that input it)
\par\begingroup
\par\Needspace{13\baselineskip}\SourceLeaf{148}\NoSourceHead
\makeatletter\tagsleft@true\let\veqno\@@leqno\makeatother
\par\Needspace{7\baselineskip}\begin{center}
[VI.]\par\bigskip
\textbf{REFLEXION VON DER HINTERN FLÄCHE EINER LINSE.}\par\medskip
\rule{.44\linewidth}{.4pt}\par
[Aus Handbuch 19, Be, S. 230.]\par
\rule{.44\linewidth}{.4pt}
\end{center}\nopagebreak[4]
\begin{center}
\GaussFigure{o-027}{\begin{tikzpicture}[x=.011cm,y=.011cm,line width=.45pt]
\draw (48,0)--(1015,0);
\draw (187,172) .. controls (139,128) and (113,57) .. (113,0)
 .. controls (113,-65) and (144,-130) .. (188,-173);
\draw (187,172) .. controls (211,99) and (219,52) .. (219,0)
 .. controls (219,-65) and (210,-127) .. (188,-173);
\draw (142,6)--(142,-6);
\draw (434,10)--(434,-10);
\draw (962,10)--(962,-10);
\node[below,inner sep=2pt] at (142,-5) {$E$};
\node[below,inner sep=2pt] at (235,-5) {$N$};
\node[below,inner sep=2pt] at (434,-5) {$F$};
\node[below,inner sep=2pt] at (434,-44) {\itshape Brennpunkt};
\node[below,inner sep=2pt] at (962,-5) {$E'$};
\end{tikzpicture}}
\end{center}
\noindent\begin{tabular}{@{}l@{\quad}p{.91\linewidth}@{}}
$r$&Halbmesser der Vorderfläche, welche die Axe in $N$ trifft,\\
$r^{*}$&Halbmesser der Hinterfläche, an welcher die Reflexion geschieht,
\end{tabular}
\[
\frac{r}{n-1}=f,\quad\frac{r^{*}}{n}=f^{*},
\]
\noindent Dicke $=ne$.

In Beziehung auf das System von zwei Brechungen und Eine Reflexion,
\begin{center}
$F$ Brennpunkt, $E$ erster, $E'$ zweiter Hauptpunkt,\\
$E'-E=2F=$ doppelte Brennweite.
\end{center}
\noindent Die Coordinaten werden als wachsend betrachtet in dem Sinn der Bewegung der rückkehrenden Lichtstrahlen.
\par\Needspace{12\baselineskip}\begin{center}\textbf{\textls[120]{Formeln.}}\end{center}\nopagebreak[4]
\begin{align}
E&=N-\frac{ef}{f-e}\tag*{I.}\\[5pt]
E'&=N+\frac{(f^{*}-e)f}{f^{*}+f-e}\tag*{II.}\\[5pt]
E'-E&=2F=\frac{fff^{*}}{(f-e)(f+f^{*}-e)}.\tag*{III.}
\end{align}
\nopagebreak[4]\begin{center}\rule{.25\linewidth}{.4pt}\end{center}
\par\Needspace{5\baselineskip}\SourceLeaf{149}\HistoricalHead{144}{L}{PHYSIK.\quad NACHLASS.}
\par\noindent[\textit{Redaktioneller Beitrag von Clemens Schaefer ausgelassen.}]\par
\nopagebreak[4]\begin{center}\rule{.30\linewidth}{.4pt}\end{center}
\par\endgroup

%% ---- begin parts/dioptrik_letter1_150.tex (inlined; the line after its last line continues the line that input it)
\par\begingroup
\par\Needspace{13\baselineskip}\SourceLeaf{150}\NoSourceHead
\begin{center}
\textbf{\Large\textls[120]{BRIEFWECHSEL.}}\par\bigskip
[1.]\par\medskip
\textbf{\textsc{Schumacher} an \textsc{Gauss}.\quad Altona, 10. Junius 1810.}\par\medskip
\rule{.75\linewidth}{.4pt}\par
[Briefwechsel zwischen \textsc{Gauss} und \textsc{Schumacher} I, S. 43.]\par
\rule{.75\linewidth}{.4pt}
\end{center}\nopagebreak[4]
\noindent\hspace*{\parindent}\{Schon wieder, werthester Freund! werden Sie mit einem Briefe heimgesucht! und sogar mit einem Briefe, der eine Bitte enthält. \textsc{Repsold} hat seine Schüsseln schon aus dem groben gedreht, und was selten bey ihm kommt, grade Zeit, die Arbeit zu beginnen. Er ist zu blöde, selbst zu bitten, glaubt aber, Sie würden vielleicht, wenn Sie seine Noth wüssten, ihm zu Hülfe kommen. Ich würde ihm gerne nach der \textsc{Klügel}schen Theorie in \textsc{Gilberts} Annal. Jahrg. 1810 Stück 3, sein 8füssiges Objectiv berechnen, indessen traue ich den Formeln K.s nicht, der schon früher nach dem vollkommensten, noch das \textls[120]{allervollkommenste} (\textit{sic}) Objectiv angab. Ich habe keine Zeit, die Formeln zu prüfen und ganz die Dioptrik zu treiben. Sie sehen also, in welcher Noth wir sind, wenn Sie uns nicht zu Hülfe kommen. Ich glaube Ihnen schon in einem vorigen Briefe gemeldet zu haben, dass das Objectiv 8 Fuss Brennweite haben soll. Bey dem Glase dazu ist
\begin{center}
\begingroup\small\setlength{\tabcolsep}{3pt}
\begin{tabular}{cccc l r c r}
mittler.&Brech.&Verh.&des&Kronglases&$1{,}5157$,&Zerstreuung&$0{,}0051$\\
»&»&»&»&Flintglases&$1{,}6109$,&»&$0{,}0090$
\end{tabular}\endgroup
\end{center}
\noindent . . . . . . . . . . . . . . . . . . . . .\}
\HistoricalFoot{XI1.}{19}
\par\endgroup

%% ---- begin parts/dioptrik_letters2_6_151_154b.tex (inlined; the line after its last line continues the line that input it)
\par\begingroup
\par\Needspace{10\baselineskip}\SourceLeaf{151}\HistoricalHead{146}{L}{PHYSIK.\quad BRIEFWECHSEL.}
\begin{center}
[2.]\par\medskip
\textbf{\textsc{Gauss} an \textsc{Schumacher}.\quad Göttingen, 25. Junius 1810.}\par\medskip
\rule{.75\linewidth}{.4pt}\par
[Briefwechsel zwischen \textsc{Gauss} und \textsc{Schumacher} I, S. 45 f.]\par
\rule{.75\linewidth}{.4pt}
\end{center}\nopagebreak[4]
\noindent . . . . . . . . . . . . . . . . . . . . .\par
\noindent\hspace*{\parindent}\textsc{Repsolds} Wunsch, dass zwei von den vier Flächen einerlei Halbmesser bekommen, lässt sich nicht erfüllen, wenn die Bedingung Statt finden soll, dass die dritte Fläche einen kleinern Halbmesser habe, als die zweite. Sie können sich davon leicht selbst überzeugen, wenn Sie folgende 4 Formeln näher prüfen, wodurch nach \textsc{Repsolds} Angaben über die Brechungs- und Zerstreuungsverhältnisse die 4 Halbmesser $f,g,f',g'$ dargestellt werden, wenn die Brennweite 96 Zoll werden und die Abweichung, wegen Gestalt der Gläser und wegen der Farben gehoben werden sollen. Diese Form ist mir eigenthümlich und wie ich glaube, die zierlichste, die man finden kann:
\[
\begin{aligned}
\frac1f&=+0{,}0556255-0{,}0276427\operatorname{tang}\varphi\\[5pt]
\frac1g&=+0{,}0083843+0{,}0276427\operatorname{tang}\varphi\\[5pt]
\frac1{f'}&=+0{,}0129083-0{,}0339803\operatorname{secans}\varphi\\[5pt]
\frac1{g'}&=-0{,}0498917+0{,}0339803\operatorname{secans}\varphi.
\end{aligned}
\]

Der Winkel $\varphi$ kann nach Gefallen angenommen werden, negative Halbmesser zeigen \textls[120]{hohle} Flächen an.

Bei diesen Formeln ist die Dicke der Gläser nicht in Betrachtung gezogen. Mit Rücksicht auf diese werden einige Abänderungen nöthig; ich habe ein System von Werthen auf das schärfste berechnet, wodurch die äussern Farben bei den sehr nahe an der Axe [verlaufenden Strahlen] und zugleich die mittlern [Strahlen], die in einem Abstande von 2 Zoll von der Axe [verlaufen,] genau in einen Punkt zusammengebracht werden, und mir dabei die Bedingung vorgeschrieben, dass die 2\textsuperscript{te} und die 3\textsuperscript{te} Fläche nicht viel verschieden seyn sollen; je ungleicher man sie nimmt, desto kleiner wird der Halbmesser der ersten Fläche, und man wünscht kleine Halbmesser so viel [wie] möglich zu vermeiden.
\par\Needspace{10\baselineskip}\SourceLeaf{152}\HistoricalHead{147}{R}{GAUSS, SCHUMACHER.}
\begin{center}
Maassen für ein Doppelobjectiv von 96 Zoll Brennweite,\\
5 Zoll Öffnung:
\end{center}
\begingroup\small
\[
\begin{array}{r@{\;}c@{\quad}c}
&&\text{Dicke in der Axe}\\[-2pt]
\begin{array}{r}\text{Halbmesser der Flächen des Convexglases}\\\vphantom{42}\end{array}
&\left.\begin{array}{r@{\,}l}26^{\mathrm{Zoll}}&{,}202\\42&{,}972\end{array}\right\}&0{,}21\\[7pt]
\begin{array}{r}\text{des Concavglases}\\\vphantom{100}\end{array}
&\left.\begin{array}{r@{\,}l}39&{,}985\\100&{,}845\end{array}\right\}&0{,}11
\end{array}
\]\endgroup

Ich bin überzeugt, dass, wenn die Brechungs- und Zerstreuungsverhältnisse genau so sind, wie \textsc{Repsold} sie gefunden hat, und die Flächen genau kugelförmig werden, dieses Glas eine sehr gute Wirkung thun muss. . . . . . . . .
\bigskip\par\Needspace{7\baselineskip}\begin{center}
[3.]\par\medskip
\textbf{\textsc{Schumacher} an \textsc{Gauss}.}\par\medskip
\rule{.75\linewidth}{.4pt}\par
[Briefwechsel zwischen \textsc{Gauss} und \textsc{Schumacher} I, S. 52.]\par
\rule{.75\linewidth}{.4pt}
\end{center}\nopagebreak[4]
\noindent . . . . . . . . . . . . . . . . . . . . .\par
\noindent\hspace*{\parindent}\{\textsc{Repsold} hat jetzt nach vieler Mühe zwey Objective nach Ihrer Formel gefertigt. Das eine ist schlecht, das andere besser. Ganz lässt sich noch nicht darüber entscheiden, da es noch nicht sicher genug gefasst ist. Der Hauptgrund des Mislingens liegt wohl in der Dünne der Gläser, die so beym Poliren durchbiegen und ihre Gestalt verlieren. Die Brennweite trifft bis auf $0{,}005$ eines Fusses mit der berechneten überein. Er wird Ihnen noch das Minimum der Dicke der Gläser melden, über das sie nicht hinausgehen dürfen, ohne durchzubiegen, und dann um Modification Ihrer Formeln danach bitten.
\begin{flushright}d. 6\textsuperscript{ten} Sept. [1810].\end{flushright}
\noindent . . . . . . . . . . . . . . . . . . . . .\par
\noindent\hspace*{\parindent}\textsc{Repsold} hat jetzt die Fassung fertig, mit $\frac12$ Zoll Blendung thut es jetzt eben so viel, als das 6füssige, das Sie auf der hiesigen Sternwarte gesehen haben, aber auch nicht mehr, wie es doch wohl seyn sollte. Es ist immer ein vortreffliches Fernrohr, aber würde gewiss, wenn die Gläser nicht durch\HistoricalFoot{}{19\textsuperscript{*}}\HistoricalHead{148}{L}{PHYSIK.\quad BRIEFWECHSEL.}\SourceLeaf{153}gebogen wären, noch mehr thun. \textsc{Repsold} wünscht für die Decimaleintheilung des Fusses und der Öffnung die er machen kann, $=0^{\mathrm F}{,}38$, die Formeln so eingerichtet, dass das Convexglas in der Axe
\begin{center}$0^{\mathrm F}{,}025$ dick seyn kann,\end{center}
\noindent und das Concavglas ebenda
\begin{center}$0^{\mathrm F}{,}018$ seyn kann;\end{center}
\noindent statt dass z. B. bey diesem letzten Sie bey der Berechnung nur $0^{\mathrm F}{,}009$ angenommen haben.

Das jetzt vollendete Fernrohr hat in der Axe
\begin{center}
bey dem convexen $0^{\mathrm F}{,}021$,\\
bey dem concaven $0^{\mathrm F}{,}012$,
\end{center}
\noindent die Brennweite $=8^{\mathrm F}{,}06$. Ein wenig färbt es noch bey Fixsternen. . . . . . .\}
\bigskip\par\Needspace{12\baselineskip}\begin{center}
[4.]\par\medskip
\textbf{\textsc{Gauss} an \textsc{Schumacher}.\quad Göttingen, 6. Oktober 1810.}\par\medskip
\rule{.75\linewidth}{.4pt}\par
[Briefwechsel zwischen \textsc{Gauss} und \textsc{Schumacher} I, S. 54.]\par
\rule{.75\linewidth}{.4pt}
\end{center}\nopagebreak[4]
\noindent . . . . . . . . . . . . . . . . . . . . .\par
\noindent\hspace*{\parindent}Dass das Objectiv, welches \textsc{Repsold} geschliffen, nicht ganz nach seiner Erwartung ausgefallen ist, thut mir leid. Ich will die Rechnung noch einmal für eine etwas grössere Dicke der Gläser wiederholen, wozu ich bisher noch nicht habe kommen können, da ich die auf meine erste Rechnung sich beziehenden Papiere verlegt und bisher nicht Zeit gehabt habe, mich ganz von neuem wieder hineinzusetzen. Ich glaube aber, dass eine etwas vergrösserte Dicke die Dimensionen nur wenig verändern wird. . . . . . . . . . . . . . . .
\bigskip\par\Needspace{7\baselineskip}\begin{center}
[5.]\par\medskip
\textbf{\textsc{Schumacher} an \textsc{Gauss}.\quad Altona, 10. November 1810.}\par\medskip
\rule{.75\linewidth}{.4pt}\par
[Briefwechsel zwischen \textsc{Gauss} und \textsc{Schumacher} I, S. 58.]\par
\rule{.75\linewidth}{.4pt}
\end{center}\nopagebreak[4]
\noindent\hspace*{\parindent}\{\textsc{Repsold} hat jetzt nach Ihren Formeln, werthester Freund, ein zweytes Objectiv vollendet, das ohnerachtet das Glas Streifen hat, vortreffliche Wir\HistoricalHead{149}{R}{GAUSS, SCHUMACHER, OLBERS.}\SourceLeaf{154}kung thut. Es sitzt schon im Passageninstrumente und zeigt bey hellem Tage Mizar als Doppelstern. Beyde Sterne sind keine $20''$ von einander entfernt. Alle Sterne der vierten Grösse kann man jetzt bey Tage beobachten. Er ist voll Dank gegen Sie, muss aber bald, da er französisches Flintglas von \textsc{Cruynes} und \textsc{Lauçon} erhält, unterthänigst bey Ihnen einkommen und um neue Maasse, nach dem neuen Brechungs- und Zerstreuungsverhältniss, bitten? Wollen Sie nicht Ihre Formeln bekannt machen? . . . . . . .\}
\bigskip\par\Needspace{7\baselineskip}\begin{center}
[6.]\par\medskip
\textbf{\textsc{Gauss} an \textsc{Schumacher}.\quad Göttingen, 6. Januar 1811.}\par\medskip
\rule{.75\linewidth}{.4pt}\par
[Briefwechsel zwischen \textsc{Gauss} und \textsc{Schumacher} I, S. 61.]\par
\rule{.75\linewidth}{.4pt}
\end{center}\nopagebreak[4]
\noindent . . . . . . . . . . . . . . . . . . . . .\par
\noindent\hspace*{\parindent}Dass \textsc{Repsolds} Glas so gut ausgefallen ist, freuet mich sehr. Wenn er französisches Flintglas erhalten und dessen Zerstreuungskraft durch Versuche geprüft hat, so will ich gern die Krümmungen der Linsen daraus berechnen, allein ich muss dann bitten, mir zugleich die Dimensionen des nach meinen Zahlen geschliffenen Glases wieder mitzutheilen, da ich sie alles Suchens ungeachtet nicht habe wieder auffinden können, und sonst wenn ich ganz von vorn anfangen müsste, eine viel längere Arbeit haben würde. . . . . . . . . .
\par\endgroup

%% ---- begin parts/dioptrik_letters7_10_154c_156.tex (inlined; the line after its last line continues the line that input it)
\par\begingroup
\HistoricalHead{149}{R}{GAUSS, SCHUMACHER, OLBERS.}
\par\Needspace{12\baselineskip}\begin{center}
[7.]\par\medskip
\textbf{\textsc{Olbers} an \textsc{Gauss}.\quad Bremen, 10. Juli 1813.}\par\medskip
\rule{.80\linewidth}{.4pt}\par
[\textsc{Wilhelm Olbers}, Sein Leben und seine Werke II\,1, S. 524.]\par
\rule{.80\linewidth}{.4pt}
\end{center}\nopagebreak[4]
\noindent\{. . . . . . . . . . . . . . . . . . . . .\par
\noindent\hspace*{\parindent}Bei dieser Gelegenheit bitte ich Sie um eine Belehrung. Es scheint mir, dass wir die Aperturen unserer nicht achromatischen Cometensucher viel zu gross machen, wodurch die Bestimmtheit und Schärfe des Bildes leidet, ohne dass wir an Licht gewinnen. Dass die Lichtstärke eines Fernrohrs bei gleicher Durchsichtigkeit der Gläser wie das Quadrat des Durchmessers des Objectiv-Glases sich verhält, ist nur so lange wahr, als der Strahlenbüschel, der aus \HistoricalHead{150}{L}{PHYSIK.\quad BRIEFWECHSEL.}\SourceLeaf{155}dem letzten Augenglase kömmt, im Durchmesser kleiner, als der Durchmesser der Pupille unseres Auges ist. Dieser Durchmesser unserer Pupille wird auch des Nachts nicht viel über $2\frac12$ Pariser Linien betragen. Vergrössert nun ein Cometensucher $m$mal, und ist der Durchmesser unserer Pupille $=d$, so ist $md$ die einzig nützliche Apertur des Cometensuchers. Also für 8malige Vergrösserung und $d=2\frac12$ Linien gesetzt, würde $md=20$ Linien seyn. Ist die Apertur grösser, so gewinnt man nichts an Licht, nur der Durchmesser des Strahlenbüschels wird grösser, als ihn die Apertur unserer Pupille fassen kann. Es scheint mir also, dass wir die Objective unserer Cometensucher nie breiter als 2 Zoll, oder wenn wir 10mal vergrössern wollen, höchstens $2\frac12$ Zoll machen sollten. Die von \textsc{Ramsden} sind viel breiter. . . . . . .\}
\bigskip\par\Needspace{7\baselineskip}\begin{center}
[8.]\par\medskip
\textbf{\textsc{Gauss} an \textsc{Olbers}.\quad Göttingen, 13. September 1813.}\par\medskip
\rule{.80\linewidth}{.4pt}\par
[\textsc{Wilhelm Olbers}, Sein Leben und seine Werke II\,1, S. 530.]\par
\rule{.80\linewidth}{.4pt}
\end{center}\nopagebreak[4]
\noindent . . . . . . . . . . . . . . . . . . . . .\par
\noindent\hspace*{\parindent}Ihre Bemerkung wegen der Objective schwach vergrössernder Fernröhre ist sehr gegründet. Von zwei übrigens gleichen Cometensuchern, wo bei einem das Objectiv nur eben äqual dem Product ist aus der Vergrösserung in die grösste Öffnung der Pupille, bei dem andern aber grösser, hat das erstere den entschiedenen Vorzug grösserer \textls[120]{Leichtigkeit} und Wohlfeilheit, ohne dass das andere mehr leistete, wenn anders \textls[120]{das Auge genau an seinem Platze steht.} Sobald aber diese Bedingung aufhört, hat man bei letzterem zwar etwas weniger Schärfe, aber keinen Verlust an Helligkeit, was bei ersterem sich umgekehrt verhält. Ich glaube daher, dass es doch wol gut ist, die Öffnung des Objectivs \textls[120]{etwas} grösser zu machen, als jenes Product, aber doch nicht so gross, wie bei den meisten Kometensuchern, die ich unter Händen gehabt habe. . . . . . .
\par\Needspace{10\baselineskip}\SourceLeaf{156}\HistoricalHead{151}{R}{GAUSS AN SCHUMACHER UND ENCKE.}
\begin{center}
[9.]\par\medskip
\textbf{\textsc{Gauss} an \textsc{Schumacher}.\quad Göttingen, 7. Juni 1836.}\par\medskip
\rule{.75\linewidth}{.4pt}\par
[Briefwechsel zwischen \textsc{Gauss} und \textsc{Schumacher} III, S. 62.]\par
\rule{.75\linewidth}{.4pt}
\end{center}\nopagebreak[4]
\noindent . . . . . . . . . . . . . . . . . . . . .\par
\noindent\hspace*{\parindent}Ich habe mich in der letzten Woche viel mit optischen, namentlich mit den sehr interessanten Beugungsversuchen beschäftigt. \textsc{Schwerdt} hat in diesem Felde recht viel geleistet, um diese höchst mannigfaltigen Erscheinungen, wozu \textsc{Fraunhofer} zuerst den Weg öffnete, aus Einem Princip abzuleiten. Inzwischen bleibt doch noch sehr viel übrig, bis die Theorie als vollständig und erschöpfend angesehen werden kann.
\bigskip\par\Needspace{7\baselineskip}\begin{center}
[10.]\par\medskip
\textbf{\textsc{Gauss} an \textsc{Encke}.\quad Göttingen, 3. Juni 1836.}
\end{center}\nopagebreak[4]
\noindent . . . . . . . . . . . . . . . . . . . . .\par
\noindent\hspace*{\parindent}In den letzten Wochen habe ich angefangen, mich mit einigen optischen Untersuchungen, namentlich auch mit den Diffractionsversuchen, etwas zu beschäftigen, welche reiche Gegenstände mich fast ebenso sehr zu interessiren anfangen, wie die magnetischen und elektromagnetischen. Beschäftigung mit den letzteren hat inzwischen dabei ihren Fortgang und wir werden in kurzem die interessanten Versuche über die Induction durch den blossen Erdmagnetismus, welche wir schon im März 1835 mit schwächern und im März 1836 mit stärkeren [Apparaten] angestellt hatten, mit noch viel stärkeren zu wiederholen [haben,] um alles auf genaue Zahlenbestimmungen zurückbringen zu können. Bei diesen Versuchen und den damit zusammenhängenden wird, in meinem Inductor, meinem neuen Multiplicator und in einem grossen Inductionsrade zusammen, \textls[120]{eine Meile} übersponnenen Drahts gebraucht werden.\par
\noindent . . . . . . . . . . . . . . . . . . . . .
\par\endgroup

%% ---- begin parts/dioptrik_letter11_157.tex (inlined; the line after its last line continues the line that input it)
\par\begingroup
\par\Needspace{10\baselineskip}\SourceLeaf{157}\HistoricalHead{152}{L}{PHYSIK.\quad BRIEFWECHSEL.}
\begin{center}
[11.]\par\medskip
\textbf{\textsc{Gauss} an \textsc{Gerling}.\quad Göttingen, 19. Januar 1840.}
\end{center}\nopagebreak[4]
\noindent . . . . . . . . . . . . . . . . . . . . .\par
\noindent\hspace*{\parindent}In einem Punkte thun Sie meines Erachtens H[errn] \textsc{März} Unrecht, ich meine wegen der Blendgläser. Bei voller Öffnung und hochstehender Sonne springt jedes Glas; auch mir zersprang ein Blendglas am P[assage-]I[nstrument gleich in der ersten Zeit; ich überzeugte mich aber bald, dass dies gar nicht anders sein kann, und machte mir daher gleich selbst Blendkappen von feinem Papier für P. I. und M[ittags-]Kr[eis]. Ich finde die Theorie jenes Vorgangs nirgends berührt, und es scheint, dass manche Physiker davon ganz falsche Vorstellungen haben, da wenn ich nicht irre \textsc{Munke} (oder war es \textsc{Littrow}?) [es] vor einigen Jahren als etwas Miraculöses betrachtete, dass die Spinnfäden im Brennpunkt eines P. I. nicht verbrennen. Das ist aber ganz natürlich. In der That, ist $m$ die Vergrösserung eines Fernrohrs, die Brennweite $k$mal grösser als der Durchmesser des Objectivs, und setzt man den Sinus des $\odot$ Durchmessers $=\frac1{110}$, so wird, abstrahirt von dem Lichtverlust beim Durchgang durch die Gläser, die Intensität des Sonnenlichtes auf einem Flächenelement sein:
\begin{center}
\begin{tabular}{@{}l@{\;}l@{\quad}p{.76\linewidth}@{}}
1)&$=mm$&vor dem Ocular oder am Platze des Blendglases,\\[4pt]
2)&$=\left(\dfrac{110}{k}\right)^2$&im Brennpunkte oder am Platze der Fäden,
\end{tabular}
\end{center}
\noindent (nemlich die Intensität für einfache Beleuchtung durch die $\odot$ gleich 1 gesetzt).

An Ihrem Fernrohr ist Brennweite 720 Linien, Öffnung, wenn voll, $=43$ Linien, also $k=16\frac34$ und $\frac{110}{k}=6{,}6$. Brauchen Sie also eine 180mahlige Vergrösserung, so ist die erstere Intensität etwa 740mahl grösser als die zweite; für ein gewöhnliches Brennglas ist etwa $k=3$ und auch dann ist die Intensität 1) fast 25mahl stärker. Sie werden, wenn Sie kein Blendglas vorschrauben, und statt dessen ein Stück Zunder vorhalten, diess gleich in Brand geraten sehen.

Übrigens giebt es gar kein Mittel, jene Intensität zu verändern, wenn man die Vergrösserung beibehält. Aber indem Sie eine Blendkapsel vorstecken, wird der Lichtcylinder vor dem Ocular so viel enger und es wird also von dem Blendglase nur \textls[120]{eine sehr kleine Stelle getroffen}, in welcher aber die Dichtigkeit des Lichtes noch eben so gross ist, wie vorher. . . . . .
\par\endgroup

%% ---- begin parts/dioptrik_letters12_13_158_159b.tex (inlined; the line after its last line continues the line that input it)
\par\begingroup
%% ---- begin parts/dioptrik_letter12_currency.tex (inlined; the line after its last line continues the line that input it)
\GaussNewcommand{\DioptrikCurrencyTwelve}{%
\GaussFigure{o-028}{
}}

\par\Needspace{10\baselineskip}\SourceLeaf{158}\HistoricalHead{153}{R}{GAUSS AN ENCKE.}
\begin{center}
[12.]\par\medskip
\textbf{\textsc{Gauss} an \textsc{Encke}.\quad Göttingen, 2. Januar 1840.}
\end{center}\nopagebreak[4]
\noindent . . . . . . . . . . . . . . . . . . . . .\par
\noindent\hspace*{\parindent}Ebenso würden Sie mich verpflichten, wenn Sie mir etwas ausführlichere Auskunft über \textsc{Plössls} Arbeiten, namentlich sogen[annte] dialytische F[ern-]Röhre geben könnten. Irre ich nicht, so habe ich vor einigen Jahren irgendwo bei einer Prüfung der letztern eine Bezugnahme auf Sie gelesen. Ich würde mich also über eine Belehrung freuen (besonders wenn bezüglich auf \textls[120]{grössere} Fernröhre, als in seinem Preiscatalog aufgeführt sind) über die wesentlichsten Umstände, die derjenige wissen müsste, der ähnliches zu acquiriren wünscht: 1) Leistung, etwa durch einige Specialia erläutert, 2) Dimensionen, 3) Zubehör (Stativ eventuell Mikrometer, eingetheilte Kreise), 4) Preis, 5) Zeit, wie lange warten? Können Sie mir derartige Aufschlüsse geben, entweder über \textsc{Plössl} oder auch über \textsc{März}, so werde ich Ihnen dankbar sein; im entgegengesetzten Fall sehen Sie die Frage als gar nicht geschehen an. Ich möchte gern ein anständiges Sehwerkzeug acquiriren; bei der Armseligkeit oder Nullität der für hiesige Sternwarte bereiten Mittel allenfalls aus meiner Tasche. Natürlich ist von einem solchen grossen Fernrohr wie das Ihrige gar keine Rede. Auch eine parallatische Aufstellung hat ohne Neuen Bau hier keinen Werth, aber Azimuthalkreis und Höhenkreis würde ich dabei wünschen (die übrigens nur die Minute sicher und bequem geben dürfen), da man dann (vermöge einer von mir berechneten Hülfstafel)\ \textls[120]{fast eben so schnell und bequem}, wie mit einer parallatischen Aufstellung, jeden Gegenstand finden kann. Können Sie mir also dabei rathen, indem der Maasstab etwa der sein müsste, dass die Kosten höchstens 1000\,\DioptrikCurrencyTwelve\ oder wenigstens nicht viel darüber betrügen? Ich bin etwas mistrauisch gegen öffentliche Anpreisungen geworden; \textsc{Sartorius} hat ein \textsc{Plössl}sches Fernrohr \HistoricalFoot{XI1.}{20}\HistoricalHead{154}{L}{PHYSIK.\quad BRIEFWECHSEL.}\SourceLeaf{159}erhalten, wovon er nicht viel rühmen will, ich weiss aber keine nähern Umstände. Ebenso hatte \textsc{Meyerstein} ein Objectiv von \textsc{März} erhalten, was ich gerne als Ablesefernrohr beim Magnetometer hätte gebrauchen mögen, da es stärkere Öffnungen und Vergrösserungen hat, als die jetzt von mir gebrauchten (die Vergrösserung war 60mahl, die sonstigen Dimensionen weiss ich nicht genau mehr). Allein mit der Wirkung dieses Objectives war ich durchaus nicht zufrieden. Dagegen habe ich einige (freilich nur kleinere terrestrische Zug-)Fernröhre von einem gewissen \textsc{Vogtländer} in Wien kürzlich in Händen gehabt, die ich in ihrer Art vortrefflich fand, und ganz entschieden besser, als \textsc{Frauenhofer}sche von derselben Grösse, die ich selbst besitze. . . . . . . .
\bigskip\par\Needspace{7\baselineskip}\begin{center}
[13.]\par\medskip
\textbf{\textsc{Encke} an \textsc{Gauss}.\quad Berlin, 12. Januar 1840.}
\end{center}\nopagebreak[4]
\noindent\{. . . . . . . . . . . . . . . . . . . . .\par
\noindent\hspace*{\parindent}Von \textsc{Plössls} Arbeiten kenne ich nur ein kleines zweifüssiges Fernrohr, was zu den ersten dialytischen gehört, die er gemacht hat, und was er als eines der besseren den Naturforschern in Wien präsentirte. Es ist nemlich eines der vier mit einem Sternchen bezeichneten. Herr v. \textsc{Buch} kaufte es damals für 140 fl. und hat es hier auf die Sternwarte gegeben. Dieses Fernrohr ist in der That vorzüglich. Seine Vergrösserung geht bis 80mal und entzückte auch \textsc{Hansen} als er hier war so sehr, dass er sogleich den Entschluss fasste, sich auch eines kommen zu lassen. \textsc{Frauenhofer}sche habe ich nicht damit vergleichen können, aber ich ziehe es den hiesigen guten englischen dreifüssigen bei weitem bei gleicher Vergrösserung vor. --- Grössere \textsc{Plössl} habe ich nicht gesehen. Es sind mehrere für die Navigationsschulen angeschafft worden, aber direct dahin abgegangen. . . . . . .\}
\par\endgroup

%% ---- begin parts/dioptrik_letter14_159c_162.tex (inlined; the line after its last line continues the line that input it)
\par\begingroup
\HistoricalHead{154}{L}{PHYSIK.\quad BRIEFWECHSEL.}
\par\Needspace{7\baselineskip}\begin{center}
[14.]\par\medskip
\textbf{\textsc{Gauss} an \textsc{Encke}.\quad Göttingen, 17. September 1840.}\par\medskip
Hochgeschätztester Freund!
\end{center}\nopagebreak[4]
\noindent\hspace*{\parindent}Mein heutiges Schreiben bezieht sich zunächst noch einmahl auf die \textsc{Plssöl}schen sogenannten dialytischen Fernröhre. Ich würde mich scheuen, \HistoricalHead{155}{R}{GAUSS AN ENCKE.}\SourceLeaf{160}Sie noch einmahl deshalb zu behelligen, beruhigte mich nicht theils Ihre oft erprobte unermüdliche Gefälligkeit, theils der Umstand, dass meine nachträglichen Fragen sich auf ganz \textls[120]{bestimmte Momente} richten.

Der Hauptgrund weshalb ich über jene Fernröhre zuverlässige Nachrichten wünschte, ist der, dass ich mit dem Gedanken umgehe, ein bewegliches Fernrohr von etwas grösseren Dimensionen zu acquiriren, allenfalls auf meine eigenen Kosten, und zweifelhaft bin, ob ich ein gewöhnliches Münchener oder ein dialytisches vorziehen soll, da von letzteren so viel gerühmt wird. Leider haben meine Bemühungen über letztere etwas Zuverlässiges zu erfahren, noch keinen bestimmten Erfolg gehabt. \textls[120]{Alles} was ich davon weiss, beruht auf vier Quellen:

1) Ihre gefällige Mittheilung in Beziehung auf ein kleines dialytisches Fernrohr, worüber Sie jedoch nichts \textls[120]{näheres}, sondern nur \textls[120]{im allgemeinen} anführen, dass es sehr vorzüglich, und \textsc{Hansen} so entzückt davon gewesen ist, dass er sich entschlossen habe, ein ähnliches zu acquiriren.

2) Eine ähnliche Privatmittheilung von \textsc{Schumacher}, die insofern etwas bestimmter ist, als er anführt, dass er sonst schwer zu erkennende Doppelsterne als solche sehr schön gesehen habe.

3) Ein Aufsatz von \textsc{Jaquin} in \textsc{Baumgartners} Zeitschrift, Bd. 3, S. 57,\ der im Grunde sehr oberflächlich ist, und wegen der Wirkungen sich nur auf Ihr, \textsc{Hansens} und \textsc{Schumachers} Zeugniss und namentlich auf die \textls[120]{Wirkung bei Doppelsternen} bezieht. Das einzige was ich daraus erfahren habe, ist der Umstand, dass \textsc{Plössl} nicht zwei, sondern \textls[120]{drei} Linsen zu gebrauchen scheint; eine grosse Kronglaslinse, eine halb so breite Flintglas, und noch eine, wie es scheint, auch so grosse Kronglaslinse. Vermuthlich stehen die beiden letzten \textls[120]{dicht} zusammen und etwa in der Mitte des Fernrohres; ich habe aber bedauern müssen, dass klare Angaben darüber in jenem Aufsatze fehlen.

4) Eine briefliche Mittheilung von \textsc{Sartorius}, der ein dialytisches Fernrohr für 340 Gulden (20 fl.-Fuss) aus Wien nach Sicilien hat kommen lassen, mit dem er sehr wenig zufrieden ist. Er sagt, dass es wo nicht schlechter, doch gewiss nicht besser sei, wie ein Münchner von demselben Preise, und \HistoricalFoot{}{20\textsuperscript{*}}\HistoricalHead{156}{L}{PHYSIK.\quad BRIEFWECHSEL.}\SourceLeaf{161}klagt namentlich über das ausserordentlich kleine Gesichtsfeld und dass z. B. die Planeten nicht farbenfrei seien.

Gegenwärtig interessirt mich nun der Gegenstand noch mehr, als in der oben angegebenen Beziehung in einer andern rein theoretischen; ich bin nemlich mit einer dioptrischen Untersuchung beschäftigt, die ich nächstens drucken zu lassen denke\ und die mich zu dem Schlusse geführt hat, dass die ganze Einrichtung der dialytischen Fernröhre verwerflich sein möchte. Ich betrachte selbst diesen Schluss mit einigem Mistrauen, theils weil ich nie ein solches Fernrohr gesehen habe und meine Rechnungen sich nur auf ungewisse hypothetische Voraussetzungen stützen können, theils weil Sie und \textsc{Schumacher} so rühmlich über Ihre Instrumente urtheilen.

Indessen wird dadurch die Möglichkeit noch nicht ganz ausgeschlossen, dass Sie das Instrument in \textls[120]{Einer} Beziehung so vortrefflich gefunden haben, vortrefflicher als irgend ein anderes von ähnlicher Grösse, dass Sie dadurch vielleicht abgehalten sein könnten, die Prüfung auf \textls[120]{andere} Requisitionen auszudehnen. Es wäre denkbar, dass es in dieser Einen Beziehung ungewöhnliches vielleicht nur zufällig d. i. nicht \textls[120]{als} dialytisches, leistete, und doch wesentlich \textls[120]{als} dialytisches an andern Mängeln leiden müsste.

Am klarsten glaube ich mich auf folgende Art Ihnen verständlich machen zu können.

Zum vollkommenen \textls[120]{Achromatismus} gehören Zwei Bedingungen.

1) Dass das rothe und das blaue Bild (so will ich mich der Kürze wegen ausdrücken) in Eine normal gegen die Fernrohraxe liegende Ebene fallen.

2) \textls[120]{Dass sie gleiche Grösse haben.}

\begingroup\raggedright
Ist die erste Bedingung \textls[120]{allein} erfüllt, so werden Doppelsterne in der Mitte des Gesichtsfeldes äusserst scharf erscheinen können, wenn auch an der zweiten Bedingung beträchtlich viel fehlte, z. B. das rothe und blaue Bild im Verhältniss der Ungleichheit $\frac{51}{50}$ oder so stünden; in diesem Fall werden aber die Doppelsterne nicht mehr recht rein erscheinen, wenn man sie in einer beträchtlichen Entfernung von Centrum des Gesichtsfeldes betrachtet. Grössere Gegenstände werden nicht \textls[120]{durchaus} zufrieden stellen; das Gesichtsfeld wird um diesen vitalen Fehler zu cachiren sehr verengt werden müssen.\par\endgroup

\par\Needspace{4\baselineskip}\SourceLeaf{162}\HistoricalHead{157}{R}{GAUSS AN ENCKE.}
\noindent\hspace*{\parindent}Diess alles scheint bei \textsc{Sartorius}’ Fernrohr der Fall zu sein.

Ich finde in allen optischen Büchern die zweite Bedingung nirgends nur einmahl erwähnt. Der Grund mag sein, dass bei der gewöhnlichen Einrichtung der achromatischen Objective sie mit der ersten von selbst, wo nicht genau doch sehr nahe erfüllt wird, so dass man, was davon fehlt, nicht bemerkt. Aber meine theoretische Untersuchung ergibt, dass bei einer grossen Trennung der Kronglas und der Flintglaslinse die Erfüllung der zweiten Bedingung \textls[120]{unmöglich} wird. Nur wenn man \textls[120]{drei} Linsen anwendet, und auch die dritte wieder in angemessene beträchtliche Entfernung von der zweiten stellt, würde die Erfüllung der Bedingung möglich werden; ich zweifle aber, dass bei den dialytischen Fernröhren hierin principmässig verfahren ist.

Meine Bitte geht also dahin

1) mich zu unterrichten, ob Ihr Fernrohr ein angemessen grosses Gesichtsfeld hat, wie es Münchner bei ähnlicher Vergrösserung verstatten.

2) Ob Doppelsterne, die beide hell sind, also z. B. Castor in beträchtlicher Entfernung vom Centrum noch ganz rein erscheinen, im gleichen ob Planeten \textls[120]{entfernt vom Centrum}, farblos sind.

Sollten Sie mir über die dialytischen Fernröhre noch andere litterarische Quellen als die bemerkten nachweisen können, werde ich sehr dankbar dafür sein.

In meinen theoretischen Schlüssen weiss ich keinen Fehler zu finden; aber ich bescheide mich, dass man a priori zumahl beim Mangel aller numerischen Data nicht wohl urtheilen kann, in welchem Masse theoretische indicirte Fehler bei der Praxis fühlbar werden. Übrigens bitte ich, was ich von jenen theoretischen Untersuchungen bemerkt habe, vorerst nur wie eine \textls[120]{confidentielle} Mittheilung zu betrachten. Eine baldige Antwort, insofern das Wetter Ihnen eine Prüfung verstattet, würde mir sehr willkommen sein. . . .
\par\endgroup

%% ---- begin parts/dioptrik_letters15_17_163_165b.tex (inlined; the line after its last line continues the line that input it)
\par\begingroup
\par\Needspace{4\baselineskip}\SourceLeaf{163}\HistoricalHead{158}{L}{PHYSIK.\quad BRIEFWECHSEL.}
%% ---- begin parts/dioptrik_letter15_lenses.tex (inlined; the line after its last line continues the line that input it)
\GaussNewcommand{\DioptrikLetterFifteenDiagram}{%
\GaussFigure{o-029}{\begin{tikzpicture}[x=.005in,y=-.005in,line width=.55pt,line cap=round,line join=round]
\draw (42,71) .. controls (315,53) and (620,47) .. (870,33);
\draw (37,178) .. controls (315,179) and (620,188) .. (870,193);
\draw (870,33) .. controls (903,85) and (906,146) .. (870,193)
  .. controls (833,146) and (835,85) .. (870,33);
\draw (565,67) .. controls (578,100) and (581,143) .. (565,174)
  .. controls (549,145) and (548,100) .. (565,67);
\draw (671,66) -- (714,67) .. controls (705,97) and (705,139) .. (715,171)
  -- (670,170) .. controls (680,139) and (680,97) .. (671,66);
\draw (73,122) circle[radius=17];
\draw (132,122) circle[radius=17];
\node[anchor=west,font=\footnotesize\bfseries] at (88,244) {Objectiv-Linsen};
\node[anchor=west,font=\footnotesize\bfseries] at (784,244) {Ocular.};
\end{tikzpicture}}%
}

\par\Needspace{7\baselineskip}\begin{center}
[15.]\par\medskip
\textbf{\textsc{Gauss} an \textsc{Schumacher}.\quad Göttingen, 9. October 1840.}\par\medskip
\rule{.84\linewidth}{.4pt}\par\smallskip
{\footnotesize [Briefwechsel zwischen \textsc{Gauss} und \textsc{Schumacher} III, Altona 1861, S. 406, 407.]}\par\smallskip
\rule{.84\linewidth}{.4pt}
\end{center}\nopagebreak[4]
\noindent . . . . . . . . . . . . . . . . . . . . .\par
\noindent\hspace*{\parindent}Da ich eine Gelegenheit habe, ein dialytisches Fernrohr zu acquiriren, wenn ich, ohne es vorher gesehen zu haben (es ist noch in Wien), es übernehmen will, da der Besteller es jetzt nicht braucht, so würde mir angenehm sein, wenn Sie mir vorher von dem Ihrigen noch eine nähere Mittheilung machen wollen. Ich hatte bisher geglaubt, dass es nur zwei (von einander getrennte Linsen) habe, und theoretische Betrachtungen ergeben, dass dann das ganze Princip, nichts taugen würde, d. i. dass gar kein reiner Achromatismus dann möglich ist. Allein nach Einsicht eines übrigens höchst oberflächlichen Aufsatzes von \textsc{Jaquier} in \textsc{Baumgartners} Zeitschrift\ scheint es, dass immer 3 Objectivlinsen da sind. Dann ist allerdings Achromatismus möglich, wenn sie \textls[120]{alle drei} getrennt sind.
\begin{center}\DioptrikLetterFifteenDiagram\end{center}
\noindent\hspace*{\parindent}Aber nach der Beschreibung scheint es, dass die zweite und dritte Linse nahe bei einander stehen, und dann muss ich wieder den vollkommenen Achromatismus bezweifeln. Gründlich a priori urtheilen kann ich freilich nicht, ohne genaue quantitative Data über die drei Brennweiten der drei Linsen und die beiden Distanzen, und so erlaube ich mir kein Urtheil darüber, in wie fern die Unvollkommenheit, welche die Theorie andeutet, in der Ausübung noch fühlbar ist. Unbeschadet dieser Unvollkommenheit könnte ein solches Fernrohr Doppelsterne im \textls[120]{Centrum des Gesichtsfeldes} ganz vortrefflich zeigen, und doch den \textls[120]{andern} Bedingungen, welche man an ein Fernrohr macht, nicht genügen. Betrachten Sie also doch gefälligst einmahl z. B. Castor \textls[120]{weit vom Centrum} des Gesichtsfeldes, ob der Zwischenraum noch ganz rein erscheint?, oder ob ein Planet \textls[120]{weit vom Centrum} ganz \HistoricalHead{159}{R}{GAUSS, SCHUMACHER.}\SourceLeaf{164}farbenfrei erscheint. \textsc{Sartorius} hat ein dialytisches Fernrohr von \textsc{Plössl}, ich glaube für 570 fl. erhalten, womit er \textls[120]{gar nicht zufrieden} ist. Die Venus zeigte stark Farben und das Gesichtsfeld sei ganz ungebührlich klein, verhältnissmässig zu den vorhandenen Vergrösserungen. Beides würde mit den Mängeln, welche die Theorie andeutet (so weit es wie gesagt, ohne genaue quantitative Data möglich ist) übereinstimmen. . . . . . . .
\par\Needspace{12\baselineskip}\begin{center}
[16.]\par\medskip
\textbf{\textsc{Schumacher} an \textsc{Gauss}.\quad Altona, 12. October 1840.}\par\medskip
\rule{.80\linewidth}{.4pt}\par\smallskip
{\footnotesize \{Briefwechsel zwischen \textsc{Gauss} und \textsc{Schumacher} III, Altona 1861, S. 409.]}\par\smallskip
\rule{.80\linewidth}{.4pt}
\end{center}\nopagebreak[4]
\noindent \{. . . . . . . . . . . . . . . . . . . . .\par
\noindent\hspace*{\parindent}Mit den dialytischen Fernröhren ist es mir so gegangen. Ein kleines von etwa 57 Millimeter Öffnung, welches ich von \textsc{Plössl} erhielt, ist vortrefflich, und thut vielleicht etwas mehr als die \textsc{Fraunhofer}schen von $2\frac{1}{2}$ Fuss Brennweite\textsuperscript{*)}.\begingroup\GaussNewcommand{\thefootnote}{}\footnotetext{*) Es zeigt $\varepsilon$ Bootis scharf getrennt.}\endgroup\ Nachher verschrieb ich mir ein grösseres von 34 oder 37 Linien Öffnung (nach dem Preise wohl dasselbe, das \textsc{Sartorius} hat), das gar nicht gut ausfiel. 3 oder 4 kleinere, die ich für Freunde verschrieb, waren sehr mittelmässig, ebenso ein paar von derselben Grösse (57 Millimeter), die ich in Petersburg gesehen habe. Jetzt habe ich wieder eines derselben Gattung bekommen, das seit ein paar Jahren bestellt ist, aber für wen, weiss ich nicht mehr, und das in optischer Hinsicht \textls[120]{besser} als mein Fernrohr ist, obgleich die Metall-Arbeit daran schlechter ist. Ich habe gleich \textsc{Plössl} gefragt, für wen es sei, da ich in der langen Zeit die Bestellung vergessen habe. Seit 4 oder 5 Monaten warte ich vergebens auf Antwort, und glaube also es Jedem, der es wünscht, abgeben zu können. Wollen Sie durchaus ein dialytisches Fernrohr, so würde ich sehr zu \textls[120]{diesem} rathen. Der Preis ist 140 fl. Conventions-Münze (20 fl.-Fuss) und etwa 7 Mark für den Transport. Die beiden mittleren Linsen sind in allen \textsc{Plössl}schen Fernröhren fest verbunden, und sogar durch eine Mastix ähnliche Substanz an einander gekittet\textsuperscript{**)}.\begingroup\GaussNewcommand{\thefootnote}{}\footnotetext{**) Nach \textsc{Jacquins} mündlicher Äußerung.}\endgroup\ \textsc{Steinheil} \HistoricalHead{160}{L}{PHYSIK.\quad BRIEFWECHSEL.}\SourceLeaf{165}hatte hier ein Fernrohr, bei dem die Entfernung der mittleren Linsen sowohl unter sich, als von der Objectivlinse verändert werden konnte, und meinte, wenn ich recht erinnere, durch Bewegung der einen mittleren Linse die Aberration wegen der Kugelgestalt, durch Bewegung der andern mittleren Linse den Achromatismus corrigiren zu können. Die von Ihnen angegebene Probe habe ich wegen des ungünstigen Wetters noch nicht machen können, werde aber sogleich, wenn sie gemacht ist, darüber berichten.

Ein sehr kleines Gesichtsfeld haben alle dialytischen Fernrohre, die ich gesehen habe, wahrscheinlich um die Verzerrung des Bildes an den Gränzen nicht so merkbar zu machen. Alle haben \textls[120]{eine} einfache Objectivlinse, und in der Mitte \textls[120]{zwei} fest verbundene Linsen, an denen in allen Fällen nichts unter sich zu verändern ist. Bei einem einzigen Fernrohre war ihre Lage gegen die Objectivlinse durch 3 Schrauben, natürlich in engen Gränzen, zu ändern. . . . . . . .\}
\par\Needspace{7\baselineskip}\begin{center}
[17.]\par\medskip
\textbf{\textsc{Gauss} an \textsc{Gerling}.\quad Göttingen, 24. October 1840.}
\end{center}\nopagebreak[4]
\noindent . . . . . . . . . . . . . . . . . . . . .\par
\noindent\hspace*{\parindent}Theoretische Untersuchungen über die dialytischen Fernröhre scheinen mir zu ergeben, dass diese ganze Einrichtung nicht viel taugt. Es ist unmöglich, vollkommenen Achromatismus damit zu erreichen. \textls[120]{Nur im Centrum des Gesichtsfeldes} können die Bilder farbenfrei sein, nicht aber in beträchtlicher Entfernung vom Centrum. Daher scheint auch die Klage ihren Grund zu haben, dass diese Fernröhre ein ganz ungebührlich kleines Gesichtsfeld haben. In der That, bei grossen Gesichtsfeldern würde dieser der Theorie nach unvermeidliche Fehler gar zu merklich hervortreten. Ich selbst habe nie eins gesehen, vielleicht erhalte ich aber bald ein solches. . . . . . . . . .
\par\endgroup

%% ---- begin parts/dioptrik_letters18_21_165c_168.tex (inlined; the line after its last line continues the line that input it)
\par\begingroup
\HistoricalHead{160}{L}{PHYSIK.\quad BRIEFWECHSEL.}
%% ---- begin parts/dioptrik_letter21_symbols.tex (inlined; the line after its last line continues the line that input it)
\GaussNewcommand{\DioptrikCurrencyTwentyOne}{%
\GaussFigure{o-030}{
}}

\par\Needspace{7\baselineskip}\begin{center}
[18.]\par\medskip
\textbf{\textsc{Encke} an \textsc{Gauss}.\quad Berlin, 30. October 1840.}
\end{center}\nopagebreak[4]
\noindent \{. . . . . . . . . . . . . . . . . . . . .\par
\noindent\hspace*{\parindent}Über das dialytische Princip kenne ich nur eine Abhandlung von \textsc{Rogers} in den Memoirs der Astronomical Society of London, Vol. III, pag. 229: \textit{On} \HistoricalHead{161}{R}{GAUSS AN ENCKE.}\SourceLeaf{166}\textit{the construction of large achromatic telescopes}, by \textsc{Alexander Rogers}; Read Apr. 11. 1828. --- Es ist diese Abhandlung, welche eine Prioritätsfrage zwischen \textsc{Rogers} und \textsc{Plössl} hervorgerufen hat, welche wie ich glaube zu Gunsten des ersteren entschieden werden muss. Früher hatte ich gesucht, mich etwas mit der Theorie bekannt zu machen, und finde als Notiz bei \textsc{Rogers} Vorschlag beigeschrieben, dass entweder die Winkel, unter welchen die verschiedenfarbigen Strahlen zusammen kommen, oder die Punkte, in welchen sie die Axe schneiden, weiter von einander verschieden sind, als dass man ein gutes Resultat erwarten könnte. \textsc{Plössl} schiene mir durch mechanische Nachhilfe und Probiren der besten Entfernung, in welcher jedes Okular von der zusammengesetzten Linse zu stellen seyn mögte, diese Nachtheile praktisch so viel als möglich ausgeglichen zu haben. Es hat mich ungemein gefreut, dass Ihre Untersuchung ebenfalls Nachtheile der Construktion nachgewiesen hat. . . . . . . .\}
\par\Needspace{7\baselineskip}\begin{center}
[19.]\par\medskip
\textbf{\textsc{Gauss} an \textsc{Encke}.\quad Göttingen, 23. Dezember 1840.}
\end{center}\nopagebreak[4]
\noindent\hspace*{\parindent}Indem ich Ihnen, hochgeschätztester Freund, hieneben das dialytische Fernrohr mit dem verpflichtetsten Danke zurückschicke, muss ich zugleich um Verzeihung bitten, dass ich es so lange behalten. Schuld hat der Umstand, dass fast gleichzeitig mit dem Empfange ich von \textsc{Schumacher} die Nachricht erhielt, dass er ein ganz ähnliches (neues, schon vor 4 Jahren bestellt gewesenes aber nun disponibel gewordenes) an mich abgeschickt habe. Da sich dadurch die angenehme Gelegenheit eröffnete, zwei Instrumente neben einander zu vergleichen, und ich das Instrument täglich erwarten durfte, so ging in vergeblichem Warten ein Tag nach dem anderen hin. Hinterdrein hat sich nun gefunden, dass es erst lange bei dem Spediteur in Hamburg liegen geblieben ist und auf dem Transport durch Fracht fast 3 Wochen zugebracht hat; erst vor 8 Tagen ist es angekommen, und anfangs war es wegen mehrfach mangelhafter mechanischer Arbeit gar nicht zu gebrauchen. Letzteres ist nun redressirt, und so habe ich einige Vergleichungen, freilich nur auf der Erde, angestellt. Die Wirkung der terrestrischen Oculare zeigt sich an beiden Instrumenten so gleich, dass ich keinen Unterschied angeben kann. Die stärk\HistoricalFoot{XI\textsubscript{1}.}{21}\HistoricalHead{162}{L}{PHYSIK.\quad BRIEFWECHSEL.}\SourceLeaf{167}sten astronomischen Oculare hingegen zeigen einen, obwohl nicht grossen Unterschied zum Vortheil Ihres Instruments. Allein die stärksten Vergrösserungen sind nicht bei beiden Instrumenten dieselben; an dem Ihrigen hatte ich sie früher $=99$ gemessen (die schwächere 62); an dem andern habe ich sie noch nicht bestimmt, allein sie ist augenscheinlich kleiner, vielleicht so wie in \textsc{Plössls} Catalog angegeben wird, 85. Da die Gewinde der Oculareinsätze bei beiden Instrumenten beinahe gleich sind, so liess sich das Ocular des Ihrigen bequem in das andere Instrument einschrauben, und dann war nach meinem Schätzen die Wirkung ganz dieselbe, wie an dem Ihrigen. Ich habe die Absicht, jenes Instrument zu behalten, und ich denke dann künftig noch ein neues Ocular dazu machen zu lassen, da, so viel ich bis jetzt nach der Theorie beurtheilen kann, die \textsc{Plössl}schen nicht dieser gemäss combinirt sind. Ich meine, dass wenigstens für die schwächere Vergrösserung durch eine andere Ocularanordnung \textls[120]{ohne sonstigen Nachtheil} ein grösseres Gesichtsfeld sich erzielen lassen wird.

Was ich Ihnen früher geschrieben habe, nemlich dass das [durch] dialytisch angeordnete Objectivlinsen hervorgebrachte Bild farbenrein \textls[120]{nicht sein kann}, bleibt unumstösslich wahr; allein eine tiefer eindringende Theorie hat mich überzeugt, dass dieses durch die Oculargläser wieder aufgehoben werden [kann] und, worauf es doch am Ende allein ankommt, \textls[120]{im Auge} ein vollkommen farbenreines Bild möglich ist, während diess bei einem Objectiv der gewöhnlichen Einrichtung theoretisch unmöglich ist, wenigstens nicht möglich für mehr als Einen Oculareinsatz. Ich habe einige Bemerkungen darüber einer Abhandlung beigefügt, die der Societät übergeben und jetzt bereits unter der Presse ist;\ schon 2 Bogen [sind] gedruckt. Der Inhalt dieser Abhandlung bezieht sich auf eine mir seit 40---45 Jahren eigenthümliche Weise, die Elemente der Dioptrik zu behandeln, und wovon etwas zu publiciren ich bisher nur darum Abstand genommen hatte, weil mir der Gegenstand gar zu elementarisch schien. Indessen dürfte sie doch wohl nicht überflüssig sein, da die gewöhnliche Behandlungsweise dioptrischer Rechnungen einen Charakter von Ungenauigkeit, ich möchte sagen Rohheit hat, der den mathematischen Sinn sehr beleidigt. \textsc{Bessel} ist, deucht mir, der erste, der in dioptrische Versuche \HistoricalHead{163}{R}{GAUSS, ENCKE, GERLING.}\SourceLeaf{168}über schon fertige Linsengläser eine anständige Präcision zu bringen gesucht hat;\ nur muss man sich wundern, wie er in den Irrthum gerathen ist, als seien die Erscheinungen bei einem Objectiv von endlicher Dicke genau dieselben, wie sie bei einer im optischen Mittelpunkte des erstern befindlichen Linse von unendlich kleiner Dicke, von derselben Brennweite sein würden. In folge dieses Irrthums hat er eine ganz falsche Brennweite herausgebracht und ich würde mich nicht wundern, wenn der Fehler anstatt (nach seiner Schätzung) $\frac{1}{75000}$ zu sein, $\frac{1}{1500}$ betrüge. Ich muss Sie übrigens bitten, diese Mittheilung nur wie eine \textls[120]{bloss Ihnen vertraulich} gemachte zu betrachten.
\par\noindent . . . . . . . . . . . . . . . . . . . . .
\par\Needspace{7\baselineskip}\begin{center}
[20.]\par\medskip
\textbf{\textsc{Encke} an \textsc{Gauss}.\quad Berlin, 31. Dezember 1840.}
\end{center}\nopagebreak[4]
\noindent \{. . . . . . . . . . . . . . . . . . . . .\par
\noindent\hspace*{\parindent}Ihrer neuen Abhandlung über das dialytische Fernrohr sehe ich mit umso grösserem Verlangen entgegen, als Sie schon 1812 Ihre Unzufriedenheit mit der Behandlung solcher Aufgaben mir geäussert haben und ich so hoffen darf, dass auch auf diesem Felde wie auf jedem, welches Sie betreten, der neue und wahre Weg gezeigt werden wird. . . . . . . .\}
\par\Needspace{7\baselineskip}\begin{center}
[21.]\par\medskip
\textbf{\textsc{Gauss} an \textsc{Gerling}.\quad Göttingen, 12. Mai 1841.}
\end{center}\nopagebreak[4]
\noindent . . . . . . . . . . . . . . . . . . . . .\par
\noindent\hspace*{\parindent}Ich habe vorigen Winter ein kleines dialytisches Fernrohr angeschafft (Kosten cca. 100\,\DioptrikCurrencyTwentyOne) dessen leichte Handhabung und in seiner Art schon reines Bild mir bei \DioptrikMoonTwentyOne\ Betrachtungen viel Genuss macht. . . . . . . .
\par\endgroup

%% ---- begin parts/dioptrik_letter22_169_170a.tex (inlined; the line after its last line continues the line that input it)
\par\begingroup
\par\Needspace{14\baselineskip}\SourceLeaf{169}\HistoricalHead{164}{L}{PHYSIK.\quad BRIEFWECHSEL.}
%% ---- begin parts/dioptrik_letter22_rays.tex (inlined; the line after its last line continues the line that input it)
\GaussNewcommand{\DioptrikLetterTwentyTwoDiagram}{%
\GaussFigure{o-032}{\begin{tikzpicture}[x=.0058in,y=-.0058in,line width=.55pt,line cap=round,line join=round]
\draw (39,63) .. controls (20,91) and (22,130) .. (42,155)
 .. controls (61,130) and (59,94) .. (39,63);
\draw (39,63) -- (636,118) -- (770,130) -- (870,51);
\draw (42,155) -- (636,118) -- (759,110);
\draw (779,106) -- (869,34);
\draw (765,38) .. controls (749,60) and (748,105) .. (770,130)
 .. controls (786,104) and (782,65) .. (765,38);
\draw (632,62) -- (636,118);
\draw (615,74) -- (650,72);
\node[anchor=south,font=\small] at (39,62) {$C$};
\node[anchor=north,font=\small] at (42,156) {$D$};
\node[anchor=south,font=\small] at (631,61) {$A$};
\node[anchor=north,font=\small] at (638,120) {$B$};
\node[anchor=south,font=\small] at (765,37) {$E$};
\node[font=\small] at (113,106) {$2$};
\node[font=\small] at (705,90) {$1$};
\node[font=\small] at (820,87) {$3$};
\end{tikzpicture}}%
}

\par\Needspace{7\baselineskip}\begin{center}
[22.]\par\medskip
\textbf{\textsc{Gauss} an \textsc{Schumacher}.\quad Göttingen, 27. Junius 1846.}\par\medskip
\rule{.82\linewidth}{.4pt}\par\smallskip
{\footnotesize [Briefwechsel zwischen \textsc{Gauss} und \textsc{Schumacher} V, Altona 1863, S. 170.]}\par\smallskip
\rule{.82\linewidth}{.4pt}
\end{center}\nopagebreak[4]
\noindent . . . . . . . . . . . . . . . . . . . . .\par
\noindent\hspace*{\parindent}Ich will jedoch eine Bemerkung mittheilen, die sich mir bei Gelegenheit meines diesmahligen Vortrags dargeboten hat; ich habe zwar jetzt nicht Zeit gehabt in dem \textsc{Piper}schen Manuscript\ die betreffende Stelle aufzusuchen, erinnere mich aber, dass Sie in einem früheren Briefe des Gegenstandes, als in dem Manuscript vorkommend, erwähnt haben.

Es ist der Satz, dass beim Gebrauch der Fernröhre der Kurzsichtige gegen den Weitsichtigen im Vortheil sei, weil er eine stärkere Vergrösserung geniesse. Sie bemerkten sehr richtig, dass die \textsc{Galilei}schen Fernröhre auszunehmen seien, wo das Gegentheil gelte, welche Fernröhre ich auch von meinem Vortrage von vorne herein ganz ausgeschlossen hatte. Aber die nähere Prüfung, die ich diesmahl angestellt habe, zeigt, dass jener Satz auch bei astronomischen Fernröhren unrichtig, oder wenn Sie lieber wollen, dass er nur bedingungsweise richtig ist. Die Sache ist wirklich etwas captiös, und Ihnen daher vielleicht interessant, wenn ich etwas dabei verweile. Es ist ganz richtig, dass beim Betrachten eines \textls[120]{Objects} durch eine Loupe der Kurzsichtige im Vortheil vor dem Weitsichtigen ist, indem er mit der Loupe näher kommen kann und dadurch sich eine stärkere Vergrösserung verschafft. Bei dem astronomischen Fernrohr ist das Ocularglas eine Loupe, wodurch man das vom Objective dargestellte Bild betrachtet, und der Kurzsichtige bringt die Loupe dem Object (diesem Bilde) bekanntermaassen näher. Scheint daher meine frühere Behauptung nicht absolut richtig zu sein?

Sie ist es dennoch nicht.
\begin{center}\DioptrikLetterTwentyTwoDiagram\end{center}
\noindent\hspace*{\parindent}Es sei $CD$ das Objectiv, $AB$ das Bild eines Gegenstandes, $E$ das Ocular. \HistoricalHead{165}{R}{GAUSS AN SCHUMACHER UND OLBERS.}\SourceLeaf{170}Ich sage nun, es ist nicht einerlei, ob $AB$ ein wirkliches Object ist, oder ein durch $CD$ effectuirtes Bild. Im ersten Fall schickt jeder Punkt von $AB$ z. B. \textls[120]{nach allen} Seiten Strahlen aus, im zweiten \textls[120]{bloss innerhalb} des kegelförmigen Raumes 1, der dieselbe Öffnung hat, wie der kegelförmige Raum $BCD=2$. Jene Strahlen füllen nach dem Durchgange durch $E$ einen beschränkten Raum 3 cylindrisch für weitsichtige Augen, conisch (eventuell herkommend von einer Spitze, für mich z. B. 5 Zoll entfernt) [für kurzsichtige], und da wo die Axe dieses Cylinders oder Kegels die Axe des Fernrohrs trifft, soll das Auge stehen, um alle Strahlen am besten aufzufangen. Man nennt das den Ort des Auges. Dieser Ort des Auges liegt nun (wie eine genauere Untersuchung zeigt) etwas weniges entfernter von dem Ocular bei der Stellung für ein kurzsichtiges Auge, als bei der für ein weitsichtiges, und durch diesen Umstand wird die grössere Annäherung des Oculars gegen das vom Object formirte Bild, die der Kurzsichtige anwendet, \textls[120]{mehr} als compensirt, so dass der Kurzsichtige, falls er sein Auge wirklich genau an den für sein Auge gültigen Ort bringt, allerdings eine etwas schwächere Vergrösserung hat, als der Fernsichtige. . . . . . . .
\par\endgroup

%% ---- begin parts/dioptrik_letter23_170b_171.tex (inlined; the line after its last line continues the line that input it)
\par\begingroup
\HistoricalHead{165}{R}{GAUSS AN SCHUMACHER UND OLBERS.}
\par\Needspace{7\baselineskip}\begin{center}
[23.]\par\medskip
\textbf{\textsc{Gauss} an \textsc{Olbers}.\quad Göttingen, 25. Januar 1832.}\par\medskip
\rule{.78\linewidth}{.4pt}\par\smallskip
{\footnotesize [\textsc{Wilhelm Olbers}, Sein Leben und seine Werke II, 2, 1900, S. 581.]}\par\smallskip
\rule{.78\linewidth}{.4pt}
\end{center}\nopagebreak[4]
\noindent . . . . . . . . . . . . . . . . . . . . .\par
\noindent\hspace*{\parindent}Sie haben vielleicht vor einiger Zeit in den G. G. A.\ gesehen, dass der Preis auf verbesserte Photometer nicht hat zuerkannt werden können, wenn gleich zwei Abhandlungen eingegangen waren. Die zweite, deren Verfasser sich übrigens fast mit Gewissheit errathen liess, enthält manches Eigenthümliche, auch einen Vorschlag, der auf einer an sich sehr sinnreichen Idee beruht, die ich aber bei näherer Prüfung nicht stichhaltig gefunden habe. Übrigens kann ich nicht leugnen, dass mir scheint, alle Methoden, die sich darauf gründen, dass man das Licht so lange schwächt, bis es einem gegebnen Auge verschwindet, könnten nur sehr rohe Resultate geben; jedenfalls sollte \HistoricalHead{166}{L}{PHYSIK.\quad BRIEFWECHSEL.}\SourceLeaf{171}man damit anfangen zu prüfen, welche Übereinstimmung unter sich sie geben, und zwar nicht an 3 oder 6 Messungen, sondern an einigen Hunderten. Ich bin geneigt zu glauben, dass allemahl, wo das kleinste sichtbare Licht die Einheit abgeben soll, Ungewissheiten von 30 oder mehreren p[ro] c[ent] nicht zu vermeiden sein werden.

Ich habe mir eine Methode ausgesonnen, die auf ein anderes Princip sich stützt, wo nemlich das Auge über nichts als über Gleichheit oder Ungleichheit zweier Gegenstände, die es immer nebeneinander im Gesichtsfelde des Fernrohres sieht, zu urtheilen hat, und Freund \textsc{Gerling} die Hauptideen mitgetheilt. Ich hoffe, er wird sein grosses practisches Talent dazu anwenden, diese Idee auszuführen. Übrigens wissen Sie, dass (auf meine Veranlassung) die Aufgabe noch einmahl wiederholt ist. . . . . . . . . . . . . . . . . . . . .

Ich komme noch einmahl auf das Photometrische zurück. Ich vermuthe, dass das Urtheil über gleiche? oder ungleiche? Helligkeit einer ziemlich grossen Schärfe fähig sein wird, wenigstens einer grösseren, als irgend ein anderes Verfahren, sobald die Gegenstände nicht sehr ungleiche Färbung haben. Im entgegengesetzten Fall, z. B. wenn roth mit grün verglichen werden soll, wird dies freilich wegfallen. Ich habe indess eigentlich keinen recht deutlichen Begriff, \textls[120]{was} eigentlich gleiche Helligkeit hier bedeuten soll. Bei gleichen Farben schaut man das unmittelbar an; aber ungleiche können als Empfindungen in Rücksicht auf Gleichheit der Helligkeit im Grunde kaum verglichen werden. Am Ende bleibt da wohl gar nichts anderes übrig, als dass ein rother Stern und ein grüner Stern für gleich hell gelten, wenn einerlei aliquoter Theil die Grenze des Empfindbaren ist. Etwas ähnliches gilt dann von der specifischen Helligkeit ungleich gefärbter Flächen, wo das Princip auch schon von \textsc{Newton} gebraucht ist. Bei der astronomischen Anwendung möchte indessen daran nicht \textls[120]{so sehr viel} liegen, da doch die sehr abweichend gefärbten Sterne nur seltenere Ausnahmen sind. Aber darin mag wol viel subjectives liegen. Vielleicht wären Augen möglich, wenn auch nicht menschliche, für die das violette Licht (nach jenem Begriff) viel heller wäre als das gelbe. Doch verzeihen Sie, lieber \textsc{Olbers}, meine unreifen Zweifel, da Sie selbst aus diesen Gegenständen viel mehr Studium gemacht haben als ich. . . . . . . .
\par\endgroup

%% ---- begin parts/dioptrik_letter24_172_173a.tex (inlined; the line after its last line continues the line that input it)
\par\begingroup
\par\Needspace{10\baselineskip}\SourceLeaf{172}\HistoricalHead{167}{R}{GAUSS AN OLBERS.}
\begin{center}
[24.]\par\medskip
\textbf{\textsc{Gauss} an \textsc{Olbers}.\quad Göttingen, 18. Februar 1832.}\par\medskip
\rule{.78\linewidth}{.4pt}\par\smallskip
{\footnotesize [\textsc{Wilhelm Olbers}, Sein Leben und seine Werke II, 2, 1900, S. 584.]}\par\smallskip
\rule{.78\linewidth}{.4pt}
\end{center}\nopagebreak[4]
\noindent . . . . . . . . . . . . . . . . . . . . . .\par
\noindent\hspace*{\parindent}Vielleicht macht es Ihnen eine kleine Zerstreung, wenn ich Ihnen meine Grundidee zu einem Photometer, wie ich sie \textsc{Gerling} angegeben habe, anzeige. Denken Sie sich einen Spiegelsextanten mit der Modification, dass der kleine Spiegel gar nicht belegt ist, sondern bloss von seinen Glasflächen reflectirt, beide Spiegel aber \textls[120]{reichlich} so gross wie das Objectiv des Fernrohres, der grosse auch so breit, wie es für die äussersten Fälle der Winkeldistanz zwischen zwei zu vergleichenden Sternen nöthig ist, damit \textls[120]{jeder} Punkt des Objectivs Licht bekomme. Man stellt den Sextanten so, als wollte man jene Distanz messen, so dass beide Bilder nahe beieinander erscheinen. Die ursprünglichen Lichtintensitäten der Sterne $A,B$ seien $a$ und $b$, die Intensität des Lichtes der Bilder $\alpha a,\,\beta b$, wo $\alpha$ und $\beta$ von der Öffnung des Objectivs, der unvollkommenen Durchsichtigkeit der Gläser abhängen, $\beta$ ausserdem auch noch von der Angulardistanz der Sterne. Jenseits des kleinen Spiegels ist aber noch eine Vorrichtung angebracht, vermöge der man das direct gesehene Licht auf einen beliebigen Bruch $=\mu$ reduciren kann, indem man statt des vollen Objectivs nur einen Sektor $=\mu\times360^{0}$ Licht verstattet. Diess $\mu$ bestimmt man so, dass beide Bilder gleich hell erscheinen; man hat also
\[
\mu\alpha a=\beta b.
\]
\noindent Jetzt macht man einen zweiten Versuch, indem man den Sextanten umkehrt und also den vorher direct gesehenen Stern reflectirt sieht. In diesem zweiten Versuch trete $\mu'$ an die Stelle von $\mu$. Man hat also
\[
\mu'\alpha b=\beta a.
\]
\noindent War ursprünglich $a=b$, so wird man nothwendig $\mu'=\mu$ finden und vice versa; sind aber $a,b$ ungleich, so hat man
\[
a:b=\beta:\mu\alpha=\mu'\alpha:\beta=\sqrt{\mu'}:\sqrt{\mu}.
\]
\noindent Zugleich wird immer $\mu\mu'=\frac{\beta\beta}{\alpha\alpha}$ eine bloss von der Angulardistanz abhängige \HistoricalHead{168}{L}{PHYSIK.\quad BRIEFWECHSEL.}\SourceLeaf{173}Grösse sein, über die man aus vielen Versuchen das Gesetz ausfindig machen kann; nachdem dies gefunden ist, werden auch einseitige Messungen ein Resultat geben. Dies ist die eigentlich mathematische Grundidee; es versteht sich, dass an die Stelle eines grossen Sextanten mit kleinem Fernrohr hier ein grosses Fernrohr mit kleinem Sextanten (nur um die Sterne bequem zugleich ins Gesichtsfeld bringen zu können) treten muss. . . . . . . . . . . . .
\par\endgroup

%% ---- begin parts/photometer_appendix_173b_175.tex (inlined; the line after its last line continues the line that input it)
\par\begingroup
\HistoricalHead{168}{L}{PHYSIK.\quad BRIEFWECHSEL.}
\par\Needspace{12\baselineskip}\begin{center}
\textbf{Anhang zu [23.].}\par\medskip
\textbf{\textls[80]{[Preisaufgabe der Königlichen Gesellschaft der Wissenschaften.]}}\par\medskip
\rule{.76\linewidth}{.4pt}\par\smallskip
{\footnotesize Göttingische Gelehrte Anzeigen 1831, 196. Stück, S. 1947---1949.}\par\smallskip
\rule{.76\linewidth}{.4pt}
\end{center}
\noindent\hspace*{\parindent}Für den November d. J. [1831] war von der \textls[120]{mathematischen} Classe der Hauptpreis auf die Beantwortung der Aufgabe gesetzt:
\par\noindent . . . . . . . . . . . . . . . . . . . . .\par
\noindent\hspace*{\parindent}In der praktischen Astronomie mangelt es noch immer an einem Mittel zur sichern Bestimmung der Lichtstärke der Himmelskörper, und die früher zu diesem Zwecke in Vorschlag gebrachten Vorrichtungen haben sich in der Anwendung wenig brauchbar gezeigt.

Da es jedoch von vielfachem und grossem Nutzen seyn würde, die verschiedenen Abstufungen des Sternenlichtes und die darin statt findenden Veränderungen mit Sicherheit und Leichtigkeit beurtheilen zu können:
\par\begingroup\leftskip=\parindent\parindent=0pt
\noindent so wünscht die Königliche Societät neue, durch vollständige Beschreibungen erläuterte Vorschläge zu solchen auf photometrischen Grundsätzen beruhenden Vorrichtungen zu erhalten, mittelst welcher die verschiedenen Grade des Lichts der Fixsterne mit Sicherheit, Gleichförmigkeit und Leichtigkeit beurtheilt und festgestellt werden können, und deren Leistungen aus einer ausführlichen Darlegung der Resultate, die aus ihrer Anwendung auf Sterne von den verschiedensten Grössen erhalten worden sind, sich erkennen und beurtheilen lassen.\par\endgroup
\noindent Es waren darauf zwey Concurrenzschriften mit den Denksprüchen\par
\noindent\hspace*{\parindent}\begin{tabular}{@{}l@{\quad}l@{}}
No. 1.&Errare humanum est;\\
No. 2.&Per aspera ad astra
\end{tabular}\par
\noindent bezeichnet eingegangen.
\par\Needspace{4\baselineskip}\SourceLeaf{174}\HistoricalHead{169}{R}{PREISAUFGABE ÜBER PHOTOMETER.}
\noindent\hspace*{\parindent}Der Verfasser der ersten Abhandlung legt zuerst das Prinzip dar, nach welchem allein, seiner Meinung zufolge, dass Verhältniss der Lichtstärke der Himmelskörper bestimmt werden könne, gibt hierauf eine ausführliche, durch Abbildungen erläuterte Beschreibung einer Vorrichtung, mittelst welcher jenes Verhältniss sich werde festsetzen lassen, und zählt zuletzt die mancherley wichtigen Vortheile auf, welche die Astronomie und Physik von einer sichern und wichtigen Photometrie zu erwarten haben. --- Die in Vorschlag gebrachte Vorrichtung kommt im Wesentlichen mit dem seit vielen Jahren bereits bekannten \textsc{Köhler}schen Photometer ganz überein, dessen unmittelbare Anwendung nicht sehr brauchbar befunden worden ist, und unterscheidet sich von diesem nur durch einen künstlichern Mechanismus. Ob der Verfasser aber eine solche Vorrichtung wirklich ausgeführt, und ihre Leistungen bey den verschiedenen Lichtabstufungen der Sterne untersucht habe, geht aus der Abhandlung nicht hervor, indem darin überall keine Erfahrungen und Beobachtungen angeführt worden sind, aus welchen sich solche erkennen liessen. Da also diese Abhandlung die beiden Hauptbedingungen der Aufgabe unberücksichtiget gelassen hat, so konnte ihr der Preis nicht zuerkannt werden.

Der Verfasser der zweyten Concurrenzschrift hat dagegen beide Forderungen zu erfüllen gestrebt, indem er nicht nur das Lichtverhältniss auf eine neue, noch nicht versuchte, sinnreiche Art mittelst einer ganz einfachen, im Modell beygefügten, Vorrichtung zu bestimmen vorschlägt, sondern auch ihre Anwendbarkeit auf Sterne von ganz verschiedener Grösse durch das aus einer Reihe wirklich angestellter Beobachtungen erhaltene Resultat darzulegen sucht. Da aber theils diese Versuche zu wenig zahlreich und mannigfaltig sind, als dass dadurch schon eine Bürgschaft für die Richtigkeit der Resultate gewonnen wäre, auch eine eigentliche Theorie dieses Apparats, welche hier wesentlich und nothwendig ist, gänzlich vermisst wird: so konnte die Königl. Societät dieser Abhandlung in ihrer gegenwärtigen Gestalt den Preis nicht zuerkennen. In der Überzeugung jedoch, dass der Verfasser dieser Abhandlung, welcher Originalität, practischen Sinn und viele mechanische Anstelligkeit an den Tag legt, seinen Ideen mehr Vollendung gegeben, und die Anwendbarkeit des sinnreich gewählten Apparats durch zahlreichere Versuche mehr begründet haben würde, wenn die von ihm angeführten Hindernisse seine Musse zu diesen Untersuchungen weniger beschränkt hätten, findet die Kön. Societät \HistoricalFoot{XI\textsubscript{1}.}{22}\HistoricalHead{170}{L}{PHYSIK.\quad BRIEFWECHSEL.}\SourceLeaf{175}sich um so mehr bewogen, die Gelegenheit zur weitern Ausbildung derselben durch eine wiederholte Aufstellung dieser Preisfrage darzubieten, da sie die Hoffnung hegen darf, dass dadurch noch mehrere Mitbewerber veranlasst werden könnten, dieser der Wissenschaft so vielfachen Nutzen versprechenden Aufgabe ihre Untersuchungen zu widmen. Sie stellet daher diese Frage: »Über die Bestimmung der Lichtstärke der Himmelskörper« noch einmal für den November 1834 auf.\ . . . . . . . .
\par\nobreak\smallskip\nopagebreak[4]\begin{center}\rule{.24\linewidth}{.4pt}\end{center}
\par\endgroup

%% ---- begin parts/acoustics_weber_176_177.tex (inlined; the line after its last line continues the line that input it)
\par\begingroup
\par\Needspace{13\baselineskip}\pdfbookmark[0]{VERMISCHTES ZUR PHYSIK.}{orig-div-176-0}\hypertarget{orig-div-176-0}{}\zlabel{orig-div-176-0}\SourceLeaf{176}\NoSourceHead
\begin{center}
\textbf{\Large VERMISCHTES ZUR PHYSIK.}\par\bigskip
\textbf{\large [ZUR AKUSTIK.]}\par\bigskip
\textbf{\large\textls[120]{BRIEFWECHSEL.}}\par\bigskip
\textbf{\textsc{Gauss} an \textsc{W. Weber}.}
\end{center}\nopagebreak[4]
\noindent\hspace*{2\parindent}Wohlgeborner Herr\par
\noindent\hspace*{2\parindent}Hochzuverehrender Herr Professor

Ihr gütiges Schreiben nebst Ihren schätzbaren akustischen Abhandlungen erhielt ich zu einer Zeit, wo die Überhäufung mit Geschäften mich nöthigte, letztere einstweilen bei Seite zu legen, und mir ihre Lectüre auf eine etwas freiere Zeit vorzubehalten. Gegenwärtig sind wenigstens die Ferien — oder in Beziehung auf mich richtiger, ist die Zeit der Ferien — eingetreten. Ich habe Ihre Aufsätze zur Hand genommen; allein wie lebhaft mich auch die Originalität Ihrer Arbeiten interessirt hat, bin ich doch bald gewahr geworden, dass sie zu einer gründlichen Beurtheilung des reichhaltigen Inhalts durchaus eine nachhaltigere Beschäftigung erfordern und verdienen, als mir gegenwärtig vergönnt ist, ihnen widmen zu können. Ich darf es aber nicht länger verschieben, Ihnen für die gewogentliche Mittheilung meinen ergebensten Dank und zugleich meine Freude zu bezeugen, dass Sie sich dieser interessanten Untersuchungen mit so viel Eifer als Erfolg widmen.

Ich bin immer der Meinung gewesen, dass die Akustik zu denjenigen Theilen der mathematischen Physik gehört, wo noch die allerglänzendsten \HistoricalFoot{}{22\textsuperscript{*}}\HistoricalHead{172}{L}{PHYSIK.\quad BRIEFWECHSEL.}\SourceLeaf{177}Fortschritte zu machen sind. In der That handelt es sich dabei bloss um räumliche und Zeit-Relationen und der Gegenstand sollte also ganz der Mathematik unterwürfig gemacht werden können; und doch wie wenig, wie äusserst wenig wissen wir noch! Bei den dem Anscheine nach gemeinsten Dingen wissen wir noch gar nicht einmahl, wie wir sie angreifen sollen. Alle unsere bisherigen Untersuchungen beschränken sich 1) auf die Geschwindigkeit der Fortpflanzung und 2) auf die Dicke der Schallwellen; von dem Verhältniss dieser beiden Grössen hängt die Höhe der Töne ab. Aber das Unterscheidende, Eigenthümliche der Töne, was in einigen Fällen durch das Wort timbre bezeichnet wird, aber am wunderbarsten in den sogenannten articulirten Tönen sich äussert, dies ist, insofern mathematisch klare Einsicht gefordert wird, bis jetzt eine völlige terra incognita. Es scheint, dass dies nur von der Gestalt der Schallwellen abhängen kann. Welch ein unermessliches Feld liegt hier noch vor uns. Ich bin überzeugt, dass der menschliche Geist es einst öffnen, und hier dieselbe Klarheit schaffen wird, die den optischen Wissenschaften gegeben ist. Man sollte selbst glauben, dass für den, welcher lebendigen Eifer, mathematische Kraft, Anstelligkeit zu Versuchen und hinreichende Musse vereinigte, es so gar schwer nicht werden könnte, in diese Dunkelheit das erste Licht zu bringen. Es handelt sich nur darum, zu lehren, welches die specifischen Unterschiede für verschiedene Töne sind, nicht im schallgebenden Körper und nicht im Ohr, sondern in dem elastischen Medium zwischen beiden. In Beziehung auf den schallgebenden Körper ist für diesen Gegenstand durch \textsc{von Kempelens} genialisches Werk\ schon so sehr viel vorgearbeitet, dass man sich wundern muss, dass wir seitdem (seit 40 Jahren) noch nichts weiter gekommen sind. Herzlich wünsche ich, dass es Ihnen vorbehalten sein möge, hierin eine neue Bahn zu brechen.

Unter Versicherung meiner aufrichtigsten Hochachtung empfehle ich mich Ihrem freundschaftlichen Andenken
\par\medskip
\noindent\hspace*{\parindent}Göttingen den 2. April 1830.\hfill\begin{tabular}[t]{@{}c@{}}ganz ergebenst\\C. F. \textsc{Gauss}.\end{tabular}\hspace*{\parindent}
\par\nobreak\smallskip\nopagebreak[4]\begin{center}\rule{.25\linewidth}{.4pt}\end{center}
\par\endgroup

%% ---- begin parts/electric_magnetic_letter1_178.tex (inlined; the line after its last line continues the line that input it)
\par\begingroup
\par\Needspace{13\baselineskip}\SourceLeaf{178}\NoSourceHead
\begin{center}
\textbf{\Large [ELEKTRIZITÄT UND MAGNETISMUS.]}\par\bigskip
\textbf{\large\textls[120]{BRIEFWECHSEL.}}\par\bigskip
[1.]\par\medskip
\textbf{\textsc{Gauss} an \textsc{W. Weber}.}
\end{center}\nopagebreak[4]
\noindent\hspace*{\parindent}Wollen Sie, lieber \textsc{Weber}, einmahl versuchen, ob Sie eine telegraphische Probe, die ich 5 Minuten nach dem Uhrzeichen anfangen will, lesen können? Hier der Schlüssel:
\[
\GaussNewcommand{\arraystretch}{1.2}\setlength{\arraycolsep}{12pt}
\begin{array}{c||c|c|c|c|c|c}
\hline\hline
{}&-3&-2&-1&+1&+2&+3\\
\hline\hline
-3&y&=&w&f&=&=\\
-2&-&h&a&s&b&-\\
-1&k&d&e&i&g&p\\
+1&v&o&n&r&l&q\\
+2&-&c&t&u&m&-\\
+3&-&-&x&z&-&-
\end{array}
\]
\noindent Die offenen Stellen können für die Ziffern und etwa den Schlusspunkt reservirt bleiben. Es ist also z. B. $x=+3-1$, d. i. drei positive und nach einer kleinen Pause von etwa 4 Secunden Ein negativer Stoss. Positiv und negativ verstehe ich nach dem Magnetometer der Sternwarte; ob der Ihrige damit conform ist, oder ob Sie sämtliche Zeichen entgegengesetzt rechnen müssen, erkennen Sie an dem heutigen Uhrzeichen, welches in der Sprache der Sternwarte $+$ sein soll.
\par\medskip
\noindent\hspace*{\parindent}[Göttingen] 16. Jul. 1835.\hfill\begin{tabular}[t]{@{}l@{}}Von Herzen\\\hspace*{4em}Ihr G[\textsc{auss}.]\end{tabular}\hspace*{\parindent}
\par\Needspace{4\baselineskip}\SourceLeaf{179}\HistoricalHead{174}{L}{PHYSIK.\quad BRIEFWECHSEL.}
\noindent\hspace*{\parindent}Wenn Sie die Phrase nicht bis zu Ende gut lesen können, so wird glaube ich die Schuld nur an der kurzen Schwingungsdauer Ihrer Nadel liegen, die deshalb bald in bedeutende Bewegung kommen muss, wenn ich auch die Stösse so kurz, wie es die Einrichtung hier bis jetzt nur verstattet, gebe. Braucht man erst sehr schwere Nadeln, deren Schwingungsdauer etwa 1 Minute beträgt, so wird, hoffe ich, diese Methode nichts zu wünschen übrig lassen, und [es werden] in Einer Minute füglich 4 Buchstaben übermacht werden können.
\par\endgroup

%% ---- begin parts/electric_magnetic_letters2_3_179b_182.tex (inlined; the line after its last line continues the line that input it)
\par\begingroup
\HistoricalHead{174}{L}{PHYSIK.\quad BRIEFWECHSEL.}
%% ---- begin parts/electric_magnetic_letter3_figures.tex (inlined; the line after its last line continues the line that input it)
\GaussNewcommand{\EMThreeFigOne}{%
\begin{center}
\GaussFigure{o-033}{\begin{tikzpicture}[x=1cm,y=1cm,line width=.55pt]
\draw (0,0) circle (.48);\draw (-.48,0)--(.48,0);
\node at (0,.80){1};\node at (0,.23){$-$};\node at (0,-.23){$+$};
\draw (.56,.36) .. controls (.67,.18) and (.68,.02) .. (.65,-.11);
\draw (.60,.00)--(.65,-.11)--(.71,-.02);
\draw (2.6,0) circle (.48);\node at (2.6,.80){2};\node at (2.6,0){$+$};
\draw (5.2,0) circle (.48);\draw (4.72,0)--(5.68,0);
\node at (5.2,.80){3};\draw (5.2,.26) circle (.085);\node at (5.2,-.23){$+$};
\draw (4.66,.36) .. controls (4.54,.18) and (4.53,.02) .. (4.57,-.11);
\draw (4.51,-.02)--(4.57,-.11)--(4.62,.00);
\end{tikzpicture}}\par\smallskip\textbf{Figur 1.}
\end{center}}
\GaussNewcommand{\EMThreeFigTwo}{%
\begin{center}
\GaussFigure{o-034}{\begin{tikzpicture}[x=1cm,y=1cm,line width=.55pt]
\draw (0,0) circle (.35);\draw (-.35,0)--(.35,0);
\node at (0,.17){$-$};\node at (0,-.17){$+$};
\draw (2.6,0) circle (.7);\draw (2.6,-.7)--(2.6,.7);
\node at (2.25,0){$+$};\node at (2.95,0){$-$};
\end{tikzpicture}}\par\smallskip\textbf{Figur 2.}
\end{center}}
\GaussNewcommand{\EMThreeFigThree}{%
\begin{center}
\GaussFigure{o-035}{\begin{tikzpicture}[x=1cm,y=1cm,line width=.55pt]
\draw (-.08,.28)--(-.08,.82)
 .. controls (-.43,.88) and (-.57,1.27) .. (-.34,1.55)
 .. controls (-.16,1.79) and (.19,1.79) .. (.36,1.54)
 .. controls (.56,1.25) and (.41,.88) .. (.08,.82)
 --(.08,.28)
 .. controls (.43,.21) and (.57,-.15) .. (.34,-.42)
 .. controls (.15,-.66) and (-.18,-.66) .. (-.35,-.42)
 .. controls (-.55,-.13) and (-.42,.21) .. cycle;
\node at (0,1.25){$-$};\node at (0,-.16){$+$};
\node[below] at (0,-.64){\textbf{Aufriß.}};
\draw (2.47,1.68)--(2.73,1.68)--(2.73,.82)--(2.66,.82)--(2.66,.28)--(2.73,.28)--(2.73,-.57)--(2.47,-.57)--(2.47,.28)--(2.54,.28)--(2.54,.82)--(2.47,.82)--cycle;
\node at (2.6,1.25){$-$};\node at (2.6,-.16){$+$};
\node[below] at (2.6,-.64){\textbf{Grundriß.}};
\draw (5.2,.55) circle (.68);\node at (5.2,.55){$+$};
\end{tikzpicture}}\par\smallskip\textbf{Figur 3.}
\end{center}}

\par\Needspace{7\baselineskip}\begin{center}
[2.]\par\medskip
\textbf{\textsc{Gauss} an \textsc{W. Weber}.}
\end{center}\nopagebreak[4]
\noindent . . . . . . . . . . . . . . . . . . . . .\par
\noindent\hspace*{\parindent}Vor einigen Tagen habe ich noch einmahl versucht, Kohle in die galvanische Kette zu bringen. Meine alten (20 Jahre alten) Kohlen leiteten gar nicht, während frisch ausgeglühete Kohlen einen vergleichungsweise gegen die 13000 Fuss lange Drahtkette (Multiplicator u. Indicator $6000+7000$) nur \textls[120]{kleinen} Widerstand darboten. Was mir aber besonders merkwürdig war, ist, dass \textls[120]{pulverisirte} Kohlen (frische) in einer breiten und dünnen Schicht zwischen zwei Metallplatten \textls[120]{gar nicht} leiten wollten. Ich weiss nicht, ob diess auch schon von andern bemerkt ist.

Erfreuen Sie, geliebter \textsc{Weber}, mich bald mit einem Briefe, am liebsten, mit der Nachricht Ihrer baldigen Rückkehr.
\par\medskip
\noindent\hspace*{\parindent}G[öttingen] den 10. Julius 1838.\hfill Ihr treuer C. F. G.\hspace*{\parindent}
\par\Needspace{7\baselineskip}\begin{center}
[3.]\par\medskip
\textbf{\textsc{Gauss} an \textsc{W. Weber}.}
\end{center}\nopagebreak[4]
\noindent\hspace*{\parindent}Die beiden für das Leipziger magnetische Observatorium und für Sie, mein theuerster Freund, bestimmten Exemplare der \textit{Observations etc.} sind mir nebst vielen andern zu vertheilenden, auf dem nicht ganz geraden Wege über Hamburg—Berlin—Leipzig von \textsc{Sabine} schon vor mehreren Wochen zugesandt: ich hatte bisher immer auf eine Gelegenheit zur Beförderung nach Leipzig gehofft, die sich aber nicht hat finden wollen.
\par\Needspace{4\baselineskip}\SourceLeaf{180}\HistoricalHead{175}{R}{GAUSS AN W. WEBER.}
\noindent\hspace*{\parindent}Ihr Versuch, wodurch Sie die electrische Ungleichheit des Zinks und Kupfers direct erkennbar und messbar machen, hat mich sehr interessirt, und ich bin geneigt zu glauben, dass er der Anfangspunkt zu höchst wichtigen Fortschritten in dieser Lehre werden könnte. Ich fühle dabei aufs neue schmerzlichst, wie schön es gewesen sein würde, wenn ich mit Ihnen zusammen in diesem Felde hätte arbeiten können.

Rechnungen über die Vertheilung der Elektricität auf Ihrer zwei-metalligen Kugel lassen sich noch gar nicht machen, da es noch am Besten fehlt, nemlich an dem \textls[120]{präcisen} physikalischen Princip, wovon die Rechnungen ausgehen müssen. Diesem Princip vor allem müsste man auf die Spur zu kommen suchen; ist es einmahl gefunden und befestigt, so wird es auf einmahl in der Lehre Tag werden und neue Entdeckungen wie scheffelweise die Aepfel von einem schwerbelasteten Fruchtbaum uns von selbst in den Schooss fallen.

Wie die Elektricität auf einem leitenden (elektrisch homogenen) Körper sich vertheilt, dazu hat bekanntlich \textsc{Poisson} vor 30 Jahren die Grundgleichungen gegeben,\ und die Folgen für mehrere interessante obwohl immer höchst einfache Fälle entwickelt. Nach \textsc{Voltas} Meinung, an die ich \textls[120]{vor Ihrem Versuche} niemals recht habe glauben können, vertheilt sich die Elektricität auf einem zusammengesetzten Körper anders als auf einem homogenen, so zwar, dass z. B. Zink mehr positive Elektricität enthält, wenn es mit Kupfer verbunden ist, als es haben würde, wenn es mit eben so geformtem Zink verbunden wäre. Aber es ist dies nicht viel mehr als Nichts wissen, so lange wir nicht das Quantitative dieses Mehr im Ganzen wie im Einzelnen klar überschauen können und dazu fehlt es zur Zeit noch an Allem. Aber Versuche werden schon auf die Spur führen können, wenn sie in grössester Mannichfaltigkeit und in möglichster Schärfe ausgeführt werden. Ich will zunächst nur ein Paar unreife Gedanken hersetzen:

1) Wenn Sie anstatt Ihrer Kugel aus Zink und Kupfer eine andere aus Metall, z. B. Zink, und Glas nehmen, so würde, deucht mir, jedenfalls ein ähnlicher Erfolg Statt finden, aber mit dem wesentlichen Unterschiede, dass letztere sich in Einerlei Sinn drehen würde, Sie mögen eine positive oder eine \HistoricalHead{176}{L}{PHYSIK.\quad BRIEFWECHSEL.}\SourceLeaf{181}negative elektrisirte Kugel annähern, während nach Ihrer Mittheilung (von der mir gerade dies wie der wichtigste Punkt erschienen ist) bei Ihrer Kugel die Drehungen nach Maassgabe der Art der angenäherten Elektricität entgegengesetzt sind.

Ist diese Ansicht die richtige, so kann, deucht mir, eine solche Kugel dazu dienen, die Stärke der Elektrisirung der wirkenden Kugel zu messen. Diese Stärke der Elektrisirung wird wohl ziemlich schnell abnehmen, und in jedem Augenblicke ein Maass dafür zu haben, würde also ein wichtiges Bedürfniss befriedigen. Das Ganze sähe dann z. B. so aus:
\EMThreeFigOne
\noindent 1 die Zink-Kupferkugel, 2 die elektrisirte Kugel, 3 die Zink-Glaskugel. 1 und 3 sind zweckmässig bifilar aufgehängt und tragen Spiegel. Die Ablenkung von 3 wird dem Quadrate der Elektricitätsmenge von 2 proportional sein; wie wird sich aber die Ablenkung von 1 verhalten? Das eben sollen mannigfaltige Versuche lehren.

2) Mit sehr empfindlichen Beobachtungsmitteln würde sich vielleicht schon eine Ablenkung zeigen, wenn anstatt der elektrisirten 2 eine \textls[120]{nicht} elektrisirte Zink-Kupferkugel gebraucht wird, so
\EMThreeFigTwo
\noindent\hspace*{\parindent}Denn wenn es wahr ist, dass in der Berührung von Zink und Kupfer allezeit das erstere einen Überfluss positiver Elektricität gegen das letztere hat, so müssten sich doch zwei solcher Kugeln gleichsam wie polarisirte Magnete verhalten.

\par\Needspace{14\baselineskip}3) Sollte nicht anstatt einer aus Zink und Kupfer zusammengesetzten Kugel auch bloss ein metallisch verbundenes Paar Platten [sich] gebrauchen lassen? so aufgehängt:
\par\Needspace{4\baselineskip}\SourceLeaf{182}\HistoricalHead{177}{R}{GAUSS AN W. WEBER.}
\EMThreeFigThree
\noindent\hspace*{\parindent}Mit Ihrer elektrisirten Kugel müssten Sie dächte ich diesem bifilar aufgehängten Scheibenpaar eben so gut eine Ablenkung ertheilen können wie Ihrer aus zwei Halbkugeln bestehenden Kugel, vermuthlich sogar eine stärkere, und solche Scheibenpaare lassen sich mit viel geringeren Kosten herstellen.

Ich habe oben \textsc{Poissons} Arbeit von 1814\ erwähnt. Die mathematische Kunst darin verdient alle Anerkennung, aber ich habe noch einige Zweifel, ob die physikalische Grundlage ganz richtig ist. Ich meine, ob diejenige Wirkung der Elektricitätselemente auf einander, welche dem Quadrat verkehrt proportional, hier \textls[120]{allein} im Spiel ist, oder ob nicht zugleich eine Art Molecularaction in Betracht gezogen werden muss, die viel mehr dabei wirkt, etwa so wie bei liquiden Flüssigkeiten die gegenseitige Gravitation der Theile $\left(\mathrel{::}\frac{1}{dd}\right)$ nur die zweite Rolle spielt neben nur in unmessbar kleinen Entfernungen wirkenden Kräften. Es ist dies in diesem Augenblick nur ein flüchtiger Gedanke, da das Gewicht der von \textsc{Poisson} beigebrachten \textls[120]{Versuche} mir jetzt nicht gegenwärtig genug ist. Bei einer blossen Wirkung $\mathrel{::}\frac{1}{dd}$ kann ich mir von der Ursache des \textsc{Volta}schen Fundamentalsatzes gar keine Vorstellung machen: bei einer Mitwirkung von Molecularkräften liesse sich schon eher etwas dem Kalkül zugängliches denken.

Doch es ist Zeit, diese unreifen Gedanken — die nur durch das Zutreten von \textls[120]{Erfahrungen} zur Reife kommen (oder als nichtig sich ausweisen) können — abzubrechen.

Mit den herzlichsten Empfehlungen an Ihre Herren Brüder, ingleichen an Herrn Professor \textsc{Möbius}
\par\medskip
\noindent\hspace*{\parindent}Göttingen 27. Januar 1844.\hfill\begin{tabular}[t]{@{}c@{}}stets ganz der Ihrige\\C. F. \textsc{Gauss}.\end{tabular}\hspace*{\parindent}
\par\medskip\noindent\hspace*{\parindent}. . . . . . . . . . .
\par\begin{center}\rule{.25\linewidth}{.4pt}\end{center}
\HistoricalFoot{XI\textsubscript{1}.}{23}
\par\endgroup

%% ---- begin parts/absolute_maasse_articles1_4_183_187a.tex (inlined; the line after its last line continues the line that input it)
\par\begingroup
\NoSourceHead\par\Needspace{13\baselineskip}\SourceLeaf{183}
\begin{center}
{\Large\textls[150]{NACHLASS.}}\par\bigskip
ZURÜCKFÜHRUNG\par
DER WECHSELWIRKUNGEN ZWISCHEN GALVANISCHEN STRÖMEN\par
UND MAGNETISMUS AUF ABSOLUTE MAASSE.\par\bigskip
\textbf{[Erster Abschnitt.]}\par\medskip
1.
\end{center}\nopagebreak[4]
\noindent\hspace*{\parindent}Alle rein magnetischen Phänomene lassen sich durch die Annahme zweier magnetischen Fluida erklären, die nach einfachen der allgemeinen Schwere analogen Gesetzen auf einander wirken. Auch die Wechselwirkungen zwischen Magnetismus und Galvanismus nöthigen uns nicht, von jener Vorstellungsart abzugehen: allein wir müssen den früher bekannt gewesenen Naturgesetzen, nach welchen allein wir jene Phänomene noch nicht erklären können, andere beifügen, die man vor der Hand wenigstens wie neue physische Thatsachen zu betrachten hat, ohne die Hoffnung aufzugeben, dass es in Zukunft gelingen werde, sie auf noch einfachere Grundgesetze zurückzuführen.

\begin{center}2.\end{center}\nopagebreak[4]
\noindent\hspace*{\parindent}Wie es bei jeder schwierigen und verwickelten Naturwirkung nothwendig ist, mit den einfacheren Fällen anzufangen, so werden wir uns in der gegenwertigen Untersuchung auf die Betrachtung der galvanischen Ströme in solchen Leitern beschränken, deren Querschnitte sehr klein sind, so dass wir diese Querschnitte wie physische Punkte ansehen, oder die Ungleichheit der Entfernungen der einzelnen Punkte eines Querschnittes von einem äusseren Punkte, auf welchen der Strom wirkt, bei Seite setzen dürfen. Der Stromträger kann \HistoricalHead{179}{R}{WECHSELWIRKUNGEN ZWISCHEN GALVANISCHEN STRÖMEN UND MAGNETISMUS.}\SourceLeaf{184}daher wie eine mathematische Linie betrachtet werden, deren Länge, von einem willkürlichen Anfangspunkte bis zu jedem unbestimmten Punkte in dem Sinn des positiven Stroms gemessen, wir durch $s$ bezeichnen: die positive Richtung ist die bei hydrogalvanischer Erregung vom Zink durch das Wasser nach dem Kupfer gehende.

\begin{center}3.\end{center}\nopagebreak[4]
\noindent\hspace*{\parindent}Das Mittel zur Abmessung der Stärke eines galvanischen Stroms finden wir in dessen Wirkung auf die magnetischen Fluida. Das Grundgesetz dafür, welches bald nach \textsc{Oersteds} Entdeckung durch vielfache Versuche gefunden und bestätigt wurde, ist folgendes: Das Strom-Element in dem Theile des Leiters $AB=ds$ übt auf ein magnetisches Element $\mu$ in dem Punkte $C$ eine bewegende Kraft in einer Richtung aus, welche nicht in der geraden Linie $AC$ liegt, sondern gegen die durch $ABC$ gelegte Ebene normal ist, und zwar steht diese bewegende Kraft im zusammengesetzten geraden Verhältniss der Länge $ds$, der Intensität des Stromes in $A$, welche wir durch $g$ bezeichnen wollen, der Menge des freien magnetischen Fluidums in $\mu$, und des Sinus des Winkels $BAC=u$, endlich daneben im verkehrten doppelten Verhältniss der Entfernung $AC=r$, und kann also durch die Formel
\[
\frac{\mu g\sin u\mathbin{.}ds}{rr}
\]
\noindent ausgedrückt werden. Dabei ist folgendes zu bemerken:

I. Läge $C$ in der durch $AB$ gehenden geraden Linie selbst, so bliebe zwar die Ebene $ABC$ unbestimmt, allein in diesem Falle findet wegen $\sin u=0$ gar keine Kraft Statt.

II. In allen übrigen Fällen gehen von $C$ \textls[120]{zwei} Normallinien gegen das Planum $ABC$ aus, $CD$ und $CD'$, wovon die eine der Richtung der Kraft entspricht, welche das Stromelement auf ein Element positiven magnetischen Fluidums ausübt, während ein negatives magnetisches Molecül in der entgegengesetzten sollicitirt wird. Die Unterscheidung ist eine völlig bestimmte, wie die von der Ordnung unter je dreien von einem Punkte ausgehenden und nicht in Einer Ebene liegenden geraden Linien, welche jedoch nicht durch Begriffe a priori, sondern nur durch Hinweisung auf eine in der wirklichen Welt bestehende in der Anschauung gegeben werden kann. Der Erfahrung \HistoricalFoot{}{23\textsuperscript{*}}\HistoricalHead{180}{L}{PHYSIK.\quad NACHLASS.}\SourceLeaf{185}zufolge verhalten sich in dieser Beziehung die drei Richtungen von $A$ nach $B$, von $A$ nach $C$ und von $C$ nach $D$ (oder was dasselbe ist von $A$ parallel mit $CD$) wie diejenige, die wir durch die Benennung Richtung nach vorn, Richtung nach der rechten Seite, und Richtung nach unten unterscheiden, wenn $D$ sich auf positiven Magnetismus bezieht, während in derselben Ordnung die Richtung nach oben der auf den negativen Magnetismus wirkenden Kraft entspricht.

III. Da die Formel $\frac{\mu g\sin u\mathbin{.}ds}{rr}$ eine bewegende Kraft ausdrückt, eben so wie $\frac{\mu\mu}{rr}$, welches die bewegende Kraft ist, welche ein dem $\mu$ gleiches magnetisches Element auf $\mu$ ausübt, so folgt, dass $gds$ mit $\mu$ homogen ist, oder die Intensität $g$ homogen mit einer beliebigen Menge magnetischen Fluidums dividirt durch eine Linie.

Genau genommen sind alle diese Grössen Zahlen, welche ihr Verhältniss zu beliebigen Grössen derselben Art, welche man als Einheiten wählt, ausdrücken. Für die Intensität $g$ liegt dann als Einheit die Intensität eines solchen Stromes zum Grunde, welcher einen Kreis bildet, dessen Halbmesser die Längeneinheit ist, und von welchem ein dem Halbmesser gleicher Bogen in seinem Mittelpunkt auf magnetische Fluida eben so stark wirkt, wie die als Einheit angenommene Menge des magnetischen Fluidums in derselben Entfernung wirken würde. Es wird nicht überflüssig sein, hier diejenigen Formeln zusammenzustellen, welche die Homogeneität der verschiedenen bei diesen und ähnlichen Untersuchungen vorkommenden Grössen darstellen. Es sei $R$ eine Lineargrösse, $t$ eine Zeitgrösse, $p$ eine Masse, $\mu$ ein Quantum magnetischen Fluidums, $T$ die Kraft des Erdmagnetismus oder eine damit homogene Kraft. Es ist sodann homogen
\[
\begin{aligned}
\mu&\text{ mit }\surd\frac{pR^3}{tt}\\[5pt]
T&\text{ mit }\surd\frac{p}{Rtt}\\[5pt]
g&\text{ mit }\frac{\mu}{R}\text{ oder mit }\surd\frac{pR}{tt}\text{ oder mit }RT.
\end{aligned}
\]
\noindent Homogene Grössen werden immer durch Zahlen ausgedrückt, deren Verhältniss von der Wahl der Fundamentaleinheiten für Raum, Zeit und Masse unabhängig ist.

IV. Nach allen Erfahrungen ist die Intensität eines galvanischen Stroms \HistoricalHead{181}{R}{WECHSELWIRKUNGEN ZWISCHEN GALVANISCHEN STRÖMEN UND MAGNETISMUS.}\SourceLeaf{186}an allen Stellen dieselbe, insofern keine Theilung Statt findet. Bei einer Theilung in zwei oder mehrere Äste ist die Summe der Intensitäten in den einzelnen Ästen der Intensität vor der Theilung gleich; etwas ähnliches findet Statt bei der Vereinigung mehrerer Äste zu Einem Strome, dessen Intensität der Summe der Intensitäten in den einzelnen vereinigten Armen gleich wird.

V. Zwei Ströme von gleicher Intensität, die eine und dieselbe Linie in entgegengesetzter Richtung durchlaufen, bringen in jedem Punkte des Raumes gleiche aber entgegengesetzte bewegende Kräfte hervor, mithin gar keine, wenn jene als coexistirend gedacht werden.

VI. Gegenseitigkeit oder Rückwirkung auf das Element des Stromträgers.

\begin{center}4.\end{center}\nopagebreak[4]
\noindent\hspace*{\parindent}Nach dem im vorigen Artikel aufgestellten Grundgesetz wird nun die Bestimmung der Kraft, welche ein Strom in jedem Punkte des Raumes auf die magnetischen Fluida ausübt, zu einer rein mathematischen Aufgabe. Ehe wir jedoch dafür allgemeine Formeln entwickeln, wollen wir einige der einfachsten Fälle besonders betrachten. Wir werden dabei den Factor $g\mu$ weglassen oder die Wirkung des Stroms, dessen Intensität $=1$ ist, auf die in Einem Punkte vereinigt gedachte Einheit des positiven magnetischen Fluidums zum Grunde legen.

Wir betrachten zuerst einen geradlinichten Strom, der auf einen Punkt $P$ wirkt; es sei $PA=a$ senkrecht gegen die gerade Linie und $x$ ein unbestimmtes Stück der letzteren, von $A$ an in dem Sinne der Richtung des Stromes gezählt. Der Winkel, den jedes Stromelement $dx$ mit der von seinem Anfangspunkt nach $P$ gezogenen geraden Linie $r$ macht, sei $u$, also
\[
\frac{\sin u\mathbin{.}dx}{rr}
\]
\noindent die Wirkung des Stromelements $dx$ auf $P$, welche dem vorhergehenden zufolge senkrecht gegen die Ebene durch $P$ und die gerade Linie, und zwar nach unten zu gerichtet ist, wenn man sich diese Ebene horizontal denkt und $P$ rechts von der geraden Linie liegt, die Richtung des Stromes in dieser als vorwärtsgehend betrachtet.

\par\Needspace{4\baselineskip}\SourceLeaf{187}\HistoricalHead{182}{L}{PHYSIK.\quad NACHLASS.}
Da
\[
x=-a\operatorname{cotg}u,\quad r=+\frac{a}{\sin u},
\]
\noindent so wird
\[
\int\frac{\sin u\,dx}{rr}=\int\frac{\sin u\,du}{a}=\text{Const.}-\frac{\cos u}{a}.
\]
\noindent Sind also die Werthe von $x,u,r$ in dem Anfangs- und Endpunkte des Stromes resp.\ $x^0,u^0,r^0;\ x',u',r'$, so wird die ganze in $P$ wirkende Kraft
\[
=\frac{\cos u^0-\cos u'}{a}=\frac{x'}{ar'}-\frac{x^0}{ar^0}.
\]
\noindent Erstreckt sich die gerade Linie auf einer oder beiden Seiten ins unendliche, so bleibt demungeachtet die Kraft endlich; es wird dieselbe nemlich
\[
\begin{aligned}
&=\frac{1-\cos u'}{a}=\frac{r'+x'}{ar'}\text{, wenn der Strom ohne Anfang,}\\[5pt]
&=\frac{1+\cos u^0}{a}=\frac{r^0-x^0}{ar^0}\text{, wenn er ohne Ende,}\\[5pt]
&=\frac{2}{a},\text{ wenn er ohne Anfang und Ende ist,}
\end{aligned}
\]
\noindent und es erhellet hieraus, dass alle über eine gewisse Entfernung hinaus liegenden Theile eines Stromes in einem Leitungsdraht keine merkliche Wirkung mehr ausüben.
\par\endgroup

%% ---- begin parts/absolute_maasse_article5_187b_189a.tex (inlined; the line after its last line continues the line that input it)
\par\begingroup
\HistoricalHead{182}{L}{PHYSIK.\quad NACHLASS.}
%% ---- begin parts/absolute_maasse_figure4.tex (inlined; the line after its last line continues the line that input it)
\GaussNewcommand{\AbsoluteMaasseFigureFour}{%
\GaussFigure{o-036}{\begin{tikzpicture}[x=.0095cm,y=-.0095cm,line cap=round,line join=round,every node/.style={font=\small,inner sep=1pt}]
\coordinate (E) at (34,219);
\coordinate (F) at (391,51);
\coordinate (G) at (628,184);
\coordinate (H) at (271,349);
\coordinate (A) at (110,183);
\coordinate (B) at (567,150);
\coordinate (C) at (339,318);
\coordinate (D) at (213,317);
\coordinate (J) at (283,285);
\coordinate (P) at (283,182);
\draw[line width=.55pt] (E)--(F)--(G);
\draw[line width=.8pt] (G)--(H)--(E);
\draw[line width=.45pt,dash pattern=on 3pt off 3pt] (A)--(C);
\draw[line width=.55pt,dash pattern=on 3pt off 3pt] (D)--(B);
\draw[line width=.5pt] (J)--(P);
\node[left] at (E) {E};
\node[above] at (F) {F};
\node[right] at (G) {G};
\node[below] at (H) {H};
\node[above left] at (A) {A};
\node[above right] at (B) {B};
\node[below right] at (C) {C};
\node[below left] at (D) {D};
\node[below] at (J) {J};
\node[above] at (P) {P};
\end{tikzpicture}}}

\begin{center}5.\end{center}\nopagebreak[4]
\noindent\hspace*{\parindent}Wir wollen jetzt die Wirkung eines Stromes, der die vier Seiten eines Rechtecks $EFGH$ durchläuft, auf einen Punkt $P$ bestimmen. Es sei $PJ=k$ das Perpendikel aus $P$ auf die Ebene des Rechtecks und $AC$ und $DB$ mit den Seitenpaaren des Rechtecks parallel. Wir bezeichnen $AP,BP,CP,DP$ mit $a,b,c,d$; $AJ,BJ,CJ,DJ$ mit $\alpha,\beta,\gamma,\delta$, für den Fall der Figur als positiv betrachtet; endlich $EP,FP,GP,HP$ mit $e,f,g,h$, so dass
\begin{center}\AbsoluteMaasseFigureFour\par\small Figur 4.\end{center}
\[
\begin{gathered}
aa=\alpha\alpha+kk,\quad bb=\beta\beta+kk,\quad cc=\gamma\gamma+kk,\quad dd=\delta\delta+kk,\\
ee=\alpha\alpha+\delta\delta+kk=aa+\delta\delta=dd+\alpha\alpha\text{ u. s. w.}
\end{gathered}
\]

\par\Needspace{4\baselineskip}\SourceLeaf{188}\HistoricalHead{183}{R}{WECHSELWIRKUNGEN ZWISCHEN GALVANISCHEN STRÖMEN UND MAGNETISMUS.}
Fiele $J$ ausserhalb des Rechtecks, so würde nur eine oder einige der Grössen $\alpha,\beta,\gamma,\delta$ negativ zu setzen sein.

Dem vorigen Artikel zufolge ist die Wirkung von $EF$ auf $P$
\[
=\frac{\beta}{af}+\frac{\delta}{ae}.
\]
\noindent Die Richtung dieser Kraft ist normal gegen $AP$, und insofern der Strom in der Richtung $EFGH$ geht und das Rechteck horizontal gedacht wird, nach unten zu gerichtet; sie zerlegt sich in Eine senkrecht gegen die Ebene des Rechtecks
\[
=\frac{\alpha\beta}{aaf}+\frac{\delta\alpha}{aae}
\]
\noindent und eine parallel mit $AC$
\[
=\frac{k\beta}{aaf}+\frac{k\delta}{aae}.
\]
\noindent Behandelt man ebenso die drei anderen Seiten, so findet man, dass die ganze auf $P$ wirkende Kraft sich in folgende drei zerlegt:

I. Normal gegen das Planum, nach unten zu
\par\medskip\noindent
\begin{minipage}[c]{.57\linewidth}
\[
\begin{aligned}
&\frac{\delta\alpha}{dde}+\frac{\delta\alpha}{aae}\\[4pt]
&+\frac{\alpha\beta}{aaf}+\frac{\alpha\beta}{bbf}\\[4pt]
&+\frac{\beta\gamma}{bbg}+\frac{\beta\gamma}{ccg}\\[4pt]
&+\frac{\gamma\delta}{cch}+\frac{\gamma\delta}{ddh}
\end{aligned}
\]
\end{minipage}\hfill
\begin{minipage}[c]{.39\linewidth}
Man bemerkt leicht, dass diese acht Theile die Wirkung der acht Stücke des Stroms $DE,\allowbreak EA,\allowbreak AF,\allowbreak FB,\allowbreak BG,\allowbreak GC,\allowbreak CH,\allowbreak HD$ ausdrücken.
\end{minipage}\par\medskip

II. Parallel mit $AC$
\[
\frac{k\beta}{aaf}+\frac{k\delta}{aae}-\frac{k\delta}{cch}-\frac{k\beta}{ccg}.
\]

III. Parallel mit $BD$
\[
\frac{k\alpha}{bbf}+\frac{k\gamma}{bbg}-\frac{k\gamma}{ddh}-\frac{k\alpha}{dde}.
\]
\noindent Die Formeln werden einfacher, wenn $J$ in der Mitte von $AC$ oder $BD$ liegt. Im ersten Falle wird
\[
\begin{aligned}
a&=c,\quad e=h\\
\alpha&=\gamma,\quad f=g,
\end{aligned}
\]
\par\Needspace{4\baselineskip}\SourceLeaf{189}\HistoricalHead{184}{L}{PHYSIK.\quad NACHLASS.}
\noindent Also die Kraft I
\[
=2\left(\frac{\alpha\delta}{aae}+\frac{\alpha\delta}{dde}+\frac{\alpha\beta}{aaf}+\frac{\alpha\beta}{bbf}\right),
\]
\noindent die Kraft $\mathrm{II}=0$,\par\noindent die Kraft III
\[
=2\left(\frac{k\alpha}{bbf}-\frac{k\alpha}{dde}\right).
\]
\noindent Liegt $J$ in der Mitte des Rechtecks, so dass zugleich $\alpha=\gamma$, $\beta=\delta$, folglich $a=c$, $b=d$, $e=f=g=h$, so wird die Kraft I
\[
=4\left(\frac{\alpha\beta}{aae}+\frac{\alpha\beta}{bbe}\right)
\]
\noindent und sowohl die Kraft II als $\mathrm{III}=0$.
\par\endgroup

%% ---- begin parts/absolute_maasse_article6_189b_190a.tex (inlined; the line after its last line continues the line that input it)
\par\begingroup
\HistoricalHead{184}{L}{PHYSIK.\quad NACHLASS.}
\begin{center}6.\end{center}\nopagebreak[4]
\noindent\hspace*{\parindent}Haben wir anstatt eines Recktecks, eine grosse Anzahl gleicher und in gleichen Distanzen auf der Oberfläche eines rechtwinklichten Prisma liegender Vierecke, die alle von gleichen Strömen in übereinstimmender Richtung durchlaufen werden, so lässt sich die Summe aller Kräfte hinreichend genau durch Integration finden. Für alle diese Rechtecke haben nemlich $\alpha,\beta,\gamma,\delta$ gleiche Werthe, während $k$ ungleiche in arithmetischer Progression haben wird; ist $n$ die Anzahl der Rechtecke und $\lambda$ die Entfernung zweier auf einander folgender, und die äussersten Werthe von $k$ diese $k^0+\frac12\lambda$, $k'-\frac12\lambda$, so dass $k'=k^0+n\lambda$, so wird man die Summe aller Werthe jeder der drei Kräfte hinlänglich genau finden, wenn man ihren Ausdruck, $k$ als veränderlich betrachtend, mit $dk$ multiplicirt, von $k=k^0$ bis $k=k'$ integrirt und das gefundene Integral mit $\lambda$ dividirt.

Betrachten wir zuerst dieses Integral in Beziehung auf die beiden ersten Theile der ersten Kraft, $\frac{\alpha\delta}{aae}+\frac{\alpha\delta}{dde}$. Hier wird solches
\[
=\int\frac{\alpha\delta}{\surd(\alpha\alpha+\delta\delta+kk)}\left(\frac{1}{\alpha\alpha+kk}+\frac{1}{\delta\delta+kk}\right)dk.
\]
\noindent Dies Integral wird von $k=0$ anfangend
\[
\begin{aligned}
&=\operatorname{Arc\,sin}\frac{\delta k}{\surd(\alpha\alpha+\delta\delta)(\alpha\alpha+kk)}+\operatorname{Arc\,sin}\frac{\alpha k}{\surd(\alpha\alpha+\delta\delta)(\delta\delta+kk)}\\[5pt]
&=\operatorname{Arc\,tg}\frac{\delta k}{\alpha\surd(\alpha\alpha+\delta\delta+kk)}+\operatorname{Arc\,tg}\frac{\alpha k}{\delta\surd(\alpha\alpha+\delta\delta+kk)}
\end{aligned}
\]
\par\Needspace{6\baselineskip}\SourceLeaf{190}\HistoricalHead{185}{R}{WECHSELWIRKUNGEN ZWISCHEN GALVANISCHEN STRÖMEN UND MAGNETISMUS.}
\[
\begin{aligned}
&=\operatorname{Arc\,tg}\frac{k\surd(\alpha\alpha+\delta\delta+kk)}{\alpha\delta}\\[5pt]
&=\operatorname{Arc\,cos}\frac{\alpha\delta}{\surd(kk+\alpha\alpha)(kk+\delta\delta)}.
\end{aligned}
\]
\noindent Also innerhalb der Grenzen der Integration
\[
=\operatorname{Arc\,tg}\frac{k'\surd(\alpha\alpha+\delta\delta+k'k')}{\alpha\delta}-\operatorname{Arc\,tg}\frac{k^0\surd(\alpha\alpha+\delta\delta+k^0k^0)}{\alpha\delta}.
\]
\noindent Wenn man nach der Analogie $\alpha\alpha+\delta\delta+k^0k^0=e^0e^0$ setzt u. s. w., so wird die ganze Kraft I
\[
\begin{aligned}
={}&\frac{1}{\lambda}\biggl\{\operatorname{Arc\,tg}\frac{k'e'}{\alpha\delta}+\operatorname{Arc\,tg}\frac{k'f'}{\alpha\beta}+\operatorname{Arc\,tg}\frac{k'g'}{\beta\gamma}+\operatorname{Arc\,tg}\frac{k'h'}{\gamma\delta}\\[5pt]
&\phantom{\frac{1}{\lambda}}-\operatorname{Arc\,tg}\frac{k^0e^0}{\alpha\delta}-\operatorname{Arc\,tg}\frac{k^0f^0}{\alpha\beta}-\operatorname{Arc\,tg}\frac{k^0g^0}{\beta\gamma}-\operatorname{Arc\,tg}\frac{k^0h^0}{\gamma\delta}\biggr\}.
\end{aligned}
\]
\noindent Ebenso entsteht aus einem Theile der Kraft II das Integral
\[
\int\frac{\delta k\mathbin{.}dk}{(\alpha\alpha+kk)\surd(\alpha\alpha+\delta\delta+kk)}=-\log\left(\frac{\delta+\surd(\alpha\alpha+\delta\delta+kk)}{\surd(\alpha\alpha+kk)}\right)+\text{Const.},
\]
\noindent also innerhalb der Grenzen der Integration
\[
\log\frac{\delta+\surd(\alpha\alpha+\delta\delta+k'k')}{\delta+\surd(\alpha\alpha+\delta\delta+k^0k^0)}\left[=\log\frac{\delta+e'}{\delta+e^0}\right].
\]
\noindent Ähnliche Ausdrücke geben die andern drei Theile und die vier Theile von III. Es wird folglich die ganze Kraft II
\[
=\frac{1}{\lambda}\log\left\{\frac{\delta+e'}{\delta+e^0}\mathbin{.}\frac{\beta+f'}{\beta+f^0}\mathbin{.}\frac{\beta+g^0}{\beta+g'}\mathbin{.}\frac{\delta+h^0}{\delta+h'}\right\}.
\]
\noindent Und auf gleiche Weise die ganze Kraft III
\[
=\frac{1}{\lambda}\log\left\{\frac{\alpha+e^0}{\alpha+e'}\mathbin{.}\frac{\alpha+f'}{\alpha+f^0}\mathbin{.}\frac{\gamma+g'}{\gamma+g^0}\mathbin{.}\frac{\gamma+h^0}{\gamma+h'}\right\}.
\]
\noindent Es ist überflüssig zu bemerken, dass in diesen Formeln die Logarithmen hyperbolische und dass die Bögen in Theilen des Halbmessers auszudrücken sind.
\par\endgroup

%% ---- begin parts/absolute_maasse_article7_190b_191a.tex (inlined; the line after its last line continues the line that input it)
\par\begingroup
\HistoricalHead{185}{R}{WECHSELWIRKUNGEN ZWISCHEN GALVANISCHEN STRÖMEN UND MAGNETISMUS.}
\begin{center}7.\end{center}\nopagebreak[4]
\noindent\hspace*{\parindent}Dieselben Formeln werden auch noch hinlängliche Genauigkeit geben, wenn wir Statt der getrennten Ströme in $n$ Rechtecken einen zusammenhängenden annehmen, der sich gleichsam Schraubenförmig so um das Prisma schlingt, dass die erste Umwindung zwischen dem ersten und zweiten Recht\HistoricalFoot{XI$_1$.}{24}\HistoricalHead{186}{L}{PHYSIK.\quad NACHLASS.}\SourceLeaf{191}eck, die zweite zwischen dem zweiten und dritten Rechteck liegt u. s. w. Die Anzahl dieser Umwindungen wird nun $n-1$ und die Integration schlechthin zwischen den äussersten Werthen von $k$ auszuführen sein, deren Differenz $\lambda(n-1)$ sein wird. Eine grössere Genauigkeit in diese Berechnung zu legen würde ohne Nutzen, obwohl ohne weitere Schwierigkeit als grössere Weitläuftigkeit des Calcüls sein.

Auf diese Weise lässt sich also die Kraft, mit welcher ein einen Multiplicator durchlaufender galvanischer Strom auf das magnetische Fluidum in jedem Punkte des Raumes wirkt, berechnen. Wir wollen diese Berechnung an einigen Beispielen erläutern.
\par\endgroup

%% ---- begin parts/absolute_maasse_article8_191b_193a.tex (inlined; the line after its last line continues the line that input it)
\par\begingroup
\HistoricalHead{186}{L}{PHYSIK.\quad NACHLASS.}
\begin{center}8.\end{center}\nopagebreak[4]
\noindent\hspace*{\parindent}Der Multiplicator, welcher die grosse Nadel im magnetischen Observatorium umgibt, besteht aus zwei ganz gleichen Hälften. Jede Hälfte enthält 135 Umwindungen, die in drei durch Seidenband von einander getrennten Schichten einen rechtwinklichten hölzernen Rahmen umgeben. Jede Schicht enthält daher 45 Umwindungen, die schraubenförmig zwischen zwei Grenzrechtecken laufen, die 67 Millimeter von einander abstehen. Es ist daher $k'-k^0=67^{\mathrm{mm}}$ und $\lambda=1^{\mathrm{mm}}{,}4889$. Es ist zureichend die Rechnung für die mittelste Schicht zu führen, für welche die Länge des Rechtecks $=1341^{\mathrm{mm}}$, die Breite oder vielmehr Höhe, da die Rechtecke vertical stehen, $=206^{\mathrm{mm}}$. Die beiden Rahmen stehen symmetrisch gegen den magnetischen Meridian auf der Nordseite dicht zusammen, während sie auf der Südseite etwas von einander abstehen, um die Spiegel am Südpol der Nadel frei zu lassen; jeder Rahmen macht mit dem magnetischen Meridian einen Winkel von $2^0\,9'\,19''=\theta$. Die Länge der Nadel beträgt $1222^{\mathrm{mm}}{,}4$; der\ Mittelpunkt und die Axen des östlichen und westlichen Rahmens treffen in dem Mittelpunkte der Nadel zusammen; der Abstand dieses Mittelpunktes von dem nächsten Rechtecke auf jeder Seite beträgt $32^{\mathrm{mm}}{,}5$.

Für diesen Mittelpunkt ist daher in Beziehung auf die mittlere Schicht jeder Multiplicatorhälfte in Millimetern
\[
\alpha=\gamma=670{,}5;\quad\beta=\delta=103;\quad k^0=32{,}5;\quad k'=99{,}5.
\]
\par\Needspace{4\baselineskip}\SourceLeaf{192}\HistoricalHead{187}{R}{WECHSELWIRKUNGEN ZWISCHEN GALVANISCHEN STRÖMEN UND MAGNETISMUS.}
\noindent Die ganze Kraft normal gegen den Multiplicator, d. i. gegen die Ebene der Grenzrechtecke, wird
\[
=\frac{4}{\lambda}\left(\operatorname{Arc\,tg}\frac{k'e'}{\alpha\beta}-\operatorname{Arc\,tg}\frac{k^0e^0}{\alpha\beta}\right),
\]
\noindent während die mit den Seiten der Rechtecke parallelen verschwinden. Jene Formel gibt $\frac{4}{\lambda}(44^0\,38'\,55''-17^0\,43'\,25'')$, oder für alle drei Schichten $\frac{12}{\lambda}(26^0\,55'\,30'')$ oder wenn man den Bogen in Theilen des Halbmessers ausdrückt und für $\lambda$ seinen Werth setzt, $3{,}8731$. Dieser Werth gilt für jede Multiplicatorhälfte; allein für die eine Hälfte ist die Kraft dem Rahmen zugekehrt, für die andere davon abgekehrt, und zwar werden, wenn der positive Strom oben von Süden nach Norden den Multiplicatordraht durchläuft, beide Richtungen (in Beziehung auf das positive magnetische Fluidum) von Ost nach West gehen, aber für die westliche Hälfte mit einer Abweichung von $2^0\,9'\,19''=\theta$ südlich, für die östliche Hälfte mit einer eben so grossen Abweichung nördlich (alles wie sich von selbst versteht in Beziehung auf den \textls[120]{magnetischen} Meridian). Die ganze Kraft ist daher rein westlich, und ihr Werth wird gefunden, wenn man die obige Zahl mit $2\cos\theta$ multiplicirt, $=7{,}5697$.

Für denjenigen Punkt der durch das Centrum der Nadel gehenden magnetischen Axe, welcher am nördlichen Ende der Nadel liegt, haben wir
\[
\alpha=59{,}75;\quad\gamma=1281{,}25;\quad\beta=\delta=103;\quad k^0=9{,}5;\quad k'=76{,}5,
\]
\noindent und es gehen aus der Wirkung der mittleren Schicht jeder Multiplicatorhälfte zwei Kräfte hervor, eine senkrecht gegen den Rahmen, die andere parallel mit dessen horizontalen Seiten. Die erste Kraft
\[
\begin{aligned}
&=\frac{2}{\lambda}\left(\operatorname{Arc\,tg}\frac{k'e'}{\alpha\beta}+\operatorname{Arc\,tg}\frac{k'g'}{\beta\gamma}-\operatorname{Arc\,tg}\frac{k^0e^0}{\alpha\beta}-\operatorname{Arc\,tg}\frac{k^0g^0}{\beta\gamma}\right)\\[5pt]
&=\frac{2}{\lambda}(60^0\,23'\,8''+36^0\,44'\,20''-10^0\,26'\,51''-5^0\,17'\,12'')=\frac{2}{\lambda}\mathbin{.}81^0\,23'\,25''.
\end{aligned}
\]
\noindent Von der Richtung dieser Kraft gilt dasselbe, was vorher von dem Mittelpunkte bemerkt wurde, so dass aus allen drei Schichten beider Multiplicatorhälften die rein westlich wirkende Kraft $=\frac{12\mathbin{.}81^0\,23'\,25''}{\lambda}\cos\theta$ hervorgeht, also nachdem der Bogen in Theilen des Halbmessers ausgedrückt ist $=11{,}4408$. Die zweite Kraft wird für die mittelste Schicht jeder Multiplicatorhälfte ihrer Grösse nach [durch]
\[
\frac{2}{\lambda}\log\frac{\beta+e'}{\beta+e^0}\mathbin{.}\frac{\beta+g^0}{\beta+g'}
\]
\HistoricalFoot{}{24\textsuperscript{*}}
\par\Needspace{4\baselineskip}\SourceLeaf{193}\HistoricalHead{188}{L}{PHYSIK.\quad NACHLASS.}
\noindent ausgedrückt. Obige Zahlen geben die briggischen Logarithmen von
\[
\begin{array}{lr}
\beta+e^0&2{,}34724\\
\beta+e'&2{,}38834\\
\beta+g^0&3{,}14252\\
\beta+g'&3{,}14322.
\end{array}
\]
\noindent Also Werth der Formel $=\frac{2}{\lambda}\mathbin{.}0{,}04040\mathbin{.}2{,}3025$, oder für alle drei Schichten
\[
=\frac{6}{\lambda}\mathbin{.}0{,}04040\mathbin{.}2{,}3025=0{,}3748.
\]
\noindent Die Richtung dieser Kraft ist aber (bei der oben angenommenen Richtung des Stromes) für den westlichen Theil des Multiplicators von Nord nach Süd, für den östlichen von Süd nach Nord, für beide mit der westlichen Abweichung $=\theta$. Man sieht daraus leicht, dass wenn man jede dieser Kräfte in zwei andere zerlegt, die eine parallel mit dem magnetischen Meridian, die andere senkrecht dagegen, die ersteren sich aufheben, so dass die Gesammtwirkung rein nach West gerichtet ist; ihre Grösse wird gefunden, wenn man den vorigen Werth mit $2\sin\theta$ multiplicirt, und ergibt sich $=0{,}0282$.

Die ganze Wirkung des Multiplicators in dem nördlichsten Punkte der Centrallinie der Nadel besteht also in einer Kraft nach Westen $=11{,}4690$.

Wir haben eine ähnliche Rechnung noch für 19 andere Punkte in derselben Linie, bis zum südlichen Endpunkte hin, geführt. Hier ist die Übersicht der Resultate, wobei mit 0 der nördliche, mit 20 der südliche Endpunkt bezeichnet ist, und die Zwischenpunkte je $61^{\mathrm{mm}}{,}12$ von einander entfernt liegen.
\begin{center}
\GaussNewcommand{\arraystretch}{1.15}
\begin{tabular}{|r|r||r|r||r|r|}\hline
0 & 11,4690 & 7 & 8,0232 & 14 & 7,0562\\
1 & 9,9611 & 8 & 7,8652 & 15 & 6,9561\\
2 & 9,2551 & 9 & 7,7143 & 16 & 6,8793\\
3 & 8,8605 & 10 & 7,5695 & 17 & 6,8388\\
4 & 8,5906 & 11 & 7,4305 & 18 & 6,8507\\
5 & 8,3763 & 12 & 7,2974 & 19 & 6,8771\\
6 & 8,1917 & 13 & 7,1723 & 20 & 6,3527\\\hline
\end{tabular}
\end{center}
\par\endgroup

%% ---- begin parts/absolute_maasse_article9_193b_196a.tex (inlined; the line after its last line continues the line that input it)
\par\begingroup
\HistoricalHead{188}{L}{PHYSIK.\quad NACHLASS.}
\begin{center}9.\end{center}\nopagebreak[4]
\noindent\hspace*{\parindent}Die Rechnungen des vorhergehenden Artikels sind hauptsächlich nur als Beispiele zur Erläuterung der Methode zu betrachten. Sie zeigen, dass der \HistoricalHead{189}{R}{WECHSELWIRKUNGEN ZWISCHEN GALVANISCHEN STRÖMEN UND MAGNETISMUS.}\SourceLeaf{194}Multiplicator auf die einzelnen Punkte innerhalb desselben ziemlich ungleich wirkt, und es erhellet daraus, dass eine genaue Berechnung der ganzen auf die Nadel wirkenden Kraft die Kenntniss der Vertheilung des Magnetismus in der Nadel voraussetzen würde. Ist $dm$ ein Element dieses Magnetismus, $x$ sein Abstand von einer durch den Aufhängungspunkt der Nadel senkrecht gegen deren magnetische Axe gelegten Vertical-Ebene (welche wir auf der Nordseite als positiv betrachten); $v$ die Multiplicatorkraft in jenem Punkte in der Richtung von Ost nach West senkrecht gegen den magnetischen Meridian, wie sie in den Beispielen des vorigen Art[ikels] berechnet ist; $g$ die Intensität des galvanischen Stromes, welcher den Multiplicator durchläuft, so wird
\[
g\int vxdm
\]
\noindent das Moment der Drehung um eine durch den Aufhängungspunkt gehende Verticallinie. Wäre $v$ in dem ganzen Raume, welchen die Nadel einnimmt, constant, so würde jenes Integral $gv\int xdm$ sein, wo offenbar $\int xdm$ das Moment des Magnetismus der Nadel ausdrückt, welches wir mit $M$ bezeichnen wollen. Setzen wir den horizontalen Theil der Erdmagnetischen Kraft $=T$, so wird die aus dieser und der Elektromagnetischen Kraft des Stromes im Multiplicator zusammengesetzte $=\surd(TT+ggvv)$, und $\frac{gv}{T}$ die Tangente ihrer Neigung gegen den magnetischen Meridian, und in dieser Richtung wird die Nadel im Gleichgewicht sein, insofern $v$ auch innerhalb des Raumes, welchen die Nadel in dieser Lage einnimmt, denselben Werth hat. Alle diese Voraussetzungen bleiben hinreichend genau gültig, wenn sich in der Mitte des Multiplicators eine sehr kleine Nadel befindet. Allein dieses ist nicht mehr der Fall bei der Nadel, wovon hier die Rede ist. Setzt man für diese
\[
\frac{\int vxdm}{\int xdm}\quad\text{oder}\quad\frac{\int vxdm}{M}=v^0,
\]
\noindent so wird $v^0$ als eine Art von Mittelwerth von $v$ angesehen werden können, der von der Vertheilung des Magnetismus in der Nadel abhängig ist, und ohne vollständige Kenntniss von dieser nicht a priori berechnet werden kann: wir werden aber weiter unten eine Methode entwickeln, durch die er aus Combination von Versuchen für unsere Nadel $=8{,}7196$ gefunden ist.

Das Drehungsmoment der Kraft des galvanischen Stromes zur Drehung der Nadel um die verticale Aufhängungsaxe, welches, wenn die Nadel sich im \HistoricalHead{190}{L}{PHYSIK.\quad NACHLASS.}\SourceLeaf{195}magnetischen Meridian befindet, $=gv^0M$ ist, wird nun allerdings bei anderer Stellung der Nadel einen anderen Werth haben, dessen Bestimmung eine rein mathematische Aufgabe wird, sobald die Vertheilung des Magnetismus in der Nadel bekannt ist. In Ermangelung dieser Kenntniss können wir jedoch wenigstens übersehen, dass bei einer mässigen Neigung der magnetischen Axe der Nadel gegen den Meridian $=\varphi$, jener Werth durch eine Reihe ausgedrückt werden kann, welche die Form hat
\[
gM(v^0+v'\varphi\varphi+v''\varphi^4+\text{etc.}),
\]
\noindent wenn man, was ohne Zweifel erlaubt ist, den Magnetismus in der Nadel in Beziehung auf ihre Breite symmetrisch vertheilt voraussetzt. Das Drehungsmoment der Nadel durch den Erdmagnetismus wird hingegen, $\varphi$ von der Rechten nach der Linken gezählt,
\[
=-MT\sin\varphi=-MT(\varphi-\tfrac16\varphi^3+\text{etc.})
\]
\noindent sein. Für die Gleichgewichtslage haben wir daher
\[
0=gv^0-T\varphi+gv'\varphi\varphi-\tfrac16T\varphi^3+\text{etc.}
\]
\noindent Es wird mithin der Werth von $\varphi$ für den Ruhestand der Nadel durch die Reihe
\[
\varphi=\frac{gv^0}{T}-\frac{g^3v^0v^0v'}{T^3}\quad\text{etc.}
\]
\noindent ausgedrückt werden, wo man sich jedoch, in sofern es sich nur um solche electromagnetische Kräfte handelt, die nur eine mässige Abweichung hervorbringen können, auf das erste Glied beschränken, oder
\[
\varphi=\frac{gv^0}{T},
\]
\noindent oder, was eben so genau ist,
\[
\operatorname{tang}\varphi=\frac{gv^0}{T}
\]
\noindent setzen kann. Es würde übrigens, wenn man es der Mühe werth hielte, nicht an Mitteln fehlen, auch folgende Coefficienten wenigstens näherungsweise durch Combination solcher Beobachtung auszumitteln, wo man die Nadel unter dem Einfluss des galvanischen Stromes grössere und kleinere Schwingungen machen lässt und das Mittel der Ausweichungen vergleicht. Indessen [er]geben die Versuche, dass man innerhalb des Messungsvermögens unserer Apparate, die auf \HistoricalHead{191}{R}{WECHSELWIRKUNGEN ZWISCHEN GALVANISCHEN STRÖMEN UND MAGNETISMUS.}\SourceLeaf{196}Werthe des Winkels $\varphi$ von wenig Geraden beschränkt sind, die folgenden Glieder füglich bei Seite setzen kann.
\par\endgroup

%% ---- begin parts/absolute_maasse_article10_196b_198a.tex (inlined; the line after its last line continues the line that input it)
\par\begingroup
\HistoricalHead{191}{R}{WECHSELWIRKUNGEN ZWISCHEN GALVANISCHEN STRÖMEN UND MAGNETISMUS.}
\begin{center}10.\end{center}\nopagebreak[4]
\noindent\hspace*{\parindent}Es erhellt daraus, dass der Multiplicator, sobald man den Werth von $v^0$, welcher ihm in Beziehung auf die in ihm befindliche Nadel entspricht, kennt, ein \textls[120]{Galvanometer} im eigentlichen Sinne wird, und die Intensität des ihn durchlaufenden Stroms auf das absolute Maass
\[
g=\frac{T\operatorname{tang}\varphi}{v^0}
\]
\noindent zurückführt. Man erinnere sich dabei, dass $\frac{1}{v^0}$ mit einer Linie homogen ist, z. B. für den oben erwähnten Multiplicator
\[
\frac{1}{v^0}=\frac{1\text{ Millimeter}}{8{,}7196}=0^{\mathrm{mm}}\,1147.
\]
\noindent Dieses ist in Übereinstimmung mit der Bemerkung Art. 3, III [oben S. 180], wonach $g$ mit $RT$ homogen sein muss.

Ein Paar Versuche mit einem hydrogalvanisch erregten Strome mögen eine Idee von der Stärke eines solchen Stromes geben.

I. Ein Paar quadratische Platten von Kupfer und Zink von 5 Zoll Seite durch eine mit Brunnenwasser getränkte Tuchscheibe geschieden, gaben einen Strom, wobei $\varphi=3^0\,27'\,3''$. Hieraus wird
\[
g=0{,}006915\,T,
\]
\noindent oder wenn wir $T=1{,}78$ setzen
\[
g=0{,}012309.
\]
\noindent Hiebei bestand der Leitungsdraht nur aus dem Multiplicatordraht und den kurzen und starken Zuführungsdrähten; dieser Leitungsdraht aequivalirt einem $6070{,}8$ Meter langen Kupferdraht von $1^{\mathrm{mm}}$ Dicke.

II. Indem derselbe Strom zugleich noch die ganze Drahtkette zwischen der Sternwarte, dem magnetischen Observatorium und dem physikalischen Kabinet und die an den beiden letzten Plätzen befindlichen Multiplicatoren durchlief, wobei der ganze Leitungsdraht einem Kupferdraht von $20216$ Meter Länge und $1^{\mathrm{mm}}$ Dicke aequivalirt, war $\varphi=1^0\,32'\,45''$, also
\[
g=0{,}003095\,T=0{,}005509.
\]
\par\Needspace{4\baselineskip}\SourceLeaf{197}\HistoricalHead{192}{L}{PHYSIK.\quad NACHLASS.}
\noindent Nach dem, was weiter unten entwickelt werden wird, schliesst man hieraus, dass der Widerstand beim Übergang vom Zink durch die Flüssigkeit zum Kupfer so gross war, wie der in einer Kupferdrahtlänge von $5389{,}2$ Meter bei $1^{\mathrm{mm}}$ Dicke, und dass die Stromstärke bei einem kurzen Leitungsdraht von unmerklichem Widerstand
\[
=0{,}014705\,T=0{,}026175
\]
\noindent gewesen sein würde.

Bei dem Werthe $T=1{,}78$ liegen auf die [in] der \textit{Intensitas etc.}\ entwickelte Art als Längeneinheit das Millimeter, als Zeiteinheit die Secunde m. Z. und als Masseneinheit das Milligramm zum Grunde. Will man die drei Einheiten unbestimmt lassen und setzt man in ihnen resp. ausgedrückt
\[
\begin{array}{lr}
\text{das Millimeter}&=r\\
\text{die Secunde}&=t\\
\text{das Milligramm}&=p,
\end{array}
\]
\noindent so ist allgemein
\[
T=1{,}78\surd\frac{p}{rtt},
\]
\noindent sowie
\[
v^0=\frac{8{,}7198}{r}.
\]

III. Ein Versuch mit ebenso grossen Platten und demselben Leitungsdraht wie in II, aber unter Anwendung von Tuchscheiben mit gesäuertem Wasser gab
\[
\varphi=1^0\,47'\,40'';\quad g=0{,}003593\,rT=0{,}0063951\surd\frac{pr}{tt}.
\]

IV. Zwei gleiche Plattenpaare als Säule combinirt, unter ähnlichen Umständen wie in III gaben
\[
\varphi=3^0\,22'\,59'';\quad g=0{,}0067795\,rT=0{,}0120675\surd\frac{pr}{tt}.
\]
\noindent Aus Combination dieser beiden Beobachtungen folgt
\begin{flushleft}
der Übergangswiderstand\hfill $=1287{,}8$ Meter,\\[4pt]
die Stromstärke bei kurzem Leitungsdraht\\[2pt]
\hfill $=0{,}059993\,rT=0{,}106788\surd\dfrac{pr}{tt}.$
\end{flushleft}
\par\Needspace{4\baselineskip}\SourceLeaf{198}\HistoricalHead{193}{R}{WECHSELWIRKUNGEN ZWISCHEN GALVANISCHEN STRÖMEN UND MAGNETISMUS.}
\noindent\hspace*{\parindent}V. Indem der Conductor und das Reibzeug einer Elektrisirmaschine in die Kette gebracht war, wurde die Maschine fortwährend gedreht, 1 Umdrehung auf 1 Secunde. Dabei war die Wirkung $\varphi=1'\,57''\,6$; und der Durchgang der Elektricität aequivalirte einem Strom für welchen
\[
g=0{,}0005701\,rT=0{,}001015\surd\frac{pr}{tt}.
\]
\nopagebreak[4]\begin{center}\rule{.18\textwidth}{.35pt}\end{center}
\par\endgroup

%% ---- begin parts/absolute_maasse_article11_198b_199.tex (inlined; the line after its last line continues the line that input it)
\par\begingroup
\HistoricalHead{193}{R}{WECHSELWIRKUNGEN ZWISCHEN GALVANISCHEN STRÖMEN UND MAGNETISMUS.}
\begin{center}
\textbf{Zweiter Abschnitt.}\\[8pt]
\textls[100]{Allgemeine Ausdrücke für die Kraft, mit welcher ein wie immer}\\
\textls[100]{geformter Leiter eines galvanischen Stroms auf ein magnetisches}\\
\textls[100]{Element in jedem Punkte des Raumes wirkt.}\\[10pt]
11.
\end{center}
\noindent\hspace*{\parindent}Wir bezeichnen die Länge des Stromleiters, von einem beliebigen Anfangspunkte in demselben bis zu einem unbestimmten Punkte desselben $Q$, in der Richtung des positiven Stromes gezählt, durch $s$; die Coordinaten in Beziehung auf drei beliebige sich rechtwinklicht schneidende Axen für $Q$ durch $x,y,z$; die bewegende Kraft, welche das Stromelement $QQ'=ds$ in einem Punkte des Raumes $P$, dessen Coordinaten $a,b,c$, ausübt, durch $\omega$, indem wir die Intensität des Stromes und das magnetische Element, auf welches gewirkt wird, $=1$ setzen; die drei partiellen mit den Coordinatenaxen parallelen Kräfte, in welche sich $\omega$ zerlegt, durch $\xi,\eta,\zeta$, so dass $\frac{\xi}{\omega},\frac{\eta}{\omega},\frac{\zeta}{\omega}$ die Cosinus der Winkel sind, welche die Richtung der Kraft $\omega$ mit den Coordinatenaxen machen; endlich $PQ$ durch $r$, und $PS$ drücke die Richtung der Kraft aus.

Die hier erforderlichen Entwicklungen werden sich am leichtesten übersehen lassen, wenn wir alle hier vorkommenden Richtungen durch Punkte auf einer willkürlichen Kugelfläche bezeichnen (vergl. \textit{Disquiss. genn. circa superficies curvas}, art. 1). Es bezeichnen also (1), (2), (3) die Richtungen der drei Coordinatenaxen; (4) die Richtung der geraden Linie von $P$ nach $Q$; (5) die Richtung des Elements $QQ'$; (6) die Richtung der Kraft $\omega$, mit welcher das positive magnetische Fluidum 1 in $P$ durch das Stromelement $QQ'$ sollicitirt wird.
\HistoricalFoot{XI\textsubscript{1}.}{25}
\par\Needspace{4\baselineskip}\SourceLeaf{199}\HistoricalHead{194}{L}{PHYSIK.\quad NACHLASS.}
\noindent\hspace*{\parindent}Nach dem, was oben gesagt ist, wird also $\omega=\frac{\sin(4)(5)}{rr}ds$ sein, ferner (6) ein Pol des grössten Kreises durch (4) und (5), und zwar derjenige, welcher von diesem Kreisbogen links liegt, wenn er in dem Sinne von (4) nach (5) durchlaufen wird, das Innere der Kugel als unten betrachtet. Die drei Axen der Coordinaten $x,y,z$ nehmen wir in solcher Ordnung liegend an, wie drei Richtungen nach vorne, nach der rechten und nach oben, unter welcher Voraussetzung also (1), (2), (3) diejenigen Pole der grössten Kreisbögen (3)(2), (1)(3), (2)(1) sein werden, welche gegen dieselben ebenso liegen wie (6) gegen (4)(5).

Aus dem allgemeinen Lehrsatz V (\textit{Disqu. Gen.} art. 2) folgt nun, dass
\[
\begin{aligned}
&\cos(3)(4)\mathbin{.}\cos(2)(5)-\cos(2)(4)\mathbin{.}\cos(3)(5)\\
&\qquad=\sin(3)(2)\mathbin{.}\sin(4)(5)\mathbin{.}\cos(1)(6),
\end{aligned}
\]
\noindent oder da $\sin(3)(2)=1$,
\[
\cos(3)(4)\mathbin{.}\cos(2)(5)-\cos(2)(4)\mathbin{.}\cos(3)(5)=\frac{rr\omega}{ds}\mathbin{.}\cos(1)(6),
\]
\noindent oder da
\[
\begin{array}{ll}
\cos(3)(4)=\dfrac{z-c}{r},&\cos(2)(5)=\dfrac{dy}{ds}\\[5pt]
\cos(2)(4)=\dfrac{y-b}{r},&\cos(4)(5)=\dfrac{dz}{ds}
\end{array}
\]
\noindent{\small\itshape [Redaktioneller Zusatz ausgelassen.]}\par
\[
\omega\mathbin{.}\cos(1)(6)=\xi,
\]
\[
\begin{array}{@{}l@{\hspace{6em}}l}
\mathrm{I.}&\xi=\dfrac{(z-c)dy-(y-b)dz}{r^3}
\end{array}
\]
\noindent und ebenso erhält man
\[
\begin{array}{@{}l@{\hspace{6em}}l}
\mathrm{II.}&\eta=\dfrac{(x-a)dz-(z-c)dx}{r^3}\\[8pt]
\mathrm{III.}&\zeta=\dfrac{(y-b)dx-(x-a)dy}{r^3}.
\end{array}
\]
\noindent Man würde für $\xi,\eta,\zeta$ dieselben Ausdrücke mit entgegengesetzten Zeichen erhalten, wenn man für die drei Coordinatenaxen die entgegengesetzte Ordnung gewählt hätte.
\nopagebreak[4]\begin{center}\rule{.18\textwidth}{.35pt}\end{center}
\par\endgroup

\par\noindent[\textit{Redaktioneller Beitrag von Clemens Schaefer ausgelassen.}]\par
%% ---- begin parts/chronology_title_202.tex (inlined; the line after its last line continues the line that input it)
\clearpage\begingroup\NoSourceHead\pdfbookmark[0]{CHRONOLOGIE. NACHTRÄGE ZU BAND VI.}{orig-div-202-0}\hypertarget{orig-div-202-0}{}\zlabel{orig-div-202-0}\SourceLeaf{202}
\begin{center}
\vspace*{2.5in}
{\Large CHRONOLOGIE.}\\[.45in]
{\large NACHTRÄGE ZU BAND VI.}
\end{center}
\par\endgroup

%% ---- begin parts/chronology_I_204_205.tex (inlined; the line after its last line continues the line that input it)
\clearpage\begingroup\NoSourceHead\SourceLeaf{204}
\begin{center}
{\Large VERÖFFENTLICHUNGEN.}\\[1.8em]
{[I.]}\\[.8em]
\textbf{EINE LEICHTE METHODE, DEN OSTERSONNTAG ZU FINDEN.}\\[.7em]
\rule{.86\textwidth}{.35pt}\\[.2em]
{\small Astronomisches Jahrbuch für das Jahr 1814, Berlin 1811, S. 273.}\\[.2em]
\rule{.86\textwidth}{.35pt}
\end{center}\nopagebreak[4]
\noindent Im Julianischen Calender sey allemal $m=15$ und $n=6$.
\begin{center}
\begin{tabular}{@{}l r c r l l@{}}
Im Gregorian[ischen] von&1700&bis&1799&$m=23$&$n=3$.\\
&1800&&1899&$m=23$&$n=4$.
\end{tabular}
\end{center}
\begin{center}\small\setlength{\tabcolsep}{1.8pt}
\begin{tabular}{@{}cccccccccccl@{}}
Man&theile&das&vorgegebene&Jahr&durch&19&und&nenne&den&Rest&$a$,\\
»&»&»&»&»&»&4&»&»&»&»&$b$,\\
»&»&»&»&»&»&7&»&»&»&»&$c$,
\end{tabular}
\end{center}
\noindent Ferner [theile man]
\begin{center}\small\setlength{\tabcolsep}{3pt}
\begin{tabular}{@{}cclcccccc l@{}}
die&Anzahl&$(19a+m)$&durch&30&»&»&»&»&$d$,\\
»&»&$(2b+4c+6d+n)$&»&7&»&»&»&»&$e$.
\end{tabular}
\end{center}
\noindent So ist der \textls[120]{Ostersonntag} in beiden Calendern der $22+d+e$ März*).
\begingroup\GaussNewcommand{\thefootnote}{}\footnotetext{*) Wenn im gregor[ianischen] Calender die Rechnung Ostern am 26st. April giebt, setzt man allemal den 19t. und wenn sie den 25st. bringt, den 18t.}\endgroup
\begin{center}Z. B. für 1812.\end{center}
\[
\begin{array}{r@{\;}l}
&1812\\[-8pt]19)&\rule{2em}{.35pt}\\[-3pt]&\text{rest. }7=a
\end{array}
\qquad
\begin{array}{r@{\;}l}
&1812\\[-8pt]4)&\rule{2em}{.35pt}\\[-3pt]&\text{rest. }0=b
\end{array}
\qquad
\begin{array}{r@{\;}l}
&1812\\[-8pt]7)&\rule{2em}{.35pt}\\[-3pt]&\text{rest. }6=c.
\end{array}
\]
\begin{center}Für den Jul[ianischen] Calender.\end{center}
\[
\begin{array}{r@{\;}l}
(19\mathbin{.}7)+15=&148\\[-6pt]30)&\rule{2em}{.35pt}\\[-3pt]&\text{rest. }28=d
\end{array}
\qquad
\begin{array}{r@{\;}l}
(2\mathbin{.}0)+(4\mathbin{.}6)+(6\mathbin{.}28)+6=&198\\[-6pt]7)&\rule{2em}{.35pt}\\[-3pt]&\text{rest. }2=e
\end{array}
\]
\[
22+28+2\text{ März}=52\text{ März}=21\text{ April der Ostersonntag.}
\]
\par\Needspace{10\baselineskip}\SourceLeaf{205}\HistoricalHead{200}{L}{CHRONOLOGIE.\quad VERÖFFENTLICHUNGEN.}
\begin{center}Für den Gregor[ianischen] Calender.\end{center}
\[
\begin{array}{r@{\;}l}
(19\mathbin{.}7)+23=&156\\[-6pt]30)&\rule{2em}{.35pt}\\[-3pt]&\text{rest. }6=d
\end{array}
\qquad
\begin{array}{r@{\;}l}
(2\mathbin{.}0)+(4\mathbin{.}6)+(6\mathbin{.}6)+4=&64\\[-6pt]7)&\rule{2em}{.35pt}\\[-3pt]&\text{rest. }1=e
\end{array}
\]
\[
22+6+1\text{ März}=29\text{ März der Ostersonntag.}
\]
\par\Needspace{6\baselineskip}\begin{center}\textbf{BEMERKUNG.}\end{center}\nopagebreak[4]
\begingroup\small
\noindent\hspace*{\parindent}Bei den Angaben dieser Notiz hat \textsc{Gauss} nicht berücksichtigt, daß in den Jahren 1700 bis 1899 Ostern im gregorianischen Kalender zweimal auf den 25. April fällt, nämlich 1734 und 1886. Für diese zwei Jahre ergibt die Rechnung den 25. April, und Ostern ist auch tatsächlich an diesem Tage zu begehen, da die Zahl $11m+11$ durch 30 dividiert, einen Rest liefert, der größer als 19 ist; nur sofern $11m+11$, durch 30 dividiert, einen Rest gibt, der kleiner als 19 ist, wird Ostern, wenn aus der Rechnung der 25. April folgt, nicht an diesem Tage, sondern am 18. April begangen, wie \textsc{Gauss} in seiner ersten Veröffentlichung*) richtig angibt.\begingroup\GaussNewcommand{\thefootnote}{}\footnotetext{*) \textsc{Gauss}, \textit{Berechnung des Osterfestes}, Monatliche Correspondenz zur Beförderung der Erd- und Himmels-Kunde, herausgeg. vom Freiherrn v. \textsc{Zach} 2, August 1800, S. 121, Werke VI, S. 73 ff., vgl. S. 79 unter II; die für die Jahre 1700 bis 1899 giltige Zahl $m=23$ gehört auch nicht zu den a. a. O. S. 79, Z. 8 v. u. verzeichneten acht Ausnahmewerten. Auch \textsc{Gauss}' Angabe in seiner zweiten Veröffentlichung, \textit{Noch etwas über die Bestimmung des Osterfestes}, Braunschweigisches Magazin 1807 September 12, Werke VI, S. 85, Z. 15 v. u., nach der für die Verlegung des Osterfestes vom 25. auf den 18. April erforderlich ist, daß der Rest der Division der Jahreszahl durch 19 mindestens gleich 11 wird, ist völlig korrekt; diese Bedingung trifft offenbar für die Jahre 1734 und 1886 nicht zu.}\endgroup\ In ihr führt er sogar 1734 und 1886 als Jahre mit dem absolut spätesten Osterdatum an (Werke VI, S. 74, vorletzte und letzte Zeile). Daß Ostern unter Umständen am 25. April zu feiern ist, hat übrigens auch der Freiherr v. \textsc{Zach}**) bei seiner ersten Wiedergabe der \textsc{Gauss}schen Osterformel nicht beachtet.\begingroup\GaussNewcommand{\thefootnote}{}\footnotetext{**) \textit{Tables abrégées et portatives de la lune} par le Baron \textsc{de Zach}, Florence 1809. Die Osterformel findet man a. a. O. S. 67, auf S. XIII wird \textsc{Gauss} als ihr Urheber genannt.}\endgroup\ Trotzdem er sich an \textsc{Gauss}' erste Publikation in der Bezeichnung anschließt, ist nach seinen Angaben Ostern \textls[120]{stets} am 18. April zu begehen, wenn sich durch die Rechnung der 25. April ergibt. Auch \textsc{Delambre} hat in seinem \textit{Abrégé d'Astronomie}, Paris 1813, S. 647 sowie in seiner \textit{Astronomie théorique et pratique} III, Paris 1814, S. 712 die unrichtige Angabe, daß Ostern im gregorianischen Kalender nie auf den 25. April fallen kann. Seine irrigen Angaben hat \textsc{Delambre} später***) verbessert.\begingroup\GaussNewcommand{\thefootnote}{}\footnotetext{***) \textsc{Delambre}, \textit{Formules pour calculer la Lettre Dominicale, le Nombre d'Or, l'Epacte et la fête de Pâques, pour une année Grégorienne ou Julienne quelconque}, Connaissance des tems pour l'an 1817, Paris 1815, S. 307 ff., insbesondere S. 315; vergl. auch \textsc{Delambre}, \textit{Histoire de l'Astronomie moderne} I, Paris 1821, S. 24.}\endgroup\ Auch v. \textsc{Zach} hat$\dagger$) bei einer erneuten Wiedergabe der \textsc{Gauss}schen Osterformel richtige Angaben über den 25. April als Osterdatum im gregorianischen Kalender gemacht.\begingroup\GaussNewcommand{\thefootnote}{}\footnotetext{$\dagger$) Baron \textsc{de Zach}, \textit{Notes}, Correspondance astronomique I, Genua 1818, S. 568.}\endgroup
\nopagebreak[4]\begin{flushright}\textsc{Loewy.}\end{flushright}
\endgroup
\nopagebreak[4]\begin{center}\rule{.24\textwidth}{.35pt}\end{center}
\par\endgroup

%% ---- begin parts/chronology_II_206_207.tex (inlined; the line after its last line continues the line that input it)
\par\begingroup\NoSourceHead\par\Needspace{13\baselineskip}\SourceLeaf{206}
\begin{center}
{[II.]}\\[.8em]
\textbf{BERICHTIGUNG ZU DEM AUFSATZE:}\\[.4em]
\textbf{BERECHNUNG DES OSTERFESTES MON. CORR. 1800 AUG. S. 121[*)].}\\[.7em]
\rule{\textwidth}{.35pt}\\[.2em]
{\small Zeitschrift für Astronomie und verwandte Wissenschaften, herausgeg. von v. \textsc{Lindenau} u. \textsc{Bohnenberger},\\
1, 1816 Jan. u. Febr., S. 158.}\\[.2em]
\rule{\textwidth}{.35pt}
\end{center}
\begingroup\GaussNewcommand{\thefootnote}{}\footnotetext{[*) Werke VI, S. 73.]}\endgroup
\noindent\hspace*{\parindent}Die Hülfsgrösse $M$ wird durch die S. 129 [Werke VI, S. 78] gegebene Regel vom Jahre 4200 bis 4300, von 4500 bis 4600, von 4800 bis 4900 u. s. f. um eine Einheit zu klein gefunden, und in spätern Jahrhundert[en] kann der Unterschied zwischen dem Resultate jener Regel und dem, was die Einrichtung des gregorianischen Kalenders erfordert, immer grösser werden. Ich verdanke diese Bemerkung dem Hrn. Dr. \textsc{Tittel} aus Erlau, welcher sich gegenwärtig in Göttingen aufhält, und mit ausgezeichnetem Eifer dem Studium der astronomischen Wissenschaften widmet.

Der Grund dieses Unterschieds liegt in dem von mir bey Aufstellung jener Regel nicht beachteten Umstande, dass die Urheber des gregorianischen Kalenders die sogenannte Mondsgleichung, die bis 3900 incl. aller 300 Jahre angebracht wird, von 4200 auf 4300 verlegen, weil ihrer Meinung nach diese Gleichung eigentlich aller $312\frac12$ Jahr einmal angebracht werden muss. Ohne mich hier auf die Frage einzulassen, ob durch diese Anordnung der beabsichtigte Zweck erreicht wird, bemerke ich nur, dass meine Regel mit der Einrichtung des gregorianischen Kalenders, wie er ist, leicht in völlige Übereinstimmung gebracht werden kann, wenn nur für die Zahl $p$ nicht wie a. a. O. vorgeschrieben ist, der Quotient bey Division der Zahl $k$ mit 3, sondern der Quotient bey Division der Zahl $13+8k$ mit 25 angenommen wird.
\HistoricalFoot{XI\textsubscript{1}.}{26}
\par\Needspace{10\baselineskip}\SourceLeaf{207}\HistoricalHead{202}{L}{CHRONOLOGIE.\quad VERÖFFENTLICHUNGEN.}
\begin{center}\textbf{BEMERKUNGEN.}\end{center}\nopagebreak[4]
\begingroup\small
\noindent\hspace*{\parindent}Daß \textsc{Gauss}' ursprüngliche Vorschrift (Monatliche Correspondenz der Erd- und Himmels-Kunde 2, August 1800, S. 128, Werke VI, S. 78) über die Bestimmung der Zahl $p$ vom Jahre 4200 an ihre Gültigkeit verliert, hat vor \textsc{Gauss} als erster \textsc{Français}*) öffentlich festgestellt und gleichzeitig die Zahl $p$ durch die Formel $p=Q\left(\dfrac{k-Q\left(\dfrac{k-17}{25}\right)}{3}\right)$ bestimmt, die unbeschränkte Gültigkeit hat; hierbei soll allgemein $Q\left(\dfrac{a}{b}\right)$ den ganzzahligen Quotienten bedeuten, der sich bei Division der ganzen Zahl $a$ durch die ganze Zahl $b$ ergibt.\begingroup\GaussNewcommand{\thefootnote}{}\footnotetext{*) J. F. \textsc{Français}, \textit{Solution directe des principaux problèmes du calendrier}, Annales de Mathématiques pures et appliquées, 4, 1813, S. 273.}\endgroup\ Für die Rechnung ist \textsc{Français}' Formel etwas bequemer als die \textsc{Gauss}sche Festsetzung $p=Q\left(\dfrac{8k+13}{25}\right)$, die \textsc{Gauss} auch handschriftlich in sein Exemplar der Monatlichen Correspondenz 2, S. 128 eingetragen hat (Vergl. Werke VI, S. 79, Z. 5 v. u.). Weiter ist vor \textsc{Gauss}' Veröffentlichung \textsc{Delambre} in der oben S. 200, dritte Fußnote genannten Abhandlung (vergl. besonders a. a. O. S. 316), anscheinend ohne \textsc{Français}' Aufsatz zu kennen, auf die gleiche Verbesserung wie dieser gekommen. Vergl. ferner \textsc{Delambre}, \textit{Histoire de l'Astronomie moderne}, t. I, Paris 1821, S. 25. Auch L. \textsc{Ciccolini}**) hat nach seinen Angaben seit 1813 erkannt, daß die \textsc{Gauss}sche Osterformel vom Jahre 4200 an eine Änderung erfordert; er hat daher die von $p$ abhängige \textsc{Gauss}sche Zahl $M$ (Werke VI, S. 78) in einer von \textsc{Gauss} abweichenden Weise bestimmt.\begingroup\GaussNewcommand{\thefootnote}{}\footnotetext{**) L. \textsc{Ciccolini}, \textit{Formole analitiche pel calcolo della Pasqua e correzione di quelle di Gauss con critiche osservazioni su quanto ha scritto del calendario il Delambre}, Roma 1817, vergl. Vorrede S. VII, sowie S. 76. Nachtrag hierzu: \textit{Al signor Francesco Carlini astronomo di Brera}, Biblioteca italiana 13, 1819, S. 350; vergl. auch die S. 346 voraufgehende Besprechung des \textsc{Ciccolini}schen Buches, als deren Verfasser \textsc{Carlini} anzusehen ist.}\endgroup\ Schließlich hat P. \textsc{Tittel}, der die vorstehende \textit{Berichtigung} veranlaßt hat, in seiner Arbeit \textit{Methodus technica, brevis, perfacilis ac perpetua construendi calendarium ecclesiasticum stylo tam novo quam vetere}, Goettingae 1816, § 11, Solutio I, S. 10***) bei der sogenannten Mondgleichung den Wert $Q\left(\dfrac{8k+13}{25}\right)$.\begingroup\GaussNewcommand{\thefootnote}{}\footnotetext{***) Diese Stelle gehört nicht zu denjenigen, die \textsc{Tittel} in der Einleitung seiner Schrift als von \textsc{Gauss} stammend bezeichnet; vergl. den folgenden Abschnitt [III.].}\endgroup

Infolge der für die Zahl $p$ notwendig werdenden Korrektur sind auch \textsc{Gauss}' Angaben in seinem Aufsatz \textit{Noch etwas über die Bestimmung des Osterfestes}, Braunschweigisches Magazin 1807 September 12 (Werke VI, S. 86), über diejenigen Jahrhunderte, für die Ostern im julianischen und im gregorianischen Kalender auf das gleiche Datum fällt, unzutreffend. Für den richtigen Wert $p=Q\left(\dfrac{8k+13}{25}\right)$ ergibt sich, daß bereits im 68. Jahrhundert, d. i. vom Jahre 6700 bis 6799, also weit früher als \textsc{Gauss} findet, Ostern in beiden Kalendern auf einerlei Datum fallen würde, wenn dieselben solange ungeändert im Gebrauch bleiben sollten. Einerlei Datum würde aber alsdann in den beiden Kalendern immer um 7 volle Wochen auseinander sein. Mit dem Jahre 6800 hört diese Übereinstimmung wieder auf und tritt von 20700 bis 20799 von neuem ein, wo aber der Unterschied 22 Wochen betragen würde. In diesem Sinne (vgl. \textsc{Franz Goldscheider}, \textit{Über die Gausssche Osterformel}, II. Teil, Wissenschaftliche Beilage zum Jahresbericht des Luisenstädtischen Realgymnasiums zu Berlin, Ostern 1899, S. 6 und 7) ist der Inhalt des vorletzten Abschnitts der angeführten \textsc{Gauss}schen Arbeit zu berichtigen.
\nopagebreak[4]\begin{flushright}\textsc{Loewy.}\end{flushright}
\endgroup
\nopagebreak[4]\begin{center}\rule{.24\textwidth}{.35pt}\end{center}
\par\endgroup

%% ---- begin parts/chronology_III_208_210.tex (inlined; the line after its last line continues the line that input it)
\par\begingroup\NoSourceHead\par\Needspace{13\baselineskip}\SourceLeaf{208}
\GaussNewcommand{\ChronMoon}{\mathord{\vcenter{\hbox{\begin{tikzpicture}[x=1ex,y=1ex]
\path[use as bounding box] (0,0) rectangle (.65,1.1);
\path[fill=black] (.6,1.1) .. controls (-.1,1.05) and (-.1,.05) .. (.6,0)
.. controls (.13,.2) and (.13,.9) .. (.6,1.1) -- cycle;
\end{tikzpicture}}}}}
\begin{center}
{[III.]}\\[.8em]
\textbf{[DE CALENDARIO ECCLESIASTICO.]}\\[.7em]
\rule{\textwidth}{.35pt}\\[.2em]
{\small P. \textsc{Tittel}, Methodus technica, brevis, perfacilis ac perpetua construendi Calendarium ecclesiasticum stylo\\
tam novo quam vetere, Goettingae 1816, pag. 7, 11, 13.}\\[.2em]
\rule{\textwidth}{.35pt}\\[1em]
\{§ 8.\\[.7em]
\textbf{Problema.}\\[.7em]
\textls[100]{Determinare numerum festivalem Stylo veteri pro quocunque anno dato.}\\[.7em]
\textbf{Solutio III.}
\end{center}
\noindent\hspace*{\parindent}Indice anni dati successive per numeros 19, 4, 7 diviso, oriatur ex divisione
\begin{center}
\begin{tabular}{@{}r l l r l l@{}}
1)&indicis dati . . .&per&19,&residuum&$a$\\
2)&indicis dati . . .&per&4,&residuum&$b$\\
3)&indicis dati . . .&per&7,&residuum&$c$\\
4)&numeri $19a+15$ . . .&per&30,&residuum&$d$\\
5)&numeri $2b+4c+6d+6$ . . .&per&7,&residuum&$e$.
\end{tabular}
\end{center}
\noindent\hspace*{\parindent}Erit absque ulla exceptione numerus festivalis quaesitus, aequalis summae: $d+e+1$.
\par\Needspace{11\baselineskip}\begin{center}
§ 12.\\[.7em]
\textbf{Problema.}\\[.7em]
\textls[100]{Calculare aequationem lunaesolarem pro quocunque anno assignato.}\\[.7em]
\textbf{Solutio.}
\end{center}
\noindent\hspace*{\parindent}Subtrahatur aequatio lunaris anni assignati per (§ 11.) calculata ab aequatione solari eiusdem anni, per (§ 10.) definita; differentia dividatur per 30, \HistoricalFoot{}{26\textsuperscript{*}}\HistoricalHead{204}{L}{CHRONOLOGIE.\quad VERÖFFENTLICHUNGEN.}\SourceLeaf{209}neglectoque quotiente notetur solummodo residuum, istud ipsum erit aequatio lunaesolaris quaesita. Si itaque aequationem solarem anni assignati $\odot$, lunarem $\ChronMoon$, lunaesolarem $\odot\ChronMoon$ vocemus; erit $\odot\ChronMoon={}$ residuo numeri $(\odot-\ChronMoon)$, per 30 divisi.
\begin{center}\textbf{Exempla.}\end{center}
\noindent\hspace*{\parindent}1) Aequatio lunaesolaris anni 1815 est: 6. Erat enim pro hoc anno in (§ 10.) $\odot=14$, in (§ 11.) $\ChronMoon=8$, adeoque $\odot\ChronMoon=6$.

2) Aequatio lunaesolaris anni 1783 erat: aeque 6. Erat enim pro anno hocce in (§ 10.) $\odot=13$, in (§ 11.) $\ChronMoon=7$, unde $\odot\ChronMoon=6$ sequitur.

3) Aequatio lunaesolaris anni 28066 erit 28. Nam pro hoc anno obtinuimus in (§ 10.) $\odot=210$, in (§ 11.) $\ChronMoon=92$, hinc $\odot-\ChronMoon=118$, adeoque $\odot\ChronMoon=28$.
\begin{center}
§ 14.\\[.7em]
\textbf{Problema.}\\[.7em]
\textls[100]{Determinare numerum festivalem cuiuscunque anni dati stylo novo.}\\[.7em]
\textbf{Solutio II.}
\end{center}
\noindent\hspace*{\parindent}A. Oriatur ex divisione:
\begin{center}
\begin{tabular}{@{}r l l r l l@{}}
1)&indicis anni dati&per&19,&residuum&$a$\\
2)&indicis anni dati&per&4,&residuum&$b$\\
3)&indicis anni dati&per&7,&residuum&$c$\\
4)&numeri $19a+17+\odot\ChronMoon$&per&30,&residuum&$d$\\
5)&numeri $2b+4c+6d+4+\odot$&per&7,&residuum&$e$.
\end{tabular}
\end{center}
\noindent\hspace*{\parindent}B. Numerus festivalis quaesitus erit aequalis numero: $(d+e+1)$, exceptis duobus casibus:

1) Si $d+e+1=36$ inveniatur. Aut

2) Si fuerit $d+e+1=35$, simulque $d=28$, $e=6$, et aequatio lunaesolaris aliquem ex sequentibus valoribus obtinuerit: 4, 7, 12, 15, 18, 23, 26, 29.

His enim duobus casibus numerus festivalis, lege ordinaria obtentus 7 unitatibus mulctandus est, adeoque fiet numerus festivalis casu primo $36-7=29$; casu vero secundo $28=35-7$.\}
\par\Needspace{10\baselineskip}\SourceLeaf{210}\HistoricalHead{205}{R}{BEMERKUNGEN.}
\begin{center}\textbf{BEMERKUNGEN.}\end{center}\nopagebreak[4]
\begingroup\small
\noindent\hspace*{\parindent}Die vorstehend abgedruckten Stellen aus \textsc{Tittel}s Werk werden durch die Worte der Einleitung: »Solutiones elegantissimas: in 8. § tertiam, in 12. § primam, in 14. § secundam in acceptis referendas habeo Viro celeberrimo \textsc{Carolo Friderico Gauss}« als von \textsc{Gauss} herrührend gekennzeichnet.

Da März $21+{}$ Festzahl das Osterdatum ergibt, so stimmt für den julianischen Kalender die Solutio III des § 8. mit der \textsc{Gauss}schen Vorschrift in den Werken VI, S. 78 völlig überein.

Nach \textsc{Tittel} (\textit{Methodus technica} § 11., S. 10) lautet die Mondgleichung
\[
\ChronMoon=Q\left(\frac{13+8k}{25}\right)+2
\]
\par\Needspace{9\baselineskip}\noindent und (ebenda § 10., S. 9) die Sonnengleichung\begingroup\GaussNewcommand{\thefootnote}{}\footnotetext{*) $k$ bedeute die Säkularzahl des Jahres $A$, also $k=Q\left(\frac{A}{100}\right)$; $Q$ und $R$ haben die Bedeutung von Quotient und Rest.}\endgroup
\[
\odot=k-Q\left(\frac{k}{4}\right)^{*)},
\]
\noindent also ist (siehe oben § 12.)
\[
\odot\ChronMoon=R\left(\frac{k-Q\left(\dfrac{k}{4}\right)-Q\left(\dfrac{13+8k}{25}\right)-2}{30}\right);
\]
\noindent mithin ergibt sich für die von \textsc{Gauss} (Werke VI, S. 78) mit $M$ bezeichnete Größe, wenn man gemäß der \textit{Berichtigung} (oben S. 201) $p=Q\left(\frac{13+8k}{25}\right)$ nimmt, die Kongruenz $M\equiv\odot\ChronMoon+17$ (mod. 30), und weiter wird $N\equiv\odot+4$ (mod. 7). Infolgedessen tritt für \textsc{Tittel}s Größe 4) der Ausdruck $19a+M$ und für seine Größe 5) der Ausdruck $2b+4c+6d+N$. Dies stimmt mit der von \textsc{Gauss} für den gregorianischen Kalender gegebenen Vorschrift überein (Werke VI, S. 78), wenn man bedenkt, daß Ostern an dem durch März $21+{}$ Festzahl bestimmten Tage gefeiert wird.
\nopagebreak[4]\begin{flushright}\textsc{Loewy.}\end{flushright}
\endgroup
\nopagebreak[4]\begin{center}\rule{.24\textwidth}{.35pt}\end{center}
\par\endgroup

%% ---- begin parts/chronology_nachlass_I_211_215.tex (inlined; the line after its last line continues the line that input it)
\par\begingroup\NoSourceHead\par\Needspace{13\baselineskip}\SourceLeaf{211}
\makeatletter\tagsleft@true\let\veqno\@@leqno\makeatother
\begin{center}
{\Large\textls[180]{NACHLASS.}}\\[1.5em]
{[I.]}\\[.8em]
\textbf{[DEN WOCHENTAG DES 1. JANUAR EINES JAHRES ZU FINDEN.\\
GÜLDENE ZAHL. EPAKTE. OSTERGRENZE.]}\\[.8em]
\rule{\textwidth}{.35pt}\\[.2em]
{\small [Handschriftliche Eintragung in: Sammlung astronomischer Tafeln, unter Aufsicht der Kgl. Preußischen Akademie der Wissenschaften, I. Band, Berlin 1776. — 1798 von \textsc{Gauss} erworben.]}\\[.2em]
\rule{\textwidth}{.35pt}
\end{center}\nopagebreak[4]
\noindent\hspace*{\parindent}Bezeichnet man den kleinsten positiven Rest einer Grösse $A$ nach dem Modulus $m$ durch $R:A$ (mod. $m$), so lassen sich alle Vorschriften des Gregori[ani]schen Kalenders auf folgende geschmeidige Art darstellen:
\begin{center}1.\end{center}\nopagebreak[4]
\noindent\hspace*{\parindent}Wenn man die Tage vom 1\textsuperscript{ten} Januar 1701 an zählt, d. i. diesen mit 1, den 2\textsuperscript{ten} mit 2, den 31\textsuperscript{ten} Dec. 1700 mit 0, den 30\textsuperscript{ten} mit $-1$ etc. bezeichnet, so ist der 1\textsuperscript{te} Januar in irgend einem Jahre $A$
\[
\begin{aligned}
={}&1+(A-1701)365+\frac14\bigl((A-1701)-R:(A-1701)\ \mathrm{mod.}\,4\bigr)\\
&-\frac1{100}\bigl((A-1701)-R:(A-1701)\ \mathrm{mod.}\,100\bigr)\\
&+\frac1{400}\bigl((A-1601)-R:(A-1601)\ \mathrm{mod.}\,400\bigr).
\end{aligned}
\]
\par\Needspace{7\baselineskip}\begin{center}2.\end{center}\nopagebreak[4]
\noindent\hspace*{\parindent}Die Wochentage Sonntag, Montag etc. mit 0, 1 etc. bezeichnet, ist der 1\textsuperscript{te} Januar irgend eines Jahres, qua Wochentag,\SourceLeaf{212}\HistoricalHead{207}{R}{WOCHENTAG DES 1. JANUAR. GÜLDENE ZAHL. EPAKTE. OSTERGRENZE.}
\[
\left.\begin{aligned}
\equiv{}&6+A+(2A+5R:(A-1)\ \mathrm{mod.}\,4)\\
&+(3A+4R:(A-1)\ \mathrm{mod.}\,100)\\
&+(A+2+6R:(A-1)\ \mathrm{mod.}\,400)
\end{aligned}\right\}\ \mathrm{mod.}\,7.
\]
\noindent Also von 1601 bis 2000
\[
\equiv6+6A+5R:(A-1)\ \mathrm{mod.}\,4+4R:(A-1)\ \mathrm{mod.}\,100.
\]
\noindent Allgemein
\[
\begin{aligned}
\equiv{}&1+5R:(A-1)\ \mathrm{mod.}\,4+4R:(A-1)\ \mathrm{mod.}\,100\\
&+6R:(A-1)\ \mathrm{mod.}\,400.
\end{aligned}
\]
\begin{center}3.\end{center}\nopagebreak[4]
\noindent\hspace*{\parindent}Güldene Zahl $=1+R:A$ (mod. 19).\par
\noindent\hspace*{\parindent}Epakte von 1700 bis $1900\equiv11(R:A\ \mathrm{mod.}\,19)\ \mathrm{mod.}\,30$.\par
\noindent\hspace*{\parindent}Ostergrenze
\[
\begin{aligned}
&18\ \text{April}-R:(5+11R:A\ \mathrm{mod.}\,19)\ \mathrm{mod.}\,30\\
={}&21\ \text{Merz}+R:(23+19\text{[*)]}R:A\ \mathrm{mod.}\,19)\ \mathrm{mod.}\,30.
\end{aligned}
\]
\begingroup\GaussNewcommand{\thefootnote}{}\footnotetext{[*) In der Handschrift steht hier irrtümlich 11 statt 19.]}\endgroup
\par\Needspace{7\baselineskip}\begin{center}\textbf{BEMERKUNGEN ZU 1 UND 2.}\end{center}\nopagebreak[4]
\begingroup\small
\noindent\hspace*{\parindent}Wählt man den 31. Dezember 1700 als Ausgangstermin, zählt diesen, wie es \textsc{Gauss} verlangt, mit 0, den ihm folgenden 1. Januar 1701 mit 1 u.s.w., so sind bis zum 1. Januar des Jahres $A$ ($A\geqq1701$), diesen Tag mitgerechnet, entsprechend den 365 regulären Tagen eines Jahres $1+(A-1701)\mathbin{.}365$ Tage vergangen. \par\Needspace{24\baselineskip}\noindent Hierzu kämen, wenn jedes vierte Jahr ein Schaltjahr wäre, noch die Schalttage in der Anzahl
\[
Q\left(\frac{A-1701}{4}\right)^{**)}.
\]
\begingroup\GaussNewcommand{\thefootnote}{}\footnotetext{**) Sind $a$ und $b$ irgend welche ganze Zahlen ($b>0$), so soll $R\left(\frac ab\right)$ den kleinsten nicht negativen Rest der Division von $a$ durch $b$ und $Q\left(\frac ab\right)$ den zugehörigen Quotienten bedeuten. (Für $R\left(\frac ab\right)$ schreibt \textsc{Gauss} $R:a$ (mod. $b$); der oben S. 206, erste Textzeile von \textsc{Gauss} gegebenen Definition des Symbols $R:a$ (mod. $b$) muß also noch hinzugefügt werden, daß man ihm den Wert Null beizulegen hat, wenn $a$ durch $b$ teilbar ist.) Z. B. ist für $A=1696$:
\[
\begin{gathered}
Q\left(\frac{1696-1701}{4}\right)=-2,\quad R\left(-\frac54\right)=3,\\
Q\left(\frac{1696-1701}{100}\right)=-1,\quad R\left(-\frac5{100}\right)=95.
\end{gathered}
\]
Bei dieser Festsetzung gibt (vergl. den Artikel 1, oben S. 206) für $A<1701$ die negative Zahl
\[
\begin{aligned}
&1+(A-1701)\mathbin{.}365+Q\left(\frac{A-1701}{4}\right)\\
&\qquad-Q\left(\frac{A-1701}{100}\right)+Q\left(\frac{A-1601}{400}\right)
\end{aligned}
\]
an, wieviel Tage der 1. Januar des Jahres $A$ vor dem 31. Dezember 1700 liegt. Mithin wird auch der Wochentag des 1. Januar eines Jahres $A<1701$ durch unsere Formel (2) (siehe oben im Text) bestimmt, so daß der von \textsc{Gauss} im Artikel 2 gegebenen Regel allgemeine Gültigkeit seit der Einführung des gregorianischen Kalenders, auch für $A<1701$, zukommt.}\endgroup
\par\Needspace{4\baselineskip}\SourceLeaf{213}\HistoricalHead{208}{L}{CHRONOLOGIE. NACHLASS.}
\noindent Nun sind aber die durch 400 nicht teilbaren Säkularjahre keine Schaltjahre, folglich ist dem Ausdruck
\[
1+(A-1701)\mathbin{.}365+Q\left(\frac{A-1701}{4}\right)
\]
\noindent noch die Zahl
\[
-Q\left(\frac{A-1701}{100}\right)+Q\left(\frac{A-1601}{400}\right)
\]
\noindent beizufügen; die zu subtrahierende Größe gibt nämlich die Anzahl der Schalttage, die ausfallen würden, wenn \textls[120]{kein} Säkularjahr ein Schaltjahr wäre, die zu addierende Größe bestimmt die Anzahl der Schalttage, die hinzutreten, da die durch 400 teilbaren Säkularjahre Schaltjahre sind.

Bedeuten $\lambda$ und $a$ ganze positive Zahlen, so hat man
\[
A-a=\lambda Q\left(\frac{A-a}{\lambda}\right)+R\left(\frac{A-a}{\lambda}\right)
\]
\noindent oder
\begin{equation}
Q\left(\frac{A-a}{\lambda}\right)=\frac1\lambda\left\{A-a-R\left(\frac{A-a}{\lambda}\right)\right\}.\tag*{(1)}
\end{equation}
\noindent Wendet man die Gleichung (1) der Reihe nach an erstens für $a=1701$ und $\lambda=4$, zweitens für $a=1701$ und $\lambda=100$, drittens für $a=1601$ und $\lambda=400$, so wird
\[
\begin{aligned}
&1+(A-1701)\mathbin{.}365+Q\left(\frac{A-1701}{4}\right)-Q\left(\frac{A-1701}{100}\right)+Q\left(\frac{A-1601}{400}\right)\\
&\quad=1+(A-1701)\mathbin{.}365+\frac14\left[(A-1701)-R\left(\frac{A-1701}{4}\right)\right]\\
&\qquad\qquad-\frac1{100}\left[(A-1701)-R\left(\frac{A-1701}{100}\right)\right]\\
&\qquad\qquad+\frac1{400}\left[(A-1601)-R\left(\frac{A-1601}{400}\right)\right],
\end{aligned}
\]
\noindent wie \textsc{Gauss} im Artikel 1 angibt.

Der 1. Januar 1701 war ein Samstag; zählt man nach \textsc{Gauss} die Wochentage in der Reihenfolge Sonntag, Montag u.s.w. mit 0, 1 u.s.w., so erhält Samstag die Nummer 6. Die Zahl, die dem Wochentag des 1. Januar des Jahres $A$ entspricht, ist daher kongruent
\begin{equation}
\begin{aligned}
&6+(A-1701)\mathbin{.}365+Q\left(\frac{A-1701}{4}\right)-Q\left(\frac{A-1701}{100}\right)+Q\left(\frac{A-1601}{400}\right)\\
&\quad\equiv6+A+\left[Q\left(\frac{A-1}{4}\right)-425\right]-\left[Q\left(\frac{A-1}{100}\right)-17\right]\\
&\qquad\qquad+\left[Q\left(\frac{A-1}{400}\right)-4\right]\quad(\mathrm{mod.}\,7).
\end{aligned}\tag*{(2)}
\end{equation}
\noindent Multipliziert man die Identität
\[
A-1=4Q\left(\frac{A-1}{4}\right)+R\left(\frac{A-1}{4}\right)
\]
\noindent mit 2, so wird
\[
2A-2=8Q\left(\frac{A-1}{4}\right)+2R\left(\frac{A-1}{4}\right)
\]
\noindent und folglich
\begin{equation}
Q\left(\frac{A-1}{4}\right)\equiv2A-2-2R\left(\frac{A-1}{4}\right)\quad(\mathrm{mod.}\,7).\tag*{(3)}
\end{equation}
\par\Needspace{4\baselineskip}\SourceLeaf{214}\HistoricalHead{209}{R}{BEMERKUNGEN.}
\noindent Multipliziert man die Identität
\[
A-1=100Q\left(\frac{A-1}{100}\right)+R\left(\frac{A-1}{100}\right)
\]
\noindent mit 3, so wird
\[
3A-3=300Q\left(\frac{A-1}{100}\right)+3R\left(\frac{A-1}{100}\right)
\]
\noindent und folglich
\[
3A-3\equiv6Q\left(\frac{A-1}{100}\right)+3R\left(\frac{A-1}{100}\right)\quad(\mathrm{mod.}\,7)
\]
\noindent oder
\begin{equation}
-Q\left(\frac{A-1}{100}\right)\equiv3A-3+4R\left(\frac{A-1}{100}\right)\quad(\mathrm{mod.}\,7).\tag*{(4)}
\end{equation}
\noindent Weiter ist
\[
A-1=400Q\left(\frac{A-1}{400}\right)+R\left(\frac{A-1}{400}\right)
\]
\noindent und folglich
\begin{equation}
Q\left(\frac{A-1}{400}\right)\equiv A-1+6R\left(\frac{A-1}{400}\right)\quad(\mathrm{mod.}\,7).\tag*{(5)}
\end{equation}
\noindent Setzt man für $Q\left(\frac{A-1}{4}\right)$, $-Q\left(\frac{A-1}{100}\right)$ und $Q\left(\frac{A-1}{400}\right)$ ihre Werte aus (3), (4) und (5) in (2) ein, so geht (2) über in
\[
\begin{aligned}
&6+A+\left[2A-2-2R\left(\frac{A-1}{4}\right)-425\right]\\
&\qquad+\left[3A-3+4R\left(\frac{A-1}{100}\right)+17\right]+\left[A-1+6R\left(\frac{A-1}{400}\right)-4\right]\\
&\quad\equiv6+A+\left[2A+5R\left(\frac{A-1}{4}\right)\right]+\left[3A+4R\left(\frac{A-1}{100}\right)\right]\\
&\qquad\qquad+\left[A+2+6R\left(\frac{A-1}{400}\right)\right]\quad(\mathrm{mod.}\,7)\\
&\quad\equiv1+5R\left(\frac{A-1}{4}\right)+4R\left(\frac{A-1}{100}\right)+6R\left(\frac{A-1}{400}\right)\quad(\mathrm{mod.}\,7).
\end{aligned}
\]

Dies ist das Resultat von \textsc{Gauss}. Seine Angaben über die Jahre von 1601 bis 2000 ergeben sich aus der Tatsache, daß in diesem Zeitraum die Säkularjahre keine Schaltjahre sind und infolgedessen in der Formel (2) das Glied $Q\left(\frac{A-1601}{400}\right)$, also in der vorletzten Formel das Glied $A+2+6R\left(\frac{A-1}{400}\right)$ fortgelassen werden kann.
\par\Needspace{7\baselineskip}\begin{center}\textbf{BEMERKUNGEN ZU 3.}\end{center}\nopagebreak[4]
\noindent\hspace*{\parindent}Die goldene Zahl, die Ordnungszahl des Jahres $A$ im 19jährigen Mondzyklus ist, wie \textsc{Gauss} angibt, $1+R\left(\frac A{19}\right)$ (vergl. auch Werke VI, S. 75).

Die gregorianische Epakte hat für das Jahr $A$ den Wert
\[
E=R\left(\frac{53+11R\left(\dfrac A{19}\right)-M}{30}\right),
\] \HistoricalFoot{XI\textsubscript{1}.}{27}\noindent wobei
\[
M=R\left(\frac{15+k-Q\left(\dfrac{8k+13}{25}\right)-Q\left(\dfrac k4\right)}{30}\right),\quad k=Q\left(\frac A{100}\right)
\]
\noindent zu nehmen ist. Die gregorianische Ostergrenze (d. h. der Ostervollmond) fällt auf
\[
\text{März }21+R\left(\frac{M+19R\left(\dfrac A{19}\right)}{30}\right);
\]
\par\Needspace{4\baselineskip}\SourceLeaf{215}\HistoricalHead{210}{L}{CHRONOLOGIE. NACHLASS.}
\noindent wenn jedoch der 19. April herauskommt, so ist allemal der 18. zu nehmen, und wenn sich der 18. April ergibt und zugleich $R\left(\frac A{19}\right)>10$ ist, der 17. April. Der erste Ausnahmefall
\[
R\left(\frac{M+19R\left(\dfrac A{19}\right)}{30}\right)=29
\]
\noindent ist nur möglich, wenn $M$ einen der von \textsc{Gauss}, Werke VI, S. 79 angegebenen 19 Werte
\[
0,\ 2,\ 3,\ 5,\ 6,\ 8,\ 10,\ 11,\ 13,\ 14,\ 16,\ 17,\ 19,\ 21,\ 22,\ 24,\ 25,\ 27,\ 29
\]
\noindent besitzt; der zweite Ausnahmefall
\[
R\left(\frac{M+19R\left(\dfrac A{19}\right)}{30}\right)=28,\quad R\left(\frac A{19}\right)>10
\]
\noindent kann nur eintreten, wenn $M$ einen der von \textsc{Gauss} ebenda angegebenen 8 Werte
\[
2,\ 5,\ 10,\ 13,\ 16,\ 21,\ 24,\ 29
\]
\noindent hat. Setzt man also
\[
R\left(\frac{M+19R\left(\dfrac A{19}\right)}{30}\right)=d,\quad R\left(\frac A{19}\right)=a,
\]
\noindent so wird die gregorianische Ostergrenze \textls[120]{ausnahmslos} bestimmt durch die Formel
\[
\text{März }21+d-Q\left(\frac{d+Q\left(\dfrac a{11}\right)}{29}\right).
\]

Für die Jahre 1700 bis 1899 hat $M$ den Wert 23; für diesen Zeitraum ergibt sich also in Übereinstimmung mit der Angabe von \textsc{Gauss} (oben S. 207, Artikel 3)
\[
E=R\left(\frac{11R\left(\dfrac A{19}\right)}{30}\right).
\]
\noindent Da der Wert $M=23$ bei den beiden besprochenen Ausnahmefällen nicht auftritt, wird die Ostergrenze für die Jahre 1700 bis 1899, wie \textsc{Gauss} a. a. O. und auch in seiner ersten Veröffentlichung Werke VI, S. 75 angibt, durch die Formel
\[
\text{März }21+R\left(\frac{23+19R\left(\dfrac A{19}\right)}{30}\right)=\text{April }18-R\left(\frac{5+11R\left(\dfrac A{19}\right)}{30}\right)
\]
\noindent bestimmt, ohne daß hier eine Korrektur erforderlich wäre.
\nopagebreak[4]\begin{flushright}\textsc{Loewy.}\end{flushright}
{\normalsize \nopagebreak[4]\begin{center}\rule{.24\textwidth}{.35pt}\end{center}}
\par\endgroup\endgroup

%% ---- begin parts/chronology_nachlass_II_216_219.tex (inlined; the line after its last line continues the line that input it)
\par\begingroup
\par\Needspace{13\baselineskip}\SourceLeaf{216}\NoSourceHead
\begin{center}
[II.]\par\medskip
\large PRAECEPTA UNIVERSALIA AD COMPUTANDUM DIEM PASCHATIS\par
ANNI CUIUSLIBET DATI SECUNDUM CALENDARIUM TUM\par
GREGORIANUM TUM IULIANUM.
\end{center}\nopagebreak[4]
\noindent\rule{\textwidth}{0.4pt}
\begin{center}\small
[Handschriftliche Eintragung in \textsc{Christian Wolf}, Elementa matheseos universae, tomus IV. --- Von \textsc{Gauss} 1800 erworben.]
\end{center}
\noindent\rule{\textwidth}{0.4pt}
\begin{center}
\setlength{\tabcolsep}{5pt}\GaussNewcommand{\arraystretch}{1.3}
\begin{tabular}{|c|c|c|}\hline
Prodeat ex divisione & per & residuum (minimum positivum)\\
Numeri anni & $19$ & $a$\\
Numeri anni & $4$ & $b$\\
Numeri anni & $7$ & $c$\\
$19a+M$ & $30$ & $d$\\
$2b+4c+6d+N$ & $7$ & $e$\\\hline
\multicolumn{3}{|c|}{Eritque dies Paschatis $22+d+e$ Mart. sive $d+e-9$ April.}\\\hline
\end{tabular}
\end{center}
\begin{center}
Ex[emplum] pro $1715$.
\[
\begin{array}{rc}
a&5\\
b&3\\
c&0\\
19a+M&118\\
d&28\\
2b+4c+6d+N&177\\
e&2
\end{array}
\]
Pascha $21$ Apr.
\end{center}
\noindent\hspace*{\parindent}In Calendario Iuliano semper est $M=15$, $N=6$.
\HistoricalFoot{}{$27^{\ast}$}

\par\Needspace{4\baselineskip}\SourceLeaf{217}\HistoricalHead{212}{L}{CHRONOLOGIE.\quad NACHLASS.}
In Gregoriano vero hi numeri per centenos saltem annos valores invariabiles habent; et quidem est
\begin{center}\small
\setlength{\tabcolsep}{3pt}\GaussNewcommand{\arraystretch}{1.25}
\begin{tabular}{rcc|rcc}
Ab Introd. C. G. usque ad $1699$ & $M=22$ & $N=2$ & $2300$---$2399$ & $M=26$ & $N=1$\\
$1700$---$1799$ & $23$ & $3$ & $2400$---$2499$ & $25$ & $1$\\
$1800$---$1899$ & $23$ & $4$ & $2500$---$2599$ & $26$ & $2$\\
$1900$---$1999$ & $24$ & $5$ & $2600$---$2699$ & $27$ & $3$\\
$2000$---$2099$ & $24$ & $5$ & $2700$---$2799$ & $27$ & $4$\\
$2100$---$2199$ & $24$ & $6$ & $2800$---$2899$ & $27$ & $4$\\
$2200$---$2299$ & $25$ & $0$ & $2900$---$2999$ & $28$ & $5$
\end{tabular}\par
etc.
\end{center}
\par\Needspace{7\baselineskip}\noindent Generaliter in Calendario Greg[oriano] inveniuntur valores ipsorum $M$, $N$ per centenis annis a $100k$ usque ad $100k+99$ sequenti modo:
\begin{center}
Dividatur $k$ per $\left|\begin{smallmatrix}3\\4\end{smallmatrix}\right|$ et oriatur inde quotiens abiecto residuo $\left|\begin{smallmatrix}p\\q\end{smallmatrix}\right|$ eritque
\end{center}
\[
\begin{aligned}
M&\equiv15+k-p-q\quad(\text{M[od.]}\ 30)\\
N&\equiv4+k-q\quad(\text{M[od.]}\ 7).
\end{aligned}
\]

\textls[120]{Duae ab his regulis dantur Exceptiones in Calend. Greg.}

1) Quoties calculus producit $26^{\mathrm{tum}}$ April. pro die Paschatis, sumi debet ipsius loco $19^{\mathrm{mus}}$ Apr. ---

Hic casus occurrere nequit, nisi in saeculis, ubi $11(M+1)$ per $30$ divisus praebet residuum minus quam $19$, puta ubi $M\equiv0,\allowbreak 2,\allowbreak 3,\allowbreak 5,\allowbreak 6,\allowbreak 8,\allowbreak 10,\allowbreak 11,\allowbreak 13,\allowbreak 14,\allowbreak 16,\allowbreak 17,\allowbreak 19,\allowbreak 21,\allowbreak 22,\allowbreak 24,\allowbreak 25,\allowbreak 27,\allowbreak 29$.

2) Quoties evadit $d=28$, $e=6$ atque insuper $11(M+1)$ per $30$ divisus producit residuum minus quam $8$, Pascha celebratur non $25^{\mathrm{to}}$ April., sed $18^{\mathrm{vo}}$ April. Ad hunc finem esse debet $M=2,\allowbreak 5,\allowbreak 10,\allowbreak 13,\allowbreak 16,\allowbreak 21,\allowbreak 24,\allowbreak 29$.

\begin{center}\small BEMERKUNGEN.\end{center}\nopagebreak[4]
\begingroup\small
\noindent\hspace*{\parindent}Die vorliegende Eintragung scheint \textsc{Gauss} erst nach seiner Veröffentlichung \textit{Berechnung des Osterfestes} in der Monatlichen Correspondenz zur Beförderung der Erd- und Himmels-Kunde 2, August 1800, S. 121, Werke VI, S. 73, gemacht zu haben. In der hier vorliegenden Aufzeichnung wird bei dem zweiten Ausnahmefalle bemerkt, daß für die in Frage kommenden $8$ Werte des $M$ der Ausdruck $11(M+1)$ durch $30$ dividiert einen Rest gibt, der sogar kleiner als $8$ ist, nicht nur, wie es in \textsc{Gauss}' Veröffentlichung heißt, \HistoricalHead{213}{R}{BEMERKUNGEN.}\SourceLeaf{218}kleiner als $19$ (siehe Werke VI, S. 79, Z. 12 v. u.); ferner werden hier die Werte von $M$ und $N$ bis für das Jahr $2999$ statt wie dort bis $2499$ angegeben.

In \textsc{Kästners} \textit{Anfangsgründen der angewandten Mathematik} (Der mathematischen Anfangsgründe zweyter Theil), Zweyte Abtheilung, von \textsc{Gauss} 1791 erworben, hat \textsc{Gauss} auch eine Eintragung über die Bestimmung des Osterfestes gemacht, die aus der Zeit vor der ersten Veröffentlichung zu stammen scheint, wie aus der noch nicht ganz klaren Angabe über die zwei Ausnahmefälle im Gregorianischen Kalender hervorgeht. Hingegen ist dort eine andere Bestimmung von $M$ und $N$ angegeben. In seiner ersten Veröffentlichung (Werke VI, S. 78) gibt \textsc{Gauss}, ebenso wie oben S. 212, zur Bestimmung von $M$ und $N$ folgende Vorschrift:
\begin{center}
$\left\{\begin{smallmatrix}M\\N\end{smallmatrix}\right\}$ der Rest, den man erhält, wenn man $\left\{\begin{smallmatrix}15+k-p-q\\4+k-q\end{smallmatrix}\right\}$ mit $\left\{\begin{smallmatrix}30\\7\end{smallmatrix}\right\}$ dividiert,
\end{center}
\noindent dabei ist
\[
p=Q\left(\frac{k}{3}\right),\quad q=Q\left(\frac{k}{4}\right)
\]
\par\Needspace{10\baselineskip}\noindent zu nehmen. In der erwähnten Eintragung bei \textsc{Kästner} heißt es:
\begin{quote}\normalsize
»Allgemein von $100k$ bis $100k+99$
\[
\begin{aligned}
k&\equiv p\quad(\text{Mod.}\ 3)\\
&\equiv q\quad(\text{Mod.}\ 4)\\
&\equiv r\quad(\text{Mod.}\ 7)\\
M&\equiv15+\tfrac{5}{12}k+\tfrac{1}{3}p+\tfrac{1}{4}q\quad(\text{Mod.}\ 30)\\
N&\equiv4+2q+6r\quad(\text{Mod.}\ 7)\text{«.}
\end{aligned}
\]
\end{quote}
\noindent\hspace*{\parindent}Bedeuten $Q$ und $R$ Quotient bezw. Rest und bedient man sich der Identitäten
\begingroup\makeatletter\tagsleft@true\let\veqno\@@leqno\makeatother
\begin{align}
k&=3Q\left(\frac{k}{3}\right)+R\left(\frac{k}{3}\right),\tag*{(1)}\\
k&=4Q\left(\frac{k}{4}\right)+R\left(\frac{k}{4}\right),\tag*{(2)}\\
k&=7Q\left(\frac{k}{7}\right)+R\left(\frac{k}{7}\right),\tag*{(3)}
\end{align}
\endgroup
\noindent so ist erstens nach (1) und (2)
\[
\begin{aligned}
15+k-Q\left(\frac{k}{3}\right)-Q\left(\frac{k}{4}\right)
&=15+k-\frac{k-R\left(\frac{k}{3}\right)}{3}-\frac{k-R\left(\frac{k}{4}\right)}{4}\\
&=15+\frac{5}{12}k+\frac{1}{3}R\left(\frac{k}{3}\right)+\frac{1}{4}R\left(\frac{k}{4}\right);
\end{aligned}
\]
\noindent multipliziert man ferner (2) mit $2$ und (3) mit $6$ und addiert, so hat man
\[
8k=8Q\left(\frac{k}{4}\right)+2R\left(\frac{k}{4}\right)+42Q\left(\frac{k}{7}\right)+6R\left(\frac{k}{7}\right)
\]
\noindent oder
\[
k\equiv Q\left(\frac{k}{4}\right)+2R\left(\frac{k}{4}\right)+6R\left(\frac{k}{7}\right)\quad(\text{mod.}\ 7).
\]
\noindent Folglich ist zweitens
\[
4+k-Q\left(\frac{k}{4}\right)\equiv4+2R\left(\frac{k}{4}\right)+6R\left(\frac{k}{7}\right)\quad(\text{mod.}\ 7).
\]
\par\Needspace{4\baselineskip}\SourceLeaf{219}\HistoricalHead{214}{L}{CHRONOLOGIE.\quad NACHLASS.}
\noindent Hiermit sind beide Aussagen von \textsc{Gauss} als gleichwertig erwiesen; beide haben nur bis zum Jahre $4200$ Gültigkeit (vergl. S. 201 oben).

Zu \textsc{Gauss}' erster Veröffentlichung über das Osterfest (Werke VI, S. 73) ist noch zu bemerken, daß er auf S. 128--129 seines Exemplars der Monatlichen Correspondenz zur Beförderung der Erd- und Himmels-Kunde 2, zwischen dem Text seinem Aufsatze handschriftliche Bemerkungen beigefügt hat. Von diesen hat \textsc{Schering} bei dem Abdruck des \textsc{Gauss}schen Aufsatzes in die Werke VI, S. 79, Z. 11 die folgende übernommen »(Z. B. 1609, 1989)«. Bei der letzten Zahl hat sich \textsc{Gauss} verschrieben; die fragliche Jahreszahl ist 1981, wie man Werke VI, S. 85, Z. 15 v. u. richtig angegeben findet. Auch in der erwähnten Eintragung in \textsc{Kästners} \textit{Anfangsgründen} heißt es in korrekter Weise bei den Ausnahmefällen:
\begin{center}\normalsize
Dies geschieht zum ersten Male $\begin{array}{r}1954\\1981,\end{array}$ wo Ostern den $\begin{array}{c}18_{\mathrm{ten}}\\19\end{array}$ April fällt.
\end{center}
\par\Needspace{6\baselineskip}\noindent\hspace*{\parindent}Ferner hat \textsc{Gauss} in sein Exemplar der Monatlichen Correspondenz bei der Ausnahme II (Werke VI, S. 79, Z. 18) eingetragen:
\begin{center}\normalsize
oder ist $a>10$.
\end{center}
\noindent Dieses einfachere Kriterium statt des Restcharakters von $11M+11$ (vergl. oben S. 212) findet sich auch in der \textsc{Gauss}schen Veröffentlichung \textit{Noch etwas über die Bestimmung des Osterfestes} (Werke VI, S. 85, Z. 12 v. u.). Die weiteren \textsc{Gauss}schen Eintragungen am besprochenen Orte hat \textsc{Schering} unter der Überschrift »[Handschriftliche Bemerkung]« in die Werke VI, S. 79 unten übernommen; vergl. zu der dort gegebenen Bestimmung von $p$ die \textit{Berichtigung}, oben S. 201, zu den auf die Zeiträume zwischen Ostern und Michaelis bezüglichen Zählungen \textsc{Franz Goldscheider}, \textit{Über die Gausssche Osterformel} II, Wissenschaftliche Beilage zum Jahresbericht des Luisenstädtischen Realgymnasiums zu Berlin, Ostern 1899, S. 29.
\nopagebreak[4]\begin{flushright}\textsc{Loewy.}\end{flushright}
{\normalsize \nopagebreak[4]\begin{center}\rule{0.25\textwidth}{0.4pt}\end{center}}
\par\endgroup\endgroup

%% ---- begin parts/chronology_nachlass_III_220_223.tex (inlined; the line after its last line continues the line that input it)
\par\begingroup\NoSourceHead\par\Needspace{13\baselineskip}\SourceLeaf{220}
\makeatletter\tagsleft@true\let\veqno\@@leqno\makeatother
\par\Needspace{7\baselineskip}\begin{center}
[III.]\par\medskip
\textbf{BERECHNUNG DES NEUMONDS TISRI FÜR JEDES JÜDISCHE JAHR $A$.}\par\medskip
\rule{\textwidth}{.35pt}\par
{\small [Handschriftliche Eintragung in \textsc{Christian Wolf}, Elementa matheseos universae, tomus IV. --- Von \textsc{Gauss} 1800 erworben.]}\par
\rule{\textwidth}{.35pt}
\end{center}\nopagebreak[4]
\begin{center}[1.]\end{center}\nopagebreak[4]
\noindent\hspace*{\parindent}Den Tag von Molad Tohu oder den 7. Oct. des Jahres 953 der Julian. Periode bezeichnen wir mit 2, den folgenden mit 3 etc. in inf. Man fragt, auf welchen Tag $x$ der Neumond Tisri des Jahres $A$ fallen werde.

Auflös[ung]. Es entstehe aus der Division der Zahl $7A+13$ mit $19$ der Rest $a$, so ist
\[
\begin{aligned}
x&=\frac{5604}{25\,920}+\frac{1}{19}(235A-234-a)\times\left(29\frac{13753}{25\,920}\right)\\
&=A\times365\frac{24311}{98\,496}-1\frac{272\,953}{492\,480}a-363\frac{234\,606}{492\,480}.
\end{aligned}
\]
\par\Needspace{7\baselineskip}\begin{center}[2.]\end{center}\nopagebreak[4]
\noindent\hspace*{\parindent}Auf welchen Tag des Julianischen Kalenders fällt der Neumond Tisri des Jahres $A$?

Jahr Christi $=A-3761$.

$A-1$ mit $4$ dividirt, gebe den Rest $b$, so ist der gesuchte Tag
\[
A-3761\ \text{Jahr,}\qquad \frac{1}{4}b-\frac{313}{98\,496}A-1\frac{272\,953}{492\,480}a+8\frac{380\,994}{492\,480}\ \text{Octob.}
\]

\par\Needspace{10\baselineskip}\SourceLeaf{221}\HistoricalHead{216}{L}{CHRONOLOGIE.\quad NACHLASS.}
\begin{center}\small BEMERKUNGEN.\end{center}\nopagebreak[4]
\begingroup\small
\noindent\hspace*{\parindent}Dieser Ansatz unterscheidet sich in zweifacher Weise von \textsc{Gauss}' \textit{Bestimmung des jüdischen Osterfestes} (Werke VI, S. 80, vergl. auch X\textsubscript{1}, S. 560). Erstens wird statt des bei der Osterberechnung auftretenden Restes von $12A+17$ durch $19$ der für die Rechnung bequemere von $7A+13$ durch $19$, wofür man den gleichwertigen von $7A-6$ durch $19$ setzen kann, verwendet. Zweitens bildet, was bedeutsamer ist, statt des jüdischen Osterfestes --- das \textsc{Gauss} in seiner erwähnten Veröffentlichung wohl nur in Analogie zu seiner früher gegebenen Formel für das christliche Osterfest behandelt hat --- hier der Neumond Tišri\begingroup\GaussNewcommand{\thefootnote}{*)}\footnote{Tišri ist der siebente Monat des jüdischen Jahres; gemäß Leviticus Kap. 23, Vers 24 wird (abgesehen von gewissen genau festgelegten Ausnahmen) an seinem Neumond der »Feiertag des Blasens«, das jüdische Neujahrsfest, begangen, mit dessen Eintritt die Zählung des neuen Jahres beginnt.}\endgroup, der das wirkliche Fundament der jüdischen Chronologie ist, den Ausgangspunkt. Es soll hier eine Bestätigung der beiden von \textsc{Gauss} aufgestellten Ausdrücke gegeben werden; im Jahresbericht der Deutschen Mathematiker-Vereinigung 26, 1917, S. 304 zeige ich, wie man von dem \textsc{Gauss}schen Ansatze aus zu einer formelmäßigen Bestimmung des jüdischen Neujahrsfestes und des jüdischen Osterfestes gelangen kann.

Der jüdische Kalender hat in einem Zyklus von $19$ Jahren immer je $7$ Schaltjahre von $13$ Monaten, nämlich die Jahre $3,6,8,11,14,17$ und $19$ des Zyklus, während die andern Jahre aus $12$ Monaten bestehen. Geht man von dem Beginn des 9. Jahres irgend eines Zyklus, also von dem Beginn des Jahres $19Z+9$, wobei $Z$ irgend eine ganze positive Zahl bedeutet, immer um $8$ volle Jahre zurück, so sind, wie man sich überzeugt, in jedem solchen achtjährigen Intervall stets $3$ Schaltjahre enthalten. Nun läßt sich jede ganze positive Zahl $A$ in einer und auch nur in einer einzigen Weise in die Form
\begin{equation}
A=19Z+9-8a\tag*{(1)}
\end{equation}
\noindent bringen, wobei $a$ und $Z$ ganzzahlig sind und $a$ der Ungleichung $0\leqq a<19$ genügt. Setzt man die mit $7$ multiplizierte Gleichung (1) in die Form
\begin{equation}
7A=19(7Z-3a+3)+a+6,\tag*{(1*)}
\end{equation}
\noindent so findet man sofort ihre Lösungen
\begin{equation}
a=R\left(\frac{7A-6}{19}\right)\tag*{(2)}
\end{equation}
\noindent und
\begin{equation}
Z=\frac{Q\left(\frac{7A-6}{19}\right)+3R\left(\frac{7A-6}{19}\right)-3}{7},\tag*{(3)}
\end{equation}
\noindent wo $Q,R$ den ganzzahligen nicht negativen Quotienten bezw. Rest bedeuten. Aus der Darstellung der ganzen positiven Zahl $A$ in der Form (1) ergibt sich unmittelbar die Anzahl der Schaltjahre, die von Beginn der jüdischen Zeitrechnung, dem Beginn des jüdischen Jahres 1, bis zum Anfang des jüdischen Jahres $A$ vergangen ist. Von Beginn der jüdischen Zeitrechnung bis zu Beginn des Jahres $19Z+9$ sind $7Z+3$ Schaltjahre verflossen, nämlich $7Z$ Schaltjahre in den völlig abgelaufenen $Z$ Zyklen und die Schaltjahre 3, 6, 8 der acht verflossenen Jahre des $(Z+1)^{\mathrm{ten}}$ Zyklus. Geht man vom Beginn des Jahres $19Z+9$ bis zum Anfang des Jahres $19Z+9-8a$ zurück, so liegen in diesen $a$ achtjährigen Intervallen, die wir zurückgingen, nach der oben gemachten Bemerkung $3a$ Schaltjahre. Mithin beträgt die seit Beginn der jüdischen Zeitrechnung bis zum Anfang des jüdischen Jahres $A=19Z+9-8a$ verflossene Anzahl von Schaltjahren $7Z+3-3a$; diese Zahl ist nach (3) und (2) gleich $Q\left(\frac{7A-6}{19}\right)$. Die bis zum Beginn des jüdischen Jahres \HistoricalHead{217}{R}{BEMERKUNGEN.}\HistoricalFoot{XI\textsubscript{1}.}{28}\SourceLeaf{222}$A$ vergangene Anzahl von Schaltjahren ist daher gleich der größten in $\dfrac{7A-6}{19}$ enthaltenen ganzen Zahl $Q\left(\dfrac{7A-6}{19}\right)$.

Die bis zu Beginn des Jahres $A$ vergangenen $A-1$ Jahre enthalten $12(A-1)+Q\left(\frac{7A-6}{19}\right)$ Monate, nämlich erstens $12(A-1)$ reguläre Monate und zweitens $Q\left(\frac{7A-6}{19}\right)$ Schaltmonate.

Nach den Gleichungen (3) und (2) ist
\begin{equation}
12(A-1)+Q\left(\frac{7A-6}{19}\right)=12(A-1)+7Z+3-3a.\tag*{(4)}
\end{equation}
\noindent Nun ist nach der Gleichung (1*)
\[
7Z+3-3a=\frac{7A-a-6}{19};
\]
\noindent folglich geht der Ausdruck (4) über in
\[
\begin{aligned}
12(A-1)+\frac{7A-a-6}{19}
&=\frac{1}{19}[12\mathbin{.}19(A-1)+7A-a-6]\\
&=\frac{1}{19}(235A-234-a).
\end{aligned}
\]

Nach jüdischer Annahme fiel der Neumond Tišri des Jahres 1, der Molad Tohu\begingroup\GaussNewcommand{\thefootnote}{*)}\footnote{Im Hebräischen bedeutet \textls[120]{Molad} soviel wie Geburt, hier insbesondere das Erscheinen des Mondlichts, also \textls[120]{Neumond}, und \textls[120]{Tohu} soviel wie \textls[120]{wüst} mit Bezug auf die Schöpfung, vergl. Genesis Kap. 1, Vers 2. Molad Tohu ist der Neumond der Schöpfung, der Ausgangspunkt der jüdischen Zeitrechnung.}\endgroup, auf einen Montag und zwar traf er $5\frac{204}{1080}$ Stunden $=\frac{5604}{25920}$ Tage nach Beginn des fraglichen Montags ein; als Tagesanfang gilt hierbei nach jüdischer Zählung die Zeit 6 Uhr abends, also eine um 6 Stunden frühere Zeit als nach christlicher Rechnung. Da der jüdische Monat $29\frac{13753}{25920}$ Tage besitzt, sind seit Beginn jenes Tages, an dem der Molad Tohu stattfand, wie \textsc{Gauss} angibt,
\begin{equation}
\begin{aligned}
&\frac{5604}{25920}+\frac{1}{19}(235A-234-a)\mathbin{.}\left(29\frac{13753}{25920}\right)\\
&\qquad=365\frac{24311}{98496}A-1\frac{272953}{492480}a-363\frac{234606}{492480}
\end{aligned}\tag*{(5)}
\end{equation}
\noindent Tage verflossen. Dabei gilt als Tagesbeginn des Molad Tohu, der auf den 7. Oktober 3761 v. Chr.\begingroup\GaussNewcommand{\thefootnote}{**)}\footnote{Das Jahr 1 der sogenannten julianischen Periode ist das 4713. v. Chr., so daß die von \textsc{Gauss} oben S. 215 gegebene Bestimmung »des Jahres 953 der Julian. Periode« auf das Jahr $4714-953=3761$ v. Chr. hinaus kommt.}\endgroup\ fiel, nach jüdischer Rechnung der voraufgehende Sonntag abends 6 Uhr.

\textls[120]{Man setze den Ausdruck (5) gleich $x+\xi$, wobei $x$ den ganzzahligen Bestandteil bezeichnet und $\xi$ der positive echte Bruch ist.} Numeriert man alsdann Samstag den 5. Oktober 3761 v. Chr. mit 0, den folgenden Sonntag mit 1, Montag, den Tag von Molad Tohu, mit 2, den folgenden Dienstag mit 3 u.s.w., so erhält der Neumond Tišri des Jahres $A$ die Nummer $x+2$. Die \textsc{Gauss}sche Angabe über die Numerierung ist also dementsprechend abzuändern.

Um das Datum zu bestimmen, auf das der Neumond Tišri des jüdischen Jahres $A$ fällt, verfahren wir folgendermaßen: Wie wir gesehen haben, fällt dieser Neumond auf den $(x+2)^{\mathrm{ten}}$ Tag nach dem 5. Oktober 3761 v. Chr., d. h. auf den $(x+7)^{\mathrm{ten}}$ Tag nach dem 0. Oktober 3761 v. Chr.; er möge nun $A-1$ julianische Jahre und $t$ Tage nach dem 0. Oktober 3761 v. Chr. fallen, $t$ bedeute hierbei im Falle, daß der Neumond Tišri vor dem 0. Oktober eintrifft, eine negative Zahl. Die $A-1$ julianischen Jahre besitzen $Q\left(\frac{A-1}{4}\right)$ Schalttage; denn das julianische Jahr 3761 v. Chr., von dessen 0. Oktober gezählt werden soll, ist als \HistoricalHead{218}{L}{CHRONOLOGIE.\quad NACHLASS.}\SourceLeaf{223}Schaltjahr anzusehen, dessen Schalttag bereits vorüber ist, und auf dieses Jahr folgen die Schaltjahre immer in vierjährigen Intervallen, so daß das erste derselben nach Ablauf von $A-1=4$ julianischen Jahren zu berücksichtigen ist. Die fraglichen $A-1$ julianischen Jahre enthalten daher
\[
365(A-1)+Q\left(\frac{A-1}{4}\right)=365\frac{1}{4}(A-1)-\frac{1}{4}R\left(\frac{A-1}{4}\right)
\]
\noindent Tage; denn es ist
\[
A-1=4Q\left(\frac{A-1}{4}\right)+R\left(\frac{A-1}{4}\right).
\]
\noindent Mithin fällt der Neumond Tišri des Jahres $A$ genau
\[
t+365\frac{1}{4}(A-1)-\frac{1}{4}R\left(\frac{A-1}{4}\right)
\]
\noindent Tage nach dem 0. Oktober 3761 v. Chr. Da er aber, wie oben gezeigt, $x+7$ Tage nach dem genannten Termin fällt, so hat man die Gleichung
\[
t+365\frac{1}{4}(A-1)-\frac{1}{4}R\left(\frac{A-1}{4}\right)=x+7
\]
\noindent oder
\begin{equation}
t=x+7-365\frac{1}{4}(A-1)+\frac{1}{4}R\left(\frac{A-1}{4}\right).\tag*{(6)}
\end{equation}
\noindent Addiert man bei (6) rechts und links $\xi$ und ersetzt rechter Hand $x+\xi$ durch seinen Wert nach (5), so wird
\begin{equation}
\begin{aligned}
t+\xi={}&365\frac{24311}{98496}A-1\frac{272953}{492480}a-363\frac{234606}{492480}\\
&+7-365\frac{1}{4}(A-1)+\frac{1}{4}R\left(\frac{A-1}{4}\right)
\end{aligned}\tag*{(7)}
\end{equation}
\noindent oder
\begin{equation}
t+\xi=\frac{1}{4}R\left(\frac{A-1}{4}\right)-\frac{313}{98496}A-1\frac{272953}{492480}a+8\frac{380994}{492480}\text{\textsuperscript{*)}}.\tag*{(7*)}
\end{equation}
\begingroup\GaussNewcommand{\thefootnote}{}\footnotetext{*) Erweitert man rechts vom Gleichheitszeichen Zähler und Nenner des Koeffizienten von $A$ mit 5, so sieht man, daß $t+\xi$ auf den Nenner $492480=19\mathbin{.}24\mathbin{.}1080$ gebracht werden kann. Es ist aber für die Ausführung und Nachprüfung der Rechnung von Bedeutung, daß sich $\xi$ stets als echter Bruch mit dem Nenner $25920=24\mathbin{.}1080$ schreiben läßt. $\xi$ kann nämlich auch als der echte Bruch des in (5) links vom Gleichheitszeichen stehenden Ausdrucks erklärt werden, bei dem $\dfrac{235A-234-a}{19}$ als Anzahl der bis zum Beginn des Jahres $A$ verflossenen Monate eine ganze Zahl ist.}\endgroup
\noindent Es ist mithin $t$ der ganzzahlige Bestandteil, $\xi$ der positive echte Bruch des Ausdrucks, der auf der rechten Seite von (7*) steht. Dieses Resultat, wonach also der Neumond Tišri des jüdischen Jahres $A$ auf den $t^{\mathrm{ten}}$ julianischen Oktober des Jahres $A-3761$ n. Chr. fällt, stimmt mit der Angabe von \textsc{Gauss} überein. Ist $t$ gleich Null oder negativ so ist der $t^{\mathrm{te}}$ julianische Oktober mit dem $(30+t)^{\mathrm{ten}}$ julianischen September gleichbedeutend.
\nopagebreak[4]\begin{flushright}\textsc{Loewy.}\end{flushright}
{\normalsize \nopagebreak[4]\begin{center}\rule{.25\textwidth}{.35pt}\end{center}}
\par\endgroup\endgroup

%% ---- begin parts/astronomy_title_224.tex (inlined; the line after its last line continues the line that input it)
\clearpage\begingroup\NoSourceHead\pdfbookmark[0]{THEORETISCHE ASTRONOMIE. NACHTRÄGE ZU DEN BÄNDEN VI UND VII.}{orig-div-224-0}\hypertarget{orig-div-224-0}{}\zlabel{orig-div-224-0}\SourceLeaf{224}
\vspace*{.22\textheight}
\begin{center}
{\Large THEORETISCHE ASTRONOMIE.}\par\vspace{1.6em}
NACHTRÄGE ZU DEN BÄNDEN VI UND VII.
\end{center}\nopagebreak[4]
\HistoricalFoot{}{28\textsuperscript{*}}
\par\endgroup

%% ---- begin parts/elliptische_I_1_226_227a.tex (inlined; the line after its last line continues the line that input it)
\GaussNewcommand{\AstNode}{\mathord{\vcenter{\hbox{\begin{tikzpicture}[x=1ex,y=1ex,line width=.06ex]
\draw (-.27,.03) circle (.135);
\draw (.27,.03) circle (.135);
\draw (-.19,.14) .. controls (-.55,.78) and (.55,.78) .. (.19,.14);
\end{tikzpicture}}}}}
\clearpage\begingroup\NoSourceHead\SourceLeaf{226}
\begin{center}
{\Large ELLIPTISCHE BAHNBESTIMMUNG.}\par\vspace{1.2em}
{\large\textls[140]{NACHLASS.}}\par\vspace{1.2em}
[I.]
\end{center}\nopagebreak[4]
\noindent{\small [S. 1]}
\begin{center}
BESTIMMUNG DER BAHNEN DER HIMMELSKÖRPER.
\end{center}\nopagebreak[4]
\noindent\rule{\linewidth}{.35pt}\par
\noindent{\small [Aus Handbuch 16, Bb, Den astronomischen Wissenschaften gewidmet, November 1801, S. 1—8.]}
\par\noindent\rule{\linewidth}{.35pt}
\par\Needspace{7\baselineskip}\begin{center}
[1.]\par\medskip
\textls[100]{Bedeutung der hier vorkommenden Zeichen.}
\end{center}\nopagebreak[4]
\noindent\begin{minipage}[t]{.48\linewidth}
\small\setlength{\tabcolsep}{0pt}\GaussNewcommand{\arraystretch}{1.2}
\begin{tabular}{@{}l@{\quad}p{.77\linewidth}@{}}
$\alpha$ .\,.\,. & Geocentrische Länge des Weltkörpers\\
$\delta$ .\,.\,. & Geocentrische Breite\\
$\Theta$ .\,.\,. & Tangente der Breite\\
$\Delta$ .\,.\,. & Kurtirter Abstand von der Erde\\
$\lambda$ .\,.\,. & Heliocentrische Länge\\
$\beta$ .\,.\,. & Heliocentrische Breite\\
$\vartheta$ .\,.\,. & Tangente dieser Breite\\
$\rho$ .\,.\,. & Kurtirter Abstand von der Sonne\\
$r$ .\,.\,. & Wahrer Abstand von der Sonne
\end{tabular}
\end{minipage}\hfill\vrule width .35pt\hfill
\begin{minipage}[t]{.48\linewidth}
\small\setlength{\tabcolsep}{0pt}\GaussNewcommand{\arraystretch}{1.2}
\begin{tabular}{@{}l@{\quad}p{.77\linewidth}@{}}
$t$ .\,.\,. & Zeit der Beobachtung\\
$v$ .\,.\,. & Länge in der Bahn\\
$M$ .\,.\,. & Wahre Anomalie [\textsuperscript{*})]\\
$E$ .\,.\,. & Eccentrische Anomalie [\textsuperscript{*})]\\
$N$ .\,.\,. & Mittlere Anomalie [\textsuperscript{*})]\\
$u$ .\,.\,. & Mittlere Länge\\
$R$ .\,.\,. & Abstand der Sonne von der Erde\\
$V$ .\,.\,. & Wahre Länge der Sonne\\
$U$ .\,.\,. & Mittlere Länge der Sonne.
\end{tabular}
\end{minipage}
\par\begingroup\GaussNewcommand{\thefootnote}{}\footnotetext{[\textsuperscript{*}) Vom Aphelium gezählt.]}\endgroup
\par
\HistoricalHead{222}{L}{THEORETISCHE ASTRONOMIE. NACHLASS.}\par\Needspace{4\baselineskip}\SourceLeaf{227}
Dieselben Zeichen mit Linien haben ähnliche Bedeutungen für andere Beobachtungen.

\medskip\noindent\begin{minipage}[c]{.54\linewidth}
\setlength{\tabcolsep}{0pt}\GaussNewcommand{\arraystretch}{1.2}
\begin{tabular}{@{}l@{\quad}p{.78\linewidth}@{}}
$\AstNode$ .\,.\,. & Länge des aufsteigenden Knoten\\
$i$ .\,.\,. & Neigung der Bahn\\
$g$ .\,.\,. & Tangente derselben\\
$\omega$ .\,.\,. & Ort der Sonnenferne\\
$e$ .\,.\,. & Eccentricität\\
$\varphi$ .\,.\,. & Bogen dessen Sinus $=e$\\
$a$ .\,.\,. & Halbe grosse Axe\\
$b$ .\,.\,. & Halbe kleine Axe\\
$p$ .\,.\,. & Halber Parameter
\end{tabular}
\end{minipage}\hfill
\begin{minipage}[c]{.42\linewidth}
\setlength{\parindent}{1.2em}
Anm. Die Längen sind sämmtlich siderisch, oder von einem festen, übrigens willkürlichen Punkte des Himmels an gezählt.
\end{minipage}
\par\endgroup

%% ---- begin parts/elliptische_I_2_227b_228a.tex (inlined; the line after its last line continues the line that input it)
\par\begingroup\HistoricalHead{222}{L}{THEORETISCHE ASTRONOMIE. NACHLASS.}
\makeatletter\tagsleft@true\let\veqno\@@leqno\makeatother
\noindent{\small [S. 2]}
\par\Needspace{7\baselineskip}\begin{center}
[2.]\par\medskip
\textls[100]{Formeln zur ersten Annäherung aus dreien Beobachtungen.}
\end{center}\nopagebreak[4]
\begin{equation}
\begin{aligned}
\frac{R'}{\Delta'}\left(1-\frac{R^{\prime3}}{r^{\prime3}}\right)&={}\\
&\frac{\Theta\sin(\alpha''-\alpha')-\Theta'\sin(\alpha''-\alpha)+\Theta''\sin(\alpha'-\alpha)}
{\frac12(U'-U)(U''-U')\{\Theta''\sin(V'-\alpha)-\Theta\sin(V'-\alpha'')\}}
\text{[\textsuperscript{*})]},
\end{aligned}\tag*{I.}
\end{equation}
\begingroup\GaussNewcommand{\thefootnote}{}\footnotetext{[\textsuperscript{*}) Vgl. Werke VI, S. 159.]}\endgroup
\begin{equation}
\begin{aligned}
\text{genau}\quad\left[\frac{1}{\Delta'R'R'}\left(1-\frac{R^{\prime3}}{r^{\prime3}}\right)\right]&={}\\
&\frac{d\alpha' dd\Theta'-d\Theta' dd\alpha'+\Theta'd\alpha^{\prime3}}
{dU^2\{\Theta'\cos(V'-\alpha')d\alpha'+\sin(V'-\alpha')d\Theta'\}}.
\end{aligned}\tag*{[a.]}
\end{equation}

Hat man nach dieser Formel $\dfrac{R'}{\Delta'}\left(1-\dfrac{R^{\prime3}}{r^{\prime3}}\right)$ bestimmt, so findet man darnach leicht durch Verbindung mit der Gleichung
\[
\frac{r'}{\Delta'}=\surd\left(1+\Theta'\Theta'+\frac{R'R'}{\Delta'\Delta'}-2\frac{R'}{\Delta'}\cos(V'-\alpha')\right)
\]
\noindent vermittelst weniger Versuche einen nahen Werth von $\Delta'$.
\begin{equation}
\begin{aligned}
\frac{\Delta''}{\Delta}
&=\frac{\Theta'\sin(V'-\alpha)-\Theta\sin(V'-\alpha')}
{\Theta''\sin(V'-\alpha')-\Theta'\sin(V'-\alpha'')}
\mathbin{.}\frac{t''-t'}{t'-t}\\
&=\frac{\dfrac{\sin(V'-\alpha)}{\sin(V'-\alpha')}-\dfrac{\Theta}{\Theta'}}
{\dfrac{\Theta''}{\Theta'}-\dfrac{\sin(V'-\alpha'')}{\sin(V'-\alpha')}}
\mathbin{.}\frac{t''-t'}{t'-t}\text{[\textsuperscript{**})]}.
\end{aligned}\tag*{II.}
\end{equation}
\begingroup\GaussNewcommand{\thefootnote}{}\footnotetext{[\textsuperscript{**}) Vgl. Werke VI, S. 157.]}\endgroup
\noindent Völlig genau ist
\begin{equation}
\begin{aligned}
\frac{2d\Delta'}{\Delta'}&={}\\
&-\frac{\Theta'dd\alpha'\cos(V'-\alpha')+(\Theta'd\alpha^{\prime2}+dd\Theta')\sin(V'-\alpha')}
{\Theta'd\alpha'\cos(V'-\alpha')+d\Theta'\mathbin{.}\sin(V'-\alpha')}.
\end{aligned}\tag*{[b.]}
\end{equation}

\begingroup\raggedright In Ansehung der ersten Formel ist noch zu bemerken, dass $U'-U$, \HistoricalHead{223}{R}{BESTIMMUNG DER BAHNEN DER HIMMELSKÖRPER.}\SourceLeaf{228}$U''-U'$ in Theilen des Radius ausgedrückt werden müssen; auf die Weise ist $\log(\text{mot. med. }\odot\text{ diurn.})=8{,}2355820.792$\textup{[\textsuperscript{*})]}.\par\endgroup
\begingroup\GaussNewcommand{\thefootnote}{}\footnotetext{[\textsuperscript{*})] Wenn man auf die Erdmasse mit Rücksicht nimmt, muss man log mot. diurni Planetae in distantia media setzen: $8{,}2355814.21\mathbin{.}[A^{\frac32}:a^{\frac32}$, wo wie auch im Folgenden $A$ die halbe große Achse der Erdbahn bedeutet].}\endgroup

Nachdem man nun $\Delta'$ und $\dfrac{\Delta''}{\Delta}$ bestimmt hat, kann man, hinreichend genau zur ersten Näherung
\[
\begin{aligned}
\log\Delta&=\log\Delta'-\frac{t'-t}{t''-t}\log\frac{\Delta''}{\Delta},\\
\log\Delta''&=\log\Delta'+\frac{t''-t'}{t''-t}\log\frac{\Delta''}{\Delta}
\end{aligned}
\]
\noindent setzen.

Ist die Neigung der Bahn sehr gering, so sind obige Gleichungen unbrauchbar; die beobachtete Länge, ihre Veränderung und deren Zu- oder Abnahme gibt sodann bloss folgende Gleichung:
\begin{equation}
0=2\frac{d\Delta}{dU}\frac{d\alpha}{dU}+\Delta\frac{d^2\alpha}{dU^2}
+R\left(\frac{A^3}{R^3}-\frac{A^3}{r^3}\right)\sin(V-\alpha).
\tag*{[c.]}
\end{equation}
\noindent [Im übrigen ist:]
\begin{equation}
\begin{aligned}
0={}&\Theta\mathbin{.}\Delta\mathbin{.}\frac{d\alpha^2}{dU^2}
+2\frac{d\Delta}{dU}\frac{d\Theta}{dU}+\Delta\frac{d^2\Theta}{dU^2}\\
&-R\Theta\left(\frac{A^3}{R^3}-\frac{A^3}{r^3}\right)\cos(V-\alpha).
\end{aligned}\tag*{[d.]}
\end{equation}
\par\endgroup

%% ---- begin parts/elliptische_I_3_228b_229a.tex (inlined; the line after its last line continues the line that input it)
\par\begingroup\HistoricalHead{223}{R}{BESTIMMUNG DER BAHNEN DER HIMMELSKÖRPER.}
\makeatletter\tagsleft@true\let\veqno\@@leqno\makeatother
\noindent{\small [S. 3]}
\par\Needspace{7\baselineskip}\begin{center}
[3.]\par\medskip
\textls[100]{Vorschriften zur Berechnung der Elemente, aus zweien geocentrischen Örtern, der Zwischenzeit, und den zugehörigen Abständen}\textup{[\textsuperscript{**})]}.
\end{center}\nopagebreak[4]
\begingroup\GaussNewcommand{\thefootnote}{}\footnotetext{[\textsuperscript{**}) Vgl. Theoria motus, art. 124, Werke VII, 1906, S. 165.]}\endgroup
\[
\rho=\surd\{RR+\Delta\Delta-2R\Delta\cos(V-\alpha)\}.
\]
\noindent Ganz allgemein
\[
\left\{\begin{aligned}
\Delta\sin\alpha-R\sin V&=\rho\sin\lambda\\
\Delta\cos\alpha-R\cos V&=\rho\cos\lambda
\end{aligned}\right\};
\]
\noindent folglich
\begin{equation}
\left\{\begin{aligned}
\Delta\sin(V-\alpha)&=\rho\sin(V-\lambda)\\
\Delta\cos(V-\alpha)-R&=\rho\cos(V-\lambda)
\end{aligned}\right\},\tag*{I.}
\end{equation}
\begin{equation}
\left\{\begin{aligned}
R\sin(V-\alpha)&=\rho\sin(\alpha-\lambda)\\
R\cos(V-\alpha)-\Delta&=-\rho\cos(\alpha-\lambda)
\end{aligned}\right\},\tag*{II.}
\end{equation}
\begin{equation}
\left\{\begin{aligned}
(\Delta+R)\sin\tfrac12(V-\alpha)&=\rho\sin\{\tfrac12(V+\alpha)-\lambda\}\\
(\Delta-R)\cos\tfrac12(V-\alpha)&=\rho\cos\{\tfrac12(V+\alpha)-\lambda\}
\end{aligned}\right\}\tag*{III.}
\end{equation}
\par
\HistoricalHead{224}{L}{THEORETISCHE ASTRONOMIE. NACHLASS.}\par\Needspace{5\baselineskip}\SourceLeaf{229}
\[
r=\rho\sec\beta,\qquad
\vartheta=\operatorname{tang}\beta=\frac{\Delta}{\rho}\operatorname{tang}\delta=\frac{\Delta\Theta}{\rho}.
\]
\noindent Allgemein [$\vartheta=g\sin(\lambda-\AstNode)$, also]
\[
\left\{\begin{aligned}
\vartheta'\sin\lambda-\vartheta\sin\lambda'&=g\sin(\lambda'-\lambda)\sin\AstNode\\
\vartheta'\cos\lambda-\vartheta\cos\lambda'&=g\sin(\lambda'-\lambda)\cos\AstNode
\end{aligned}\right\}
\]
\[
g\sin(\lambda'-\lambda)=\surd\bigl(\vartheta\vartheta+\vartheta'\vartheta'-2\vartheta\vartheta'\cos(\lambda'-\lambda),
\]
\noindent folglich
\begin{equation}
\left\{\begin{aligned}
\vartheta\sin(\lambda'-\lambda)&=g\sin(\lambda'-\lambda)\sin(\lambda-\AstNode)\\
\vartheta'-\vartheta\cos(\lambda'-\lambda)&=g\sin(\lambda'-\lambda)\cos(\lambda-\AstNode)
\end{aligned}\right\},\tag*{I.}
\end{equation}
\begin{equation}
\left\{\begin{aligned}
\vartheta'\sin(\lambda'-\lambda)&=g\sin(\lambda'-\lambda)\sin(\lambda'-\AstNode)\\
\vartheta'\cos(\lambda'-\lambda)-\vartheta&=g\sin(\lambda'-\lambda)\cos(\lambda'-\AstNode)
\end{aligned}\right\},\tag*{II.}
\end{equation}
\begin{equation}
\begin{aligned}
(\vartheta'+\vartheta):2\cos\tfrac12(\lambda'-\lambda)&=g\sin\bigl(\tfrac12(\lambda+\lambda')-\AstNode\bigr),\\
(\vartheta'-\vartheta):2\sin\tfrac12(\lambda'-\lambda)&=g\cos\bigl(\tfrac12(\lambda+\lambda')-\AstNode\bigr),
\end{aligned}\tag*{III.}
\end{equation}
\[
\begin{aligned}
\operatorname{tang}(v-\AstNode)&=\frac{\operatorname{tang}(\lambda-\AstNode)}{\cos i},\\
\cos(v-\AstNode)&=\cos(\lambda-\AstNode)\cos\beta,\\
\sin(v-\AstNode)&=\frac{\sin\beta}{\sin i},
\end{aligned}
\]
\[
\operatorname{tang}(v'-v)=\sec i\mathbin{.}\frac{\sin(\lambda'-\lambda)}{\cos(\lambda'-\lambda)+\vartheta\vartheta'}.
\]

Hiedurch hat man also die beiden Örter in der Bahn und zugleich die wahren Abstände von der Sonne [sowie die Länge des aufsteigenden Knotens und die Neigung der Bahn].
\par\endgroup

%% ---- begin parts/elliptische_I_4_229b_232a.tex (inlined; the line after its last line continues the line that input it)
\par\begingroup\HistoricalHead{224}{L}{THEORETISCHE ASTRONOMIE. NACHLASS.}
\noindent{\small [S. 4]}
\par\Needspace{7\baselineskip}\begin{center}[4.]\end{center}\nopagebreak[4]
\noindent\hspace*{\parindent}Um aus diesen Datis die Bahn zu bestimmen, bedient man sich der Regula falsi, indem man einen so nahen Werth als möglich für den h[alben] Parameter, die Excentricität oder das Aphelium voraussetzt, daraus die [übrigen] Elemente der Bahn, und sodann die Zeit von der ersten zur zweiten Beobachtung ableitet, und mit der gegebnen Zwischenzeit vergleicht. Um aber bei der ersten Hypothese sich nicht zu sehr von der Wahrheit zu entfernen, bemerken wir, dass ziemlich genau $\surd p=\frac12(rr+r'r')\frac{v'-v}{U'-U}$ sei. Noch genauer erhält man $p$, wenn man aus dem ersten angenäherten Werthe die Grösse $\mathfrak{R}$ vermittelst der Formel
\[
\frac{1}{\mathfrak{R}}=
\frac{\frac12\left(\frac1r+\frac1{r'}\right)}{\cos\frac12(v'-v)}
-\frac{2\sin\frac14(v'-v)^2}{p\cos\frac12(v'-v)}
\]
\par
\HistoricalHead{225}{R}{BESTIMMUNG DER BAHNEN DER HIMMELSKÖRPER.}\par\Needspace{4\baselineskip}\SourceLeaf{230}
\noindent oder
\[
\frac1{\mathfrak{R}}=\frac12\left(\frac1r+\frac1{r'}\right)
+\left(\frac12\left(\frac1r+\frac1{r'}\right)-\frac1p\right)
\frac{2\sin\frac14(v'-v)^2}{\cos\frac12(v'-v)}
\]
\noindent bestimmt u[nd] sich dann der Formel $\surd p=\frac16(rr+r'r'+4\mathfrak{R}\mathfrak{R})\frac{v'-v}{U'-U}$ bedient\textup{[\textsuperscript{*})]}, welche Operation man auch leicht mehreremal wiederholen kann. Auf diese Art bekommt man gewöhnlich, wenn die Zwischenzeit nicht zu gross ist, einen so genauen Werth von $p$, dass die folgende Rechnung mehr zur Bestätigung, als zur Verbesserung desselben dienen wird\textup{[\textsuperscript{**})]}.
\begingroup\GaussNewcommand{\thefootnote}{}\footnotetext{[\textsuperscript{*}) Vgl. Werke VI, S. 161—162, ferner Theoria motus, art. 86, Werke VII, 1906, S. 109 und die Schlußworte des art. 84, a. a. O. S. 108.]}\endgroup
\begingroup\GaussNewcommand{\thefootnote}{}\footnotetext{[\textsuperscript{**}) S. 8] Es sei $\dfrac{r'}r=\operatorname{tg}(45^{0}+\varphi)$, so dass
\[
\begin{gathered}
\frac1{rr}+\frac1{r'r'}=\frac2{rr'\cos2\varphi},\qquad
\frac1r+\frac1{r'}=\frac{2\cos\varphi}{\surd(rr'\cos2\varphi)};\\
\frac1r-\frac1{r'}=\frac{2\sin\varphi}{\surd(rr'\cos2\varphi)},\qquad v'-v=\delta,
\end{gathered}
\]
so ist
\[
\frac1{\mathfrak{R}}=
\frac{\cos\varphi\left(1-\dfrac{2\sin\frac14\delta^2}{p\cos\varphi}\surd(rr'\cos2\varphi)\right)}
{\cos\frac12\delta\surd(rr'\cos2\varphi)}
\]
und
\[
\begin{aligned}
\text{mot. m. }\odot\mathbin{.}\surd p&=\frac16\delta(rr+r'r'+4\mathfrak{R}\mathfrak{R})\\
&=\frac{\delta rr'}{\cos2\varphi}\left\{\frac13+\frac23
\left(\frac{\cos\frac12\delta\cos2\varphi}
{\cos\varphi\left(1-\dfrac{2\sin\frac14\delta^2}{p\cos\varphi}\surd(rr'\cos2\varphi)\right)}\right)^2\right\}
\end{aligned}
\]
oder näherungsweise [$m=\text{mot. m. }\odot$ gesetzt]
\[
p=\left(\frac{rr'\delta}{m}\right)^2\mathord{{}^{3}\!\surd}
\left\{\cos2\varphi^2\left(
\frac{\cos\frac12\delta}
{\cos\varphi\left(1-\dfrac{2\sin\frac14\delta^2}{p\cos\varphi}\surd(rr'\cos2\varphi)\right)}
\right)^8\right\}.
\]
}\endgroup
\begin{center}
\textls[100]{I. Bestimmung der Bahn, wenn $p$ als bekannt vorausgesetzt wird}\textup{[\textsuperscript{***})]}.
\end{center}\nopagebreak[4]
\begingroup\GaussNewcommand{\thefootnote}{}\footnotetext{[\textsuperscript{***}) Vgl. Werke VI, S. 161 und Theoria motus, art. 79, Werke VII, 1906, S. 102.]}\endgroup
\[
\left\{\begin{aligned}
\cos v\mathbin{.}\left(1-\frac p{r'}\right)-\cos v'\mathbin{.}\left(1-\frac pr\right)
&=e\sin(v'-v)\mathbin{.}\sin\omega\\
\sin v'\mathbin{.}\left(1-\frac pr\right)-\sin v\mathbin{.}\left(1-\frac p{r'}\right)
&=e\sin(v'-v)\mathbin{.}\cos\omega
\end{aligned}\right\},
\]
\[
\begin{aligned}
e\sin(v'-v)=\surd\Bigl\{&\left(1-\frac pr\right)^2+\left(1-\frac p{r'}\right)^2\\
&-2\left(1-\frac pr\right)\left(1-\frac p{r'}\right)\cos(v'-v)\Bigr\},
\end{aligned}
\]
\[
\left\{\begin{aligned}
\left(1-\frac pr\right)\cos(v'-v)-\left(1-\frac p{r'}\right)
&=e\sin(v'-v)\mathbin{.}\sin(v-\omega)\\
\left(1-\frac pr\right)\sin(v'-v)
&=e\sin(v'-v)\mathbin{.}\cos(v-\omega)
\end{aligned}\right\},
\]
\HistoricalFoot{XI\textsubscript{1}.}{29}
\par
\HistoricalHead{226}{L}{THEORETISCHE ASTRONOMIE. NACHLASS.}\par\Needspace{6\baselineskip}\SourceLeaf{231}
\[
\left\{\begin{aligned}
\left(1-\frac pr\right)-\left(1-\frac p{r'}\right)\cos(v'-v)
&=e\sin(v'-v)\mathbin{.}\sin(v'-\omega)\\
\left(1-\frac p{r'}\right)\sin(v'-v)
&=e\sin(v'-v)\mathbin{.}\cos(v'-\omega)
\end{aligned}\right\},
\]
\[
\frac{\dfrac p{r'}-\dfrac pr}{2\sin\frac12(v'-v)}=e\sin\bigl(\tfrac12(v'+v)-\omega\bigr),
\]
\[
\frac{2-\dfrac pr-\dfrac p{r'}}{2\cos\frac12(v'-v)}=e\cos\bigl(\tfrac12(v'+v)-\omega\bigr).
\]
\begin{center}
\textls[100]{II. Bestimmung der Bahn, wenn man $e$ [oder $\omega$] als bekannt voraussetzt}\textup{[\textsuperscript{*})]}.
\end{center}\nopagebreak[4]
\begingroup\GaussNewcommand{\thefootnote}{}\footnotetext{[\textsuperscript{*}) Vgl. Werke VI, S. 160—161 und Theoria motus, art. 80—81, Werke VII, 1906, S. 103.]}\endgroup
\noindent\hspace*{\parindent}Allgemein. Man mache
\[
\begin{aligned}
e(r'\sin v'-r\sin v)&=k\sin\zeta,\\
e(r'\cos v'-r\cos v)&=k\cos\zeta,
\end{aligned}
\]
\noindent so ist $r'-r=k\cos(\omega-\zeta)$\textup{[\textsuperscript{**})]},
\begingroup\GaussNewcommand{\thefootnote}{}\footnotetext{[\textsuperscript{**}) $\zeta$ hat hier eine andere Bedeutung, als in den folgenden Zeilen.]}\endgroup
\par\noindent folglich, wenn man macht
\[
\begin{aligned}
e(r'+r)\sin\tfrac12(v'-v)&=k\sin\zeta,\\
e(r'-r)\cos\tfrac12(v'-v)&=k\cos\zeta,
\end{aligned}
\]
\noindent so wird $r'-r=k\cos\bigl(\omega-\zeta-\tfrac12(v'+v)\bigr)$.
\par\noindent Also
\[
\operatorname{tang}\zeta=\frac{r'+r}{r'-r}\operatorname{tang}\tfrac12(v'-v),
\]
\[
\cos\bigl(\omega-\zeta-\tfrac12(v'+v)\bigr)=\frac{\cos\zeta}{e\cos\frac12(v'-v)}.
\]
\noindent{\small [S. 5]}\par
\noindent Eben diese Formel findet gleichfalls ihre Anwendung, wenn man $\omega$ als bekannt voraussetzt. Ferner ist sodann
\[
p=-\frac{2e\operatorname{tang}\zeta\cos\frac12(v'-v)\sin\bigl(\frac12(v'+v)-\omega\bigr)}
{\dfrac1r+\dfrac1{r'}}\text{[\textsuperscript{***})]}.
\]
\begingroup\GaussNewcommand{\thefootnote}{}\footnotetext{[\textsuperscript{***})] Denomin. $=\dfrac{2\cos\psi}{\surd(rr'\cos2\psi)}$ ponendo $\dfrac r{r'}=\operatorname{tg}(45^{0}\pm\psi)$.}\endgroup
\par
\HistoricalHead{227}{R}{BESTIMMUNG DER BAHNEN DER HIMMELSKÖRPER.}\par\Needspace{10\baselineskip}\SourceLeaf{232}
\begin{center}
\textls[100]{III. Bestimmung der mittlern Anomalie aus der wahren, und der Zeit.}
\end{center}\nopagebreak[4]
\[
\operatorname{tang}\tfrac12E=\operatorname{tang}\tfrac12M\mathbin{.}\operatorname{tang}(\tfrac12\varphi+45^{0}),
\]
\[
\begin{aligned}
\sin E&=\frac rb\sin M,\\
\cos E&=\frac ra\cos M-e=\frac{\cos M-e}{1-e\cos M},
\end{aligned}
\]
\[
\operatorname{cotang}\tfrac12(E-M)=\frac{\operatorname{cotang}\frac12\varphi}{\sin M}-\operatorname{cotang}M,
\]
\[
\sin(E-M)=\frac{er}{p}\sin M\mathbin{.}(1-\cos M\mathbin{.}\operatorname{tang}\tfrac12\varphi),
\]
\[
\sin\tfrac12(E-M)=\sin M\mathbin{.}\sin\tfrac12\varphi\surd\frac rp=\sin E\sin\tfrac12\varphi\surd\frac ar,
\]
\[
\sin\tfrac12(E+M)=\sin M\mathbin{.}\cos\tfrac12\varphi\surd\frac rp.
\]
\begin{center}\rule{.18\linewidth}{.35pt}\end{center}
\[
\sin(E'-E)=\frac{rr'}{ab}\sin(M'-M)-e\sin E'+e\sin E,
\]
\[
\sin\tfrac12(E'-E)^2=\frac{rr'}{bb}\sin\tfrac12(M'-M)^2,
\]
\[
\begin{aligned}
&\cos\tfrac12(E'-E)\cos\tfrac12(M'-M)
+\frac{\sin\frac12(E'-E)\sin\frac12(M'-M)}{\surd(1-ee)}\\
&\hspace{5em}=\frac{\surd\dfrac{r'}r+\surd\dfrac r{r'}}2,
\end{aligned}
\]
\[
\frac{\sin\frac12(E'+E)}{\sin\frac12(E'-E)}=\frac{\sin\frac12(M'+M)}{\sin\frac12(M'-M)}.
\]
\begin{center}\rule{.18\linewidth}{.35pt}\end{center}
\[
N=E+e\sin E;\qquad
\]
\[
N-M=2\operatorname{Arc}\sin\left\{\sin M\sin\tfrac12\varphi\surd\frac rp\right\}+\sin\varphi\sin M\mathbin{.}\frac rb.
\]
\noindent Zeit von der ersten zur zweiten Beobachtung $=\dfrac{a^{\frac32}(N'-N)}{\text{mot. diurn. }\odot\text{ med.}}$, wobei die mittl[ere] tägliche siderische Bewegung der Sonne $=3548^{\prime\prime}{,}19223$ und der Logar[ithmus] $=3{,}5500071$. — Stimmt diese berechnete Zeit $=T$ mit der beobachteten $t'-t$ nicht überein, so wiederholt man die Rechnung, indem man als neuen Werth des h[alben] Parameters $\dfrac{TT}{(t'-t)^2}\mathbin{.}p$ zum Grunde legt.
\par\endgroup

%% ---- begin parts/elliptische_I_5_7_232b_234a.tex (inlined; the line after its last line continues the line that input it)
\par\begingroup\HistoricalHead{227}{R}{BESTIMMUNG DER BAHNEN DER HIMMELSKÖRPER.}
\par\Needspace{7\baselineskip}\begin{center}[5.]\end{center}\nopagebreak[4]
\noindent\hspace*{\parindent}Mit den solchergestalt gefundenen Elementen, die den beiden äussern Beobachtungen genau Genüge leisten, berechnet man nun den geocentrischen Ort für die Zeit der mittlern Beobachtung. Stimmt derselbe ganz mit dem beobachteten, so hat man die ganze Bahn schon richtig; wo nicht, so muss man die Elemente durch neue Hypothesen verbessern. — Übrigens [wird] man \HistoricalFoot{}{29\textsuperscript{*}}\HistoricalHead{228}{L}{THEORETISCHE ASTRONOMIE. NACHLASS.}\SourceLeaf{233}zur Berechnung des geocentrischen Orts aus dem heliocentrischen in der Bahn folgende Formeln sehr brauchbar finden.
\[
\begin{aligned}
r\cos(v-\AstNode)+R\cos(V-\AstNode)&=\Delta\cos(\alpha-\AstNode),\\
r\sin(v-\AstNode)\mathbin{.}\cos i+R\sin(V-\AstNode)&=\Delta\sin(\alpha-\AstNode),\\
r\sin(v-\AstNode)\mathbin{.}\sin i&=\Delta\mathbin{.}\Theta,
\end{aligned}
\]
\[
\begin{aligned}
&\Delta\surd(1+\Theta\Theta)={}\\
&\surd\Bigl\{rr+RR+2rR\bigl(\cos(v-\AstNode)\cos(V-\AstNode)\\
&\hspace{3em}+\sin(v-\AstNode)\sin(V-\AstNode)\cos i\bigr)\Bigr\}={}\\
&\surd\Bigl\{(r+R)^2\bigl(\cos\tfrac12i^2\cos\tfrac12(V-v)^2\\
&\hspace{3em}+\sin\tfrac12i^2\cos\bigl(\tfrac12(V+v)-\AstNode\bigr)^2\bigr)\\
&\hspace{2em}+(r-R)^2\bigl(\cos\tfrac12i^2\mathbin{.}\sin\tfrac12(V-v)^2\\
&\hspace{3em}+\sin\tfrac12i^2\sin\bigl(\tfrac12(V+v)-\AstNode\bigr)^2\bigr)\Bigr\}.
\end{aligned}
\]
\par\Needspace{7\baselineskip}\begin{center}
[6.]\par\medskip
\textls[100]{Erste Verbesserungsmethode.}
\end{center}\nopagebreak[4]
\noindent{\small [S. 6]}\par
\noindent\hspace*{\parindent}Man mache zwei neue Hypothesen, indem man die curtirten Abstände von der Erde für die äussern Beobachtungen etwas verändert; berechne daraus die Elemente der Bahn, und hieraus die mittlere Beobachtung. Durch Vergleichung der für diese nach den drei Hypothesen gefundenen Fehler wird man sodann die Abstände viel genauer ableiten und daraus der Wahrheit viel nähere Elemente finden. Da diese Rechnungen den vorhin beschriebenen ganz ähnlich sind, so ist darüber nichts weiter hinzuzusetzen.
\par\Needspace{7\baselineskip}\begin{center}
[7.]\par\medskip
\textls[100]{Zweite Verbesserungsmethode.}
\end{center}\nopagebreak[4]
\noindent\hspace*{\parindent}Man verändere die aus der ersten Hypothese abgeleitete Neigung der Bahn und den Ort des Knoten etwas; berechne damit die zwei heliocentrischen Örter in der Bahn und Abstände von der Sonne; aus den beiden äussern und der Zwischenzeit berechne man die Elemente und den heliocentrischen Ort und Abstand der mittlern Beobachtung. Dasselbe berechne man nach den drei Hypothesen aus dem beobachteten geocentrischen Orte, und leite aus der Vergleichung der Fehler die nähern Werthe für Neigung und Knoten ab. Hier müssen wir also auflösen folgende
\par
\HistoricalHead{229}{R}{BESTIMMUNG DER BAHNEN DER HIMMELSKÖRPER.}\par\Needspace{10\baselineskip}\SourceLeaf{234}
\begin{center}\textls[100]{Aufgabe.}\end{center}\nopagebreak[4]
\noindent\hspace*{\parindent}Aus dem geocentrischen Orte, Neigung der Bahn und Länge des Knoten, den heliocentrischen Ort in der Bahn und die Abstände von der Sonne und Erde zu finden\textsuperscript{*})
\begingroup\GaussNewcommand{\thefootnote}{}\footnotetext{\textsuperscript{*}) Der letztere ist eigentlich bloss zur genauen Bestimmung der Aberration nöthig.}\endgroup
\[
\frac R\Delta=\frac{\sin(\alpha-\AstNode)-\dfrac\Theta g}{\sin(V-\AstNode)},
\]
\[
\frac r\Delta=\surd\left(1+\Theta\Theta+\frac{RR}{\Delta\Delta}-2\frac R\Delta\cos(V-\alpha)\right),
\]
\[
\sin(v-\AstNode)=\frac\Theta{\dfrac r\Delta\sin i},
\]
\[
\begin{aligned}
\cos(v-\AstNode)&=\frac\Delta r\cos(\alpha-\AstNode)-\frac Rr\cos(V-\AstNode)\\
&=\frac\Delta r\left(\frac{\sin(V-\alpha)}{\sin(V-\AstNode)}+\frac\Theta g\operatorname{cotg}(V-\AstNode)\right),
\end{aligned}
\]
\[
\begin{aligned}
\operatorname{cotg}(v-\AstNode)&=\frac{\sin i}\Theta\frac{\sin(V-\alpha)}{\sin(V-\AstNode)}+\cos i\operatorname{cotg}(V-\AstNode)\\
&=\frac{\cos i\mathbin{.}g}{\Theta\sin(V-\AstNode)}\left(\sin(V-\alpha)+\frac\Theta g\cos(V-\AstNode)\right).
\end{aligned}
\]
\par\endgroup

%% ---- begin parts/elliptische_I_8_9_234b_236.tex (inlined; the line after its last line continues the line that input it)
\par\begingroup\HistoricalHead{229}{R}{BESTIMMUNG DER BAHNEN DER HIMMELSKÖRPER.}
\par\Needspace{7\baselineskip}\begin{center}
[8.]\par\medskip
\textls[100]{Dritte Verbesserungsmethode.}
\end{center}\nopagebreak[4]
\noindent{\small [S. 7]}\par
\noindent\hspace*{\parindent}Nach drei Hypothesen für Knoten und Neigung berechne man die heliocentrischen Örter für alle drei Beobachtungen und aus diesen den Kegelschnitt. Hiezu wird man folgende Vorschriften vorzüglich brauchbar finden[\textsuperscript{**})]
\begingroup\GaussNewcommand{\thefootnote}{}\footnotetext{[\textsuperscript{**}) Vgl. Theoria motus, art. 82—83, Werke VII, 1906, S. 105.]}\endgroup
{\small
\[
\operatorname{tang}\omega=
\frac{\dfrac{\sin\tfrac12(v''-v')\sin\tfrac12(v''+v')}{r}
+\dfrac{\sin\tfrac12(v'-v)\sin\tfrac12(v'+v)}{r''}
-\dfrac{\sin\tfrac12(v''-v)\sin\tfrac12(v''+v)}{r'}}
{\dfrac{\sin\tfrac12(v''-v')\cos\tfrac12(v''+v')}{r}
+\dfrac{\sin\tfrac12(v'-v)\cos\tfrac12(v'+v)}{r''}
-\dfrac{\sin\tfrac12(v''-v)\cos\tfrac12(v''+v)}{r'}}.
\]
}
\noindent Der Zähler in diesem Ausdruck ist
\[
=2\frac ep\sin\tfrac12(v''-v')\sin\tfrac12(v'-v)\sin\tfrac12(v''-v)\sin\omega,
\]
\noindent der Nenner
\[
=2\frac ep\sin\tfrac12(v''-v')\sin\tfrac12(v'-v)\sin\tfrac12(v''-v)\cos\omega.
\]
\par
\HistoricalHead{230}{L}{THEORETISCHE ASTRONOMIE. NACHLASS.}\par\Needspace{4\baselineskip}\SourceLeaf{235}
\noindent\hspace*{\parindent}Man findet also auf diese Weise zu gleicher Zeit $\omega$ und $\dfrac ep$. — Bequemer als obige allgemeine Formel ist folgende, die man leicht aus jener ableitet:
\[
\frac ep\sin\bigl(\omega-\tfrac12(v+v'')\bigr)
=\frac{\dfrac1r-\dfrac1{r''}}{2\sin\tfrac12(v''-v)},
\]
\[
\frac ep\cos\bigl(\omega-\tfrac12(v+v'')\bigr)
=\frac{\begin{aligned}
&\left(\frac1r-\frac1{r'}\right)\operatorname{cotang}\frac12(v'-v)\\
&-\left(\frac1{r'}-\frac1{r''}\right)\operatorname{cotang}\frac12(v''-v')
\end{aligned}}{2\sin\tfrac12(v''-v)}.
\]

Durch Vertauschung des Winkels $v'$ mit $v$ oder $v''$ erhält man aus dieser Formel noch zwei ganz ähnliche. Endlich dient zur Berechnung von $p$ folgende Formel:
\[
\frac1p=\frac{\dfrac1r\sin(v''-v')+\dfrac1{r''}\sin(v'-v)-\dfrac1{r'}\sin(v''-v)}
{4\sin\tfrac12(v''-v')\sin\tfrac12(v'-v)\sin\tfrac12(v''-v)},
\]
\noindent woraus $p$ unmittelbar folgt, oder eine von diesen:
\[
\begin{aligned}
\frac1p&=\frac1r+\frac ep\cos(v-\omega)\\
&=\frac1{r'}+\frac ep\cos(v'-w)\\
&=\frac1{r''}+\frac ep\cos(v''-\omega).
\end{aligned}
\]
\par\Needspace{7\baselineskip}\begin{center}[9.]\end{center}\nopagebreak[4]
\noindent{\small [S. 8]}\par
\noindent\hspace*{\parindent}Wir fügen diesem Traktat noch einige andere Formeln bei, die bei diesen Rechnungen sehr brauchbar sind:
\[
\begin{aligned}
\sin(v-\lambda)&=\frac{\sin\tfrac12i^2\sin2(v-\AstNode)}{\cos\beta}
=\operatorname{tang}\tfrac12i\sin\beta\cos(\lambda-\AstNode)\\
&=2\sin\tfrac12i^2\sin(v-\AstNode)\cos(\lambda-\AstNode)\\
&=\operatorname{tg}\tfrac12i\operatorname{tg}\beta\cos(v-\AstNode)\\
&=\cos\beta\sin2(\lambda-\AstNode)\mathbin{.}\tfrac12\operatorname{tang}i\mathbin{.}\operatorname{tang}\tfrac12i.
\end{aligned}
\]
\noindent Für die grösste Mittelpunktsgleichung ist $\cos E=-\dfrac{\operatorname{tg}\tfrac12\varphi}{1+\surd\cos\varphi}$ und die
\[
\mathrm{M.\ G.}=2\operatorname{Arc}[\sin]\frac{\sin\tfrac12\varphi\sin E}{\sqrt[4]{\cos\varphi}}+\sin\varphi\sin E.
\]
\noindent Als äusserst scharfe Annäherung ist folgende Formel völlig hinreichend:
\[
\mathrm{Aequ.\ C.\ max.}=\varphi+e+\tfrac38(\varphi-e).
\]
\par
\HistoricalHead{231}{R}{BESTIMMUNG DER BAHNEN DER HIMMELSKÖRPER.}\par\Needspace{10\baselineskip}\SourceLeaf{236}
\begin{center}\textls[100]{Differentialformeln:}\end{center}\nopagebreak[4]
\noindent\begin{tabular}{@{}l@{\quad}p{0.84\linewidth}@{}}
$m$ . . . . . & mittl. Anomalie zur Zeit der Epoche,\\
$U$ . . . . . & mittl. Bewegung der Sonne von der Epoche bis zur Beobachtung.
\end{tabular}
\[
\begin{aligned}
\mathrm{I.}\quad dv&=d\omega+\frac{aa\cos\varphi}{rr}dm-\frac{3U\cos\varphi}{2rr\surd a}da-\frac ar(2-e\cos M)\sin E\,d\varphi,\\[1ex]
\text{Pars ultima}&=-\frac{aa}{rr}(1+\cos\varphi^2+e\cos E)\sin E\,d\varphi,
\end{aligned}
\]
\[
\mathrm{II.}\quad dr=\left(\frac ra+\frac32\frac{U\operatorname{tg}\varphi\sin M}{a^{\frac32}}\right)da-a\operatorname{tg}\varphi\sin M\,dm+a\cos\varphi\cos M\,d\varphi,
\]
\[
\mathrm{III.}\quad d\lambda=d\AstNode+\frac{\cos i}{\cos\beta^2}d(v-\AstNode)-\cos(\lambda-\AstNode)\operatorname{tg}\beta\,di,
\]
\[
\mathrm{IV.}\quad d\vartheta=\frac{\cos(\lambda-\AstNode)\sin i}{\cos\beta^2}d(v-\AstNode)+\frac{\sin(\lambda-\AstNode)}{\cos\beta^2}di,
\]
\[
\mathrm{V.}\quad d\rho=\cos\beta\,dr-\tfrac12\rho\sin2\beta\,d\vartheta.
\]
\nopagebreak[4]\begin{center}\rule{0.25\linewidth}{0.35pt}\end{center}
\par\endgroup

%% ---- begin parts/elliptische_II_1_237_239.tex (inlined; the line after its last line continues the line that input it)
\par\begingroup\NoSourceHead\par\Needspace{13\baselineskip}\SourceLeaf{237}
\begin{center}
[II.]\par\medskip
[WEITERES ZUR BAHNBESTIMMUNG.]\par\medskip
\rule{0.92\linewidth}{0.35pt}\par
{\small [Aus Scheda Ag, Cereri Ferdinandeae Sacrum; November 1801, S. 5—17.]}\par
\rule{0.92\linewidth}{0.35pt}\par\medskip
[1.]\par\medskip
\textls[100]{Vorschriften,}\\um aus
\end{center}\nopagebreak[4]
\noindent{\small [S. 5]}\par
\begin{center}
\begin{tabular}{@{}l@{\quad}l@{\quad}l@{}}
geocent[rischer] Länge eines Weltkörpers & . . . . . . . . & $\alpha$\\
\hspace{3em}Breite & . . . . . . . . . . . . . . . . . . . & $\beta$\\
Neigung seiner Bahn & . . . . . . . . . . . . . . . . . . . . & $i$\\
Ort des aufsteigenden Knoten & . . . . . . . . . . . . . . . & $\AstNode$\\
Länge der Sonne & . . . . . . . . . . . . . . . . . . . . . . & $V$\\
Abstand der Sonne von der Erde & . . . . . . . . . . . . . & $R$
\end{tabular}\par\medskip
\textls[100]{abzuleiten:}\par\medskip
\begin{tabular}{@{}l@{\quad}l@{\quad}l@{}}
heliocentrische Länge des Weltkörpers & . . . . . . . . . . & $v$\\
Abstand desselben von der Sonne & . . . . . . . . . . . . & $r$\\
Curtirter Abstand von der Erde & . . . . . . . . . . . . . & $\Delta$.
\end{tabular}
\end{center}
\[
\mathrm{I.}\quad\operatorname{cotang}(v-\AstNode)=\frac{\cos i\cos(V-\AstNode)\operatorname{tang}\beta-\sin i\sin(\alpha-V)}{\sin(V-\AstNode)\operatorname{tang}\beta},
\]
\[
\mathrm{II.}\quad\Delta=R\frac{\operatorname{tg}i\sin(V-\AstNode)}{\operatorname{tg}i\sin(\alpha-\AstNode)-\operatorname{tg}\beta},
\]
\[
\mathrm{III.}\quad r=\Delta\frac{\operatorname{tang}\beta}{\sin(v-\AstNode)\sin i},
\]
\noindent [Zur Kontrolle:]
\[
\operatorname{tang}(v-\AstNode)=\frac1{\cos i}\mathbin{.}\frac{\Delta\sin(\alpha-\AstNode)-R\sin(V-\AstNode)}{\Delta\cos(\alpha-\AstNode)-R\cos(V-\AstNode)},
\]
\[
r=\surd\bigl(\Delta\Delta\sec\beta^2+RR-2R\Delta\cos(\alpha-V)\bigr).
\]
\par
\HistoricalHead{233}{R}{WEITERES ZUR BAHNBESTIMMUNG.}\par\Needspace{10\baselineskip}\SourceLeaf{238}\HistoricalFoot{XI1.}{30}
\begin{center}
\textls[100]{Beispiele}[\textsuperscript{*})].\par\medskip
I. [erste Beobachtung.]
\end{center}\nopagebreak[4]
\noindent{\small [S. 6]}\par
\begingroup\GaussNewcommand{\thefootnote}{}\footnotetext{[\textsuperscript{*}) Diese Beispiele beziehen sich auf \textsc{Piazzis} Beobachtungen der Ceres, vergl. S. 239.]}\endgroup
\[
\begin{array}{r@{\;}c@{\;}l@{\qquad}r@{\;}c@{\;}l}
V&=&282^0\;2'\;28''60&\log R&=&9{,}992\,6317\\
\alpha&=&53\;19\;42''35&\log\operatorname{tg}\beta&=&8{,}725\,0840n\\
\AstNode&=&81\;27\;4''62&\log\operatorname{tg}i&=&9{,}262\,1790
\end{array}
\]
\[
\begin{aligned}
V-\AstNode&=200^0\;35'\;23''98\\
\alpha-\AstNode&=331\;52\;37''73\\
\alpha-V&=131\;17\;13''75
\end{aligned}
\]
\[
\begin{array}{r@{\;}c@{\;}l}
\log\cos i&=&9{,}992\,8560\\
\log\operatorname{cot}(V-\AstNode)&=&0{,}425\,1865\\\cline{2-3}
&&0{,}418\,0426
\end{array}
\]
\[
\begin{array}{r@{\;}c@{\;}l}
\log\sin i&=&9{,}255\,0351\\
\log\sin(\alpha-V)&=&9{,}875\,8782\\
\mathrm{Compl.}\,\mathrm{l[og]}\sin(V-\AstNode)&=&0{,}453\,8546n\\
\mathrm{Compl.}\,\mathrm{l[og]}\operatorname{tang}\beta&=&1{,}274\,9160n\\\cline{2-3}
&&0{,}859\,6839
\end{array}
\]
\[
\begin{array}{r@{\quad}l}
{}[\cos i\mathbin{.}\operatorname{cotang}(V-\AstNode)=]&2{,}618\,4398\\[1ex]
\left[\dfrac{\sin i\mathbin{.}\sin(\alpha-V)}{\sin(V-\AstNode)\mathbin{.}\operatorname{tang}\beta}=\right]&7{,}239\,0833\text{[\textsuperscript{**})]}\\\cline{2-2}
{}[\operatorname{cotang}(v-\AstNode)=-]&4{,}620\,6435\\
{}[\log=]&0{,}664\,7025[n]
\end{array}
\]
\begingroup\GaussNewcommand{\thefootnote}{}\footnotetext{[\textsuperscript{**}) Der richtige Wert ist bei Anwendung 7-stelliger Tafeln $7{,}239\,0883$.]}\endgroup
\[
\begin{array}{r@{\quad}l}
v-\AstNode=&-12^0\;12'\;41''85\\
{}[\AstNode=]&81\;27\;4\;62\\\cline{2-2}
v=&69\;14\;22\;77
\end{array}
\]
\begingroup\small\setlength{\arraycolsep}{1pt}
\[
\begin{array}{r@{\;}l@{\;}r@{\;}l}
\sin(\alpha-\AstNode)=&\text{. . . . . . . . . . . . . . .}\;-0{,}471\,36368&&\\[1ex]
\log\dfrac{\operatorname{tg}\beta}{\operatorname{tg}i}=&9{,}462\,9050n\;\text{. . .}\;\underline{-0{,}290\,33867\text{[\textsuperscript{***})]}}&\log\sin(V-\AstNode)=&9{,}546\,1454n\\
\text{[Differenz }=]&-0{,}181\,02501\;\text{. . . . . . . . . . . . .}&\log=&9{,}257\,7386n\\\cline{4-4}
&&&0{,}288\,4068\\[1ex]
&&[\log R=]&9{,}992\,6317\\\cline{4-4}
&&\log\Delta=&0{,}281\,0385
\end{array}
\]
\endgroup
\begingroup\GaussNewcommand{\thefootnote}{}\footnotetext{[\textsuperscript{***}) Der genaue Wert ist bei Anwendung 7-stelliger Tafeln $0{,}290\,33873$.]}\endgroup
\par
\HistoricalHead{234}{L}{THEORETISCHE ASTRONOMIE. NACHLASS.}\par\Needspace{8\baselineskip}\SourceLeaf{239}
\[
\begin{array}{r@{\;}c@{\;}l}
\log\Delta&=&0{,}281\,0385\\
\log\operatorname{tg}\beta&=&8{,}725\,0840n\\
\mathrm{C.}\log\sin i&=&0{,}744\,9649\\
\mathrm{C.}\log\sin(v-\AstNode)&=&0{,}674\,6422n\\\cline{2-3}
\log r&=&0{,}425\,7296
\end{array}
\]
\begin{center}II. [zweite Beobachtung].\end{center}\nopagebreak[4]
\noindent{\small [S. 7]}\par
\[
\begin{array}{r@{\;}c@{\;}l@{\qquad}r@{\;}c@{\;}l}
V&=&322^0\;35'\;5''89&\log R&=&9{,}994\,5823\\
\alpha&=&56\;26\;43''70&\log\operatorname{tg}\beta&=&8{,}020\,1510n\\
\AstNode&=&81\;27\;4''62&\log\operatorname{tg}i&=&9{,}262\,1790
\end{array}
\]
\noindent [Die Rechnung ergab]
\[
\begin{array}{r@{\;}l}
{}[v=]&78^0\;26'\;32''49\\
\log\Delta=&0{,}374\,1524\\
\log r=&0{,}419\,1792.
\end{array}
\]
\begin{center}III. [dritte Beobachtung].\end{center}\nopagebreak[4]
\noindent{\small [S. 8]}\par
\[
\begin{array}{r@{\;}c@{\;}l@{\qquad}r@{\;}c@{\;}l}
V&=&302^0\;21'\;29''24&\log R&=&9{,}993\,1886\\
\alpha&=&53\;39\;2''62&\log\operatorname{tg}\beta&=&8{,}474\,2601\\
\AstNode&=&81\;27\;4''62&\log\operatorname{tg}i&=&9{,}262\,1790.
\end{array}
\]
\noindent [Die Rechnung ergab]
\[
\begin{array}{r@{\;}l}
{}[v=]&73^0\;48'\;36''17\text{[\textsuperscript{*})]}\\
\log\Delta=&0{,}327\,2519\\
{}[\log r=]&0{,}422\,7241\text{[\textsuperscript{**})]}.
\end{array}
\]
\begingroup\GaussNewcommand{\thefootnote}{}
\footnotetext{[\textsuperscript{*}) Später verbessert in] $35''77$.}
\footnotetext{[\textsuperscript{**}) Die letzten drei Dezimalen später verbessert in] 177.}
\endgroup
\par\endgroup

%% ---- begin parts/elliptische_II_2_240_242a.tex (inlined; the line after its last line continues the line that input it)
\par
\begingroup
\HistoricalHead{235}{R}{WEITERES ZUR BAHNBESTIMMUNG.}
\HistoricalFoot{}{30\textsuperscript{*}}
\par\Needspace{10\baselineskip}\SourceLeaf{240}
\begin{center}
[2.]
\end{center}\nopagebreak[4]
\noindent{\small [S. 9]}
\begin{center}
\textls[100]{Vorschriften,}\\
um aus\\
dreien Längen in der Bahn $v,v',v''$ und\\
den correspondirenden Abständen $r,r',r''$\\
abzuleiten:\\
die Bestimmungsstücke des Kegelschnitts, nemlich\\
\begin{tabular}{ll}
h[alben] Parameter $p$,&Eccentricität $e$,\\
halbe grosse Axe $a$,&Länge des Aphelium $\omega$,\\
h[albe] kleine Axe $b$.&
\end{tabular}
\end{center}
{\small
\[
\operatorname{tg}\omega=
\frac{\dfrac{\sin\frac12(v''-v')\sin\frac12(v''+v')}{r}
+\dfrac{\sin\frac12(v'-v)\sin\frac12(v'+v)}{r''}
-\dfrac{\sin\frac12(v''-v)\sin\frac12(v''+v)}{r'}}
{\dfrac{\sin\frac12(v''-v')\cos\frac12(v''+v')}{r}
+\dfrac{\sin\frac12(v'-v)\cos\frac12(v'+v)}{r''}
-\dfrac{\sin\frac12(v''-v)\cos\frac12(v''+v)}{r'}}.
\]}
\noindent Der Zähler dieses Ausdrucks wird
\[
=2\frac ep\sin\tfrac12(v''-v')\sin\tfrac12(v'-v)\sin\tfrac12(v''-v)\mathbin{.}\sin\omega,
\]
\noindent der Nenner
\[
=2\frac ep\sin\tfrac12(v''-v')\sin\tfrac12(v'-v)\sin\tfrac12(v''-v)\mathbin{.}\cos\omega.
\]

Auch leitet man, durch eine leichte Betrachtung, hieraus folgende zur Rechnung bequemere Formeln ab
\[
2\frac{er'}p\sin\{\omega-\tfrac12(v+v'')\}\sin\tfrac12(v''-v)
=\frac{r'}r-\frac{r'}{r''}=A,
\]
\[
\begin{aligned}
&2\frac{er'}p\cos\{\omega-\tfrac12(v+v'')\}\sin\tfrac12(v''-v)\\
&\qquad=\left(\frac{r'}r-1\right)\operatorname{cotg}\tfrac12(v'-v)
-\left(1-\frac{r'}{r''}\right)\operatorname{cotg}\tfrac12(v''-v')=B,
\end{aligned}
\]
\noindent woraus man also zugleich $\omega$ und $\frac ep$ ableitet. Man kann aus dieser Formel auch zwei andre ähnliche ableiten, indem man $v'$ und $r'$ mit $v''$ und $r''$, oder mit $v$ und $r$ vertauscht.
\par
\HistoricalHead{236}{L}{THEORETISCHE ASTRONOMIE. NACHLASS.}
\par\Needspace{4\baselineskip}\SourceLeaf{241}
\noindent{\small [S. 10]}\par\noindent Endlich findet man $p$ entweder durch eine von folgenden Formeln
\[
\frac1p=\frac1r+\frac ep\cos(v-\omega)
=\frac1{r'}+\frac ep\cos(v'-\omega)
=\frac1{r''}+\frac ep\cos(v''-\omega)
\]
\noindent oder unmittelbar durch diese
\[
\frac1p=\frac{\frac1r\sin(v''-v')+\frac1{r''}\sin(v'-v)-\frac1{r'}\sin(v''-v)}
{4\sin\frac12(v'-v)\sin\frac12\sin(v''-v')\sin\frac12(v''-v)}.
\]
\noindent Setzt man $e=\sin\varphi$, so ist $b=\dfrac p{\cos\varphi}\quad a=\dfrac p{\cos\varphi^2}$\textsuperscript{[*)]}.\begingroup\GaussNewcommand{\thefootnote}{[*)}\footnotetext{In diesen Formeln wurde ein Schreibfehler verbessert.]}\endgroup
\begin{center}\textls[100]{Beispiel.}\end{center}\nopagebreak[4]
\[
\begin{array}{rl@{\qquad}rl}
v=&69^0\,14'\,22''77&\log\dfrac1r=&9{,}574\,2704\\[8pt]
v'=&73\;48\;36''17&\log\dfrac1{r'}=&9{,}577\,2579\text{\textsuperscript{[**)]}}\\[8pt]
v''=&78\;26\;32''49&\log\dfrac1{r''}=&9{,}580\,8208
\end{array}
\]
\[
\frac{r'}r=0{,}993\,144\,633\text{\textsuperscript{[**)]}}
\qquad
\frac{r'}{r''}=1{,}008\,237\,624\text{\textsuperscript{[**)]}}
\]
\begingroup\GaussNewcommand{\thefootnote}{[**)}\footnotetext{Nach S. 234 ist $\log\frac1{r'}=9{,}577\,2759$; auch die Werte von $\frac{r'}r$ und $\frac{r'}{r''}$ zeigen Unstimmigkeiten.]}\endgroup
\[
\begin{array}{rl}
\log\left(\dfrac{r'}r-1\right)=&7{,}836\,0307\,n\\[3pt]
\log\operatorname{cotg}\tfrac12(v'-v)=&1{,}398\,9691\\\cline{2-2}
&9{,}234\,9998\,n\\[4pt]
&-0{,}171\,79075\\
&-0{,}203\,66677\\\cline{2-2}
B=&+0{,}031\,87602\\[3pt]
\log B=&8{,}503\,4641\\
\log A=&8{,}178\,7753\,n\\\cline{2-2}
{}[\log\operatorname{cotg}(\omega-\tfrac12(v'+v''))=]&9{,}675\,3112\,n\\[8pt]
\omega-\tfrac12(v+v'')=&-25^0\,20'\,13''58\\
{}[\tfrac12(v+v'')=]&73\;50\;27''63\\\cline{2-2}
\omega=&48^0\,30'\,14''05
\end{array}
\]
\[
\begin{array}{rl}
\log\left(1-\dfrac{r'}{r''}\right)=&7{,}915\,8020\,n\\[3pt]
\log\operatorname{cotg}\tfrac12(v''-v')=&1{,}393\,1182\\\cline{2-2}
&9{,}308\,9202\,n\\[8pt]
\log\tfrac12 B=&8{,}202\,4341\\
\log\cos(\omega-\tfrac12(v+v''))=&9{,}956\,0750\\\cline{2-2}
&8{,}246\,3591\\[3pt]
\log\sin\tfrac12(v''-v)=&8{,}904\,2957\\\cline{2-2}
&9{,}342\,0634\\[3pt]
\log r'=&0{,}422\,7421\\\cline{2-2}
\log\dfrac ep=&8{,}919\,3213
\end{array}
\]
\par
\HistoricalHead{237}{R}{WEITERES ZUR BAHNBESTIMMUNG.}
\par\Needspace{4\baselineskip}\SourceLeaf{242}
\noindent{\small [S. 11]}
{\footnotesize\setlength{\arraycolsep}{3pt}
\[
\begin{array}{rlll}
\log\dfrac ep=&8{,}919\,3213&8{,}919\,3213&8{,}919\,3213\\[8pt]
\log\cos M=&9{,}970\,9153&9{,}956\,1861&9{,}937\,7996\quad[M=v-\omega]\\[8pt]\cline{2-4}
&8{,}890\,2366&8{,}875\,5074&8{,}857\,1209\\[8pt]
{}\left[\log\dfrac1r=\right]&9{,}574\,2704&9{,}577\,2579&9{,}580\,8208\\[8pt]\cline{2-4}
{}\left[\log\left(r\mathbin{.}\dfrac ep\cos M\right)=\right]&9{,}315\,9662&9{,}298\,2495&9{,}276\,3001\\[8pt]
{}[\text{Numerus}=]&0{,}206\,9980&0{,}198\,7236&0{,}188\,9297\\[8pt]
{}\left[\log\dfrac rp=\right]&0{,}081\,7066&0{,}078\,7190&0{,}075\,1562\\[8pt]\cline{2-4}
\log\dfrac1p=&9{,}655\,9770&9{,}655\,9769&9{,}655\,9770\\[8pt]
\log\dfrac ep=&8{,}919\,3213&&\\[8pt]\cline{2-2}
\log e=&9{,}263\,3443&\varphi=10^0\,33'\,59''43&\log\cos\varphi=9{,}992\,5724
\end{array}
\]}
\[
\begin{array}{rl}
p\;\text{. . . . .}&0{,}344\,0230\\
b\;\text{. . . . .}&0{,}351\,4506\\
a\;\text{. . . . .}&0{,}358\,8782.
\end{array}
\]
\par
\endgroup

%% ---- begin parts/elliptische_II_3_7_242b_245.tex (inlined; the line after its last line continues the line that input it)
\par
\begingroup
\HistoricalHead{237}{R}{WEITERES ZUR BAHNBESTIMMUNG.}
\par\Needspace{7\baselineskip}\begin{center}
[3.]\par\medskip
\textls[100]{Vorschriften,}\\
um aus\\
Eccentricität $=e=\sin\varphi$, und wahrer Anomalie $=M$\\
\textls[100]{abzuleiten}\\
eccentrische Anomalie $=E$, und mittlere Anomalie $=N$
\end{center}\nopagebreak[4]
\[
\begin{array}{rl}
\mathrm{I.}&\operatorname{tang}\tfrac12E=\operatorname{tang}\tfrac12M\operatorname{tang}(45^0+\tfrac12\varphi),\\
\mathrm{II.}&N=E+\sin E\sin\varphi.
\end{array}
\]

Ist zugleich der Abstand $r$ bekannt und $a,b,p$, so bedient man sich öfters mit Vortheil folgender Formeln:
\[
\sin E=\sin M\mathbin{.}\frac rb,
\]
\[
\cos E=\frac ra\cos M-e=\frac rp(\cos M-e)=\frac{\cos M-e}{1-e\cos M}.
\]
\noindent{\small [S. 12]}\par\noindent Auch folgende Formeln sind sehr brauchbar:
\[
\begin{array}{rl}
\mathrm{I.}&\operatorname{cotg}\tfrac12(E-M)=\dfrac{\operatorname{cotg}\tfrac12\varphi}{\sin M}-\operatorname{cotg}M,
\end{array}
\]
\par
\HistoricalHead{238}{L}{THEORETISCHE ASTRONOMIE. NACHLASS.}
\par\Needspace{5\baselineskip}\SourceLeaf{243}
\[
\begin{array}{rl}
\mathrm{II.}&\operatorname{cotg}\tfrac12(E'-E)=\dfrac{\operatorname{cotg}\tfrac12(M'-M)}{\cos\varphi}
-\dfrac{\operatorname{tang}\varphi\cos\tfrac12(M'+M)}{\sin\tfrac12(M'-M)},\\[6pt]
\mathrm{III.}&\sin(E'-E)=\dfrac{rr'}{ab}\sin(M'-M)\mathbin{.}\{-N'+N+E'-E\}.
\end{array}
\]
\par\Needspace{16\baselineskip}\begin{center}\textls[100]{Beispiele.}\end{center}\nopagebreak[4]
\noindent I.
\[
\begin{array}{rl}
v=&69^0\,14'\,22''77\\
\omega=&48\;30\;14''05\\\cline{1-2}
M=&20^0\,44'\,8''72\\[4pt]
\tfrac12M=&10\;22\;4''36\\
\log\operatorname{tg}\tfrac12M=&9{,}262\,3440\\
\log\operatorname{tg}(45^0+\tfrac12\varphi)=&0{,}080\,5506\\\cline{1-2}
{}[\log\operatorname{tg}\tfrac12E]=&9{,}342\,8946\\
\tfrac12E=&12^0\,25'\,13''763\\
E=&24\;50\;27''526\\
&+\;4\;24\;59''978\\\cline{2-2}
N=&29^0\,15'\,27''50
\end{array}
\]
\[
\begin{array}{rl}
\varphi=&10^0\,33'\,59''43\\
45^0+\tfrac12\varphi=&50\;16\;59''715\\[6pt]
\log\sin E=&9{,}623\,3539\\
\log\sin\varphi=&9{,}263\,3443\\\cline{1-2}
&8{,}886\,6982\\
\log1''=&4{,}685\,5749\\\cline{1-2}
&4{,}201\,1233
\end{array}
\]
\[
15\,899''978=4^0\,24'\,59''978\text{\textsuperscript{[*)]}}
\]
\begingroup\GaussNewcommand{\thefootnote}{[*)}\footnotetext{Dieser Wert beruht auf einem Versehen; er sollte lauten: $15\,889''978=4^0\,24'\,49''978$. Er wurde nicht verbessert, weil damit das Beispiel in der folgenden Nr. [4.] gerechnet worden ist.]}\endgroup
\begin{center}Contrôle\end{center}
\[
\begin{array}{rl}
\log\sin M=&9{,}549\,0749\\
\log r=&0{,}425\,7296\\
\mathrm{C.}\log b=&9{,}648\,5494\\\cline{1-2}
{}[\log\sin E=]&9{,}623\,3539
\end{array}
\]
\noindent II.
\[
\begin{array}{rl@{\qquad}l@{\qquad}rl}
v=&73^0\,48'\,36''17&&E=&30^0\,14'\,45''012\\
\omega=&48\;30\;14''05&\text{[die Rechnung ergab]}&N=&35^0\,32'\,17''47\\\cline{1-2}
M=&25^0\,18'\,22''12&&&
\end{array}
\]
\noindent{\small [S. 13]}\par
\noindent III.
\[
\begin{array}{rl@{\qquad}l@{\qquad}rl}
v=&78^0\,26'\,32''49&&E=&35^0\,40'\,56''998\\
\omega=&48\;30\;14''05&\text{[die Rechnung ergab]}&N=&41^0\,48'\,39''71\\\cline{1-2}
M=&29^0\,56'\,18''44.&&&
\end{array}
\]
\par\Needspace{7\baselineskip}\begin{center}
[4.]\par\medskip
\textls[100]{Vorschrift}\\
zur Bestimmung der Zeit, in welcher eine gegebne mittlere Bewegung geschieht.
\end{center}\nopagebreak[4]
\noindent\hspace*{\parindent}Diese erhält man in Tagen, wenn man die mittlere Bewegung mit $a^{3/2}$ multiplicirt, und das Product mit der tägl[ichen] mittlern Bewegung der Sonne dividirt. Diese ist $3548''19223$, $\log=3{,}550\,0071$.
\par
\HistoricalHead{239}{R}{WEITERES ZUR BAHNBESTIMMUNG.}
\par\Needspace{10\baselineskip}\SourceLeaf{244}
\begin{center}\textls[100]{Beispiele.}\end{center}\nopagebreak[4]
\[
\begin{array}{rl}
N=&29^0\,15'\,27''50\\
N'=&35\;32\;17''47\\
N''=&41\;48\;39''71
\end{array}
\qquad
\begin{array}{rl}
N'-N=&6^0\,16'\,49''97=22\,609''97\\
N''-N'=&6\;16\;22''24=22\,582''24
\end{array}
\]
\[
\begin{array}{rl}
\log a=&0{,}358\,8782\\
{}[\tfrac32\log a=&0{,}538\,3173]\\
{}[\mathrm{C.}\log3548''\;\text{. . .}=]&6{,}449\,9929\\\cline{1-2}
&6{,}988\,3102
\end{array}
\]
\[
\begin{array}{rl@{\qquad}rl}
\log(N'-N)=&4{,}354\,3000&\log(N''-N')=&4{,}353\,7670\\
&6{,}988\,3102&&6{,}988\,3102\\\cline{2-2}\cline{4-4}
&1{,}342\,6102&&1{,}342\,0772\\[4pt]
&22^{\mathrm d}\,009\,5025&&21^{\mathrm d}\,982\,505
\end{array}
\]
\par\Needspace{7\baselineskip}\begin{center}[5.]\end{center}\nopagebreak[4]
\noindent{\small [S. 14]}\par
\noindent\hspace*{\parindent}Hätte man in obigen Beispielen $\log\operatorname{tg}i=9{,}267\,1790$ vorausgesetzt, so würde man folgende Resultate erhalten haben:
\[
\begin{array}{rl}
v-\AstNode=&12^0\;0'\,17''22\\
v=&69\;26\;47''40\\
\log\Delta=&0{,}273\,1377\\
\log r=&0{,}420\,3009
\end{array}
\]
\noindent\hspace*{\parindent}[Hier bricht die Aufzeichnung ab.]
\par\Needspace{7\baselineskip}\begin{center}[6.]\end{center}\nopagebreak[4]
\noindent{\small [S. 16]}\par
\noindent\hspace*{\parindent}Sämmtliche vorstehende Beispiele beziehen sich auf den neuen von \textsc{Piazzi} im Anfang dieses Jahrs zu Palermo entdeckten Planeten, und zwar auf folgende drei Beobachtungen
{\small\setlength{\arraycolsep}{3pt}
\[
\begin{array}{ll@{\quad}ll@{\quad}lll}
\text{Jan.}&2{,}360\,4699&\text{Länge}&53^0\,19'\,44''3&\text{Breite}&3^0\;2'\,24''9&\text{südlich}\\
&22{,}305\,8067&&53\;39\;1''8&&1\;42\;28''1&\\
&42{,}258\,3125&&56\;26\;40''0&&0\;36\;2''9.&
\end{array}
\]}

Die kleinen Abweichungen in obigen Annahmen [von den \textsc{Piazzi}schen Zahlen] rühren von den wegen Aberration und Präcession der Nachtgleichen \HistoricalHead{240}{L}{THEORETISCHE ASTRONOMIE. NACHLASS.}\SourceLeaf{245}angebrachten Verbesserungen her. Zur Berechnung der Aberration sind folgende scheinbare tägliche Bewegungen gebraucht worden:
{\small\setlength{\arraycolsep}{3pt}
\[
\begin{array}{llrlr}
1^{\text{te}}\text{ Beobachtung}&\text{B[ewegung] in der Länge}&-179''85&\text{in d[er] Breite}&-256''1\\
2^{\text{te}}&&+279''2&&-216''95\\
3^{\text{te}}&&+687''5667&&-177''0667.
\end{array}
\]}
\par\Needspace{7\baselineskip}\begin{center}[7.]\end{center}\nopagebreak[4]
\noindent\hspace*{\parindent}Durch Interpolation [aus den mit drei verschiedenen Hypothesen über $i$ und $\AstNode$ gefundenen Resultaten] fand man sodann folgende Elemente, welche die beiden äussern Beob[achtungen] genau, die mittl[ere] mit $+1''84$ Fehler in d[er] Länge u[nd] $-2''36$ in d[er] Breite darstellen\textsuperscript{[*)]}.\begingroup\GaussNewcommand{\thefootnote}{[*)}\footnotetext{Vgl. Werke VI, S. 200.]}\endgroup
\par\medskip\noindent{\small [S. 17]}
\[
\begin{array}{rl}
\text{Neigung der Bahn}&10^0\,32'\,19''\\
\AstNode&81\;8\;50\\
\omega&330\;14\;33\\
e=&0{,}083\,28356
\end{array}
\]
\[
\begin{array}{rl}
\text{Grösste Aequ. C[entri]}=&9^0\,32'\,57''\\
\log a=&0{,}438\,1058\\
\text{temp. rev.}=&4^a\,54\,107\\
\text{mot. diurnus}=&781''355
\end{array}
\]
\[
\text{long. med. Jan.}\;2{,}360\,4699\;\text{. . .}\;78^0\,25'\,13''.
\]
\nopagebreak[4]\begin{center}\rule{.25\linewidth}{.3pt}\end{center}
\par
\endgroup

%% ---- begin parts/ceres_III_first_246_248a.tex (inlined; the line after its last line continues the line that input it)
\par
\begingroup
\NoSourceHead
\HistoricalFoot{XI1.}{31}
\par\Needspace{13\baselineskip}\SourceLeaf{246}
\begin{center}
[III.]\par\medskip
{\large [ZUR BAHNBESTIMMUNG DER CERES.]}\par\medskip
\rule{.44\linewidth}{.3pt}\\
{\small [Aus Scheda Ah, S. 1—8, 10—13.]}\\
\rule{.44\linewidth}{.3pt}
\end{center}\nopagebreak[4]
\noindent{\small [S. 1]}\par
\begingroup\raggedright\noindent\hspace*{\parindent}\textls[100]{Berechnung der Bahn des neuen von \textsc{Piazzi} entdeckten Planeten aus folgenden drei, von den Wirkungen der Aberration, Präcession der Nachtgleichen und den wahrscheinlichsten Beobachtungsfehlern bereits befreieten Beobachtungen.}\par\endgroup
\begin{center}
\textls[100]{[Ableitung der III. Elemente nach der zweiten Verbesserungsmethode.]}
\end{center}\nopagebreak[4]
{\footnotesize\setlength{\arraycolsep}{2.5pt}
\[
\begin{array}{rlllll}
&\left[\begin{gathered}\text{Mittlere}\\\text{Sonnenzeit}\end{gathered}\right]
&\left[\begin{gathered}\text{Geocentri-}\\\text{sche Länge}\end{gathered}\right]
&\left[\begin{gathered}\text{Geocentrische}\\\text{Breite, südlich}\end{gathered}\right]
&\left[\begin{gathered}\text{Länge d. Sonne}\\+20''\text{ Aberration}\end{gathered}\right]
&\left[\begin{gathered}\text{Log. Abstand der}\\\text{Sonne von d. Erde}\end{gathered}\right]\\[3pt]
\text{Januar}&1{,}363\,4005&53^0\,22'\,59''9&3^0\;6'\,40''8&281^0\;1'\,30''90&9{,}992\,6156\\
&21{,}308\,3647&53\;34\;21''9&1\;46\;7''0&301\;20\;37''55&9{,}993\,1434\\
&42{,}258\,3125&56\;26\;37''9&0\;35\;56''5&322\;35\;5''76&9{,}994\,5823.
\end{array}
\]}
\noindent\hspace*{\parindent}\textbf{Erste Hypothese.}\quad Ort des $\AstNode=81^0\,2'\,35''$; $i=10^0\,36'\,30''$\textsuperscript{[*)]}.\begingroup\GaussNewcommand{\thefootnote}{[*)}\footnotetext{Diese Werte entsprechen den II. Elementen; vgl. Werke VI, S. 200.]}\endgroup
\par\Needspace{8\baselineskip}\medskip
\noindent\hspace*{\parindent}\textbf{Berechnung der ersten Beobachtung.}
\par\medskip\noindent [Formeln:
\[
\frac R\Delta=\frac{\sin(\alpha-\AstNode)-\frac\theta g}{\sin(V-\AstNode)},
\]
\[
\frac r\Delta=\surd\left(1+\theta\theta+\frac{RR}{\Delta\Delta}-2\frac R\Delta\cos(V-\alpha)\right),
\]
\[
\operatorname{tang}(v-\AstNode)=\frac{\frac\theta{\sin i}\operatorname{tang}(V-\AstNode)}
{\frac\theta g-\frac{\sin(\alpha-V)}{\cos(V-\AstNode)}},
\]
\begin{center}\textbf{Zur Probe:}\end{center}
\[
\sin(v-\AstNode)=\frac\Delta r\mathbin{.}\frac\theta{\sin i}],
\]
\par
\HistoricalHead{242}{L}{THEORETISCHE ASTRONOMIE. NACHLASS.}
\par\Needspace{6\baselineskip}\SourceLeaf{247}
\[
\begin{array}{rl}
V-\alpha=&227^0\,38'\,31''00\\
V-\AstNode=&199\;58\;55''90\\
\alpha-\AstNode=&-27\;39\;35''10,
\end{array}
\]
\[
\begin{array}{rl}
\log\theta=&8{,}735\,2511\,[n]\\
\log g=&9{,}272\,5272\\\cline{2-2}
{}\left[\log\dfrac\theta g=\right]&9{,}462\,7239\,[n]
\end{array}
\]
\[
\begin{array}{rl}
\sin(\alpha-\AstNode)=[-]&0{,}464\,21995\\
{}\left[\dfrac\theta g=-\right]&0{,}290\,21772\\\cline{2-2}
{}[\text{Differenz}=-]&0{,}174\,00223
\end{array}
\]
\[
\begin{array}{rl}
{}\left[\log\left(\sin(\alpha-\AstNode)-\dfrac\theta g\right)=\right]&9{,}240\,5548\,[n]\\[3pt]
{}[\log\sin(V-\AstNode)=]&9{,}533\,6807\,[n]\\\cline{2-2}
{}\left[\log\dfrac R\Delta=\right]&9{,}706\,8741\\[3pt]
{}[\log R=]&9{,}992\,6156\\\cline{2-2}
{}[\log\Delta=]&0{,}285\,7415
\end{array}
\]
\noindent\rule{\linewidth}{.3pt}
\[
\begin{array}{rl}
{}\left[\log2\dfrac R\Delta=\right]&0{,}007\,9041\\[3pt]
{}[\log\cos(\alpha-V)=]&9{,}828\,5063\,[n]\\\cline{2-2}
{}[\text{Summe}=]&9{,}836\,4104\,[n]
\end{array}
\]
\[
\begin{array}{rl}
{}[1+\theta\theta=]&1{,}002\,95462\\[8pt]
{}\left[\dfrac{RR}{\Delta\Delta}=\right]&0{,}259\,26756\\[8pt]
{}\left[-2\dfrac R\Delta\cos(\alpha-V)=\right]&0{,}686\,13635\\[8pt]\cline{2-2}
{}\left[\dfrac{rr}{\Delta\Delta}=\right]&1{,}948\,35853\\[8pt]
{}\left[\log\dfrac{rr}{\Delta\Delta}=\right]&0{,}289\,6688\\[8pt]
{}\left[\log\dfrac r\Delta=\right]&0{,}144\,8344\\[8pt]
{}[\log\Delta=]&0{,}285\,7415\\[8pt]\cline{2-2}
\log r=&0{,}430\,5759
\end{array}
\]
\noindent\rule{\linewidth}{.3pt}
\[
\begin{array}{rl}
\sin(\alpha-V)\;\text{. . . .}&9{,}868\,6143\\
\cos(V-\AstNode)\;\text{. . . .}&9{,}973\,0349\,[n]\\\cline{2-2}
{}\left[-\dfrac{\sin(\alpha-V)}{\cos(V-\AstNode)}\;\text{. . . .}\right]&9{,}895\,5794\\[3pt]
{}[\text{Numerus}=]&0{,}786\,28393\\[3pt]
{}\left[\dfrac\theta g=-\right]&0{,}290\,21772\\\cline{2-2}
{}\left[\dfrac\theta g-\dfrac{\sin(\alpha-V)}{\cos(V-\AstNode)}=\right]&0{,}496\,06621
\end{array}
\]
\[
\begin{array}{rl}
\operatorname{tang}(V-\AstNode)\;\text{. . . .}&9{,}560\,6458\\[3pt]
{}\left[\mathrm{C.}\log\left(\dfrac\theta g-\dfrac{\sin(\alpha-V)}{\cos(V-\AstNode)}\right)=\right]&0{,}304\,4603\\[3pt]
{}\left[\dfrac\theta{\sin i}\;\text{. . . .}\right]&9{,}470\,2108\,[n]\\\cline{2-2}
{}[\operatorname{tg}(v-\AstNode)\;\text{. . . .}]&9{,}335\,3169\,[n]\\[3pt]
{}[\cos(v-\AstNode)\;\text{. . . .}]&9{,}990\,0595\\\cline{2-2}
{}[\sin(v-\AstNode)\;\text{. . . .}]&9{,}325\,3764\,[n]\\[5pt]
{}[v-\AstNode=-]&12^0\,12'\,43''76\\
{}[\AstNode=]&81\;2\;35''00\\\cline{2-2}
v=&68\;49\;51''24.
\end{array}
\]
\par
\HistoricalHead{243}{R}{ZUR BAHNBESTIMMUNG DER CERES.}
\par\Needspace{4\baselineskip}\SourceLeaf{248}
\noindent\hspace*{\parindent}\textbf{[Zur Probe:]}
\[
\begin{array}{rl}
{}\left[\dfrac\theta{\sin i}\;\text{. . . .}\right]&9{,}470\,2108\,[n]\\[3pt]
{}\left[\dfrac r\Delta\;\text{. . . .}\right]&0{,}144\,8344\\\cline{2-2}
{}[\sin(v-\AstNode)\;\text{. . . .}]&9{,}325\,3764\,[n].
\end{array}
\]
\noindent\hspace*{\parindent}\textbf{Zweite Beobachtung.}
\[
\begin{array}{rl}
V-\alpha=&247^0\,46'\,15''65\\
V-\AstNode=&220\;18\;2''55\\
\alpha-\AstNode=&-27\;28\;13''10
\end{array}
\quad\text{[Die Rechnung ergab:]}\quad
\begin{array}{rl}
{}[\log\Delta=]&0{,}331\,9954\\
{}[v=]&73^0\,19'\,11''47\\
\log r=&0{,}428\,2441.
\end{array}
\]
\noindent{\small [S. 2]}\par
\noindent\hspace*{\parindent}\textbf{Dritte Beobachtung.}
\[
\begin{array}{rl}
V-\alpha=&266^0\;8'\,27''86\\
V-\AstNode=&241\;32\;30''76\\
\AstNode-\alpha=&24\;35\;57''10
\end{array}
\quad\text{[Die Rechnung ergab:]}\quad
\begin{array}{rl}
{}[\log\Delta=]&0{,}381\,8140\\
{}[v=]&78^0\,5'\,59''16\\
\log r=&0{,}425\,5949.
\end{array}
\]
\nopagebreak[4]\begin{center}\rule{.20\linewidth}{.3pt}\end{center}
\par
\endgroup

%% ---- begin parts/ceres_III_outer_248b_251a.tex (inlined; the line after its last line continues the line that input it)
\par
\begingroup
\HistoricalHead{243}{R}{ZUR BAHNBESTIMMUNG DER CERES.}
\HistoricalFoot{}{31\textsuperscript{*}}
\noindent{\small [S. 2 u. 10]}
\begin{center}\textls[100]{Berechnung der Bahn aus den beiden äussern Beobachtungen.}\end{center}\nopagebreak[4]
{\footnotesize\setlength{\arraycolsep}{2pt}
\[
\begin{array}{l|l|l|l|l}
\hline
\left[\begin{gathered}\text{Mittlere}\\\text{Sonnenzeit}\end{gathered}\right]&[v]&[\log r]&[2\log r]&[rr]\\\hline
\text{[Januar] }1{,}363\,4005&68^0\,49'\,51''24&0{,}430\,5759&0{,}861\,1518&7{,}263\,598\,333\\
42{,}258\,3125&78\;5\;59''16\textsuperscript{[*)]}&0{,}425\,5949&0{,}851\,1898&7{,}098\,880\,645\\\hline
{}[t''-t=]40{,}894\,9120&[v''-v=]9^0\,16'\,7''92&\multicolumn{3}{l}{[\frac12(rr+r''r''=]7{,}181\,239\,489}
\end{array}
\]}
\begingroup\GaussNewcommand{\thefootnote}{[*)}\footnotetext{In der Handschrift steht infolge eines Schreibfehlers: $78^0\,5'\,19''16$; \textsc{Gauss} hat zunächst die Rechnung mit diesem irrtümlichen Wert durchgeführt; die richtige Rechnung steht auf S. 10 ff. der Scheda. Nach der letztern wurden alle Zahlen verbessert.]}\endgroup
\[
\begin{array}{rl}
{}[=]&33\,367''92\\[3pt]
{}[\frac12(v''-v)=]&4^0\,38'\,3''96\\[3pt]
{}[\frac14(v''-v)=]&2\;19\;1''98.
\end{array}
\]
\noindent [Formeln:
\[
\surd p=\tfrac12(rr+r''r'')\frac{v''-v}{U''-U},
\]
\[
p\text{ genauer}=\left(\tfrac12(rr+r''r'')\frac{v''-v}{U''-U}\right)^2
\mathbin{.}\mathord{{}^{3}\!\surd}\left(\frac{2\mathfrak R\mathfrak R}{rr+r''r''}\right)^4,
\]
\[
\frac1{\mathfrak R}=\frac12\left(\frac1r+\frac1{r''}\right)
+\left(\frac12\left(\frac1r+\frac1{r''}\right)-\frac1p\right)
\frac{2\sin\frac14(v''-v)^2}{\cos\frac12(v''-v)},
\]
\par
\HistoricalHead{244}{L}{THEORETISCHE ASTRONOMIE. NACHLASS.}
\par\Needspace{5\baselineskip}\SourceLeaf{249}
\[
\frac ep\sin\left(\tfrac12(v''+v)-\omega\right)
=\frac{\frac12\left(\frac1{r''}-\frac1r\right)}{\sin\frac12(v''-v)},
\]
\[
\frac ep\cos\left(\tfrac12(v''+v)-\omega\right)
=\frac{\frac1p-\frac12\left(\frac1{r''}-\frac1r\right)}{\cos\frac12(v''-v)},
\]
\[
b=\frac p{\cos\varphi},\qquad a=\frac p{\cos\varphi^2},
\]
\[
\text{mot. diurn. med.}=\frac{\text{mot. diurn. }\odot\text{ med.}}{a^{\frac32}},
\]
\[
M=v-\omega,\qquad M''=v''-\omega,
\]
\[
\begin{aligned}
\tfrac12(E-M)&=\operatorname{arc}\sin\left\{\sin M\sin\tfrac12\varphi\mathbin{.}\surd\frac rp\right\}\\[4pt]
\tfrac12(E''-M'')&=\operatorname{arc}\sin\left\{\sin M''\sin\tfrac12\varphi\mathbin{.}\surd\frac{r''}p\right\}
\end{aligned}
\]
\begin{center}zur Probe\end{center}
\[
\begin{aligned}
\operatorname{tg}\tfrac12E&=\operatorname{tg}\tfrac12M\;\operatorname{tg}(\tfrac12\varphi+45^0),\\
\operatorname{tg}\tfrac12E''&=\operatorname{tg}\tfrac12M''\;\operatorname{tg}(\tfrac12\varphi+45^0),
\end{aligned}
\]
\[
N-E=\sin\varphi\sin M\mathbin{.}\frac rb,\qquad
N''-E''=\sin\varphi\sin M''\mathbin{.}\frac{r''}b,
\]
\[
t''-t=\frac{N''-N}{\text{mot. diurn. med.}}.]
\]
\[
\begin{array}{rl}
{}[t''-t\;\text{. . .}]&1{,}611\,6693\\[3pt]
{}[\text{mot. med. }\odot\text{ diurn.}]&3{,}550\,0071\\\cline{2-2}
{}[U''-U\;\text{. . .}]&5{,}161\,6764\\[3pt]
{}[v''-v\;\text{. . .}]&4{,}523\,3292\\\cline{2-2}
{}\left[\dfrac{U''-U}{v''-v}\;\text{. . .}\right]&0{,}638\,3472
\end{array}
\]
\[
\begin{array}{rl}
{}[\frac12(rr+r''r'')\;\text{. . .}]&0{,}856\,1994\\[3pt]
{}\left[\dfrac{U''-U}{v''-v}\;\text{. . .}\right]&0{,}638\,3472\\\cline{2-2}
{}[(\surd p)\;\text{. . .}]&0{,}217\,8522\\[3pt]
{}[(p)\;\text{. . .}]&0{,}435\,7044\\[3pt]
{}\left[\mathord{{}^{3}\!\surd}\left(\dfrac{2\mathfrak R\mathfrak R}{rr+r''r''}\right)^4\;\text{. . .}\right]&-1223\textsuperscript{[*)]}\\\cline{2-2}
\text{Parameter }[p\;\text{. . .}]&0{,}435\,5821
\end{array}
\]
\begingroup\GaussNewcommand{\thefootnote}{[*)}\footnotetext{Dieser Wert folgt aus der untenstehenden letzten Annäherung zur Bestimmung von $p$; auch in der Handschrift ist nur diese, nicht auch die vorhergehenden Annäherungen, aufgezeichnet; der zuerst gefundene Näherungswert von $p$ ist mit $(p)$ bezeichnet.]}\endgroup
\noindent\rule{\linewidth}{.3pt}
\[
\begin{array}{rlll}
{}\left[\dfrac1r\;\text{. . .}\right]&9{,}569\,4241&[=]&0{,}371\,042\,906\\[8pt]
{}\left[\dfrac1{r''}\;\text{. . .}\right]&9{,}574\,4051&[=]&0{,}375\,322\,931\\[8pt]\cline{4-4}
\multicolumn{3}{r}{\left[\dfrac12\left(\dfrac1r+\dfrac1{r''}\right)=\right]}&0{,}373\,182\,9185\\[8pt]
\multicolumn{3}{r}{\left[\dfrac1p=\right]}&0{,}366\,790\,339
\end{array}
\]
\[
\begin{array}{rl}
{}[2\sin\frac14(v''-v)^2\;\text{. . .}]&7{,}514\,4812\\[3pt]
{}[\cos\frac12(v''-v)\;\text{. . .}]&9{,}998\,5777\\\cline{2-2}
{}[\text{Diff.}]&7{,}515\,9035
\end{array}
\]
\[
\begin{array}{rl}
{}\left[\dfrac12\left(\dfrac1r+\dfrac1{r''}\right)-\dfrac1p\;\text{. . .}\right]&7{,}805\,6761\\[8pt]
{}\left[\dfrac{2\sin\frac14(v''-v)^2}{\cos\frac12(v''-v)}\;\text{. . .}\right]&7{,}515\,9035\\[8pt]\cline{2-2}
{}[\text{Summe }\ast]&5{,}321\,58
\end{array}
\]
\[
\begin{array}{rl}
{}\left[\dfrac12\left(\dfrac1r+\dfrac1{r''}\right)=\right]&0{,}373\,182\,918\\[8pt]
{}[\ast=]&20\,969\\[8pt]\cline{2-2}
{}\left[\dfrac1{\mathfrak R}=\right]&0{,}373\,203\,887\\[8pt]
{}\left[\dfrac1{\mathfrak R}\;\text{. . .}\right]&9{,}571\,94614
\end{array}
\]
\[
\begin{array}{rl}
{}[\mathfrak R\;\text{. . .}]&0{,}428\,05386\\[8pt]
{}[\mathfrak R\mathfrak R\;\text{. . .}]&0{,}856\,1077\\[8pt]
{}[\frac12(rr+r''r'')\;\text{. . .}&0{,}856\,1]994\\[8pt]
{}\left[\dfrac12\dfrac{rr+r''r''}{\mathfrak R\mathfrak R}\;\text{. . .}\right.&0{,}000\,0\big]917\\[8pt]
{}\left[\mathord{{}^{3}\!\surd}\left(\dfrac12\dfrac{rr+r''r''}{\mathfrak R\mathfrak R}\right)\;\text{. . .}\right.&0{,}000\,0\big]306\\[8pt]\cline{2-2}
{}\left[\mathord{{}^{3}\!\surd}\left(\dfrac12\dfrac{rr+r''r''}{\mathfrak R\mathfrak R}\right)^4\;\text{. . .}\right.&0{,}000\,1223\big]
\end{array}
\]
\par
\HistoricalHead{245}{R}{ZUR BAHNBESTIMMUNG DER CERES.}
\par\Needspace{6\baselineskip}\SourceLeaf{250}
\[
\begin{array}{rl}
{}\left[\dfrac12\left(\dfrac1{r''}-\dfrac1r\right)=\right]&0{,}002\,140\,0125\\[3pt]
{}[\text{. . .}]&7{,}330\,4163\\[3pt]
{}[\sin\frac12(v''-v)\;\text{. . .}]&8{,}907\,4003\\\cline{2-2}
{}[\frac ep\sin(\frac12(v''+v)-\omega)\;\text{. . .}]&8{,}423\,0160
\end{array}
\]
\[
\begin{array}{rl}
{}[\frac12(\frac1{r''}+\frac1r)-\frac1p=&0{,}00]6\,392\,5795\\[8pt]
{}[\text{. . .}]&7{,}805\,6761\\[8pt]
{}[\cos\frac12(v''-v)\;\text{. . .}]&9{,}998\,5777\\[8pt]\cline{2-2}
\frac ep\cos(\frac12(v''+v)-\omega)\;\text{. . .}&7{,}807\,0984\,[n]\\[8pt]
\frac ep\sin(\frac12(v''+v)-\omega)\;\text{. . .}&8{,}423\,0160\\[8pt]\cline{2-2}
{}[\operatorname{cotang}(\frac12(v''+v)-\omega)\;\text{. . .}]&9{,}384\,0824\,[n]
\end{array}
\]
\[
\begin{array}{rl}
{}[\frac12(v''+v)-\omega)=]&103^0\,36'\,43''53\\[3pt]
{}[\frac12(v''+v)=]&73\;27\;55''20\\\cline{2-2}
{}[\omega=]&329\;51\;11''67\\[5pt]
{}[\frac12(v''+v)-\omega=]&103^0\,36'\,43''53\\[3pt]
{}[\frac12(v''-v)=]&4\;38\;3''96\\\cline{2-2}
{}[M=v-\omega]&98\;58\;39''57\\[3pt]
{}[M''=v''-\omega]&108\;14\;47''49
\end{array}
\]
\[
\begin{array}{rl}
{}[\sin(\frac12(v''+v)-\omega)\;\text{. . .}]&9{,}987\,6267\\\cline{2-2}
{}[\frac ep\;\text{. . .}]&8{,}435\,3893\\[3pt]
{}[p\;\text{. . .}&0{,}]435\,5821\\\cline{2-2}
{}[e=\sin\varphi\;\text{. . .}]&8{,}870\,9714\\[3pt]
{}[\frac12\sin\varphi\;\text{. . .}]&8{,}569\,9414\\[3pt]
{}[\cos\frac12\varphi\;\text{. . .}]&9{,}999\,6997\\\cline{2-2}
\log\sin\frac12\varphi=&8{,}570\,2417\textsuperscript{[*)]}
\end{array}
\]
\begingroup\GaussNewcommand{\thefootnote}{[*)}\footnotetext{Anscheinend nach der Formel $\sin\dfrac12\varphi=\dfrac12\dfrac{\sin\varphi}{\cos\frac12\varphi}$ gerechnet.]}\endgroup
\[
\varphi=4^0\,15'\,39''00\qquad\qquad\tfrac12\varphi=2\;7\;49''50
\]
\[
\begin{array}{rl}
p\;\text{. . .}&0{,}435\,5821\\
b\;\text{. . .}&0{,}436\,7841\\
a\;\text{. . .}&0{,}437\,9861\\
{}[\surd a\;\text{. . .}]&0{,}218\,9930\\
{}[a^{3/2}\;\text{. . .}]&0{,}656\,9791\\
{}[\text{mot. diurn. }\odot\text{ med. }&3{,}]550\,0071\\\cline{2-2}
{}[\text{mot. diurn. med.}]&2{,}893\,0279
\end{array}
\]
\noindent\rule{\linewidth}{.3pt}
\par\noindent{\small [S. 3 u. 10]}
\[
\begin{array}{rl}
{}[\sin M\;\text{. . .}]&9{,}994\,6467\\
{}[\sin\frac12\varphi\;\text{. . .}]&8{,}570\,2417\\\cline{2-2}
{}[\text{Summe}]&8{,}564\,8884\\[3pt]
{}[\surd\frac rp\;\text{. . .}]&-25\,031\\\cline{2-2}
{}[\sin\frac12(E-M)=]&8{,}562\,3853\\[3pt]
{}[\frac12(E-M)=&2^0\,5'\,31''94
\end{array}
\]
\[
\begin{array}{rl}
{}[\sin M''\;\text{. . .}]&9{,}977\,5947\\
{}[\sin\frac12\varphi\;\text{. . .}]&8{,}570\,2417\\\cline{2-2}
{}[\text{Summe}]&8{,}547\,8364\\[3pt]
{}[\surd\frac{r''}p\;\text{. . .}]&-49\,936\\\cline{2-2}
{}[\sin\frac12(E''-M'')]\;\text{. . .}&8{,}542\,8428\\[3pt]
{}[\frac12(E''-M'')=]&2^0\,0'\,0''39
\end{array}
\]
\begin{center}[Zur Probe von $E$ und $E''$]\end{center}\nopagebreak[4]
\[
\begin{array}{rl}
{}[\frac12M=]&49^0\,29'\,19''785\\[3pt]
{}[\operatorname{tang}(\frac12\varphi+45^0)\;\text{. . .}]&0{,}032\,3264\\[3pt]
{}[\operatorname{tang}\frac12M\;\text{. . .}]&0{,}068\,3297\\\cline{2-2}
{}[\operatorname{tang}\frac12E\;\text{. . .}]&0{,}100\,6561\\[5pt]
{}[\frac12M''=]&54^0\,7'\,23''745\\[3pt]
{}[\operatorname{tang}(\frac12\varphi+45^0)\;\text{. . .}]&0{,}032\,3264\\[3pt]
{}[\operatorname{tang}\frac12M''\;\text{. . .}]&0{,}140\,7051\\\cline{2-2}
{}[\operatorname{tang}\frac12E''\;\text{. . .}]&0{,}173\,0315
\end{array}
\]
\par
\HistoricalHead{246}{L}{THEORETISCHE ASTRONOMIE. NACHLASS.}
\par\Needspace{11\baselineskip}\SourceLeaf{251}
\[
\begin{array}{rl}
{}[\sin M\;\text{. . .}]&9{,}994\,6467\\
{}[r\;\text{. . .}]&0{,}430\,5759\\\cline{2-2}
{}[r\sin M\;\text{. . .}]&0{,}425\,2226\\
{}[b\;\text{. . .}]&0{,}436\,7841\\\cline{2-2}
{}[\text{Diff.}]&9{,}988\,4385\\
{}[\sin\varphi\text{ (in Sek.) . . .}]&4{,}185\,3965\\\cline{2-2}
{}[N-E\;\text{. . .}]&4{,}173\,8350\\
=&14\,922''27
\end{array}
\]
\[
\begin{array}{rl}
{}[\sin M'']&9{,}977\,5947\\
{}[r'']&0{,}425\,5949\\\cline{2-2}
{}[r''\sin M''\;\text{. . .}]&0{,}403\,1896\\
{}[b\;\text{. . .}]&0{,}436\,7841\\\cline{2-2}
{}[\text{Diff. . . .}]&9{,}966\,4055\\
\text{. . .}&4{,}185\,3965\\\cline{2-2}
{}[N''-E''\;\text{. . .}]&4{,}151\,8020\\
=&14\,184''11
\end{array}
\]
\[
\begin{array}{rl}
{}[E=]&103^0\;9'\,43''45\\
{}[N-E=]&4\;8\;42''27\\\cline{2-2}
{}[N=]&107\;18\;25''72\\[5pt]
{}[E''=]&112^0\,14'\,48''27\\
{}[N''-E''=]&3\;56\;24''11\\\cline{2-2}
{}[N''=]&116\;11\;12''38\\
{}[N=]&107\;18\;25''72\\\cline{2-2}
{}[N''-N=]&8\;52\;46''66\\
=&31\,966''66
\end{array}
\]
\[
\begin{array}{rl}
{}[N''-N\;\text{. . .}]&4{,}504\,6973\\
{}[\text{mot. diurn. med. . . .}]&2{,}893\,0280\\\cline{2-2}
{}[T=t''-t\;\text{. . .}]&1{,}611\,6693.
\end{array}
\]
\noindent\hspace*{\parindent}[Die berechnete Zwischenzeit $T$ stimmt mit der beobachteten überein; die Rechnung braucht also nicht mit einem verbesserten Werte von $p$ wiederholt zu werden und die gefundenen Elemente genügen den beiden äussern Beobachtungen genau.]
\nopagebreak[4]\begin{center}\rule{.20\linewidth}{.3pt}\end{center}
\par
\endgroup

%% ---- begin parts/ceres_III_middle_251b_252a.tex (inlined; the line after its last line continues the line that input it)
\par
\begingroup
\HistoricalHead{246}{L}{THEORETISCHE ASTRONOMIE. NACHLASS.}
\begin{center}\textls[100]{Berechnung der mittlern Beobachtung.}\end{center}\nopagebreak[4]
\noindent{\small [S. 3 u. 11]}
\[
\begin{array}{rl}
{}[\frac12(t''+t)=\text{Januar}]&21{,}810\,8565\\[3pt]
{}[t'=]&21{,}308\,3647\\\cline{2-2}
{}[\frac12(t''+t)-t'=]&0{,}502\,4918\\[3pt]
{}[\text{. . .}]&9{,}701\,1290\\[3pt]
{}[\text{mot. diurn. med. . . .}]&2{,}893\,0280\\\cline{2-2}
{}[\frac12(N''+N)-N'\;\text{. . .}]&2{,}594\,1570\\[3pt]
=&392''79.
\end{array}
\]
\[
\begin{array}{rl}
{}[\frac12(N''+N)=]&111^0\,44'\,49''05\\
-&6\;32''79\\\cline{2-2}
{}[N'=]&111\;38\;16''26
\end{array}
\]
\noindent\hspace*{\parindent}[Nach den Formeln:
\[
\begin{aligned}
E'&=N'-e\sin E',\\
r'&=a(1+e\cos E'),\\
\sin\tfrac12(E'-M')&=\sin E'\sin\tfrac12\varphi\surd\frac a{r'},\\
v'&=M'+\omega
\end{aligned}
\]
\par
\HistoricalHead{247}{R}{ZUR BAHNBESTIMMUNG DER CERES.}
\par\Needspace{4\baselineskip}\SourceLeaf{252}
\noindent ergibt sich sodann:]
\[
\begin{array}{rl}
\log r'=&0{,}428\,1295\\
\text{Fehler}=-&1146
\end{array}
\qquad
\begin{array}{rl}
v'=&73^0\,19'\,29''52\\
\text{Fehler}=+&18''05.
\end{array}
\]
\noindent\rule{\linewidth}{.3pt}
\par
\endgroup

%% ---- begin parts/ceres_III_second_252b_253a.tex (inlined; the line after its last line continues the line that input it)
\par
\begingroup
\HistoricalHead{247}{R}{ZUR BAHNBESTIMMUNG DER CERES.}
\noindent{\small [S. 4]}\par
\noindent\hspace*{\parindent}\textbf{Zweite Hypothese}\quad $\AstNode=80^0\,55'\,18''$\qquad $i=10^0\,39'\,26''$.
\begin{center}\textbf{Erste Beobachtung.}\end{center}
\[
\begin{array}{rl}
V-\alpha=&227^0\,38'\,31''0\\
V-\AstNode=&200\;6\;12''9\\
\alpha-\AstNode=&-27\;32\;18''1
\end{array}
\]
\noindent [Die Rechnung ergab:]
\[
\begin{array}{rl}
{}[\log\Delta=]&0{,}289\,5514\\
v=&68^0\,43'\,56''42\\
{}[\log r=]&0{,}433\,2122.
\end{array}
\]
\begin{center}\textbf{Zweite Beobachtung.}\end{center}
\[
\begin{array}{rl}
V-\alpha=&247^0\,46'\,15''65\\
V-\AstNode=&220\;25\;19''55\\
\alpha-\AstNode=&-27\;20\;56''10
\end{array}
\]
\noindent [Die Rechnung ergab:]
\[
\begin{array}{rl}
{}[\log\Delta=]&0{,}334\,7027\\
v=&73^0\,13'\,18''71\\
{}[\log]r=&0{,}430\,2870.
\end{array}
\]
\begin{center}\textbf{Dritte Beobachtung.}\end{center}
\[
\begin{array}{rl}
V-\alpha=&266^0\;8'\,27''86\\
V-\AstNode=&241\;39\;47''76\\
\alpha-\AstNode=&-24\;28\;40''10
\end{array}
\]
\noindent [Die Rechnung ergab:]
\[
\begin{array}{rl}
{}[\log\Delta=]&0{,}384\,3225\\
{}[v=]&77^0\,59'\,20''55\\
{}[\log r=]&0{,}427\,7033.
\end{array}
\]
\par\Needspace{14\baselineskip}\begin{center}\textls[100]{Berechnung der Bahn aus den äussern Beobachtungen.}\end{center}\nopagebreak[4]
\noindent{\small [S. 5]}
\[
\begin{array}{rl}
{}[\frac12(rr+r''r'')\;\text{. . .}]&0{,}860\,9506\\
{}[\frac{U''-U}{v''-v}\;\text{. . .}]&0{,}638\,9176\\\cline{2-2}
{}[(\surd p)\;\text{. . .}]&0{,}222\,0330\\
{}[(p)\;\text{. . .}]&0{,}444\,0660\\
{}[\mathord{{}^{3}\!\surd}\left(\frac{2\mathfrak R\mathfrak R}{rr+r''r''}\right)^4\;\text{. . .}]&-1855\\\cline{2-2}
{}[p\;\text{. . .}]&0{,}443\,8805\\
{}[\mathfrak R\;\text{. . .}]&0{,}429\,3744
\end{array}
\]
\[
\begin{array}{rl}
{}[\frac ep\cos(\frac12(v''+v)-\omega)\;\text{. . .}]&8{,}054\,6093\\
{}[\frac ep\sin(\frac12(v''+v)-\omega)\;\text{. . .}]&8{,}464\,9725\\\cline{2-2}
{}[\operatorname{cotang}(\frac12(v''+v)-\omega)\;\text{. . .}]&9{,}589\,6368[n]\\
{}[\frac12(v''+v)-\omega=]&111^0\,14'\,31''545\\
{}[\omega=]&322\;7\;6''94\\
{}[\frac ep\;\text{. . .}]&8{,}495\,5296\\
{}[e=\sin\varphi\;\text{. . .}]&8{,}939\,4101\\
b\;\text{. . .}&0{,}445\,5295\\
a\;\text{. . .}&0{,}447\,1785\\\cline{2-2}
{}[\text{mot. diurn. med. . . .}&2{,}]879\,2394
\end{array}
\]
\[
\begin{array}{rl}
{}[M=]&106^0\,36'\,49''48\\
{}[M''=]&115\;52\;13''61\\
{}[E=]&111\;20\;12''13\\
{}[E''=]&120\;16\;37''27\\
{}[N=]&115\;58\;42''98\\
{}[N''=]&124\;34\;50''67\\\cline{2-2}
{}[N''-N=]&8^0\,36'\,7''69\\
{}[\text{. . .}&4{,}]490\,9088\\
{}[\text{mot. diurn. med. . . .}&2{,}]879\,2394\\\cline{2-2}
{}[T=t''-t\;\text{. . .}&1{,}]611\,6694.
\end{array}
\]
\noindent\hspace*{\parindent}[Die Zwischenzeit $T$ stimmt auch hier mit der beobachteten überein.]
\par
\HistoricalHead{248}{L}{THEORETISCHE ASTRONOMIE. NACHLASS.}
\par\Needspace{10\baselineskip}\SourceLeaf{253}
\begin{center}\textls[100]{Berechnung der mittlern Beobachtung.}\end{center}\nopagebreak[4]
\noindent{\small [S. 6]}\par
\noindent\hspace*{\parindent}[Die Rechnung ergab]
\[
\begin{array}{rl}
\log r'=&0{,}430\,4911\\
\text{Fehler}=+&2041
\end{array}
\qquad
\begin{array}{rl}
{}[v=]&73^0\,13'\,3''335\\
\text{Fehler}=-&15''375.
\end{array}
\]
\noindent\rule{\linewidth}{.3pt}
\par
\endgroup

%% ---- begin parts/ceres_III_third_fourth_253b_254a.tex (inlined; the line after its last line continues the line that input it)
\par
\begingroup
\HistoricalHead{248}{L}{THEORETISCHE ASTRONOMIE. NACHLASS.}
\noindent\hspace*{\parindent}\textbf{Dritte Hypothese}\quad $\AstNode=80^0\,55'\,18''$\qquad $i=10^0\,36'\,30''$.
\par\medskip\noindent\hspace*{\parindent}[Die Rechnung ergab:]
{\small\setlength{\arraycolsep}{4pt}
\[
\begin{array}{rccc}
&\text{Erste Beobachtung}&\text{[Zweite Beobachtung]}&\text{[Dritte Beobachtung]}\\
{}[\log\Delta]&0{,}292\,9753&0{,}335\,8423&0{,}384\,6397\\
{}[v]&68^0\,38'\,45''31&73^0\,10'\,53''70&77^0\,58'\,31''18\\
{}[\log r]&0{,}435\,5885&0{,}431\,1483&0{,}427\,9709.
\end{array}
\]}
\noindent{\small [S. 7]}\par
\noindent\hspace*{\parindent}[Die] \textls[100]{Berechnung der Bahn aus den äussern Beobachtungen} [und die Berechnung der mittleren Beobachtung ergab
\[
\text{Fehler in }\log r'=+6639\qquad\text{Fehler in }v'=-99''45.]
\]
\begin{center}\textls[100]{Fehler der drei Hypothesen.}\end{center}\nopagebreak[4]
\noindent{\small [S. 8. u. 11]}
\[
\begin{array}{ccc|rr}
\multicolumn{3}{c}{}&[\Delta r]&[\Delta v]\\
\mathrm{III}&\AstNode&i&+6639&-99''45\\
\mathrm{I}&\AstNode+437''&i&-1146&-18''05\\
\mathrm{II}&\AstNode&i+176''&+2041&-15''375.
\end{array}
\]
\noindent\hspace*{\parindent}[Aus den Fehlern der Hypothesen III und I schliesst man:
\[
\frac{\partial\Delta r}{\partial\AstNode}=-\frac{7785}{437}\qquad\text{und}\qquad
\frac{\partial\Delta v}{\partial\AstNode}=\frac{11750}{437}
\]
\noindent und aus denen der Hypothesen III und II:
\[
\frac{\partial\Delta r}{\partial i}=-\frac{4598}{176}\qquad\text{und}\qquad
\frac{\partial\Delta v}{\partial i}=\frac{8407{,}5}{176}.
\]
\noindent\hspace*{\parindent}Bestimmt man sodann die an die Hypothese III anzubringenden Correctionen $\Delta i$ und $\Delta\AstNode$ aus der Gleichung
\[
\begin{aligned}
\Delta r&=-\frac{\partial\Delta r}{\partial\AstNode}\Delta\AstNode-\frac{\partial\Delta r}{\partial i}\Delta i,\\
\Delta v&=-\frac{\partial\Delta v}{\partial\AstNode}\Delta\AstNode-\frac{\partial\Delta v}{\partial i}\Delta i,
\end{aligned}
\]
\par
\HistoricalHead{249}{R}{BEMERKUNGEN.}
\par\Needspace{4\baselineskip}\SourceLeaf{254}
\noindent so wird diese Gleichung\textsuperscript{*)}]
\begingroup\GaussNewcommand{\thefootnote}{[*)}\footnotetext{Vgl. \textit{Theoria motus}, art. 120—122.]}\endgroup
\[
\begin{aligned}
6639&=7785x+4598y,\\
9945&=11750x+8407{,}5y,
\end{aligned}
\]
\noindent [wo $x=\dfrac{\Delta\AstNode}{437''}$ und $y=\dfrac{\Delta i}{176''}$ gesetzt ist.

Die Auflösung ergibt]
\[
\log x=9{,}946\,0893\qquad[\log y=8{,}7125n],
\]
\noindent [also
\[
\Delta\AstNode=]385''99\qquad[\Delta i=-9''08].
\]
\noindent [Es ergibt sich]
\[
\begin{array}{rr}
&80^0\,55'\,18''\\
&6\;26\\\cline{2-2}
{}[\AstNode=]&81\;1\;44
\end{array}
\qquad
\begin{array}{rr}
&10^0\,36'\,30''\\
&-9''08\\\cline{2-2}
{}[i=]&10\;36\;20''92.
\end{array}
\]
\noindent{\small [S. 12 u. 13]}\par
\noindent\hspace*{\parindent}[Mit diesen Werten als] \textbf{Vierte Hypothese} [wurde die] \textls[100]{Berechnung der Bahn} [von neuem ausgeführt und die III. Elemente gefunden\textsuperscript{**)}.]
\begingroup\GaussNewcommand{\thefootnote}{[**)}\footnotetext{Vgl. Werke VI, S. 201.]}\endgroup
\par
\endgroup

%% ---- begin parts/ceres_bemerkungen_254b_257.tex (inlined; the line after its last line continues the line that input it)
\par
\begingroup
\HistoricalHead{249}{R}{BEMERKUNGEN.}
\HistoricalFoot{XI1.}{32}
\makeatletter\tagsleft@true\let\veqno\leqno\makeatother
\par\Needspace{7\baselineskip}\begin{center}\textbf{BEMERKUNGEN.}\end{center}\nopagebreak[4]
\noindent\hspace*{\parindent}Die ältesten im Nachlaß erhaltenen \textsc{Gauss}schen Rechnungen und Notizen zur Bahnbestimmung, insbesondere für Ceres, finden sich in den Schedae Ag und Ah, sowie im Handbuch Bb, und zwar in den ersten beiden vorzugsweise die numerischen Rechnungen, im letzteren dagegen nur Formelentwicklungen; sie stammen aus dem November 1801, sodaß also die allerersten Untersuchungen aus dem September und Oktober (vergl. das \textit{Tagebuch} No. 119 u. 121, Werke X1, S. 561, 563) verloren gegangen sind. Man wird aber in der Notiz [I.], oben S. 221ff., die auf den ersten Seiten des Handbuchs Bb unter der Überschrift »Erste Abhandlung« steht, einen Niederschlag der in der Tagebuchnotiz No. 121 erwähnten »permultae formulae« erblicken dürfen.

Die Notiz [II.], oben S. 232ff., steht in der Scheda Ag. Die Zahlenbeispiele bilden die fortlaufende Rechnung zur Ableitung der I. Elemente der Ceres, die \textsc{Gauss} an v. \textsc{Zach} schickte (Werke VI, S. 200f.). Die vorausgesetzten Werte von $i$ und $\AstNode$ sind vielleicht einer noch früheren, verloren gegangenen Originalrechnung\textsuperscript{***)}\begingroup\GaussNewcommand{\thefootnote}{***)}\footnotetext{\textsc{Gauss} sagt in der Einleitung zur \textit{Theoria motus} (Werke VII, 1906, S. 8), daß er die erste Bahnbestimmung der Ceres im Oktober 1801 gemacht habe.}\endgroup\ entnommen; bemerkenswert ist, daß \textsc{Gauss} von der hier angewandten »Dritten Verbesserungsmethode« (siehe S. 229) später in der \textit{Theoria motus}, art. 82 (vergl. auch art. 126) sagt, daß sie »orbitae dimensiones eruendi magnam praecisionen nunquam admittet, nisi tria loca heliocentrica intervallis considerabilibus ab invicem distent«.
\par
\HistoricalHead{250}{L}{THEORETISCHE ASTRONOMIE. NACHLASS.}
\par\Needspace{4\baselineskip}\SourceLeaf{255}
Die Notiz [III.], oben S. 241ff., steht in der Scheda Ah; es ist dies das Original der Berechnung der Ceres-Elemente III. durch Verbesserung der Elemente II. Die numerischen Rechnungen sind beim Abdruck gekürzt worden, insbesondere wurden die bei drei Beobachtungen gleichlautenden Rechnungen nur bei der ersten Beobachtung ausführlich abgedruckt.

Wie \textsc{Gauss} nicht nur in der Einleitung zur \textit{Theoria motus} und in einem Briefe an \textsc{Olbers} vom 6. August 1802 sagt, sondern wie auch aus der Anmerkung hervorgeht, mit der \textsc{von Lindenau} die Herausgabe des ihm von \textsc{Gauss} übergebenen Manuskripts \textit{Summarische Übersicht der zur Bestimmung der Bahnen der beiden neuen Hauptplaneten angewandten Methoden} (Monatl. Corresp., Sept. 1809 und Werke, Bd. VI, S. 148) begleitet hat, unterscheiden sich die Methoden der \textit{Theoria motus} sehr wesentlich von den ältesten \textsc{Gauss}schen Rechnungsweisen; die ersteren sind nach den Tagebuchnotizen No. 125—129 (Werke X1, S. 564, 565) auch erst in den Jahren 1805/06 entstanden. Doch erwähnt \textsc{Gauss} auch einige der letzteren gelegentlich in der \textit{Theoria motus}; auf die betreffenden Parallelstellen ist oben durch Fußnoten hingewiesen. Die erwähnte \textit{Summarische Übersicht} hatte \textsc{Gauss} schon im Jahre 1802 zusammengestellt und am 6. August an \textsc{Olbers} gesandt (siehe \textsc{Wilhelm Olbers}, Sein Leben und seine Werke II, 1, 1900, S. 65).

In den Artikeln 124—129 der \textit{Theoria motus} bespricht \textsc{Gauss} zehn verschiedene Methoden der Bahnbestimmung; man wird bemerken, daß die unter [I.] abgedruckten Notizen [3]—[6] sich an die erste dieser Methoden, die Notiz [7] an die siebente (\textit{Theoria motus}, art. 129, No. II) und die Notiz [8] an die achte (\textit{Theoria motus}, art. 129, No. III) anschließt; doch fehlt bei der Notiz [8] der Hinweis, daß die Interpolation auf die verbesserten Werte durch Vergleichung der berechneten Zwischenzeiten mit den beobachteten erfolgen soll. Die Notiz [II.] schließt sich ebenfalls an die achte Methode und die Notiz [III.] an die siebente an.

Über die Ableitung der Formeln findet man das nötige teils in der \textit{Summarischen Übersicht} teils in der \textit{Theoria motus} an den in den Fußnoten angegebenen Stellen; nur für die Formeln a—d auf S. 222—223, die streng gelten, scheint es nicht überflüssig hier eine kurze Ableitung zu geben:

Sind $x,y,z$ die heliozentrischen Koordinaten des Planeten, $X,Y,Z$ die Koordinaten der Sonne in Bezug auf die Erde, $U$, wie bei \textsc{Gauss}, die mittlere Länge der Sonne und $A$ die halbe große Achse der Erdbahn, so hat man:
\begin{equation*}
\frac{d^2x}{dU^2}+\frac{A^3x}{r^3}=0,\qquad
\frac{d^2X}{dU^2}+\frac{A^3X}{R^3}=0;\tag*{(1)}
\end{equation*}
\noindent da aber
\begin{equation*}
x=\Delta\cos\alpha-R\cos V,\quad X=R\cos V,\quad x+X=\Delta\cos\alpha,\tag*{(2)}
\end{equation*}
\noindent so ergibt die Summe der Gleichungen (1)
\begin{equation*}
\begin{aligned}
\frac{d^2(\Delta\cos\alpha)}{dU^2}&=-A^3\left(\frac{x}{r^3}+\frac{X}{R^3}\right)\\
&=-\frac{A^3\Delta\cos\alpha}{r^3}-A^3R\cos V\left(\frac1{R^3}-\frac1{r^3}\right)
\end{aligned}\tag*{(3)}
\end{equation*}
\noindent und ebenso erhält man aus den den Gleichungen (1) entsprechenden Gleichungen in $y,Y$ und $z,Z$, sowie aus den den Gleichungen (2) entsprechenden:
\[
\begin{array}{lll}
y=\Delta\sin\alpha-R\sin V,&Y=R\sin V,&y+Y=\Delta\sin\alpha,\\
z=\Delta\mathbin{.}\theta,&Z=0,
\end{array}
\]
\noindent die folgenden Parallelgleichungen zu (3):
\begin{equation*}
\frac{d^2(\Delta\sin\alpha)}{dU^2}=-\frac{A^3\Delta\sin\alpha}{r^3}-A^3R\sin V\left(\frac1{R^3}-\frac1{r^3}\right),\tag*{(4)}
\end{equation*}
\begin{equation*}
\frac{d^2(\Delta\mathbin{.}\theta)}{dU^2}=-\frac{A^3\Delta\mathbin{.}\theta}{r^3}.\tag*{(5)}
\end{equation*}
\par
\HistoricalHead{251}{R}{BEMERKUNGEN.}
\par\Needspace{4\baselineskip}\SourceLeaf{256}
Führt man die Differentiation auf den linken Seiten der Gleichungen (3)—(5) aus, multipliziert sie zur Elimination von $\dfrac{d^2\Delta}{dU^2}$ und $\dfrac{d\Delta}{dU}$ der Reihe nach mit
\[
\theta\frac{d\alpha}{dU}\cos\alpha-\frac{d\theta}{dU}\sin\alpha,\quad
\theta\frac{d\alpha}{dU}\sin\alpha+\frac{d\theta}{dU}\cos\alpha,\quad
-\frac{d\alpha}{dU}
\]
\noindent und addiert, so wird
\begin{equation*}
\begin{aligned}
&\Delta\frac{d^2\alpha}{dU^2}\frac{d\theta}{dU}-\Delta\frac{d\alpha}{dU}\frac{d^2\theta}{dU^2}-\Delta\mathbin{.}\theta\left(\frac{d\alpha}{dU}\right)^3\\
&\qquad=-A^3R\left(\frac1{R^3}-\frac1{r^3}\right)\left(\theta\frac{d\alpha}{dU}\cos(V-\alpha)+\frac{d\theta}{dU}\sin(V-\alpha)\right)
\end{aligned}\tag*{(6)}
\end{equation*}
\noindent und dies ist die Gleichung (a) der Nachlaßnotiz, wo nur $A=1$ gesetzt ist. Man vergleiche hierzu den Brief von \textsc{Olbers} an \textsc{Gauss} vom 11. September 1802 und \textsc{Laplace}, \textit{Mécanique céleste}, Première Partie, Livre II, No. 31 (Band I, S. 207 der Originalausgabe von 1799).

Um die Gleichung (b) abzuleiten, multipliziert man in ähnlicher Weise die Gleichungen (3)—(5) zur Elimination von $\dfrac{d^2\Delta}{dU^2}$ und $R$ der Reihe nach mit $-\theta\sin V$, $\theta\cos V$, $\sin(V-\alpha)$ und addiert.

Die Gleichungen (a) und (b) lassen sich auch aus I und II durch den Grenzübergang $\lim\Delta U=0$ ableiten, wobei noch zu beweisen ist, daß die in I und II vernachlässigten Glieder beim Grenzübergang verschwinden.

Die Gleichung (c) erhält man durch Multiplikation der Gleichung (3) bezw. (4) mit $-\sin\alpha$ bezw. $\cos\alpha$ und Addition und endlich die Gleichung (d) durch Multiplikation der Gleichungen (3)—(5) mit $-\theta\cos\alpha$, $-\theta\sin\alpha$, $+1$ und Addition.

Die Gleichungen für $\log\Delta$ und $\log\Delta''$, S. 223, beruhen auf der Voraussetzung, daß die Logarithmen der Abstände von der Erde sich proportional den Zwischenzeiten ändern, daß also
\[
\frac{\log\Delta''-\log\Delta'}{t''-t'}=\frac{\log\Delta'-\log\Delta}{t'-t}.
\]
\noindent\hspace*{\parindent}Mit der auf S. 229 bei Gelegenheit der »zweiten Verbesserungsmethode« erwähnten »Aufgabe« hat sich \textsc{Gauss} öfters beschäftigt; es finden sich darüber Notizen im Handbuch Bb, S. 15 und in der Scheda Ah, S. 5 (mit Beispielen) und \textsc{Gauss} hat diesen Teil seiner Untersuchungen in der Monatl. Corresp. Juni 1802 (Bd. VI, S. 87) veröffentlicht; vergl. auch \textit{Theoria motus}, art. 74.

Vielleicht ist es erwünscht, die Ableitung der Formel für $p$ in der Fußnote S. 225 aus der vorhergehenden Gleichung hier zu geben, da sie nicht sofort zu übersehen ist. Die Größen $\delta$ und $\varphi$ sind klein, ihr Cosinus nahe gleich Eins; setzt man also
\[
\frac{\cos\frac12\delta}{\cos\varphi\left(1-\frac{2\sin\frac14\delta^2}{p\cos\varphi}\surd(rr'\cos2\varphi)\right)}=1+\xi,
\qquad\cos2\varphi=1+x,
\]
\noindent so hat man unter Vernachlässigung der Quadrate von $x$ und $\xi$ näherungsweise:
\[
\begin{aligned}
m\surd p&=\frac{\delta rr'}3(1-x+2(1+x)(1+2\xi))\\
&=\delta rr'(1+\tfrac13x+\tfrac43\xi)\\
&=\delta rr'\mathord{{}^{3}\!\surd}(1+x+4\xi)\\
&=\delta rr'\mathord{{}^{3}\!\surd}(\cos2\varphi\mathbin{.}(1+\xi)^4).
\end{aligned}
\]
\noindent\hspace*{\parindent}Der auf S. 230 (letzte Zeile) von \textsc{Gauss} angegebene Wert für die größte Mittelpunktsgleichung ist eine Näherungsformel ähnlicher Art, wie die vorstehende; \textsc{Gauss} bediente sich häufig solcher Näherungsausdrücke: man vergleiche Werke VII, 1906, S. 330, 332 u. a., im besonderen S. 335. Entwickelt man nach Potenzen von $e$, so ergibt die Näherungsformel die Reihe:
\[
2e+\frac{11}{48}e^3+\frac{528}{5120}e^5+\mathinner{\cdotp\cdotp\cdotp},
\]
\HistoricalFoot{}{32\textsuperscript{*}}
\par
\HistoricalHead{252}{L}{THEORETISCHE ASTRONOMIE. NACHLASS.}
\par\Needspace{4\baselineskip}\SourceLeaf{257}
\noindent während der genaue Wert ist:
\[
2e+\frac{11}{48}e^3+\frac{599}{5120}e^5+\mathinner{\cdotp\cdotp\cdotp}.
\]
\noindent\hspace*{\parindent}Außer den oben beim Text angegebenen wurden noch einige weitere kleinere Schreibfehler beim Abdruck verbessert.

Es schien angebracht, im vorstehenden die ältesten Urkunden der Arbeiten von \textsc{Gauss} auf diesem Gebiete zum Abdruck zu bringen, wenn auch viele Einzelheiten aus der \textit{Summarischen Übersicht} und der \textit{Theoria motus} entnommen werden können.
\nopagebreak[4]\begin{flushright}\textsc{Brendel}.\end{flushright}
\nopagebreak[4]\begin{center}\rule{.24\linewidth}{.3pt}\end{center}
\par
\endgroup

%% ---- begin parts/kreisbahn_258_262.tex (inlined; the line after its last line continues the line that input it)
\par
\begingroup
\NoSourceHead
\makeatletter\tagsleft@true\let\veqno\leqno\makeatother
\par\Needspace{13\baselineskip}\SourceLeaf{258}
\begin{center}
{\large\bfseries DIE GAUSS’SCHE METHODE\\ZUR BERECHNUNG EINER KREISBAHN\textsuperscript{*)}.}\par\medskip
\rule{\linewidth}{.3pt}\\
{\small [Aus W. \textsc{Klinkerfues}, Theoretische Astronomie, 1. Aufl., Braunschweig 1871, S. 63,\\
3. Aufl., herausgegeben von H. \textsc{Buchholz}, Braunschweig 1912, S. 237.]}\\
\rule{\linewidth}{.3pt}
\end{center}\nopagebreak[4]
\begingroup\GaussNewcommand{\thefootnote}{*)}\footnotetext{Der Verfasser [\textsc{Klinkerfues}] verdankt diese Methode den mündlichen Mitteilungen von \textsc{Gauss}, bei Gelegenheit eines Auftrages zur Untersuchung der Bahn der Eunomia.}\endgroup
\noindent\hspace*{\parindent}Das Verfahren von \textsc{Gauss}, an zwei vollständige Beobachtungen eines Planeten eine Kreisbahn anzuschliessen, gewährt für die Ekliptik eine sehr bequeme Rechnung.

Wir beginnen damit, uns die Lage der Bahnebene gegen die Ekliptik, sowie die Bedingungen der Aufgabe . . . . . in [der beigefügten] Figur zu versinnlichen.
\begin{center}%% ---- begin parts/fig_kreisbahn_258.tex (inlined; the line after its last line continues the line that input it)
\GaussFigure{o-039}{\begin{tikzpicture}[x=.53in,y=.53in,line width=.55pt,line cap=round,line join=round]
\draw (0,0)--(9.8,0);
\draw (1.95,0) .. controls (3.05,.77) and (4.35,1.30) .. (5.5,1.55)
  .. controls (6.10,1.70) and (6.95,1.80) .. (7.6,1.80)
  .. controls (8.45,1.83) and (9.10,1.70) .. (9.8,1.55);
\draw (4.15,0) .. controls (4.55,.61) and (5.02,1.12) .. (5.5,1.55)
  .. controls (6.02,2.08) and (6.52,2.48) .. (7.1,2.85)
  .. controls (8.05,3.47) and (9.02,3.84) .. (9.8,4.10);
\draw (6.75,0) .. controls (6.95,.63) and (7.30,1.30) .. (7.6,1.80)
  .. controls (8.02,2.43) and (8.48,3.02) .. (8.9,3.48)
  .. controls (9.20,3.73) and (9.53,3.95) .. (9.8,4.10);
\draw (5.75,0) .. controls (6.00,1.20) and (6.53,2.12) .. (7.1,2.85);
\draw (7.92,0) .. controls (7.88,1.44) and (8.28,2.65) .. (8.9,3.48);
\draw (4.45,0) .. controls (4.45,.11) and (4.39,.19) .. (4.32,.26);
\draw (7.05,0) .. controls (7.06,.11) and (6.98,.21) .. (6.87,.28);
\draw (5.84,1.63) .. controls (5.82,1.71) and (5.76,1.78) .. (5.73,1.79);
\draw (7.94,1.81) .. controls (7.95,1.92) and (7.87,2.03) .. (7.78,2.06);
\draw (9.46,3.98) .. controls (9.47,3.94) and (9.49,3.92) .. (9.52,3.92);
\node[below] at (.45,0) {$E$};
\node[below] at (1.95,0) {$\AstNode$};
\node[below] at (4.15,0) {$T$};
\node[below] at (5.75,0) {$A$};
\node[below] at (6.75,0) {$T'$};
\node[below] at (7.92,0) {$A'$};
\node[below] at (9.8,0) {$C$};
\node[above left,inner sep=1pt] at (5.5,1.55) {$P$};
\node[above left,inner sep=1pt] at (7.6,1.80) {$P'$};
\node[above,inner sep=1pt] at (7.1,2.85) {$\Pi$};
\node[right,inner sep=2pt] at (8.9,3.48) {$\Pi'$};
\node[above right,inner sep=1pt] at (9.8,4.10) {$D$};
\node[right,inner sep=2pt] at (9.8,1.55) {$O$};
\node at (4.55,.13) {$\gamma$};
\node at (7.15,.13) {$\gamma'$};
\node at (5.89,1.66) {$\eta$};
\node at (7.96,1.94) {$\eta'$};
\node at (9.39,3.90) {$\varepsilon$};
\end{tikzpicture}}
\end{center}
\par
\HistoricalHead{254}{L}{THEORETISCHE ASTRONOMIE.}
\par\Needspace{4\baselineskip}\SourceLeaf{259}
Es sei $EC$ der die Ekliptik vorstellende grösste Kreis der Himmelskugel, $T$ und $T'$ seien die Örter der Erde auf derselben, d. h. diejenigen Punkte der Sphäre, auf welche die Radienvectoren der Erde in den beiden Beobachtungen gerichtet sind. Durch jede vollständige Beobachtung wird die Richtung oder eine Gerade, auf welcher der Planet sich zur Zeit der Beobachtung befinden muss, völlig bekannt, demnach auch die Lage der Ebene, welche durch diese Gerade und den Radiusvector der Erde in derselben Beobachtung gelegt werden kann. Diese Ebenen für die erste und die zweite Beobachtung werden in der Figur durch die grössten Kreise $TD$ und $T'D$, welche sich in $D$ schneiden, vorgestellt. $\AstNode PP'O$ sei die Bahnebene des Planeten, worin $\AstNode$ der aufsteigende Knoten in der Ekliptik, $P$ und $P'$ die heliocentrischen Örter des Planeten in beiden Beobachtungen. Die geocentrischen Örter, in der Figur mit $\Pi$ und $\Pi'$ bezeichnet, fallen offenbar ebenfalls in die grössten Kreise $TD$ und $T'D$. Man kann ferner noch leicht bemerken, dass der Bogen $TP$ nichts Anderes ist, als der Winkel, welchen der Radiusvector des Planeten mit dem Radiusvector der Erde in der ersten Beobachtung bildet, $T'P'$ dasselbe für die zweite Beobachtung. Diese beiden Bogen sind nicht von vornherein gegeben, dagegen die Bogen $T\Pi$ und $T'\Pi'$, d. h. die Winkel, welche an der Erde die Beobachtungsrichtungen mit den Verlängerungen der Radienvectoren der Erde in beiden Beobachtungen bilden; diese . . . wollen wir . . . mit $\chi$ und $\chi'$ bezeichnen . . . Stellen $z$ und $z'$ die Winkel am Planeten im Dreieck: Sonne, Erde, Planet für die Beobachtungszeiten $t$ und $t'$ vor, so ist nach dem Vorhergehenden:
\[
\begin{aligned}
TP&=\chi-z,\\
T'P'&=\chi'-z',\\
T\Pi&=\chi,\\
T'\Pi'&=\chi'.
\end{aligned}
\]
\noindent\hspace*{\parindent}Der Kürze halber bezeichnen wir auch noch die sphärischen Winkel $TDT'$ mit $\varepsilon$, $DTC$ mit $\gamma$, $DT'C$ mit $\gamma'$. Legen wir noch durch $\Pi$ und $\Pi'$ die Bögen $\Pi A$ und $\Pi'A'$ senkrecht zur Ekliptik, so ist, wenn:
\[
\begin{array}{rlll}
\lambda,\lambda'&\text{die geocentrischen}&\text{Längen}&\text{des Planeten,}\\
\beta,\beta'&\text{»}\quad\text{»}&\text{Breiten}&\text{»}\quad\text{»}\\
L,L'&\multicolumn{3}{l}{\text{die Längen der Erde bedeuten,}}
\end{array}
\]
\par
\HistoricalHead{255}{R}{DIE GAUSS’SCHE METHODE ZUR BERECHNUNG EINER KREISBAHN.}
\par\Needspace{7\baselineskip}\SourceLeaf{260}
\[
\begin{aligned}
TA&=\lambda-L,\\
T'A'&=\lambda'-L',\\
\Pi A&=\beta,\\
\Pi'A'&=\beta',
\end{aligned}
\]
\noindent also nach den Formeln rechtwinkliger sphärischer Dreiecke
\begin{equation*}\operatorname{tg}\gamma=\frac{\operatorname{tg}\beta}{\sin(\lambda-L)},\tag*{(1)}\end{equation*}
\begin{equation*}\sin\chi=\frac{\sin\beta}{\sin\gamma}.\tag*{(2)}\end{equation*}
\noindent\hspace*{\parindent}Die Formel für $\chi$:
\[
\cos\chi=\cos\beta\cos(\lambda-L)
\]
\noindent kann zur Controle der Rechnung dienen. Für einen eben entdeckten noch in der Nähe seiner Opposition befindlichen Planeten, pflegt der Winkel $\chi$ nicht gross zu sein, weshalb seine Bestimmung durch (1) und (2) der anderen vorzuziehen ist.

Bei der zweiten Beobachtung hat man analog:
\begin{equation*}\operatorname{tg}\gamma'=\frac{\operatorname{tg}\beta'}{\sin(\lambda'-L')},\tag*{(3)}\end{equation*}
\begin{equation*}\sin\chi'=\frac{\sin\beta'}{\sin\gamma'}.\tag*{(4)}\end{equation*}
\noindent\hspace*{\parindent}Nach der Berechnung von $\gamma$ und $\gamma'$ kann man nun sofort zur Auflösung des Dreiecks $TDT'$, d. h. zur Bestimmung der beiden Seiten $TD$, $T'D$ und des Winkels $TDT'$ oder $\varepsilon$, aus den Winkeln $\gamma$, $(180^0-\gamma')$ und der dazwischen liegenden Seite $TT'$ oder $L'-L$ schreiten. Die \textsc{Gauss}’schen Dreiecksformeln liefern hier die Gleichungen:
\begin{align*}
\sin\tfrac12\varepsilon\mathbin{.}\sin\tfrac12(TD+T'D)&=\sin\tfrac12(L'-L)\sin\tfrac12(\gamma'+\gamma),\tag*{(5)}\\
\sin\tfrac12\varepsilon\mathbin{.}\cos\tfrac12(TD+T'D)&=\cos\tfrac12(L'-L)\sin\tfrac12(\gamma'-\gamma),\tag*{(6)}\\
\cos\tfrac12\varepsilon\mathbin{.}\sin\tfrac12(TD-T'D)&=\sin\tfrac12(L'-L)\cos\tfrac12(\gamma'+\gamma),\tag*{(7)}\\
\cos\tfrac12\varepsilon\mathbin{.}\cos\tfrac12(TD-T'D)&=\cos\tfrac12(L'-L)\cos\tfrac12(\gamma'-\gamma).\tag*{(8)}
\end{align*}
\noindent\hspace*{\parindent}Hat man diese Vorbereitungsrechnungen beendigt, so erhält man für jede Hypothese über den Werth von $r$ oder den Abstand des Planeten von der Sonne sofort die Bogen $DP$ und $DP'$, aus denen man dann in Ver\HistoricalHead{256}{L}{THEORETISCHE ASTRONOMIE.}\SourceLeaf{261}bindung mit dem von ihnen eingeschlossenen Winkel $\varepsilon$ die Seite $PP'$ des Dreiecks $PDP'$, d. h. den heliocentrischen Bogen $PP'$, welcher, wenn die Hypothese richtig ist, gleich $\dfrac{k(t'-t)}{r^{\frac32}}$ sein soll, bestimmen kann. Denn ein Blick auf die Figur zeigt, dass:
\begin{align*}
DP&=DT-PT=DT-(\chi-z),\tag*{(9)}\\
DP'&=DT'-P'T'=DT'-(\chi-z'),\tag*{(10)}
\end{align*}
\noindent während
\[
\sin z=\frac{R\sin\chi}{r},\qquad\sin z'=\frac{R'\sin\chi'}{r};
\]
\noindent wobei $R$ und $R'$ die Radienvectoren der Erde vorstellen.

Setzen wir der Kürze halber:
\[
\text{Winkel }DPO=\eta,\qquad\text{Winkel }DP'O=\eta',
\]
\noindent so haben wir wieder nach den \textsc{Gauss}schen trigonometrischen Formeln:
\begin{align*}
\sin\tfrac12PP'\sin\tfrac12(\eta'+\eta)&=\sin\tfrac12\varepsilon\sin\tfrac12(DP+DP'),\tag*{(11)}\\
\cos\tfrac12PP'\sin\tfrac12(\eta'-\eta)&=\sin\tfrac12\varepsilon\cos\tfrac12(DP+DP'),\tag*{(12)}\\
\sin\tfrac12PP'\cos\tfrac12(\eta'+\eta)&=\cos\tfrac12\varepsilon\sin\tfrac12(DP-DP'),\tag*{(13)}\\
\cos\tfrac12PP'\cos\tfrac12(\eta'-\eta)&=\cos\tfrac12\varepsilon\cos\tfrac12(DP-DP'),\tag*{(14)}
\end{align*}
\noindent aus denen $PP'$, $\eta'$ und $\eta$ sich ergeben. Die beiden letzteren Grössen $\eta$ und $\eta'$ gewinnen erst Interesse, wenn man den definitiven Werth von $r$ gefunden hat, weshalb es vortheilhaft ist, dieselben aus den Versuchen zu eliminiren. Man addire zu dem Zwecke die Gleichungen (11) und (13), nachdem man auf beiden Seiten in das Quadrat erhoben hat, wodurch sich ergibt:
\begin{equation*}
\begin{aligned}
\sin\tfrac12PP'{}^2&=\sin\tfrac12\varepsilon^2\sin\tfrac12(DP+DP')^2\\
&\quad+\cos\tfrac12\varepsilon^2\sin\tfrac12(DP-DP')^2,
\end{aligned}\tag*{(15)}
\end{equation*}
\noindent (während kaum nöthig scheint, zu bemerken, dass sich der Exponent 2 nicht auf die in Klammern stehenden Bogen, sondern auf das Quadriren des Sinus bezieht).

Hat man die definitive Lösung gefunden, so rechnet man nach den Formeln (9) und (12), so dass auch $\eta$ und $\eta'$ bekannt werden. Wieder ein Blick auf [die] Figur zeigt uns, wie die drei Elemente $\AstNode$, $i$ und der Abstand vom Knoten bei der ersten Beobachtung oder das Argument der Breite $u$ \HistoricalHead{257}{R}{DIE GAUSS’SCHE METHODE ZUR BERECHNUNG EINER KREISBAHN.}\SourceLeaf{262}durch Auflösung des Dreiecks $P\AstNode T$ zu finden sind. In diesem ist offenbar:
\[
\begin{aligned}
\text{Winkel }P\AstNode T&=i=\text{Neigung der Bahnebene zur Ekliptik,}\\
\AstNode P&=u,\\
\AstNode T&=L-\AstNode,
\end{aligned}
\]
\noindent und da auch Winkel $\AstNode PT=\eta$, $PT\AstNode=180^0-\gamma$, $PT=\chi-z$, so ist nach den Dreiecksformeln:
\begin{align*}
\sin\tfrac12i\sin\tfrac12[u+(L-\AstNode)]&=\sin\tfrac12(\chi-z)\sin\tfrac12(\gamma+\eta),\tag*{(16)}\\
\sin\tfrac12i\cos\tfrac12[u+(L-\AstNode)]&=\cos\tfrac12(\chi-z)\sin\tfrac12(\gamma-\eta),\tag*{(17)}\\
\cos\tfrac12i\sin\tfrac12[u-(L-\AstNode)]&=\sin\tfrac12(\chi-z)\cos\tfrac12(\gamma+\eta),\tag*{(18)}\\
\cos\tfrac12i\cos\tfrac12[u-(L-\AstNode)]&=\cos\tfrac12(\chi-z)\cos\tfrac12(\gamma-\eta).\tag*{(19)}
\end{align*}
\noindent\hspace*{\parindent}Zur Controle der Rechnung dient die Übereinstimmung des $i$ oder der Neigung, wie sie aus (16) und (17) und aus $\sin\tfrac12i$ folgt, mit der aus (18) und (19) und aus $\cos\tfrac12i$.

Zu weiterer Sicherung der Richtigkeit kann man noch das Dreieck $\AstNode P'T'$ zur Bestimmung der Elemente verwenden.

Man hat darnach auch:
\begin{align*}
\sin\tfrac12i\sin\tfrac12[u'+(L'-\AstNode)]&=\sin\tfrac12(\chi'-z')\sin\tfrac12(\gamma'+\eta'),\tag*{(20)}\\
\sin\tfrac12i\cos\tfrac12[u'+(L'-\AstNode)]&=\cos\tfrac12(\chi'-z')\sin\tfrac12(\gamma'-\eta'),\tag*{(21)}\\
\cos\tfrac12i\sin\tfrac12[u'-(L'-\AstNode)]&=\sin\tfrac12(\chi'-z')\cos\tfrac12(\gamma'+\eta'),\tag*{(22)}\\
\cos\tfrac12i\cos\tfrac12[u'-(L'-\AstNode)]&=\cos\tfrac12(\chi'-z')\cos\tfrac12(\gamma'-\eta').\tag*{(23)}
\end{align*}
\noindent\hspace*{\parindent}Das Argument der Breite in der zweiten Beobachtung, $u'$, muss noch der Bedingung genügen, dass $u'-u=PP'=\dfrac{k(t'-t)}{r^{\frac32}}$ wird, wie es immer der Fall sein wird, wenn die Rechnung vorher in allen Theilen scharf geführt worden ist.
\nopagebreak[4]\begin{center}\rule{.24\linewidth}{.3pt}\end{center}
\par
\endgroup

%% ---- begin parts/practical_astronomy_title_264.tex (inlined; the line after its last line continues the line that input it)
\clearpage\begingroup\NoSourceHead\pdfbookmark[0]{PRAKTISCHE UND SPHÄRISCHE ASTRONOMIE. NACHTRÄGE ZU BAND VI.}{orig-div-264-0}\hypertarget{orig-div-264-0}{}\zlabel{orig-div-264-0}\SourceLeaf{264}
\HistoricalFoot{}{33\textsuperscript{*}}
\begin{center}
\vspace*{2.5in}
{\Large PRAKTISCHE UND SPHÄRISCHE\\[.15in]ASTRONOMIE.}\\[.45in]
{\large NACHTRÄGE ZU BAND VI.}
\end{center}
\par\endgroup

%% ---- begin parts/braunschweig_I_266_271a.tex (inlined; the line after its last line continues the line that input it)
\clearpage\begingroup\NoSourceHead\SourceLeaf{266}
\def\Bsec#1#2{#1\mathord{\overset{\mathrm{s}}{,}}#2}
\def\Barc#1#2{#1\mathord{\overset{\prime\prime}{,}}#2}
\begin{center}
{\Large\bfseries [ASTRONOMISCHE BEOBACHTUNGEN\\AUS DER BRAUNSCHWEIGER ZEIT.]}\par\medskip
{\large\bfseries VERÖFFENTLICHUNGEN UND BRIEFWECHSEL.}\par\medskip
\textbf{[I.]}\par\smallskip
\textbf{[LÄNGENBESTIMMUNG VON BRAUNSCHWEIG, HELMSTÄDT UND\\WOLFENBÜTTEL.]}
\end{center}\nopagebreak[4]
\noindent\rule{\linewidth}{.35pt}
\begin{center}\small
[Monatliche Correspondenz. Band X. S. 302--307. 1804 October.\\
Aus v. \textsc{Zach}'s Bericht über die Kgl. Preussische trigonometrische Aufnahme von Thüringen u. s. w.]
\end{center}
\noindent\rule{\linewidth}{.35pt}
\begin{center}\textls[100]{\{1. Braunschweig.\}}\end{center}\nopagebreak[4]
\noindent\hspace*{\parindent}\{Der geheime Rath Freyherr von \textsc{Ende} und Dr. \textsc{Gauss} in Braunschweig hatten die Gefälligkeit, unsere Brockensignale in Braunschweig, Helmstädt und Wolfenbüttel zu beobachten. Der geh. R. v. E. hatte seinen eigenen \textsc{Arnold}'schen Chronometer, und dem Dr. \textsc{Gauss} überschickte ich einen dergleichen zu diesem Behufe. Ersterer beobachtete in seiner Wohnung in der Steinstrasse, letzterer an der Südseite der Stadt auf dem Garten des Kaufmanns \textsc{Köppe}, etwa 400 Par. Fuss westlich, und 3500 Fuss südlich vom Andreas-Thurm. Des Freyh. v. \textsc{Ende} Wohnung ist $\Bsec15$ östlich von \textsc{Köppe}'s Garten. Da die Witterung nicht die günstigste war, so musste man bisweilen zu einzelnen Höhen seine Zuflucht nehmen, um die Zeitbestimmung zu erhalten, worin auch wahrscheinlich die kleinen Differenzen zu suchen sind, welche sich in der Bestimmung der Länge von Braunschweig finden. Diese Bestimmungen laufen also:
\par\Needspace{10\baselineskip}\SourceLeaf{267}\HistoricalHead{262}{L}{PRAKTISCHE UND SPHÄRISCHE ASTRONOMIE. VERÖFFENTLICHUNGEN UND BRIEFWECHSEL.}
\begin{center}\small\setlength{\tabcolsep}{3pt}\GaussNewcommand{\arraystretch}{1.15}
\begin{tabular}{c|rrr|rrr|r}
\hline\hline
1803&\multicolumn{3}{c|}{\shortstack{Mittlere Zeit\\auf Seeberg}}&\multicolumn{3}{c|}{\shortstack{Mittlere Zeit\\in Braunschweig}}&\shortstack{Länge in Zeit\\westl. v. Seeberg}\\\hline\hline
9. August&$9^{\mathrm h}$&$11^{\mathrm m}$&$\Bsec31$&$9^{\mathrm h}$&$10^{\mathrm m}$&$\Bsec{16}4$&$\Bsec{46}7$\\
&&21&$2{,}5$&&20&$16{,}3$&$46{,}2$\\
&&31&$2{,}9$&&30&$16{,}3$&$46{,}7$\\
&&41&$3{,}3$&&40&$16{,}2$&$47{,}1$\\
&&51&$2{,}6$&&50&$15{,}7$&$46{,}9$\\
&10&1&$3{,}4$&10&0&$16{,}3$&$47{,}1$\\\hline
\multicolumn{4}{l}{Anzahl d. Sign. 6}&\multicolumn{4}{r}{Mittel\quad$\Bsec{46}{78}$}\\\hline
15. August&$9^{\mathrm h}$&$1^{\mathrm m}$&$\Bsec{26}3$&$9^{\mathrm h}$&$0^{\mathrm m}$&$\Bsec{40}9$&$\Bsec{45}4$\\
&&10&$27{,}1$&&9&$40{,}9$&$46{,}2$\\
&&20&$26{,}5$&&19&$41{,}0$&$45{,}5$\\
&&30&$26{,}1$&&29&$41{,}1$&$45{,}0$\\
&&40&$26{,}4$&&39&$41{,}5$&$44{,}9$\\
&&50&$26{,}7$&&49&$41{,}8$&$44{,}9$\\\hline
\multicolumn{4}{l}{Anzahl d. Sign. 6}&\multicolumn{4}{r}{Mittel\quad$\Bsec{45}{32}$}\\\hline
\end{tabular}
\end{center}
\begin{center}\small\setlength{\tabcolsep}{3pt}\GaussNewcommand{\arraystretch}{1.15}
\begin{tabular}{c|rrr|rrr|r}
\hline\hline
1803&\multicolumn{3}{c|}{\shortstack{Mittlere Zeit\\auf Seeberg}}&\multicolumn{3}{c|}{\shortstack{Mittlere Zeit\\in Braunschweig}}&\shortstack{Länge in Zeit\\westl. v. Seeberg}\\\hline\hline
17. August&$9^{\mathrm h}$&$0^{\mathrm m}$&$\Bsec{24}0$&$8^{\mathrm h}$&$59^{\mathrm m}$&$\Bsec{36}3$&$\Bsec{47}7$\\
&&10&$24{,}4$&9&9&$36{,}1$&$48{,}3$\\
&&20&$24{,}5$&&19&$36{,}3$&$48{,}2$\\
&&30&$24{,}3$&&29&$35{,}8$&$48{,}5$\\
&&40&$24{,}5$&&39&$36{,}0$&$48{,}5$\\
&&50&$25{,}0$&&49&$36{,}4$&$48{,}6$\\
&10&0&$25{,}4$&&59&$36{,}5$&$48{,}9$\\\hline
\multicolumn{4}{l}{Anzahl d. Sign. 7}&\multicolumn{4}{r}{Mittel\quad$\Bsec{48}{39}$}\\\hline
18. August&$6^{\mathrm h}$&$20^{\mathrm m}$&$\Bsec{18}0$&$6^{\mathrm h}$&$19^{\mathrm m}$&$\Bsec{28}3$&$\Bsec{49}7$\\
&&30&$18{,}4$&&29&$28{,}3$&$50{,}1$\\
&&40&$18{,}9$&&39&$28{,}6$&$50{,}3$\\
&&50&$18{,}6$&&49&$28{,}3$&$50{,}3$\\
&7&0&$18{,}6$&&59&$28{,}3$&$50{,}3$\\\hline\hline
\multicolumn{4}{l|}{Anzahl d. Sign. 5}&\multicolumn{3}{l}{Am 18. August}&$\Bsec{50}{14}$\\
\multicolumn{4}{l|}{\phantom{Anzahl}»\quad»\quad»\quad7}&\multicolumn{3}{l}{\phantom{Am}»\quad17.\quad»}&$48{,}39$\\
\multicolumn{4}{l|}{\phantom{Anzahl}»\quad»\quad»\quad6}&\multicolumn{3}{l}{\phantom{Am}»\quad15.\quad»}&$45{,}32$\\
\multicolumn{4}{l|}{\phantom{Anzahl}»\quad»\quad»\quad6}&\multicolumn{3}{l}{\phantom{Am}»\quad9.\quad»}&$46{,}78$\\\hline
\multicolumn{4}{l}{Anzahl d. Sign. 24}&\multicolumn{4}{r}{Mittel\quad$\Bsec{47}{66}$}
\end{tabular}
\end{center}
\begingroup\GaussNewcommand{\thefootnote}{}\footnotetext{[Handschriftliche Bemerkung von \textsc{Gauss} in seinem Exemplar:]
\[
\begin{array}{lrrr}
\text{\textsc{Köppens} Garten}&9.&5&\Bsec{50}{30}\\
&10.&7&47{,}70\\
&15.&7&51{,}21\\
&17.&7&46{,}07\\
&18.&8&48{,}11\\
&22.&5&51{,}30\\
&25.&7&49{,}30\\\cline{2-4}
&&46&\Barc{49}{14}.
\end{array}
\]
}\endgroup
\par\Needspace{4\baselineskip}\SourceLeaf{268}\HistoricalHead{263}{R}{LÄNGENBESTIMMUNG VON BRAUNSCHWEIG, HELMSTÄDT UND WOLFENBÜTTEL.}
\noindent\hspace*{\parindent}Nach diesen Beobachtungen liegt die Wohnung des Freyh. von \textsc{Ende} in Braunschweig $32^{\mathrm m}\,\Bsec{47}{34}$ von Paris, oder geographische Länge von Ferro $28^0\,11'\,50''$, und Kaufmann \textsc{Köppe}'s Garten $32^{\mathrm m}\,\Bsec{48}{84}$\textsuperscript{[*)]} oder von Ferro $28^0\,12'\,\Barc{12}5$.
\begingroup\GaussNewcommand{\thefootnote}{[*)}\footnotetext{Von \textsc{Gauss}' Hand in seinem Exemplar verbessert in] $32^{\mathrm m}\,45^{\mathrm s}\,86$.}\endgroup

Auch hier ergibt sich dieselbe Probe wie bey Magdeburg. Dr. \textsc{Gauss} beobachtete nämlich die Bedeckung desselben Sterns $\varepsilon$ im Widder vom Monde\textsuperscript{[**)]}. Stellen wir die vom Can. \textsc{David} berechneten wahren Conjunctions-Zeiten abermahls zusammen, und leiten die Längenunterschiede daraus ab, so kommt aus dieser Beobachtung der Längenunterschied von Braunschweig mit Paris aus der Beobachtung
\begingroup\GaussNewcommand{\thefootnote}{[**)}\footnotetext{Im Briefe an \textsc{Olbers} vom 12. August 1803 schreibt \textsc{Gauss}:] Am $9^{\mathrm{ten}}$ habe ich auch Austritt von $\varepsilon$ Arietis beobachtet $10^{\mathrm h}\,38^{\mathrm m}\,\Bsec{39}5$ m[ittlere] Z[eit], wie ich glaube \textls[120]{sehr} gut; von \textsc{Ende} sah ihn mit einem nur sehr nothdürftig aufgestellten oder vielmehr aufgehängten, vielleicht auch an sich schwächern Fernrohr $8^{\mathrm s}$ später. Sollten Sie den Austritt auch beobachtet [haben], so bitte ich um die Communication. [Vgl. auch Monatl. Corresp., Band VIII, S. 468.]}\endgroup
\begin{center}
\begin{tabular}{lr}
von Magdeburg&$32^{\mathrm m}\,\Bsec{45}5$\\
\phantom{von }Wien&$32\quad50{,}0$\\
\phantom{von }Prag&$32\quad40{,}5$\\
\phantom{von }Leipzig&$32\quad39{,}3$\\
\phantom{von }Danzig&$32\quad50{,}0$\\\cline{1-2}
\phantom{von }Mittel&$32^{\mathrm m}\,\Bsec{45}1$
\end{tabular}
\end{center}
\noindent welche astronomische Bestimmung $\Bsec2{99}$\textsuperscript{[***)]} von der terrestrischen abweicht. Merkwürdig ist, dass die Braunschweiger und Magdeburger Beobachtung dieser Sternbedeckung den Längenunterschied für beyde Städte am genauesten gibt. Noch eine andere Prüfung dieser Länge machte Dr. \textsc{Gauss}, indem er auf \textsc{Köppe}'s Garten Azimuthe des Brocken mit seinem Sextanten gemessen hatte. Verbunden mit der Polhöhe $52^0\,15'\,30''$ berechnete er daraus den Längenunterschied $\Bsec{22}9$. Da Seeberg $\Bsec{27}0$ östlich von dem Brocken liegt, so folgt daraus $\Bsec{49}9$ für Seeberg und Braunschweig. Die terrestrische Bestimmung weicht hiervon $\Bsec23$ ab.
\begingroup\GaussNewcommand{\thefootnote}{[***)}\footnotetext{Von \textsc{Gauss}' Hand in seinem Exemplar verbessert in] $\Bsec07$.}\endgroup

\begingroup\raggedright Die Breite seiner Wohnung bestimmte der Freyherr v. E. aus vielen Circum-Meridianhöhen der Sonne folgendermassen:\par\endgroup
\par\Needspace{8\baselineskip}\SourceLeaf{269}\HistoricalHead{264}{L}{PRAKTISCHE UND SPHÄRISCHE ASTRONOMIE. VERÖFFENTLICHUNGEN UND BRIEFWECHSEL.}
\begin{center}
\begin{tabular}{rrrr}
1803&6.&Aug.&$52^0\,15'\,\Barc{47}6$\\
»&7.&»&$55{,}1$\\
»&16.&»&$55{,}2$\\\hline
\multicolumn{3}{l}{Mittel}&$52^0\,15'\,\Barc{52}6$.
\end{tabular}
\end{center}
\noindent\hspace*{\parindent}Dr. \textsc{Gauss} hat die Polhöhe auf \textsc{Köppe}'s Garten im vorigen Sommer $52^0\,15'\,35''$ gefunden; fast dasselbe folgt aus der Reduction der Polhöhe seiner vorigen Wohnung, die er $52^0\,16'\,5''$ bestimmt hatte und die $30''$ nördlicher liegt. Ich habe im Sept[ember] 1800 diese Breite im Hotel d'Angleterre $52^0\,15'\,43''$ beobachtet (M. C., II. Bd., S. 562). Daraus würde die Breite vom Dr. \textsc{Gauss} etwas kleiner werden, hingegen nach obiger Bestimmung des Freyh. v. \textsc{Ende} in seiner Wohnung etwas grösser.\}
\begin{center}\textls[100]{\{2. Helmstädt.\}}\end{center}\nopagebreak[4]
\noindent\hspace*{\parindent}\{Den 18. August [1803] verfügten sich der Geh. R. von \textsc{Ende} und Dr. \textsc{Gauss} nach Helmstädt, und, nachdem sie daselbst in des Hofraths \textsc{Pfaff} Garten ein Dutzend correspondirende Sonnenhöhen genommen hatten, beobachteten sie hierauf des Abends am 19. Aug. folgende Brocken-Signale:
\begin{center}\small\setlength{\tabcolsep}{3pt}\GaussNewcommand{\arraystretch}{1.15}
\begin{tabular}{c|rrr|rrr|r}
\hline\hline
1803&\multicolumn{3}{c|}{\shortstack{Mittlere Zeit\\auf Seeberg}}&\multicolumn{3}{c|}{\shortstack{Mittlere Zeit\\in Helmstädt}}&\shortstack{Länge in Zeit\\östl. v. Seeberg}\\\hline\hline
19. August&$6^{\mathrm h}$&$0^{\mathrm m}$&$\Bsec{16}5$&$6^{\mathrm h}$&$1^{\mathrm m}$&$\Bsec{24}7$&$1^{\mathrm m}\quad\Bsec82$\\
&&20&$16{,}2$&&21&$24{,}9$&$8{,}7$\\
&&30&$16{,}2$&&31&$24{,}6$&$8{,}4$\\
&&40&$16{,}0$&&41&$25{,}1$&$9{,}1$\\
&&50&$16{,}5$&&51&$25{,}1$&$8{,}6$\\
&7&0&$16{,}7$&7&1&$25{,}2$&$8{,}5$\\
&9&10&$16{,}6$&9&11&$26{,}9$&$10{,}3$\\
&&20&$16{,}2$&&21&$26{,}8$&$10{,}6$\\
&&30&$16{,}6$&&31&$26{,}7$&$10{,}1$\\
&&40&$16{,}7$&&41&$26{,}9$&$10{,}2$\\
&&50&$17{,}1$&&51&$26{,}7$&$9{,}6$\\\hline
\multicolumn{4}{l}{Anzahl d. Sign. 11}&\multicolumn{4}{r}{Mittel\quad$1^{\mathrm m}\quad\Bsec9{30}$}
\end{tabular}
\end{center}
\par\Needspace{4\baselineskip}\SourceLeaf{270}\HistoricalHead{265}{R}{LÄNGENBESTIMMUNG VON BRAUNSCHWEIG, HELMSTÄDT UND WOLFENBÜTTEL.}
\noindent\hspace*{\parindent}Den 21. August wurden correspondirende Höhen im Gasthofe zum Erbprinzen, und hierauf folgende Signale beobachtet:
\begin{center}\small\setlength{\tabcolsep}{3pt}\GaussNewcommand{\arraystretch}{1.15}
\begin{tabular}{c|rrr|rrr|r}
\hline\hline
1803&\multicolumn{3}{c|}{\shortstack{Mittlere Zeit\\auf Seeberg}}&\multicolumn{3}{c|}{\shortstack{Mittlere Zeit\\in Helmstädt}}&\shortstack{Länge in Zeit\\östl. v. Seeberg}\\\hline\hline
21. August&$9^{\mathrm h}$&$10^{\mathrm m}$&$\Bsec56$&$9^{\mathrm h}$&$11^{\mathrm m}$&$\Bsec{14}5$&$1^{\mathrm m}\quad\Bsec89$\\
&&20&$5{,}5$&&21&$14{,}2$&$8{,}7$\\
&&30&$5{,}6$&&31&$14{,}6$&$9{,}0$\\
&&40&$5{,}8$&&41&$14{,}3$&$8{,}5$\\
&&50&$6{,}0$&&51&$14{,}4$&$8{,}4$\\
&10&0&$5{,}5$&10&1&$14{,}5$&$9{,}0$\\\hline
\multicolumn{4}{l}{Anzahl d. Sign. 6}&\multicolumn{4}{r}{Mittel\quad$1^{\mathrm m}\Bsec8{75}$}
\end{tabular}
\end{center}
\noindent\hspace*{\parindent}Da des Hofraths \textsc{Pfaff} Garten, und der Gasthof zum Erbprinzen ungefähr in demselben Meridian liegen, so kann man für den Längenunterschied zwischen Seeberg und Helmstädt setzen $1^{\mathrm m}\Bsec9{03}$, welches von Paris macht $34^{\mathrm m}\Bsec{44}{03}$, oder Länge von Ferro $28^0\,41'\,\Barc0{45}$.

Den 19. August wurden in des Hofraths \textsc{Pfaff} Garten acht Circum-Meridianhöhen der Sonne beobachtet, welche für die Polhöhe dieses Ortes gaben $52^0\,13'\,\Barc{37}7$. Acht dergleichen Höhen den 21. Aug. im Gasthofe zum Erbprinzen genommen, gaben die Polhöhe $52^0\,13'\,\Barc{51}5$. Auf meiner Harzreise im Jahr 1793 fand ich durch einige Winkel-Beobachtungen auf dem Brocken die Breite durch Interpolation für die Hauptkirche in Helmstädt $52^0\,12'\,58''$, für die Länge $28^0\,40'\,10''$, welches für die Methode, nach welcher ich diese Bestimmungen gemacht und berechnet hatte (Berl. Astr. Jahrb., 1799, S. 141) immer sehr genau ist.\}
\par\Needspace{22\baselineskip}\begin{center}\textls[100]{\{3. Wolfenbüttel.\}}\end{center}\nopagebreak[4]
\noindent\hspace*{\parindent}\{In Wolfenbüttel wurden den 25. August in des Drosten von \textsc{Rodenberg} Pavillon, nahe beim Schlosse, sechzehn Paar correspondirende Sonnenhöhen, und hierauf folgende Feuer-Signale beobachtet:
\HistoricalFoot{XI\textsubscript{1}.}{34}
\par\Needspace{11\baselineskip}\SourceLeaf{271}\HistoricalHead{266}{L}{PRAKTISCHE UND SPHÄRISCHE ASTRONOMIE. VERÖFFENTLICHUNGEN UND BRIEFWECHSEL.}
\begin{center}\small\setlength{\tabcolsep}{3pt}\GaussNewcommand{\arraystretch}{1.15}
\begin{tabular}{c|rrr|rrr|r}
\hline\hline
1803&\multicolumn{3}{c|}{\shortstack{Mittlere Zeit\\auf Seeberg}}&\multicolumn{3}{c|}{\shortstack{Mittlere Zeit\\in Wolfenbüttel}}&\shortstack{Länge in Zeit\\westl. v. Seeberg}\\\hline\hline
25. August&$8^{\mathrm h}$&$59^{\mathrm m}$&$\Bsec{41}7$&$8^{\mathrm h}$&$58^{\mathrm m}$&$\Bsec{54}8$&$\Bsec{46}9$\\
&9&9&$41{,}6$&9&8&$53{,}9$&$47{,}6$\\
&&19&$41{,}5$&&18&$54{,}0$&$47{,}5$\\
&&29&$41{,}8$&&28&$54{,}1$&$47{,}7$\\
&&39&$41{,}9$&&38&$54{,}2$&$47{,}7$\\
&&49&$41{,}9$&&48&$54{,}6$&$47{,}3$\\
&&59&$42{,}1$&&58&$54{,}3$&$47{,}8$\\\hline
\multicolumn{4}{l}{Anzahl d. Sign. 7}&\multicolumn{4}{r}{Mittel\quad$\Bsec{47}{50}$}
\end{tabular}
\end{center}
\noindent welches von Paris östliche Länge $32^{\mathrm m}\Bsec{47}5$ und die Länge von Ferro gibt $28^0\,11'\,\Barc{52}5$. Zehn Meridianhöhen der Sonne in Wolfenbüttel gaben die Polhöhe $52^0\,9'\,29''$. Meine Bestimmung von Wolfenbüttel vom Brocken aus und durch genommene Winkel interpolirt, gibt Breite $52^0\,8'\,44''$, Länge $28^0\,11'\,39''$.\}
\par\endgroup

%% ---- begin parts/braunschweig_II_271b_273.tex (inlined; the line after its last line continues the line that input it)
\par\begingroup
\par\Needspace{11\baselineskip}\hypertarget{orig-native-271-II}{}
\HistoricalHead{266}{L}{PRAKTISCHE UND SPHÄRISCHE ASTRONOMIE. VERÖFFENTLICHUNGEN UND BRIEFWECHSEL.}
\def\Bsec#1#2{#1\mathord{\overset{\mathrm{s}}{,}}#2}
\def\BCeres{\mathord{\tikz[baseline=-.2ex,x=1em,y=1em,line width=.045em]{
  \draw (.40,.47) .. controls (.30,.66) and (.02,.58) .. (.04,.36) .. controls (.06,.20) and (.25,.18) .. (.35,.29);
  \draw (.32,.34)--(.32,-.02);
  \draw (.19,.10)--(.46,.10);}}}
\def\BJuno{\mathord{\tikz[baseline=-.2ex,x=1em,y=1em,line width=.045em]{
  \draw (.23,.72)--(.23,-.04);
  \draw (.05,.63)--(.41,.39) (.05,.39)--(.41,.63);
  \draw (.06,.13)--(.40,.13);}}}
\par\Needspace{7\baselineskip}\begin{center}
[II.]\\[.6em]
[BEOBACHTUNGEN VON PLANETEN.]\\[.7em]
\textsc{Gauss} an \textsc{Olbers}.
\end{center}\nopagebreak[4]
\begin{center}\small
\rule{.94\linewidth}{.35pt}\\
{}[\textsc{Wilhelm Olbers}, Sein Leben und seine Werke, II\textsubscript{1}, 1900, S. 201—202, 234, 236, 251.]\\
\rule{.94\linewidth}{.35pt}
\end{center}
\begin{center}Braunschweig, 7. September 1804. — [Beobachtungen der Ceres.]\end{center}
\noindent . . . . . . . . . . . .\par
\noindent\hspace*{\parindent}Endlich habe ich auch zum erstenmale das Vergnügen gehabt, unsre $\BCeres$ hier in Braunschweig zu beobachten. Den 29. August ging sie 32 Ceti um $11^{\mathrm h}18^{\mathrm m}2^{\mathrm s}$ nach einem Mittel aus 3 gut harmonirenden Beobb. $\Bsec{23}5$ vor und war um $11^{\mathrm h}31^{\mathrm m}11^{\mathrm s}$ um $1'3''$ nördlicher. Daraus finde ich
\begin{center}\small\setlength{\tabcolsep}{6pt}
\begin{tabular}{rlrl}
&&&Differenz von d. Ephem.\\
$11^{\mathrm h}18^{\mathrm m}2^{\mathrm s}$ t. m.&AR app.&$15^0\;0'\,32''$&$-7'\,32''$\\
&Decl. app.&$9^0\,55'\,23''$ austr.&$+4'\;3''$.
\end{tabular}
\end{center}
\par\Needspace{4\baselineskip}\SourceLeaf{272}\HistoricalHead{267}{R}{BEOBACHTUNGEN VON PLANETEN IN BRAUNSCHWEIG.}
\noindent\hspace*{\parindent}. . . . . . Vorgestern habe ich die $\BCeres$ wieder beob[achtet]; allein die Beobb., welche unterbrochen wurden, stimmten schlecht. Nach einer folgte sie
\begin{center}um $11^{\mathrm h}1^{\mathrm m}$ auf 28 Ceti $22^{\mathrm s}$ und ging vor 30 voraus $78^{\mathrm s}$\end{center}
\noindent nach der $2^{\mathrm{ten}}$
\begin{center}um $11^{\mathrm h}16^{\mathrm m}$ auf 28 Ceti $19^{\mathrm s}$ und ging voraus vor $30:81^{\mathrm s}$.\end{center}
\noindent Decl. aus beiden Beobb. im Mittel $10^0\,36'\,52''$. Doch ist diese noch zweifelhafter, da der Declinationsunterschied gerade sehr unvortheilhaft für den Durchmesser des Gesichtsfeldes war. . . . . . .
\par\Needspace{7\baselineskip}\begin{center}Braunschweig, 23. November 1804. — [Beobachtungen der Juno.]\end{center}
\noindent . . . . . . . . . . . .\par
\noindent\hspace*{\parindent}Ich selbst habe die Juno noch am 16., 18., 19. beobachtet und mit dem $\ast$ 8. Grösse, der nördl[ich] folgte, verglichen. Die Beobachtungen sind aber alle nicht sehr zuverlässig, besonders die Declination
\begin{center}\small\setlength{\tabcolsep}{4pt}\GaussNewcommand{\arraystretch}{1.15}
\begin{tabular}{r rrr rrr rrr l}
&\multicolumn{3}{c}{M[ittlere] Z[eit]}&&&&&&&\\
Nov. 16.&$6^{\mathrm h}$&$39^{\mathrm m}$&$56^{\mathrm s}$&$356^0$&$17'$&$58''$&$10^0$&$59'$&$25''$&\\
18.&6&21&6&356&33&56&10&58&41&\\
19.&6&4&43&356&42&47&10&58&34&wohl zu gross
\end{tabular}
\end{center}
\noindent u[nd] nur auf Eine Beobachtung gegründet. . . . . . .
\begin{center}Braunschweig, 7. December 1804. — [Beobachtung der Ceres.]\end{center}
\noindent . . . . . . . . . . . .\par
\noindent\hspace*{\parindent}Ceres habe ich am 4. Dec[ember] gleichfalls beobachtet:
\begin{center}$7^{\mathrm h}10^{\mathrm m}\qquad 2^0\,48'\,9''\qquad 10^0\,57'\,45''.$\end{center}
\noindent Die Ephemeride gibt also die AR $6'$ zu klein, die Decl. $3\tfrac34{}'$ zu gross. . . . .
\begin{center}Braunschweig, 7. December 1804. — [Beobachtung der Juno.]\end{center}
\noindent\hspace*{\parindent}Seit meinem letzten Briefe . . . sind mir noch gar keine auswärtige Beobb. der Juno wieder zugekommen; Ihre vom 18. Nov. und die Seeberger vom 6. Nov. waren also die letzten. Da ich indess wünschte, meinen astronomischen Freunden eine verbesserte Ephemeride mittheilen zu können, so habe ich \HistoricalFoot{}{34\textsuperscript{*}}\HistoricalHead{268}{L}{PRAKTISCHE UND SPHÄRISCHE ASTRONOMIE. VERÖFFENTLICHUNGEN UND BRIEFWECHSEL.}\SourceLeaf{273}am 4. Dec. die $\BJuno$ einmal wieder selbst beobachtet und mit 17 Bode und dem darauf folgenden $\ast$ 7. 8. Grösse wiederholt verglichen. Die Position dieser Sterne habe ich selbst aus der \textit{Hist. Cél.} abgeleitet und damit gefunden:
\begin{center}\small
Dec. 4.\quad $6^{\mathrm h}43^{\mathrm m}$ M. Z.\quad AR $359^0\,42'\,17''$\quad D. $10^0\,16'\,3''$.
\end{center}
\noindent Die Beobachtungen stimmten nicht schlecht, doch fällt der etwanige Fehler in der Grösse des Gesichtsfeldes ganz auf die Declination . . . . . .
\begin{center}Braunschweig, 12. Februar 1805. — [Beobachtungen der Juno.]\end{center}
\noindent . . . . . . . . . . . .\par
\noindent\hspace*{\parindent}Ich selbst habe die Juno nur noch zweimal beobachtet, am 26. Januar und 1. Febr[uar], am letztern Tage eigentlich nur sie gesehen, da 240 Ceti Bode, womit ich sie ein paarmal verglich, zu nördlich stand, um eine brauchbare Position daraus abzuleiten.

Die Beob. vom 26. Januar ist:
\begin{center}$1805\ \text{Jan.}\ 26.\qquad 7^{\mathrm h}1^{\mathrm m}47^{\mathrm s}\qquad 28^0\,43'\,5''\qquad 2^0\,50'\,53''.$\end{center}
\noindent Ich habe diese Beob., die sich auf 5 Vergl[eichungen] mit einem $\ast$ 8. Gr[össe] $17^0\,58'$, $3^0\,1'$ gründet, noch nicht mit den Elementen verglichen. . . . . . .
\par\Needspace{6\baselineskip}\begin{center}\small BEMERKUNGEN.\end{center}\nopagebreak[4]
\begingroup\small
\noindent\hspace*{\parindent}Zu I. — Der bekannte und einflussreiche Direktor der Seeberger Sternwarte v. \textsc{Zach} erhielt vom Könige von Preussen den Auftrag zu einer Gradmessung, die von der bayerischen Grenze über den Seeberg bei Gotha bis nach Westfalen gehen sollte und über die er in der Monatlichen Correspondenz, Jahrgang 1804 berichtet. Anfang August 1803 ging er auf den Brocken, von wo er fast täglich Pulversignale gab, die von anderen Punkten zum Zwecke von Längenbestimmungen beobachtet wurden. Er hatte auch \textsc{Gauss} gebeten, an diesen Beobachtungen teilzunehmen.

Zu II sind Kreismikrometerbeobachtungen von Planeten zusammengestellt, die aus Braunschweig stammen und die \textsc{Gauss} selbst nicht veröffentlicht hat.
\nopagebreak[4]\begin{flushright}\textsc{Brendel}.\end{flushright}
\endgroup
\nopagebreak[4]\begin{center}\rule{.24\linewidth}{.5pt}\end{center}
\par\endgroup

%% ---- begin parts/goettingen_1_4_274_276a.tex (inlined; the line after its last line continues the line that input it)
\par\begingroup\NoSourceHead\par\Needspace{13\baselineskip}\SourceLeaf{274}
%% ---- begin parts/goettingen_symbols.tex (inlined; the line after its last line continues the line that input it)
\providecommand{\ObsSec}[2]{#1\mathord{\overset{\mathrm{s}}{,}}#2}
\providecommand{\ObsArc}[2]{#1\mathord{\overset{\prime\prime}{,}}#2}
\providecommand{\ObsJupiter}{\mathord{\tikz[baseline=-.1ex,x=1em,y=1em,line width=.045em]{
  \draw (.02,.48) .. controls (.04,.70) and (.33,.69) .. (.31,.46) .. controls (.29,.29) and (.14,.19) .. (.02,.13)--(.49,.13);
  \draw (.37,.64)--(.37,-.06);}}}
\providecommand{\ObsVesta}{\mathord{\tikz[baseline=-.1ex,x=1em,y=1em,line width=.045em]{
  \draw (.04,.02) rectangle (.40,.38);
  \draw (.22,.38)--(.22,.48) (.12,.63)--(.22,.48)--(.32,.63);}}}

\begin{center}
{\large [VERSCHIEDENE BEOBACHTUNGEN\\IN GÖTTINGEN.]}\\[1em]
NACHLASS, VERÖFFENTLICHUNGEN UND\\BRIEFWECHSEL.
\end{center}\nopagebreak[4]
\begin{center}\small
\rule{.92\linewidth}{.35pt}\\
Tagebuch der astronomischen Beobachtungen auf der königl. Sternwarte zu Göttingen.\\
{}[Erster Band; Angefangen] November 1808.\\
\rule{.92\linewidth}{.35pt}
\end{center}
\noindent [1. Seite] 12, 1808 December 18.

\{Austritt des I. $\ObsJupiter$-Trabanten, beobachtet von Herrn Prof[essor] \textsc{Gauss} mit 10 f. Reflector, schwächste Vergr.
\begin{center}\small\setlength{\tabcolsep}{3pt}
\begin{tabular}{l lrrr}
\raisebox{-.5\normalbaselineskip}{um $22^{\mathrm h}29^{\mathrm m}58^{\mathrm s}$ nach Shelton\}\textsuperscript{[*)]} ist in}&Sternzeit&$22^{\mathrm h}$&$31^{\mathrm m}$&$\ObsSec80$\\
&Mittl. Zeit&4&42&$44{,}7$\textsuperscript{[**)]}.
\end{tabular}
\end{center}
\begingroup\GaussNewcommand{\thefootnote}{[*)}\footnotetext{\textsc{Hardings} Handschrift.]}\endgroup
\begingroup\GaussNewcommand{\thefootnote}{[**)}\footnotetext{\textsc{Gauss}’ Handschrift.]}\endgroup
\noindent [2. Seite] 55, 1809 September 4.

Der Eintritt von $\lambda$ Geminorum geschah unter dem Horizont; der Austritt wurde beobachtet am dunkeln aber sichtbaren Mondsrande
\begin{center}\small\setlength{\tabcolsep}{3pt}\GaussNewcommand{\arraystretch}{1.2}
\begin{tabular}{l r|l}
von Herrn Dr. \textsc{Schumacher} mit&&also in $\ast$-Zeit $(1^{\mathrm m}\ObsSec{47}{18}+\text{Uhrzeit})$\\
\quad Short&$0^{\mathrm h}28^{\mathrm m}\ObsSec{13}3$&$0^{\mathrm h}30^{\mathrm m}\ObsSec0{48}=13^{\mathrm h}35^{\mathrm m}\ObsSec86$ M. Z.\\
von mir mit Herschel&$28\;13{,}5$&$30\;0{,}68=13\;35\;8{,}8$\\
von Herrn Professor \textsc{Harding}&&\\
\quad mit gr. Dollond&$28\;14{,}0$&$30\;1{,}18=13\;35\;9{,}3$.
\end{tabular}
\end{center}
\noindent\hspace*{\parindent}Sehr gute Beobachtung\textsuperscript{[***)]}.
\begingroup\GaussNewcommand{\thefootnote}{[***)}\footnotetext{Vgl. auch Brief von \textsc{Gauss} an \textsc{Olbers} vom 12. September 1809 und an \textsc{Bessel} vom gleichen Tage.]}\endgroup
\par\Needspace{4\baselineskip}\SourceLeaf{275}\HistoricalHead{270}{L}{PRAKTISCHE UND SPHÄRISCHE ASTRONOMIE. NACHLASS.}
\noindent [3. Seite] 58, 1809 October 3.

Bei zieml[ich] heitrer Luft, wiewohl späterhin ein starker Nebel sich verbreitete, wurde die Vesta viermal mit einem Sterne der \textit{Histoire Céleste} $a$, p. 253, 1797 Febr. 17
\begin{center}\begin{tabular}{c|c|c|c|c}
8&$6^{\mathrm h}56^{\mathrm m}\ObsSec{33}5$&$6^{\mathrm h}57^{\mathrm m}\ObsSec24$&—&$28^0\,57'\,20''$
\end{tabular}\end{center}
\noindent verglichen; ein anderer anonymer Stern, $b$, [der] etwa $15'$ nördlicher stehen mochte, wurde mitbeobachtet. Vesta hatte die 8. Grösse
\begin{center}\small\setlength{\tabcolsep}{3pt}\GaussNewcommand{\arraystretch}{1.2}
\begin{tabular}{r r l|r r|r r}
\multicolumn{3}{c}{$\ObsVesta$}&\multicolumn{2}{c}{$a$}&\multicolumn{2}{c}{$b$}\\\hline
$2^{\mathrm h}\;1^{\mathrm m}53^{\mathrm s}$&$4^{\mathrm m}37^{\mathrm s}$&S[üdl.]&$4^{\mathrm m}47^{\mathrm s}\mathord{:}\mathord{:}\mathord{:}$&$7^{\mathrm m}25^{\mathrm s}$&$6^{\mathrm m}\;\ObsSec55$&$8^{\mathrm m}\ObsSec{53}5$\\
$13\quad2$&$16\quad1$&&$15\quad50$&$18\quad50{,}5$&$17\quad51$&$19\quad38$\\
$29\quad19$&$30\quad36$&S&$32\quad16$&$33\quad17$&$32\quad41$&$35\quad38$\\
$40\quad25{,}5$&$43\quad23$&&$43\quad14$&$46\quad11$&$44\quad52$&$47\quad21$\\
$55\quad11$&$56\quad53{,}5$&N&$57\quad52$&$59\quad46$&—&—
\end{tabular}
\end{center}
\noindent Reduction des Sterns $a$ aus der \textit{Histoire Céleste} . . . $[\alpha]$ appar. $104^0\,29'\,\ObsArc3{82}$ $[\delta\ \text{app.}]$ $19^0\,50'\,\ObsArc{17}{22}$.
\begin{center}\small
\begin{minipage}[t]{.49\linewidth}\centering
Es ging also $\ObsVesta$ dem $a$ vor:\\[.4em]
$\left.\begin{array}{lrrr}
\text{Uhrzeit}&2^{\mathrm h}&28^{\mathrm m}&\ObsSec{12}9\\
\ast\ \mathrm Z.&2&33&16{,}9\\
\mathrm{M.\ Z.}&13&44&3
\end{array}\right\}\ \text{um}\ 2^{\mathrm m}\ObsSec{48}5$\\[.5em]
$[\alpha=]\ 103^0\,46'\,\ObsArc{56}3$
\end{minipage}\hfill
\begin{minipage}[t]{.49\linewidth}\centering
und war nördlicher als $a$:\\[.4em]
Uhrzeit $2^{\mathrm h}42^{\mathrm m}\ObsSec{59}9:$ [um] $\ObsArc{54}1$\\[3.3em]
$[\delta=]\ 19^0\,51'\,\ObsArc{11}3$.
\end{minipage}
\end{center}
\noindent\hspace*{\parindent}Nach der ersten Beob. der Stern $b$ $16'12''$ N[ördlich] von der $\ObsVesta$; nach 2. und 4. [Beobachtung] folgt $b$ $1^{\mathrm m}\ObsSec{24}1$ dem $a$.
\medskip\noindent [4. Seite] 60, 1809 October 4.

Vergleichung der Vesta mit dem Stern $a$ von gestern
\begin{center}\small\setlength{\tabcolsep}{3pt}\GaussNewcommand{\arraystretch}{1.2}
\begin{tabular}{r r l|r r l}
\multicolumn{3}{c}{$\ObsVesta$}&\multicolumn{2}{c}{$a$}&\\\cline{1-5}
$1^{\mathrm h}55^{\mathrm m}23^{\mathrm s}$&$58^{\mathrm m}20^{\mathrm s}$&N[ördlich]&$57^{\mathrm m}13^{\mathrm s}$&$60^{\mathrm m}10^{\mathrm s}$&\\
$2\quad2\quad8$&$2\quad49$&&$3\quad55$&$4\quad43$&\\
$6\quad30$&$9\quad29$&&$8\quad20$&$11\quad18{,}5$&\\
$15\quad48$&$16\quad43$&S&$17\quad40$&$18\quad30$&\\
$30\quad16$&$32\quad19$&N&$32\quad4$&$34\quad11$&[Beob.] Dr. \textsc{Schumacher}.
\end{tabular}
\end{center}
\par\Needspace{14\baselineskip}\SourceLeaf{276}\HistoricalHead{271}{R}{VERSCHIEDENE BEOBACHTUNGEN IN GÖTTINGEN.}
\begin{center}\small
\begin{minipage}[t]{.49\linewidth}\centering
Also $\ObsVesta$ geht $a$ vor\\[.4em]
\setlength{\tabcolsep}{2pt}\begin{tabular}{lrrrl}
Uhrzeit&$2^{\mathrm h}$&$2^{\mathrm m}$&$\ObsSec{25}5$&[um] $1^{\mathrm m}\ObsSec{49}9$\\
$\ast$ Zeit&2&7&$32{,}0$&\\
M. Z.&13&14&27&
\end{tabular}\\[.5em]
$[\alpha=]\ 104^0\,1'\,\ObsArc{35}6$
\end{minipage}\hfill
\begin{minipage}[t]{.49\linewidth}\centering
$\ObsVesta$ ist nördlicher als $a$:\\[.4em]
\setlength{\tabcolsep}{2pt}\begin{tabular}{lrrrl}
{}[Uhrzeit]&$2^{\mathrm h}$&$9^{\mathrm m}$&$\ObsSec{22}0$&[um] $\ObsArc{11}7$\\
{}[$\ast$ Zeit]&2&14&$28{,}5$&
\end{tabular}\\[1.7em]
$[\delta=]\ 19^0\,50'\,\ObsArc{28}9$
\end{minipage}
\end{center}
\noindent\hspace*{\parindent}Mira Ceti heute Abend 5. 6. Grösse.
\par\endgroup

%% ---- begin parts/goettingen_5_9_276b_277a.tex (inlined; the line after its last line continues the line that input it)
\par\begingroup
%% ---- begin parts/goettingen_symbols.tex (inlined; the line after its last line continues the line that input it)
\providecommand{\ObsSec}[2]{#1\mathord{\overset{\mathrm{s}}{,}}#2}
\providecommand{\ObsArc}[2]{#1\mathord{\overset{\prime\prime}{,}}#2}
\providecommand{\ObsJupiter}{\mathord{\tikz[baseline=-.1ex,x=1em,y=1em,line width=.045em]{
  \draw (.02,.48) .. controls (.04,.70) and (.33,.69) .. (.31,.46) .. controls (.29,.29) and (.14,.19) .. (.02,.13)--(.49,.13);
  \draw (.37,.64)--(.37,-.06);}}}
\providecommand{\ObsVesta}{\mathord{\tikz[baseline=-.1ex,x=1em,y=1em,line width=.045em]{
  \draw (.04,.02) rectangle (.40,.38);
  \draw (.22,.38)--(.22,.48) (.12,.63)--(.22,.48)--(.32,.63);}}}

\par\Needspace{11\baselineskip}\hypertarget{orig-native-276-5}{}
\HistoricalHead{271}{R}{VERSCHIEDENE BEOBACHTUNGEN IN GÖTTINGEN.}
\def\ObsMoon{\mathord{\tikz[baseline=-.1ex,x=1em,y=1em,line width=.04em]{
  \draw (.42,.69) .. controls (-.06,.68) and (-.06,.05) .. (.42,.04);
  \draw (.42,.69) .. controls (.10,.59) and (.10,.14) .. (.42,.04);}}}
\def\ObsCeresR{\mathord{\tikz[baseline=-.1ex,x=1em,y=1em,line width=.045em]{
  \draw (.10,.52) .. controls (.22,.76) and (.47,.64) .. (.44,.43) .. controls (.42,.25) and (.23,.22) .. (.13,.33);
  \draw (.19,.34)--(.19,-.05);
  \draw (.05,.10)--(.33,.10);}}}
\noindent [5. Seite] 98, 1810 August 23.

\{Austritt Nr. 130 Tauri Flamst. am dunkeln $\ObsMoon$-Rande
\begin{center}\begin{tabular}{rrrll}
$23^{\mathrm h}$&$32^{\mathrm m}$&$\ObsSec{37}5$&\textsc{Gauss}&10 f. Herschel\\
&32&$37{,}8$&\textsc{Harding}&5 f. Geffken
\end{tabular}\end{center}
\noindent bei völlig heiterm Himmel. Sehr gute Beob.

\par\Needspace{21\baselineskip}Beim Eintritt am hellen $\ObsMoon$-Rande zitterte der $\ObsMoon$ zu sehr in den Dünsten des Horizonts, so dass der Stern kurz vor dem Eintritte unsichtbar ward.
\begin{center}\begin{tabular}{rr rrr l}
Wahrer Austritt in $\ast$ Zeit&$=$&$23^{\mathrm h}$&$37^{\mathrm m}$&$\ObsSec{45}{36}$&[G]\\
Mittl. Zeit&$=$&13&31&$10{,}46$&G\\
&&&&$10{,}8$&H\}\textsuperscript{[*)]}.
\end{tabular}\end{center}
\medskip\noindent [6. Seite] 109, 1810 September 18.
\begin{center}\small\setlength{\tabcolsep}{3pt}
\begin{tabular}{lrll}
\{Eintritt $\alpha$ Tauri am hellen $\ObsMoon$-Rande&$22^{\mathrm h}19^{\mathrm m}\ObsSec{25}7$&H[\textsc{arding}]&5 f. Reflect.\\
&$26{,}2$&G[\textsc{auss}]&10 f. Reflect.
\end{tabular}
\end{center}
\noindent\hspace*{\parindent}Austritt $\alpha$ Tauri am dunkeln $\ObsMoon$-Rande $23^{\mathrm h}14^{\mathrm m}\ObsSec{49}0$ G. und H.\}\textsuperscript{[*)]}.
\begin{center}\small\setlength{\arraycolsep}{3pt}
$\begin{array}{lrrrl}
\text{Sternzeit Eintritt}&22^{\mathrm h}&25^{\mathrm m}&\ObsSec{41}{07}&\text{\textsc{Harding}}\\
&&25&41{,}37&\text{\textsc{Gerling}}\\
&&25&41{,}57&\text{\textsc{Gauss}}\\
\hfill\text{Austritt}&23&21&4{,}51&\mathrm{H.\ G.\ G.}
\end{array}\quad
\left.\begin{array}{rrr}
10^{\mathrm h}&37^{\mathrm m}&\ObsSec43\\
&&4{,}6\\
&&4{,}8\\
11&32&18{,}7
\end{array}\right\}\begin{array}{l}
\text{\textsuperscript{[**)]}}\\
\mathrm{M.\ Z.}\\
\phantom{\mathrm{M.\ Z.}}\\
\phantom{\mathrm{M.\ Z.}}
\end{array}$
\end{center}
\begingroup\GaussNewcommand{\thefootnote}{[*)}\footnotetext{\textsc{Harding}’s Handschrift.]}\endgroup
\begingroup\GaussNewcommand{\thefootnote}{[**)}\footnotetext{\textsc{Gauss}’ Handschrift.]}\endgroup
\medskip\noindent [7. Seite] 126, 1811 Febr. 21.

Heute Abends wurde Ceres zweimal mit zwei Sternen der \textit{Hist. Cél.} verglichen, die dort pag. 65 so beobachtet sind:
\par\Needspace{10\baselineskip}\SourceLeaf{277}\HistoricalHead{272}{L}{PRAKTISCHE UND SPHÄRISCHE ASTRONOMIE. NACHLASS UND BRIEFWECHSEL.}
\begin{center}\small\setlength{\tabcolsep}{4pt}
\begin{tabular}{lr|c|c|rrr|c|rrr|}
1794 April 25&7&$a$&—&$10^{\mathrm h}$&$28^{\mathrm m}$&$\ObsSec{45}3$&$29'16''$&$22^0$&$3'$&$25''$\\
&9&$b$&&&29&$50{,}5$&&22&5&5
\end{tabular}.
\end{center}
\noindent Meine Beobachtungen waren folgende:
\begin{center}\small\setlength{\tabcolsep}{5pt}
\begin{tabular}{rr|rr|rr|}
\multicolumn{2}{c}{$a$}&\multicolumn{2}{c}{$\ObsCeresR$}&\multicolumn{2}{c}{$b$}\\
$5^{\mathrm h}47^{\mathrm m}21^{\mathrm s}$&$50^{\mathrm m}7^{\mathrm s}$&$5^{\mathrm h}48^{\mathrm m}30^{\mathrm s}$&$56^{\mathrm m}56^{\mathrm s}$&$48^{\mathrm m}24^{\mathrm s}$&$51^{\mathrm m}\ObsSec{14}8$\\
$51\quad58$&$55\quad4$&$52\quad55$&$56\quad5$&$53\quad8$&$56\quad6$
\end{tabular}.
\end{center}
\par\Needspace{20\baselineskip}\medskip\noindent [8. Seite] 127, 1811 März 1\textsuperscript{[*)]}.

Der Austritt des $\alpha$ Tauri hinterm hellen Mondsrande
\begin{center}\begin{tabular}{l lrrr}
$8^{\mathrm h}17^{\mathrm m}15^{\mathrm s}$ Uhrzeit&Sternzeit&$8^{\mathrm h}$&$22^{\mathrm m}$&$\ObsSec{19}{89}$\\
&M. Z.&9&47&$16{,}4$.
\end{tabular}\end{center}
\medskip\noindent [9. Seite] 127, 1811 März 7.\textsuperscript{[*)]}.
\begin{center}\small\setlength{\tabcolsep}{4pt}\GaussNewcommand{\arraystretch}{1.2}
\begin{tabular}{l|l|r|r|}
Eintritt o Leonis am&&Sternzeit&M. Z.\\
\quad dunkeln Rande&$10^{\mathrm h}36^{\mathrm m}41^{\mathrm s}$&$10^{\mathrm h}41^{\mathrm m}\ObsSec{45}{52}$&$11^{\mathrm h}42^{\mathrm m}\ObsSec{43}8$\\
Austritt&$11\quad47\quad7$ vielleicht $1^{\mathrm s}$ zu spät&$11\quad52\quad11{,}52$&$12\quad52\quad58{,}2$
\end{tabular}
\end{center}
\begingroup\GaussNewcommand{\thefootnote}{[*)}\footnotetext{Vgl. auch Brief von \textsc{Gauss} an \textsc{Schumacher} vom 10. März 1811 und an \textsc{Olbers} vom 12. März 1811; der letztere wurde erst 1921 in einem Buche der Kiewer Sternwartenbibliothek aufgefunden und von \textsc{Grawe} im Jahresbericht der Neurussischen Naturforschenden Gesellschaft 1921 veröffentlicht; er wird auch in diesem Bande in der Abteilung Varia abgedruckt werden.]}\endgroup
\par\endgroup

%% ---- begin parts/goettingen_10_13_277b_280a.tex (inlined; the line after its last line continues the line that input it)
\par\begingroup
%% ---- begin parts/goettingen_symbols.tex (inlined; the line after its last line continues the line that input it)
\providecommand{\ObsSec}[2]{#1\mathord{\overset{\mathrm{s}}{,}}#2}
\providecommand{\ObsArc}[2]{#1\mathord{\overset{\prime\prime}{,}}#2}
\providecommand{\ObsJupiter}{\mathord{\tikz[baseline=-.1ex,x=1em,y=1em,line width=.045em]{
  \draw (.02,.48) .. controls (.04,.70) and (.33,.69) .. (.31,.46) .. controls (.29,.29) and (.14,.19) .. (.02,.13)--(.49,.13);
  \draw (.37,.64)--(.37,-.06);}}}
\providecommand{\ObsVesta}{\mathord{\tikz[baseline=-.1ex,x=1em,y=1em,line width=.045em]{
  \draw (.04,.02) rectangle (.40,.38);
  \draw (.22,.38)--(.22,.48) (.12,.63)--(.22,.48)--(.32,.63);}}}

\def\ObsJuno{\mathord{\tikz[baseline=-.2ex,x=1em,y=1em,line width=.045em]{
  \draw (.23,.72)--(.23,-.04);
  \draw (.05,.63)--(.41,.39) (.05,.39)--(.41,.63);
  \draw (.06,.13)--(.40,.13);}}}
\par\Needspace{11\baselineskip}\hypertarget{orig-native-277-10}{}
\HistoricalHead{272}{L}{PRAKTISCHE UND SPHÄRISCHE ASTRONOMIE. NACHLASS UND BRIEFWECHSEL.}
\noindent [10. Seite] 134, 1811 Mai 11.

Heute Abend bei sehr heiterm Himmel wurde die Vesta aufgesucht: ein Stern 7. Gr[össe] $1^0$ östlich von dem Platze, der von Herrn Prof[essor] \textsc{Harding} berechneten Ephemeride wurde dafür angenommen und mit vier Sternen der \textit{Hist. Cél.} verglichen, die pag. 346 so vorkommen:
\begin{center}\begin{tabular}{c|rrr|rrr}
$a$&$16^{\mathrm h}$&$21^{\mathrm m}$&$\ObsSec{14}{21}$&$60^0$&$46'$&$38''$\\
$b$&16&22&$15\;60$&61&8&58\\
$c$&16&22&$35\;90$&60&54&48\\
$d$&16&26&$37\;89$&60&14&24
\end{tabular}\end{center}
\begin{center}\fontsize{9}{11}\selectfont\setlength{\tabcolsep}{2pt}
\begin{tabular}{rr|rr|rr|rr|rr}
\multicolumn{2}{c}{$a$}&\multicolumn{2}{c}{$b$}&\multicolumn{2}{c}{$c$}&\multicolumn{2}{c}{$\ObsVesta$}&\multicolumn{2}{c}{$d$}\\
$1^{\mathrm h}16^{\mathrm m}26^{\mathrm s}$&—&$16^{\mathrm m}49^{\mathrm s}$&$19^{\mathrm m}24^{\mathrm s}$&$17^{\mathrm m}16^{\mathrm s}$&$19^{\mathrm m}39^{\mathrm s}$&$21^{\mathrm m}22^{\mathrm s}$&$23^{\mathrm m}41^{\mathrm s}$&&\\
&&$28\quad32$&$29\quad28$&&&$32\quad21{,}5$&$34\quad27$&&\\
&&&&&&$49\quad25$&$50\quad22$&$50^{\mathrm m}25^{\mathrm s}$&$52^{\mathrm m}30^{\mathrm s}$
\end{tabular}\end{center}
\par\Needspace{4\baselineskip}\SourceLeaf{278}\HistoricalHead{273}{R}{VERSCHIEDENE BEOBACHTUNGEN IN GÖTTINGEN.}
\noindent Hieraus beiläufig
\begin{center}\begin{tabular}{r lrrr}
$\ObsVesta\;10^{\mathrm h}13^{\mathrm m}$ M. Z.:&AR&$246^0$&$49'$&$21''$\\
&D&12&29&8.
\end{tabular}\end{center}
\par\Needspace{22\baselineskip}\medskip\noindent [11. Seite] 165, 1812 Febr. 8.

\{Von Mira Ceti hatte Herr Professor \textsc{Gauss} diesen Abend mit seinem Cometensucher gar keine Spur finden können\}\textsuperscript{[*)]}.
\par\medskip\noindent [12. Seite] 176, 1812 Juni 3.

Heute Abend bestätigte sich, dass der am 1. Juni für Juno gehaltene Stern bloss ein Fixstern gewesen sei, was schon am 2. Juni bemerkt war. Jedoch glaube ich die Juno heute Abend wirklich erkannt zu haben, da die Configuration der Sterne sich geändert hatte. Hienach nehme ich folgende geschätzte Positionen der Juno an:
\begin{center}\begin{tabular}{lr rrrr}
Jun.&1.&$283^0$&$17'$&$-4^0$&$54'$\\
&2.&283&8&$-4$&52\\
&3.&282&59&$-4$&50.
\end{tabular}\end{center}
\noindent\hspace*{\parindent}Die Ephemeride gibt also die Rectasc[ension] $14'$ zu klein und die Declination gut oder eine Kleinigkeit zu weit nördlich.

Was aus dem am 5. Mai gesehenen und nachher vermissten Sterne\textsuperscript{[**)]}, welcher $16'$ nördl[ich] und in einer ein Paar Min. grössern Rectascension stand, geworden sei, weiss ich nicht zu erklären.
\begingroup\GaussNewcommand{\thefootnote}{[*)}\footnotetext{\textsc{Hardings} Handschrift.]}\endgroup
\begingroup\GaussNewcommand{\thefootnote}{[**)}\footnotetext{Unter dem 5. Mai findet sich die Zeichnung einer] Karte zur Aufsuchung der Juno[, wo der später vermisste Stern durch grüne Farbe gekennzeichnet ist.]}\endgroup
\begin{center}\small
\rule{.81\textwidth}{.35pt}\\[.2em]
Monatliche Correspondenz, Band XXIII, S. 510—511, 1811 Mai.\\[-.2em]
\rule{.81\textwidth}{.35pt}
\end{center}
\par\Needspace{7\baselineskip}\begin{center}
[13.]\quad Auszug aus zwei Schreiben des Herrn Professor \textsc{Gauss}.\\[.4em]
Göttingen, am 25. Apr. u. 12. Mai 1811.
\end{center}\nopagebreak[4]
\noindent\hspace*{\parindent}\mbox{. . . . . .} Am 22. April war ich so glücklich, die Juno wirklich aufzufinden und ein Paarmal zu beobachten; am 23. fand ich nur eben Gelegenheit, die Richtigkeit meiner Vermuthung zu bestätigen; allein gestern sind wieder ein Paar Beobachtungen gelungen. Juno hat kaum die zehnte Grösse. \HistoricalFoot{XI\textsubscript{1}.}{35}\HistoricalHead{274}{L}{PRAKTISCHE UND SPHÄRISCHE ASTRONOMIE. BRIEFWECHSEL.}\SourceLeaf{279}Am 27. März hatte ich auch gewiss die Juno gesehen. Hier meine Beobachtungen:
\begin{center}\GaussNewcommand{\arraystretch}{1.15}
\begin{tabular}{lr|rrr|rrr|rrr}
\hline\hline
\multicolumn{2}{c|}{1811}&\multicolumn{3}{c|}{Mittl. Z.}&\multicolumn{3}{c|}{AR. $\ObsJuno$}&\multicolumn{3}{c}{Südl. Decl.}\\\hline\hline
April&22&$9^{\mathrm h}$&$51^{\mathrm m}$&$35^{\mathrm s}$&$216^0$&$41'$&$50''$&$0^0$&$58'$&$16''$\\
&24&10&32&55&216&17&59&0&46&50
\end{tabular}\end{center}
\noindent\hspace*{\parindent}\textsc{Bodens} Ephemeride gibt also die gerade Aufsteigung jetzt um 7 Minuten zu gross, die Declinationen aber gut. Meine beobachteten Declinationen sind nicht ganz genau, da die Sterne nicht bequem standen. Heute Abend kommt Juno bis auf $1'$ einem Stern neunter Grösse nahe, der nicht in der \textit{Histoire céleste} steht und den ich Sie zu bestimmen bitte, da ich vielleicht heute Abend die Juno damit vergleiche. Seine scheinbare Stellung, so gut ich sie habe bestimmen können, ist:
\par\nobreak\smallskip{\centering
AR. $216^0\,6'\,59''$.\quad Decl. austr. $0^0\,38'\,39''$.
\par}
\noindent Nahe dabei steht ein Stern der \textit{Histoire céleste}, dessen Bestimmung ich ebenfalls wünschte
\par\nobreak\smallskip{\centering
AR. $216^0\,16'\,52''$.\quad Decl. austr. $0^0\,34'\,45''$.
\par}
\noindent\hspace*{\parindent}\mbox{. . . . . .} Seit meinem letzten Brief habe ich noch folgende Beobachtungen der Juno gemacht:
\begin{center}\GaussNewcommand{\arraystretch}{1.15}
\begin{tabular}{lr|rrr|rrr|rrr}
\hline\hline
\multicolumn{2}{c|}{1811}&\multicolumn{3}{c|}{Mittl. Z.}&\multicolumn{3}{c|}{Ger. Aufst.}&\multicolumn{3}{c}{Decl. austr.}\\\hline\hline
April&25&$10^{\mathrm h}$&$19^{\mathrm m}$&$22^{\mathrm s}$&$216^0$&$6'$&$\ObsArc36$&$0^0$&$40'$&$\ObsArc36$\\
&26&10&17&30&215&54&$7{,}3$&0&33&$51{,}5$
\end{tabular}\end{center}
\noindent\hspace*{\parindent}Bisher hat es mir an Zeit gefehlt, Resultate daraus zu ziehen. Da die hiesigen Beobachtungen dieses Jahr vielleicht die einzigen sind, so würde es mir äusserst wichtig sein, die Position der verglichenen Sterne möglichst genau zu haben, besonders der zwei Ihnen schon das letztemal angezeigten, auf die sich die beiden letzten Declinationen gründen\textsuperscript{*)}.
\begingroup\GaussNewcommand{\thefootnote}{*)}\footnotetext{Aus viertägigen am Passagen-Instrument und Quadranten gemachten Beobachtungen erhielt ich für den 19. Mai 1811 die scheinb. Position dieser Sterne:
\begin{center}\setlength{\tabcolsep}{3pt}
\begin{tabular}{llllll|lllll}
Nr.&I&AR.&$216^0$&$6'$&$\ObsArc{48}3$&Decl.&austr.&$0^0$&$38'$&$\ObsArc{13}0$\\
»&II&»&216&16&$48{,}5$&»&»&0&34&$21{,}6$.
\end{tabular}\end{center}
\noindent\hspace*{\parindent}Wir sind neugierig zu erfahren, ob noch irgend ein anderer Astronom die Juno beobachtet haben wird. Am hiesigen lichtstarken Passagen-Instrument war sie nicht ein einzigesmal sichtbar, auch wenn die Fäden ganz unerleuchtet blieben.\quad v. \textsc{L[indenau]}.}\endgroup
\par\Needspace{4\baselineskip}\SourceLeaf{280}\HistoricalHead{275}{R}{VERSCHIEDENE BEOBACHTUNGEN IN GÖTTINGEN.}
\noindent\hspace*{\parindent}Den Cometen habe ich wegen Mondschein und schlechtem Wetter gar nicht suchen können. Gestern aber habe ich die Vesta beobachtet, aber nur flüchtig so eben reducirt:
\begin{center}
1811 Mai 11.\quad $10^{\mathrm h}13^{\mathrm m}$ M. Z.\quad $246^0\,49'$ AR.\quad $12^0\,29'$ süd. Ab.
\end{center}
\noindent\textsc{Hardings} Ephemeride weicht also $1^0\,18'$, die von \textsc{Bode} nur $22'$ in AR. ab. Der Planet ist übrigens leicht zu sehen, denn er hat 6.—7. Grösse.
\par\endgroup

%% ---- begin parts/goettingen_14_20_280b_283a.tex (inlined; the line after its last line continues the line that input it)
\par\begingroup
%% ---- begin parts/goettingen_symbols.tex (inlined; the line after its last line continues the line that input it)
\providecommand{\ObsSec}[2]{#1\mathord{\overset{\mathrm{s}}{,}}#2}
\providecommand{\ObsArc}[2]{#1\mathord{\overset{\prime\prime}{,}}#2}
\providecommand{\ObsJupiter}{\mathord{\tikz[baseline=-.1ex,x=1em,y=1em,line width=.045em]{
  \draw (.02,.48) .. controls (.04,.70) and (.33,.69) .. (.31,.46) .. controls (.29,.29) and (.14,.19) .. (.02,.13)--(.49,.13);
  \draw (.37,.64)--(.37,-.06);}}}
\providecommand{\ObsVesta}{\mathord{\tikz[baseline=-.1ex,x=1em,y=1em,line width=.045em]{
  \draw (.04,.02) rectangle (.40,.38);
  \draw (.22,.38)--(.22,.48) (.12,.63)--(.22,.48)--(.32,.63);}}}

\par\Needspace{11\baselineskip}\hypertarget{orig-native-280-14}{}
\HistoricalHead{275}{R}{VERSCHIEDENE BEOBACHTUNGEN IN GÖTTINGEN.}
\begin{center}[14.]\quad \textsc{Gauss} an \textsc{Encke}, Göttingen, 1. December 1816.\end{center}\nopagebreak[4]
\noindent\hspace*{\parindent}\mbox{. . . . . .} Auf Ihren Aufsatz\textsuperscript{[*)]}\begingroup\GaussNewcommand{\thefootnote}{[*)}\footnotetext{\textsc{Lindemann} und \textsc{Bohnenberger}, Zeitschrift für Astronomie, Bd. II, S. 377 (1816).]}\endgroup{} über den Cometen von 1812 freue ich mich im Voraus. Ich habe im Tagebuch [der Sternwarte] nachgesehen; viel wird es nicht sein, was Sie werden gebrauchen können. Ich habe ihn nur eine Nacht beobachtet, am 8. Sept. [1812] um $2^{\mathrm h}45^{\mathrm m}$ Sternzeit, wo ich ihn mit zwei Sternen der \textit{Hist. céleste}
\begin{center}\begin{tabular}{llrrr}
A.&p. 52&$8^{\mathrm h}$&$31^{\mathrm m}$&$\ObsSec{52}5$\\
B.&p. 216&$8^{\mathrm h}$&$33^{\mathrm m}$&$\ObsSec8{5}$
\end{tabular}\end{center}
\noindent verglichen habe:
\begin{center}\begin{tabular}{llllrr}
auf A&folgte&der&Comet&$4^{\mathrm m}$&$\ObsSec4{375}$\\
» B&»&»&»&$3^{\mathrm m}$&$\ObsSec9{75}$;
\end{tabular}\end{center}
\noindent den Declinationsunterschied habe ich noch nicht berechnet\textsuperscript{[**)]}\begingroup\GaussNewcommand{\thefootnote}{[**)}\footnotetext{Im \textit{Tagebuch der Sternwarte}, II. Bd., S. 1, ist das Beobachtungsresultat wie folgt angegeben:]
\par\nobreak\smallskip{\centering\begin{tabular}[b]{llrrr}
$2^{\mathrm h}44^{\mathrm m}\ObsSec{49}9$ Sternzeit&AR.&$129^0$&$12'$&$\ObsArc{30}5$\\
&Decl.&14&54&$42{,}1$.
\end{tabular}\par}}\endgroup. Wollen Sie gefälligst die scheinbaren Positionen dieser Sterne reduciren, so will ich hernach die Cometenörter mit Rücksicht auf den Werth jeder Vergleichung Ihnen genau bestimmen. Hr. Professor \textsc{Harding} hat den Cometen am 13. und 14. September mit dem kleinen Dollond beobachtet. Leider habe ich das Heft meiner Beob[achtungen], worin dessen Gesichtsfeld bestimmt ist, und welches
\HistoricalFoot{}{35\textsuperscript{*}}\HistoricalHead{276}{L}{PRAKTISCHE UND SPHÄRISCHE ASTRONOMIE. BRIEFWECHSEL.}\SourceLeaf{281}bei meinem Umzuge verkramt ist, noch nicht wieder auffinden können. Wollen Sie indessen vorläufig die Sterne reduciren, so will ich demnächst jene Beobachtungen auch berechnen. Leider wimmeln sie nur von Schreibfehlern, die zum Theil durch Conjecturen werden herausgebracht werden müssen.\ \mbox{. . .}

\noindent [Folgen Mittheilungen über \textsc{Hardings} Beobachtungen.]
\par\Needspace{7\baselineskip}\begin{center}[15.]\quad \textsc{Gauss} an \textsc{Encke}, Göttingen, 3. März 1817.\end{center}\nopagebreak[4]
\noindent\hspace*{\parindent}\mbox{. . . . . .} Die Reduction der hiesigen Cometenbeobachtungen von 1812 werden Sie bereits vor längerer Zeit von Hrn. von \textsc{Lindenau} erhalten haben\textsuperscript{[*)]}.\ \mbox{. . . . . .}
\begingroup\GaussNewcommand{\thefootnote}{[*)}\footnotetext{Die betreffende anscheinend briefliche Mitteilung an v. \textsc{Lindenau} ist nicht vorhanden; die Beobachtungen (vgl. den vorigen Brief) sind nicht veröffentlicht.]}\endgroup
\par\Needspace{7\baselineskip}\begin{center}[16.]\quad \textsc{Gauss} an \textsc{Gerling}, Göttingen, 29. Mai 1818.\end{center}\nopagebreak[4]
\noindent\hspace*{\parindent}\mbox{. . . . . .} Künftig soll, hoffe ich, keine Planetenopposition von mir unbeobachtet bleiben. Für die Vesta war es diesmal zu spät. Hoffentlich haben Sie bereits andere gute Beobachtungen. Nur einmal habe ich sie beobachtet. Mein Resultat, worauf ich jedoch, da damals am Kreise noch berichtigt wurde, wenig Gewicht lege, mögen Sie einmal mit vergleichen, es ist folgendes:
\begin{center}\begin{tabular}{llrrr}
1818 April 20.\quad $11^{\mathrm h}25^{\mathrm m}\ObsSec{38}4$ M. Z.&AR. $=$&$199^0$&$47'$&$\ObsArc{28}8$\\
&D. $=$&$+5$&20&$17{,}3$.
\end{tabular}\end{center}
\noindent\hspace*{\parindent}Da der Kreis vom Meridian etwas abwich, so werden Sie die Culminationszeit von der in Sternzeit verwandelten AR. um eine Kleinigkeit verschieden finden. Gegenwärtig ist der Kreis bis auf ein Paar Zehntel einer Zeitsecunde im Meridian. In den nächsten Tagen werde ich die Beobachtungen für die Uranusopposition anfangen.
\par\Needspace{7\baselineskip}\begin{center}[17.]\quad \textsc{Gauss} an \textsc{Encke}, Göttingen, 1819 Febr. 25.\end{center}\nopagebreak[4]
\noindent\hspace*{\parindent}\mbox{. . . . . .} Meine Beobachtungen [der Pallas] sind eigentlich nicht zu meiner Zufriedenheit, weil ich meine zu feinen Fäden nicht gut beleuchten konnte und nur die \textls[120]{drei vollständigen} verdienen Vertrauen\textsuperscript{[**)]}
\begingroup\GaussNewcommand{\thefootnote}{[**)}\footnotetext{Die beiden Beobachtungen vom 31. August und 4. September hat \textsc{Gauss} veröffentlicht, Astronomisches Jahrbuch für 1821, Werke VI, S. 416.]}\endgroup
\par\Needspace{10\baselineskip}\SourceLeaf{282}\HistoricalHead{277}{R}{VERSCHIEDENE BEOBACHTUNGEN IN GÖTTINGEN.}
\begin{center}\fontsize{10}{12}\selectfont\setlength{\tabcolsep}{3pt}
\begin{tabular}{llr l rrr rrr l}
{}[1818]&Aug.&31.&$12^{\mathrm h}25^{\mathrm m}\ObsSec8{7}$&$345^0$&$49'$&$\ObsArc{45}1$&$+2^0$&$23'$&$\ObsArc2{4}$&\\
&Sept.&1.&—&\multicolumn{3}{c}{—}&$+2$&10&$22{,}9$&$\mathord{:}\,\mathord{:}\,\mathord{:}$\\
&&4.&$12\quad6\quad26{,}8$&345&5&$5{,}8$&$+1$&32&$43{,}4$&\\
&&10.&—&\multicolumn{3}{c}{—}&$+0$&14&$9{,}2$&$\mathord{:}$\\
&&12.&—&\multicolumn{3}{c}{—}&$-0$&12&$33{,}3$&$\mathord{:}\,\mathord{:}$\\
&&13.&—&\multicolumn{3}{c}{—}&$-0$&25&$43{,}0$&$\mathord{:}\,\mathord{:}$\\
&&17.&$11\quad5\quad37{,}5$&342&39&$4{,}8$&$-1$&19&$29{,}5$.&
\end{tabular}\end{center}
\par\Needspace{7\baselineskip}\begin{center}[18.]\quad \textsc{Gauss} an \textsc{Olbers}; Göttingen, 9. Oktober 1825.\end{center}\nopagebreak[4]
\begin{center}\small
\rule{.92\textwidth}{.35pt}\\[.2em]
\textsc{Wilhelm Olbers}, Sein Leben und seine Werke, II\textsubscript{2}, Berlin 1909, S. 428.\\[-.2em]
\rule{.92\textwidth}{.35pt}
\end{center}
\noindent\hspace*{\parindent}\mbox{. . . . . .} Ich habe ihn [den Cometen 1825 IV] zweimal im Meridian zu beobachten versucht, allein die Beobachtungen taugen nicht viel, denn so hübsch er jetzt dem blossen Auge vorkommt, so elend wird er schon bei der kleinsten 80m[aligen] Vergrösserung des Mer[idian]-Kreises und der allergeringsten Beleuchtung, die ihn ganz auslöscht.

Hier die Beobachtungen
\begin{center}\begin{tabular}{lr rrr rrr}
1825 Okt.&4.&$38^0$&$0'$&$50''$&$-14^0$&$6'$&$18''$\\
&6.&34&3&$42$\textsuperscript{[*)]}&$-18$&16&57.
\end{tabular}\end{center}
\begingroup\GaussNewcommand{\thefootnote}{[*)}\footnotetext{Diese Zahl ist nach dem darauf folgenden Briefe von \textsc{Olbers} an \textsc{Gauss} vom 12. Oktober verbessert; vgl. auch den Brief von \textsc{Gauss} an \textsc{Schumacher} vom 21. November.]}\endgroup
\par\Needspace{7\baselineskip}\begin{center}[19.]\quad \textsc{Gauss} an \textsc{Schumacher}, Göttingen, 25. Juni 1831.\end{center}\nopagebreak[4]
\begin{center}\small
\rule{.92\textwidth}{.35pt}\\[.2em]
Briefwechsel zwischen \textsc{Gauss} und \textsc{Schumacher}, Altona 1860—65, II, S. 264.\\[-.2em]
\rule{.92\textwidth}{.35pt}
\end{center}\nopagebreak[4]
\noindent\hspace*{\parindent}\mbox{. . . . . .} Von der neulichen Sternbedeckung konnte ich wegen Wolken den Austritt nicht sehen. Den Eintritt habe ich aber sehr gut beobachtet:

Eintritt $\gamma$ Librae am dunkeln Mondsrande
\begin{center}1831 Juni 21.\quad $16^{\mathrm h}8^{\mathrm m}\ObsSec{23}4$\quad Sternzeit.\end{center}
\par\Needspace{10\baselineskip}\SourceLeaf{283}\HistoricalHead{278}{L}{PRAKTISCHE UND SPHÄRISCHE ASTRONOMIE. BRIEFWECHSEL.}
\begin{center}[20.]\quad \textsc{Gauss} an \textsc{Schumacher}, Göttingen, 27. September 1835.\end{center}\nopagebreak[4]
\begin{center}\small
\rule{.92\textwidth}{.35pt}\\[.2em]
Briefwechsel zwischen \textsc{Gauss} und \textsc{Schumacher}, Altona 1860—65, II, S. 421.\\[-.2em]
\rule{.92\textwidth}{.35pt}
\end{center}\nopagebreak[4]
\noindent\hspace*{\parindent}\mbox{. . . . . .} Den Cometen [1835 III Halley] habe ich nach dem Mondschein zum ersten Mal wieder beobachtet:
\begin{center}\small\setlength{\tabcolsep}{2pt}
\begin{tabular}{lrrr l lrrr}
1835 Sept. 21.&$11^{\mathrm h}$&$25^{\mathrm m}$&$26^{\mathrm s}$&M. Z.&Abw[eichung] $=$&$30^0$&$33'$&$\ObsArc5{6}$\\
&11&29&25&&G[erade] A[ufsteigung] $=$&93&33&$20{,}0$
\end{tabular}\end{center}
\noindent ohne noch bei der Reduction auf die Refraction Rücksicht zu nehmen.
\par\endgroup

%% ---- begin parts/goettingen_21_283b.tex (inlined; the line after its last line continues the line that input it)
\par\begingroup
\par\Needspace{26\baselineskip}\hypertarget{orig-native-283-21}{}
\HistoricalHead{278}{L}{PRAKTISCHE UND SPHÄRISCHE ASTRONOMIE. BRIEFWECHSEL.}
\begin{center}[21.]\quad \textsc{Gauss} an \textsc{Olbers}, 11. November 1835.\end{center}\nopagebreak[4]
\begin{center}\small
\rule{.92\textwidth}{.35pt}\\[.2em]
\textsc{Wilhelm Olbers}, Sein Leben und seine Werke, II\textsubscript{2}, Berlin 1909, S. 628.\\[-.2em]
\rule{.92\textwidth}{.35pt}
\end{center}
\noindent\begin{minipage}[t]{.16\textwidth}
\vspace*{7\baselineskip}
\centering%% ---- begin parts/goettingen_21_comet_figure.tex (inlined; the line after its last line continues the line that input it)
\GaussFigure{o-040}{\begin{tikzpicture}[x=.167pt,y=-.167pt,line cap=round,line join=round]
\draw[line width=1.2pt] (0,560)
 .. controls (43,417) and (99,199) .. (161,63)
 .. controls (187,10) and (213,-6) .. (239,1)
 .. controls (295,10) and (329,68) .. (341,150)
 .. controls (353,249) and (345,359) .. (334,458);
\draw[line width=1.25pt] (237.7,132.3) ellipse[x radius=1.9pt,y radius=1.85pt];
\fill (235,89.3) ellipse[x radius=.80pt,y radius=.57pt];
\fill (251.3,88) ellipse[x radius=.66pt,y radius=.58pt];
\fill[rotate around={22:(268,91)}] (268,91) ellipse[x radius=1.03pt,y radius=.53pt];
\fill[rotate around={39:(218,93.3)}] (218,93.3) ellipse[x radius=.89pt,y radius=.66pt];
\fill[rotate around={28:(225.3,101.7)}] (225.3,101.7) ellipse[x radius=.87pt,y radius=.46pt];
\draw[line width=.28pt] (220,96)--(223.7,99.8);
\fill (201.3,102.3) ellipse[x radius=.83pt,y radius=.61pt];
\fill (211.7,105) ellipse[x radius=.43pt,y radius=.42pt];
\fill (244,99.7) ellipse[x radius=.76pt,y radius=.65pt];
\fill[rotate around={24:(259,102.7)}] (259,102.7) ellipse[x radius=1.00pt,y radius=.60pt];
\fill (221,111.7) ellipse[x radius=.59pt,y radius=.58pt];
\fill (236,110.7) ellipse[x radius=.55pt,y radius=.54pt];
\fill (252,114) ellipse[x radius=.82pt,y radius=.70pt];
\fill (190.7,114.3) ellipse[x radius=.80pt,y radius=.57pt];
\fill (205,116) ellipse[x radius=.75pt,y radius=.78pt];
\fill (185,127.7) ellipse[x radius=.91pt,y radius=.77pt];
\fill (200.3,129) ellipse[x radius=.81pt,y radius=.90pt];
\fill (214.7,129) ellipse[x radius=.67pt,y radius=.91pt];
\end{tikzpicture}}

\end{minipage}\hfill
\begin{minipage}[t]{.80\textwidth}
\setlength{\parindent}{1.2em}
\noindent\hspace*{\parindent}\mbox{. . . . . .} Den Cometen [1835 III Halley] habe ich nur wenige Male beobachten können; in der günstigen Zeit habe ich ihn auch nur einmal gesehen, wo sein Anblick etwas sehr Auffallendes darbot. Es war (ich glaube am 12. Oct., doch schreibe ich in diesem Augenblick nur aus dem Gedächtniss) ein sehr heller und \textls[120]{sehr} kleiner Kern da, der aber nach dem Scheitelpunkt des parabolischen Schweifs zu, obwohl nicht genau, sondern etwas seitwärts, einen fächerartigen Auswuchs hatte, etwa wie ein Kreissektor von $120^0$, viel heller als der Schweifstoff, aber viel schwächer als der Kern, und eher \textls[120]{rothgelb}, während der Kern weissgelb war. Leider habe ich dies nur einige Minuten beobachtet, da mein Vorsatz, an spätern Abenden eine ganz besondere Aufmerksamkeit darauf zu richten, durch das stets ungünstige Wetter vereitelt wurde. Ich weiss also garnicht, was ich daraus machen soll. Dr. \textsc{Goldschmidt} und meine Tochter sahen es ganz ebenso wie ich. Die grosse Helligkeit des Kerns machte mir Hoffnung, den Cometen bei \textls[120]{Tage} sehen zu können; ich habe ihm mehrere Male im Meridian aufgepasst, aber immer vergeblich, wiewohl auch jedesmal die Luft etwas dunstig war.
\end{minipage}
\par\endgroup

%% ---- begin parts/goettingen_22_26_284_286.tex (inlined; the line after its last line continues the line that input it)
\par\begingroup
%% ---- begin parts/goettingen_symbols.tex (inlined; the line after its last line continues the line that input it)
\providecommand{\ObsSec}[2]{#1\mathord{\overset{\mathrm{s}}{,}}#2}
\providecommand{\ObsArc}[2]{#1\mathord{\overset{\prime\prime}{,}}#2}
\providecommand{\ObsJupiter}{\mathord{\tikz[baseline=-.1ex,x=1em,y=1em,line width=.045em]{
  \draw (.02,.48) .. controls (.04,.70) and (.33,.69) .. (.31,.46) .. controls (.29,.29) and (.14,.19) .. (.02,.13)--(.49,.13);
  \draw (.37,.64)--(.37,-.06);}}}
\providecommand{\ObsVesta}{\mathord{\tikz[baseline=-.1ex,x=1em,y=1em,line width=.045em]{
  \draw (.04,.02) rectangle (.40,.38);
  \draw (.22,.38)--(.22,.48) (.12,.63)--(.22,.48)--(.32,.63);}}}

\par\Needspace{13\baselineskip}\SourceLeaf{284}\HistoricalHead{279}{R}{VERSCHIEDENE BEOBACHTUNGEN IN GÖTTINGEN.}
\noindent [22.]
\begin{center}\small
\rule{.78\textwidth}{.35pt}\\[.2em]
Astronomische Nachrichten, Band XV, Nr. 345, S. 167.\\[-.2em]
\rule{.78\textwidth}{.35pt}
\end{center}\nopagebreak[4]
\noindent\hspace*{\parindent}\{Sternbedeckung in Göttingen\textsuperscript{[*)]}\begingroup\GaussNewcommand{\thefootnote}{[*)}\footnotetext{Vgl. den Brief an \textsc{Schumacher} vom 22. December 1837.]}\endgroup. — Herr Hofrath \textsc{Gauss} hat mir folgende von ihm beobachtete Bedeckung des Sterns $57\,\delta$ Arietis mitgetheilt:
\begin{center}\begin{tabular}{llrrrl}
1837 December 9.&Eintritt&$5^{\mathrm h}$&$2^{\mathrm m}$&$\ObsSec{57}0$&M. Z.\\
&Austritt&5&20&$13{,}0$.&
\end{tabular}\end{center}
\noindent\hspace*{\parindent}Den Eintritt hält er für sehr gut, den Austritt für unzuverlässig.\}
\begin{center}\small
\rule{.78\textwidth}{.35pt}\\[.2em]
Astronomische Nachrichten, Band XXI, Nr. 494, S. 221.\\[-.2em]
\rule{.78\textwidth}{.35pt}
\end{center}\nopagebreak[4]
\begin{center}[23.]\quad (\textsc{Gauss} an \textsc{Schumacher}) Göttingen 1844 Januar 2.\end{center}\nopagebreak[4]
\noindent\hspace*{\parindent}Den Cometen [1843 III] habe ich am 1sten December zuerst gesehen und an mehreren folgenden Abenden am Kreismikrometer beobachtet; die Beobachtungen sind aber noch nicht reducirt, da ich die Durchmesser der Mikrometerringe noch nicht scharf bestimmt habe. Bloss die letzte vom 13ten December kann ich mittheilen, da die bei jenen Durchmessern zurückbleibende Ungewissheit auf die Declinationsbestimmung geringern Einfluss hat. Zur Vergleichung diente ein Stern 9. Grösse aus \textsc{Bessels} Zone 47, dessen scheinbare Stellung für diesen Abend Herr Doctor \textsc{Goldschmidt} auf
\begin{center}$78^0\,38'\,51''\,6\qquad+3^0\,40'\,12''\,2$\end{center}
\noindent berechnet hat. Der Comet folgt
\begin{center}$9^{\mathrm h}43^{\mathrm m}13^{\mathrm s}\,7$ m. Z. um $\ObsSec{25}{86}$,\end{center}
\noindent also
\begin{center}AR $=78^0\,45'\,19''\,5$\end{center}
\noindent und war
\begin{center}$9^{\mathrm h}35^{\mathrm m}50^{\mathrm s}\,9$ m. Z. südlicher $0'\,47''\,5$,\end{center}
\noindent also
\begin{center}Decl. $=+3^0\,39'\,24''\,7$\textsuperscript{[**)]}.\begingroup\GaussNewcommand{\thefootnote}{[**)}\footnotetext{Die schärfere Reduction dieser Beobachtung siehe Astron. Nachr., Band XXI, S. 238 (Werke VI, S. 465), wobei aber der Abdruck Werke VI einen Druckfehler (1842 statt 1843) enthält.]}\endgroup\end{center}
\par\Needspace{10\baselineskip}\SourceLeaf{285}\HistoricalHead{280}{L}{PRAKTISCHE UND SPHÄRISCHE ASTRONOMIE. BRIEFWECHSEL.}
\begin{center}\small
\rule{.96\textwidth}{.35pt}\\[.2em]
Briefwechsel zwischen \textsc{Gauss} und \textsc{Schumacher}, Altona 1860—65, IV. S. 208, V. S. 228, 247.\\[-.2em]
\rule{.96\textwidth}{.35pt}
\end{center}\nopagebreak[4]
\begin{center}[24.]\quad \textsc{Gauss} an \textsc{Schumacher}, Göttingen, 10. Januar 1844.\end{center}\nopagebreak[4]
\noindent\hspace*{\parindent}Erst gestern Abend \mbox{. . . . .} habe ich den Cometen [1843 III] wiedergesehen, nachdem es fast volle vier Wochen ununterbrochen trübe gewesen war. Aber auch gestern Abend war die betreffende Stelle nur zuweilen zwischen Wolken sichtbar. Ich konnte nur eine einzige Vergleichung mit einem Stern 9. Grösse machen, der dem Cometen etwa 8 Minuten südlich folgte. Für Declination war der Durchgang unbrauchbar: die Rectascension ergab sich
\begin{center}1844 Jan. 9.\quad $8^{\mathrm h}57^{\mathrm m}19^{\mathrm s}$\quad AR. $=77^0\,5'\,\ObsArc{30}8$\end{center}
\noindent etwa $1\frac12$ Minuten mehr als die Elemente. Nach einem vollen Monat Zwischenzeit nach den letzten den Elementen zum Grunde liegenden Beobachtungen ist dies alles, was man erwarten kann. Auch bei der Declination werden die Elemente höchstens ein paar Minuten im Fehler sein. Der Comet war \textls[120]{sehr} lichtschwach, vielleicht zum Theil Folge des ungünstigen Luftzustandes.
\mbox{. . . . . .}
\par\Needspace{7\baselineskip}\begin{center}[25.]\quad \textsc{Gauss} an \textsc{Schumacher}, Göttingen, 4. November 1846.\end{center}\nopagebreak[4]
\noindent\hspace*{\parindent}Ich verfehle nicht, Ihnen \mbox{. . . . .} abermals eine Meridianbeobachtung des Transuranischen Planeten mitzutheilen:
\begin{center}\begin{tabular}{llrrr}
1846 Nov. 3.\quad $7^{\mathrm h}0^{\mathrm m}\ObsSec{50}7$ M. Z.&G. A. $=$&$327^0$&$50'$&$\ObsArc3{5}$\\
&Abweichung $=$&$-13$&34&$13{,}1$.
\end{tabular}\end{center}
\noindent\hspace*{\parindent}Die Beobachtungen stimmen noch immer gut mit einer Kreisbahn (Halbmesser $=29{,}932$); indessen lässt sich daraus noch nichts über den Grad der Kleinheit der Ellipticität schliessen.
\par\Needspace{7\baselineskip}\begin{center}[26.]\quad \textsc{Gauss} an \textsc{Schumacher}, Göttingen, 1. December 1846.\end{center}\nopagebreak[4]
\noindent\hspace*{\parindent}Ich schicke Ihnen \mbox{. . . . .} hier noch eine Meridianbeobachtung des neuen Planeten [Neptun], die jedoch nicht ganz so gut sein wird wie die frühern, da der Planet in der etwas dunstigen Luft nur schwer zu sehen war.
\begin{center}\begin{tabular}{llrrr}
1846 Nov. 30.\quad $5^{\mathrm h}15^{\mathrm m}\ObsSec{20}6$&G. A. $=$&$327^0$&$59'$&$\ObsArc8{7}$\\
&Abweichung $=$&$-13$&30&$52{,}4$.
\end{tabular}\end{center}
\par\Needspace{10\baselineskip}\SourceLeaf{286}\HistoricalHead{281}{R}{VERSCHIEDENE BEOBACHTUNGEN IN GÖTTINGEN.}
\begin{center}\textbf{BEMERKUNGEN.}\end{center}\nopagebreak[4]
\begingroup\small
\noindent\hspace*{\parindent}In dem im Nachlass befindlichen \textit{Tagebuch der Sternwarte}, das in zwei Bänden die Zeit vom 3. November 1808 bis zum 8. Oktober 1818 und vom 30. Oktober 1820 bis zum 15. April 1822, jedoch mit Unterbrechungen, umfasst, sind anfangs ziemlich regelmässig, später mehr vereinzelt, die auf der Sternwarte zu Göttingen angestellten Beobachtungen, häufig nebst ihrer Reduktion, eingetragen. Die Beobachtungen der ersten Zeit sind vorwiegend von \textsc{Harding}, im besonderen am Mauerquadranten, in der späteren vorwiegend von \textsc{Gauss} angestellt, teilweise auch von \textsc{Gauss}’ Schülern und Gästen. Reduziert und veröffentlicht ist davon nur ein Teil. In Nr. 1—12 sind aus dem \textit{Tagebuch} diejenigen noch unveröffentlichten Beobachtungen von \textsc{Gauss} wiedergegeben, deren Reduktion aus dem Buche entnommen werden konnte.

Beim Abdruck ist die ursprüngliche Form der Eintragung wiedergegeben worden, um einen Einblick in die Eigenart des \textit{Tagebuchs} zu gewähren. Unberücksichtigt blieben hierbei: eine Beobachtung der Ceres von 1809 August 10., eine Verfinsterung des 1. Jupitermondes vom 5. Februar 1810, eine Beobachtung des Kometen 1811 I., eine Bedeckung eines Sternes im Taurus vom 16. Dezember 1812, sowie mehrere andere, besonders am Mauerquadranten, wegen Fehlens oder Unvollständigkeit der Reduktion. Man vergleiche den Aufsatz über \textsc{Gauss}’ astronomische Arbeiten, Werke XI\textsubscript{2}.

Die Notizen 13.—26. betreffen Beobachtungen, die in den Werken bisher nicht abgedruckt sind, insbesondere solche aus dem Briefwechsel, die \textsc{Gauss} selbst nicht veröffentlicht hat.
\nopagebreak[4]\begin{flushright}\textsc{Brendel}.\end{flushright}
\endgroup
\nopagebreak[4]\begin{center}\rule{.24\textwidth}{.35pt}\end{center}
\par\endgroup

%% ---- begin parts/reichenbach_287_289.tex (inlined; the line after its last line continues the line that input it)
\par\begingroup
%% ---- begin parts/goettingen_symbols.tex (inlined; the line after its last line continues the line that input it)
\providecommand{\ObsSec}[2]{#1\mathord{\overset{\mathrm{s}}{,}}#2}
\providecommand{\ObsArc}[2]{#1\mathord{\overset{\prime\prime}{,}}#2}
\providecommand{\ObsJupiter}{\mathord{\tikz[baseline=-.1ex,x=1em,y=1em,line width=.045em]{
  \draw (.02,.48) .. controls (.04,.70) and (.33,.69) .. (.31,.46) .. controls (.29,.29) and (.14,.19) .. (.02,.13)--(.49,.13);
  \draw (.37,.64)--(.37,-.06);}}}
\providecommand{\ObsVesta}{\mathord{\tikz[baseline=-.1ex,x=1em,y=1em,line width=.045em]{
  \draw (.04,.02) rectangle (.40,.38);
  \draw (.22,.38)--(.22,.48) (.12,.63)--(.22,.48)--(.32,.63);}}}

\providecommand{\ReichenbachGreek}{}
\GaussNewcommand{\ReichenbachBeta}{\text{\ReichenbachGreek ϐ}}
\par\Needspace{13\baselineskip}\SourceLeaf{287}\NoSourceHead
\begin{center}\large
BEOBACHTUNGEN MIT\\
EINEM 12-ZÖLLIGEN REICHENBACHSCHEN\\
KREISE ZUR BESTIMMUNG DER POLHÖHE\\
DER [ALTEN] GÖTTINGER STERNWARTE.
\end{center}\nopagebreak[4]
\begin{center}\small
\rule{.78\textwidth}{.35pt}\\[.2em]
Monatliche Correspondenz, Band XXVII, S. 481—484, 1813 Mai.\\[-.2em]
\rule{.78\textwidth}{.35pt}
\end{center}
\begin{center}\textls[120]{Aus einem Schreiben des Hrn. Prof. \textsc{Gauss}.}\quad Göttingen, 18. Mai 1813.\end{center}\nopagebreak[4]
\noindent\hspace*{\parindent}Sie wissen, theuerster Freund, welche zufällige Hindernisse den Anfang der astronomischen Beobachtungen mit dem herrlichen \textsc{Reichenbach}schen Kreise, welchen unsere Sternwarte gegen Ende des vorigen Jahres erhielt, bis zur Mitte des März verzögert haben. Ich habe jetzt das Vergnügen, Ihnen die Erstlinge meiner Beobachtungen mitzutheilen, welche die Bestimmung der Polhöhe der Sternwarte zum Zweck haben. Auf der Südseite des Meridians, wo ich dem Kreise eine eben so feste Aufstellung wie er jetzt für die Nordseite hat, noch nicht habe geben können, sind noch keine Beobachtungen angestellt.
\par\Needspace{16\baselineskip}\begin{center}
Zenith-Distanzen des Polarsterns in der untern Culmination.
\par\nobreak\smallskip
\begingroup\fontsize{9.5}{12}\selectfont\setlength{\tabcolsep}{4pt}\GaussNewcommand{\arraystretch}{1.25}
\begin{tabular}{r|c|c|c|c|c}
\hline\hline
1813&\begin{tabular}{@{}c@{}}Scheinb. Zenith-Distanz\\in der untern Culmin.\end{tabular}&\begin{tabular}{@{}c@{}}Anz. der\\Beob.\end{tabular}&Barometer&\begin{tabular}{@{}c@{}}Thermo-\\meter\end{tabular}&\begin{tabular}{@{}c@{}}Re-\\fraction\end{tabular}\\
\hline\hline
März 20.&$40^0\,8'\,\ObsArc{35}{64}$&10&$27\,\mathrm Z\quad8\mathord{\overset{\mathrm l}{,}}9$&$+2\mathord{\overset{0}{,}}5$&$\ObsArc{49}{84}$\\
22.&$35{,}14$&18&$27\qquad8{,}3$&$+1{,}25$&$50{,}05$\\
26.&$33{,}67$&18&$28\qquad1{,}2$&$+0{,}5$&$51{,}01$\\
31.&$38{,}60$&18&$27\qquad5{,}7$&$+5{,}5$&$48{,}70$\\
April 3.&$38{,}05$&18&$27\qquad7{,}8$&$+1{,}75$&$49{,}86$\\
7.&$41{,}05$&32&$27\qquad10{,}3$&$+5{,}5$&$49{,}39$\\
8.&$39{,}94$&22&$27\qquad9{,}9$&$+8{,}25$&$48{,}65$
\end{tabular}\endgroup
\end{center}
\par\Needspace{4\baselineskip}\SourceLeaf{288}\HistoricalHead{283}{R}{BEOBACHTUNGEN MIT EINEM 12-ZÖLLIGEN REICHENBACHSCHEN KREISE.}
\noindent Hieraus also:
\begin{center}\begingroup\fontsize{9.5}{12}\selectfont\setlength{\tabcolsep}{4pt}\GaussNewcommand{\arraystretch}{1.25}
\begin{tabular}{r|c|c|c}
\hline\hline
1813&\begin{tabular}{@{}c@{}}Wahre Zenith-Distanz\\des Polarsterns\end{tabular}&\begin{tabular}{@{}c@{}}Scheinbare\textsuperscript{[*)]}\\Polar-Distanz\end{tabular}&Polhöhe\textsuperscript{[*)]}\\
\hline\hline
März 20.&$40^0\,9'\,\ObsArc{25}{48}$&$1^0\,41'\,\ObsArc{20}{34}\;(\ObsArc{19}{63})$&$51^0\,31'\,\ObsArc{54}{86}\;(\ObsArc{54}{15})$\\
22.&$25{,}19$&$20{,}92\;(20{,}24)$&$55{,}73\;(55{,}05)$\\
26.&$24{,}68$&$22{,}09\;(21{,}48)$&$57{,}41\;(56{,}80)$\\
31.&$27{,}33$&$23{,}58\;(23{,}02)$&$56{,}25\;(55{,}69)$\\
April 3.&$27{,}91$&$24{,}46\;(23{,}93)$&$56{,}55\;(56{,}02)$\\
7.&$30{,}44$&$25{,}64\;(25{,}16)$&$55{,}20\;(54{,}72)$\\
8.&$28{,}59$&$25{,}92\;(25{,}46)$&$57{,}33\;(56{,}87)$\\
\multicolumn{3}{l}{Mittel aus 136 Beobachtungen}&$51^0\,31'\,\ObsArc{56}{20}\;(\ObsArc{55}{64})$.
\end{tabular}\endgroup\begingroup\GaussNewcommand{\thefootnote}{[*)}\footnotetext{Die eingeklammerten Zahlen hat \textsc{Gauss} in seinem Handexemplar handschriftlich eingetragen.]}\endgroup
\end{center}
\noindent\hspace*{\parindent}Bei Berechnung dieser Beobachtungen liegt die Polar-Distanz $\alpha$ im kleinen Bär für den Anfang von 1812
\[=1^0\,41'\,\ObsArc{41}{74}\]
\noindent zum Grunde\textsuperscript{**)}\begingroup\GaussNewcommand{\thefootnote}{**)}\footnotetext{Wie ich sie aus Combination von Herrn von \textsc{Zachs} neuester Angabe für 1810 mit den Bestimmungen von \textsc{Méchain} und \textsc{Delambre} angenommen hatte.}\endgroup. Herr \textsc{Pond} hat sie mit dem neuen \textsc{Troughton}schen Kreise in Greenwich für dieselbe Epoche
\begin{center}\begin{tabular}{ll}
aus Sommerbeobachtungen&$=1^0\,41'\,\ObsArc{41}{60}$\\
aus Winterbeobachtungen&$=1\quad41\quad41{,}00$
\end{tabular}\end{center}
\noindent gefunden; die Pariser Astronomen haben mit dem \textsc{Reichenbach}schen dreifüssigen Kreise erhalten:
\[1^0\,41'\,\ObsArc{41}{19}.\]
\noindent\hspace*{\parindent}Endlich folgt aus den Rechnungs-Resultaten, die Herr von \textsc{Zach} aus \textsc{Orianis} Beobachtungen gezogen, und Mon. Corresp. Bd. XXVII, S. 110 mitgetheilt hat, eine Verminderung der Polar-Distanz gegen von \textsc{Zachs} eigene Bestimmung von $\ObsArc{0}{77}$, also für $1812=1^0\,41'\,\ObsArc{40}{97}$. Das Mittel wäre also aus von \textsc{Zachs}, \textsc{Ponds}, \textsc{Orianis} und den Bestimmungen der französischen Astronomen
\[1^0\,41'\,\ObsArc{41}{30}\]
\noindent genau mit dem Mittel aus \textsc{Ponds} Resultate harmonirend, wonach obige Polhöhe um $\ObsArc{0}{44}$ zu vermindern wäre. Die Reduction auf den Mittelpunct der Sternwarte beträgt noch $-\ObsArc{0}{16}$; wir haben also die Polhöhe der Göttinger
\HistoricalFoot{}{$36^{*}$}\HistoricalHead{284}{L}{PRAKTISCHE UND SPHÄRISCHE ASTRONOMIE. VERÖFFENTLICHUNGEN UND BRIEFWECHSEL.}\SourceLeaf{289}Sternwarte $=51^0\,31'\,\ObsArc{56}{04}$ oder $=51^0\,31'\,\ObsArc{55}{60}$ $(51^0\,31'\,\ObsArc{55}{48})$ je nachdem wir für die Declination des Polarsterns blos Herrn von \textsc{Zachs} Bestimmung, oder das Mittel von vier Astronomen annehmen. \textsc{Mayers} Bestimmung dieser Polhöhe wäre demnach nur $2''$ oder $\ObsArc{1}{6}$ zu klein.

Ich habe in diese Reihe die Beobachtungen von drei andern Abenden nicht mit aufgenommen, weil dies meine \textls[120]{allerersten} Versuche waren; inzwischen stimmen auch diese auf das schönste überein, es sind folgende:
\begin{center}\begingroup\small\setlength{\tabcolsep}{3pt}
\begin{tabular}{rrrlr}
1813&März&14.&Vier Zenith-Distanzen des Polarsterns \textls[120]{ausser}&\\
&&&\quad der Culmination geben Polhöhe\quad\mbox{. . . . . .}&$51^0\,31'\,\ObsArc{56}{57}$\\[.3em]
»&»&15.&Zenith-Distanz von $\ReichenbachBeta$ Cephei in der untern&\\
&&&\quad Culmination 4 Beobachtungen.\,\mbox{. . . . . . .}&$56{,}14$\\[.3em]
»&»&17.&Zenith-Distanz von $\ReichenbachBeta$ Cephei in der untern&\\
&&&\quad Culmination 6 Beobachtungen.\,\mbox{. . . . . . .}&$54{,}77$\\[-.4em]
\multicolumn{5}{r}{\rule{1.35in}{.35pt}}\\[-.2em]
\multicolumn{4}{r}{Mittel aus 14 Beobachtungen}&$51^0\,31'\,\ObsArc{55}{68}$.
\end{tabular}\endgroup\end{center}
\noindent\hspace*{\parindent}Die Beobachtungen vom 14. waren bei solchen Stundenwinkeln angestellt, wo die Declination wenig Einfluss auf die Rechnung hatte; über die Art der Berechnung erkläre ich mich bei einer andern Gelegenheit umständlicher. Der Polarstern ist ein am Firmament so wohl bestimmter Punkt, dass man ihn zu jeder Stunde mit gleicher Schärfe zu Breitenbestimmungen anwenden kann; ja ich glaube, dass es in Rücksicht auf \textls[120]{das Beobachten} noch vortheilhafter wäre, ihn immer in beträchtlicher Entfernung vom Meridian zu beobachten. Bekanntlich stören der Beobachter und der, welcher das Niveau einstellt, einander immer wechselseitig etwas, und zwar mehr, wenn ein Object von ganz oder fast ganz constanter Höhe observirt wird, da hingegen, wenn die Höhe im Zunehmen oder Abnehmen begriffen ist, der Beobachter, sobald das Niveau gut steht, die \textls[120]{schärfste} Bissection durch \textls[120]{Abwarten} erreichen kann. Die Beobachtungen in der Culmination haben nur den Vorzug einer kürzern einfachern Berechnung und der Unabhängigkeit von der Rectascension des Sterns, letztere ist aber so gut bestimmt, dass der daraus entspringende Fehler als $0$ angesehen werden darf; man weicht ihm überdies auch aus, wenn man zwei \textls[120]{Sets} von Beobachtungen ungefähr in gleichen Abständen vor und nach der Culmination anstellt. Doch hiervon ein andermal ausführlicher. Die Declination von $\ReichenbachBeta$ Cephei ist nach \textsc{Piazzi} angenommen.
\nopagebreak[4]\begin{center}\rule{.31\textwidth}{.35pt}\end{center}
\par\endgroup

%% ---- begin parts/kreismikrometer_first_290_291.tex (inlined; the line after its last line continues the line that input it)
\par\begingroup
\par\Needspace{13\baselineskip}\SourceLeaf{290}\NoSourceHead
\begin{center}\Large ÜBER DAS KREISMIKROMETER.\par\bigskip\large\textls[120]{BRIEFWECHSEL.}\end{center}\nopagebreak[4]
\begin{center}\small
\rule{\textwidth}{.35pt}\\[.2em]
[\textsc{Wilhelm Olbers}, Sein Leben und seine Werke, II\textsubscript{1}, Berlin 1900, S. 402. 409 und II\textsubscript{2}, Berlin 1909, S. 69.]\\[-.2em]
\rule{\textwidth}{.35pt}
\end{center}
\par\Needspace{7\baselineskip}\begin{center}\textsc{Gauss} an \textsc{Olbers}, Göttingen, 5. Januar 1808.\end{center}\nopagebreak[4]
\noindent\mbox{. . . . . . . . . . . . . . .}\par
\noindent\hspace*{\parindent}Mein Verfahren zur Reduction der Kreismikr[ometer-]Beobacht[ungen] mit Rücksicht auf Refraction gründet sich darauf, dass in dem kreisförmigen Gesichtsfelde sich vom Himmel ein Ausschnitt zeigt, der als elliptisch angesehen werden kann: die grosse Axe dieser Ellipse liegt in dem Vertikalkreise; diese Voraussetzung weicht nur ganz unmerklich von der Wahrheit ab. Es sei
\begin{center}\begin{tabular}{rl}
$2r$&wahrer Halbmesser des Gesichtsfeldes,\\
$2kr$&grosse (vertikale) Axe der Ellipse,\\
$2hr$&kleine (horizontale) Axe der Ellipse,
\end{tabular}\end{center}
\noindent so werden $h$, $k$ von der Höhe abhängige Faktoren, etwas weniges grösser als $1$ sein. Setzt man für den sich im Mittelpunkt des Fernrohrs zeigenden Stern die wahre Zenithdistanz $=z$, die scheinbare $=z'=z-\rho$, so ist (hinreichend genau):
\[
k=\frac{dz}{dz'}=\frac{1}{1-\dfrac{d\rho}{dz}},\qquad h=\frac{\sin z}{\sin z'}\mathpunct{\cdot}
\]
\noindent\hspace*{\parindent}Setzt man nun $\surd\bigl(1-\frac{hh}{kk}\bigr)=\lambda$ (wo $\lambda$ die Excentricität der Ellipse bedeuten wird), so hat man folgende Formeln:
\begin{center}\begingroup\small\setlength{\tabcolsep}{3pt}
\begin{tabular}{@{}lr@{}}
Zeit des Eintritts und Austritts (in Secunden)\quad\mbox{. . . . . . . . . . . . .}&$t,t'$\\
\multicolumn{2}{@{}l@{}}{Zeit, wo dem $\ast$ und dem Mittelpunkte des Fernrohrs einerlei Stunden-}\\
\quad winkel entspricht\quad\mbox{. . . . . . . . . . . . . . . . . . . . . . . . . .}&$\Theta$\\
Declination des Mittelp[un]kts\quad\mbox{. . . . . . . . . . . . . . . . . . . . . .}&$D$\\
\quad »\quad »\quad Sterns\,\mbox{. . . . . . . . . . . . . . . . . . . . . . . . . . . . . .}&$\delta$\\
Positionswinkel (positiv westlich)\,\mbox{. . . . . . . . . . . . . . . . . . . . .}&$p$
\end{tabular}\endgroup\end{center}
\[\frac{2rh}{15}=R.\]
\par\Needspace{4\baselineskip}\SourceLeaf{291}\HistoricalHead{286}{L}{PRAKTISCHE UND SPHÄRISCHE ASTRONOMIE. BRIEFWECHSEL.}
\noindent\hspace*{\parindent}Man setze
\[\mathrm{I.}\quad\frac{(t'-t)\cos\delta}{R}\surd(1-\lambda\lambda\sin p^2)=\cos\psi\]
\noindent so ist
\begingroup\small
\[\mathrm{II.}\quad\delta=D\pm kr\sin\psi\surd(1-\lambda\lambda\sin p^2)=D\pm\frac{k}{h}\cdot hr\sin\psi\surd(1-\lambda\lambda\sin p^2)\]
\[\mathrm{III.}\quad\Theta=\tfrac12(t+t')+\frac{\delta-D}{15\cos\delta}\cdot\frac{\lambda\lambda\sin p\cos p}{1-\lambda\lambda\sin p^2}\mathpunct{\cdot}\]
\endgroup
\noindent $h$ kann man für alle Höhen als constant betrachten; ich finde
\[\begin{array}{rclll}
\log h&=&0{,}00012&\text{von }z=0^0&\text{bis }82^0\\
\log h&=&0{,}00011&\text{von }z=83^0&\text{bis }85^0\\
\log h&=&0{,}00010&\text{für }z=86^0&\\
\log h&=&0{,}00009&\text{für }z=87^0.&
\end{array}\]
\noindent Es ist also nur eine Tafel für $\frac{k}{h}$ und $\lambda$ erforderlich; hier eine solche, flüchtig berechnet:
\begin{center}\begingroup\fontsize{9.5}{12}\selectfont\setlength{\tabcolsep}{3pt}\GaussNewcommand{\arraystretch}{1.13}
\begin{tabular}{r|r|r||r|r|r||r|r|r||r|r|r}
\hline\hline
$z$&$\log\frac{k}{h}$&$\log\lambda$&$z$&$\log\frac{k}{h}$&$\log\lambda$&$z$&$\log\frac{k}{h}$&$\log\lambda$&$z$&$\log\frac{k}{h}$&$\log\lambda$\\[.2em]
\hline\hline
$0^0$&$0{,}00000$&$-\infty$&$22^0$&$0{,}00002$&$7{,}982$&$44^0$&$0{,}00011$&$8{,}360$&$66^0$&$0{,}00061$&$8{,}723$\\
1&&$6{,}618$&23&2&$8{,}003$&45&12&375&67&67&743\\
2&&$6{,}919$&24&2&024&46&13&390&68&73&764\\
3&&$7{,}095$&25&3&044&47&14&405&69&81&786\\
4&&220&26&3&064&48&15&420&70&$0{,}00090$&808\\
5&&317&27&3&083&49&16&435&71&$0{,}00100$&832\\
6&&397&28&3&101&50&17&451&72&112&856\\
7&&463&29&4&119&51&19&466&73&126&882\\
8&&523&30&4&137&52&20&481&74&143&908\\
9&&575&31&4&154&53&21&497&75&162&936\\
10&&622&32&5&171&54&23&513&76&186&966\\
11&$0{,}00000$&664&33&5&188&55&25&529&77&215&$8{,}997$\\
12&$0{,}00001$&703&34&6&204&56&27&545&78&251&$9{,}030$\\
13&&739&35&6&220&57&29&561&79&295&065\\
14&&772&36&6&236&58&31&578&80&353&104\\
15&&804&37&7&252&59&34&595&81&425&144\\
16&&833&38&7&268&60&36&612&82&519&187\\
17&&861&39&8&283&61&39&629&83&651&235\\
18&&887&40&9&299&62&43&647&84&$0{,}00836$&288\\
19&$0{,}00001$&912&41&$0{,}00009$&314&63&47&665&85&$0{,}01081$&$9{,}343$\\
20&$0{,}00002$&937&42&$0{,}00010$&329&64&51&684&&&\\
21&$0{,}00002$&$7{,}960$&43&$0{,}00011$&$8{,}345$&65&$0{,}00055$&$8{,}703$&&&
\end{tabular}\endgroup\end{center}
\par\endgroup

%% ---- begin parts/kreismikrometer_remaining_292_294.tex (inlined; the line after its last line continues the line that input it)
\par\begingroup
%% ---- begin parts/goettingen_symbols.tex (inlined; the line after its last line continues the line that input it)
\providecommand{\ObsSec}[2]{#1\mathord{\overset{\mathrm{s}}{,}}#2}
\providecommand{\ObsArc}[2]{#1\mathord{\overset{\prime\prime}{,}}#2}
\providecommand{\ObsJupiter}{\mathord{\tikz[baseline=-.1ex,x=1em,y=1em,line width=.045em]{
  \draw (.02,.48) .. controls (.04,.70) and (.33,.69) .. (.31,.46) .. controls (.29,.29) and (.14,.19) .. (.02,.13)--(.49,.13);
  \draw (.37,.64)--(.37,-.06);}}}
\providecommand{\ObsVesta}{\mathord{\tikz[baseline=-.1ex,x=1em,y=1em,line width=.045em]{
  \draw (.04,.02) rectangle (.40,.38);
  \draw (.22,.38)--(.22,.48) (.12,.63)--(.22,.48)--(.32,.63);}}}

\par\Needspace{10\baselineskip}\SourceLeaf{292}\HistoricalHead{287}{R}{ÜBER DAS KREISMIKROMETER.}
\begin{center}\textsc{Gauss} an \textsc{Olbers}, Göttingen, 11. Februar 1808.\end{center}\nopagebreak[4]
\noindent\mbox{. . . . . . . . . . . . . . .}\par
\noindent\hspace*{\parindent}\textsc{Bessels} Methode\textsuperscript{[*)]}\begingroup\GaussNewcommand{\thefootnote}{[*)}\footnotetext{Monatl. Corresp, Bd. XVII, März 1808 ]}\endgroup, Kreismikrometerbeobachtungen mit Rücksicht auf Refraction zu reduciren, kenne ich nicht, und kann also in Rücksicht auf die Schärfe zwischen derselben und der meinigen [keine Vergleichung] anstellen. Bei der meinigen liegen zwei nur näherungsweise richtige Voraussetzungen zum Grunde, [1.] dass das kreisförmige Gesichtsfeld durch die Refraction elliptisch wird (wenn ich mir diese \textls[120]{Phrase} erlauben darf), 2. dass das Verhältnis der Dimensionen der Ellipse zu denen des Kreises unabhängig von der Grösse des Gesichtsfeldes ist. Der letzten kann man überhoben sein, wenn man sich für sein Fernrohr eine besondere Tabelle construirt, wie die meinige, die eigentlich für ein unendlich kleines Feld gilt; der Unterschied wird aber bei einem nicht zu grossen Gesichtsfelde $=0$ sein. Ueber die Unrichtigkeit der ersten Voraussetzung will ich nächstens einmal eine Untersuchung anstellen; ich zweifle aber, dass dieselbe, vielleicht ganz kleine Höhen ausgenommen, nur so viel Einfluss haben könne, als die Behandlung der Kreismikrometerbeobb. überhaupt, insofern man sich erlaubt, den Parallel im Gesichtsfelde als geradlinig zu betrachten.\quad\mbox{. . . . . .}
\par\Needspace{7\baselineskip}\begin{center}\textsc{Gauss} an \textsc{Olbers}, Göttingen, 13. Februar 1821.\end{center}\nopagebreak[4]
\noindent\mbox{. . . . . . . . . . . . . . .}\par
\begingroup\raggedright \noindent\hspace*{\parindent}Erlauben Sie mir noch ein Wort über die Berechnung der Kreismikrom[eter]beobachtungen nach dem Princip der Wahrscheinlichkeitsrechnung. Ist $\dfrac{15\,\mathrm{mora}.\cos\delta}{2\,\mathrm{rad.}}=\cos\varphi$ für den Stern u[nd] $\varphi'$ dasselbe für den Kometen, so ist Decl.-Unt[erschied] $=r\sin\varphi\mp r\sin\varphi'$. Das dem Rectascensionsunterschiede beizulegende Gewicht ist dann $\dfrac{2}{\dfrac{1}{\cos\varphi^2}+\dfrac{1}{\cos\varphi^{\prime 2}}}$ u[nd] das Gewicht der Decl.-Best[immung] $=\dfrac{2}{\dfrac{1}{\sin\varphi^2}+\dfrac{1}{\sin\varphi^{\prime 2}}}$.\par\endgroup

Hiebei ist freilich nur der Fehler des Sehens berücksichtigt und die Beob. des $\ast$ u[nd] Kometen als gleich leicht angesehen. (Man könnte die Verschiedenheit leicht berücksichtigen, wenn sie in Zahlen bekannt wäre.) \HistoricalHead{288}{L}{PRAKTISCHE UND SPHÄRISCHE ASTRONOMIE. BRIEFWECHSEL.}\SourceLeaf{293}Auch das Gesichtsfeld ist als genau bekannt betrachtet. Aber auch ohne diese Umstände zu berücksichtigen, wird es doch viel genauer sein, die Beobachtungen nach jenen Gewichten zu berechnen, als wenn man alle Resultate als gleich genau ansieht. Ich habe dies bei den Cometenbeobb. gethan. Die Rechnung ist höchst einfach, wenn man sich meiner kleinen Logarithmentafeln bedient; ich gehe für die erste Formel mit der Differenz der Logarithmen von $\cos\varphi^2$ u[nd] $\cos\varphi^{\prime 2}$ in die Kolumne $A$ ein und subtrahire $B$ allemal von dem \textls[120]{kleinern} Logarithmen von $2\cos\varphi^2$ oder $2\cos\varphi^{\prime 2}$. Ebenso bei der andern Formel. Am 10. Februar waren z. B. meine einzelnen Resultate\textsuperscript{[*)]}\begingroup\GaussNewcommand{\thefootnote}{[*)}\footnotetext{Beobachtungen des Kometen 1821, Berl. Astronom. Jahrbuch für 1825, Werke VI, S. 439.]}\endgroup
\begin{center}\GaussNewcommand{\arraystretch}{1.15}\begin{tabular}{rlr|rlr}
\hline\hline
\multicolumn{3}{c|}{für Decl.-Unterschied}&\multicolumn{3}{c}{für $AR$}\\
\hline\hline
$\ObsArc{135}{5}$&Gewicht&$0{,}666$&$\ObsArc{47}{25}$&Gewicht&$0{,}294$\\
$126{,}0$&»&$0{,}889$&$52{,}05$&»&$0{,}001$\\
$140{,}7$&»&$0{,}138$&$47{,}95$&»&$1{,}000$\\
$149{,}9$&»&$0{,}614$&$47{,}90$&»&$0{,}812$\\
$134{,}1$&»&$0{,}719$&$48{,}00$&»&$0{,}240$\\
&&&$48{,}25$&»&$1{,}000$\\
&&&$47{,}55$&»&$1{,}000$\\
&&&$48{,}25$&»&$0{,}116$
\end{tabular}\end{center}
\noindent\hspace*{\parindent}Also die Gewichte \textls[120]{sehr} ungleich. Bei der Decl. müssen die sehr nahe beim Centrum geschehenen Durchgänge ganz verworfen werden, aber von den $AR$ braucht man gar keine auszuschliessen.

Das Gewicht einer $AR$, die für $\ast$ u[nd] Komet central ist, ist hiebei als Einheit angenommen, sowie das einer Decl.-Bestimmung, wo $\ast$ und Komet hart am Rande hinstreichen.
\par\Needspace{7\baselineskip}\begin{center}BEMERKUNGEN.\end{center}\nopagebreak[4]
\begingroup\small
\noindent\hspace*{\parindent}Zum Brief vom 5. Januar 1808. — Setzt man voraus, dass das Kreismikrometer aus der Himmelskugel eine Ellipse ausschneidet, die als eben betrachtet werden kann, so ist eine Beziehung zwischen der Länge der vom Stern beschriebenen Sehne und ihrem Abstand von der Mitte der Ellipse herzustellen. Man bezeichne die erstere mit $\mu$ und den letzteren mit $d$, lege ein rechtwinkliges Koordinatensystem durch die beiden Axen $a$ und $b$ der Ellipse und nenne $\alpha$ den Winkel, unter dem die Sehne die $x$-Axe schneidet. \HistoricalHead{289}{R}{ÜBER DAS KREISMIKROMETER. BEMERKUNGEN.}\SourceLeaf{294}Dann sind die Gleichungen der Ellipse und der Sehne
\[x^2(1-\lambda^2)+y^2=b^2,\qquad y\cos\alpha=x\sin\alpha+d,\]
\noindent also die Schnittpunkte beider entsprechend dem Ein- und Austritt des Sterns
\[x(1-\lambda^2\cos\alpha^2)=-d\sin\alpha\pm\surd\bigl\{(1-\lambda^2)(a^2(1-\lambda^2\cos\alpha^2)-d^2)\bigr\}\]
\noindent und hieraus folgt für die Länge der Sehne
\[\frac14\mu^2=\frac14\left(\frac{x_2-x_1}{\cos\alpha}\right)^2=\frac{(1-\lambda^2)(a^2(1-\lambda^2\cos\alpha^2)-d^2)}{(1-\lambda^2\cos\alpha^2)^2}.\]
\noindent\hspace*{\parindent}Führt man den Winkel $\psi$ ein, indem man setzt
\[d^2=a^2\sin\psi^2(1-\lambda^2\cos\alpha^2),\]
\noindent so wird
\[\frac14\mu^2=\frac{a^2(1-\lambda^2)\cos\psi^2}{1-\lambda^2\cos\alpha^2}.\]
\noindent\hspace*{\parindent}Da
\[d=\delta-D,\qquad\mu=(t'-t)\cos\delta,\qquad p=90^0-\alpha,\]
\noindent so folgen die beiden \textsc{Gauss}schen Gleichungen I und II aus den beiden vorstehenden. Ferner hat man für die Abszisse der Sehnenmitte
\[\frac12(x_2+x_1)=-\frac{d\sin\alpha}{1-\lambda^2\cos\alpha^2}.\]
\noindent Die Abszisse des Fusspunktes des vom Mittelpunkt auf die Sehne gefällten Lotes ist gleich
\[-d\sin\alpha.\]
\noindent Der Abstand beider also $=\dfrac{d\lambda^2\sin\alpha\cos\alpha}{1-\lambda^2\cos\alpha^2}$ entsprechend der \textsc{Gauss}schen Gleichung III.

Als Kreismikrometer diente seinerzeit der Rand des Gesichtsfeldes.

Zum Brief vom 13. Februar 1821. — Bedeutet $\varphi$ den Winkel zwischen dem Parallel und dem nach dem Eintrittsort gezogenen Radius des Gesichtsfeldes, so ist die Eintrittsdauer, und damit der mittlere Fehler der Eintrittszeit, $=\dfrac{1}{\cos\varphi}$, wenn dieser bei senkrechtem Eintritt $=1$ gesetzt wird. Hiernach wird das mittlere Fehlerquadrat der AR-Differenz von Stern und Objekt $=\dfrac{1}{\cos\varphi^2}+\dfrac{1}{\cos\varphi^{\prime 2}}$, also das Gewicht wie im obigen Briefe. In gleicher Weise folgt das Gewicht der Deklinationsbestimmung. Auf die Deklination — den Faktor $\cos\delta$ — ist dabei keine Rücksicht genommen.

Mit dem Ausdruck »mora« bezeichnet \textsc{Gauss} die Durchgangsdauer $t'-t$.
\nopagebreak[4]\begin{flushright}\textsc{Brendel}.\end{flushright}
\nopagebreak[4]\begin{center}\rule{.31\textwidth}{.35pt}\end{center}
\par\endgroup\endgroup

%% ---- begin parts/heliometer_295_298.tex (inlined; the line after its last line continues the line that input it)
\par\begingroup
\providecommand{\HeliometerGreek}{}
%% ---- begin parts/goettingen_symbols.tex (inlined; the line after its last line continues the line that input it)
\providecommand{\ObsSec}[2]{#1\mathord{\overset{\mathrm{s}}{,}}#2}
\providecommand{\ObsArc}[2]{#1\mathord{\overset{\prime\prime}{,}}#2}
\providecommand{\ObsJupiter}{\mathord{\tikz[baseline=-.1ex,x=1em,y=1em,line width=.045em]{
  \draw (.02,.48) .. controls (.04,.70) and (.33,.69) .. (.31,.46) .. controls (.29,.29) and (.14,.19) .. (.02,.13)--(.49,.13);
  \draw (.37,.64)--(.37,-.06);}}}
\providecommand{\ObsVesta}{\mathord{\tikz[baseline=-.1ex,x=1em,y=1em,line width=.045em]{
  \draw (.04,.02) rectangle (.40,.38);
  \draw (.22,.38)--(.22,.48) (.12,.63)--(.22,.48)--(.32,.63);}}}

\par\Needspace{13\baselineskip}\SourceLeaf{295}\NoSourceHead
\begin{center}{\Large [ÜBER DAS HELIOMETER.]}\par\bigskip
{\large\textls[140]{BRIEFWECHSEL.}}\par\medskip
\textsc{Gauss} an \textsc{Gerling}, Göttingen, 17. Junius 1814.\end{center}\nopagebreak[4]
\noindent\hspace*{\parindent}\mbox{. . . . . .}\quad Die Art, wie unser Heliometer das Repetiren bewirkt, ist äusserst einfach. Die Hauptsache ist, dass beide Objectivhälften für sich beweglich sind; nur die eine Hälfte gibt aber feine Ablesung, diese heisse $A$, die andere $B$. Jedes Halbobjectiv macht von jedem Objecte ein Bild. Die Objecte seien 1, 2, so habe ich vier Bilder $A_1$, $A_2$, $B_1$, $B_2$. Ich bringe erst (gleichviel auf welche Art) $A_1$ mit $B_2$ in Berührung und lese ab; dann bringe ich durch Bewegung von $A$, $A_2$ mit $B_1$ in Berührung und lese wieder ab, so gibt der Unterschied den doppelten Winkel; jetzt lasse ich $A$ ruhen und bringe durch Bewegung von $B$ wieder $A_1$ mit $B_2$ in Berührung, dann wieder durch Bewegung von $A$, $A_2$ mit $B_1$ und lese wieder ab; auf diese Weise erhalte ich das vierfache etc.; beide Objectivhälften bewegen sich hiebei immer wechselsweise in einerlei Sinn und die Repetition kann so weit getrieben werden als es die Grösse der Scale (die von der Weite des Rohrs abhängt und etwa $1^0 30'$ bis $1^0 35'$ beträgt) erlaubt. Da der Mittelpunkt des Oculars hiebei immer mit den Mittelpunkten von $A$, $B$ ein gleichschenklichtes Dreieck machen muss, so ist das Ocular selbst beweglich und kann mit Hülfe einer Scale immer schnell und scharf gestellt werden. Uebrigens werden aber die Beobachtungen erst dann ihren vollen Werth erhalten, wenn der Heliometer eine bessere Aufstellung hat; ich habe in München ein \textls[120]{parallatisches} Stativ bestellt, wodurch ich im Stande sein werde, helle und schwache Gegenstände bei Nacht und bei Tage leicht aufzufinden, auch wie ich hoffe \HistoricalHead{291}{R}{ÜBER DAS HELIOMETER.}\SourceLeaf{296}den Positionswinkel unmittelbar zu messen, ein Vortheil, der bei der gewöhnlichen Aufstellung wegfällt. Die vier Vergrösserungen schätze ich auf 50, 70, 100, 150mal. Seit einigen Tagen beobachte ich einen sehr kleinen Sonnenfleck (nur ein Paar Secunden gross), ich hoffe, dass \textsc{Nicolai} ihn zugleich am P[assagen]-I[nstrument] beobachten wird; dann werden sich gute Resultate ergeben. Ich dachte ihn zugleich am Quadranten zu beobachten, allein es ist nur an Einem Mittage heiter gewesen, und da zeigte das elende Fernrohr desselben den Fleck beinahe gar nicht; auch ist die Zeit beinahe zu kurz für Einen Beobachter, beide Ränder und den Flecken zu nehmen und sechsfach abzulesen.\quad\mbox{. . . . . .}
\begin{center}\small\rule{.94\textwidth}{.35pt}\par
[\textsc{Wilhelm Olbers}, Sein Leben und seine Werke, II 1, Berlin 1900, S. 555. 586. 592.]\par
\rule{.94\textwidth}{.35pt}\end{center}
\par\Needspace{7\baselineskip}\begin{center}\textsc{Gauss} an \textsc{Olbers}, Göttingen, 7. Juli 1814.\end{center}\nopagebreak[4]
\noindent\hspace*{\parindent}\mbox{. . . . . .}\quad Mein Heliometer gibt die Rotation der Objektive nur in Graden an; ein geübtes Auge fehlt aber beim Schätzen wohl nicht leicht über $3'$, und das gibt erst bei einer Distanz von $19'$ einen Fehler von $1''$\mbox{. . . . . .}\quad Sonst denke ich die Declinationen künftig noch auf eine andre Art zu bestimmen. Ich gebe den Objectiven eine solche Stellung, dass ihre Bewegung in der Richtung eines Stundenkreises geschieht (wie es auch bei einem Faden wird sein müssen), entferne sie ungefähr um den Declinationsunterschied und bediene mich dann des Feldes als Kreismikrometer. Da ich sodann die beiden Objecte sehr nahe an Einem Rande durchgehen lassen kann, so erhalte ich, wie Sie wissen, den Declinationsunterschied, oder vielmehr die Correction dessen, was der Hel[iometer] unmittelbar angibt, mit grosser Schärfe. — Von Doppeltsternen habe ich nur einen, {\HeliometerGreek β} Scorpii, erst einmal beobachtet, ich fand den Abstand $\ObsArc{13}{6}$.\quad\mbox{. . . . . .}
\par\Needspace{7\baselineskip}\begin{center}\textsc{Gauss} an \textsc{Olbers}, Göttingen, 3. April 1815.\end{center}\nopagebreak[4]
\noindent\hspace*{\parindent}\mbox{. . . . . .}\quad Die \textsc{Fraunhofer}schen Heliometer werden noch neue theoretisch-dioptrische Untersuchungen veranlassen, wobei noch ganz besondre Schwierigkeiten Statt finden. Da diese Instrumente bis $1\frac23$ Grad \mbox{. . . .}\ messen, und es selbst sehr wichtig sein wird, aus grossen Winkeln den Werth der \HistoricalFoot{}{$37^{\ast}$}\HistoricalHead{292}{L}{PRAKTISCHE UND SPHÄRISCHE ASTRONOMIE. BRIEFWECHSEL.}\SourceLeaf{297}Scale abzuleiten, so kommt der Umstand in Betracht, dass nach aller Strenge die Verschiebung des Objectivs dem Winkel nicht proportional ist. Soll man nun die Tangente der Hälfte, den Sinus der Hälfte oder noch etwas anderes nehmen? Das soll billig theoretisch entschieden werden, aber hier eben ist nun die Schwierigkeit. Wohin soll man eigentlich das Bild setzen von Strahlen, die nicht parallel mit der Axe auf ein Objectiv fallen? Ich denke mir einen Hauptstrahl, der auf die Mitte des Objectivs $C$ (geneigt gegen die Axe) fällt. Die Ebene durch den Strahl und die Axe gehe durch $CD$, und $D$ sei dem $C$ unendlich nahe, so kann man allerdings den Punkt bestimmen, wo die auf $C$ und $D$ fallenden Parallelstrahlen sich schneiden, und wenn das Objectiv nach richtigen Principien gearbeitet ist, d. i. so, dass die sogenannte Abweichung wegen der Kugelgestalt gehoben ist, so werden auch alle übrigen Parallelstrahlen, die in derselben Ebene durch $CD$ auffallen, sich sehr nahe in eben dem Punkte vereinigen.
\begin{center}%% ---- begin parts/figure_heliometer_circle.tex (inlined; the line after its last line continues the line that input it)
\GaussFigure{o-041}{\begin{tikzpicture}[x=1.1cm,y=1.1cm,line width=.55pt]
\draw (0,0) circle[radius=1];
\draw (0,1)--(0,.96) (0,.88)--(0,.77) (0,.69)--(0,.59)
 (0,.52)--(0,.40) (0,.30)--(0,.22) (0,.14)--(0,-.02)
 (0,-.13)--(0,-.24) (0,-.32)--(0,-.40) (0,-.48)--(0,-.65)
 (0,-.72)--(0,-.82) (0,-.90)--(0,-1);
\draw (-.055,.195)--(.055,.305) (-.055,.305)--(.055,.195);
\draw (-.055,-.055)--(.055,.055) (-.055,.055)--(.055,-.055);
\draw (-.435,-.055)--(-.325,.055) (-.435,.055)--(-.325,-.055);
\node[anchor=west,inner sep=2pt] at (.10,.25) {$D$};
\node[anchor=west,inner sep=2pt] at (.10,0) {$C$};
\node[anchor=east,inner sep=2pt] at (-.46,0) {$E$};
\end{tikzpicture}}
\end{center}
\noindent Allein dasselbe darf man nicht von den Parallelstrahlen behaupten, die seitwärts (im $E$) auffallen; mit einem Wort, der Brennpunkt, aus $C$ und $D$ bestimmt, wird ein andrer sein, als aus $C$ und $E$ bestimmt. Beträchtlich wird der Unterschied freilich nicht sein, aber allgemein zu reden von derselben Ordnung, wie der Unterschied zwischen Bogen und Sinus. Vielleicht wird man auf 3erlei verschiedene Art rechnen müssen, je nachdem die Objecte sind, die man zusammenbringt: anders wenn zwei Punkte einander decken sollen (wie Sterne und kleine Löcher etc.), anders wenn zwei Linien der Länge nach sich berühren (wie die Sonnenränder), anders wenn zwei Linien sich bloss an den Endpunkten berühren. Von einer andern Seite betrachtet, scheint es mir doch, als ob man den Brennpunkt immer aus $C$ und $D$ bestimmen müsse, ohne sich um $E$ zu bekümmern. Ich habe mir zum Behuf dieser Rechnung von \textsc{Fraunhofer} die vier Halbmesser der Glasflächen ausgebeten.\quad\mbox{. . . . . .}
\par\Needspace{7\baselineskip}\begin{center}\textsc{Gauss} an \textsc{Olbers}, Göttingen, 29. Mai 1815.\end{center}\nopagebreak[4]
\noindent\hspace*{\parindent}\mbox{. . . . . .}\quad Mein parallatisches Stativ ist denn endlich angekommen. Es ist ein treffliches Kunstwerk, freilich etwas complicirt. Es hat mir viel Vergnügen gemacht, für die mannichfaltigen Berichtigungen dabei Methoden aus\HistoricalHead{293}{R}{ÜBER DAS HELIOMETER.}\SourceLeaf{298}zusinnen. Bisher habe ich sie aber erst im Groben gemacht, da in dem neuen Ocular erst Spinnenfäden eingezogen werden müssen, woran es bisher gefehlt hat.\quad\mbox{. . . . .}\quad Aber auch bei der frühern groben Berichtigung fand ich die Venus sogleich am Tage. Sehen Sie zur Probe die Messung des Venusdurchmessers am 16. Mai Nachmittags
\begin{center}\GaussNewcommand{\arraystretch}{1.15}\begin{tabular}{clrrc}
Abfahrtspunct&Partes&50&$56{,}4$&1fach\\
2fach&&50&$13{,}6$&$21{,}40=\ObsArc{12}{08}$\\
4fach&&49&$71{,}1$&$21{,}32=12{,}04$\\
6fach&&49&$30{,}0$&$21{,}07=11{,}90$\\
8fach&&48&$88{,}6$&$20{,}97=11{,}84$\\
10fach&&48&$47{,}6$&$20{,}88=11{,}79$.
\end{tabular}\end{center}
\noindent\hspace*{\parindent}Die theoretische Schwierigkeit, wovon ich Ihnen in meinem letzten Briefe schrieb, hat insofern eine praktische Wichtigkeit, als ich gern den genauen Werth der Scale aus einem so grossen Winkel, als das Instrument nur fasst, bestimmen möchte. Ich denke dabei in Zukunft etwa folgendes Verfahren anzuwenden. Ich lasse etwa 6 Stangen $A$, $B$, $C$ etc. ausstecken
\begin{center}%% ---- begin parts/figure_heliometer_rods.tex (inlined; the line after its last line continues the line that input it)
\GaussFigure{o-042}{\begin{tikzpicture}[x=.65cm,y=.65cm,line width=.35pt]
\draw (-.60,0)--(5.60,0);
\draw (0,.18)--(0,.30) (0,.36)--(0,.48);
\draw (2,.08)--(2,.22) (2,.53)--(2,.65) (2,.68)--(2,.76);
\draw (3,.10)--(3,.18) (3,.33)--(3,.48) (3,.60)--(3,.74);
\draw (4,.05)--(4,.74);
\draw (5,.07)--(5,.25) (5,.49)--(5,.73);
\node at (0,1.15) {$A$};\node at (1,1.15) {$B$};
\node at (2,1.15) {$C$};\node at (3,1.15) {$D$};
\node at (4,1.15) {$E$};\node at (5,1.15) {$F$};
\end{tikzpicture}}
\end{center}
\noindent so dass $AB$, $BC$, $CD$ etc. ungefähr unter sich gleich sind und etwa einen Winkel von $1\frac12$ Grad machen, messe die Entfernungen einzeln mit dem Heliometer und $AF$ collective mit dem Kreise durch Repetition. Es fehlt nur noch an einem schicklichen von der Sternwarte aus sichtbaren Platze.\quad\mbox{. . . . . .}
\par\Needspace{7\baselineskip}\begin{center}BEMERKUNGEN.\end{center}\nopagebreak[4]
\begingroup\small
\noindent\hspace*{\parindent}Im Juni 1814 erhielt die Göttinger Sternwarte ein \textsc{Fraunhofer}sches Heliometer, von dem \textsc{Gauss} jedoch keinen häufigen Gebrauch gemacht hat. Auf der alten Sternwarte fehlte anfangs ein brauchbares Stativ, und auf der neuen Sternwarte fand sich zunächst keine günstige Gelegenheit zur Aufstellung des Instruments. Weiterhin war \textsc{Gauss}' Zeit durch andere Arbeiten vollständig in Anspruch genommen. Näheres darüber findet man in dem Aufsatz über \textsc{Gauss}' astronomische Arbeiten, Werke XI 2.
\nopagebreak[4]\begin{flushright}\textsc{Brendel}.\end{flushright}
\endgroup
\nopagebreak[4]\begin{center}\rule{.31\textwidth}{.35pt}\end{center}
\par\endgroup

%% ---- begin parts/instruments_I_299_307a.tex (inlined; the line after its last line continues the line that input it)
\par\begingroup
%% ---- begin parts/instruments_symbols.tex (inlined; the line after its last line continues the line that input it)
\providecommand{\InstrumentMoneyMark}{%
\begin{tikzpicture}[x=.024em,y=-.024em,baseline=-.72em,line width=.055em,line cap=round,line join=round]
\path[use as bounding box] (0,0) rectangle (37,43);
\draw (25,39) .. controls (25,28) and (26,12) .. (26,5)
 .. controls (26,-2) and (32,-1) .. (33,5)
 .. controls (35,12) and (33,17) .. (28,18);
\draw (26,8) .. controls (17,6) and (15,13) .. (20,18)
 .. controls (25,23) and (35,21) .. (36,15)
 .. controls (37,11) and (33,8) .. (29,8);
\draw (16,22) .. controls (21,31) and (31,32) .. (36,24);
\draw (26,38) .. controls (25,44) and (17,45) .. (16,38)
 .. controls (15,34) and (19,34) .. (19,38);
\draw (15,28) .. controls (12,23) and (8,19) .. (6,23)
 .. controls (3,28) and (7,33) .. (9,28)
 .. controls (10,22) and (5,21) .. (3,26)
 .. controls (0,29) and (1,32) .. (3,31);
\end{tikzpicture}}

\par\Needspace{13\baselineskip}\SourceLeaf{299}\NoSourceHead
\begin{center}{\Large [BERICHTE UND ANTRÄGE\par
ZUR ANSCHAFFUNG VON INSTRUMENTEN\par
FÜR DIE GÖTTINGER STERNWARTE.]}\par\medskip
\rule{.80\textwidth}{.35pt}\par
{\small [Aus den Akten des Kuratoriums der Universität Göttingen.]}\par
\rule{.80\textwidth}{.35pt}\par\medskip
[I.]\end{center}\nopagebreak[4]
\noindent\hspace*{\parindent}Unterthänigstes P[ro] M[emoria]\\
die Anschaffung der Instrumente für die\\
neue Sternwarte in Göttingen betreffend.

Da der Bau des Hauptgebäudes der neuen Sternwarte im Wesentlichen jetzt so gut wie vollendet ist, und nach dem Beschluss des hohen königl. Curatorium der Bau der Seitenflügel im nächsten Frühjahr mit Nachdruck betrieben werden wird, so rückt nun die gänzliche Vollendung dieses für die Universität und für die Wissenschaft selbst gleich wichtigen Instituts immer näher. Schon zwölf Jahre sind seit seiner ersten Gründung verflossen. Es ist gewiss, dass die Erwartung des ganzen für die Astronomie sich interessirenden Europa auf die künftige Thätigkeit desselben gerichtet ist. Es ist höchst wünschenswerth, dass diese Thätigkeit sofort nach Vollendung des Baues auf eine würdige Art anfangen könne: allein dazu ist unumgänglich nöthig, dass die Sternwarte im Besitz von wenigstens einigen der erst herbeizuschaffenden Hauptinstrumente sei.

Der ganzen Anlage der neuen Sternwarte, in Rücksicht der Instrumente, wofür sie eingerichtet ist, liegt ein \textls[120]{ganz bestimmter Plan} zum Grunde, bei welchem sowohl auf die bereits vorhandenen, als auf die demnächst aus \HistoricalHead{295}{R}{BERICHTE UND ANTRÄGE ZUR ANSCHAFFUNG VON INSTRUMENTEN.}\SourceLeaf{300}Lilienthal zu erwartenden, als endlich auf die neu anzuschaffenden [Instrumente] ganz bestimmte Rücksicht genommen ist. Da die Hauptinstrumente besonders unter den letztern eine äusserst feste Aufstellung erfordern, so ist für jedes derselben gleich zu Anfang ein besonderes 12 Fuss tiefes Fundament aus festen Quadern gelegt. Freilich hat in dem beträchtlichen seitdem verflossenen Zeitraume die Instrumentalastronomie in mehrern Stücken wichtige Verbesserungen und Abänderungen erhalten, die auch bei jenem Plane einige Modificationen nöthig machen werden: inzwischen werden doch jene Fundamente im Wesentlichen ihre ursprüngliche Bestimmung behalten.

Um nun beurtheilen zu können, was von den neu anzuschaffenden Instrumenten zuerst und am dringendsten nöthig sein wird, muss wenigstens eine allgemeine Uebersicht der Bedürfnisse einer Sternwarte vom ersten Range, wie die hiesige werden soll, vorausgehen, wobei ich jedoch alles weitläuftige Detail vermeiden will.

Die Hauptbedürfnisse einer Sternwarte nach dem heutigen Zustande der praktischen Astronomie lassen sich auf drei Classen zurückführen, Uhren, Sehwerkzeuge und Messwerkzeuge; letztere zerfallen wiederum in bewegliche und feste. Was ausser diesen Rubriken etwa noch erforderlich ist, wie z. B. Barometer, Thermometer und dergl., sind verhältnissmässig nur Kleinigkeiten, bei welchen ich mich hier nicht aufhalten will.

\textls[120]{Uhren.} Die Anzahl der auf einer Sternwarte nothwendigen astronomischen Uhren hängt von der Ausdehnung des Locals ab. Auf einer Sternwarte wie die hiesige alte, welche nur aus Einem Saale besteht, war Eine Hauptuhr hinreichend; auf der neuen Sternwarte werden drei erforderlich sein, nämlich eine in der westlichen Abtheilung, die zweite in der östlichen, die dritte in der Rotunde. Zu diesen drei Pendeluhren muss noch eine tragbare Uhr (Chronometer) hinzukommen, um jene unter sich vergleichen zu können.

Ein freilich nur französischer, aber zu diesem Zweck hinreichend guter Chronometer ist bereits vorhanden; auch ist die Hauptpendeluhr auf der alten Sternwarte von \textsc{Shelton}, obgleich sie schon über 40 Jahre daselbst im Gange ist, noch immer sehr gut, und vollkommen werth, auf der neuen Sternwarte eine der drei Hauptuhren zu werden. Die alte Sternwarte hat zwar ausser derselben noch ein Paar andere Pendeluhren, die indessen nur wenig Werth haben, und hier also nicht in Betracht kommen. Zwei Pendeluhren von der \HistoricalHead{296}{L}{PRAKTISCHE UND SPHÄRISCHE ASTRONOMIE.}\SourceLeaf{301}ersten Güte müssen demnach noch hinzukommen. Zu den allerdringendsten Bedürfnissen gehören indessen dieselben nicht. In der Rotunde ist nicht eher eine Uhr nöthig, als bis das dahin zu setzende Aequatorealinstrument zugleich da ist, so wie in den beiden Abtheilungen der untern Sternwarte die Uhren zugleich mit den daselbst aufzustellenden Instrumenten da sein müssen. Ueberdies hat die Sternwarte in Zukunft aus Lilienthal auch eine Pendeluhr zu erwarten, die wie ich glaube als eine von den Hauptuhren wird dienen können.

\textls[120]{Sehwerkzeuge} d. i. achromatische Fernröhre und Spiegelteleskope. Die alte Sternwarte besitzt von Instrumenten dieser Classe mehrere recht gute; noch weit mehr wird sie aber in Zukunft aus Lilienthal erhalten, wo sich bekanntlich ein grosser Reichthum von Spiegelteleskopen, zum Theil von grossen Dimensionen, befindet. In dieser Beziehung bleibt demnach wenig zu wünschen übrig.

\textls[120]{Bewegliche Messinstrumente.} Aus dieser Classe besass die alte Sternwarte vor noch nicht langer Zeit nur wenig, was auf der neuen einen Platz verdient hätte. Allein durch verschiedne seit drei Jahren aus München von dem berühmten Künstler \textsc{Reichenbach} erhaltene Instrumente nemlich\par
\noindent\hspace*{\parindent}einen 12zolligen \textsc{Borda}ischen Kreis\\
\hspace*{\parindent}einen\enspace 8zolligen Theodolith und\\
\hspace*{\parindent}einen $3\frac12$fussigen Heliometer, zu welchem ich das im vorigen Jahre bestellte parallatische Stativ täglich erwarte, ist diese Lücke schon grossentheils ausgefüllt, so dass nur hauptsächlich noch ein guter Spiegelkreis zu wünschen ist, wie sie der englische Künstler \textsc{Troughton} u. a. verfertigen. Dies Instrument ist indessen theils kein sehr grosses Objekt, theils gehört dessen Anschaffung auch nicht zu den dringendsten Bedürfnissen, indem die Sternwarte einen freilich nur sehr schlecht gearbeiteten Spiegelkreis von einem französischen Künstler besitzt, der wenn auch unbrauchbar zu wirklichen Beobachtungen, doch dazu dienen kann, beim Unterricht die Einrichtung dieses Instruments zu zeigen, welches besonders bei der Schifffahrt so wichtig ist.

Bei allen bisher betrachteten Rubriken fanden wir demnach noch kein sehr dringendes Bedürfniss; allein anders verhält es sich mit den\par
\noindent\hspace*{\parindent}\textls[120]{Festen Messinstrumenten}, welche fast alle erst neu anzuschaffen sind. Von diesen wird daher etwas umständlicher gehandelt werden müssen.
\par\Needspace{4\baselineskip}\SourceLeaf{302}\HistoricalHead{297}{R}{BERICHTE UND ANTRÄGE ZUR ANSCHAFFUNG VON INSTRUMENTEN.}
Dem von Anfang an entworfenen Plane zufolge soll die neue Sternwarte folgende fünf feste Instrumente enthalten, für welche schon im Voraus alle Einrichtungen berechnet und getroffen sind.\par
\noindent\hspace*{\parindent}A. Ein Aequatoreal, in der Rotunde aufzustellen, wofür das Drehdach eingerichtet ist.\par
\noindent\hspace*{\parindent}B. Ein grosses Passageinstrument, unten, in der westlichen Abtheilung.\par
\noindent\hspace*{\parindent}C. Ein grosser Meridiankreis, ebendaselbst.\par
\noindent\hspace*{\parindent}D. Ein kleineres Passageinstrument, in der östlichen Abtheilung.\par
\noindent\hspace*{\parindent}E. Der schon auf der alten Sternwarte seit 60 Jahren befindliche Mauerquadrant ebendaselbst.

Für die Instrumente B, C, D, E sind die oben erwähnten Fundamente gelegt und die beiden Durchschnitte des Gebäudes sowie die Dachklappen eingerichtet.

Es wird nöthig sein, von diesen Instrumenten wenigstens mit einigen Zügen den Gebrauch zu bezeichnen.

Als Hauptzweck aller grossen Sternwarten in wissenschaftlicher Rücksicht muss angesehen werden »die Bewegungen und Stellungen der Himmelskörper auf der Himmelskugel mit der höchsten Präcision zu bestimmen«. Diese Stellungen werden bestimmt durch die sogenannten geraden Aufsteigungen, gerade eben so wie die Oerter auf der Erde durch Breite und Länge bestimmt werden. Am zweckmässigsten ist es, diese Bestimmungen immer dann zu machen, wo die Himmelskörper eben in der Mittagsfläche sich befinden oder wo sie, wie man es nennt, culminiren. Und gerade dies ist die Bestimmung der Instrumente B, C, D, E; die Passageinstrumente B, D dienen für die geraden Aufsteigungen; der Meridiankreis C dient für die Abstände vom Pol, zu welchem Zweck man ehemals den Mauerquadranten E anwandte, der aber nach der neuern Beobachtungsart dazu bei weitem nicht so zweckmässig ist, als der Meridiankreis.

Es gibt aber Fälle, wo die Beobachtung eines Himmelskörpers im Augenblick der Culmination unmöglich ist; dann ist man gezwungen, ihn ausser der Mittagsfläche zu beobachten, und dazu dient das Aequatoreal A, und zwar für gerade Aufsteigung und Abstand vom Pol zugleich. Das Aequatoreal ist also gewissermassen ein Nothbehelf, wo die Meridianinstrumente nicht ausreichen.
\HistoricalFoot{XI 1.}{38}
\par\Needspace{4\baselineskip}\SourceLeaf{303}\HistoricalHead{298}{L}{PRAKTISCHE UND SPHÄRISCHE ASTRONOMIE.}
Aus dieser kurzen Darstellung geht schon hervor, dass die Instrumente B, C als die wichtigsten der ganzen Sternwarte angesehen werden müssen. Diese, wenn sie von der ersten Güte sind, erheben eigentlich die Sternwarte zum ersten Range, und die Beobachtungsregister, welche von den ersten Sternwarten z. B. der Greenwicher jährlich gedruckt werden, enthalten fast gar nicht anderes als die täglichen, mit den Meridianinstrumenten angestellten Beobachtungen, und auf diesen seit 50 oder 60 Jahren gedruckten Greenwicher Beobachtungen beruhet der grösste Theil der heutigen Astronomie. Nicht eher wird sich die Göttinger Sternwarte neben die Greenwicher, Pariser, Mayländer, Palermer und die eben jetzt zur Vollendung kommenden Ofner und Neapler Sternwarten stellen können, als bis sie mit tüchtigen Meridianinstrumenten versehen ist.

Uebrigens muss ich noch bemerken, dass dem Plane nach die Instrumente D, E hauptsächlich für den Unterricht bestimmt sein sollen, oder für solche weniger wichtige Beobachtungen, um derentwillen man etwa Beobachtungen an den Hauptinstrumenten B, C nicht stören oder unterbrechen will. Soll aber der Mauerquadrant, welcher nur ein schlechtes, nichtachromatisches Fernrohr hat (er wurde noch vor Erfindung der achromatischen Fernröhre verfertigt), und an dem mehrere Haupttheile durch den langen Gebrauch sich sehr ausgeschliffen haben, diesen Dienst wirklich leisten können, so muss er ein ganz neues achromatisches Fernrohr, neue Zapfenbewegung u. s. f. bekommen.

Es ergibt sich hieraus, dass, wenn die neue Sternwarte nach gänzlicher Vollendung des Baues nicht noch lange feiern soll, die beiden Hauptinstrumente B und C wenigstens nun bald bestellt werden müssten, zumal da man bei solchen grössern Instrumenten immer mehrere Jahre warten muss. Hiebei muss nun aber noch ein wichtiger Umstand in Betracht gezogen werden.

Der Bestellung des Passageinstruments B stände an sich nichts im Wege und das Beste wäre, dies bei dem berühmten und einzigen Künstler \textsc{Reichenbach} zu thun. Diese Instrumente haben im Wesentlichen jetzt eine sehr bestimmte Einrichtung und nur die Vollkommenheit der Ausführung unterscheidet eines von dem andern. Allein anders verhält es sich mit den Meridiankreisen. Die Instrumente welche diesen Namen führen sind zum Theil von ganz ver\HistoricalHead{299}{R}{BERICHTE UND ANTRÄGE ZUR ANSCHAFFUNG VON INSTRUMENTEN.}\SourceLeaf{304}schiedner Einrichtung und noch ist es nicht ganz entschieden, welcher der höchste Preis gebührt.

Der erste Meridiankreis, welcher in der praktischen Astronomie eine Epoche gemacht hat, war der, welchen die Palermer Sternwarte vor einigen 20 Jahren von dem berühmten \textsc{Ramsden} erhielt, und bei dem Plane zu unserer neuen Sternwarte hat man ohne Zweifel einen solchen im Sinn gehabt. Dieser Kreis kostete damals etwas über 3000 Thaler; seine Grösse ist 5 Fuss im Durchmesser.

Vor etwa 10 oder 12 Jahren vollendete ein ungemein geschickter Künstler in Hamburg, \textsc{Repsold}, einen Meridiankreis, beinahe 4 Fuss im Durchmesser, von einer ganz verschiedenen und sehr sinnreichen Einrichtung, der auch das Eigenthümliche hat, dass er zugleich das Passageinstrument in sich vereinigt. Dies Instrument, von welchem nachher noch weiter die Rede sein wird, ist eine Reihe von Jahren hindurch in einer kleinen auf dem Hamburger Walle erbaueten Sternwarte (die aber in der neuesten Zeit abgetragen wurde) aufgestellt gewesen, und manche vortreffliche Beobachtungen sowohl von dem Künstler selbst, als von Hrn. \textsc{Schumacher}, jetzigem Director der Mannheimer Sternwarte, damit angestellt.

Eine noch viel grössere Celebrität haben aber die seit wenigen Jahren von \textsc{Reichenbach} verfertigten 3fussigen Meridiankreise erworben, welche wiederum eine gänzlich verschiedene Einrichtung haben, und an Genauigkeit alles, was bis dahin geleistet war, übertreffen. Auf vielen der berühmtesten Sternwarten hat man sich beeifert, solche Kreise (deren Preis ehemals gegen 2000 \InstrumentMoneyMark\ war, neuerlich aber wie ich höre bedeutend erhöhet ist) anzuschaffen; der Künstler hat dergleichen für Mayland, Marseille, Ofen, Paris, Neapel, München verfertigt.

So höchst vortrefflich nun diese \textsc{Reichenbach}schen dreifüssigen Kreise auch sind, so scheint es doch fast, als ob ein neuer sechsfüssiger Kreis von dem englischen Künstler \textsc{Troughton}, der seit ein Paar Jahren in Greenwich aufgestellt ist, sie noch übertrifft. Dieser Kreis, den man zum Unterschiede einen Mauerkreis nennt, hat abermals eine ganz andere Einrichtung: aber einer Privatnachricht zufolge soll er 1800 Guinees gekostet haben. Nach ganz neuerlich erhaltenen Nachrichten soll auch \textsc{Reichenbach} wieder auf wichtige \HistoricalFoot{}{$38^{\ast}$}\HistoricalHead{300}{L}{PRAKTISCHE UND SPHÄRISCHE ASTRONOMIE.}\SourceLeaf{305}Abänderungen und Verbesserungen bei seinen Kreisen bedacht gewesen sein, die ihnen vielleicht wieder den entschiedenen Vorrang geben werden.

Da es bei dem Verhältnisse, in welchem das Königreich Hannover zu England steht, wohl nicht für unmöglich angesehen werden muss, dass trotz des hohen Preises eines solchen Mauerkreises auch die Göttinger Sternwarte noch einen solchen Vorzug etwa durch eine ausserordentliche Munificenz des Prinzen Regenten erhalten könnte, und da auf alle Fälle im gegenwärtigen Augenblick die allervorteilhafteste Einrichtung der Meridiankreise noch immer streitig ist, so wäre \textls[120]{von dieser Seite} betrachtet am rathsamsten, den Entschluss hierüber und die Bestellung noch etwas zu verschieben, während von der andern Seite es doch höchst wichtig ist, dass die neue Sternwarte gleich nach der Vollendung auf eine würdige Art in Thätigkeit komme. Man könnte freilich das Passageinstrument B sogleich bestellen, allein mit diesem allein können nur unvollständige Beobachtungen gemacht werden, und die Sternwarte würde noch ganz der Selbstständigkeit ermangeln.

Unter diesen Umständen muss ein Ausweg willkommen sein, wodurch alle Wünsche sich vereinigen lassen, und wodurch ausserdem noch die Möglichkeit gewonnen wird, die Kosten für die neu anzuschaffenden Instrumente auf mehrere Jahre füglicher zu vertheilen. Dieser Ausweg besteht darin, sofort den oben erwähnten \textsc{Repsold}schen Kreis anzuschaffen, den, wie ich jetzt bestimmt weiss, der Künstler für 1300—1400 Thaler (Hamburgisch) abzulassen erbötig ist, mehrere daran zu machende Abänderungen, welche ich wünschte, mit inbegriffen.

Mein Plan ist nicht, dass dies Instrument noch ausser den 5 oben angeführten Instrumenten hinzukommen soll; auf diese Art würde selbst kein Platz dafür da sein. Sondern es sollte dafür das kleinere Passageinstrument D ganz wegfallen, und auf demselben Platze, wohin dieses bestimmt war, jener Kreis aufgestellt werden. Nach den Versicherungen des Baumeisters \textsc{Müller} könnte das Zimmer, wohin dieser Kreis also kommen würde, mit leichter Mühe ganz ausgebaut und so schon gegen den nächsten Herbst das Instrument aufgestellt und gebraucht werden.

Der Vortheil hievon wäre nun sehr evident. Der \textsc{Repsold}sche Kreis wird freilich den neuesten \textsc{Reichenbach}schen und \textsc{Troughton}schen Kreisen an Vollkommenheit nachstehen; allein aus eigner Ansicht des Instruments, aus Be\HistoricalHead{301}{R}{BERICHTE UND ANTRÄGE ZUR ANSCHAFFUNG VON INSTRUMENTEN.}\SourceLeaf{306}richten mehrerer meiner astronomischen Freunde\textsuperscript{*)}\begingroup\GaussNewcommand{\thefootnote}{*)}\footnotetext{Herr v. \textsc{Lindenau}, der das Instrument später als ich gesehen hat, nachdem ein neues Fernrohr von 8 Fuss Länge daran angebracht war, versicherte, dies Fernrohr gehöre zu den vollkommensten die er kenne, und stehe dem 8fussigen Fernrohr am Passageinstrument der Seeberger Sternwarte (von \textsc{Ramsden}) nicht nach.}\endgroup, endlich aus der Prüfung vieler damit gemachten Beobachtungen habe ich die Ueberzeugung, dass dies Instrument, welches Kreis und Passageinstrument in sich vereinigt, ein sehr vortreffliches ist, welches sich füglich dazu qualificirt, solange auf der neuen Sternwarte als Hauptinstrument zu dienen, bis die Instrumente B und C herbeigeschafft sind.

Die neue Sternwarte wird demnach schon 2 oder 3 Jahre früher als sonst möglich wäre, eine würdige Thätigkeit beginnen können, womit sie schon einen sehr ehrenvollen Platz unter den ersten Sternwarten erhält. Es wird nun weniger dringend, die Instrumente B und C sogleich zu bestellen, was besonders in Rücksicht auf C ein grosser Vortheil ist; auch B mag dann immerhin ein Jahr später bestellt werden, als sonst nöthig wäre, obwohl doch gut wäre, nicht gar zu lange damit zu warten.

Auf zwei Einwürfe habe ich noch zu antworten:\par
\noindent\hspace*{\parindent}I. Die Vergrösserung der Kosten betreffend, so ist dieselbe, näher betrachtet, so gut wie gar keine. Das kleine Passageinstrument D, welches nun wegfällt, würde wenigstens 700 Thaler und die oben erwähnten Reparaturen am Mauerquadranten, \textls[120]{welche dann auch wegfallen könnten}, würden auch circa 600 \InstrumentMoneyMark\ betragen. Der Mauerquadrant sollte zu einem doppelten oben angegebenen Zweck dienen; zum Unterricht ist er auch ohne die Reparaturen eben so brauchbar, für eigentliche Beobachtungen von wissenschaftlichem Werth wird er durch den \textsc{Repsold}schen Kreis ersetzt, der doch ohne Vergleich mehr leistet, als der Mauerquadrant selbst nach allen Reparaturen leisten könnte. Sollten also die Kosten auf diese Weise auch noch eine Kleinigkeit mehr betragen als nach dem ursprünglichen Plane der Fall gewesen sein würde, so wird dies mehr als compensirt, durch den Vortheil, gerade die grössten Ausgaben für Instrumente noch ein und mehrere Jahre weiter hinausschieben zu können.\par
\noindent\hspace*{\parindent}II. In Beziehung auf den Unterricht ist das Wegfallen des kleinen Passageinstrumentes, wenn an dessen Stelle der \textsc{Repsold}sche Kreis tritt, \HistoricalHead{302}{L}{PRAKTISCHE UND SPHÄRISCHE ASTRONOMIE.}\SourceLeaf{307}durchaus kein Verlust, sondern wahrer Gewinn. Das kleinere Passageinstrument D zeigte doch nur im Kleinen, was B im Grossen zeigt, und die Zöglinge der praktischen Astronomie erhalten nun Gelegenheit, noch ein Instrument mehr von einer ganz originellen Einrichtung kennen zu lernen. Dass das wichtige Instrument B dabei keiner Gefahr ausgesetzt werde, muss der Direktor verhüten und kann es nach meinen Erfahrungen auch; ganz ungeschickten Händen würde man auch das Instrument D nicht haben Preis geben dürfen.

Das Fundament für D ist glücklicherweise so, dass es mit geringen Abänderungen auch für den \textsc{Repsold}schen Kreis benutzt werden kann.

Noch ein wichtiger Umstand verdient bemerkt zu werden. Ich weiss, dass ein gewisser anderer auswärtiger Astronom gleichfalls Absichten auf dies Instrument hat. Ich habe mich vorher bei Hrn. \textsc{Repsold} versichert, dass es jetzt noch uns zu Gebote steht. Ob dies aber nach einigen Monaten noch der Fall sein würde, wage ich nicht zu verbürgen.

Nach allen hier aufgeführten Gründen, unterwerfe ich es nun dem höhern Ermessen des königl. hohen Curatorium, ob mein hier gethaner Vorschlag Dessen Genehmigung verdiene, und sehe den weitern Verfügungen in tiefster Ehrfurcht entgegen.

\par\Needspace{5\baselineskip}Göttingen den 9. Februar 1815.
\begin{flushright}C. F. \textsc{Gauss}.\end{flushright}
\par\endgroup

%% ---- begin parts/instruments_II_PM_307b_310a.tex (inlined; the line after its last line continues the line that input it)
\par\begingroup
\par\Needspace{11\baselineskip}\hypertarget{orig-native-307-lower}{}\HistoricalHead{302}{L}{PRAKTISCHE UND SPHÄRISCHE ASTRONOMIE.}
\begin{center}[II.]\end{center}\nopagebreak[4]
\noindent\hspace*{\parindent}Unterthänigstes P. M.\\
Die Bestellung der astronomischen\\
Instrumente für die neue Sternwarte\\
in Göttingen betreffend.

Da jetzt die Zeit eingetreten ist, wo wiederum an dem Baue der hiesigen neuen Sternwarte fortgefahren wird, und die gänzliche Vollendung dieses Baues im gegenwärtigen Jahre zu hoffen steht, so scheint es nunmehro Zeit zu sein, Maassregeln wegen Ausrüstung der Sternwarte mit denjenigen Instrumenten zu treffen, durch welche sie erst zu dem ihr gebührenden Range erhoben werden wird. Ich will mich hier in kein weitläuftiges Detail wegen dieser \HistoricalHead{303}{R}{BERICHTE UND ANTRÄGE ZUR ANSCHAFFUNG VON INSTRUMENTEN.}\SourceLeaf{308}Instrumente einlassen, da ich mich in dieser Hinsicht auf ein früheres unterthäniges P. M. beziehen kann, und also nur kurz bemerken, dass, nachdem der Ankauf des \textsc{Repsold}schen Instruments genehmigt worden (welches im Laufe dieses Sommers abgeliefert werden soll) und nachdem die reichhaltige Sammlung von Sehwerkzeugen aus Lilienthal grösstentheils schon hier angelangt ist, unsre \textls[120]{Hauptbedürfnisse} in denjenigen fixen Instrumenten bestehen werden, von welchen ich in vorgedachtem P. M. umständlicher gesprochen habe, nemlich
\begin{center}
\(\left.\begin{tabular}{@{}rl@{}}1)&einem Mittagsfernrohre\\2)&einem Meridiankreis\end{tabular}\right\}\) beide im westlichen Observationszimmer,\par\smallskip
\(\left.\begin{tabular}{@{}rp{.68\textwidth}@{}}3)&einem Aequatoreal, oder\\&einem grossen parallatisch aufzustellenden Refraktor\end{tabular}\right\}\) in der Rotunde.
\end{center}

Solange die Sternwarte diese Instrumente, und besonders die beiden ersten, noch nicht besitzt, wird sie ihre Wirksamkeit auf eine ganz würdige und vollständige Art noch nicht beginnen können, und es scheint daher um so nothwendiger, diese Instrumente jetzt sobald als möglich zu bestellen, da ohnehin von der Bestellung bis zur Vollendung, Ablieferung und Aufstellung derselben immer noch eine geraume Zeit verstreichen wird.

Die erste Frage ist nun, von welchem Künstler diese Instrumente in grösster Vollkommenheit erwartet werden können. Es scheint allgemein anerkannt zu sein, dass die Arbeiten des grossen Künstlers \textsc{Reichenbach} in München von den Arbeiten keines andern jetzt lebenden Künstlers übertroffen werden, und ich glaube daher, dass unsre Sternwarte sich Glück wünschen kann, wenn sie von jenem Künstler ihre Ausrüstung erhält. Allein es ist nicht hinreichend, einem Künstler aufzugeben, ein Instrument von dieser oder jener Benennung in vorgeschriebener Grösse anzufertigen. Bei Nr. 1, dem Mittagsfernrohr, welches seiner Natur nach das am wenigsten zusammengesetzte ist, liesse sich dies allenfalls thun. Allein die Instrumente, welche den Namen Meridiankreis führen, sind, obgleich sie einen und denselben letzten Zweck haben, in den letzten 25 Jahren von so mannichfaltiger Einrichtung gebauet, und jede Einrichtung hat so manche eigenthümliche Vortheile, dass es unter den Astronomen noch unentschieden ist, welcher Gattung von Kreisen der Preis der grössten Vortrefflichkeit beizulegen sei. Die Meridiankreise, mit welchen \textsc{Piazzi} in Palermo, \textsc{Pond} in Greenwich, \textsc{Oriani} und \textsc{Bouvard} in Mayland und \HistoricalHead{304}{L}{PRAKTISCHE UND SPHÄRISCHE ASTRONOMIE.}\SourceLeaf{309}Paris, \textsc{Bessel} in Königsberg observiren (resp. von \textsc{Ramsden}; \textsc{Troughton}; \textsc{Reichenbach}; \textsc{Carry}) sind gewissermaassen ganz verschiedene Instrumente, und eben jetzt ist \textsc{Reichenbach} wiederum mit einer ganz neuen Art beschäftigt, nach welcher er Kreise, für Ofen, Turin, Warschau und München bestimmt, construiren will. — Eine ähnliche, wenn auch nicht ganz so grosse, Mannichfaltigkeit findet auch bei No. 3, dem Aequatoreal, statt.

Unter dieser Umständen scheint in der That nichts wünschenswerther und nothwendiger, als eine mündliche Rücksprache des Astronomen mit dem Künstler, wo beide ihre Ideen gegenseitig austauschen, Vortheile und Nachtheile gegen einander abwägen, und wo die Bedürfnisse der Wissenschaft, die Bedenklichkeiten, welchen diese oder jene Einrichtungen ausgesetzt sein möchten, die Hülfsmittel, welche das Genie des Künstlers findet, die Schwierigkeiten zu überwinden, gehörig erwogen und ausgeglichen werden können, nicht zu gedenken, dass die persönliche Communication des Astronomen mit dem Künster auch im Allgemeinen für die künftige Aufstellung, Behandlung und Schonung der Instrumente, wenn er deren Bau in der Werkstatt des Künstlers selbst gesehen hat, von dem allergrössten Nutzen sein muss.

Auch in anderen ähnlichen Fällen hat man eine solche Maassregel für dienlich gehalten. So wurde vor Erbauung der Palermer Sternwarte \textsc{Piazzi} von der Neapolitanischen Regierung nach England geschickt, um bei \textsc{Ramsden} die Instrumente zu bestellen, und hielt sich dort selbst mehrere Jahre auf, um die Vollendung zu betreiben (welches letztere glücklicherweise bei \textsc{Reichenbach} nicht nöthig sein wird, wenn er einmal die Verfertigung übernommen haben wird); gleicherweise wurden \textsc{Pasquich} von Ofen, \textsc{Tralles} von Berlin nach München geschickt, und noch mehrere ähnliche Beispiele liessen sich anführen, wenn es nöthig wäre.

Sollte königl. Curatorium diesen Ansichten Beifall schenken, und für gut finden, mich mit dem Auftrage der Reise nach München und der persönlichen Communication mit Herrn \textsc{Reichenbach} zu beehren, so scheint mir die Zeit der bevorstehenden Osterferien dazu am gelegensten, wo, eingezogener Erkundigung zu Folge, \textsc{Reichenbach} in München anwesend sein wird. Ich würde dann suchen, diesen grossen Künstler zur Uebernahme der Verfertigung unsrer Bedürfnisse zu disponiren, alles Nöthige mit ihm verabreden, und nach meiner Zurückkunft dem königl. Curatorium von den Resultaten der Verab\HistoricalHead{305}{R}{BERICHTE UND ANTRÄGE ZUR ANSCHAFFUNG VON INSTRUMENTEN.}\SourceLeaf{310}redung, den Bedingungen, unter welchen der Künstler die Instrumente liefern will u. s. w. Bericht abstatten, damit sodann die definitive Bestellung vom k. Curatorium verfügt werden könne, und die hiesige neue Sternwarte die gewisse Aussicht erhalte, sobald als möglich mit den andern vom ersten Range ehrenvoll wetteifern zu können.
\begin{flushright}Unterthänigst\end{flushright}
Göttingen den 24. März 1816.
\begin{flushright}\textsc{Carl Friedrich Gauss}.\end{flushright}
\par\endgroup

%% ---- begin parts/instruments_travel_310b_317.tex (inlined; the line after its last line continues the line that input it)
\par\begingroup
\par\Needspace{11\baselineskip}\hypertarget{orig-native-310-lower}{}\HistoricalHead{305}{R}{BERICHTE UND ANTRÄGE ZUR ANSCHAFFUNG VON INSTRUMENTEN.}\HistoricalFoot{XI1.}{39}
\begin{center}Unterthänigster Bericht\par\smallskip
Ueber meine Reise nach München und Benedictbeurn\par
wegen der astronomischen Instrumente.\end{center}

\noindent\hspace*{\parindent}In Folge des mir unter dem 28. März d. J. [1816] ertheilten höhern Auftrages habe ich die Reise nach München und Benedictbeurn am 18. April angetreten, mich mit den dortigen Instituten zur Verfertigung astronomischer Instrumente genau bekannt gemacht, und besonders mit dem Salinenrath \textsc{von Reichenbach} wegen derjenigen Instrumente, deren Bedürfnis für die neue Sternwarte am dringendsten sein wird, eine zwar nur provisorische, aber umständliche Rücksprache genommen. Ich habe jetzt die Ehre, hier dem hohen Curatorium über das Wesentliche unterthänigen Bericht abzustatten.

Vor etwa 10 oder 12 Jahren bildete sich in München das Institut zur Verfertigung astronomischer Instrumente, welches mit Recht eine so grosse Celebrität erhalten, und beinahe allen Sternwarten des festen Landes Instrumente geliefert hat, die den besten englischen von den Kennern gleichgesetzt und in mehr als Einer Rücksicht selbst vorgezogen werden. Die Seele dieses Institutes war der damalige k. bayrische Artilleriehauptmann, jetzt Salinenrath \textsc{von Reichenbach}, der mit seinen grossen Talenten für die Mechanik feine theoretische Einsichten verbindet, und sich auch als Schriftsteller (über die eisernen Brücken) bekannt gemacht hat. Die neue von ihm erfundene höchst sinnreiche Theilungsmethode würde allein schon allen seinen Instrumenten einen entschiedenen Vorzug geben, wenn sie sich auch nicht durch eine Menge anderer eigenthümlicher Vollkommenheiten empföhlen. In Verbindung mit ihm trat der Geheime Rath \textsc{von Utzschneider}, welcher einen Theil seines \HistoricalHead{306}{L}{PRAKTISCHE UND SPHÄRISCHE ASTRONOMIE.}\SourceLeaf{311}grossen Vermögens zur Unterstützung des Instituts verwandte, und besonders in der ihm gehörenden vormaligen Abtei Benedictbeurn (16 Stunden jenseits von München) für den optischen Theil der Instrumente sehr ins Grosse gehende Anlagen machte. In der dortigen Glasfabrik wird, nach langen Versuchen, wobei keine Kosten gespart wurden, sowohl das Crownglas als das Flintglas jetzt in einer bisher nie erreichten Vollkommenheit verfertigt; die optischen Gläser werden nach eigenthümlichen Methoden bearbeitet, und die dort verfertigten achromatischen Fernröhre lassen die englischen jetzt hinter sich zurück, wie ich weiterhin noch näher anzeigen werde. Endlich trat dem Verein noch ein geschickter Mechaniker in München Namens \textsc{Liebherr} bei, welcher besonders die Verfertigung der astronomischen Uhren besorgte. Alle diese Anstalten bildeten Ein Ganzes, und die sämmtlichen daraus hervorgegangenen Instrumente sind mit der Firma: \textsc{Reichenbach, Utzschneider} und \textsc{Liebherr} bezeichnet.

Seit einigen Jahren ist nun zwar diese Verbindung wieder aufgehoben: allein die drei Werkstätten, obgleich nicht mehr unter Einer Verwaltung stehend, liefern fortwährend dieselben Arbeiten, und unterstützen dabei einander wechselseitig. Der Salinenrath \textsc{von Reichenbach} hat auf die grössern und feinern astronomischen Messwerkzeuge nach allen Theilen Europens so viele Bestellungen, dass seine grosse mit zahlreichen Arbeitern besetzte Werkstatt sie kaum bestreiten kann, zumal, da er die delicatesten Arbeiten dabei eigenhändig ausführt, wozu er, da der Maschinenbau im Grossen bei den bayrischen Salinen ihn immer sehr beschäftigt, nur einen Theil seiner Zeit verwenden kann. — Das optische Institut in Benedictbeurn besteht jetzt für sich unter der unmittelbaren Leitung eines sehr talentvollen und thätigen Mannes, \textsc{Fraunhofer}, und liefert die Fernröhre, so wie alle astronomischen Instrumente, bei welchen die Fernröhre die Hauptsache sind. — \textsc{Liebherr} macht sein Hauptgeschäft aus der Verfertigung astronomischer Uhren, an denen er neuerdings eine sinnreiche ihm eigenthümliche Verbesserung angebracht hat.

Nach dieser allgemeinen Uebersicht komme ich auf die Bedürfnisse unsrer neuen Sternwarte. Ich darf mich dabei auf meine früheren unterthänigen Darstellungen beziehen, wo ich ausführlich entwickelt habe, dass, ganz dem ersten ursprünglichen Plane von 1803 gemäss, nachdem nur das \textsc{Repsold}sche Instrument (über dessen baldige Ablieferung ich posttäglich bestimmte Nach\HistoricalHead{307}{R}{BERICHTE UND ANTRÄGE ZUR ANSCHAFFUNG VON INSTRUMENTEN.}\HistoricalFoot{}{39\textsuperscript{*}}\SourceLeaf{312}richt erwarte) an die Stelle des kleinern Passageinstruments und der Renovation des Mauerquadranten getreten ist, das wesentliche Bedürfnis noch in folgendem besteht:
\begin{center}\begingroup\fontsize{9.5}{12}\selectfont
\(\text{Fixe Instrumente}\left\{\begin{array}{@{}l@{\;}l@{}}
\begin{tabular}{@{}l@{}}im westlichen\\Observationszimmer\end{tabular}&\left\{\begin{tabular}{@{}rl@{}}I.&Der Meridiankreis.\\II.&Das Passageinstrument.\end{tabular}\right.\\[3pt]
\text{in der Rotunde}&\begin{tabular}{@{}rp{.39\textwidth}@{}}III.&\textls[120]{Entweder} ein Aequatoreal \textls[120]{oder} ein grosses parallatisch aufzustellendes achromatisches Fernrohr\end{tabular}
\end{array}\right.\)\par\smallskip
und dazu . . . . . . . . . . . . . . .\quad IV. Zwei astronomische Pendeluhren.
\par\endgroup\end{center}

Ich werde mich nun über diese vier Artikel umständlich erklären.
\begin{center}\textls[120]{I. Der Meridiankreis.}\end{center}\nopagebreak[4]
\noindent\hspace*{\parindent}Bei dem gegenwärtigen Zustande der praktischen Astronomie hat man dieses Instrument gewissermaassen als das wichtigste auf einer Sternwarte des ersten Ranges zu betrachten, und da man dergleichen Kreise seit 30 Jahren von der mannichfaltigsten Art gebauet hat, so war es ein Hauptaugenmerk meiner Reise, über die vortheilhafteste Einrichtung mit \textsc{Reichenbach} Rücksprache zu nehmen. Ich wusste bereits vorher, aus Briefen von \textsc{Reichenbach}, dass dieser jetzt damit umgeht, den astronomischen Kreisen eine ganz neue Einrichtung zu geben. Ich fand in München bereits vier solcher neuer Kreise in Arbeit, von denen drei für die Sternwarten in Ofen, Turin und Warschau bestellt sind, der vierte ohne jedoch noch bestimmt bestellt zu sein, für eine andere Sternwarte gewünscht wird. Da ich an diesen Kreisen während meines Aufenthalts in München täglich habe arbeiten sehen, die Zeichnungen davon immer vor Augen gehabt und mich mit dem Künstler über ihre Eigenthümlichkeiten besprochen habe, so kann ich aus Ueberzeugung sagen, dass diese Gattung von Kreisen, von einem Künstler wie \textsc{Reichenbach} ausgeführt, meiner Meinung nach keiner andern nachsteht, vielmehr wesentliche eigenthümliche Vorzüge hat. Der Preis eines solchen Meridiankreises ist 3500 Gulden bayrisch (24 fl.-Fuss). Das Fundament für den Meridiankreis auf der neuen Sternwarte, welches schon seit 1803 liegt, deutet zwar darauf hin, dass damals die Absicht gewesen sein mag, einen solchen Kreis zu haben wie der \textsc{Ramsden}sche, mit welchem \textsc{Piazzi} in Palermo beobachtet, und welcher 450 Guinees gekostet hat, und gegenwärtig in England wahrscheinlich noch beträchtlich \HistoricalHead{308}{L}{PRAKTISCHE UND SPHÄRISCHE ASTRONOMIE.}\SourceLeaf{313}höher zu stehen kommen würde. Inzwischen kann jenes Fundament, wie ich mich durch genaue Ausmessung jetzt versichert habe, auch eben so gut für einen Kreis von der neuen \textsc{Reichenbach}schen Einrichtung dienen; und ich halte mich überzeugt, dass die neue Sternwarte, wenn sie einen solchen Kreis besitzen wird, nicht bloss mit der Palermer Sternwarte, sondern auch mit der Greenwicher \textls[120]{rühmlich} wird wetteifern können, obgleich der \textsc{Troughton}sche Meridiankreis, welchen letztere besitzt, einer Privatnachricht zu Folge 1800 Guinees gekostet hat.

Ich trage daher darauf an, einen Meridiankreis von der neuen Einrichtung bei H. \textsc{von Reichenbach} sofort bestellen zu dürfen, wo hoffentlich der vierte noch nicht bestimmt bestellte und schon ziemlich vorgerückte noch zu erhalten stehen wird. Aber auch in diesem günstigen Falle wird bis zur Vollendung noch wenigstens Ein Jahr gewartet werden müssen, und noch viel länger, wenn über den vierten schon anderweitig disponirt und ein fünfter erst von neuem anzufangen wäre.
\begin{center}\textls[120]{II. Das Passageinstrument.}\end{center}\nopagebreak[4]
\noindent\hspace*{\parindent}Zwei Passageinstrumente von \textsc{Reichenbach} habe ich auf meiner Reise zu sehen Gelegenheit gehabt, ein 6füssiges in München, welches der dortigen Sternwarte gehört, und ein kleineres auf der Sternwarte des Pater \textsc{Placidus Heinrich} in Regensburg; an beiden ist die Arbeit des Meisters würdig. Der Preis eines sechsfüssigen Passageinstrumentes, dergleichen \textsc{Reichenbach} auch nach Ofen, Mayland, Neapel und Pisa geliefert hat, ist 2100 fl., und ich glaube behaupten zu können, dass mit einem solchen Instrumente eben so viel geleistet werden kann, wie mit dem 8füssigen von \textsc{Ramsden} auf der Seeberger Sternwarte, welches ich genau kenne, und welches viel mehr gekostet hat. Uebrigens habe ich mit \textsc{Reichenbach} noch verschiedene nicht unwichtige an dem Passageinstrumente anzubringende Verbesserungen verabredet. \textsc{Reichenbach} erklärte sich auch bereit, Passageinstrumente von grösserer Dimension als sechsfüssig, auf Verlangen zu liefern; allein aus andern wichtigen Rücksichten hält er selbst es nicht für rathsam, über diese Grösse hinauszugehen. Da ein solches Passageinstrument gleichfalls nicht unter Einem Jahre nach der Bestellung geliefert werden kann, so trage ich unterthänigst darauf an, diese Bestellung jetzt machen zu dürfen.
\par\Needspace{10\baselineskip}\SourceLeaf{314}\HistoricalHead{309}{R}{BERICHTE UND ANTRÄGE ZUR ANSCHAFFUNG VON INSTRUMENTEN.}
\begin{center}\textls[120]{III. Aequatoreal — oder parallatisch montirtes achromatisches}\par
\textls[120]{Fernrohr.}\end{center}\nopagebreak[4]
\noindent\hspace*{\parindent}Der Bau der neuen Sternwarte ist so, dass nur das Eine \textls[120]{oder} das andere von diesen beiden Instrumenten wird aufgestellt werden können, und zwar in der Rotunde mit dem Drehdach: bei der wahrhaft unvergleichlichen Vortrefflichkeit, welche beide Arten von Instrumenten, nemlich die Aequatoreale von \textsc{Reichenbach} und die grossen Achromate von \textsc{Fraunhofer} haben, ist es in der That schwer, sich zu einer Wahl zu entschliessen. Glücklicherweise haben beide Instrumente gewissermaassen ähnliche Bestimmungen, nur dass bei dem Aequatoreal mehr das Messen, bei dem parallatisch montirten Achromat mehr das Sehen die Hauptsache ausmacht. Unsrer Sternwarte würde eine Hauptzierde fehlen, wenn sie nicht entweder das eine oder das andere hätte; allein welches von beiden auch gewählt werde, so wird die Entbehrung des andern nicht zu sehr empfunden werden. Beide Instrumente gehören übrigens zu den kostbarsten: wenn dagegen in Rücksicht der Dringlichkeit eine Rangordnung gemacht und die Anschaffung der Instrumente nicht auf Einmal geschehen soll, so leidet es keinen Zweifel, dass dieses Nr. III dem Meridiankreis und dem Passageinstrument nachstehen müsse. Das Aequatoreal von \textsc{Reichenbach}, welches der Münchner Sternwarte gehört, habe ich dort genau kennen gelernt: es ist ein Meisterstück der Kunst; ähnliche Instrumente hat H. \textsc{von Reichenbach} nach Ofen, Neapel und Pisa geliefert. Der Preis ist, wenn ich nicht irre, 3500 Gulden. — Einen grossen Achromat von 10 Fuss Brennweite, \(7\frac14\) Zoll Oeffnung, parallatisch montirt und vermittelst eines Uhrwerks der täglichen Bewegung der Himmelskörper von selbst folgend, hat das optische Institut in Benedictbeurn nach Neapel geliefert, und dasselbe hat 4500 Gulden gekostet: noch niemals war bisher ein Refraktor von dieser Grösse verfertigt worden. Allein seitdem ist man noch weiter fortgeschritten: ich fand in Benedictbeurn die Gläser zu einem riesenhaften Achromat von 15 Fuss Brennweite und 9 Zoll Oeffnung vollendet, es fehlte aber noch an der Aufstellung, so dass sich die Wirkung am Himmel noch nicht beobachten liess. Der Geheime Rath \textsc{von Utzschneider} äusserte seine Bereitwilligkeit, dieses ganz einzige Instrument, wenn es vollendet sein würde, auf einige Zeit auf die hiesige Sternwarte zu schicken, ohne dass diese eine Verbindlichkeit übernähme, \HistoricalHead{310}{L}{PRAKTISCHE UND SPHÄRISCHE ASTRONOMIE.}\SourceLeaf{315}sondern nur, damit erprobt würde, was sich durch die optische Kunst leisten lasse, deren möglichste Vervollkommnung, ohne Rücksicht auf Gewinn, die Tendenz des Instituts in Benedictbeurn ist.

Bei so bewandten Umständen möchte ich vorschlagen, die Bestellung des in der Rotunde aufzustellenden Instruments, ja selbst noch die Entscheidung zwischen Aequatoreal oder parallatischem Refraktor, noch eine Zeitlang zu verschieben, bis erst astronomische Erfahrungen den Werth der grossen Verbesserungen der optischen Werkzeuge in Benedictbeurn noch mehr zu würdigen erlauben.
\begin{center}\textls[120]{IV. Astronomische Uhren.}\end{center}\nopagebreak[4]
\noindent\hspace*{\parindent}Die neue Sternwarte bedarf wegen der Ausdehnung des Gebäudes dreier Pendeluhren, wovon eine im westlichen, eine im östlichen Observationszimmer und eine in der Rotunde nöthig sein wird. Es brauchen jedoch nur zwei neue angeschafft zu werden, indem die \textsc{Shelton}sche, obgleich schon beinahe ein halbes Jahrhundert auf der alten Sternwarte befindlich, noch immer eine sehr gute Uhr und für den zweiten Platz auf der neuen Sternwarte vollkommen zureichend ist. Von den beiden neuen Uhren müsste wenigstens die Eine von höchster Vollkommenheit sein, während an die andere nicht ganz eben so hohe Forderungen gemacht zu werden brauchen. Der Mechaniker \textsc{Liebherr}, welcher auch theils nach Neapel, theils nach Ofen, theils behuf der astronomischen Beobachtungen bei der grossen Vermessung von Bayern astronomische Uhren geliefert hat\begingroup\GaussNewcommand{\thefootnote}{*)}\footnote{Letztere ist mir von dem Astronomen H. \textsc{Soldner}, der stets mit dieser Uhr beobachtet hat, sehr gerühmt.}\endgroup, macht sich anheischig, eine astronomische Pendeluhr in grösster Vollkommenheit etwa 6 Monat nach der Bestellung zu liefern. Das einzige, was dabei Bedenken machen könnte, ist der ausserordentlich geringe Preis, welchen er fordert, nemlich 25 Carolin oder 275 Gulden, kaum ein Viertel von dem, was eine solche Uhr in England kosten würde — wenn man nicht schon gewohnt wäre, alle Preise dort viel niedriger zu finden als auswärts. Da übrigens die dritte Uhr nicht eher nöthig sein wird, als bis in der Rotunde ein Instrument stehen wird, so trage ich unterthänigst darauf an, vorerst nur Eine Astronomische Uhr bei \textsc{Liebherr} bestellen zu dürfen. Gesetzt auch, dass dieselbe noch etwas zu wünschen übrig \HistoricalHead{311}{R}{BERICHTE UND ANTRÄGE ZUR ANSCHAFFUNG VON INSTRUMENTEN.}\SourceLeaf{316}liesse (welches zu erwarten ich übrigens gar keinen Grund habe), so würde doch nichts verloren sein; denn selbst die dritte Uhr wüsste ich anderswoher für einen eben so billigen Preis nicht zu erhalten\begingroup\GaussNewcommand{\thefootnote}{*)}\footnote{In dem zu Anfang des Jahres 1815 eingereichten P. M. über die für die neue Sternwarte nöthigen Instrumente [siehe oben S. 295] hatte ich als möglich angegeben, dass vielleicht nur Eine neue Uhr anzuschaffen wäre, wenn nämlich unter den aus Lilienthal zu erwartenden Uhren eine wäre, welche sich für den dritten Platz qualificirte. Allein ich habe seitdem erfahren, dass dies nicht der Fall ist, indem von den erst noch abzuliefernden Uhren aus Lilienthal keine mit Compensation versehen ist, mithin dieselben nur zu einem untergeordneten Gebrauch werden angewandt werden können.}\endgroup.

Fasse ich also die Resultate dieses Berichtes zusammen, so geht mein unterthänigster Antrag und Bitte dahin:\par
\hspace*{\parindent}dass ich autorisirt werden möge, sofort zu bestellen
\begin{center}\begin{tabular}{@{}rp{.85\textwidth}@{}}
I.&den Meridiankreis bei dem Salinenrath \textsc{von Reichenbach}.\\
II.&Ein sechsfüssiges Passageinstrument bei demselben.\\
IV.&Eine der beiden noch nöthigen Uhren bei \textsc{Liebherr}.
\end{tabular}\end{center}

Dass dagegen noch etwas verschoben werde die Auswahl und Bestellung von Nro. III, des Instruments für die Rotunde, so wie auch die Bestellung der zweiten noch nöthigen Uhr.

Bei bedeutenden Bestellungen von Instrumenten pflegen sonst die Künstler die Vorausbezahlung eines Theils des Preises zu verlangen. Obgleich eine solche Forderung an sich nicht unbillig ist, da wenige Künstler im Stande sind, so grosse Vorschüsse aus eignen Mitteln zu machen, so scheint doch der Salinenrath \textsc{von Reichenbach} diese Forderung nicht zu machen, sondern die Zahlung erst bei Ablieferung der Instrumente zu erwarten.
\begin{center}\rule{.18\textwidth}{.35pt}\end{center}
\noindent\hspace*{\parindent}Die Specification der unmittelbaren Reisekosten habe ich die Ehre hier beizufügen. Die Dauer der Reise hat zwar 36 Tage betragen, wovon 8 Tage auf die Hinreise nach München über Mühlhausen, Gotha, Meiningen, Würzburg, Anspach, Nördlingen und Augsburg, 12 Tage auf den Aufenthalt in München, die Reise nach Benedictbeurn, den Aufenthalt daselbst und die Rückreise nach München, und 16 Tage auf die Rückreise von München über Reichenhall, Landshut, Regensburg und Nürnberg kamen. Allein da dieser Umweg auf der Rückreise und einige Tage Aufenthalt auf der Seeberger Sternwarte zu dem unmittelbaren Zweck der Reise nicht nothwendig waren, \HistoricalHead{312}{L}{PRAKTISCHE UND SPHÄRISCHE ASTRONOMIE.}\SourceLeaf{317}so habe ich die Rückreise auf demselben Wege wie die Hinreise berechnet, wo dann die ganze Dauer nur 28 Tage betragen haben würde.
\begin{flushright}Unterthänigst\end{flushright}
Göttingen, den 5. Junius 1816.
\begin{flushright}C. F. \textsc{Gauss}.\end{flushright}
\bigskip
\par\Needspace{7\baselineskip}\begin{center}\textbf{BEMERKUNGEN.}\end{center}\nopagebreak[4]
\begingroup\small
\noindent\hspace*{\parindent}Da der Bau der neuen Göttinger Sternwarte sich infolge der politischen Verhältnisse über viele Jahre hingezogen hatte, verzögerte sich auch die Herstellung der neuen Instrumente, die dort Aufstellung finden sollten. Auch mussten die zur Anschaffung erforderlichen Mittel auf mehrere Jahre verteilt werden, so dass \textsc{Gauss} erst verhältnissmässig spät in den Besitz der Instrumente gelangte. Die Originale der hier abgedruckten Berichte befinden sich im Kuratorium der Göttinger Universität.
\nopagebreak[4]\begin{flushright}\textsc{Brendel}.\end{flushright}\par\endgroup
\nopagebreak[4]\begin{center}\rule{.24\textwidth}{.35pt}\end{center}
\par\endgroup

%% ---- begin parts/solar_diameter_318_319.tex (inlined; the line after its last line continues the line that input it)
\par\begingroup
\par\Needspace{42\baselineskip}\SourceLeaf{318}\NoSourceHead\HistoricalFoot{XI1.}{40}
\begin{center}
{\large [BESTIMMUNGEN DES SONNEN-\\DURCHMESSERS AM MITTAGSFERNROHR.]}\par\medskip
\textls[150]{BRIEFWECHSEL.}\par\medskip
\rule{.64\textwidth}{.3pt}\par
{\small [Briefwechsel zwischen \textsc{Gauss} und \textsc{Bessel}, Leipzig 1880.]}\par
\rule{.64\textwidth}{.3pt}\par\medskip
\textsc{Gauss} an \textsc{Bessel}, Göttingen, 5. März 1820.
\end{center}\nopagebreak[4]

\noindent\hspace*{\parindent}Da man an dem \textsc{Reichenbach}schen Meridiankreise, wenn man nichts übereilen will, jeden Mittag nicht gut mehr als einen Sonnenrand, d. i. den obern oder den untern beobachten kann, so war mir daran gelegen zu sehen, einen wie grossen Sonnendurchmesser ein ähnliches Fernrohr gibt, und welche Uebereinstimmung dabei stattfindet; ich habe daher neulich alle meine mit dem [\textsc{Reichenbach}schen] Mittagsfernrohr beobachteten Sonnendurchmesser genau berechnet und folgendes gefunden:
\begin{center}
\begin{tabular}{@{}rlrrcc@{}}
&&&Fäden&Durchg.-Zeit&Reducirtes Resultat\\
1819&Aug.&29.&3&\(129\overset{\mathrm{s}}{,}17\)&\(128\overset{\mathrm{s}}{,}23\)\\
&Dec.&26.&5&\(142{,}52\)&\(128{,}21\)\\
1820&Jan.&1.&2&\(142{,}30\)&\(128{,}31\)\\
&&4.&7&\(141{,}91\)&\(128{,}22\)\\
&&12.&7&\(140{,}71\)&\(128{,}13\)\\
&&13.&7&\(140{,}46\)&\(128{,}06\)\\
&&14.&7&\(140{,}60\)&\(128{,}35\)\\
&&15.&7&\(140{,}59\)&\(128{,}49\)\\
&&24.&7&\(138{,}39\)&\(128{,}15\)\\
&Febr.&1.&7&\(136{,}44\)&\(128{,}01\)\\
&&9.&7&\(134{,}60\)&\(128{,}02\)\\
&&15.&7&\(133{,}56\)&\(128{,}28\)\\
&&16.&7&\(133{,}16\)&\(128{,}09\)\\
&&20.&7&\(132{,}53\)&\(128{,}27\)\\
&&22.&7&\(131{,}86\)&\(127{,}98\)\\
&&27.&7&\(131{,}17\)&\(128{,}16\)\\
&&28.&7&\(130{,}95\)&\(128{,}11\)\\
&&29.&7&\(130{,}71\)&\(128{,}02\)\\
&März&5.&7&\(130{,}10\)&\(128{,}11\)\\\cline{2-6}
&\multicolumn{4}{l}{Mittel aus 122 Fäden}&\(128{,}160.\)
\end{tabular}
\end{center}
\par\Needspace{4\baselineskip}\SourceLeaf{319}\HistoricalHead{314}{L}{PRAKT. UND SPHÄR. ASTRONOMIE. REICHENBACHSCHES PASSAGENINSTRUMENT.}
\noindent Dies stimmt sehr nahe mit der Angabe in \textsc{Carlini}s Tafeln. Ausgeschlossen sind hiebei die Beobachtungen im Herbst, weil Anfang September das Sonnenglas einen Sprung bekommen hatte, und ich so lange, bis ich von \textsc{Reichenbach} ein neues erhielt, gezwungen war, mich eines andern zu bedienen, wodurch die Sonne roth und nicht so schön begrenzt erschien, wie durch die \textsc{Reichenbach}sch[en]. Die Beobachtungen sind aus eben diesem Grunde, weil ich ihnen weniger traute, auch nicht zahlreich,
\begin{center}21 Fäden geben im Mittel \(128\overset{\mathrm{s}}{,}213\).\end{center}
\noindent An den Tagen, wo die Differenz vom Mittel besonders gross ist, wie am 14. und 15. Januar, wallte die Sonne sehr stark.

\par\Needspace{7\baselineskip}\begin{center}\textsc{Bessel} an \textsc{Gauss}, Königsberg, 20. November 1820.\end{center}\nopagebreak[4]
\noindent\hspace*{\parindent}. . . . . . \{Den mittleren Halbmesser der Sonne geben mir die oben angeführten 65 Sonnenbeobachtungen im Sinne der AR \(=16'1\overset{\prime\prime}{,}245\) und im Sinne der Decl[ination \(=\)] \(16'1\overset{\prime\prime}{,}11\); die erste Zahl ist kaum von der verschieden, welche Sie mir einmal mittheilten.\}

\par\Needspace{7\baselineskip}\begin{center}\textsc{Gauss} an \textsc{Bessel}, Göttingen, 11. März 1821.\end{center}\nopagebreak[4]
\noindent\hspace*{\parindent}. . . . . . Von meinen eignen Beobachtungen am M[ittags-]F[ernrohr] geben 271 Appulse von Januar—Julius 1820 den mittlern Halbmesser [der Sonne] \(16'1\overset{\prime\prime}{,}01\).

\par\Needspace{7\baselineskip}\begin{center}BEMERKUNGEN.\end{center}\nopagebreak[4]
\begingroup\small
\noindent\hspace*{\parindent}Das \textsc{Reichenbach}sche Passageninstrument erhielt \textsc{Gauss} im November 1818. Die im Nachlass erhaltenen dürftigen und zum Abdruck nicht geeigneten Notizen umfassen Beobachtungen von etwa 60 Hauptsternen, deren Deklinationen \textsc{Harding} gleichzeitig am \textsc{Repsold}schen Meridiankreise bestimmte (vgl. Werke IV, S. 426). Diese Notizen weisen im wesentlichen auf eine Beobachtungsreihe vom 27. Juli bis 29. August 1819 hin, obwohl die Beobachtungen wenigstens bis zum März 1820 fortgesetzt wurden, wie aus dem vorstehenden Briefe hervorgeht. Veröffentlicht sind jedoch nur die gelegentlichen Anschlüsse von Planeten (Werke VI, S. 423—424).

Ausserdem diente das Passageninstrument in den Jahren 1819—1822 zur Beobachtung von Mondsternen, an die nach der bekannten von \textsc{Nicolai} angegebenen Methode auf \textsc{Gauss}’ Vorschlag von ihm selbst, von \textsc{Nicolai} in Mannheim, \textsc{Soldner} in Bogenhausen, \textsc{Encke} auf dem Seeberg, \textsc{Schumacher} in Altona, F. G. W. \textsc{Struve} in Dorpat und \textsc{Bessel} in Königsberg der Mond angeschlossen wurde (vgl. Werke VI, S. 441 und sonst).

Man sehe auch den Aufsatz über \textsc{Gauss}’ astronomische Arbeiten, Werke XI2.
\nopagebreak[4]\begin{flushright}\textsc{Brendel}.\end{flushright}
\nopagebreak[4]\begin{center}\rule{.24\textwidth}{.3pt}\end{center}
\par\endgroup
\par\endgroup

%% ---- begin parts/repsold_320_321.tex (inlined; the line after its last line continues the line that input it)
\par\begingroup
\par\Needspace{13\baselineskip}\SourceLeaf{320}\NoSourceHead\HistoricalFoot{}{40\textsuperscript{*}}
\begin{center}
{\large [ÜBER DEN\\REPSOLDSCHEN MERIDIANKREIS.]}\par\medskip
\textls[150]{BRIEFWECHSEL.}\par\medskip
\textsc{Gauss} an \textsc{Gerling}, Göttingen, 25. August 1818.
\end{center}\nopagebreak[4]

\noindent\hspace*{\parindent}. . . . . . Ueber den \textsc{Repsold}schen Kreis habe ich vor einigen Wochen einen kleinen Aufsatz in die hiesigen G[elehrten] A[nzeigen\begingroup\GaussNewcommand{\thefootnote}{*)}\footnotemark\GaussNewcommand{\thefootnote}{[*)}\footnotetext{1818 S. 1257, Werke VI, S. 410.]}\endgroup] gegeben, den Sie vermuthlich gelesen und daraus die Vortrefflichkeit dieses Instruments mit mehrerm ersehen haben werden. Die Mikroskope sind nicht unmittelbar an dem Stein, sondern an dem (schiebbaren Theile der) Lager befestigt, durch Arme, die sich auf zwei conischen Spitzen drehen, so dass die Mikroskope eine kleine Bewegung senkrecht auf die Fläche des Instruments haben. Dies ist deswegen nöthig, weil der Kreis keine absolut vollkommene Ebne ist, und mit Hülfe eines Röllchens an den Mikroskopen, welches auf der Kreisfläche läuft, behalten jene immer genau gleichen Abstand von dieser. Die Mikroskope werden nicht nach der Libelle eingestellt, sondern bleiben wo sie einmal sind; täglich mehreremal oder vielmehr nahe bei jeder wichtigen Beobachtung wird aber nivellirt und dabei die Mikroskope \textls[120]{abgelesen} (jedes 2mal, weil) allemal die Libelle auch umgehängt wird). Meine Erfahrung hat mich von der Nothwendigkeit dieses Verfahrens überzeugt; anfangs hatte ich seltner nivellirt und mehr auf die \textsc{Pond}sche Art observirt, indem ich die Sterne auf die nächsten Nordstern-Culminationen bezog; allein in 12 Stunden ändern sich die Mikroskope oft um 3 bis 4 Secunden und zwar immer gemeinschaftlich, welches auf ein Wanken des Steins, als Drehung um eine horizontale Axe von Ost nach West, zu deuten scheint. Ich halte es für einen Fehler des \textsc{Pond}schen Kreises, dass ihm ein solches Versicherungsmittel wie meine herrliche Libelle ist, fehlt.

Ein definitives Resultat für die Polhöhe werde ich erst nach Jahr und Tag geben können, wenn mehrere Circumpolarsterne in beiden Culminationen \HistoricalHead{316}{L}{PRAKTISCHE UND SPHÄRISCHE ASTRONOMIE. REPSOLDSCHER MERIDIANKREIS.}\SourceLeaf{321}oft genug beobachtet sind. Vermuthlich liegt sie zwischen \(51^\circ31'49''\) und \(50''\). Ich theile Ihnen einige bis jetzt reducirte Zenithdistanzen auf den Anfang von 1818 mit, denen ich \textsc{Pond}s Polardistanzen und die daraus folgende Polhöhe beisetze. Natürlich ist dies Verfahren des \textsc{Repsold}schen Kreises unwürdig, und umgekehrt, wenn erst aus C[ircum]p[olar]sternen die Polhöhe abgeleitet ist, werden daraus die Declinationen geschlossen werden müssen. Indessen lässt sich vorläufig hieraus abnehmen, dass meine Declinationen von den \textsc{Pond}schen wohl nur sehr wenig abweichen werden. Bei \(\alpha\) Librae würde die Uebereinstimmung mit den übrigen noch grösser sein, wenn ich dieselbe Refraction wie \textsc{Pond} gebraucht hätte (ich habe \textsc{Bessel}s Tafel angewandt). Die Beob[achtungen] von mehrern andern Sternen habe ich noch nicht reducirt. Die Zahl der Beob[achtungen] ist nach der Formel \(\frac{4ab}{a+b}\) berechnet, wo \(a\) die Zahl der Beob[achtungen] bedeutet, wo der Kreis im Osten war, \(b\) die wo er im Westen war (gemäss meiner Wahrscheinlichkeitstheorie).

Lauter Tag-Beobachtungen
\begin{center}\begingroup\fontsize{9.5}{12}\selectfont\setlength{\tabcolsep}{2.4pt}
\begin{tabular}{@{}l|r|rrr|rrr|rrr@{}}\hline\hline
&Beobb.&\multicolumn{3}{c|}{Z[enith-]D[istanz]}&\multicolumn{3}{c|}{\shortstack{\textsc{Pond}s Pol[ar-]\\Dist[anz]}}&\multicolumn{3}{c}{Polhöhe}\\\hline\hline
Nordstern U. C.&\(16{,}5\)&\(-40^\circ\)&\(7'\)&\(53\overset{\prime\prime}{,}60\)&\(1^\circ\)&\(39'\)&\(44\overset{\prime\prime}{,}35\)&\(51^\circ\)&\(31'\)&\(50\overset{\prime\prime}{,}75\)\\
\(\beta\) Ursae min. O. C.&\(13{,}7\)&\(-23\)&22&\(7{,}18\)&15&6&\(2{,}50\)&&&\(50{,}32\)\\
Capella O. C.&\(8{,}9\)&\(+5\)&43&\(46{,}87\)&44&11&\(57{,}65\)&&&\(49{,}22\)\\
Arcturus&\(18{,}5\)&\(+31\)&23&\(43{,}25\)&69&51&\(53{,}95\)&&&\(49{,}30\)\\
\(\beta\) Leonis&14&\(+35\)&56&\(26{,}01\)&74&24&\(37{,}50\)&&&\(48{,}51\)\\
\(\alpha\) Orionis&\(8{,}9\)&\(+44\)&9&\(57{,}13\)&82&38&\(8{,}85\)&&&\(48{,}28\)\\
\(\alpha^2\) Librae&\(13{,}7\)&\(+66\)&48&\(30{,}11\)&105&16&\(38{,}70\)&&&\(51{,}41\)
\end{tabular}\par\endgroup\end{center}
\noindent . . . . . . . . . . . .

\par\Needspace{7\baselineskip}\begin{center}BEMERKUNGEN.\end{center}\nopagebreak[4]
\begingroup\small
\noindent\hspace*{\parindent}Die im Nachlass vorhandenen Stücke über \textsc{Gauss}’ Untersuchungen am \textsc{Repsold}schen Meridiankreise sind äusserst spärlich und zum Abdruck nicht geeignet. \textsc{Gauss} erhielt den Kreis im April 1818 und führte im wesentlichen neben der sorgfältigen Untersuchung des Instruments eine längere Reihe von Deklinationsbestimmungen von Zirkumpolarsternen und einige Rektascensionsbestimmungen, im besonderen des Polarsterns, aus. Die Beobachtungen mit dem Instrumente traten jedoch bald in den Hintergrund, als \textsc{Gauss} im August 1819 in den Besitz des \textsc{Reichenbach}schen Meridiankreises gelangte, dem er nun seine Aufmerksamkeit zuwandte. Vgl. den Aufsatz über \textsc{Gauss}’ astronomische Arbeiten, Werke XI2.
\nopagebreak[4]\begin{flushright}\textsc{Brendel}.\end{flushright}
\nopagebreak[4]\begin{center}\rule{.24\textwidth}{.3pt}\end{center}
\par\endgroup
\par\endgroup

%% ---- begin parts/reichenbach_letters1_4_322_324.tex (inlined; the line after its last line continues the line that input it)
\par\begingroup
\providecommand{\ReichenbachSymbolFont}{}
\par\Needspace{13\baselineskip}\SourceLeaf{322}\NoSourceHead
\begin{center}
{\large [BEOBACHTUNGEN AM\\REICHENBACHSCHEN MERIDIANKREISE.]}\par\medskip
BRIEFWECHSEL.\par\medskip
\rule{\textwidth}{.3pt}\par
{\small [\textsc{Wilhelm Olbers}, Sein Leben und seine Werke, II1, Berlin 1900 und II2, Berlin 1909. Briefwechsel zwischen \textsc{Gauss} und \textsc{Bessel}, Leipzig 1880. Briefwechsel zwischen \textsc{Olbers} und \textsc{Bessel}, 2 Bände, Leipzig 1852.]}\par
\rule{\textwidth}{.3pt}\par\medskip
\textsc{Gauss} an \textsc{Olbers}[, Göttingen, Mai 1819].
\end{center}\nopagebreak[4]

\noindent\hspace*{\parindent}. . . . . . Ueber die Constantenfehler der Höhenmessungs-Instrumente sind noch von Niemand Untersuchungen angestellt, auch von \textsc{Bessel} nicht. Meine Meinung ist, dass jedes Instrument hiebei ein Individuum ist, und dass wir das Wahre noch gar nicht kennen. Jedes Instrument wird seinem Bau nach, sowie wegen der \textls[120]{Biegungen} der Theile Fehler der gemessenen Zenithdistanzen von der Form \(\alpha\sin z+\beta\cos z\) haben; der zweite Theil fällt weg bei Instrumenten, die umgewandt werden können, also nicht bei \textsc{Pond}s Kreise, aller Wahrscheinlichkeit nach ist er aber unmerklich. Allein der erste Theil kann meiner Meinung nach durch alles Aequilibriren nicht mit Gewissheit weggeschafft werden, und ich sehe durchaus kein Mittel, ihn zu erforschen, als durch den {\ReichenbachSymbolFont ☿}-Horizont[\begingroup\GaussNewcommand{\thefootnote}{*)}\footnotemark\GaussNewcommand{\thefootnote}{[*)}\footnotetext{{\ReichenbachSymbolFont ☿} \(=\) Quecksilber.]}\endgroup]. Leider sind diese Beobb. sehr mühsam und ich habe bisher nur erst ein Paar gemacht, die zeigen, dass \(\alpha\) bei \textsc{Repsold}s Kreise nur sehr klein sein kann. Wäre \textsc{Bessel}s [\textsc{Cary}scher] Kreis fehlerfrei, so müsste, nach den Resultaten zu schliessen, \(\alpha\) bei \textsc{Pond}s Kreise \HistoricalHead{318}{L}{PRAKTISCHE UND SPHÄRISCHE ASTRONOMIE. BRIEFWECHSEL.}\SourceLeaf{323}etwa \(=-3\overset{\prime\prime}{,}3\) u[nd] bei \textsc{Repsold}s Kreise \(=-4\overset{\prime\prime}{,}8\) sein, was anzunehmen mir schwer wird; eher möchte ich zugeben, dass \textsc{Pond}s Kreis fehlerfrei sei und \(\alpha=-1\overset{\prime\prime}{,}5\) bei mir u[nd] \(=+3\overset{\prime\prime}{,}3\) bei \textsc{Bessel}. . . . . . .

\par\Needspace{7\baselineskip}\begin{center}\textsc{Bessel} an \textsc{Gauss}, 20. März 1820.\end{center}\nopagebreak[4]
\noindent\hspace*{\parindent}\{. . . . . . Was das neue Instr[ument, den Königsberger \textsc{Reichenbach}schen Meridiankreis] anlangt, so wird seine Güte hauptsächlich von der Unveränderlichkeit seiner Collimationslinie abhängen, worüber mir, des Wetters und einiger Veränderungen des Fadennetzes wegen, bis jetzt die Erfahrungen fehlen. Zu Anfang werde ich, um über diesen Punkt aufs Reine zu kommen, das Instr[ument] sehr häufig umlegen; später und wenn erst die Biegung des Fernrohrs untersucht sein wird, wird es zweckmässiger sein, die Kreise lange unberührt zu lassen. — Inzwischen zweifle ich nicht daran, dass fortgesetzte Beob[achtungen] manche Winke an die Hand geben werden, wie das Instrument recht zweckmässig angewandt werden kann. — Sie haben gewiss Recht, wenn Sie den Gebrauch der starken Vergrösserungen anrathen; allein die Uebung und Gewohnheit macht auch hier sehr viel, und wenn es sich zeigen sollte, dass mit dem zweiten Oculare (dem nächst schwächsten) die Beob[achtung] eben so genau gemacht werden kann, so würde dieses den Vorzug haben, dass man dann das Fernrohr gar nicht berühren dürfte, indem dieses Ocular alle Fäden hinlänglich übersehen lässt. — Wenn ich früher mit 44m[aliger] Vergr[össerung] und 3 starken Metallfäden einen ziemlich kleinen Beobachtungsfehler erhielt (\(0\overset{\prime\prime}{,}1022\)), so ist zu erwarten, dass die Vergrösserung, wovon ich rede, 5 feine Fäden und ein lichtstärkeres Fernrohr ihn auf die Hälfte reduciren werden, in welchem Falle ich die Annehmlichkeit, die das erwähnte Ocular darbietet, doch dem von der stärkeren Vergr[össerung] vielleicht zu erwartenden Vortheile \textls[120]{gleich} achten würde. Sobald anhaltend heiteres Wetter einfällt, will ich mit den verschiedenen Ocularen Versuche machen. . . . . . .

. . . . . . Vier Beob[achtungen] des Polarsterns, wovon die 2 ersten und die 2 letzten in entgegengesetzter Lage gemacht sind, geben mir die Polhöhe \(54^\circ42'50''\,79\). Später habe ich einen fehlgeschlagenen Versuch gemacht, dieses Sterns Z[enith]d[istanz] aus \textls[120]{Oel} zu nehmen; das Gefäss war etwa 8 Zoll breit und 16 Zoll lang, allein doch war die Oberfl[äche] nicht eben, \HistoricalHead{319}{R}{BEOBACHTUNGEN AM REICHENBACHSCHEN MERIDIANKREISE.}\SourceLeaf{324}wie das undeutliche Bild des Sterns zeigte. Ich werde nun Wasser versuchen, was wohl besser gelingen wird. . . . . . .\} [\begingroup\GaussNewcommand{\thefootnote}{*)}\footnotemark\GaussNewcommand{\thefootnote}{[*)}\footnotetext{Vermutlich war die Krümmung des Quecksilberhorizonts infolge der Kapillarität der Grund, warum weder \textsc{Gauss} noch \textsc{Bessel} diesen sogleich regelmässig benutzten. Vgl. die auf Seite 342 abgedruckte Briefstelle.]}\endgroup]

\par\Needspace{7\baselineskip}\begin{center}\textsc{Olbers} an \textsc{Bessel}, 20. April 1820.\end{center}\nopagebreak[4]
\noindent\hspace*{\parindent}\{. . . . . . Weder von \textsc{Pond}s noch von \textsc{Gauss}’ Erfolge der Versuche, auf einem Quecksilberhorizont zu beobachten, ist mir bisher etwas Näheres bekannt geworden. . . . . . .\}

\par\Needspace{7\baselineskip}\begin{center}\textsc{Bessel} an \textsc{Gauss}, 30. April 1820.\end{center}\nopagebreak[4]
\noindent\hspace*{\parindent}\{. . . . . . Ueber die Polhöhe habe ich [mit dem neuen \textsc{Reichenbach}schen Meridiankreise] nur wenige Resultate, weil das Wetter nur selten ruhig genug ist; diese wenigen stimmen aber gut überein und ich theile sie Ihnen mit, da Sie selbst am besten wissen, welcher Werth solchen einseitigen Bestimmungen gebührt. Es sind Beobachtungen der doppelten Höhe des Polarsterns von einem \textls[120]{Wasser}horizonte, die mit der Declination aus meinen Tafeln berechnet wurden. . . . . . .

. . . . . . Hiernach wird die Polhöhe nahe an \([54^\circ42']50''\) kommen, wenngleich noch viel fehlt, ehe man dieses bis auf \(0\overset{\prime\prime}{,}1\) oder \(0\overset{\prime\prime}{,}2\) behaupten kann. Directe Beobachtungen würden etwa \(51\overset{\prime\prime}{,}6\) geben oder die Biegung im Horizonte etwa \(=3''\). — Hätte man die strenge Prüfung durch Beob[achtungen] von einem Horizonte nach meinem früheren Vorschlage bei den Wiederholungskreisen angewandt, so würde man vielleicht auch hier stets dieselben absoluten Höhen gefunden haben; denn diese Instrumente scheinen mir noch \textls[120]{weit} gefährlicher zu sein als unsere einfacheren Meridiankreise, zumal da Flexion der Kreise und der von \textsc{Bohnenberger} aufgefundene Fehler[\begingroup\GaussNewcommand{\thefootnote}{**)}\footnotemark\GaussNewcommand{\thefootnote}{[**)}\footnotetext{Wirkung der Schwere auf die Achse: \textsc{Bohnenberger}, \textit{Zusatz zu dem} — (Werke VI, S. 393 abgedruckten) — \textit{Schreiben des Herrn Hofrath Gauss}, Zeitschrift für Astronomie, Bd. 4, S. 141, Juli-August 1817.]}\endgroup] hinzukommen. Mein \textsc{Cary}scher Kreis ist aber so gebauet, dass an eine Flexion gar nicht zu denken ist; — wenn der neue [\textsc{Reichenbach}sche] Kr[eis] dieselbe Polhöhe gibt und sonach der Grund der Zweifel entweder geschwächt wird oder gar verschwindet, so wird es unnöthig sein, die lange projectirte Beobachtungsreihe über den Polarstern aus einem Horizonte wirklich zu machen. . . . . . . .\}
\par\endgroup

%% ---- begin parts/reichenbach_letters5_8_325_328a.tex (inlined; the line after its last line continues the line that input it)
\par\begingroup
\par\Needspace{10\baselineskip}\SourceLeaf{325}\HistoricalHead{320}{L}{PRAKTISCHE UND SPHÄRISCHE ASTRONOMIE. BRIEFWECHSEL.}
\begin{center}\textsc{Bessel} an \textsc{Olbers}, 11. Mai 1820\begingroup\GaussNewcommand{\thefootnote}{*)}\footnotemark\GaussNewcommand{\thefootnote}{[*)}\footnotetext{Die Briefe von \textsc{Bessel} an \textsc{Olbers} konnten beim Abdruck nicht mit den Originalen verglichen werden, weil ihr Verbleib, sowie der des ganzen \textsc{Olbers}schen Nachlasses nicht zu ermitteln war.]}\endgroup.\end{center}\nopagebreak[4]
\noindent\hspace*{\parindent}\{. . . . . . Ich habe mehrere Prüfungen [mit dem \textsc{Reichenbach}schen Meridiankreise] unter den Händen, unter denen die mit dem Wasserhorizonte die langwierigste werden wird, indem sehr windstilles Wetter dazu erfordert wird, und Sterne, die in dazu schicklichen Höhen culminiren, nicht sehr häufig sind. Inzwischen habe ich etwa 20 Culminationen beobachtet, theils gegen Süden theils gegen Norden, wodurch ich den Einfluss der Biegung vergrössere, indem ich eine Entfernung auf verschiedenen Seiten des Zeniths sowohl direkt als vom Wasserhorizonte beobachte. Sobald die Anzahl der Beobachtungen hinreichend ist, werde ich die Biegung herauszubringen suchen und sie dann mit der auf eine andere Weise gefundenen vergleichen. Ich habe nämlich eine Beobachtungsreihe über den Polarstern angefangen, welche mir die Höhen desselben ganz unabhängig, nicht nur von der Biegung, sondern auch von mehreren anderen, wenigstens möglichen, Fehlern, worüber ich Ihnen ein andermal schreiben werde, gibt: nämlich die Messung seiner doppelten Höhe oder die Entfernung des reflectirten Bildes vom Sterne selbst: dadurch erhalte ich die Polhöhe und diese verglichen mit der durch Umlegung des Instrumentes erhaltenen, gibt die Biegung. . . . . . .\}

\par\Needspace{7\baselineskip}\begin{center}\textsc{Gauss} an \textsc{Bessel}, 12. Mai 1820.\end{center}\nopagebreak[4]
\noindent\hspace*{\parindent}. . . . . . Ganz unveränderlich scheint der Collimationsfehler[\begingroup\GaussNewcommand{\thefootnote}{**)}\footnotemark\GaussNewcommand{\thefootnote}{[**)}\footnotetext{Indexfehler des Kreises.]}\endgroup\ am \textsc{Reichenbach}schen Meridiankreise] doch nicht zu sein. Ich habe seit dem 21. Febr[uar] bis jetzt erst zweimal umgelegt, in der ersten Periode war der Ort des Pols so gut wie ganz constant, in der dritten aber anfangs merklich kleiner, und jetzt scheint er eher grösser zu sein (in der ersten Periode im Mittel \(321^\circ29'31''\,87\)), wie folgendes Tableau zeigt, wo alle 12 Stunden von einander entfernten Beob[achtungen] eines und desselben Sterns (und zwar, bis auf genauere Reduction, ohne Rücksicht auf die 6 stündige Declinationsänderung) aufgenommen sind. (Sie sehen zugleich daraus, dass ich zuweilen Sterne von der \(5^{\mathrm{ten}}\) Grösse im Mittag beobachte.)
\par\Needspace{12\baselineskip}\SourceLeaf{326}\HistoricalHead{321}{R}{BEOBACHTUNGEN AM REICHENBACHSCHEN MERIDIANKREISE.}\HistoricalFoot{XI1.}{41}
\begin{center}\begingroup\fontsize{9}{11}\selectfont\setlength{\tabcolsep}{2.3pt}
\begin{tabular}{@{}rlr|rlr@{}}
April 13.&\(\zeta\) Cephei&\(321^\circ29'29\overset{\prime\prime}{,}36\)&April 18.&\(\delta\) Cephei&\(321^\circ29'30\overset{\prime\prime}{,}23\)\\
&\(\gamma\) Cassiopeiae&\(30{,}42\)&&\(\iota\) Cephei&\(29{,}99\)\\
&Nordst[ern]&\(30{,}40\)&&\(\kappa\) Cassiopeiae&\(29{,}83\)\\
&\(\delta\) Cassiop[eiae]&\(29{,}53\)&&Nordstern&\(29{,}49\)\\
&\(\varepsilon\) Cassiop[eiae]&\(29{,}43\)&» 19.&\(\beta\) Cassiop[eiae]&\(31{,}25\)\\
&\(\beta\) Ursae min.&\(30{,}42\)&» 21.&Nordstern&\(30{,}21\)\\
&\(\zeta\) Cephei&\(28{,}74\)&» 22.&\(\gamma\) Cephei&\(30{,}40\)\\
&\(\iota\) Cephei&\(30{,}46\)&» 24.&\(\varepsilon\) Cephei&\(31{,}57\)\\
&\(\alpha\) Ursae mai.&\(29{,}67\)&» 25.&\(\alpha\) Ursae&\(31{,}23\)\\
» 15.&\(\kappa\) Draconis&\(30{,}27\)&» 26.&\(\iota\) Cephei&\(31{,}81\)\\
&\(\omega\) Cephei (5 Gr.)&\(29{,}53\)&&\(\lambda\) Draconis&\(30{,}54\)\\
&Nordstern&\(31{,}17\)::&Mai 10.&\(\lambda\) Draconis\begingroup\GaussNewcommand{\thefootnote}{*)}\raisebox{.65ex}{\footnotemark}\endgroup&\(31{,}70\)\\
» 17.&\(\alpha\) Ursae mai.&\(30{,}53\)&&\(\gamma\) Cephei&\(31{,}79\)\\
&Nordstern&\(29{,}58\)&» 11.&\(\gamma^2\) Ursae min.&\(32{,}54\)\\
» 18.&Nordstern&\(30{,}82\)&&\(\beta\) Ursae min.&\(32{,}84\)
\end{tabular}\par\endgroup\end{center}
\begingroup\GaussNewcommand{\thefootnote}{*)}\footnotetext{Dazwischen in den Vorm[ittags]st[unden] fast immer ungünstig; auch Abhaltung durch meine leidigen Vorlesungen.}\endgroup

\noindent\hspace*{\parindent}Ich möchte wohl wissen, wie Sie, wenn Sie eine ähnliche Erfahrung machen, es mit der Definitiv-Reduction der Beobachtungen halten wollen. Wenn man recht oft umlegt, also sehr kurze Perioden macht, so möchte es am zweckmässigsten sein, für den Ort des Pols das (gehörige) Mittel aus allen Bestimmungen in jeder Periode zum Grunde zu legen; aber das lässt sich nicht immer thun. Wenn in einer längern Periode der Ort des Pols etwas veränderlich erscheint, ohne dass man doch nachweisen kann, \textls[120]{wann} eine Veränderung eingetreten oder inwiefern sie allmählich erzeugt ist, so scheint \textls[120]{einige Willkürlichkeit} bei der Reduction nicht wohl zu vermeiden zu sein. . . . . . .

Um die Resultate unsrer Kreise zu vergleichen, wünschte ich, dass Sie mir einige Beob[achtungen] \textsc{Maskelyne}scher Sterne[\begingroup\GaussNewcommand{\thefootnote}{**)}\footnotemark\GaussNewcommand{\thefootnote}{[**)}\footnotetext{\textsc{Maskelyne} hatte 1805 seinen Katalog von 36 Fundamentalsternen herausgegeben. Die Felder in der folgenden Tabelle enthalten die Anzahl der Beobb. dieser 36 Sterne.]}\endgroup] mittheilten. Ich würde gleich Ihnen mehrere schicken, wenn ich wüsste, welche Sie vorzüglich beobachtet haben. Damit Sie Ihrerseits nicht in demselben Fall sind, schreibe ich den Poll[\begingroup\GaussNewcommand{\thefootnote}{***)}\footnotemark\GaussNewcommand{\thefootnote}{[***)}\footnotetext{Englische Bezeichnung für »Register«.]}\endgroup] hier her, wie er heute steht
\par\Needspace{14\baselineskip}\SourceLeaf{327}\HistoricalHead{322}{L}{PRAKTISCHE UND SPHÄRISCHE ASTRONOMIE. BRIEFWECHSEL.}
\begin{center}\begingroup\setlength{\tabcolsep}{5pt}
\begin{tabular}{r|r|r|r|r|r|r|r|r@{\qquad}lr}
4&12&18&6&4&—&—&—&5&d. i. \(\gamma\) Pegasi&4 mal\\
3&4&11&6&2&1&—&—&—&\(\alpha\) Arietis&3 »\\
4&11&12&4&2&—&—&—&3&\(\alpha\) Ceti&4 »\\
10&9&11&2&1&—&2&2&4&\(\alpha\) Tauri&10 » etc.\\\cline{1-9}
\multicolumn{9}{l}{Summa 153 Beob[achtungen].}&&
\end{tabular}\par\endgroup\end{center}

\noindent\hspace*{\parindent}Auf gut Glück wähle ich den Procyon aus; scheinbare Z[enith]d[istanz] bloss von Refraction nach Ihren Tafeln befreit
\begin{center}\begingroup\setlength{\tabcolsep}{4pt}
\begin{tabular}{rlr}
\multicolumn{3}{c}{Erste Periode, Ort des Pols \(321^\circ29'31\overset{\prime\prime}{,}87\)}\\
52&d. i. Februar 22.&\(45^\circ48'49\overset{\prime\prime}{,}68\)\\
58&&\(\phantom{45^\circ48'}49{,}23\)\\[.7ex]
\multicolumn{3}{c}{Zweite Periode, Ort des Pols \(38^\circ25'53\overset{\prime\prime}{,}54\)}\\
85&&\(314^\circ\ 6'37\overset{\prime\prime}{,}10\)\\
88&&\(\phantom{314^\circ\ 6'}36{,}06\)\\
89&&\(\phantom{314^\circ\ 6'}37{,}29\)\\
90&&\(\phantom{314^\circ\ 6'}36{,}42\)\\[.7ex]
\multicolumn{3}{c}{Dritte Periode, (Data zur Best[immung] des Pols: oben)}\\
106&&\(45^\circ48'46\overset{\prime\prime}{,}61\)\\
107&&\(\phantom{45^\circ48'}46{,}32\)\\
108&&\(\phantom{45^\circ48'}47{,}42\)\\
109&&\(\phantom{45^\circ48'}47{,}93\)\\
117&&\(\phantom{45^\circ48'}47{,}19\)\\
130&&\(\phantom{45^\circ48'}46{,}59.\)
\end{tabular}\par\endgroup\end{center}

\noindent\hspace*{\parindent}Ueber meine Polhöhe wage ich noch nichts zu bestimmen; dürfte man den Ort des Pols der 1. und 2. Periode verbinden, so wäre sie \(51^\circ31'49\overset{\prime\prime}{,}16\); allein ich habe Ursache zu glauben, dass der Collimationsfehler in den ersten Tagen nach der ersten Umlegung sich etwas geändert hat, das Wetter erlaubte damals nicht gleich, Circumpolarsterne zu beobachten. Beim zweiten Umlegen war es günstiger und ich erhielt von 13 Sternen, die ich vorher beobachtet hatte, die unmittelbar folgende entgegengesetzte Culmination (dies scheint mir im allgemeinen die sicherste Art zu sein) allein leider war damals dazwischen ein kleines Derangement des Netzes (vielleicht durch ein Insect oder sonst etwas darauf gefallenes) gewesen; übrigens gaben diese 13 Sterne \HistoricalHead{323}{R}{BEOBACHTUNGEN AM REICHENBACHSCHEN MERIDIANKREISE.}\SourceLeaf{328}im Mittel fast genau \(51^\circ31'48\overset{\prime\prime}{,}00\). Versteht sich, dass dies noch etwanige Flexion \textls[120]{oder alle sonstige} Einwirkung der Schwere involvirt, in Beziehung auf welche \textls[120]{jedes} Instrument als Individuum betrachtet und unerlässlich durch directe Beobachtung der Einfluss bestimmt werden muss (welches übrigens keine Eile hat). Ich habe erst neulich und zwar gerade den Abend vor Empfang Ihres Briefs die erste Beobachtung des Nordsterns auf einem Wasserhorizont gemacht, welche in Zukunft öfters wiederholt werden soll. Jene gab
\begin{center}\begingroup\fontsize{8.5}{11}\selectfont\setlength{\tabcolsep}{2pt}
\begin{tabular}{@{}l@{\quad}l@{}}
Mai 10. oder \(130^{\mathrm{d}}12^{\mathrm{h}}56^{\mathrm{m}}\)&\\
\raisebox{.5\normalbaselineskip}{\(\left.\begin{array}{@{}rrrr@{}}\text{direct}&319^\circ&50'&20\overset{\prime\prime}{,}51\\\text{reflect[irt]}&220&5&3{,}99\end{array}\right\}\)}&\begin{tabular}{@{}rrrrl@{}}W[ahre] Z[enith]—D[istanz]&\(40^\circ\)&\(7'\)&\(21\overset{\prime\prime}{,}74\)&(flüchtig\\Decl[ination]&88&20&\(51{,}05\)&berechnet)\\\cline{1-4}Polhöhe&51&31&\(47{,}21\)&\(-d\delta.\)\end{tabular}
\end{tabular}\par\endgroup\end{center}

\par\Needspace{7\baselineskip}\begin{center}\textsc{Bessel} an \textsc{Olbers}, 5. Juni 1820.\end{center}\nopagebreak[4]
\noindent\hspace*{\parindent}\{. . . . . . Meine Untersuchungen über die Polhöhe geben jetzt im Mittel unter Voraussetzung der Declination des Polarsterns \(50\overset{\prime\prime}{,}18\); ohne Wasserhorizont \(51\overset{\prime\prime}{,}9\) Polhöhe. . . . . . .\}

\par\Needspace{7\baselineskip}\begin{center}\textsc{Bessel} an \textsc{Gauss}, 1. Juni 1820.\end{center}\nopagebreak[4]
\noindent\hspace*{\parindent}\{Unter dem herzlichsten Danke für die vielen lehrreichen Mittheilungen Ihres Briefes vom 12. Mai überschicke ich Ihnen hier einige Beobachtungsreihen von \textsc{Maskelyne}schen Sternen, die nun zeigen werden, wie unsere Kreise sich gegen einander verhalten: . . . . . .\}

[folgen Beobachtungen von \(\alpha\) Aurigae, \(\beta\) Tauri, \(\alpha\) Canis mai., \(\alpha\) Geminorum, \(\alpha\) Canis min., \(\beta\) Geminorum, von März 6. bis Mai 25.]\par\bigskip\par\endgroup

%% ---- begin parts/reichenbach_letter9_328b_331a.tex (inlined; the line after its last line continues the line that input it)
\begingroup
\par\Needspace{11\baselineskip}\hypertarget{orig-native-328b}{}\HistoricalHead{323}{R}{BEOBACHTUNGEN AM REICHENBACHSCHEN MERIDIANKREISE.}\HistoricalFoot{}{41\textsuperscript{*}}
\begin{center}\textsc{Gauss} an \textsc{Bessel}, 28. Juni 1820.\end{center}\nopagebreak[4]
\noindent\hspace*{\parindent}. . . . . . Sehr interessant waren mir Ihre Beobachtungen von 6 Sternen. Ich schicke Ihnen hier meine Beobachtungen derselben Sterne. Es scheint, dass die meisten nahe mit den Ihrigen harmoniren und dass meine Beob[achtungen] die Polardistanzen nur etwa \(1''\) grösser geben mit Ausnahme des Sirius, wo meine Beob[achtungen] die Polardistanz wohl \(7''\) grösser geben. \HistoricalHead{324}{L}{PRAKTISCHE UND SPHÄRISCHE ASTRONOMIE. BRIEFWECHSEL.}\SourceLeaf{329}Hier meine Beobachtungen[\begingroup\GaussNewcommand{\thefootnote}{*)}\footnotemark\GaussNewcommand{\thefootnote}{[*)}\footnotetext{Scheinbare Örter.]}\endgroup]. Das Datum ist durch die gezählten Sterntage designirt, so dass z. B. 53 die Culmination am 23. Februar bedeutet.
\begin{center}\begingroup\fontsize{9}{11}\selectfont\setlength{\tabcolsep}{1.35pt}
\adjustbox{max width=\linewidth}{%

\end{tabular}}\par\endgroup\end{center}

\noindent\hspace*{\parindent}Ich habe auch die bisherigen Beob[achtungen] von \(\alpha\) Virginis beigefügt in der Hoffnung, dass dieses zur Aufklärung des grossen Unterschiedes beim Sirius etwas beitragen wird. Die Refractionen sind alle nach Ihrer Tafel (die ich mir in eine etwas andere Form gebracht habe) berechnet.

In den geraden Perioden habe ich gleich die Complemente zu \(360^\circ\) von dem, was das Instrument gab, angesetzt. Die scheinb[are] Zenithdistanz des Pols ist
\begin{center}\begingroup\setlength{\tabcolsep}{3pt}
\begin{tabular}{@{}l@{\quad}p{.57\textwidth}@{}}
\(\begin{array}{rrrr}\mathrm{I}&51^\circ&29'&31\overset{\prime\prime}{,}92\end{array}\)&\\
\(\left.\begin{array}{rrrr}\mathrm{II}&&34&6{,}46\\\mathrm{III}&&29&30{,}78\\\mathrm{IV}&&34&6{,}65\end{array}\right\}\)&sind noch keine Definitivresultate, werden aber schwerlich mehr als ein Paar Zehntel anders ausfallen\begingroup\GaussNewcommand{\thefootnote}{**)}\footnotemark\endgroup.
\end{tabular}\par\endgroup\end{center}
\begingroup\GaussNewcommand{\thefootnote}{**)}\footnotetext{Ausser der letzten (IV), die sich nur auf sehr wenige Circumpol[ar]sternbeob[achtungen] gründet und vielleicht etwa \(1''\) zu klein ist.}\endgroup
\par\Needspace{4\baselineskip}\SourceLeaf{330}\HistoricalHead{325}{R}{BEOBACHTUNGEN AM REICHENBACHSCHEN MERIDIANKREISE.}
\noindent\hspace*{\parindent}Alle obigen Beob[achtungen], die der Capella ausgenommen, sind nach \textsc{Harding}s Hilfstafel berechnet. Ich setze bloss die Mittel her\begingroup\GaussNewcommand{\thefootnote}{*)}\footnotemark\footnotetext{\textls[120]{Ohne eigene Bewegung} auf den Anf[ang] v[on] 1820 reducirt.}\endgroup:
\begin{center}\begingroup\fontsize{9}{11}\selectfont\setlength{\tabcolsep}{2pt}
\begin{tabular}{@{}c|c|c|}\hline\hline
\(\beta\) Tauri&Sirius\begingroup\GaussNewcommand{\thefootnote}{**)}\raisebox{-1.8pt}{\footnotemark}\endgroup&Castoris praec.\\\hline\hline
\begin{tabular}[t]{@{}lrr@{}}
I.&3&\(28^\circ26'41\overset{\prime\prime}{,}24\)\\
II.&4&\(41{,}75\)\\
III.&4&\(40{,}97\)\\[.8ex]
G[\textsc{auss}]&11&\(28^\circ26'41\overset{\prime\prime}{,}33\)\\
B[\textsc{essel}]&&\(42{,}55\)\\
Diff[erenz]&&\(+1{,}22\)
\end{tabular}&
\begin{tabular}[t]{@{}lrr@{}}
I.&5&\(-16^\circ28'35\overset{\prime\prime}{,}91\)\\
II.&10&\(36{,}01\)\\
III.&4&\(35{,}93\)\\
IV.&1&\(34{,}71\)\\[.8ex]
G.&20&\(-16^\circ28'35\overset{\prime\prime}{,}90\)\\
B.&&\(28{,}90\)\\
Diff.&&\(+7{,}00\)
\end{tabular}&
\begin{tabular}[t]{@{}lrr@{}}
I.&1&\(32^\circ16'20\overset{\prime\prime}{,}50\)\\
II.&5&\(21{,}67\)\\
III.&6&\(22{,}28\)\\[.8ex]
G.&12&\(32^\circ16'21\overset{\prime\prime}{,}88\)\\
B.&&\(23{,}20\)\\
Diff.&&\(+1{,}32\)
\end{tabular}
\end{tabular}\par\endgroup\end{center}
\begingroup\GaussNewcommand{\thefootnote}{**)}\footnotetext{Aus meinen Beob[achtungen] des Sirius habe ich den wahrscheinl[ichen] Fehler Einer Beob[achtung] \(=0\overset{\prime\prime}{,}61\) gefunden.}\endgroup
\begin{center}\begingroup\fontsize{9}{11}\selectfont\setlength{\tabcolsep}{2pt}
\begin{tabular}{@{}c|c|c@{}}\hline\hline
Procyon&Pollux&Spica\\\hline\hline
\begin{tabular}[t]{@{}lrr@{}}
I.&2&\(5^\circ40'41\overset{\prime\prime}{,}07\)\\
II.&4&\(42{,}45\)\\
III.&8&\(42{,}39\)\\
IV.&2&\(43{,}39\)\\[.8ex]
G.&16&\(5^\circ40'42\overset{\prime\prime}{,}36\)\\
B.&&\(43{,}00\)\\
Diff.&&\(+0{,}64\)
\end{tabular}&
\begin{tabular}[t]{@{}lrr@{}}
II.&4&\(28^\circ27'5\overset{\prime\prime}{,}80\)\\
III.&10&\(6{,}41\)\\[.8ex]
G.&14&\(28^\circ27'6\overset{\prime\prime}{,}24\)\\
B.&&\(7{,}10\)\\
Diff.&&\(+0{,}86\)
\end{tabular}&
\begin{tabular}[t]{@{}lrr@{}}
III.&6&\(-10^\circ13'6\overset{\prime\prime}{,}67\)\\
IV.&4&\(4{,}22\)\\[.8ex]
G.&10&\(-10^\circ13'5\overset{\prime\prime}{,}69\)
\end{tabular}
\end{tabular}\par\endgroup\end{center}

\noindent\hspace*{\parindent}Im ganzen Junius ist das Wetter äusserst schlecht gewesen; nur ein Paar Circumpolarsternbeobachtungen habe ich erhalten. Ueberhaupt muss Ihr Klima \textls[120]{viel} besser sein, als das hiesige. Wenn ich den Ort des Pols bloss auf den Nordstern gründen wollte, so würde ich in Monatsfrist auch nicht eine einzige Bestimmung gehabt haben (kaum einmal eine \textls[120]{einseitige}). Für mich ist eine Anzahl von Normalsternen ein wahres Bedürfniss. Bei günstigem Wetter habe ich es übrigens recht gut thunlich gefunden, den Nordstern auch bei Tage aus einem Wasserspiegel zu beobachten; eine vollständige Beob[achtung] der Art, die ich am 13. Mai gemacht habe, werden Sie in den hiesigen G[elehrten] A[nzeigen, Werke VI, S. 429] gefunden haben. — Sonnenbeobachtungen am Kreise habe ich seit Eröffnung des Tagebuchs erst 29 erhalten. Die gleichzeitigen Beob[achtungen] am M[ittags]f[ernrohr] sind grösstentheils noch nicht reducirt (weil so häufig bei der Sonne oder den verglichenen Sternen ein oder der andere Faden ausfällt, so habe ich die Reduction aufgeschoben, bis ich die Fadenintervalle des neuen Netzes aus 25 vollständigen Nordstern-[beobachtungen] haben würde, welche Anzahl ich erst gestern voll erhalten habe; eben deswegen sind auch die meisten Rectascensionen am Kreise noch nicht reducirt). Verglichen mit den Mayländer Ephemeriden geben meine Beobachtungen mit wenigen Ausnahmen bis zum Solstitium den Sonnenort etwas nördlicher; drei Beobachtungen in der Nähe des Solstitiums hingegen geben:\SourceLeaf{331}\HistoricalHead{326}{L}{PRAKTISCHE UND SPHÄRISCHE ASTRONOMIE. BRIEFWECHSEL UND NACHLASS.}
\[
\left.\begin{array}{rr}\text{Juni }20&-1\overset{\prime\prime}{,}54\\25&+0{,}64\\27&+0{,}23\end{array}\right\}\quad\text{Mittel }-0\overset{\prime\prime}{,}22.
\]

\noindent\hspace*{\parindent}Hienach scheinen also die Sonnentafeln einer Vergrösserung der Epoche jetzt zu bedürfen; über das Quantum aber kann ich noch nicht urtheilen, bis die Beob[achtungen] erst lange genug nach dem Solstitium fortgesetzt und schärfer discutirt sind. Doch vermuthe ich, dass sie wenigstens so gross, wo nicht grösser, ausfällt als Ihre Rectascensionvermehrung der Fundamentalsterne mit sich bringt. . . . . . .\par\bigskip\par\endgroup

%% ---- begin parts/reichenbach_letters10_12_331b_333a.tex (inlined; the line after its last line continues the line that input it)
\begingroup
\par\Needspace{11\baselineskip}\hypertarget{orig-native-331b}{}\HistoricalHead{326}{L}{PRAKTISCHE UND SPHÄRISCHE ASTRONOMIE. BRIEFWECHSEL UND NACHLASS.}
\begin{center}\textsc{Bessel} an \textsc{Gauss}, 10. Juli 1820.\end{center}\nopagebreak[4]
\noindent\hspace*{\parindent}\{Ihr lieber Brief vom 28. Juni hat mich auf einen Fehler beim Sirius aufmerksam gemacht. . . . . . . Wenn man diesen Fehler abändert, so geben 23 Beob[achtungen], genau reducirt, \(106^\circ28'33\overset{\prime\prime}{,}57\), und wenn man zwei davon ausschliesst, welche am 7. und 11. März, als ich das Instrument noch zu wenig in Ordnung hatte, gemacht wurden, \(33\overset{\prime\prime}{,}15\). Für \(\alpha\) Virginis finde ich aus 16 Beob[achtungen] \(100^\circ13'5\overset{\prime\prime}{,}50\); für \(\alpha\) Leonis aus 13 B[eobachtungen] \(77^\circ9'24\overset{\prime\prime}{,}01\); für \(\beta\) Leonis aus 14 B[eobachtungen] \(74^\circ25'18\overset{\prime\prime}{,}21\). — Ich bin eben beschäftigt, mehrere Sterne zu reduciren, so dass Sie also noch mehrere Vergleichungspunkte erhalten können und werden.

Inzwischen geht aus Allem hervor, dass Ihre Polardistanzen etwas grösser ausfallen werden, als die meinigen. Es wird sich wohl zeigen, was der Grund davon ist; allein ich bemerke, dass ausser der Biegung noch eine kleine Ursache zur Verschiedenheit vorhanden sein kann, die es vielleicht der Mühe werth wäre ganz zu entfernen, damit wir früher als beim letzten Endresultate \textls[120]{vollkommen} zusammenstimmen. Es ist wohl nicht ganz einerlei, wo man das äussere Thermometer hinhängt. . . . . . .

Ich habe das ununterbrochen trübe Wetter benutzt, einige Beobachtungen zu reduciren, und namentlich habe ich gesucht, die Biegung herauszubringen. Zwei Reihen von Beob[achtungen] geben aber keine gute Uebereinstimmung, indem ich aus der einen diese Biegung im Horizonte \(=2''\) und aus der andern \(=1''\) finde; ich kann noch nicht genau angeben, wie weit dieses ausserhalb der Wahrscheinlichkeit liegt, allein ich setze diese Untersuchung fort und \HistoricalHead{327}{R}{BEOBACHTUNGEN AM REICHENBACHSCHEN MERIDIANKREISE.}\SourceLeaf{332}hoffe, wenn nur endlich das Wetter sich ändert, bald der Wahrheit ziemlich nahe zu kommen, wozu die Möglichkeit der Tagbeobachtungen von Wasser förderlich ist. Seit dem 23. Juni habe ich den Polarstern nicht auf diese Art beobachten können, indem nur 3 Culminationen bei heiterem aber unruhigem Wetter vorgefallen sind. Uebrigens glaube ich meine Polhöhe bis auf \(50\overset{\prime\prime}{,}7\) vergrössern und die Declination meiner Tafeln um \(0\overset{\prime\prime}{,}30\) verkleinern zu müssen. Ob diese letzte Aenderung richtig ist, kann ich noch nicht behaupten, da einige Reihen eben so bestimmt eine grössere Verminderung angeben als andere die Richtigkeit der Tafeln, oder gar eine geringe Vermehrung; wobei es mir fast scheint, als ob beide durch den Umstand von einander geschieden werden, dass die Nacht-Culmination in eine Tag-Culmination überging. Es wird überhaupt sehr misslich sein, vor einem Jahre definitive Resultate zu ziehen. . . .
Nach meinen bisherigen Untersuchungen müssen Sie, wenn nicht die Strahlenbrechung einen kleinen Unterschied hervorbringt, bei Ihrem Instrumente die Biegung sehr nahe \(=0\) finden. Ich bin sehr begierig zu hören, was Ihre Untersuchungen wirklich geben werden; doch vielleicht finde ich schon ein vorläufiges Resultat in dem Aufsatze in den G[elehrten] Anz[eigen\begingroup\GaussNewcommand{\thefootnote}{*)}\footnotemark\GaussNewcommand{\thefootnote}{[*)}\footnotetext{Göttingische Gelehrte Anzeigen, Stück 91, 1820 Juni 5; Werke VI, S. 429.]}\endgroup], dessen Sie erwähnen, der aber noch nicht hier ist. . . . . . .\}

\par\Needspace{7\baselineskip}\begin{center}\textsc{Bessel} an \textsc{Olbers}, 3. August 1820.\end{center}\nopagebreak[4]
\noindent\hspace*{\parindent}\{. . . . . . Sobald ich die Biegung meines Instruments vorläufig \(=1\overset{\prime\prime}{,}5\) bestimmt hatte und die dadurch verbesserten Polardistanzen mit den mir von Göttingen mitgetheilten verglich, erkannte ich, dass das Göttinger Instrument eine weit geringere Biegung haben muss; dass sie aber ganz unmerklich sein sollte, glaube ich kaum. . . . . . .\}

\par\Needspace{7\baselineskip}\begin{center}\textsc{Gauss} an \textsc{Bessel}, 17. August 1820.\end{center}\nopagebreak[4]
\noindent\hspace*{\parindent}. . . . . . Ich habe seit einiger Zeit die Zenithalsterne beobachtet, die \textsc{Schumacher} in Lauenburg im vorigen Jahre observirt hatte. Jeder Stern ist in beiden Lagen des Instruments 3mal oder darüber beobachtet. 13 Sterne sind jetzt absolvirt und die übrigen 5 oder 6 hoffe ich auch bald zu beendigen. Ich habe jetzt die Reduction auf den Anfang von 1820 gemacht (ganz mit \HistoricalHead{328}{L}{PRAKTISCHE UND SPHÄRISCHE ASTRONOMIE. BRIEFWECHSEL.}\SourceLeaf{333}Ihren Elementen). Ich meine \textsc{Schumacher} habe mir gesagt, dass er auch Sie zu Beob[achtungen] dieser Sterne aufgefordert habe. Vielleicht haben Sie also auch bereits die Data zur Vergleichung. Hier meine Resultate:
\begin{center}\begingroup\fontsize{10}{12}\selectfont\setlength{\tabcolsep}{2pt}
\begin{tabular}{@{}lrrrllr@{}}
47 Draconis&\(7^\circ\)&\(38'\)&\(26\overset{\prime\prime}{,}35\)&N.&E[rror] I[ndicis]&\(2'17\overset{\prime\prime}{,}19\)\\
Cephei 2 Hev.&6&50&\(16{,}06\)&&&\(16{,}96\)\\
48 Draconis&6&2&\(55{,}95\)&&&\(17{,}36\)\\
53 Draconis&5&1&\(32{,}34\)&&&\(17{,}06\)\\
33 Cygni&4&29&\(25{,}71\)&&&\(18{,}35\)\\
49 Draconis&3&52&\(25{,}79\)&&&\(17{,}18\)\\
46 Draconis&3&49&\(49{,}51\)&&&\(16{,}62\)\\
51 Draconis&1&35&\(38{,}56\)&&&\(16{,}96\)\\
\(\kappa\) Cygni&1&30&\(37{,}18\)&&&\(17{,}20\)\\
20 Cygni&1&0&\(18{,}21\)&&&\(17{,}54\)\\
\(\iota\) Cygni&0&10&\(46{,}28\)&S.&&\(17{,}06\)\\
\(\iota'\) Cygni praec.&1&25&\(6{,}27\)&&&\(18{,}03\)\\
\(\theta\) Cygni&1&43&\(15{,}97\)&&&\(17{,}79\)\\\cline{2-7}
&\multicolumn{5}{r}{Mittel des C[ollimations-]F[ehlers]}&\(2'17\overset{\prime\prime}{,}33\)
\end{tabular}\par\endgroup\end{center}
\noindent bei gewöhnlicher, d. i. 220maliger Vergr[össerung] des M[eridian]-F[ern]r[ohrs].

\noindent\hspace*{\parindent}Meine gleichzeitigen Circumpolarstern-Beobachtungen gaben den Ort des Pols (so weit sie bisher berechnet sind)
\begin{center}\begingroup\fontsize{10}{12}\selectfont\setlength{\tabcolsep}{2pt}
\begin{tabular}{@{}lllrrrlrrr@{}}
Kreis&in&Ost&\(321^\circ\)&\(29'\)&\(31\overset{\prime\prime}{,}46\)&also P[ol]h[öhe]&\(51^\circ\)&\(31'\)&\(48\overset{\prime\prime}{,}79\)\\
»&»&West&38&25&\(54{,}03\)&&&&\(48{,}64\)\\\cline{7-10}
\multicolumn{7}{r}{Mittel}&\(51^\circ\)&\(31'\)&\(48\overset{\prime\prime}{,}71\)
\end{tabular}\par\endgroup\end{center}
\noindent welches noch die Flexion implicirt. Inzwischen weicht dieselbe nur \(0\overset{\prime\prime}{,}31\) von derjenigen ab, die ich durch die Beob[achtungen] aus dem Wasserhorizont mit den directen abgeleitet, und dies ist eine so kleine Grösse, worüber man bei einem nicht multiplicirenden Instrument mit Verniertheilung wohl \textls[120]{nie} etwas entscheiden kann.\par\bigskip\par\endgroup

%% ---- begin parts/reichenbach_letter13_333b_336.tex (inlined; the line after its last line continues the line that input it)
\begingroup
\par\Needspace{11\baselineskip}\hypertarget{orig-native-333b}{}\HistoricalHead{328}{L}{PRAKTISCHE UND SPHÄRISCHE ASTRONOMIE. BRIEFWECHSEL.}
\begin{center}\textsc{Gauss} an \textsc{Bessel}, 7. December 1820.\end{center}\nopagebreak[4]
\noindent\hspace*{\parindent}. . . . . . Bei der Reduction der Beobachtungen zu Polardistanzen hingegen nehme ich den Ort des Pols nur von einer Umlegung zur nächsten als \HistoricalHead{329}{R}{BEOBACHTUNGEN AM REICHENBACHSCHEN MERIDIANKREISE.}\HistoricalFoot{XI1.}{42}\SourceLeaf{334}constant an und bestimme diesen aus dem Ensemble \textls[120]{aller} Circumpolarsterne (etwa vom Zenith bis zum Pol), die während der Zeit in beiden Culminationen beobachtet sind. Wenn dies Verfahren immer strenge befolgt wird, so ist wenigstens am Ende kein constanter Fehler zu befürchten. Meine Beobachtungen vom Febr[uar] bis Sept[ember] zerfallen so in 7 Perioden, und ich hatte bis dahin erst für die 4 ersten Perioden den Ort des Pols definitiv bestimmt. Zur Reduction der übrigen 3 konnte ich lange nach meiner Zurückkunft, wo eine Menge zum Theil verdriesslicher Geschäfte auf mich warteten, keine Zeit finden. Ich habe daher, um, was noch von jener übrig war, abzuthun, auch noch die beiden letzten Nächte zu Hülfe genommen und werde Ihnen sogleich meine Endresultate anzeigen. . . . . . .
\begin{center}\begingroup\setlength{\tabcolsep}{5pt}
\begin{tabular}{@{}lrrrc@{}}
\multicolumn{4}{c}{Ort des Pols in den einzelnen Perioden:}&Gewicht:\\
I.&\(321^\circ\)&\(29'\)&\(31\overset{\prime\prime}{,}92\)&\(43{,}9\)\\
II.&38&25&\(53{,}58\)&\(64{,}0\)\\
III.&321&29&\(30{,}78\)&\(90{,}8\)\\
IV.&38&25&\(53{,}68\)&\(25{,}1\)\\
V.&321&29&\(31{,}37\)&\(21{,}5\)\\
VI.&38&25&\(54{,}53\)&\(10{,}7\)\\
VII.&321&29&\(32{,}74\)&\(8{,}7\)
\end{tabular}\par\endgroup\end{center}

\noindent\hspace*{\parindent}Die einzelnen Bestimmungen stimmen immer sehr gut und zeigen gar keine Spur eines Unterschiedes nach den Declinationen, als Beweis der Vortrefflichkeit Ihrer Refractionstafel; ja selbst noch südlichere Sterne, wie \(\alpha\) Cygni, \(\alpha\) Aurigae, stimmen immer gut genug, ich habe sie aber nie zugezogen. Als Beispiel die fünfte Periode:
\begin{center}\begingroup\setlength{\tabcolsep}{5pt}
\begin{tabular}{@{}lrlr@{}}
\(\delta\) Ursae min.&\(321^\circ29'30\overset{\prime\prime}{,}64\)&Gewicht:&\(2{,}0\)\\
\(\varepsilon\) Ursae min.&\(31{,}41\)&&\(4{,}0\)\\
1 Drac[onis] Hev.&\(31{,}70\)&&\(2{,}0\)\\
\(\zeta\) Dracon[is]&\(31{,}13\)&&\(2{,}7\)\\
\(\mathrm{o}'\) Ursae mai.&\(31{,}57\)&&\(2{,}0\)\\
\(d\) Camelop[ardalis]&\(31{,}41\)&&\(4{,}8\)\\
\(\delta\) Aurigae&\(31{,}44\)&&\(2{,}0\)\\
\(\theta\) Ursae mai.&\(31{,}65\)&&\(2{,}0\)
\end{tabular}\par\endgroup\end{center}

\noindent\hspace*{\parindent}Die Reductionen der Sterne sind nun so gemacht, dass ich, wenn der \HistoricalHead{330}{L}{PRAKTISCHE UND SPHÄRISCHE ASTRONOMIE. BRIEFWECHSEL.}\SourceLeaf{335}Stern in einer Periode \(a\)-mal beob[achtet] ist und das Gewicht der Best[immung] des Pols \(=b\) war, das Gewicht der Declination \(\dfrac{ab}{a+b}\) setze. Z. B. [Piazzi] XX, 222 ist in der fünften Periode einmal, in der sechsten dreimal, in der siebenten dreimal beobachtet, daraus
\begin{center}\begin{tabular}{@{}lrlr@{}}
V.&\(59^\circ48'55\overset{\prime\prime}{,}73\)&Gewicht&\(1{,}0\)\\
VI.&\(56{,}16\)&&\(2{,}3\)\\
VII.&\(56{,}60\)&&\(2{,}2\)\\\hline
&\(59^\circ48'56\overset{\prime\prime}{,}26\)&&\(5{,}5\)
\end{tabular}\end{center}

\noindent\hspace*{\parindent}Meistens stimmen die Resultate[\begingroup\GaussNewcommand{\thefootnote}{*)}\footnotemark\GaussNewcommand{\thefootnote}{[*)}\footnotetext{Für die von \textsc{Schumacher} in Lauenburg beobachteten Sterne; vergl. den Brief an \textsc{Bessel} vom 17. August 1820, S. 327.]}\endgroup] aus verschiedenen Perioden recht gut, nur bei ein Paar Sternen (wo auch die Luft etwas stark zitterte) sind sie [die Unterschiede] grösser, nämlich:
\begin{center}\begingroup\setlength{\tabcolsep}{4pt}
\begin{tabular}{@{}lrr|lrr@{}}
\(\eta\) Cephei&\(61^\circ8'30\overset{\prime\prime}{,}65\)&\(1{,}0\)&\(\omega'\) Cygni&\(48^\circ47'26\overset{\prime\prime}{,}06\)&\(1{,}8\)\\
&\(34{,}25\)&\(2{,}3\)&&\(25{,}17\)&\(2{,}3\)\\
&\(32{,}69\)&\(2{,}2\)&&\(28{,}74\)&\(0{,}9\)
\end{tabular}\par\endgroup\end{center}

\noindent\hspace*{\parindent}Hier nun meine Endresultate[\begingroup\GaussNewcommand{\thefootnote}{*)}\footnotemark[\value{footnote}]\endgroup], denen ich noch das Datum, wofür das Mittel gilt, beigeschrieben habe, da die eigne Bewegung noch nicht abgezogen ist. Ich habe noch \(\alpha\) Lyrae und \(\alpha\) Cygni beigefügt:
\begin{center}\begingroup\fontsize{9.5}{12}\selectfont\setlength{\tabcolsep}{2pt}
\begin{tabular}{@{}lrrrclrlr@{}}
&&&&Gewicht&&&&\\
\(\eta\) Cephei&\(61^\circ\)&\(8'\)&\(32\overset{\prime\prime}{,}97\)&\(5{,}5\)&August&18.&B[\textsc{essel}:]&\(-1\overset{\prime\prime}{,}50\)\\
XX. 222&59&48&\(56{,}26\)&\(5{,}5\)&»&17.&&\(-0{,}84\)\\
\(\iota\) Draconis&59&36&\(0{,}19\)&\(4{,}5\)&»&20.&&—\\
47 »&59&10&\(15{,}18\)&\(5{,}3\)&Juli&21.&&\(+0{,}15\)\\
2 Ceph[ei] Hev.&58&22&\(4{,}48\)&\(4{,}9\)&August&9.&&\(+0{,}31\)\\
48 Draconis&57&34&\(44{,}79\)&\(6{,}1\)&Juli&21.&&\(-0{,}91\)\\
53 »&56&33&\(21{,}14\)&\(6{,}1\)&»&21.&&\(-0{,}62\)\\
33 Cygni&56&1&\(13{,}71\)&\(4{,}9\)&August&9.&&\(-0{,}86\)\\
49 Draconis&55&24&\(14{,}60\)&\(6{,}1\)&Juli&20.&&\(-0{,}78\)\\
46 »&55&21&\(38{,}26\)&\(6{,}1\)&»&21.&&\(-0{,}20\)\\
\leavevmode\SourceLeaf{336}\HistoricalHead{331}{R}{BEOBACHTUNGEN AM REICHENBACHSCHEN MERIDIANKREISE.}\HistoricalFoot{}{42\textsuperscript{*}}XX. 391&53&49&\(48{,}37\)&\(4{,}5\)&August&20.&[\textsc{Bessel}:]&\(-0{,}74\)\\
51 Dracon[is]&53&7&\(27{,}35\)&\(6{,}1\)&Juli&21.&&\(-0{,}57\)\\
\(\kappa\) Cygni&53&2&\(25{,}99\)&\(6{,}1\)&»&21.&&\(-1{,}06\)\\
XXI. 32&52&49&\(56{,}04\)&\(4{,}5\)&August&19.&&\(-2{,}25\)\\
20 Cygni&52&32&\(6{,}67\)&\(5{,}0\)&»&9.&&\(-0{,}85\)\\
\(\iota\) »&51&21&\(2{,}15\)&\(5{,}7\)&»&4.&&\(-1{,}00\)\\
\(c\) » praec.&50&6&\(42{,}23\)&\(5{,}0\)&»&9.&&\(-0{,}54\)\\
\(c\) » sequ.&50&6&\(15{,}77\)&\(4{,}5\)&»&19.&&\(-1{,}10\)\\
\(\theta\) »&49&48&\(32{,}67\)&\(6{,}3\)&»&5.&&\(-1{,}19\)\\
\(\omega'\) »&48&47&\(26{,}13\)&\(5{,}0\)&»&12.&&\(-0{,}59\)\\
\(\alpha\) »&44&38&\(30{,}63\)&\(6{,}3\)&»&13.&&—\\
\(\alpha\) Lyrae&38&37&\(19{,}68\)&\(6{,}1\)&Juli&21.&&—\\\hline
\multicolumn{8}{c}{Mittel ohne Rücks[icht] auf Gew[icht]}&\(-0{,}80\)
\end{tabular}\par\endgroup\end{center}

\noindent\hspace*{\parindent}Von \(\alpha\) Cygni sind noch zwei alte Bestimmungen, welche geben
\begin{center}\(44^\circ38'30\overset{\prime\prime}{,}37\)\quad [Gewicht] \(2{,}0\)\quad Apr[il] 9.\end{center}
\noindent Auch ist früher \(\eta\) Cephei als Circumpolarstern in der ersten Periode beobachtet:
\begin{center}Decl[ination] \(61^\circ8'31\overset{\prime\prime}{,}92\)\quad Gewicht \(=4{,}8\)\quad Febr[uar] 29.\end{center}
\noindent Ebenso mehrere Ihrer andern Sterne, \(\delta\), \(\varepsilon\), \(\zeta\) Cephei und \(c\) Lacertae, deren Resultate aber heute der Kürze der Zeit wegen ich nicht ebenso zusammenstellen kann. So lasse ich auch erst künftig die Resultate für die \textsc{Maskelyne}schen Sterne vollständig folgen. . . . . . .

Ueber die Unterschiede unsrer Declinationen wage ich noch kein Urtheil zu äussern, wir müssen erst viel mehr Erfahrungen vergleichen. Wie glücklich würde man sich vor wenigen Jahren schon bei einer \textls[120]{solchen} Uebereinstimmung gehalten haben, zumal bei einem Instrument von so kleinen Dimensionen, was nicht repetirt und wo die Ablesung im Grunde noch der schwache Theil ist. . . . . . .

. . . . . . Damit Sie desto leichter prüfen können, ob vielleicht einer von uns bei Piazzi XXI. 32, der am meisten differirt, einen Reductionsfehler begangen hat, setze ich die Beob[achtungen] noch dafür einzeln her. . . . . . .
\par\endgroup

%% ---- begin parts/reichenbach_letters14_18_337_338a.tex (inlined; the line after its last line continues the line that input it)
\par\begingroup
\par\Needspace{10\baselineskip}\SourceLeaf{337}\HistoricalHead{332}{L}{PRAKTISCHE UND SPHÄRISCHE ASTRONOMIE. BRIEFWECHSEL.}
\begin{center}\textsc{Bessel} an \textsc{Olbers}, 8. Februar 1821.\end{center}\nopagebreak[4]
\noindent\hspace*{\parindent}\{. . . . . . Ich glaube es wird Ihnen angenehm sein, das Verhalten der \textsc{Pond}schen Polardistanzen gegen die, welche mein Instrument giebt, genau kennen zu lernen. . . . . . .

. . . . . . Dass \textsc{Ponds} Polardistanzen also sämmtlich zu klein sind, darüber ist nicht der geringste Zweifel, da auch die meinigen noch um etwa \(1''\times(\cos\varphi+\sin\mathrm{ZD})\) vergrössert werden müssen. . . . . . .\}

\par\Needspace{7\baselineskip}\begin{center}\textsc{Gauss} an \textsc{Bessel}, 11. März 1821.\end{center}\nopagebreak[4]
\noindent\hspace*{\parindent}Ihren . . . . . . Brief vom 28. Dec[ember] würde ich schon früher beantwortet haben, wenn ich nicht gewünscht hätte, die Resultate meiner Beobachtungen der Fundamentalsterne von 1820 mit beizufügen. Erst jetzt hat \textsc{Harding} die vor einem Jahre angefangene Hülfstafel vollendet, und ich eile daher, Ihnen jetzt diese Resultate anzuzeigen, doch bloss für Sie, indem ich mir deren baldige Bekanntmachung vorbehalte. Bei der Gewichtsbestimmung ist auf die Menge der Beob[achtungen], woraus in jeder Periode der Ort des Pols bestimmt war, Rücksicht genommen und also das Gewicht Einer Zenithdistanz, als solcher, als Einheit angenommen. Die Differenzen mit den Zahlen, die Sie mir aus Ihren Beob[achtungen] angezeigt haben, sind so klein, und etwas Constantes so wenig bestimmt durchscheinend, dass unsre Instrumente beinahe als übereinstimmend angesehen werden mögen. . . . . . .

[Folgt eine Tabelle, deren Angaben unten in der Zusammenstellung Seite 346 verwendet worden sind.]

\par\Needspace{7\baselineskip}\begin{center}\textsc{Bessel} an \textsc{Olbers}, 9. April 1821.\end{center}\nopagebreak[4]
\noindent\hspace*{\parindent}\{. . . . . . Die constante Differenz zwischen den Declinationen südlicher Sterne, hier und in Göttingen beobachtet, scheint nun gänzlich verschwunden zu sein; wenigstens stimmen die mir von \textsc{Gauss} jetzt mitgetheilten Angaben für die Fundamentalsterne fast vollkommen und weichen nur um einige Zehntelsekunden \(+\) und \(-\) voneinander ab. Man wird dies durch Wiederholung der Beobachtungen noch weiter treiben können; allein das Hauptaugenmerk muss immer auf die constanten Fehler gerichtet sein, indem \HistoricalHead{333}{R}{BEOBACHTUNGEN AM REICHENBACHSCHEN MERIDIANKREISE.}\SourceLeaf{338}die Erkenntnis derselben der Bestimmung erst Interesse und Werth geben muss. . . . . . .\}

\begin{center}\textsc{Bessel} an \textsc{Gauss}, 19. April 1821.\end{center}\nopagebreak[4]
\noindent\hspace*{\parindent}\{Es ist mir auffallend gewesen, aus Ihrem verehrten Briefe vom 11. März zu sehen, dass unsere Declinationen der Fundamentalsterne jetzt übereinstimmen, da dieses doch früher nicht der Fall zu sein schien. Es wird aber dadurch gezeigt, dass es immer misslich ist, auf wenige und stets in \textls[120]{einer} Jahreszeit gemachte Beob[achtungen] ein Resultat zu gründen, selbst wenn die zufälligen Beobachtungsfehler sehr klein sind. Wie unsere gemeinschaftlichen Beob[achtungen] dieser Sterne nun mit der Biegung, welche doch bei unseren Instrumenten verschieden zu sein scheint, vereinigt werden können, muss die Folge lehren. Ich theile Ihnen hier noch die Differenzen für die Sterne mit, welche ich Ihnen früher nicht angab: (Beobb. von 1820)[\begingroup\GaussNewcommand{\thefootnote}{*)}\footnotemark\GaussNewcommand{\thefootnote}{[*)}\footnotetext{Diese sind auf Seite 346 verwendet worden.]}\endgroup]. . . . . . .\}

\par\Needspace{7\baselineskip}\begin{center}\textsc{Olbers} an \textsc{Gauss}, 22. Januar 1824.\end{center}\nopagebreak[4]
\noindent\hspace*{\parindent}\{. . . . . . Bei Gelegenheit des geringen Unterschiedes, im Mittel \(1\overset{\prime\prime}{,}89\), der Münchener Polhöhe fiel mir ein, [ein]mal gehört zu haben (von wem weiss ich nicht mehr, von \textsc{Bessel} selbst war es nicht), dass \textsc{Bessel} Ihre Polhöhe von Göttingen um \(1\tfrac{1}{2}''\) zu gross halte. Wenn B[\textsc{essel}] dies wirklich glaubt oder geäussert hat, so kann dies doch wohl nur daher rühren, dass Sie aus hinreichenden Gründen \textsc{Bessels} Refraction nicht gebraucht haben. . . . .\}\par\bigskip\par\endgroup

%% ---- begin parts/reichenbach_letters19_21_338b_342.tex (inlined; the line after its last line continues the line that input it)
\begingroup
\par\Needspace{11\baselineskip}\hypertarget{orig-native-338b}{}\HistoricalHead{333}{R}{BEOBACHTUNGEN AM REICHENBACHSCHEN MERIDIANKREISE.}
\begin{center}\textsc{Gauss} an \textsc{Olbers}, 1. Februar 1824.\end{center}\nopagebreak[4]
\noindent\hspace*{\parindent}. . . . . . Sehr befremdet hat mich die Stelle Ihres vorletzten Briefes, dass \textsc{Bessel} geäussert haben soll, er halte meine Polhöhe für \(1\overset{\prime\prime}{,}5\) zu gross. Sie drücken Sich so aus, als halten Sie für zweifelhaft, ob er dieses wirklich geäussert habe, und nehmen es nur unter der Voraussetzung an, dass ich seine Refraction aus Gründen nicht gebraucht hätte. Allein diese Voraussetzung hat \textls[120]{nicht} Statt, und \textsc{Bessel} \textls[120]{weiss}, dass ich seine Refraction ge\HistoricalHead{334}{L}{PRAKTISCHE UND SPHÄRISCHE ASTRONOMIE. BRIEFWECHSEL.}\SourceLeaf{339}braucht habe, obgleich seine Gründe mich keinesweges überzeugt haben, dass es nothwendig sei, die \textls[120]{äussere} Temperatur zum Grunde zu legen. Letzteres habe ich jedoch bisher der Gleichförmigkeit wegen wirklich gethan.

Was übrigens meine Polhöhe betrifft, so ist sie allerdings insofern hypothetisch, als ich die Inflexion des Fernrohrs noch nicht hinreichend untersucht habe. Insofern diese Inflexion vernachlässigt wird, kann ich von meiner Polhöhe nach den Beobachtungen von 1820 \textls[120]{Nichts} ablassen. Die eigne Untersuchung der Inflexion halte ich keinesweges für unnöthig, sondern sie ist nur verschoben, bis die \textls[120]{Zeit} dazu sein wird. Dass ich sie aber bisher \(=0\) gesetzt habe, geschah
\par\noindent\hspace*{\parindent}1) weil die wenigen Beobachtungen aus dem Wasserhorizont gar keine merkliche Flexion anzeigen,
\par\noindent\hspace*{\parindent}2) weil \textsc{Bessels} Declinationen der südlichen Sterne (Fundamentalsterne) sehr gut mit den meinigen übereinstimmen.

Es ist an \textls[120]{sich} nicht unmöglich, dass zahlreiche Beobachtungen eine nicht ganz unmerkliche Flexion geben u[nd] vielleicht meine Polhöhe um \(1''\) kleiner geben können. Allein \textls[120]{dann} würden \textls[120]{alle meine} Bestimmungen der Fundamentalsterne südlicher werden als die \textsc{Bessel}schen u[nd] ich habe durchaus keinen Grund, meine Bestimmungen für weniger genau zu halten als die \textsc{Bessel}schen.

Auf keinen Fall kann ich darin auch nur den kleinsten Grund zur Verminderung meiner Polhöhe finden, dass ihre Uebertragung auf München vermittelst der geodätischen Messungen \(1\overset{\prime\prime}{,}7\) mehr gibt als die dortigen Messungen. . . . . . .

Wenn man übrigens überlegt, was für eine ungeheure Arbeit erfordert wird, um eine Ungewissheit von \(1''\) auf eine Ungewissheit von \(\tfrac{1}{2}''\) zu reduciren, und zwar eine an sich durchaus geistlose Arbeit, so wird man zweifelhaft, ob der Zweck so viel werth ist wie die Mittel, und ob man es verantworten könne, einen grossen Theil der Kräfte eines Menschenlebens darauf zu wenden. . . .

\par\Needspace{7\baselineskip}\begin{center}\textsc{Gauss} an \textsc{Olbers}, 2. Februar 1824.\end{center}\nopagebreak[4]
\noindent\hspace*{\parindent}Nothwendig . . . . . muss ich heute noch einmal auf die Polhöhe meiner Sternwarte zurückkommen.
\par\Needspace{4\baselineskip}\SourceLeaf{340}\HistoricalHead{335}{R}{BEOBACHTUNGEN AM REICHENBACHSCHEN MERIDIANKREISE.}
Ich habe Ihnen gestern geschrieben, dass ich, 1) \textls[120]{wenn mein Instrument keine Flexion hat}, von meiner Polhöhe \(51^0\,31'\,48\overset{\prime\prime}{,}7\) nichts ablassen kann, 2) dass ich das Dasein einer merklichen Biegung an sich gar nicht für unmöglich halte, da die sehr wenigen bisherigen Beobachtungen aus dem Wasserhorizont (die genau genommen eine \textls[120]{kleine} Biegung in dem Sinne, dass das Instrument die Z[enith]d[istanzen] zu klein angibt, wirklich andeuteten) lange nicht zureichen, dies zu entscheiden, 3) dass aber, wenn eine Biegung (in dem Sinne, wie ich gesagt habe, eine \textls[120]{negative} Biegung) Statt fände, sie die Uebereinstimmung meiner Declinationen der Fundamentalsterne mit den \textsc{Bessel}schen zerstören u[nd] meine südlicher geben würde, und dass ich aus \textls[120]{dieser} Ursache bisher immer geglaubt habe, die Biegung könne nicht merklich sein, da ich mir bewusst bin, meine eignen Beobachtungen mit Sorgfalt u[nd] schöner Uebereinstimmung unter sich gemacht zu haben.

Sie sehen, die Eine Hälfte meines Arguments beruht gerade auf dem Vertrauen selbst, was ich zu \textsc{Bessels} Bestimmungen habe.

Allein heute gestaltet sich die Sache ganz anders.

Meine Declinationen der Fundamentalsterne stimmten mit den \textsc{Bessel}schen sehr schön überein, ohne einen Ausschlag nach einer Seite zu zeigen, nach dem Verzeichniss der Declinationen, welches \textsc{Bessel} mir, vor 3 Jahren etwa, in einem Briefe[\begingroup\GaussNewcommand{\thefootnote}{*)}\footnotemark\GaussNewcommand{\thefootnote}{[*)}\footnotetext{In dem Briefe vom 19. April 1821, S. 333.]}\endgroup]\ schickte. \textls[120]{Dies} habe ich immer im Gedächtnisse gehabt und gar nicht daran gedacht, es mit dem später gedruckten zu vergleichen. Der 7. Band von \textsc{Bessels} Beob[achtungen] war sogar bisher noch nicht gebunden, da ich mich begnügt hatte, die Einleitung im allgemeinen zu durchlaufen, ohne die Zahlen mit den Briefen zu vergleichen.

Allein heute bekomme ich diesen Band vom Buchbinder zurück u[nd] sehe, dass diese Declinationen alle \textls[120]{ganz anders} sind als die im Briefe. Jetzt sind von 35 Fundamentalsternen (\(\alpha^2\) Capricorni habe ich gar nicht beobachtet) 34 bei mir nördlicher und nur einer, \(\alpha'\) Capricorni, den ich aber nur Einmal beobachtet habe, \(0\overset{\prime\prime}{,}16\) südlicher.

Mein Argument fällt also hienach ganz weg, und ich halte es nunmehro, \textls[120]{wieder im Vertrauen auf \textsc{Bessels} Bestimmungen}\begingroup\GaussNewcommand{\thefootnote}{**)}\footnote{Denn meine durch Flexion nicht verbesserten Declinationen weichen von den \textsc{Bessel}schen in demselben Sinn ab, obwohl nicht so viel, wie die \textls[120]{aller andern} Astronomen \textsc{Piazzi}, \textsc{Brinkley}, \textsc{Oriani} u[nd] \textsc{Pond}.}\endgroup\ für \textls[120]{höchst} \HistoricalHead{336}{L}{PRAKTISCHE UND SPHÄRISCHE ASTRONOMIE. BRIEFWECHSEL.}\SourceLeaf{341}\textls[120]{wahrscheinlich}, dass alle meine Zenithdistanzen zu klein sind und die Polhöhe zu gross.

Auch meine Circumpolarsterne, die alle ganz unabhängig von der Polhöhe durch obere und untere Culmination bestimmt sind, stimmen damit überein. Ich habe 1820 37 solcher Polarabstände bestimmt; unter diesen sind 17, die \textsc{Bessel} auch hat, und unter diesen sind 14, wobei meine Polardistanz kleiner ist als bei \textsc{Bessel}, wie eine negative Flexion meines Instruments es hervorbringen müsste; die drei, wobei meine Polardistanz \textls[120]{grösser} ist, sind
\begin{center}\begin{tabular}{@{}lr@{}}
Nordstern & \(+0\overset{\prime\prime}{,}16\)\\
\(\zeta\) Ursae min. & \(+0{,}95\)\\
\(\beta\) Ursae min. & \(+0{,}64\)
\end{tabular}\end{center}
\noindent alle dem Pol noch näher, wo also die Flexion jene Wirkung noch nicht so entschieden zeigen kann. Beim Nordstern ist ohnehin der Unterschied fast 0, und von \(\zeta\) Ursae min. habe ich nur 2 Beob[achtungen] (bei \(\beta\) das Gewicht von \(12{,}6\) Beob[achtungen]).

Ich werde einstweilen aus der Vergleichung mit \textsc{Bessels} Bestimmung die Flexion abzuleiten suchen[\begingroup\GaussNewcommand{\thefootnote}{*)}\footnotemark\GaussNewcommand{\thefootnote}{[*)}\footnotetext{Vgl. Notiz 5 und den Brief an \textsc{Bessel} vom 14. März 1824, S. 338.]}\endgroup], bis sich Zeit u[nd] Gelegenheit findet, sie direct selbst zu bestimmen.

\par\Needspace{18\baselineskip}Wenn ich die Declinationen der von mir im Aug[ust] 1820 beob[achteten] Zenithalsterne von \textsc{Bessel} entlehnen wollte, so würden diese Sterne folgendes Resultat meiner Polhöhe geben:
\begin{center}\begingroup\fontsize{9.5}{12}\selectfont\setlength{\tabcolsep}{5pt}
\begin{tabular}{@{}lr@{\hspace{15pt}}lr@{}}
\(\eta\) Cephei & \(51^0\,31'\,46\overset{\prime\prime}{,}82\) & P[\textsc{iazzi}] XX. 391 & \(51^0\,31'\,46\overset{\prime\prime}{,}73\)\\
P[\textsc{iazzi}] XX. 222 & \(47{,}56\) & 51 Drac[onis] & \(46{,}76\)\\
47 Drac[onis] & \(47{,}52\) & \(\kappa\) Cygni & \(46{,}82\)\\
Ceph[ei] 2 Hev. & \(47{,}65\) & P[\textsc{iazzi}] XXI. 32 & \(46{,}54\)\\
48 Drac[onis] & \(46{,}72\) & 20 Cygni & \(46{,}32\)\\
53 Dracon[is] & \(46{,}94\) & \(\iota\) Cygni & \(46{,}36\)\\
33 Cygni & \(46{,}60\) & \(c'\) Cygni pr[aec]. & \(47{,}01\)\\
49 Dracon[is] & \(46{,}77\) & \(\prime\prime\)\quad sequ. & \(46{,}70\)\\
46 Dracon[is] & \(47{,}46\) & \(\theta\) Cygni & \(46{,}17\)\\
 & & \(\omega'\) Cygni & \(47{,}53\)\\\hline
\multicolumn{3}{@{}l}{Mittel ohne Rücksicht auf Anz[ahl] d[er] B[eobachtungen]} & \(51^0\,31'\,46\overset{\prime\prime}{,}84\)
\end{tabular}\endgroup\end{center}
\par\Needspace{4\baselineskip}\SourceLeaf{342}\HistoricalHead{337}{R}{BEOBACHTUNGEN AM REICHENBACHSCHEN MERIDIANKREISE.}\HistoricalFoot{XI1.}{43}
Wären \textsc{Bessels} Declinationen absolut genau, wofür natürlich diese schöne Uebereinstimmung an sich \textls[120]{gar nichts} beweisen kann, so würde der »\textls[120]{mittlere}« Fehler, welcher in diesem Endresultat zu befürchten ist, \(=0\overset{\prime\prime}{,}104\), oder der sogenannte wahrscheinliche Fehler \(=0\overset{\prime\prime}{,}07\) sein.

Die Münchner Polhöhe würde also ganz übereinstimmen. Ich wiederhole aber, dass ich \textls[120]{darin} durchaus \textls[120]{gar keinen} Grund für die absolute Richtigkeit finden kann. . . . . . .

\par\Needspace{7\baselineskip}\begin{center}\textsc{Gauss} an \textsc{Olbers}, 28. Februar 1824[\begingroup\GaussNewcommand{\thefootnote}{*)}\footnotemark\GaussNewcommand{\thefootnote}{[*)}\footnotetext{Vgl. Notiz 5, S. 348.]}\endgroup].\end{center}\nopagebreak[4]
\noindent\hspace*{\parindent}. . . . . . Wenn ich annehme, dass \textsc{Bessels} Bestimmung der Flexion des Fernrohrs seines Meridiankreises richtig ist, so wird die Flexion des Fernrohrs an dem meinigen aus der Vergleichung von 34 Fundamentalsternen, 1820 beobachtet,
\[
=1\overset{\prime\prime}{,}51\sin z,
\]
\noindent welche Grösse zu der beobachteten Zenithdistanz addirt werden muss. Für die Polhöhe finde ich dann aus sämmtlichen Circumpolarstern-Beobachtungen von 1820
\[
51^0\,31'\,47\overset{\prime\prime}{,}92\quad\text{oder}\quad51^0\,31'\,48\overset{\prime\prime}{,}03,
\]
\noindent je nachdem die Zahl der Beobachtungen in jeder Periode berücksichtigt oder nicht berücksichtigt wird. Ich nehme daher einstweilen \(51^0\,31'\,48\overset{\prime\prime}{,}0\) an, bis ich eine ganz selbstständige Bestimmung der Flexion machen kann. Man darf an diesem Resultate nichts erhebliches ändern, ohne die Uebereinstimmung der \textsc{Bessel}schen Beobachtungen mit den meinigen, 1820, zu vernichten. Da der \textsc{Repsold}sche Kreis jetzt doch nicht aufgestellt ist und auch wohl sobald nicht wieder aufgestellt werden kann, da der Zenithsector an diesem Platze steht, so lasse ich jetzt eine Einrichtung machen, um die zu jenem Kreise gehörenden schönen Mikroskope zur Prüfung der Theilung des \textsc{Reichenbach}schen Kreises zu verwenden. Inzwischen wird nun wohl vor künftigem Winter an den Gebrauch nicht zu denken sein. . . . . . .
\par\endgroup

%% ---- begin parts/reichenbach_letters22_27_343_347.tex (inlined; the line after its last line continues the line that input it)
\par\begingroup\setlength{\emergencystretch}{3em}\tolerance=1000
\par\Needspace{10\baselineskip}\SourceLeaf{343}\HistoricalHead{338}{L}{PRAKTISCHE UND SPHÄRISCHE ASTRONOMIE. BRIEFWECHSEL.}
\begin{center}\textsc{Gauss} an \textsc{Bessel}, 14. März 1824.\end{center}\nopagebreak[4]
\noindent\hspace*{\parindent}. . . . . . Die Polhöhe der hiesigen Sternwarte hatte ich bisher \(=51^0\,31'\,48\overset{\prime\prime}{,}7\) gesetzt. Diese Zahl gründet sich auf das Ensemble aller sehr zahlreichen schön harmonirenden Beobachtungen der Circumpolarsterne von 1820, indem ich dabei die Flexion des Fernrohrs \(=0\) setzte. Zu dieser Voraussetzung, die übrigens nur provisorisch gelten sollte, wurde ich veranlasst

1) durch die wenigen Reflexionsbeobachtungen, die nur eine ganz unbedeutende Flexion anzeigten, noch mehr aber

2) durch die schöne Uebereinstimmung meiner Declinationen der Fundamentalsterne mit den Ihrigen \textls[120]{so wie Sie sie mir früher in einem Briefe}[\begingroup\GaussNewcommand{\thefootnote}{*)}\footnotemark\GaussNewcommand{\thefootnote}{[*)}\footnotetext{Vom 19. April 1821, S. 333.]}\endgroup] \textls[120]{mitgetheilt hatten}.

Ich hatte später gar nicht beachtet, dass Ihre gedruckten Declinationen davon bedeutend differiren und alle südlicher sind als die meinigen.

Kürzlich habe ich nun in Ermanglung hinlänglicher directer Bestimmungen der Flexion diese aus der Vergleichung meiner Declinationen mit den Ihrigen abzuleiten gesucht[\begingroup\GaussNewcommand{\thefootnote}{**)}\footnotemark\GaussNewcommand{\thefootnote}{[**)}\footnotetext{Vgl. Notiz 5, S. 348.]}\endgroup]. Meine Polhöhe aus allen Circumpolarsternbeobachtungen ist
\[
51^0\,31'\,48\overset{\prime\prime}{,}78-0\overset{\prime\prime}{,}570f
\]
\noindent oder
\[
51\quad31\quad48{,}89-0{,}569f
\]
\noindent je nachdem ich auf die Anzahl der Messungen in jeder Umlegungsperiode Rücksicht nehme oder nicht. \(f\) bedeutet den Flexionscoeffizienten, so dass die wahre Z[enith]d[istanz]
\[
=z\,\text{obs.}+f\sin z
\]
\noindent [ist.] Der Theil, der von \(\cos z\) abhängt, falls er überhaupt vorhanden ist, verschwindet so gut wie ganz durch die Verbindung der Beob[achtungen] in beiden Lagen des Kreises.

Aus der Vergleichung von 33 Fundamentalsternen nach Ihrer und meiner Bestimmung folgt
\[
f=+1\overset{\prime\prime}{,}51
\]
\noindent und damit die Polhöhe
\[
51^0\,31'\,47\overset{\prime\prime}{,}92\quad\text{oder}\quad51^0\,31'\,48\overset{\prime\prime}{,}03.
\]
\par\Needspace{4\baselineskip}\SourceLeaf{344}\HistoricalHead{339}{R}{BEOBACHTUNGEN AM REICHENBACHSCHEN MERIDIANKREISE.}\HistoricalFoot{}{43*}
Die Declinationen von Ihnen u[nd] mir stimmen dann vortrefflich. Auch die Declinationen der Circumpolarsterne harmoniren dann sehr gut.

\textsc{Schumacher} schreibt mir, dass Sie aus Ihren Beobachtungen der Z[enithal-]sterne vom Jan[uar]---Febr[uar] dieses Jahres verbunden mit der Polhöhe von Königsberg, und mit meinen Beob[achtungen] derselben Sterne verglichen, die Polhöhe von Göttingen noch mehr als \(2''\) kleiner gefunden hätten. Das ist mir unbegreiflich. Es ist entschieden, dass die Polhöhe \(51^0\,31'\,46''\) mit den Beobachtungen von 1820 durchaus unverträglich ist, wenn nicht ganz enorme Unterschiede zwischen den Declinationen der Fundamentalsterne hervorgehen sollen. Ich möchte Sie übrigens bitten, \textls[120]{für den Zweck der Bestimmung der Amplitudo} zwischen Göttingen u[nd] Königsberg auch Ihre dazu gemachten Beobachtungen bloss auf das Zenith zu beziehen und alle Einmischung des Platzes des Pols dabei auszuschliessen.

In Rücksicht auf die Flexion ist mir noch mehreres vorgekommen, was eine gründliche Beachtung zu erfordern scheint, wozu ich aber, wenn überhaupt, schwerlich vor nächstem Winter werde kommen können. Ich werde dann vor allen Dingen die Theilung sorgfältig durchprüfen.

\par\Needspace{7\baselineskip}\begin{center}\textsc{Bessel} an \textsc{Olbers}, 25. März 1824.\end{center}\nopagebreak[4]
\noindent\hspace*{\parindent}\{. . . . . . Dass der Zweifel über \textsc{Schumachers} Polhöhe jetzt gänzlich gehoben ist, werden Sie wissen. Meine Beobachtungen im Januar geben
\[
\begin{array}{llll}
\text{Göttingen} & 54^0\,42'\,50\overset{\prime\prime}{,}4 & -3^0\,11'\,4\overset{\prime\prime}{,}19 & =51^0\,31'\,46\overset{\prime\prime}{,}21\\
\text{Altona} & \qquad\text{»} & -1\ \ 10\ \ 5,48 & =53\ \ 32\ \ 44,92.
\end{array}
\]
Die früheren gemeinschaftlichen Beobachtungen mit \textsc{Gauss} gaben für Göttingen \(46\overset{\prime\prime}{,}88\). Wenn dagegen \textsc{Gauss} seine Beobachtungen von 1820 mit derjenigen Biegung reducirt, welche er aus der Vergleichung meiner Declinationen gefunden hat, so findet er \(48''\) etwa, so dass noch ein Unterschied übrig bleibt, welcher bis jetzt unerklärlich ist und vermuthlich daher rührt, dass die Biegung nicht ganz regelmässig dem Gesetze folgt, welchem sie folgen müsste, wenn sie von der Beschaffenheit wäre, dass sie überall durch unveränderliche Gegengewichte aufgehoben werden könnte. . . . . . .\}
\par\Needspace{10\baselineskip}\SourceLeaf{345}\HistoricalHead{340}{L}{PRAKTISCHE UND SPHÄRISCHE ASTRONOMIE. BRIEFWECHSEL.}
\begin{center}\textsc{Gauss} an \textsc{Olbers}, 3. Mai 1824.\end{center}\nopagebreak[4]
\noindent\hspace*{\parindent}. . . . . . Das eine Zeitlang anhaltende schöne Wetter hat mich zu Beobachtungen des Nordsterns in beiden Culminationen und sowohl direct als im \(\nabla\)-Horizont[\begingroup\GaussNewcommand{\thefootnote}{*)}\footnotemark\GaussNewcommand{\thefootnote}{[*)}\footnotetext{\(\nabla=\) Wasser.]}\endgroup] angereizt. Diese Beobachtungen sind schon ziemlich zahlreich. Gestern stand das Resultat so
\begin{center}
\begin{tabular}{@{}cccccrcrc@{}}
Polhöhe & aus & der & obern & Culmination & \(51^0\,31'\,47\overset{\prime\prime}{,}812\), & Gewicht & 30,1 & Beob.\\
» & » & » & untern & » & \(51\phantom{^0}\,31\phantom{'}\,47{,}465\), & » & 27,4 & »\\
\hline
\multicolumn{5}{r}{Polhöhe} & \(51^0\,31'\,47\overset{\prime\prime}{,}638\), & Gewicht & 57,4 & Beob.
\end{tabular}
\end{center}
Correction der Decl. in \textsc{Sch[umachers]} H[ülfs-]T[afeln] \(=-0\overset{\prime\prime}{,}173\), Gewicht dito.

Diese Messungen sind aber alle in Einer Lage des Kreises gemacht, und involviren daher (ausser den Theilungsfehlern) noch den Einfluss von \(y\), wenn man annimmt, dass die Correction der Zenithd[istanz] \(z\) wegen der Flexion die Form hat
\[
x\sin z+y\cos z.
\]
\par\Needspace{14\baselineskip}Inzwischen kann der Natur der Sache nach dies \(y\), wenn überhaupt etwas, doch nur eine sehr kleine Grösse sein. Sie zu eliminiren, habe ich den Kreis gestern umgelegt; es ist nun aber schlechtes Wetter eingetreten. --- Wie die Resultate einzeln harmoniren, zeigt folgendes Tableau:

Polhöhe aus der obern Culmination:
\begin{center}
\(\left.\begin{array}{@{}lrrlr@{}}
\text{April} & 20. & 51^0\,31'\,47\overset{\prime\prime}{,}265, & \quad\text{Gewicht} & 2{,}66\\
 & 21. & 47{,}925\phantom{,} & & 6{,}86\\
 & 27. & 47{,}765\phantom{,} & & 6{,}86\\
 & 28. & 47{,}688\phantom{,} & & 6{,}86\\
\text{Mai} & 1. & 48{,}173\phantom{,} & & 6{,}86
\end{array}\right\}\)\ \begin{tabular}{@{}l@{}}Correction wegen des\\ Standes des Wasser-\\ gefässes \(-0\overset{\prime\prime}{,}021\).\end{tabular}
\end{center}
\par\Needspace{8\baselineskip}Aus der untern Culmination:
\begin{center}
\(\left.\begin{array}{@{}lrrlr@{}}
\text{April} & 21. & 51^0\,31'\,47\overset{\prime\prime}{,}185, & \quad\text{Gewicht} & 6{,}86\\
 & 25. & 47{,}335\phantom{,} & & 6{,}86\\
 & 29. & 47{,}942\phantom{,} & & 6{,}86\\
\text{Mai} & 1. & 47{,}494\phantom{,} & & 6{,}86
\end{array}\right\}\)\ \begin{tabular}{@{}l@{}}Correction wegen des\\ Standes des Wasser-\\ gefässes \(-0\overset{\prime\prime}{,}024\).\end{tabular}
\end{center}
\par\Needspace{4\baselineskip}\SourceLeaf{346}\HistoricalHead{341}{R}{BEOBACHTUNGEN AM REICHENBACHSCHEN MERIDIANKREISE.}
Nach den Principien meiner \textit{Theor}[\textit{ia}] \textit{C}[\textit{ombinationis}] \textit{E}[\textit{rrorum}] fände sich der m[ittlere] F[ehler] einer Beobachtung hieraus \(=0\overset{\prime\prime}{,}764\), und der m[ittlere] Fehler der Polhöhe (die Theilungsfehler und das \(y\) noch bei Seite gesetzt)
\[
=0\overset{\prime\prime}{,}101,
\]
\noindent oder wahrscheinl[icher] F[ehler]
\[
=0\overset{\prime\prime}{,}068.
\]
Inzwischen sind diese Beobachtungen zur Ausmittlung des m[ittlern] Fehlers Einer Beobachtung noch nicht zahlreich genug. Zur Prüfung der Theilung habe ich einen Apparat anfertigen lassen, den ich nun aber vor nächstem Herbst nicht werde brauchen können.

\par\Needspace{7\baselineskip}\begin{center}\textsc{Bessel} an \textsc{Gauss}, 14. Juni 1824.\end{center}\nopagebreak[4]
\{. . . . . . Es ist mir, gleich nachdem ich meine erste Mittheilung an \textsc{Schumacher} gesandt hatte, selbst aufgefallen, dass es besser sein würde, die Zenithalsterne unabhängig vom Orte des Pols zu reduciren; was ich auf diese Weise gefunden habe, schickte ich mit der nächsten Post nach, und Sie werden es längst kennen. Woher die Differenz von \(1\overset{\prime\prime}{,}8\) kommt, mag der Himmel wissen. Ihre älteren Beobachtungen (der Lauenburger Sterne) geben zwar nur \(1\overset{\prime\prime}{,}1\), allein auch dieses ist zu viel. Sollte wohl das Gesetz, dass die Flexion sich nach dem Sinus der Z[enith]d[istanz] richtet, unrichtig sein? --- möglich ist dieses gewiss, allein welche neue Schwierigkeit bietet sich dann dar! --- Wenn Sie wieder in Göttingen sein werden, so bin ich zu neuen corresp[ondirenden] Beob[achtungen] gern erbötig. . . . . . .\}

\par\Needspace{22\baselineskip}\begin{center}\textsc{Gauss} an \textsc{Bessel}, 2. Juli 1828.\end{center}\nopagebreak[4]
Für die Bestimmung der absoluten Polhöhe habe ich in diesem Frühjahr eine neue Reihe von Polarsternbeobachtungen gemacht, zahlreicher wie die frühern, Ablesungen mit den Mikroskopen u[nd] alle 136 Beobachtungen sich nur auf 4 verschiedne Theilstrichpaare beziehend. Die Uebereinstimmung der Beobachtungen unter sich ist ungemein befriedigend; das Endresultat wird, ohne die Theilungsfehler zu berücksichtigen, \textls[120]{etwas} (einige Zehntel der Secunde) \HistoricalHead{342}{L}{PRAKTISCHE UND SPHÄRISCHE ASTRONOMIE.\quad BRIEFWECHSEL UND NACHLASS.}\SourceLeaf{347}\tolerance=9999\emergencystretch=6em\relax kleiner als das in der \textls[120]{angezeigten} \penalty0 \textls[120]{Abhandlung}[\begingroup\GaussNewcommand{\thefootnote}{*)}\footnotemark\GaussNewcommand{\thefootnote}{[*)}\footnotetext{\textit{Bestimmung des Breitenunterschiedes zwischen den Sternwarten von Göttingen und Altona}, Werke IX, S. 1.]}\endgroup], u[nd] wenn man die Theilungsfehler nach der daselbst mitgetheilten Formel berechnet, einige Zehntel grösser. In diesem Augenblick ist der Kreis einer Reparatur in dem Saale wegen abgenommen; wenn er wieder aufgestellt sein wird, werde ich die individuellen Fehler jener 4 Diameter aufs sorgfältigste prüfen, eben so wie die Werthe der Gewinde der Mikroskopschrauben, um so die hiesige Polhöhe als definitiv festzusetzen und diese Arbeit ganz zum Abschluss zu bringen.

Die Biegung des Fernrohrs in der Verticalstellung ergibt sich wieder mit demselben Zeichen wie in der Schrift[\begingroup\GaussNewcommand{\thefootnote}{*)}\footnotemark\endgroup] und auch der Grösse nach wenig davon verschieden; der wahrscheinliche darin noch befindliche Fehler ist viel kleiner als der gefundene Fehler selbst, und da diese Bestimmung von den Theilungsfehlern unabhängig ist, so sehe ich dies Resultat als reell an. . . . .

\par\Needspace{15\baselineskip}\bigskip
\begin{center}\rule{0.8\linewidth}{0.4pt}\\[2pt]{\small [Briefwechsel zwischen \textsc{Gauss} und \textsc{Schumacher}, zweiter Band, Altona 1830.]}\\[-4pt]\rule{0.8\linewidth}{0.4pt}\end{center}\nopagebreak[4]

\begin{center}\textsc{Gauss} an \textsc{Schumacher} [Göttingen, im Juli 1827].\end{center}\nopagebreak[4]
\noindent\rlap{\raisebox{-2.0cm}[0pt][0pt]{\GaussFigure{o-044}{\begin{tikzpicture}[x=0.65cm,y=0.65cm,line width=0.6pt]
\begin{scope}
\clip (2.10,1.63) -- (5.60,1.60) -- (6.25,1.32) -- (6.25,0.88) -- (1.43,0.92) -- (1.43,1.35) -- cycle;
\foreach \i in {0,0.09,...,6.5} {\draw[line width=0.3pt] (1.0+\i,0.6) -- ++(1.3,1.3);}
\end{scope}
\draw (2.10,1.63) -- (5.60,1.60);
\draw (2.35,2.35) -- (0.57,2.35) -- (0.57,0.38) -- (7.12,0.38) -- (7.12,2.32) -- (5.32,2.32) -- (5.32,1.85) -- (6.25,1.32) -- (6.25,0.88) -- (1.43,0.92) -- (1.43,1.35) -- (2.35,1.85) -- cycle;
\draw (2.63,0.38) -- (2.85,0.05) -- (4.80,0.03) -- (5.00,0.38);
\end{tikzpicture}}}}\parshape 7 0pt \linewidth 0.34\linewidth 0.66\linewidth 0.34\linewidth 0.66\linewidth 0.34\linewidth 0.66\linewidth 0.34\linewidth 0.66\linewidth 0.34\linewidth 0.66\linewidth 0pt \linewidth\hspace*{\parindent}. . . . . habe ich mir ein neues Gefäss für das Quecksilber zu den Nadirbeobachtungen drehen lassen von dieser Form, worin die ganze Quecksilberoberfläche bewunderungswürdig plan bleibt; das Bild des Fadennetzes ist darin bedeutend heller und schöner als \mbox{im vorigen. . . . . . . .}

\bigskip
\begin{center}\rule{0.25\linewidth}{0.4pt}\end{center}
\tolerance=1000\emergencystretch=3em
\par\endgroup

%% ---- begin parts/reichenbach_nachlass_I_348_355.tex (inlined; the line after its last line continues the line that input it)
\clearpage\begingroup\setlength{\emergencystretch}{3em}\tolerance=1000
\SourceLeaf{348}\NoSourceHead
\begin{center}
{\LARGE\bfseries\textls[200]{NACHLASS.}}

\smallskip
{\large [I.]}

\smallskip
{\large\bfseries RESULTATE DER BEOBACHTUNGEN AM REICHENBACHSCHEN KREISE FÜR DIE EINZELNEN STERNE.}

\smallskip
\rule{.7\textwidth}{.4pt}\\[2pt]
{\small [Zusammengestellt aus dem Beobachtungsbuche Pe (27) und einem einzelnen Zettel.]}\\[-2pt]
\rule{.7\textwidth}{.4pt}

\smallskip
{\large [1.]}

\smallskip
{\large [Declinationen von Circumpolarsternen für das mittlere Aequinoctium 1820,0; Gesamtresultat.]}
\end{center}\nopagebreak[4]

\begingroup\setlength{\tabcolsep}{1.65pt}\noindent\resizebox{\textwidth}{!}{%
\begin{tabular}{l|rrr|r|c|c|c|c|c|c|c|c|c|l}
\hline\hline
 & \multicolumn{3}{c|}{\shortstack{\textsc{Gauss}\\1820}} & [\(p\)] & [\(E\)] & \shortstack{\textsc{Gauss}[*)]\\1819} & \shortstack{\textsc{Littrow}\\1817} & \shortstack{\textsc{Bessel}\\1815} & \shortstack{\textsc{Pond}\\1813} & \shortstack{\textsc{Oriani}\\1811} & \shortstack{v. \textsc{Zach}\\1810} & \shortstack{\textsc{Piazzi}\\1800} & \shortstack{\textsc{Bradley}\\1755} & \shortstack{m[otus]\\pr[oprius]\\a[nnuus]}\\
\hline
Nordstern & \(88^0\) & \(20'\) & 54,11 & 44,1 & [?] & --- & --- & --- & --- & --- & --- & --- & --- & ---\\
\(\delta\) Ursae minoris & 86 & 34 & 42,96 & 4,7 & [233] & --- & --- & --- & --- & --- & --- & \(40\overset{\prime\prime}{,}77\) & \(40\overset{\prime\prime}{,}45\) & \(+\)\,\(0\overset{\prime\prime}{,}038\)\\
\(\omega\) Cephei & 85 & 17 & 10,07 & 2,0 & [106] & \(8\overset{\prime\prime}{,}29\) & --- & \(9\overset{\prime\prime}{,}80\) & --- & --- & --- & 5,76 & 8,27 & ---\\
\(\varepsilon\) Ursae minoris & 82 & 18 & 59,06 & 6,0 & [193] & --- & --- & --- & --- & --- & --- & 61,50 & 59,97 & ---\\
1 Draconis Hev. & 82 & 6 & [22,73] & [8,0] & [?] & --- & --- & --- & --- & --- & --- & 24,20 & --- & ---\\[4pt]
\(\zeta\) Ursae minoris & 78 & 20 & 33,98 & 2,0 & [196] & --- & --- & --- & --- & --- & --- & 34,23 & 35,40 & ---\\
\(\gamma\) Cephei & 76 & 37 & [42,56] & 12,0 & [112] & --- & --- & --- & --- & --- & --- & --- & --- & ---\\
\end{tabular}}\par\endgroup

\begingroup\footnotesize\noindent\rule{.25\textwidth}{.4pt}

\noindent[*) Beobachtet mit dem \textsc{Repsold}schen Meridiankreise.]\quad[**) 1817.]\quad[***) 1820 ?]\quad[\dag) 1813.]

\noindent[\(p=\) Gewicht, \(E=\) Epoche.]
\par\endgroup
\clearpage\SourceLeaf{349}\HistoricalHead{344}{L}{PRAKTISCHE UND SPHÄRISCHE ASTRONOMIE. NACHLASS.}
\begin{center}{\large [2.]}\\[4pt]{\large [Beobachtungen der Circumpolarsterne in beiden Culminationen;}\end{center}\nopagebreak[4]
\begingroup\fontsize{8.4}{12}\selectfont\setlength{\tabcolsep}{1.35pt}\noindent\makebox[\linewidth][c]{\adjustbox{max width=\linewidth}{
\begin{tabular}{@{}l|rrl|r|r|c|r|r|r|c|r|r|r|c@{}}
\hline\hline
 & \multicolumn{6}{c|}{I. Periode} & \multicolumn{4}{c|}{II. Periode} & \multicolumn{4}{c}{III. Periode}\\
 & \multicolumn{3}{c|}{[$\delta$ (1820,0)]} & [$P$] & [$p$] & [$E$] & [$\delta$] & [$P$] & [$p$] & [$E$] & [$\delta$] & [$P$] & [$p$] & [$E$]\\
\hline\hline
 & & & & $321^0\,29'$ & & & & $38^0\,25'$ & & & & $321^0\,29'$ & & \\
Nordstern & \multicolumn{3}{l|}{B[essel]$-0\overset{\prime\prime}{,}25$} & $32\overset{\prime\prime}{,}87$ & 3,2 & [?] & B$-0\overset{\prime\prime}{,}89$ & $52\overset{\prime\prime}{,}89$ & 12,9 & [?] & B$-0\overset{\prime\prime}{,}33$ & $30\overset{\prime\prime}{,}92$ & 21,8 & [?]\\
$\delta$ Ursae minoris & $86^0$ & $34'$ & --- & --- & --- & --- & --- & --- & --- & --- & --- & --- & --- & ---\\
$\omega$ Cephei & 85 & 17 & --- & --- & --- & --- & --- & --- & --- & --- & $10\overset{\prime\prime}{,}07$ & 29,60 & 2,0 & [106]\\
$\varepsilon$ Ursae minoris & 82 & 18 & --- & --- & --- & --- & --- & --- & --- & --- & --- & --- & --- & ---\\
1 Draconis Hev. & 82 & 6 & $22\overset{\prime\prime}{,}43$ & 32,00 & 4,0 & [75] & --- & --- & --- & --- & --- & --- & --- & ---\\
\end{tabular}}}\par\endgroup
\nobreak\smallskip
\noindent\rule{0.25\textwidth}{0.4pt}\par\smallskip
{\small\hspace*{\parindent}[$P$ = Ort des Pols, entsprechend dem Indexfehler.]}
\clearpage\SourceLeaf{350}\HistoricalHead{345}{R}{RESULTATE DER BEOBACHTUNGEN AM REICHENBACHSCHEN KREISE.}\HistoricalFoot{XI1.}{44}
\begin{center}{\large [2.]}\\[4pt]{\large Declinationen und Ort des Pols in den einzelnen Perioden\begingroup\GaussNewcommand{\thefootnote}{*)}\footnotemark\GaussNewcommand{\thefootnote}{[*)}\footnotetext{Die schräg gedruckten Zahlen sind wegen kleinerer Rechenfehler verbessert.]}\endgroup.]}\end{center}\nopagebreak[4]
\begingroup\fontsize{8.4}{12}\selectfont\setlength{\tabcolsep}{1.35pt}\def\TV{\hspace{\tabcolsep}\vrule width 1pt\hspace{\tabcolsep}}
\noindent\makebox[\linewidth][c]{\adjustbox{max width=\linewidth}{%
\begin{tabular}{c|c|c|c@{\TV}c|c|c|c@{\TV}c|c|c|c@{\TV}c|c|c|c}
\hline\hline
\multicolumn{4}{c@{\TV}}{IV. [Periode]} & \multicolumn{4}{c@{\TV}}{V. [Periode]} & \multicolumn{4}{c@{\TV}}{VI. [Periode]} & \multicolumn{4}{c}{VII. [Periode]}\\
{}[$\delta$] & [$P$] & [$p$] & [$E$] & [$\delta$] & [$P$] & [$p$] & [$E$] & [$\delta$] & [$P$] & [$p$] & [$E$] & [$\delta$] & [$P$] & [$p$] & [$E$]\\
\hline\hline
 & $38^0\,25'$ & & & & $321^0\,29'$ & & & & $38^0\,25'$ & & $\cdot$ & & $321^0\,29'$ & & \\
$\mathrm{B}-0\overset{\prime\prime}{,}37$ & $53\overset{\prime\prime}{,}53$ & 6,2 & [?] & --- & --- & --- & --- & --- & --- & --- & --- & --- & --- & --- & ---\\
--- & --- & --- & --- & $44\overset{\prime\prime}{,}41$ & $30\overset{\prime\prime}{,}64$ & 2,0 & [222] & --- & --- & --- & --- & $41\overset{\prime\prime}{,}87$ & $32\overset{\prime\prime}{,}95$ & 2,7 & [241]\\
--- & --- & --- & --- & --- & --- & --- & --- & --- & --- & --- & --- & --- & --- & --- & ---\\
$59\overset{\prime\prime}{,}78$ & \textit{53,97} & 2,0 & [154] & 58,71 & 31,41 & 4,0 & [212] & --- & --- & --- & --- & --- & --- & --- & ---\\
--- & --- & --- & --- & 21,82 & 31,70 & 2,0 & [?] & --- & --- & --- & --- & 24,24 & 31,69 & 2,0 & [?]\\
\end{tabular}}}\par
\endgroup
\clearpage\SourceLeaf{351}\HistoricalHead{346}{L}{PRAKTISCHE UND SPHÄRISCHE ASTRONOMIE. NACHLASS.}
\begin{center}[3.]\end{center}\nopagebreak[4]

\begin{center}{\large [Declinationen der Hauptsterne für das mittlere Aequinoctium 1820,0; Gesamtresultat.]}\end{center}\nopagebreak[4]

\begin{center}
\setlength{\tabcolsep}{1.65pt}\resizebox{\textwidth}{!}{%
\begin{tabular}{l|rrr|r|r|c|c|c|c|c|c|c|r|c}
\hline\hline
 & \multicolumn{5}{c|}{\textsc{Gauss} 1820} & \textsc{Bessel} & \textsc{Pond} & \textsc{Bessel} & \textsc{Pond} & \textsc{Oriani} & \textsc{v.~Zach} & \textsc{Piazzi} & \multicolumn{1}{c|}{\textsc{Bradley}} & \shortstack{m[otus]\\pr[oprius]\\a[nnuus]} \\
 & \multicolumn{3}{c|}{$[\delta]$} & \multicolumn{1}{c|}{$[p]$} & \multicolumn{1}{c|}{$[E]$} & 1820 & 1820 & 1815 & 1813 & 1811 & 1810 & 1800 & \multicolumn{1}{c|}{1755} & \\
\hline\hline
Capella & $+45^0$ & $48'$ & $9\overset{\prime\prime}{,}48$ & 16,5 & 122 & $[9\overset{\prime\prime}{,}95]$ & $11\overset{\prime\prime}{,}51$ & $11\overset{\prime\prime}{,}67$ & $13\overset{\prime\prime}{,}36$ & $12\overset{\prime\prime}{,}86$ & --- & $16\overset{\prime\prime}{,}75$ & $36\overset{\prime\prime}{,}46$ & $-\,0\overset{\prime\prime}{,}415$ \\
$\alpha$ Cygni & 44 & 38 & 30,56 & 8,3 & 196 & [29,11] & 31,41 & 27,40 & --- & 29,41 & --- & 30,67 & 28,71 & $+$\,0,028 \\
$\alpha$ Lyrae & 38 & 37 & 19,52 & 6,1 & 203 & [18,78] & 20,55 & 15,81 & --- & 16,66 & --- & 14,01 & 0,07 & $+$\,0,299 \\
Castor & 32 & 16 & 21,95 & 12,2 & 119 & [22,60] & 23,69 & 19,45 & --- & --- & --- & 23,84 & 26,23 & $-$\,0,066 \\
Pollux & 28 & 27 & 6,25 & 13,8 & 123 & [7,07] & 7,55 & --- & --- & --- & --- & 7,47 & 10,16 & $-$\,0,060 \\[1.5ex]
$\beta$ Tauri & 28 & 26 & 41,42 & 12,3 & 110 & [42,24] & 43,11 & --- & --- & 43,98 & --- & 44,93 & 53,74 & $-$\,0,190 \\
\end{tabular}}
\end{center}

\vspace{2ex}\noindent\rule{.25\textwidth}{.4pt}

[\(p=\) Gewicht, \(E=\) Epoche.]
\begin{GPsheet}
\SourceLeaf{352}\HistoricalHead{347}{R}{RESULTATE DER BEOBACHTUNGEN AM REICHENBACHSCHEN KREISE.}
\noindent\begin{minipage}{\linewidth}
\centering\GaussFitTablesfalse
{\large [4.]\par}\smallskip
{\large [Declinationen der Hauptsterne, nach den einzelnen Perioden geordnet.]\par}\medskip
\begingroup\fontsize{8.8}{9.25}\selectfont\setlength{\tabcolsep}{1.05pt}%
\adjustbox{max width=\linewidth,max totalheight=.845\textheight}{%
\begin{tabular}{@{}l|r@{\ }r@{\ }r|r|r|r|r|r|r|r|r|r|r|r|r|r|r|r|r|r|r|r|r|r|r|r|r|r|r|r|r|r|r|r@{}}
\hline\hline
 & \multicolumn{3}{c|}{$\delta$ (1820,0)} & $A$ & $p$ & $E$ & \multicolumn{4}{c|}{I. Periode} & \multicolumn{4}{c|}{II. Periode} & \multicolumn{4}{c|}{III. Periode} & \multicolumn{4}{c|}{IV. Periode} & \multicolumn{4}{c|}{V. Periode} & \multicolumn{4}{c|}{VI. Periode} & \multicolumn{4}{c}{VII. Periode} \\
 &  &  &  &  &  &  & $\delta$ & $A$ & $p$ & $E$ & $\delta$ & $A$ & $p$ & $E$ & $\delta$ & $A$ & $p$ & $E$ & $\delta$ & $A$ & $p$ & $E$ & $\delta$ & $A$ & $p$ & $E$ & $\delta$ & $A$ & $p$ & $E$ & $\delta$ & $A$ & $p$ & $E$ \\
\hline\hline
Capella & $+45^0$ & $48'$ & $9\overset{\prime\prime}{,}34$ & 18 & 16,5 & 122 & $9\overset{\prime\prime}{,}22$ & 5 & 4,5 & 59 & $9\overset{\prime\prime}{,}62$ & 5 & 4,6 & 89 & $9\overset{\prime\prime}{,}02$ & 2 & 2,0 & 106 & $9^{\prime\prime}37$ & 2 & 1,9 & 191 & $8\overset{\prime\prime}{,}83$ & 3 & 2,6 & 215 & $10\overset{\prime\prime}{,}32$ & 1 & 0,9 & 226 & --- & --- & --- & --- \\
$\alpha$ Cygni & 44 & 38 & 30,57 & 10 & 8,3 & 196 & --- & --- & --- & --- & 31,26 & 1 & 1,0 & 84 & 29,48 & 1 & 1,0 & 116 & --- & --- & --- &  & 29,62 & 2 & 1,8 & 221 & 30,76 & 4 & 2,9 & 224 & $31\overset{\prime\prime}{,}55$ & 2 & 1,6 & 236 \\
$\alpha$ Lyrae & 38 & 37 & 19,68 & 7 & 6,1 & 203 & --- & --- & --- & --- & --- & --- & --- & --- & --- & --- & --- & --- & 19,29 & 3 & 2,7 & 193 & 19,98 & 4 & 3,4 & 210 & --- & --- & --- & --- & --- & --- & --- & --- \\
Castor & 32 & 16 & 21,93 & 13 & 12,2 & 119 & 20,50 & 1 & 1,0 & 52 & 21,63 & 5 & 4,6 & 91 & 22,28 & 6 & 5,6 & 118 & --- & --- & --- & --- & 22,83 & 1 & 1,0 & 221 & --- & --- & --- & --- & --- & --- & --- & --- \\
Pollux & 28 & 27 & 6,23 & 15 & 13,8 & 123 & --- & --- & --- & --- & 5,76 & 4 & 3,8 & 98 & 6,41 & 10 & 9,0 & 123 & --- & --- & --- & --- & 6,39 & 1 & 1,0 & 221 & --- & --- & --- & --- & --- & --- & --- & --- \\
\end{tabular}}\par\endgroup\smallskip
{\raggedright \hspace*{3em}[$A$ = Anzahl der Beobachtungstage.]\par}
\end{minipage}\par
\end{GPsheet}
\SourceLeaf{353}\HistoricalHead{348}{L}{PRAKTISCHE UND SPHÄRISCHE ASTRONOMIE. NACHLASS.}
\begin{center}[5.]\\[.3ex]
{\large Correction wegen der Biegung.}\end{center}\nopagebreak[4]

Die Correction der abgelesenen Zenithdistanz \(z\) sei
\[
=x\sin\,(z+c)+y\cos\,(z+c).
\]
\noindent Die folgende Tafel gilt für östliche Lage des Kreises; bei westlicher ändert \(x\) in (1) und \(y\) in (2) das Zeichen.

\par\nobreak\begin{center}[Tafel 1.]\end{center}\nopagebreak[4]
\begin{center}\small
\begin{tabular}{l|r@{\quad}r|r@{\quad}r}
\hline\hline
 & \multicolumn{2}{c|}{Corr. [des] Ort[s] des Pols (1)} & \multicolumn{2}{c}{Corr. d. Declination (2)}\\
\hline\hline
Nordstern & \(-0{,}622\,x\) & \(+0{,}783\,y\) & \(-0{,}023\,x\) & \(-0{,}018\,y\)\\
\(\delta\) Ursae [min.] & \(-0{,}621\,x\) & \(+0{,}782\,y\) & \(-0{,}047\,x\) & \(-0{,}037\,y\)\\
\(\omega\) Cephei & \(-0{,}620\,x\) & \(+0{,}780\,y\) & \(-0{,}064\,x\) & \(-0{,}051\,y\)\\
\(\varepsilon\) Ursae min. & \(-0{,}617\,x\) & \(+0{,}776\,y\) & \(-0{,}105\,x\) & \(-0{,}083\,y\)\\
1 Dracon. H. & \(-0{,}616\,x\) & \(+0{,}776\,y\) & \(-0{,}108\,x\) & \(-0{,}085\,y\)\\[1.5ex]
\(\zeta\) Ursae m[in.] & \(-0{,}609\,x\) & \(+0{,}767\,y\) & \(-0{,}158\,x\) & \(-0{,}126\,y\)\\
\(\gamma\) Cephei & \(-0{,}605\,x\) & \(+0{,}762\,y\) & \(-0{,}181\,x\) & \(-0{,}144\,y\)\\
\end{tabular}
\end{center}
\par\Needspace{16\baselineskip}\SourceLeaf{354}\HistoricalHead{349}{R}{RESULTATE DER BEOBACHTUNGEN AM REICHENBACHSCHEN KREISE.}
\noindent Also der Ort des Pols in den 7 Perioden[\begingroup\GaussNewcommand{\thefootnote}{*)}\footnotemark\GaussNewcommand{\thefootnote}{[*)}\footnotetext{Hier wurden kleinere Rechenfehler nicht verbessert; man vergleiche die Zahlen der Notiz 2., wo die verbesserten Zahlen angegeben sind.]}\endgroup]:

\par\nobreak\begin{center}[Tafel 2.]\end{center}\nopagebreak[4]
\begin{center}\small
%
\end{tabular*}
\begingroup\GaussNewcommand{\thefootnote}{[**)}\footnotetext{Die Bestimmung dieses Wertes geschieht im Folgenden; man sehe auch die Bemerkungen zur Berichtigung kleinerer Rechenfehler S.~356.]}\endgroup

\begin{center}Bedingungsgleichungen zur Bestimmung von \(x\) [ohne Berücksichtigung von \(y\),]\\ aus 33 Sternen[\begingroup\GaussNewcommand{\thefootnote}{***)}\footnotemark\GaussNewcommand{\thefootnote}{[***)}\footnotetext{Hier wurden kleinere Rechenfehler nicht verbessert; man sehe darüber die Bemerkungen S.~356].}\endgroup].\end{center}

\par\nobreak\begin{center}[Tafel 3.]\end{center}\nopagebreak[4]
\begin{center}\small
\begin{tabular}{l|r|r@{\quad}l|r|r}
\hline\hline
 & \(p\) & \multicolumn{2}{c|}{[Bedingungsgleichungen]} & \(e\) [rror] & \(pee\)\\
\hline\hline
{[Capella]} & \(16{,}5\) & \(+\,0\overset{\prime\prime}{,}22\) & \(-\,0{,}672\,x\) & \(-\,0\overset{\prime\prime}{,}79\) & \(10{,}30\)\\
{[\(\alpha\) Cygni]} & \(8{,}3\) & \(+\,2{,}09\) & \(-\,0{,}686\,x\) & \(+\,1{,}05\) & \(9{,}15\)\\
{[\(\alpha\) Lyrae]} & \(6{,}1\) & \(+\,1{,}95\) & \(-\,0{,}788\,x\) & \(+\,0{,}76\) & \(3{,}52\)\\
{[Castor]} & \(12{,}1\) & \(+\,0{,}90\) & \(-\,0{,}900\,x\) & \(-\,0{,}46\) & \(2{,}58\)\\
{[Pollux]} & \(13{,}8\) & \(+\,0{,}70\) & \(-\,0{,}963\,x\) & \(-\,0{,}75\) & \(7{,}33\)\\[1.5ex]
{[\(\beta\) Tauri]} & \(12{,}3\) & \(+\,1{,}02\) & \(-\,0{,}964\,x\) & \(-\,0{,}44\) & \(2{,}38\)\\
{[\(\alpha\) Andromedae]} & \(4{,}7\) & \(+\,2{,}93\) & \(-\,0{,}973\,x\) & \(+\,1{,}46\) & \(10{,}02\)\\
{[\(\alpha\) Coronae]} & \(8{,}8\) & \(+\,2{,}20\) & \(-\,0{,}982\,x\) & \(-\,0{,}72\) & \(4{,}56\)\\
{[\(\alpha\) Arietis]} & \(7{,}7\) & \(+\,1{,}45\) & \(-\,1{,}057\,x\) & \(-\,0{,}15\) & \(0{,}17\)\\
{[Arcturus]} & \(10{,}2\) & \(+\,1{,}96\) & \(-\,1{,}091\,x\) & \(+\,0{,}31\) & \(0{,}98\)\\
 & & & & &
\end{tabular}
\end{center}
\par\Needspace{16\baselineskip}\SourceLeaf{355}\HistoricalHead{350}{L}{PRAKTISCHE UND SPHÄRISCHE ASTRONOMIE. NACHLASS.}
\par\nobreak\begin{center}[Tafel 3. (Fortsetzung.)]\end{center}\nopagebreak[4]
\begin{center}
\small
\begin{tabular}{l|r|c|r|r}
\hline\hline
 & \(p\) & [Bedingungsgleichungen] & \(e\) [rror] & \(pee\) \\
\hline\hline
\noalign{\smallskip}
[\(\alpha\) Tauri] & 11,3 & \(+0\overset{\prime\prime}{,}86-1{,}150\,x\) & \(-0\overset{\prime\prime}{,}88\) & 8,75 \\
{}[\(\beta\) Leonis] & 9,2 & \(+1{,}49-1{,}159\,x\) & \(-0{,}25\) & 0,58 \\
{}[\(\alpha\) Herculis] & 4,6 & \(+3{,}04-1{,}166\,x\) & \(+1{,}28\) & 7,54 \\
{}[\(\alpha\) Pegasi] & 3,8 & \(+2{,}74-1{,}182\,x\) & \(+0{,}96\) & 3,50 \\
{}[\(\gamma\) Pegasi] & 4,7 & \(+3{,}08-1{,}181\,x\) & \(+1{,}30\) & 7,80 \\[1.5ex]
[Regulus] & 14,7 & \(+1{,}46-1{,}198\,x\) & \(-0{,}35\) & 1,80 \\
{}[\(\alpha\) Ophiuchi] & 7,7 & \(+2{,}64-1{,}192\,x\) & \(+0{,}84\) & 5,43 \\
{}[\(\gamma\) Aquilae] & 1,8 & \(+2{,}50-1{,}220\,x\) & \(+0{,}66\) & 0,78 \\
{}[\(\alpha\) Aquilae] & 9,2 & \(+2{,}69-1{,}251\,x\) & \(+0{,}80\) & 5,89 \\
{}[\(\alpha\) Orionis] & 10,5 & \(+1{,}60-1{,}269\,x\) & \(-0{,}31\) & 1,01 \\[1.5ex]
[\(\alpha\) Serpentis] & 11,6 & \(+2{,}68-1{,}271\,x\) & \(+0{,}76\) & 6,70 \\
{}[\(\beta\) Aquilae] & 3,5 & \(+3{,}62-1{,}283\,x\) & \(+1{,}68\) & 9,88 \\
{}[Procyon] & 16,0 & \(+2{,}34-1{,}289\,x\) & \(+0{,}39\) & 2,43 \\
{}[\(\alpha\) Ceti] & 4,7 & \(+1{,}41-1{,}321\,x\) & \(-0{,}58\) & 1,58 \\
{}[\(\beta\) Virginis] & 7,4 & \(+2{,}06-1{,}324\,x\) & \(+0{,}06\) & 0,03 \\[1.5ex]
[\(\alpha\) Aquarii] & 5,8 & \(+2{,}83-1{,}366\,x\) & \(+0{,}77\) & 3,44 \\
{}[\(\alpha\) Hydrae] & 9,4 & \(+1{,}97-1{,}436\,x\) & \(-0{,}20\) & 0,38 \\
{}[\(\beta\) Orionis] & 6,8 & \(+2{,}05-1{,}439\,x\) & \(-0{,}12\) & 0,10 \\
{}[Spica] & 11,6 & \(+1{,}83-1{,}453\,x\) & \(-0{,}36\) & 1,50 \\
{}[\(\alpha'\) Capricorni] & 0,9 & \(+4{,}51-1{,}484\,x\) & \(+2{,}27\) & 4,64 \\[1.5ex]
[\(\alpha'\) Librae] & 2,0 & \(-0{,}16-1{,}494\,x\) & \(-2{,}41\) & 11,62 \\
{}[\(\alpha^2\) Librae] & 6,3 & \(+2{,}72-1{,}487\,x\) & \(+0{,}48\) & 1,45 \\
{}[Sirius] & 23,1 & \(+2{,}05-1{,}496\,x\) & \(-0{,}21\) & 1,02 \\
\end{tabular}
\end{center}
Hieraus die Normalgleichung
\[
0=611{,}770-405{,}509\,x
\]
\[
x=+1\overset{\prime\prime}{,}51
\]
\[
\Sigma pee=138{,}84
\]
\[
\sqrt{\tfrac{\Sigma pee}{32}}=2\overset{\prime\prime}{,}083\quad\text{Error med[ius] obs[ervationis] sing[ulae].}
\]
\nopagebreak[4]\begin{center}\rule{4cm}{0.4pt}\end{center}
\par\endgroup

%% ---- begin parts/reichenbach_nachlass_II_356_358.tex (inlined; the line after its last line continues the line that input it)
\par\begingroup\setlength{\emergencystretch}{3em}\tolerance=1000
\par\Needspace{13\baselineskip}\SourceLeaf{356}\NoSourceHead
\begin{center}
{\large [II.]}\par\medskip
{\large [ÜBER DIE KONSTANTEN\\
DES REICHENBACHSCHEN MERIDIANKREISES.]}\par\medskip
\rule{.8\textwidth}{.4pt}\par\smallskip
{\small [Aus dem Beobachtungsbuch Pe (24), betitelt:]\\
Beobachtungen am \textsc{Reichenbach}schen Meridiankreise [1846---1851].}\par\smallskip
\rule{.8\textwidth}{.4pt}
\end{center}\nopagebreak[4]

Für die Abstände der Fäden vom mittelsten sind aus 19 Durchgängen des Nordsterns 1846 März 7.---Jun. 18. folgende Werthe gefunden (in Zeitsecunden):

\noindent\begin{minipage}[t]{.44\textwidth}
\begin{tabular}[t]{@{}l@{\ }c@{\quad}l@{\quad}r@{}}
17 & [Durchgänge] & I & \(41\overset{\prime\prime}{,}41023\)\\
19 & » & II & \(28{,}28178\)\\
19 & » & III & \(13{,}91125\)\\
17 & » & V & \(14{,}30670\)\\
17 & » & VI & \(29{,}05091\)\\
17 & » & VII & \(41{,}65672\)
\end{tabular}
\end{minipage}\hfill
\begin{minipage}[t]{.54\textwidth}
\setlength{\parindent}{1.2em}\indent Die Fäden sind hier in der Ordnung gezählt, wie die Antritte in der obern Culmination erfolgen, wenn der Kreis in West ist (gegenwärtige Lage des Instruments). Eintrittspunkt und Austrittspunkt haben so die Entfernung; \ \(58\overset{\prime\prime}{,}761\); \ \(58\overset{\prime\prime}{,}325\).
\end{minipage}

Die einzelnen Resultate stehen in dem Notizenbuche in 4\textsuperscript{to} »N«, Resultate der Beobachtungen am \textsc{Reichenbach}schen Kreise S. 38\,[\begingroup\GaussNewcommand{\thefootnote}{*)}\footnotemark\GaussNewcommand{\thefootnote}{[*)}\footnotetext{Im Nachlass als Beobachtungsbuch Pe (27) bezeichnet, aus dem die Notizen unter I. entnommen sind.]}\endgroup].

Der Abstand der horizontalen Fäden von einander, am Platze des Fadens IV ist durch Operationen von 1846 Jun. 5., die im kleinen blauen Buche[\begingroup\GaussNewcommand{\thefootnote}{**)}\footnotemark\GaussNewcommand{\thefootnote}{[**)}\footnotetext{Im Nachlass als Handbuch Ba (15) bezeichnet.]}\endgroup{} Seite 229] stehen, und durch andere vermittelst einer Latte, auf der horizontale Linien im Lichten \(11^{\mathrm{mm}}\) von einander entfernt und \(1^{\mathrm{mm}}65\) dick, am 15. Junius 1846 im Mittel gefunden

\noindent\begin{minipage}[t]{.56\textwidth}
\begin{center}\(=10\overset{\prime\prime}{,}3\) im Lichten.\end{center}
\noindent Die Dicke der Fäden wird angenommen zu
\begin{center}\(1\overset{\prime\prime}{,}8\).\end{center}
\end{minipage}\hfill
\begin{minipage}[t]{.40\textwidth}
\vspace{\abovedisplayskip}
\setlength{\parindent}{1.2em}\indent Aus den Nadirbestimmungen (bis 1848 Mai 11.) folgt Distanz der Fäden von Mitte zu Mitte \(11\overset{\prime\prime}{,}56\).
\end{minipage}
\par\Needspace{4\baselineskip}\SourceLeaf{357}\HistoricalHead{352}{L}{PRAKTISCHE UND SPHÄRISCHE ASTRONOMIE.\quad NACHLASS.}
An der Axenlibelle entspricht Einem Scalentheile die Neigung \(1\overset{\prime\prime}{,}84843 = 2''\times\frac{12}{13}\cdot\frac{812}{811}\). Hiebei ist das Fortrücken der \textls[120]{ganzen} Blase verstanden. Einer Aenderung der \textls[120]{Summe} der Scalentheile, die die beiden Enden der Blase bezeichnen, entspricht also die Neigungsänderung \(0\overset{\prime\prime}{,}924215\). Unter \(i\) wird die Neigung der Axe verstanden, positiv wenn das östliche Ende höher ist. Aus 12 Umlegungen des Kreises von 1819 Dec. 26. bis 1826 Mai 15., wo jedesmal unmittelbar vorher und nachher nivellirt ist, war im Mittel gefunden, dass \(i\) um \(4\overset{\prime\prime}{,}12\) grösser erscheint, wenn der Kreis in West ist, als wenn er in Ost [ist]. Es folgt hieraus, dass der unmittelbar aus dem Nivellement hervorgehende Werth von \(i\), bei der Lage \textsc{Kreis West}, um \(1\overset{\prime\prime}{,}03\) vermindert werden muss, um die Neigung der Drehungsaxe zu erhalten. Die einzelnen Resultate stehen im Octavnotizenbuche[\begingroup\GaussNewcommand{\thefootnote}{*)}\footnotemark\GaussNewcommand{\thefootnote}{[*)}\footnotetext{Im Nachlass als Pg (31 b) bezeichnet]}\endgroup\ Seite 48].

Die Nivellirungen von 1829---1830 haben auch den Unterschied des Werthes von \(i\) ergeben, je nachdem das Objectiv nach Norden oder nach Süden gekehrt ist. Nämlich es findet sich im erstern Fall, Objectiv Nord,

\noindent\hspace*{\parindent}
\begin{tabular}{@{}l@{\quad}l@{\quad}l@{\quad}l@{}}
Kreis West & aus 20 Bestimmungen: & \(i\) grösser um & \(0\overset{\prime\prime}{,}26\)\\
Kreis Ost & aus 24 Bestimmungen: & \(i\) grösser um & \(0\overset{\prime\prime}{,}61\)
\end{tabular}\quad im Mittel \(0\overset{\prime\prime}{,}45\).

Neuere Resultate der Nivellements sind im Buche [N\begingroup\GaussNewcommand{\thefootnote}{**)}\footnotemark\GaussNewcommand{\thefootnote}{[**)}\footnotetext{Siehe die erste Fussnote auf voriger Seite.]}\endgroup] S. 39 zusammengestellt.

\noindent\hspace*{\parindent}\begin{tabular}{@{}p{0.78\textwidth}@{\quad}l@{}}
Das Nördliche Meridianzeichen[\begingroup\GaussNewcommand{\thefootnote}{***)}\footnotemark\endgroup] erscheint mit der Oeffnung & \(9\overset{\prime\prime}{,}504\).\\
\hspace*{0.36\textwidth}Dicke der Pfeiler \dotfill & 5,939.\\
Das Südliche Zeichen mittelste Oeffnung \dotfill & 6,013.\\
\hspace*{0.36\textwidth}Jede [Öffnung] der beiden andern Pfeiler & 3,006.\\
\hspace*{0.36\textwidth}[Dicke der] Pfeiler \dotfill & 3,369.
\end{tabular}
\begingroup\GaussNewcommand{\thefootnote}{[***)}\footnotetext{Das nördliche Meridianzeichen bestand aus zwei Pfeilern (vgl. die Abbildungen im Briefe an \textsc{Bessel} vom 10. Mai 1818 und an \textsc{Olbers} vom 3. December 1820); das südliche besass vier Pfeiler. Das nördliche Zeichen ist vor einigen Jahren bei der Feldbestellung beseitigt worden, das südliche ist (1923) noch vorhanden, aber stark durch Wald verwachsen.]}\endgroup

Es stehen demnach von der Mitte ab
\[
%
\]
\par\Needspace{4\baselineskip}\SourceLeaf{358}\HistoricalHead{353}{R}{ÜBER DIE KONSTANTEN DES REICHENBACHSCHEN MERIDIANKREISES.}\HistoricalFoot{XI1.}{45}
Nach den Messungen von 1821 und 1823 ist das Azimuth der Mitte \(+2\overset{\prime\prime}{,}614\).

Die Libelle von \textsc{Repsold} ist seit 1827 Sept. 1 angebracht. Werth eines halben Scalentheils, Verrückung der Blase, ist gefunden:

\noindent\begin{minipage}[c]{.3\textwidth}\begin{tabular}{@{}l@{\ }l@{\quad}l@{}}
1827 & Sept. 1. & \(0\overset{\prime\prime}{,}57685\)\\
1844 & Oct. 31. & \(0{,}58410\)
\end{tabular}\end{minipage}\hfill\begin{minipage}[c]{.68\textwidth}
Was so zu verstehen ist: Ablesungen der Libelle \(a\) und \(b\). Correction der Ablesung des Kreises
\[
=+(a+b-110).0\overset{\prime\prime}{,}5841=+(a+b-110).0\overset{\prime\prime}{,}6\times\frac{38}{39}.
\]
\end{minipage}

Die Länge der Blase steht mit der Temperatur im Innern in genauem Zusammenhange; ist diese in Centesimalgraden \(=t\), so findet sich \(k(b-a)+t=C\) constant.

Für \(k=\frac{1}{2}\) geben 11 Bestimmungen aus 1844 \(C=31\overset{0}{,}764\), 10 aus 1844 \(C=31\overset{0}{,}650\).

[Für] \(k=\frac{1}{2}\cdot\frac{44}{43}\) [geben 11 Bestimmungen aus 1844 \(C=\)] \(32\overset{0}{,}327\), [10 aus 1844 \(C=\)] \(32\overset{0}{,}020\).

Für die zweite Libelle ist, für \(k=\frac{1}{2}\cdot\frac{7}{6}\), \(C=44^0\,00\) aus 5 [Bestimmungen von 1848 (zwischen \(14\overset{0}{,}4\) und \(21\overset{0}{,}8\)).

Am 5. Junius 1846 wurden zwei \textsc{Meierstein}sche Ablesungsmikroskope angebracht. Am nördlichen werden die Zähne von unten nach oben, am südlichen von oben nach unten gezählt, und zwar die drei durchbohrten mit 5, 10, 15.

Steht das Fadenkreuz auf 10, so sind die Visirpunkte auf \(A+42^0\,54'\,19''\) und \(A+222^0\,54'\,23''\), wenn der Hauptindex (Nord unten) auf \(A\) steht. Ein Hunderttheil eines Gewindes wird vorläufig gesetzt
\begin{align*}
&=\frac{180''}{725{,}38}=\frac{1}{4}\cdot\frac{134}{135}\ \text{Secunde am Nördlichen}\\
&=\frac{180''}{708{,}97}=\frac{1}{4}\cdot\frac{65}{64}\ \ \text{Secunde am Südlichen Mikroskop.}
\end{align*}

Eines der Mikroskope wog mit der Fassung \(1\,\frac{26}{175}=1{,}15\) Pfund.

Das Gegengewicht der Alhidade wog 11,875 Pfund, wurde aber durch eingelegte Schrotkörner auf 12,38 Pfund gebracht.

Um Passageinstrument und Meridiankreis einander entgegen zu richten, muss letzteres auf \(87^0\,31'\) Z[enith]-D[istanz] gestellt sein; also grobe Ablesung (August 1848) \(95^0\,8'\,44''\).
\par\endgroup

%% ---- begin parts/reichenbach_bemerkungen_359_362.tex (inlined; the line after its last line continues the line that input it)
\par\begingroup\setlength{\emergencystretch}{3em}\tolerance=1000
\par\Needspace{10\baselineskip}\SourceLeaf{359}\HistoricalHead{354}{L}{PRAKTISCHE UND SPHÄRISCHE ASTRONOMIE.\quad BEMERKUNGEN.}
\begin{center}BEMERKUNGEN.\end{center}\nopagebreak[4]

\textsc{Gauss}' erste Beobachtungsreihe am \textsc{Reichenbach}schen Meridiankreise umfasst die Zeit vom 21. Februar bis zum 9. September 1820. Er beobachtete in dieser Zeit 37 Zirkumpolarsterne in beiden Kulminationen und 35 südlichere Sterne. Aus den Beobachtungen der ersteren leitete er ausser den Deklinationen den Indexfehler, oder, wie er es nennt, den Ort des Pols ab, auf den er die Bestimmung der Deklinationen der südlicheren Sterne gründete. Die Polhöhe, die sich aus der Verbindung beider Kreislagen ergibt, ist hierbei also ausgeschaltet (vgl. jedoch hierzu die Briefe von \textsc{Gauss} an \textsc{Bessel} vom 14. März 1824, oben Seite 338, und von \textsc{Bessel} an \textsc{Gauss} vom 14. Juni 1824, oben Seite 341, sowie andere Briefstellen). Nadirbeobachtungen wurden erst seit 1826 auf \textsc{Bohnenbergers} Vorschlag üblich und auch späterhin von \textsc{Gauss} angestellt; näheres darüber sehe man in dem Aufsatz über \textsc{Gauss}' praktisch-astronomische Arbeiten, Werke XI\,2.

Im Sommer 1820 beobachtete \textsc{Gauss} ausserdem eine Reihe von Zenithsternen, die \textsc{Schumacher} im Vorjahre 1819 in Lauenburg im Anschluss an die dänische Gradmessung beobachtet hatte (Vgl. Werke VI, S. 434).

Die gesamte Beobachtungsperiode wird durch sechsmaliges Umlegen des Kreises in sieben einzelne Perioden geteilt, nämlich
\begin{center}\begin{tabular}{r@{\quad}c@{\quad}l}
I. & Periode & Februar 21 bis März 19,\\
II. & » & März 20 bis April 12,\\
III. & » & April 13 bis Mai 27,\\
IV. & » & Mai 28 bis Juli 16,\\
V. & » & Juli 21 bis August 10,\\
VI. & » & August 11 bis August 17,\\
VII. & » & August 20 bis September 9.
\end{tabular}\end{center}

Die ungeraden Perioden entsprechen der östlichen, die geraden der westlichen Kreislage. Die Epoche der Beobachtungen ist in Tagen vom 1. Januar 1820 gezählt, so dass dieses Datum als 0 angesetzt wird (vgl. Brief an \textsc{Bessel} vom 12. Mai, S. 322).

\textit{Zu Abschnitt} [I.] »Resultate der Beobachtungen am \textsc{Reichenbach}schen Kreise für die einzelnen Sterne«:

Im Nachlass ist ausser dem in den Notizen [1] bis [5] verwendeten Material und den Untersuchungen über die Teilungsfehler aus dem Jahre 1826 (vgl. Werke IX, S. 46) so gut wie nichts erhalten. Die eigentlichen Beobachtungsprotokolle fehlen gänzlich. Die Notizen [1.]---[4.] sind im Wesentlichen aus dem Beobachtungsbuche Pe (27) mit dem Titel »Resultate der Beobachtungen am \textsc{Reichenbach}schen Kreise für die einzelnen Sterne« frei zusammengestellt und dabei nach einem später im Nachlass aufgefundenen Zettel ergänzt, da die Urschrift ihrer Form nach einen unmittelbaren Abdruck nicht zuliess und unverständlich gewesen wäre. In dem Buche stehen bei jedem einzelnen Stern die bereits nach den Nonien gemittelten und von Refraktion befreiten Kreisablesungen, die Reduktion auf den Jahresanfang und die weitere Bearbeitung, zuletzt eine Vergleichung mit anderen Beobachtern und die hieraus abgeleitete Eigenbewegung.

Die Notizen [1] und [2] geben die Resultate der Beobachtungen der Zirkumpolarsterne. Diese stehen im Buche Pe nicht vollständig, insbesondere fehlen solche aus der IV. bis VII. Periode, die VI. gänzlich. So ergibt eine Vergleichung mit dem Briefe an \textsc{Bessel} vom 7. Dezember 1820, dass die Angaben aus der V. Periode für \(\delta\) Urs.\ min~, \(\varepsilon\) Urs.\ min., 10 Camelop., \(o'\) Urs.\ mai und \(\theta\) Urs.\ mai.\ dem Buche entsprechen, die für die drei anderen Sterne aber dort fehlen; die Beobachtungen des Polarsterns sind im Buche nicht verzeichnet und auch an anderen Stellen des Nachlasses werden solche nur in dürftigen Notizen erwähnt. Jedoch gelang es durch die Auffindung des erwähnten Zettels im Nachlass, auf dem \textsc{Gauss} den »Ort des Pols« in \HistoricalHead{355}{R}{BEOBACHTUNGEN AM REICHENBACHSCHEN MERIDIANKREISE.}\HistoricalFoot{}{45*}\SourceLeaf{360}den sieben Perioden ausgerechnet hat, die fehlenden Beobachtungen zu ergänzen. Beim Polarstern gibt \textsc{Gauss} auf diesem Zettel nicht die Deklination selbst, sondern vermutlich seine Differenz gegen \textsc{Bessels} Tafeln an; wenigstens kann die Abkürzung »B« kaum anders gedeutet werden. Auf kleinere Rechenfehler wurde die Reduktion der Beobachtungen nicht geprüft, weil eine solche Arbeit nur bei einer Neureduktion zweckmässig wäre, die wegen Fehlens der Originalbeobachtungen nur teilweise durchgeführt werden könnte, man sehe auch das weiter unten über die Notiz [5] Gesagte. Es wurden nur die am Schlusse der Notiz [2] aus dem Mittel der Beobachtungen abgeleiteten Werte für den »Ort des Pols«, wo nötig, verbessert; es sind dies die kursiv gesetzten Zahlen.

Die Eigenbewegung hat \textsc{Gauss} aus der Vergleichung seiner Beobachtungen mit \textsc{Bradley}, für \textit{b} Camelop. mit \textsc{Piazzi}, abgeleitet, wie die Nachrechnung ergibt. Die in den Notizen [1] und [2] angegebenen Deklinationen verstehen sich ohne Berücksichtigung dieser; die Notizen wurden daher durch Hinzufügung der Epoche ergänzt. Die Art der Bestimmung des Gewichts ergibt sich aus dem Briefe von \textsc{Gauss} an \textsc{Bessel} vom 7. Dezember 1820, S. 329, 330.

In den Göttingischen Gelehrten Anzeigen vom 5. Juni 1820 (Werke VI, S. 431), wo \textsc{Gauss} den \textsc{Reichenbach}schen Kreis beschreibt, gibt er auch eine Zusammenstellung des Ortes des Pols aus der I. Periode; dort stellt er jedoch die Beobachtungen je eines einzelnen Tages, an dem der betreffende Stern in beiden Kulminationen beobachtet wurde, zusammen, übrigens ganz übereinstimmend mit den Aufzeichnungen im Beobachtungsbuch Pe, während in der Notiz [2] das Gesamtresultat für den Ort des Pols in jeder Periode für jeden Stern aufgeführt ist.

Die Notizen [3] und [4] geben die beobachteten Deklinationen der südlicheren Hauptsterne. Diese fanden sich vollständig im Beobachtungsbuche Pe vor. Die zur Bestimmung der Deklinationen der südlicheren Sterne von \textsc{Gauss} benutzten Werte für den Ort des Pols sind: in der II. Periode \(38^0\,25'\,53\overset{\prime\prime}{,}58\), in der III. Periode \(321^0\,29'\,30\overset{\prime\prime}{,}78\), in der IV. Periode \(38^0\,25'\,53\overset{\prime\prime}{,}68\), in den übrigen Perioden, wie in der Notiz [2] angegeben. Die Deklinationen in der Notiz [3] wären also um sehr kleine Grössen zu verbessern. Die Eigenbewegung hat \textsc{Gauss} auch hier durch Vergleichung mit \textsc{Bradley} berechnet, und im Gegensatz zu den Notizen [1] und [2] sind in Notiz [3] die \textsc{Gauss}schen Deklinationen mit Rücksicht auf diese auf den Jahresanfang reduziert, gelten also nicht für die daneben gesetzte Epoche. Es geschah dies, weil \textsc{Gauss} diese Werte in dem Briefe an \textsc{Bessel} vom 11. März 1821, oben S. 332, so angibt; dort finden sich Schreibfehler bei Capella, \(\alpha^1\) und \(\alpha^2\) Librae, sowie in den Vorzeichen der Eigenbewegung bei \(\alpha\) Cygni, \(\alpha\) Pegasi und \(\alpha\) Aquarii, die hier verbessert wurden. Die \textsc{Bessel}schen Örter von 1820 stehen nicht in der Nachlassnotiz, sondern sind aus den Angaben in dem Briefe von \textsc{Bessel} an \textsc{Gauss} vom 19. April 1821, oben S. 333, und aus denen im vorgenannten Briefe von \textsc{Gauss} an \textsc{Bessel} abgeleitet worden.

Zur Notiz [5], die ebenfalls aus dem Beobachtungsbuch Pe abgedruckt ist, vergleiche man die im vorigen auf S. 333---338 abgedruckten Briefstellen. Als \textsc{Gauss} bemerkte, dass \textsc{Bessel} seine Deklinationen im Berliner Astronomischen Jahrbuch für 1825 südlicher als in seinem Briefe vom 19. April 1821 angesetzt hatte, versuchte er seine eigenen Deklinationen durch Bestimmung des Biegungsgliedes mit jenen in Übereinstimmung zu bringen und damit auch seine Polhöhe zu verbessern. Er berechnete den Ausdruck für das Biegungsglied für die Zirkumpolarsterne (Tafel 1, S. 348), hieraus die Verbesserung für den Ort des Pols in den sieben Perioden (Tafel 2, S. 349) und damit die Verbesserung der Deklinationen der südlicheren Sterne (Tafel 3, S. 349). Die letzteren bringt er zur Übereinstimmung mit den neuen \textsc{Bessel}schen Deklinationen im Berliner astronomischen Jahrbuch für 1825, indem er die Biegung \(x\) durch Ausgleichung entsprechend bestimmt.

Die Formel \(x\sin(z+c)+y\cos(z+c)\) in der Tafel 1 gilt für südliche Kulmination bei östlicher Kreislage (ungerade Perioden) und für nördliche Kulmination bei westlicher Kreislage (gerade Perioden). In der entgegengesetzten Kreislage ist das zweite Glied negativ zu nehmen. Das Glied in \(x\) entspricht un\HistoricalHead{356}{L}{PRAKTISCHE UND SPHÄRISCHE ASTRONOMIE.\quad BEMERKUNGEN.}\SourceLeaf{361}gleicher Massenverteilung zwischen Objektiv- und Okularende, das in \(y\) einer solchen in der Richtung senkrecht dazu; das letztere wirkt stets in konstantem Sinne zur Kreisablesung. Für die Tafel 1 gelten die Ausdrücke
\[
\begin{aligned}
\text{Korrektion des Ortes des Pols} &= -\tfrac{1}{2}\,x(\sin z_1+\sin z_2)+\tfrac{1}{2}\,y(\cos z_1+\cos z_2),\\
\text{»}\qquad\quad\text{der Deklination}\qquad\; &= \phantom{-}\tfrac{1}{2}\,x(\sin z_1-\sin z_2)-\tfrac{1}{2}\,y(\cos z_1-\cos z_2),
\end{aligned}
\]
\noindent wo \(z_1\) die Zenithdistanz in oberer und \(z_2\) in unterer Kulmination bedeutet. \textsc{Gauss} berechnet hieraus das Biegungsglied für den »Ort des Pols in den sieben Perioden« mit Vernachlässigung von \(y\), das »nur eine sehr kleine Grösse sein kann« (vgl. den Brief an \textsc{Olbers} vom 3. Mai 1824, S. 340) und hieraus das für die Polhöhe. Die Koeffizienten der Grössen \(x\) und \(y\) wurden nicht nachgeprüft.

In den Bedingungsgleichungen zur Bestimmung von \(x\) (Tafel 3) stehen die Differenzen »\textsc{Gauss} minus \textsc{Bessel}«, entsprechend den Zahlen von \textsc{Gauss} in der Notiz [3] und denen von \textsc{Bessel} im Berliner Jahrbuch für 1825; das Glied in \(x\) ist gleich
\[
-x\sin z\pm\text{Korrektion des Ortes des Pols.}
\]

Die Nachprüfung der Differenz »\textsc{Gauss} minus \textsc{Bessel}« ergab, dass vier Werte kleinere Schreibfehler enthalten, zum Teil entsprechend den Schreibfehlern in dem Briefe an \textsc{Bessel} vom 11. März 1821; man findet nämlich für Capella \(0\overset{\prime\prime}{,}36\), für \(\alpha\) Lyrae \(1\overset{\prime\prime}{,}75\), für Pollux \(0\overset{\prime\prime}{,}71\) und für \(\alpha^2\) Librae \(2\overset{\prime\prime}{,}74\).

Auch führt die Auflösung der Bedingungsgleichungen, so wie sie in der Urschrift und im obigen Abdruck stehen, zur Normalgleichung
\[
0=636{,}251-407{,}489\,x
\]
\noindent und hiermit zu dem von dem \textsc{Gauss}schen wenig abweichenden Wert
\[
x=+1\overset{\prime\prime}{,}56.
\]

Ausser kleineren Ungenauigkeiten ist der Wert von \(e\) bei \(\alpha\) Coronae mit umgekehrten Vorzeichen angesetzt.

Weitere Einzelheiten ergeben sich aus den abgedruckten Briefstellen, die zeigen, wie lebhaft der Meinungsaustausch zwischen \textsc{Gauss} und \textsc{Bessel} war. Der zuerst abgedruckte Brief vom Mai 1819 fällt noch in die Zeit vor der Aufstellung des \textsc{Reichenbach}schen Kreises, als \textsc{Gauss} noch am \textsc{Repsold}schen Kreise beobachtete. Die Werte des Indexfehlers in den sieben Perioden finden sich auch in dem Briefe an \textsc{Bessel} vom 7. Dezember 1820 (S. 329), so wie sie \textsc{Gauss} ohne Berücksichtigung der Biegung als definitiv angenommen haben dürfte und übereinstimmend mit den Aufzeichnungen im Beobachtungsbuch Pe. Vorläufige Werte für die drei ersten Perioden, die sehr wenig abweichen, stehen in dem Briefe an \textsc{Bessel} vom 12. Mai 1820 (S. 322).

Aus allem scheint hervorzugehen, dass die Angaben im Briefwechsel bis etwa zum Juni 1820 als vorläufige anzusehen sind; in dem Briefe an \textsc{Bessel} vom 28. Juni entspricht der angegebene Indexfehler der I. und III. Periode dem endgiltigen Wert, der der II. und IV. Periode weicht davon noch um einige Hundertel Sekunden ab. Die Zahlen der folgenden Briefe und die in den abgedruckten Notizen dürften als die endgiltigen anzusehen sein, immer abgesehen von der Biegung und abgesehen von kleineren Rechenfehlern.

Ein zweites Beobachtungsbuch Pf (28) ist zwar mit dem Titel »Resultate aus den Beobachtungen am \textsc{Reichenbach}schen Meridiankreise und Mittagsfernrohr« versehen, enthält jedoch ausser ganz vereinzelten Aufzeichnungen über verschiedene Instrumente und einem Register der \textsc{Repsold}schen Uhr von 1820 Februar 21 bis März 19 nur noch eine Zusammenstellung der Indexfehler aus den einzelnen Sternen und den einzelnen Beobachtungstagen. Die hier angegebenen Werte weichen von den endgiltigen (vgl. auch Werke VI, S. 431) um einige Hundertel Sekunden ab und sind also, wie die im Briefwechsel vor dem Juni enthaltenen, als vorläufige anzusehen. Deutlich zeigt sich, dass der erste Teil der Zusammenstellung in diesem Buche, \HistoricalHead{357}{R}{BEOBACHTUNGEN AM REICHENBACHSCHEN MERIDIANKREISE.}\SourceLeaf{362}enthaltend die drei ersten Perioden, früher, etwa im Mai oder Anfang Juni 1820, der zweite, vielleicht mit Ausnahme der vierten Periode, viel später gemacht ist; dies entspricht auch dem Briefe an \textsc{Bessel} vom 7. Dezember 1820, wo \textsc{Gauss} sagt, dass er längere Zeit nicht zur Reduktion der drei letzten Perioden kommen konnte. Die lange Unterbrechung ist eine Folge von \textsc{Gauss}' nun beginnenden Arbeiten zur Hannoverschen Gradmessung, die ihn auch nicht zur Fortsetzung und Veröffentlichung seiner Beobachtungen kommen liessen.

Ausser in den beiden besprochenen Beobachtungsbüchern Pe und Pf und in dem sogleich zu besprechenden Buch Pc sind im Nachlass nur einzelne verstreute Notizen über \textsc{Gauss}' Beobachtungen mit den Fundamentalinstrumenten vorhanden. Über seine Beobachtungen mit dem \textsc{Repsold}schen Meridiankreise, aufgestellt im April 1818, und dem \textsc{Reichenbach}schen Passageninstrument, aufgestellt im September 1818, sind die Aufzeichnungen im Nachlass so lückenhaft und unzusammenhängend, dass davon nichts bearbeitet werden konnte. Es konnten darüber nur einige Stellen aus dem Briefwechsel abgedruckt werden. Näheres darüber ist aus dem Aufsatz über \textsc{Gauss}' astronomische Arbeiten Werke XI 2 zu ersehen.

\textit{Zu Abschnitt} [II.] »Über die Konstanten des \textsc{Reichenbach}schen Meridiankreises«.

Das Buch Pc (24), im Nachlassverzeichnis ursprünglich als »Tagebuch der Sternwarte III« bezeichnet, trägt den Titel »Beobachtungen am \textsc{Reichenbach}schen Kreise« und enthält Aufzeichnungen und Beobachtungen aus den Jahren 1846 bis 1851. Im hohen Alter machte \textsc{Gauss} nochmals eine lange sich über 5 Jahre erstreckende Beobachtungsreihe mit dem Kreise. Die einleitenden Worte auf den ersten Seiten des Buches (Seite 351) zeigen, dass er nach 20jähriger Unterbrechung seine wichtigsten Aufzeichnungen über den Kreis von neuem zusammenstellte und die Instrumentalkonstanten neu bestimmte. Die im Buche darauf folgenden Beobachtungen füllen über 20 Seiten. \textsc{Gauss} beobachtete jetzt nochmals fast alle früher beobachteten Hauptsterne --- mehrere davon 10- bis 20mal und öfter --- und einige wenige andere Sterne. Auch schloss er den Neptun und einige neu entdeckte kleine Planeten an. Die Bestimmungen umfassen Rektaszension und Deklination; sie sind nicht vollständig reduziert und daher nicht abgedruckt. Die Planetenbeobachtungen hat \textsc{Gauss} jedoch veröffentlicht (Werke VI, S. 471---478). Eine Neureduktion aller dieser Beobachtungen dürfte durchführbar sein.

\nopagebreak[4]\begin{flushright}\textsc{Brendel}.\end{flushright}

\nopagebreak[4]\begin{center}\rule{.3\textwidth}{.4pt}\end{center}
\par\endgroup

%% ---- begin parts/verschiedenes_1_363_365a.tex (inlined; the line after its last line continues the line that input it)
\par\begingroup\setlength{\emergencystretch}{3em}\tolerance=1000
\par\Needspace{13\baselineskip}\SourceLeaf{363}\NoSourceHead
\begin{center}
{\LARGE VERSCHIEDENES ZUR SPHÄRISCHEN UND\\ PRAKTISCHEN ASTRONOMIE.\par}
\vspace{1.5ex}
{\Large VERÖFFENTLICHUNGEN, NACHLASS UND\\ BRIEFWECHSEL.\par}
\vspace{1ex}
\rule{0.85\linewidth}{0.4pt}\\[0.3ex]
{\small [Sammlung von Hülfstafeln, herausgegeben im Jahre 1822 von H. C. \textsc{Schumacher};\\ neu herausgegeben und \textit{vermehrt} von G. H. L. \textsc{Warnstorff}, Altona 1845, S. 135 u. 127.]\par}
\vspace{-0.5ex}
\rule{0.85\linewidth}{0.4pt}
\end{center}\nopagebreak[4]

\begin{center}[1.]\end{center}\nopagebreak[4]

\begin{center}\{Tafel um für eine bestimmte Polhöhe aus dem Stundenwinkel und der Declination, Azimuth, Höhe und parallaktischen Winkel zu berechnen.\}\end{center}

\{Diese Tafel, deren Einrichtung auf einer gefälligen Mittheilung des Herrn Hofraths \textsc{Gauss} beruhet, macht, wegen der kurzen Rechnung das Einstellen eines Sternes mit \textit{einem} Fernrohre, das einen Azimuthalkreis und Höhenquadranten hat, \textit{fast} eben so leicht wie ihre Einstellung mit einem parallaktisch aufgestellten Fernrohre. Sie ist hier als Beispiel für die Polhöhe von Altona gegeben.

Das Argument ist der Stundenwinkel in Zeit, und sie ist von Minute zu Minute von \(0^{\mathrm{h}}\) bis \(6^{\mathrm{h}}\) berechnet, was, wie nachher gezeigt wird, jedem Bedürfnisse genügt. Sie enthält 5 Columnen, die mit \(A\), \(B\), \(\log C\), \(\log D\) und \(\log E\) bezeichnet werden, von denen die 5\,te übrigens von selbst (abgesehen von dem möglichen Abweichen der letzten Ziffer um eine Einheit) aus der 3\,ten und 4\,ten folgt, da \(C=DE\). Die Absicht ist eigentlich nicht, dass man interpoliren solle, sondern zunächst nur, dass man jeden Stern, da man \HistoricalHead{359}{R}{SPHÄRISCHE UND PRAKTISCHE ASTRONOMIE. HÜLFSTAFELN.}\SourceLeaf{364}erfährt, wo der Stern für jede runde Minute steht, leicht finden könne, und so hätte man sich auch begnügen können, die Tafel von 5 zu 5 Minuten zu berechnen. Ist sie indessen, wie hier, für jede Minute berechnet, so kann man sie auch zu besonderen Zwecken, z. B. wenn der Refractions-Einfluss auf Kreismikrometerbeobachtungen berechnet werden soll, mit Interpolation gebrauchen, was immer noch bequem genug geht.

Bei ihrer Berechnung sind folgende Formeln zu Grunde gelegt, in denen \(t\) den Stundenwinkel, \(\varphi\) die Polhöhe bezeichnet.
\begin{flalign*}
&\text{1)} & \sin\varphi\,.\,\mathrm{tg}\,t &= \mathrm{tg}\,A &&\\
&\text{2)} & \mathrm{cotg}\,\varphi\,.\cos t &= \mathrm{tg}\,B &&\\
&\text{3)} & \sin B\,.\,\mathrm{tg}\,t &= \mathrm{cotg}\,\varphi\,.\sin A=E. &&
\end{flalign*}
Man berechnet durch die Formeln (1) und (2) die Winkel \(A\) und \(B\), dann aus \textls[120]{einer} der beiden Formeln (3) \(E\), wo dann, indem man
\[
E=\mathrm{tg}\,\theta
\]
\noindent setzt
\[
\begin{gathered}
C=\sin\theta\\
D=\cos\theta
\end{gathered}
\]
\noindent wird.

Der Gebrauch dieser Tafel ist folgender: Man rechnet Azimuth und Stundenwinkel vom Südpunkte aus nach der Seite hin, wo der Stern steht. Beide können also nicht über \(180^0\) wachsen. Bezeichnet man dann die Declination mit \(\delta\), die Höhe mit \(h\), so ist
\begin{flalign*}
&\text{1)} & C\,.\,\mathrm{tg}\,(B+\delta) &= \mathrm{tg}\,u\qquad\qquad\text{Azimuth}\;=A+u &&\\
&\text{2)} & D\,.\sin(B+\delta) &= \sin h. &&
\end{flalign*}
Auf einem so kurzen und bequemen Wege lässt sich das, was man gewöhnlich sucht, aus dieser Tafel finden. Ist die Höhe sehr gross, was aber bei dem Gebrauche selten vorkommt, so erhält man sie schärfer aus
\begin{flalign*}
&\text{3)} & \frac{\sin u}{E} &= \mathrm{tg}\,h. &&
\end{flalign*}
\noindent Für den parallaktischen Winkel \((=p)\) hat man
\begin{flalign*}
&\text{4)} & \frac{E}{\cos(B+\delta)} &= \mathrm{tg}\,p. &&
\end{flalign*}
\noindent Wenn man (wie bei Refractionsrechnungen) das Azimuth \textls[120]{nicht} nöthig hat, wohl aber \(p\), also die Formel (1) ausfällt, so kann man zur schärferen Be\HistoricalHead{360}{L}{SPHÄRISCHE UND PRAKTISCHE ASTRONOMIE.\ \ VERÖFFENTLICHUNGEN.}\SourceLeaf{365}rechnung von \(h\) auch

\noindent\hspace*{2em}5)\hfill\(\cos p\,.\,\mathrm{tg}\,(B+\delta)=\mathrm{tg}\,h\)\hfill\null

\noindent anwenden.

Für die Werthe von \(t\) über 6 Stunden hinaus hat man nur zu beobachten, dass wie zu
\begin{center}
\begin{tabular}{r@{\quad}l@{\ }l@{\ }l@{\ }l@{\ }l}
\(t<6^{\mathrm{h}}\) gehören: & \(A\), & \(B\), & \(C\), & \(D\), & \(E\)\\
zu \(12^{\mathrm{h}}-t\) gehören wird: & \(180^0-A\), & \(-B\), & \(C\), & \(D\), & \(E\),
\end{tabular}
\end{center}
\noindent d.\ i. statt \(A\) nimmt man das Complement zu \(180^0\), \(B\) setzt man nur negativ, und \(C\), \(D\), \(E\) bleiben ungeändert.

Ebenso leicht kann man vermittelst dieser Tafel die umgekehrte Aufgabe auflösen, wenn Azimuth und Höhe gegeben sind, und Stundenwinkel und Declination gesucht werden. Das Argument ist dann nicht wie vorher der Stundenwinkel, sondern das in \textls[120]{Zeit verwandelte Azimuth}. Mit diesem Argumente nimmt man, wie vorher, \(A\), \(B\), \(\log C\), \(\log D\), \(\log E\). Dann ist
\begin{alignat*}{2}
C\,.\,\mathrm{tg}\,(h-B)&=\mathrm{tg}\,u &\qquad\qquad\qquad t&=A-u\\
D\,.\,\sin\,(h-B)&=\sin\delta &&
\end{alignat*}
\noindent oder für sehr grosse Declinationen
\[
\frac{\sin u}{E}=\mathrm{tg}\,\delta.
\]
\noindent [Folgt die Tafel für die Polhöhe von Altona\begingroup\GaussNewcommand{\thefootnote}{*)}\footnotemark\GaussNewcommand{\thefootnote}{[*)}\footnotetext{Im Nachlass (Lb 1) befindet sich eine ebensolche Tafel für die Polhöhe von Göttingen.]}\endgroup.]\}

\bigskip\par\endgroup

%% ---- begin parts/verschiedenes_2_365b_367.tex (inlined; the line after its last line continues the line that input it)
\begingroup\setlength{\emergencystretch}{3em}\tolerance=1000
\par\Needspace{11\baselineskip}\hypertarget{orig-native-365b}{}\HistoricalHead{360}{L}{SPHÄRISCHE UND PRAKTISCHE ASTRONOMIE.\ \ VERÖFFENTLICHUNGEN.}
\begin{center}
[2.]

\textls[120]{Methode die Breite aus dem Mittel mehrerer von der Culmination entfernten Zenithdistanzen eines Sterns zu finden.}

(Mittheilung des Herrn Hofraths \textsc{Gauss}.)
\end{center}\nopagebreak[4]

1) Man nimmt das Mittel der Uhrzeiten der Reihe, und zieht (ohne Rücksicht auf das Zeichen) jede einzelne Uhrzeit davon ab. So erhält man die Differenzen
\[
{}^{1}\tau,\ {}^{2}\tau,\ {}^{3}\tau,\ \ldots\ {}^{n}\tau
\]
\noindent wo \(n\) die Anzahl der Beobachtungen ist.
\par\Needspace{4\baselineskip}\SourceLeaf{366}\HistoricalHead{361}{R}{HÜLFSTAFELN.}\HistoricalFoot{XI1.}{46}
\noindent 2) Mit diesen \(\tau\) nimmt man die Zahlen \(m\left[=\frac{2\sin\frac12\tau^2}{\sin1^{\prime\prime}}\right]\) aus der Tafel pag. 39 [\begingroup\GaussNewcommand{\thefootnote}{*)}\footnotemark\GaussNewcommand{\thefootnote}{[*)}\footnotetext{Auf dieser und den folgenden Seiten der \textsc{Warnstorff}schen Hülfstafeln sind die Grössen \(\frac{2\sin\frac12t^2}{\sin1^{\prime\prime}}\) und \(\frac{2\sin\frac12t^4}{\sin1^{\prime\prime}}\) gegeben.]}\endgroup]
\begin{center}mit \({}^1\tau,\ {}^2\tau,\ {}^3\tau,\ \ldots\ {}^n\tau\)\\
die Zahl \({}^1m,\ {}^2m,\ {}^3m,\ \ldots\ {}^nm.\)\end{center}
\noindent Dann ist
\[
\frac{1}{n}\,({}^1m+{}^2m+{}^3m+\cdots+{}^nm)=M.
\]
3) Wird ein Stern beobachtet und bedeutet \(v\) die tägliche Voreilung der Uhr vor Sternzeit (retardirt die Uhr, so nimmt man \(v\) negativ), so sucht man mit
\[
\left(1-\frac{2v}{86\,400+v}\right)M
\]
\noindent aus den Zahlen \(m\) der Tafel pag. 39 das dazu gehörige Argument \(=T\).

4) Man verwandelt das Mittel der Uhrzeiten der Reihe in Sternzeit \((=S)\), dann ist, wenn \(A\) die gerade Aufsteigung des Sterns bedeutet
\[
\begin{gathered}
S-(A+T)=t\\
S-(A-T)=t'.
\end{gathered}
\]
5) Man berechne darauf mit \(t,\ t'\) und der angenommenen Breite \((=\varphi)\) die Zenithdistanzen \(z,\ z'\) aus den Formeln
\[
\begin{aligned}
\mathrm{tg}\,\theta&=\cos t\,.\,\mathrm{cotg}\,\delta, &\qquad \mathrm{tg}\,\theta'&=\cos t'\,.\,\mathrm{cotg}\,\delta,\\
\cos z&=\frac{\sin\delta}{\cos\theta}\cdot\sin\,(\varphi+\theta), &\qquad \cos z'&=\frac{\sin\delta}{\cos\theta'}\cdot\sin\,(\varphi+\theta').
\end{aligned}
\]
Bedeutet nun \(Z\) das Mittel der beobachteten Zenithdistanzen (\(+\) Refraction), so ist bei Beobachtungen des Nordsterns, wenn die angenommene Breite auf ein paar Sekunden richtig war, die Verbesserung der angenommenen Breite, welche die beobachteten Zenithdistanzen geben, geradezu
\[
d\varphi=\tfrac12\,(z+z')-Z.
\]
6) Entfernt die angenommene Breite bei Beobachtungen des Nordsterns sich weiter von der aus den Beobachtungen abgeleiteten, so muss man, wie überhaupt bei Sternen, die weiter vom Pol abstehen, mit Logarithmen von 5 Decimalstellen die Grössen \(A,\ B\) berechnen:\SourceLeaf{367}\HistoricalHead{362}{L}{SPHÄRISCHE UND PRAKTISCHE ASTRONOMIE. VERÖFFENTLICHUNGEN.}
\[
A=\frac{\sin\delta}{\cos\theta}\,\frac{\cos(\varphi+\theta)}{\sin z},\qquad B=\frac{\sin\delta}{\cos\theta'}\,\frac{\cos(\varphi+\theta')}{\sin z'},
\]
\noindent wo man \(\frac{\sin\delta}{\cos\theta}\), \(\frac{\sin\delta}{\cos\theta'}\) schon aus den vorigen Rechnungen hat, oder
\[
A=\mathrm{cotg}\,z\,.\,\mathrm{cotg}\,(\varphi+\theta),\qquad B=\mathrm{cotg}\,z'\,.\,\mathrm{cotg}\,(\varphi+\theta')
\]
\noindent oder endlich
\[
\tfrac{1}{2}\,(A+B)=\frac{\cos\varphi\,.\,\sin\delta}{\sin Z}-\frac{\sin\varphi\cos\delta}{\sin Z}\cos\tfrac{1}{2}\,(t+t').
\]
\noindent Dann ist
\[
d\varphi=\frac{\tfrac{1}{2}\,(z+z')-Z}{\tfrac{1}{2}\,(A+B)}.
\]
\noindent Bei der Sonne wäre
\begin{center}
\(v\) . . . Voreilung der Uhr vor wahrer Sonnenzeit.\\
\begin{tabular}{@{}l@{\quad}l@{}}
(Mittel der Uhrzeiten \(+\,T\)) & in wahre Zeit verwandelt \(=t\)\\
(Mittel der Uhrzeiten \(-\,T\)) & in wahre Zeit verwandelt \(=t'\).
\end{tabular}
\end{center}

\bigskip
\par\Needspace{7\baselineskip}\begin{center}BEMERKUNGEN ZU DEN NOTIZEN [1] UND [2].\end{center}\nopagebreak[4]
\begingroup\small
\textsc{Schumacher} hat eine grössere Reihe von »\textit{Hülfstafeln}« herausgegeben; nämlich

1) \textit{Hülfstafeln zu Zeit- und Breitenbestimmungen,} 1820, in denen die weiter unten abgedruckten »\textit{Tafeln zur Berechnung der Aberration, Präcession, Lunar- und Solarnutation}« von \textsc{Gauss} enthalten sind.

2) \textit{Sammlung von Hülfstafeln,} Heft I (1822), Heft II (1825). Das erste Heft enthält die Refraktionstafeln von \textsc{Gauss} (Werke VI, S. 185).

3) \textit{Astronomische Hülfstafeln für 1821 bis 1829} (9 Bände).

Die von \textsc{Warnstorff} im Jahre 1845 veranstaltete Tafelsammlung wird von ihm als eine neue Ausgabe der »\textit{Sammlung von Hülfstafeln, herausgegeben im Jahre 1822 von H. C. Schumacher}« bezeichnet. Der Verfasser sagt in der Vorrede: »Bei dieser Arbeit hat Herr Konferenzrat \textsc{Schumacher} mich mit Rat und Tat unterstützt. Nicht weniger verdankt die Sammlung der bereitwilligen Güte des Herrn Hofrat \textsc{Gauss}, von dem mehrere Mitteilungen herrühren, und der mir erlaubte, ihm das ganze Werk vor dem Drucke zur Durchsicht vorzulegen . . . . . . Diese zweite Ausgabe unterscheidet sich nach Inhalt und Form wesentlich von der früheren.«

In der Tat enthält die neue Ausgabe nicht die Refraktionstafeln von \textsc{Gauss}; dagegen findet man darin das vorstehend Abgedruckte, sowie die Werke VI, S. 166 abgedruckte »\textit{Tafel für die Mittagsverbesserung}« aus der Monatlichen Korrespondenz (April 1811), die \textit{Tafeln zur Höhenbestimmung aus Barometerbeobachtungen} (Werke IX, S. 456) aus dem Berliner Astronomischen Jahrbuch für 1818 und endlich die weiter unten unter »Varia« abgedruckte »\textit{Interpolationsmethode}«.

Im Briefwechsel zwischen \textsc{Gauss} und \textsc{Schumacher} ist in der Zeit von September 1844 bis Februar 1845 sehr häufig von der \textsc{Warnstorff}schen Ausgabe die Rede, indem \textsc{Schumacher} hierzu sehr weitgehend \textsc{Gauss}' Rat in Anspruch nahm.

\hfill\textsc{Brendel}.\par
\endgroup
\nopagebreak[4]\begin{center}\rule{.3\textwidth}{.4pt}\end{center}
\par\endgroup

%% ---- begin parts/verschiedenes_3_368_370a.tex (inlined; the line after its last line continues the line that input it)
\par\begingroup\setlength{\emergencystretch}{3em}\tolerance=1000
\par\Needspace{13\baselineskip}\SourceLeaf{368}\HistoricalHead{363}{R}{REDUCTION VON CIRCUMMERIDIANHÖHEN.}\HistoricalFoot{}{46*}
\medskip
\begin{center}[3.]\\[.3\baselineskip]{\large [ÜBER DIE REDUCTION VON CIRCUMMERIDIANHÖHEN.]}\end{center}\nopagebreak[4]
\noindent\rule{\textwidth}{.4pt}
\begin{center}\small [Handschriftliche Eintragung in \textsc{Gauss} Exemplar von \textsc{Bode}, \textit{Astronomisches Jahrbuch} für 1817.]\end{center}
\noindent\rule{\textwidth}{.4pt}
\begin{center}{\large [I.] \textls[120]{Einfachste Methode, die Reduction der Circummeridianhöhen in Reihen aufzulösen.}}\end{center}\nopagebreak[4]
\noindent\hspace*{\parindent}[\(\zeta=\) Zenithdistanz im Meridian,\\
\(\zeta+x=\)\hspace{4em}»\hspace{4em}, gehörig zum Stundenwinkel \(h\),]
\[
\cos(\zeta+x)=\cos\zeta-2\sin\tfrac{1}{2}h^2\,.\cos\varphi\,.\cos\delta=\cos\zeta-B.
\]
Es sei
\[
x=Bu'+BBu''+B^3u'''+\text{etc.},
\]
\noindent so wird, insofern man bloss \(B\) als veränderlich betrachtet,
\[
\frac{dx}{dB}=u'+2Bu''+3BBu'''+4B^3u^{\mathrm{IV}}+\text{etc.}
\]
\noindent Nun ist
\[
\frac{d\cos(\zeta+x)}{dB}=-\sin(\zeta+x)\cdot\frac{dx}{dB}=-1.
\]
\noindent Also
\[
\frac{dx}{dB}=\frac{1}{{\surd}(1-(\cos\zeta-B)^2)}=\frac{1}{\sin\zeta}\left(1+\frac{2\cos\zeta}{\sin\zeta^2}B-\frac{BB}{\sin\zeta^2}\right)^{-\frac{1}{2}}.
\]
\noindent [Die Entwicklung nach Potenzen von \(B\) gibt]
\[
\left[\frac{dx}{dB}\right]=\frac{1}{\sin\zeta}-\frac{\cos\zeta}{\sin\zeta^3}B+\left(\frac{1}{2\sin\zeta^3}+\frac{3\cos\zeta^2}{2\sin\zeta^5}\right)BB-\left(\frac{3\cos\zeta}{2\sin\zeta^5}+\frac{5\cos\zeta^3}{2\sin\zeta^7}\right)B^3
\]
\[
+\left(\frac{3}{8\sin\zeta^5}+\frac{15\cos\zeta^2}{4\sin\zeta^7}+\frac{35\cos\zeta^4}{8\sin\zeta^9}\right)B^4+\text{etc.}
\]
\[
\Bigg[+(-1)^n\,\frac{1.3.5\ldots(2n-1)}{1.2.3\ldots n}\Bigg\{\frac{\cos\zeta^n}{\sin\zeta^{n+1}}+\frac{n(n-1)}{2(2n-1)}\,\frac{\cos\zeta^{n-2}}{\sin\zeta^{n-1}}
\]
\[
\hspace*{10em}+\frac{n(n-1)(n-2)(n-3)}{2.4(2n-1)(2n-3)}\,\frac{\cos\zeta^{n-4}}{\sin\zeta^{n-3}}+\cdots\Bigg\}B^n+\cdots\Bigg].
\]
\par\Needspace{4\baselineskip}\SourceLeaf{369}\HistoricalHead{364}{L}{SPHÄRISCHE UND PRAKTISCHE ASTRONOMIE. NACHLASS.}
Folglich [, wenn man] \(\frac{B}{\sin\zeta}=C\) [setzt,]
{\small \begin{align*}
x={}&C-\tfrac{1}{2}\,\mathrm{cotg}\,\zeta\,.\,CC+(\tfrac{1}{2}\,\mathrm{cotg}\,\zeta^2+\tfrac{1}{6})\,C^3-(\tfrac{5}{8}\,\mathrm{cotg}\,\zeta^3+\tfrac{3}{8}\,\mathrm{cotg}\,\zeta)\,C^4\\
&+(\tfrac{7}{8}\,\mathrm{cotg}\,\zeta^4+\tfrac{3}{4}\,\mathrm{cotg}\,\zeta^2+\tfrac{3}{40})\,C^5-(\tfrac{21}{16}\,\mathrm{cotg}\,\zeta^5+\tfrac{35}{24}\,\mathrm{cotg}\,\zeta^3+\tfrac{5}{12}\,\mathrm{cotg}\,\zeta)\,C^6\\
&+(\tfrac{33}{16}\,\mathrm{cotg}\,\zeta^6+\tfrac{45}{16}\,\mathrm{cotg}\,\zeta^4+\tfrac{15}{16}\,\mathrm{cotg}\,\zeta^2+\tfrac{5}{112})\,C^7+\cdots\\
&-(-1)^n\,\frac{1.3.5\ldots(2n-3)}{1.2.3\ldots n}\Bigl(\mathrm{cotg}\,\zeta^{n-1}+\frac{(n-1)\,(n-2)}{2\,(2n-3)}\,\mathrm{cotg}\,\zeta^{n-3}\\
&\hspace{14em}+\frac{(n-1)\,(n-2)\,(n-3)\,(n-4)}{2\,.\,4\,(2n-3)\,(2n-5)}\,\mathrm{cotg}\,\zeta^{n-5}+\cdots\Bigr)\,C^n\pm\cdots
\end{align*}}
\begin{center}\rule{8em}{0.4pt}\end{center}

[II.] Allgemein [folgt aus der Gleichung
\[
\cos z=\sin\varphi\,\sin\delta+\cos\varphi\,\cos\delta\,\cos h
\]
\noindent wenn] \(\sin\tfrac{1}{2}\,\delta h=\eta\) und \(\Bigl[\frac{dz}{dh}=\Bigr]\,\frac{\cos\varphi\,\cos\delta\,\sin h}{\sin z}=M\) gesetzt [wird, durch Entwicklung nach Potenzen von \(\eta\):]
\begin{align*}
\delta z={}&M\delta h+(2M\,\mathrm{cotg}\,h-2MM\,\mathrm{cotg}\,z)\,\eta\eta\\
&+(-\tfrac{4}{3}M-4MM\,\mathrm{cotg}\,h\,\mathrm{cotg}\,z+\tfrac{4}{3}M^3(1+3\,\mathrm{cotg}\,z^2))\,\eta^3\\
&+(2MM\,\mathrm{cotg}\,z\,(1-\mathrm{cotg}\,h^2)+4\,M^3\,\mathrm{cotg}\,h\,(1+3\,\mathrm{cotg}\,z^2)\\
&\hspace{16em}-M^4\,\mathrm{cotg}\,z\,(6+10\,\mathrm{cotg}\,z^2))\,\eta^4+\cdots
\end{align*}
\begin{center}\rule{8em}{0.4pt}\end{center}

\begin{center}\rule{\linewidth}{0.4pt}\\[2pt]{\small [Handschriftliche Eintragung in \textsc{Gauss}' Exemplar von \textsc{Lalande}, \textit{Tables de Logarithmes}.]}\\[-4pt]\rule{\linewidth}{0.4pt}\end{center}\nopagebreak[4]

\noindent\hspace*{\parindent}\begin{tabular}{@{}l@{\qquad}r@{\enspace}l@{}}
[III.] & \(a\) & hauteur près la culmination\\
 & \(a+x\) & hauteur dans la culmination\\
 & \(\delta\) & déclinaison\\
 & \(\varphi\) & élévation du pole \(=90^0+\delta-a-x\)\\
 & [\(h\) & Stundenwinkel.
\end{tabular}

Bildet man die Differenz der beiden Gleichungen
\begin{align*}
\sin a&=\sin\varphi\,\sin\delta+\cos\varphi\,\cos\delta\,\cos h,\\
\sin(a+x)&=\sin\varphi\,\sin\delta+\cos\varphi\,\cos\delta,
\end{align*}
\noindent so wird]\SourceLeaf{370}\HistoricalHead{365}{R}{CIRCUMMERIDIANHÖHEN.\quad DAUER DER DÄMMERUNG.}
\[
\sin\tfrac{1}{2}x=\frac{\cos\delta\cos\varphi\sin\frac{1}{2}h^2}{\cos(a+\frac{1}{2}x)},
\]
\noindent[und setzt man] \(h\) en sec[ondes] de tems \(=n\),

\noindent[so folgt sehr genähert:]
\[
x=\frac{112{,}5\,n^2\cos\delta\cos\varphi}{206\,265^2\sin(\varphi-\delta)}\cdot\frac{\sqrt[3]{\sec\frac{1}{2}x}}{\sqrt[3]{\sec\frac{1}{2}h^2}}\cdot\frac{\sin(\varphi-\delta)}{\sin(\varphi-\delta+\frac{1}{2}x)}.
\]

\vspace{1.7\baselineskip}\par\endgroup

%% ---- begin parts/verschiedenes_4_370b_373.tex (inlined; the line after its last line continues the line that input it)
\begingroup\setlength{\emergencystretch}{3em}\tolerance=1000
\par\Needspace{11\baselineskip}\hypertarget{orig-native-370b}{}\HistoricalHead{365}{R}{CIRCUMMERIDIANHÖHEN.\quad DAUER DER DÄMMERUNG.}
\begin{center}
[4.]

\rule{.25\textwidth}{.4pt}\\
{\small [Einzelne Zettel, Lc 1.]}\\
\rule{.25\textwidth}{.4pt}
\end{center}\nopagebreak[4]

\begin{center}\textls[120]{Kleinste Zwischenzeit zwischen den Durchgängen durch zwei gegebene Almucantarats, rein analytisch.}\end{center}\nopagebreak[4]

Höhen \(a=A+\alpha\), \(a'=A-\alpha\)

Stundenwinkel \(h=H-\varepsilon\), \(h'=H+\varepsilon\)

Polhöhe \(\varphi\)

Declination \(\delta\).

[Es wird für eine gegebene Polhöhe \(\varphi\) die Declination \(\delta\) gesucht, für die die genannte Zwischenzeit \(h'-h=2\varepsilon\) möglichst klein ist.]
\begin{flalign*}
\text{1)}&& \sin a&=\sin\varphi\sin\delta+\cos\varphi\cos\delta\cos h&&\\
\text{2)}&& \sin a'&=\sin\varphi\sin\delta+\cos\varphi\cos\delta\cos h'&&
\end{flalign*}
\noindent Bedingung des Minimum \(\frac{d(h'-h)}{d\delta}=0\), oder \(\frac{dh}{d\delta}=\frac{dh'}{d\delta}\), also
\begin{flalign*}
\text{3)}&& \frac{\sin\varphi\cos\delta-\cos\varphi\sin\delta\cos h}{\sin h}&=\frac{\sin\varphi\cos\delta-\cos\varphi\sin\delta\cos h'}{\sin h'}.&&
\end{flalign*}

Es werde noch gesetzt
\begin{flalign*}
\text{4)}&& F\cos a&=\sin\varphi\cos\delta-\cos\varphi\sin\delta\cos h&&\\
\text{5)}&& G\cos a&=\hphantom{\sin\varphi\cos\delta-\cos\varphi\sin\delta\cos h}\llap{$\cos\varphi\sin h$}&&\\
\text{6)}&& F'\cos a'&=\sin\varphi\cos\delta-\cos\varphi\sin\delta\cos h'&&\\
\text{7)}&& G'\cos a'&=\hphantom{\sin\varphi\cos\delta-\cos\varphi\sin\delta\cos h'}\llap{$\cos\varphi\sin h'$}.&&
\end{flalign*}
\noindent Aus Quadrirung der Gleichungen 1), 4), 5) und Addirung folgt
\[
FF+GG=1,
\]
\par\Needspace{4\baselineskip}\SourceLeaf{371}\HistoricalHead{366}{L}{SHÄRISCHE UND PRAKTISCHE ASTRONOMIE. NACHLASS.}
\noindent und ebenso aus 2), 6), 7) wird
\[
F'F'+G'G'=1.
\]
\noindent Die Gleichung 3) ergibt \(\frac{F}{G}=\frac{F'}{G'}\). Hieraus folgt, dass entweder \(F'=F\), \(G'=G\) oder \(F'=-F\), \(G'=-G\) sein muss, was denn zwei verschiedene Arten, den Gleichungen 1), 2), 3) Genüge zu leisten, ergibt.

\begin{center}\textls[120]{Erste Auflösung}: \(F'=F\), \(G'=G\).\end{center}\nopagebreak[4]

Man bemerke zuerst, dass nach 5) und 7) die Grössen \(\sin h\), \(\sin h'\) gleiche Zeichen haben, oder die Durchgänge durch die beiden Almucantarats auf einer und derselben Seite des Meridians Statt finden müssen, insofern \(a\) und \(a'\) immer zwischen den Grenzen \(-90^0\) und \(+90^0\) liegen. Führt man jetzt in den Gleichungen 1), 2); 4), 6); 5), 7) anstatt \(a\), \(a'\), \(h\), \(h'\) die Grössen \(A\), \(\alpha\), \(H\), \(\varepsilon\) ein, so gibt die resp. Addition und Subtraction je zweier
\[
\begin{array}{@{}r@{\qquad}r@{\;=\;}l@{}}
\text{8)} & \sin A\cos\alpha & \sin\varphi\sin\delta+\cos\varphi\cos\delta\cos H\cos\varepsilon\\
\text{9)} & \cos A\sin\alpha & \phantom{\sin\varphi\sin\delta+{}}\cos\varphi\cos\delta\sin H\sin\varepsilon\\
\text{10)} & F\cos A\cos\alpha & \sin\varphi\cos\delta-\cos\varphi\sin\delta\cos H\cos\varepsilon\\
\text{11)} & F\sin A\sin\alpha & \phantom{\sin\varphi\cos\delta-{}}\cos\varphi\sin\delta\sin H\sin\varepsilon\\
\text{12)} & G\cos A\cos\alpha & \cos\varphi\sin H\cos\varepsilon\\
\text{13)} & G\sin A\sin\alpha & \cos\varphi\cos H\sin\varepsilon.
\end{array}
\]

Es folgt hieraus vermöge \(10)\times13)-11)\times12)\)
\[
\cos\varphi\sin\varphi\cos\delta\cos H\sin\varepsilon-\cos\varphi^2\sin\delta\cos\varepsilon\sin\varepsilon=0
\]
\noindent oder
\[
\begin{array}{@{}r@{\qquad}r@{\;=\;}l@{}}
\text{14)} & \tan\!\mathrm{g}\,\varphi\cos H & \tan\!\mathrm{g}\,\delta\cos\varepsilon.
\end{array}
\]
\noindent Aus \(9)^2+11)^2+13)^2\) folgt \(\sin\alpha^2=\cos\varphi^2\sin\varepsilon^2\) oder
\[
\begin{array}{@{}r@{\qquad}r@{\;=\;}l@{}}
\text{15)} & \sin\alpha & \pm\cos\varphi\sin\varepsilon,
\end{array}
\]
\noindent hiemit aus 9), 11), 12), 13)
\[
\begin{array}{@{}r@{\qquad}r@{\;=\;}l@{}}
\text{16)} & \cos\;A & \pm\cos\delta\sin H\\
\text{17)} & F\sin A & \pm\sin\delta\sin H\qquad\text{unnöthig}\\[1ex]
\text{18)} & G\cos\alpha & \pm\dfrac{\cos\varphi\cos\varepsilon}{\cos\delta}\\[2ex]
\text{19)} & G\sin A & \pm\cos H
\end{array}
\]
\par\Needspace{4\baselineskip}\SourceLeaf{372}\HistoricalHead{367}{R}{DAUER DER DÄMMERUNG.}
\noindent und aus 18), 19)
\begin{flalign*}
&\text{20)}&\cos\alpha\cos H\cos\delta&=\sin A\cos\varphi\cos\varepsilon&&
\end{flalign*}
\noindent und mit 14) verbunden
\begin{flalign*}
&\text{21)}&\cos\alpha\sin\delta&=\sin A\sin\varphi.&&
\end{flalign*}
\noindent Die Gleichungen 15), 16), 21) enthalten die Auflösung der Aufgabe [, indem \(\varepsilon\) aus 15), \(\delta\) aus 21) und sodann \(H\) aus 16) folgt, letzteres schärfer und eindeutig aus 14)].

\begin{center}\textls[120]{Zweite Auflösung}: \(F'=-F\), \(G'=-G\).\end{center}\nopagebreak[4]
Hier werden zufolge Gl[eichungen] 5) u[nd] 7) die Durchgänge auf entgegengesetzten Seiten des Meridians liegen. Die Gleichungen 1), 2), 4)—7) erhalten hier folgende Gestalt
\begin{flalign*}
&\text{22)}&\sin A\cos\alpha&=\phantom{-}\sin\varphi\sin\delta+\cos\varphi\cos\delta\cos H\cos\varepsilon&&\\
&\text{23)}&\cos A\sin\alpha&=\hphantom{-\sin\varphi\sin\delta+{}}\cos\varphi\cos\delta\sin H\sin\varepsilon&&\\
&\text{24)}&F\sin A\sin\alpha&=-\sin\varphi\cos\delta+\cos\varphi\sin\delta\cos H\cos\varepsilon&&\\
&\text{25)}&F\cos A\cos\alpha&=\hphantom{-\sin\varphi\cos\delta}-\cos\varphi\sin\delta\sin H\sin\varepsilon&&\\
&\text{26)}&G\sin A\sin\alpha&=\hphantom{-\sin\varphi\cos\delta}-\cos\varphi\sin H\cos\varepsilon&&\\
&\text{27)}&G\cos A\cos\alpha&=\hphantom{-\sin\varphi\cos\delta}-\cos\varphi\cos H\sin\varepsilon.&&
\end{flalign*}
Hienach vermöge 24)~\(\times\)~27)~\(-\)~25)~\(\times\)~26)
\[
0=\cos\varphi\sin\varphi\cos\delta\cos H\sin\varepsilon-\cos\varphi^2\sin\delta\cos\varepsilon\sin\varepsilon
\]
\noindent oder
\begin{flalign*}
&\text{27[a])}&\operatorname{tang}\varphi\cos H&=\operatorname{tang}\delta\cos\varepsilon.&&
\end{flalign*}
Ferner aus 23)\(^2+{}\)25)\(^2+{}\)27)\(^2\): \(\cos A^2=\cos\varphi^2\sin\varepsilon^2\) oder
\begin{flalign*}
&\text{28)}&\cos A&=\pm\cos\varphi\sin\varepsilon&&
\end{flalign*}
\noindent und durch Verbindung mit 23), 25), 27):
\begin{flalign*}
&\text{29)}&\sin\alpha&=\pm\cos\delta\sin H&&\\
&\text{30)}&F\cos\alpha&=\pm\sin\delta\sin H&&\\
&\text{31)}&G\cos\alpha&=\pm\cos H&&\\
&\text{32)}&G\sin A&=\pm\tfrac{\cos\varphi\cos\varepsilon}{\cos\delta}.&&
\end{flalign*}
\noindent Dann aus 31) u[nd] 32)
\par\Needspace{4\baselineskip}\SourceLeaf{373}\HistoricalHead{368}{L}{SPHÄRISCHE UND PRAKTISCHE ASTRONOMIE. NACHLASS.}
\noindent\hspace*{\parindent}33)\hfill\(\cos\alpha\cos\varphi\cos\varepsilon=\sin A\cos H\cos\delta\)\hfill\mbox{}

\noindent und mit 27[a]) verbunden:

\noindent\hspace*{\parindent}34)\hfill\(\cos\alpha\sin\varphi=\sin A\sin\delta\)\hfill\mbox{}

\noindent wo 28), 29) u[nd] 34) alles zur Auflösung gehörige enthalten.

Übrigens müssen für die erste Auflösung in 15)—19) entweder bloss die obern oder bloss die untern [Vorzeichen] gewählt werden, und ebenso für die zweite Auflösung in den Gleichungen 28)—32).

\begin{center}\rule{4.5em}{0.4pt}\end{center}

Durch geometrische Betrachtungen erhält man die Auflösung am zierlichsten, wenn man die Construction auf einer Himmelskugel vornimmt, auf der die Sterne fest sind, das Zenith beweglich. Anstatt der vorgeschriebenen Höhen \(a\), \(a'\) gebraucht man lieber die Zenithdistanzen \(90^0-a=t\), \(90^0-a'=t'\). Man betrachte auf jener Kugelfläche das Viereck, wo \(PZ=PZ'=90^0-\varphi\), \(SZ=t\), \(SZ'=t'\). Bei diesen vorgeschriebenen Grössen der Seiten kann das

\begin{center}
\GaussFigure{o-045}{\begin{tikzpicture}[scale=0.8,line width=1.1pt]
% left figure
\coordinate (P1) at (3.78,3.25);
\coordinate (Z1) at (2.0,0.6);
\coordinate (Za) at (6.5,1.6);
\coordinate (S1) at (4.9,2.25);
\draw (Z1) to[bend left=15] (P1);
\draw (P1) to[bend left=18] (Za);
\draw (Z1) to[bend left=15] (S1);
\draw (S1) to[bend left=10] (Za);
\node[above] at (P1) {\(P\)};
\node[below] at (Z1) {\(Z\)};
\node[below right] at (Za) {\(Z'\)};
\node[below] at (S1) {\(S\)};
% right figure
\coordinate (P2) at (11.5,3.25);
\coordinate (Z2) at (10.15,0.45);
\coordinate (Zb) at (12.4,0.4);
\coordinate (S2) at (13.6,1.05);
\draw (Z2) to[bend left=15] (P2);
\draw (P2) to[bend left=18] (Zb);
\draw (Z2) to[bend left=15] (S2);
\draw (S2) to[bend right=5] (Zb);
\node[above] at (P2) {\(P\)};
\node[below] at (Z2) {\(Z\)};
\node[below] at (Zb) {\(Z'\)};
\node[right] at (S2) {\(S\)};
\end{tikzpicture}}
\end{center}

\noindent Viereck durch Verschiebung unendlich viele verschiedene Gestalten annehmen, so jedoch, dass \(ZZ'\) nicht grösser als \(t+t'\) und nicht kleiner als \(t-t'\) werden kann. Zugleich kann aber \(ZZ'\) nicht grösser als \(2\,(90^0-\varphi)\) werden. Ist \(t+t'<2\,(90^0-\varphi)\), so sind beide Formen (\(ZZ'=t-t'\) und \(ZZ'=t+t'\)) möglich, und die dabei Statt findenden Werthe des Winkels \(P\) geben die kleinste und die grösste Dauer des Überganges von \(t\) zu \(t'\); im entgegengesetzten Fall findet bloss ein Minimum, kein Maximum Statt; nämlich \(P\) kann dann den Werth \(180^0\) erreichen und bei weiterer Formänderung des Vierecks in überstumpfe Werthe übergehen.
\par\endgroup

%% ---- begin parts/verschiedenes_5_374_375.tex (inlined; the line after its last line continues the line that input it)
\par\begingroup\setlength{\emergencystretch}{3em}\tolerance=1000
\par\Needspace{10\baselineskip}\SourceLeaf{374}\HistoricalHead{369}{R}{DAUER DER DÄMMERUNG.}\HistoricalFoot{XI1.}{47}
\begin{center}
[5.]\\[8pt]
\rule{.27\textwidth}{.4pt}\\[2pt]
{\small [Einzelne Zettel, Lc 1.]}\\[-4pt]
\rule{.27\textwidth}{.4pt}
\end{center}\nopagebreak[4]
\begin{center}\textls[120]{Dämmerung [bei] südl[icher] Decl[ination]} \(=\delta\), \textls[120]{[deren] Dauer der Äquinoctialdämmerung} [\(\lambda\)] \textls[120]{gleich [ist].}\quad \(D\) [\(=\)] \textls[120]{Tiefe unter dem Horiz[ont beim Aufhören der Dämmerung,} \(t=\) \textls[120]{Stundenwinkel beim Untergang.}]\end{center}\nopagebreak[4]

\noindent\hspace*{2em}\makebox[3em][l]{1)}\hfill\(\sin D=\sin\varphi\sin\delta-\cos\varphi\cos\delta\cos(t+\lambda),\)\hfill\null

\noindent\hspace*{2em}\makebox[3em][l]{2)}\hfill\(\sin D=\cos\varphi\sin\lambda\)\hfill\null

\noindent[für das Äquinoctium, wo \(\delta=0\), \(t=90^0\)]

\noindent\hspace*{2em}\makebox[3em][l]{3)}\hfill\(0=\sin\varphi\sin\delta-\cos\varphi\cos\delta\cos t.\)\hfill\null

\noindent\hspace*{4em}Aus 1) u[nd] 2):

\noindent\hspace*{2em}\makebox[3em][l]{[3 a]}\hfill\(\sin\lambda=\operatorname{tang}\varphi\sin\delta-\cos\delta\cos t\cos\lambda+\cos\delta\sin t\sin\lambda.\)\hfill\null

\noindent\hspace*{4em}[Aus] 1), 2), 3):

\noindent\hspace*{2em}\makebox[3em][l]{[3 b]}\hfill\(\sin\lambda=\cos\delta\cos t\,.\,(1-\cos\lambda)+\cos\delta\sin t\sin\lambda.\)\hfill\null

\noindent[Aus den beiden letzten Gleichungen folgt
\[
0=\operatorname{tang}\varphi\sin\delta-\cos\delta\cos t
\]
\noindent und aus 3 b)
\[
1=\cos\delta\cos t\operatorname{tang}\tfrac{1}{2}\lambda+\cos\delta\sin t.]
\]
\noindent Also

\noindent\hspace*{2em}\makebox[3em][l]{4)}\hfill\(1=\operatorname{tang}\varphi\sin\delta\operatorname{tang}\tfrac{1}{2}\lambda+\cos\delta\sin t\)\hfill\null

\noindent oder quadrirt
\[
1-2\operatorname{tang}\varphi\sin\delta\operatorname{tang}\tfrac{1}{2}\lambda+\operatorname{tang}\varphi^2\sin\delta^2\operatorname{tang}\tfrac{1}{2}\lambda^2=\cos\delta^2-\operatorname{tang}\varphi^2\sin\delta^2
\]
\noindent und
\[
\sin\delta=\frac{2\operatorname{tang}\varphi\operatorname{tang}\tfrac{1}{2}\lambda}{1+\operatorname{tang}\varphi^2+\operatorname{tang}\varphi^2\operatorname{tang}\tfrac{1}{2}\lambda^2}=\frac{2\cos\varphi\sin\varphi\operatorname{tang}\tfrac{1}{2}\lambda}{1+\sin\varphi^2\operatorname{tang}\tfrac{1}{2}\lambda^2}
\]
\noindent oder
\[
\sin\varphi\operatorname{tang}\tfrac{1}{2}\lambda=\operatorname{tang}w
\]
\noindent gesetzt, [wo \(\lambda\) aus 2) bestimmt werden kann]:
\[
\sin\delta=\frac{2\cos\varphi\operatorname{tang}w}{1+\operatorname{tang}w^2}=\cos\varphi\sin2w.
\]
\begin{center}Q. E. D.\end{center}
\par\Needspace{10\baselineskip}\SourceLeaf{375}\HistoricalHead{370}{L}{SPHÄRISCHE UND PRAKTISCHE ASTRONOMIE. BRIEFWECHSEL.}
\begin{center}BEMERKUNGEN.\end{center}\nopagebreak[4]
Die Zettel, aus denen die beiden vorstehenden Notizen entnommen sind, fanden sich in \textsc{Gauss}' Exemplar von \textsc{Fontana}, \textit{Disquisitiones physico-mathematicae} vor; sie sind jetzt im Nachlass unter Lc 1 eingeordnet. \textsc{Fontana} löst in einem Kapitel das Problem der kürzesten Dämmerung, das \textsc{Gauss} in der Notiz [4] behandelt. Mit diesem, wie mit dem in der Notiz [5] gelösten Problem, hatten sich damals ausser \textsc{Nonius}, dessen Namen und Formeln \textsc{Gauss} auf einem der Zettel angibt, auch andere beschäftigt; vgl. Berliner astronomisches Jahrbuch für 1783, Seite 94 und Connaissance des Temps pour l'an 1818, Seite 382.

Die Dauer der kürzesten Dämmerung ergibt sich aus der ersten Notiz, wenn man diese auf die Sonne bezieht. Für kleine südliche Deklinationen der Sonne ist die Dämmerung kürzer als die des Aequinoktiums und erreicht ein Minimum; bei weiterer Abnahme der Deklination nimmt sie wieder zu, wird der Aequinoktialdämmerung gleich und übersteigt sie.

Für Göttingen (\(\varphi=51^0{,}530\)) findet man für die kürzeste Dämmerung wenn man \(\mathrm{A}-\alpha=-18^0\) annimmt, \(2\varepsilon=1^{\mathrm{h}}56^{\mathrm{m}}{,}5\), \(H=6^{\mathrm{h}}22^{\mathrm{m}}{,}1\) und \(\delta=-7^0{,}12\), und für die Deklination, bei der die Dämmerungsdauer derjenigen der Aequinoktien (nämlich \(1^{\mathrm{h}}59^{\mathrm{m}}{,}1\)) gleich ist, \(\delta=-14^0{,}38\).
\nopagebreak[4]\begin{flushright}\textsc{Brendel}.\end{flushright}
\nopagebreak[4]\begin{center}\rule{.3\textwidth}{.4pt}\end{center}
\par\endgroup

%% ---- begin parts/verschiedenes_6_376_378.tex (inlined; the line after its last line continues the line that input it)
\par\begingroup\setlength{\emergencystretch}{3em}\tolerance=1000
\par\Needspace{13\baselineskip}\SourceLeaf{376}\HistoricalHead{371}{R}{MONDFINSTERNISSE.}\HistoricalFoot{}{47*}
\medskip
\begin{center}[6.]\\[2pt]{\large [ÜBER DIE BERECHNUNG VON MONDFINSTERNISSEN.]}\\[6pt]\textsc{Gauss} an \textsc{Gerling} [ohne Datum.]\end{center}\nopagebreak[4]

Die Auflösung der Aufgabe, den Anfang und das Ende der [Mond-]Finsterniss auf der Erde mit Rücksicht auf die sphäroidische Gestalt der letztern zu bestimmen, ist nicht ganz richtig[\begingroup\GaussNewcommand{\thefootnote}{*)}\footnotemark\GaussNewcommand{\thefootnote}{[*)}\footnotetext{Der Zweck des Briefes ergibt sich aus dessen Schlussworten, die lauten:] »Sonst habe ich nichts erhebliches bei Ihrem Vortrage zu erinnern gefunden. Ihr M[anuskri]pt will ich morgen Hrn. \textsc{Enke} mitgeben.«}\endgroup]. Offenbar müssen beim ersten Anfang der Finsterniss der Kreis, der die Projection des Mondes ist, und die Ellipse, die die Projection der Erde ist, einander berühren; aber dieser Berührungspunkt und die Mittelpunkte des Kreises und der Ellipse liegen nun nicht mehr in Einer geraden Linie, wie Sie doch auch bei der sphäroidischen Erde angenommen haben. Die einfachste vollkommen strenge Auflösung für diesen Fall scheint mir etwa auf folgende Art geführt werden zu müssen:

Es sei

\noindent\hangindent=4.5em\hangafter=1\makebox[4.5em][r]{\(\delta\) \dots\ }Halbmesser des Mondes,

\noindent\hangindent=4.5em\hangafter=1\makebox[4.5em][r]{\(\xi\), \(\eta\) \dots\ }Coordinaten des Mittelpunktes des Mondes beim Anfang oder Ende der Finsterniss,

\noindent\hangindent=4.5em\hangafter=1\makebox[4.5em][r]{\(x, y\) \dots\ }die Coordinaten desjenigen Punktes der Projection des Erdumfangs, wo die Berührung geschieht,

\noindent\hangindent=4.5em\hangafter=1\makebox[4.5em][r]{\(a\), \(b\) \dots\ }die halben Axen der Projection des Erdsphäroids,

\noindent so hat man

\noindent\hspace*{2em}1)\hfill\(\frac{xx}{aa}+\frac{yy}{bb}=1\)\hfill\hbox{}

\noindent\hspace*{2em}2)\hfill\((\xi-x)^2+(\eta-y)^2=\delta\delta\)\hfill\hbox{}

\noindent\hspace*{2em}3)\hfill\((\xi-x)\,dx+(\eta-y)\,dy=0.\)\hfill\hbox{}
\par\Needspace{4\baselineskip}\SourceLeaf{377}\HistoricalHead{372}{L}{SPHÄRISCHE UND PRAKTISCHE ASTRONOMIE. BRIEFWECHSEL.}
\noindent Diese dritte Gleichung folgt aus der Bedingung der Berührung, vermöge welcher unter allen Punkten des Umfangs der Erdellipse derjenige, dessen Coordinaten \(x, y\) sind, das kleinste \(\delta\) in Beziehung auf den als bestimmt anzusehenden Punkt, dessen Coordinaten \(\xi, \eta\) sind, geben muss; 3) ist also aus der Differentiation von 2) gefunden, indem bloss \(x\) u[nd] \(y\) als veränderlich betrachtet werden. --- Die Differentiation von 1) gibt
\begin{flalign*}
&\text{4)} && \frac{x\,dx}{aa}+\frac{y\,dy}{bb}=0, &&
\end{flalign*}
\noindent und aus der Verbindung von 3) u[nd] 4)
\begin{flalign*}
&\text{5)} && aay\,(\xi-x)=bbx(\eta-y). &&
\end{flalign*}
\noindent Man setze, um 2) Genüge zu thun,
\begin{flalign*}
&\text{6)} && \xi-x=\delta\cos\psi &&\\
&\text{7)} && \eta-y=\delta\sin\psi, &&
\end{flalign*}
\noindent so wird 5):
\begin{flalign*}
&\text{8)} && \frac{aay}{bbx}=\mathrm{tg}\,\psi &&
\end{flalign*}
\noindent und folglich, wenn man \(x\) u[nd] \(y\) aus 1) u[nd] 8) bestimmt, aus 6) u[nd] 7):
\begin{flalign*}
&\text{9)} && \xi=\left\{\frac{aa}{\sqrt{(aa\cos\psi^2+bb\sin\psi^2)}}+\delta\right\}\cos\psi &&\\
&\text{10)} && \eta=\left\{\frac{bb}{\sqrt{(aa\cos\psi^2+bb\sin\psi^2)}}+\delta\right\}\sin\psi. &&
\end{flalign*}
Da nun \(\xi\) u[nd] \(\eta\) Functionen von der Zeit \(t\) sind, so hat man zwei Gleichungen zwischen \(t\) und \(\psi\), aus denen beide Grössen bestimmt werden müssen. Die indirecte Methode wird dazu am bequemsten sein. Um also erst genäherte Werthe zu erhalten, darf man \(b=a\) und den Weg des Mondes geradlinig und der Zeit proportional beschrieben ansehen. \(\xi\) u[nd] \(\eta\) haben also die Form

\noindent\(\left.\begin{array}{@{}l@{}}\xi\;=A+Bt\\ \eta=C+Dt\end{array}\right\}\)\ \parbox[c]{0.76\linewidth}{wo man auch der Bequemlichkeit wegen \(A=0\) setzen kann,\\ wenn man die Zeit vom Augenblick der \Conjunction{} in AR zählt,}

\noindent also \(D\xi-B\eta=DA-BC\) oder
\[
D(a+\delta)\cos\psi-B(a+\delta)\sin\psi=DA-BC,
\]
\noindent woraus \(\psi\) leicht folgt, und damit auch \(t\). Nachdem die genäherten Werthe gefunden sind, darf man, wenigstens innerhalb der kleinen Zwischenzeit zwischen \HistoricalHead{373}{R}{MONDFINSTERNISSE.}\SourceLeaf{378}diesen genäherten Zeitmomenten u[nd] den wahren, \(\xi\) u[nd] \(\eta\) linearisch durch \(t\) bestimmt oder in der Form \(\xi=A'+B't\), \(\eta=C'+D't\) enthalten ansehen. Hier thut man nun besser, \(t\) von der Zeit der genäherten Zeitmomente des Anfangs u[nd] Endes (versteht sich, dass \textls[120]{für jedes} eine eigne Rechnung geführt werden muss) an zu zählen, wo also \(A'\) u[nd] \(C'\) den ersten genäherten Werthen von \(\xi\) u[nd] \(\eta\) gleich sind und \(B'\), \(D'\) durch Interpolation oder auf andere Weise leicht mit äusserster Schärfe gefunden werden.

Wenn man dann für \(\xi\) u[nd] \(\eta\) ihre Werthe aus 9) u[nd] 10) in der Gleichung \(D'\xi-B'\eta=D'A'-B'C'\) substituirt, so erhält man eine Gleichung, in der bloss \(\psi\) unbekannt, und also aus ihr durch leichte Rechnung gefunden werden kann. Aus \(\psi\) folgt dann leicht Polhöhe, Stundenwinkel, \(\xi\) und \(t\), und aus \(t\) u[nd] Stundenwinkel die Länge des Orts\begingroup\GaussNewcommand{\thefootnote}{*)}\footnote{Offenbar bezeichnet \(\psi\) die Richtung der geraden Linie vom Berührungsp[un]kt bis zum M[ittelpun]kt des \MoonSign; und die Richtung der geraden Linie vom M[ittelpun]kt der Erde bis zum Berührungsp[un]kte hat zur Tangente \(\frac{y}{x}\), jener Winkel aber \(\frac{aay}{bbx}\).}\endgroup. . . .

\nopagebreak[4]\begin{center}\rule{1.6in}{0.4pt}\end{center}
\par\endgroup

%% ---- begin parts/verschiedenes_7_379_383.tex (inlined; the line after its last line continues the line that input it)
\par\begingroup\setlength{\emergencystretch}{3em}\tolerance=1000
\par\Needspace{13\baselineskip}\SourceLeaf{379}\HistoricalHead{374}{L}{SPHÄRISCHE UND PRAKTISCHE ASTRONOMIE. NACHLASS.}
\medskip
\begin{center}
{[}7.{]}\\[2pt]
{\large {[}LÄNGENBESTIMMUNG AUS STERNBEDECKUNGEN.{]}}\\[6pt]
\rule{.32\textwidth}{.4pt}\\[-2pt]
{\small {[}Aus Handbuch Be ({\scriptsize 19}), Seite {\scriptsize 71}.{]}}\\[-6pt]
\rule{.32\textwidth}{.4pt}
\end{center}

\begin{center}
Bedeckung des Aldebaran 1812 Oct. 22.\\[4pt]
Aus der Connaissance des tems.
\end{center}

\begin{center}\small\setlength{\tabcolsep}{2pt}
\begin{tabular}{r@{\,}r@{\;}r|l@{\,}r@{\;}r|l@{\,}r@{\;}r|l@{\,}r@{\;}r|l@{\,}r@{\;}r|c|c}
\multicolumn{3}{c|}{W[ahre] Z.} & \multicolumn{3}{c|}{St[ern]. Z.} & \multicolumn{3}{c|}{Stund. W.} & \multicolumn{3}{c|}{Länge des\,\MoonSign} & \multicolumn{3}{c|}{Breite des \MoonSign} & Aeq.\,H.\,Par[allaxe] & Halbm[esser]\\
\(10^{\mathrm{h}}\) & \(40^{\mathrm{m}}\) & \(0^{\mathrm{s}}\) & \(0^{\mathrm{h}}\) & \(29^{\mathrm{m}}\) & \(15\overset{\mathrm{s}}{,}1\) & \(20^{\mathrm{h}}\) & \(4^{\mathrm{m}}\) & \(3\overset{\mathrm{s}}{,}3\) & \(65^0\) & \(47'\) & \(27\overset{\prime\prime}{,}9\) & \(-\,5^0\) & \(0'\) & \(17\overset{\prime\prime}{,}3\) & \(3622\overset{\prime\prime}{,}56\) & \\
12 & 40 & 0 & 2 & 29 & 34,1 & 22 & 4 & 22,3 & 67 & 1 & 23,3 & \(-\,4\) & 59 & 12,5 & 3618,72 & \(993\overset{\prime\prime}{,}7\)\\
14 & 40 & 0 & 4 & 29 & 53,1 & 24 & 4 & 41,3 & 68 & 15 & 8,3 & \(-\,4\) & 57 & 59,6 & 3614,89 & \\
\end{tabular}
\end{center}

\begin{center}
\begin{tabular}{r@{\ }l@{\qquad}l@{\ \ }l@{\qquad}l@{\ \ }l}
Aldebaran :\ \ AR & \(=66^0\,17'\,56\overset{\prime\prime}{,}7\) & Länge & \(67^0\,10'\,28\overset{\prime\prime}{,}2\) & Obl. Ecl. & \(23^0\,27'\,42\overset{\prime\prime}{,}4\)\\
D & \(=16\quad\ 7\ \,20,7\) & Breite & \(-\,5\ \,28\ \,45,5\) & {[}\(p=\){]} & \(\phantom{0}9\ \,15\quad 5,9\)
\end{tabular}
\end{center}

\noindent\hspace*{3em}Zur Berechnung der Coordinaten des Mondes

\begin{center}
\begin{tabular}{l@{\qquad\quad}l}
Länge des Mondes \(\lambda\) & Länge des Sterns \(l\)\\[2pt]
Breite des Mondes \(\beta\) & Breite des Sterns \(b\)\\[2pt]
 & Positionswinkel \(p\)
\end{tabular}
\end{center}

\noindent\makebox[3em][l]{[1]}\hfill\(\displaystyle\frac{\mathrm{tang}\,\beta}{\cos(\lambda-l)}=\mathrm{tang}\,\beta^*\qquad\beta^*=\beta+\frac{\sin2\beta\,.\,(\lambda-l)^2}{4\times206265}\)\hfill\null

\noindent\makebox[3em][l]{[2]}\hfill\(\displaystyle\frac{\mathrm{tang}(\lambda-l)\cos\beta^*}{\sin(\beta^*-b)}=\mathrm{tang}\,u\qquad\mathrm{tang}\,u=\frac{\lambda-l}{\beta^*-b}\cos\beta^*\sqrt[3]{\sec(\lambda-l)^2.\sec(\beta^*-b)}\)\hfill\null

\noindent\makebox[3em][l]{[3]}\hfill\(\displaystyle\frac{206265\sin(\lambda-l)\,.\cos\beta}{\sin u}\,\frac{\sin(\mathrm{par.\ hor.\ const.})}{\sin(\mathrm{par.\ hor.})}=A=\frac{(\lambda-l)\cos\beta\,.\sin(\mathrm{par.\ c.})}{\sqrt[3]{\sec(\lambda-l)}\,.\sin u\sin(\mathrm{par.})}\)\hfill\null

\noindent\makebox[3em][l]{[4]}\hfill\(\displaystyle\left.\begin{aligned}x&=A\sin(u-p)\\y&=A\cos(u-p)\end{aligned}\right\}\) in Beziehung auf den Aequator.\hfill\null
\par\Needspace{4\baselineskip}\SourceLeaf{380}\HistoricalHead{375}{R}{STERNBEDECKUNGEN.}
[Im Beispiel ergibt sich für die beiden äussern Oerter:]
\begin{center}
\begin{tabular}{r@{\qquad\qquad}r@{\qquad\qquad}r}
$\beta^*$ & $-\quad5^0\;\;0'\,22''$ & $-\quad4^0\,58'\;\;3''$\\[2pt]
$u$ & $108\;\;56\;\;30$ & $64\;\;\;30\;\;\mathit{58}$\\[2pt]
[log] $A$ & $3{,}71927\,n$ & $3{,}6321\mathit{0}$\\[2pt]
$x$ & $-\,5164\overset{\prime\prime}{,}5$ & $+\,3522\overset{\prime\prime}{,}6$\\[2pt]
$y$ & $+\;\;\;881{,}9$ & $+\,244\mathit{2}{,}\mathit{4}$
\end{tabular}
\end{center}
[Es seien für den]
\begin{center}
\begin{tabular}{c@{\qquad\qquad}c@{\qquad\qquad\qquad}c}
St[unden-]W[inkel] & \multicolumn{2}{c}{[die] Coord[inaten des Mondes]}\\[2pt]
$T$ & $x$ & $y$\\[2pt]
$T+t$ & $x'$ & $y'$
\end{tabular}
\end{center}
\noindent\hspace*{2\parindent}$\Theta$ Zeit der Zusammenkunft, wo Absc[isse] $=0$, Ord[inate] $=\eta$

\noindent\hspace*{2\parindent}$\zeta$ Neigung der Bahn, $n$ Bewegung in $1^{\mathrm{s}}$ St[ern-]Z[eit].

\noindent[5]\hfill$\frac{y'-y}{x'-x}=\operatorname{tang}\zeta\qquad\frac{x'-x}{t\cos\zeta}=\frac{y'-y}{t\sin\zeta}=n$\hfill\mbox{}

\noindent[6]\hfill$y-x\operatorname{tang}\zeta=\eta$\hfill\mbox{}

\noindent[7]\hfill$\Theta=T-\frac{xt}{x'-x}$\hfill\mbox{}

\noindent[8]\hfill Zeit der Zusammenkunft in Länge $=\Theta-\frac{\eta\sin p}{n\cos(\zeta-p)}$.\hfill\mbox{}

[Die Rechnung ergibt]
\begin{center}
$\zeta=10^0\,11'\,\mathit{0}''\qquad\log n=9{,}7862\mathit{7}\qquad\eta=+\,18\mathit{09}{,}\mathit{6}$\\[2pt]
[$\Theta=$] \Conjunction{} in AR $22^{\mathrm{h}}\,27^{\mathrm{m}}\,6\overset{\mathrm{s}}{,}\mathit{7}$\qquad \Conjunction{} in Long. $22^{\mathrm{h}}\,19^{\mathrm{m}}\,10\overset{\mathrm{s}}{,}\mathit{7}$
\end{center}
\noindent Coordinaten eines Punkts der Erde, wo Stundenwinkel des Sterns $h$, verbesserte Polhöhe [$\varphi$], verbesserte Horizontalparallaxe $P$
\[
\text{I.}\qquad\left\{\begin{array}{l@{\qquad\qquad}l}
a=P\cos\varphi\sin h & =P\sin z\sin M\\
b=P\sin\varphi\cos\delta-P\cos\varphi\sin\delta\cos h & =P\sin z\cos M
\end{array}\right.
\]
\[
\text{II.}\qquad\left\{\begin{array}{r@{\;}l}
\text{Es sei}\;\;b-\eta & =q\sin\mu\\
a\qquad & =q\cos\mu
\end{array}\right.\qquad\text{Halbmesser [des] }\Moon=\rho.
\]
Bei der Berührung Richtung der Linie vom proj[icirten] Ort des P[un]kts der Erde zum projic[irten] Ort des Mondsmittelp[unkts] $=\zeta+90^0+\nu$; Zeit $=\Theta+\vartheta$, also

\noindent[9]\hfill$\begin{array}{r@{}l}
n\vartheta\cos\zeta-q\cos\mu & {}=-\rho\sin(\nu+\zeta)\\
n\vartheta\sin\zeta-q\sin\mu & {}=\phantom{-}\;\rho\cos(\nu+\zeta).\ \ .
\end{array}$\hfill\mbox{}
\par\Needspace{4\baselineskip}\SourceLeaf{381}\HistoricalHead{376}{L}{SPHÄRISCHE UND PRAKTISCHE ASTRONOMIE. NACHLASS.}
\noindent Hieraus
\[
\begin{array}{@{}l@{\qquad}c@{}}
\text{III.} & \cos\nu=\dfrac{q\sin(\zeta-\mu)}{\rho}\\[2ex]
\text{IV.} & \vartheta=\dfrac{q}{\cos\nu}\cdot\dfrac{\cos(\zeta-\mu+\nu)}{n}=\dfrac{q}{n}\cos(\zeta-\mu)-\dfrac{\rho}{n}\sin\nu.
\end{array}
\]
\noindent Da aus II. zwei Werthe für \(\nu\) folgen, so gilt im Allgemeinen der, wofür \(\sin\nu\) positiv ist, für einen Eintritt, der andere für einen Austritt.

Die Bedeutung von \(\mu\), \(\nu\), \(\zeta\) ist am leichtesten so zu übersehen:

In der Projection sind drei Punkte
\begin{list}{}{\setlength{\leftmargin}{2.5em}\setlength{\labelwidth}{1.5em}\setlength{\labelsep}{.5em}\setlength{\itemsep}{0pt}\setlength{\parsep}{0pt}\setlength{\topsep}{0pt}}
\item[1.] Ort des Mondsmittelpunkts zur Zeit \(\Theta\),
\item[2.] Ort des Mondsmittelpunkts zur Zeit \(\Theta+\vartheta\),
\item[3.] Ort des Beobachtungsorts oder des Punkts im Mondsrande, wo die Berührung geschieht,
\end{list}
\noindent\hspace*{1.5em}
\begin{tabular}{@{}l@{\hspace{2.5em}}l@{\hspace{3em}}l@{\hspace{.6em}}c@{\hspace{.6em}}c@{\hspace{.6em}}c@{}}
1.2 & Länge \(=n\vartheta\) & Richtung \(\zeta\) & gegen & die & Abscissenlinie\\
1.3 & Länge \(=q\) & Richtung \(\mu\) & » & » & »\\
3.2 & Länge \(=\rho\) & \multicolumn{4}{l@{}}{Richtung \(\zeta+90^0+\nu\) gegen die Abscissenlinie.}
\end{tabular}

Ferner ist \(90^0-M\) die Richtung der Linie von der Projection des Mittelp[un]kts der Erde zum Punkt 3.

\par\Needspace{9\baselineskip}Die Richtungen von grössten Kreisen durch den Stern werden also folgendermassen dargestellt

\noindent\hspace*{3em}\begin{tabular}{@{}l@{\ }l@{}}
\(0\) . . . . . . . & Parallel mit dem Aequator nach Osten\\
\(90^0\) . . . . . . & nach dem Nordpol des Aequators\\
\(p\) . . . . . . . & Parallel mit der Ekliptik nach Osten\\
\(90^0-M\) . . . & Vertical nach oben\\
\(\zeta+90^0+\nu\) . . & nach dem Mondsmittelpunkt [durch den Punkt 3].
\end{tabular}

Man kann also ohne Bedenken die Richtungen von grössten Kreisen durch den Mittelp[un]kt des scheinb[aren] Mondsorts setzen

\noindent\hspace*{3em}\(\left.\begin{array}{@{}l@{}}
0\ \text{. . . . . . .}\\
90^0\ \text{. . . . . .}\\
p\ \text{. . . . . . .}\\
90^0-M\ \text{. . .}
\end{array}\right\}\)\ wie oben\\
\hspace*{3em}\(\zeta-90^0+\nu\) . . nach dem Stern [Punkt 3],\\
immer von Osten nach Norden zu gezählt.
\par\Needspace{4\baselineskip}\SourceLeaf{382}\HistoricalHead{377}{R}{STERNBEDECKUNGEN.}\HistoricalFoot{XI1.}{48}
Der Stern erscheint also vom südl[ichen] Mondsrande
\begin{center}\begin{tabular}{@{}r@{\qquad}c@{\qquad}c@{\qquad}c@{\qquad}c@{\qquad}c@{\qquad}l@{}}
\(\zeta+\nu\) & nach & Osten & in & Bez[ug] & auf & Aequator\\
\(\zeta+\nu-p\) & » & » & » & » & » & Ekliptik\\
\(\zeta+\nu+M\) & » & » & » & » & » & den untersten Punkt.
\end{tabular}\end{center}
\noindent\begin{tabular}{@{}l@{\quad}l@{\qquad}r@{\qquad\qquad}r@{}}
Beispiel & & \multicolumn{1}{c}{Eintritt} & \multicolumn{1}{c}{Austritt}\\
& & \multicolumn{1}{c}{in Göttingen} & \multicolumn{1}{c}{in Göttingen}\\
& [Beobachtungszeit & \(22^{\mathrm{h}}\,7^{\mathrm{m}}\,45\overset{\mathrm{s}}{,}3\) & \(23^{\mathrm{h}}\,11^{\mathrm{m}}\,18\overset{\mathrm{s}}{,}0\)]\\
& \hspace*{2em}[=] & \(331^0\,56'\,20''\) & \(347^0\,49'\,30''\)\\
& \hspace*{2em}[\(\log a =\)] & \(3{,}02575\,n\) & \(2{,}67734\,n\)\\
& \hspace*{2em}[\(b-\eta =\) & \(346\overset{\prime\prime}{,}9\) & \(287\overset{\prime\prime}{,}3\)]\\
& \hspace*{2em}[\(\mu =\)] & \(161^0\,5\mathit{3}'\,\mathit{46}''\) & \(148^0\,5\mathit{2}'\,\mathit{13}''\)\\
& \hspace*{2em}[\(\log q =\)] & \(3{,}047\mathit{80}\) & \(2{,}744\mathit{87}\)\\
& \hspace*{2em}[\(\nu =\) & \(122^0\,9'\,59''\) & \(-\,111^0\,40'\,0''\)]\\
& \hspace*{2em}[\(\vartheta =\)] & \(-\,2984\overset{\mathrm{s}}{,}\mathit{1}\) & \(+\,82\mathit{7}\overset{\mathrm{s}}{,}\mathit{8}\)\\
& \hspace*{2em}[\(\Theta+\vartheta =\)] & \(21^{\mathrm{h}}\,37^{\mathrm{m}}\,22\overset{\mathrm{s}}{,}\mathit{6}\) & \(22^{\mathrm{h}}\,40^{\mathrm{m}}\,5\mathit{4}\overset{\mathrm{s}}{,}\mathit{5}\)\\
& \hspace*{2em}[Beobachtung:] & \(22\quad\phantom{0}7\enspace45{,}3\) & \(23\enspace11\enspace\phantom{0}18{,}0\)\\
\cline{2-4}
& \hspace*{2em}[also Länge] & \(30^{\mathrm{m}}\,2\mathit{2}\overset{\mathrm{s}}{,}\mathit{7}\) & \(30^{\mathrm{m}}\,2\mathit{3}\overset{\mathrm{s}}{,}\mathit{5}\)\\
\end{tabular}
\begin{center}[im Mittel\qquad\(30^{\mathrm{m}}\,23\overset{\mathrm{s}}{,}1\)].\end{center}\nopagebreak[4]

\begin{center}\small BEMERKUNGEN.\end{center}\nopagebreak[4]
{\small
\textsc{Gauss} entnimmt aus der Mondephemeride drei Oerter, aus deren Daten er die Bewegung des Mondes gegen den Stern ableitet. Jedoch benutzt er in der vorstehenden Notiz nur die beiden äusseren Oerter; vermutlich sollte der dritte dazu dienen, die zweiten Differenzen der Mondbewegung, wenn nötig, zu berücksichtigen. Man denke sich um den Erdmittelpunkt eine Kugel gelegt und projiziere den Vorgang auf die an den Ort des Sterns gelegte Tangentialebene; den Radius der Kugel, d.~h. die Längeneinheit nimmt \textsc{Gauss} gleich der Entfernung des Mondes vom Erdmittelpunkt im mittleren Ort und die Zeit zählt er durch den Stundenwinkel des Sterns.

\par\Needspace{8\baselineskip}Den Bogen zwischen dem Stern und dem Mondmittelpunkt berechnet \textsc{Gauss} aus dem Dreieck »Pol der Ekliptik — Mond — Stern« durch Einführung der Hilfsgrössen

\hspace*{2em}\(\beta^*\) . . . Breite des Fusspunkts des vom Mondort auf den Breitenkreis des Sterns gefällten Lotes,

\hspace*{2em}\(u\)\enspace . . . Winkel am Stern,

\noindent wodurch man die Gleichungen [{\footnotesize 1}] und [{\footnotesize 2}], sowie für den Sinus dieses Bogens
\[
\sin\alpha=\frac{\sin(\lambda-l)\cos\beta}{\sin u}
\]
\noindent erhält. Die Projection \(A\) des Abstandes \(\Delta\) des Mondes vom Erdmittelpunkt auf die Tangentialebene ist \(=\Delta\sin\alpha\), also in der gewählten Längeneinheit und in Sekunden verwandelt
\[
A=206\,265\,\frac{\sin\pi_0}{\sin\pi}\sin\alpha
\]
\par\Needspace{4\baselineskip}\SourceLeaf{383}\HistoricalHead{378}{L}{SPHÄRISCHE UND PRAKTISCHE ASTRONOMIE. VERÖFFENTLICHUNG.}
\noindent entsprechend der Gleichung [3], wenn \(\pi\) die dem Zeitmoment entsprechende Parallaxe des Mondes und \(\pi_0\) seine Parallaxe für den mittleren Ort ist. Legt man nun in der Tangentialebene ein rechtwinkliges Koordinatensystem durch den Sternort, die \(y\)-Axe nach dem Nordpol des Aequators, die \(x\)-Axe nach Osten, so sind die Polarkoordinaten des Mondmittelpunkts in dieser Ebene \(A\) und \(u-p\), wenn \(p\) den »Positionswinkel«, d.\,h. den Winkel am Stern im Dreieck »Pol der Ekliptik — Pol des Aequators — Stern« bedeutet; hieraus folgen seine rechtwinkligen Koordinaten, wie in Gleichung [4].

Die Ausdrücke [5] bis [6] für die Neigung \(\zeta\) der Mondbahn und die Ordinaten \(\eta\) zur Zeit der Konjunktion in AR ergeben sich leicht. Die allgemein in der Zeit \(t_2-t_1\) vom Mond durchlaufene Strecke ist \(n(t_2-t_1)\) und ihre Komponenten
\[
\begin{aligned}
x_2-x_1&=n\,(t_2-t_1)\cos\zeta\\
y_2-y_1&=n\,(t_2-t_1)\sin\zeta.
\end{aligned}
\]
\noindent Für \(x_2=0\), \(x_1=x\), \(y_2=\eta\), \(y_1=y\) erhält man den Wert [7] von
\[
\Theta=T-\frac{x}{n\cos\zeta}=T-\frac{y-\eta}{n\sin\zeta}=T-\frac{x}{x'-x}\,t.
\]
\noindent Zählt man die Zeit von der Konjunktion, so hat man allgemein für die Koordinaten \(X\), \(Y\) des Mondes zur Zeit \(\tau\):
\[
\begin{aligned}
X&=n\,(\tau-\Theta)\cos\zeta\\
Y-\eta&=n\,(\tau-\Theta)\sin\zeta.
\end{aligned}
\]
Die Abszisse des Mondmittelpunkts, bei der die Konjunktion in Länge stattfindet, ist gleich
\[
-\frac{\eta\cos\zeta\sin p}{\cos(\zeta-p)},
\]
\noindent und hieraus folgt der Ausdruck [8] in der Notiz.

Die »verbesserte« Horizontalparallaxe des Mondes, d.\,h. der Radius des Beobachtungsortes, ausgedrückt in der gewählten Längeneinheit und in Sekunden, ist
\[
P=\frac{206\,265\sin\pi_0}{R},
\]
\noindent wenn \(R\) der Radius des Beobachtungsortes ist. Damit folgen für die rechtwinkligen Koordinaten \(a\) und \(b\) der Projektion des Beobachtungsortes die Ausdrücke I.

Bezeichnet man mit \(\zeta+\nu\) den Positionswinkel für den Ein- und Austritt, gezählt vom Südpunkt des Mondes nach Osten, so sind die Koordinaten für den entsprechenden Zeitpunkt \((\Theta+\vartheta)\) einerseits
\[
\begin{aligned}
X&=a-\rho\sin(\zeta+\nu)\\
Y&=b+\rho\cos(\zeta+\nu)
\end{aligned}
\]
\noindent und andererseits
\[
\begin{aligned}
X&=n\vartheta\cos\zeta\\
Y-\eta&=n\vartheta\sin\zeta,
\end{aligned}
\]
\noindent woraus unmittelbar die Gleichungen [9] folgen.

Aus der beobachteten Zeit, d.\,h. dem Stundenwinkel \(h\) des Ein- oder Austritts finden sich durch die Gleichungen I. bis IV. die Grössen \(\zeta+\nu\) und \(\vartheta\). \(\Theta+\vartheta\) ist die Zeit der Berührung für den Nullmeridian (im Beispiel Paris) und \(\Theta+\vartheta-h\) demnach die Längendifferenz.

Aus dem Zahlenbeispiel in der Handschrift sind nur die wichtigsten Zahlen abgedruckt und ein Rechenfehler in den letzten Dezimalen verbessert worden; die geänderten Ziffern sind kursiv gesetzt. Das Beispiel scheint ein fingiertes zu sein, da diese Bedeckung des Aldebaran anscheinend in Göttingen nicht beobachtet worden ist. Das Original der Rechnung ergibt für Ein- und Austritt genau das gleiche Ergebnis für die Länge, nämlich \(30^{\mathrm{m}}\,23\overset{\mathrm{s}}{,}0\), was die eben ausgesprochene Vermutung bestätigen dürfte. Nach den neuesten Bestimmungen ist die Längendifferenz \(30^{\mathrm{m}}\,35\overset{\mathrm{s}}{,}4\).

\nopagebreak[4]\begin{flushright}\textsc{Brendel}.\end{flushright}\par}

\nopagebreak[4]\begin{center}\rule{4cm}{0.4pt}\end{center}
\par\endgroup

%% ---- begin parts/verschiedenes_8_384_386.tex (inlined; the line after its last line continues the line that input it)
\par\begingroup\setlength{\emergencystretch}{3em}\tolerance=1000
\par\Needspace{13\baselineskip}\SourceLeaf{384}\HistoricalHead{379}{R}{TAFELN FÜR ABERRATION, PRAECESSION, NUTATION.}\HistoricalFoot{}{48*}
\medskip
\begin{center}
[8.]\\[2pt]
{\large TAFELN ZUR BERECHNUNG DER ABERRATION, PRAECESSION,\\
LUNAR- UND SOLARNUTATION FÜR STERNZEIT EINGERICHTET.}
\end{center}\nopagebreak[4]

\noindent\rule{\textwidth}{0.4pt}\\
\noindent{\small\centering\textit{Hülfstafeln zu Zeit- und Breitbestimmungen}, herausgegeben von H. C. \textsc{Schumacher}, Kopenhagen 1820.\par}
\noindent\rule{\textwidth}{0.4pt}

\{Die . . . . . folgenden Tafeln zur Berechnung der Aberration, Praecession, Lunar- und Solar-Nutation sind von \textsc{Gauss}, dessen gütige Mittheilung ich sie verdanke. Sie setzen keine Ephemeride voraus, und ihr eigentlicher Zweck ist: \textls[120]{Gruppen von Beobachtungen}, d.\,h. mehrere in einem Jahre gemachte Meridianbeobachtungen zusammen zu reduciren, wo man nur das Mittelresultat, ohne die einzelnen besonders verlangt. Bei einzelnen Beobachtungen wird ihr Vortheil gegen die bisher bekannten nicht entschieden sein.

Die Argumente der Tafeln finden sich auf folgende Art. Es sei

\noindent\begin{tabular}{@{\hspace{3em}}l@{\ \ }p{0.78\textwidth}@{}}
\(f\) . . . & das Datum,\\
\(g\) . . . & die Sternzeit in Decimalen des Tages,\\
\(h\) . . . & die Länge des Orts westlich von Göttingen, den ganzen Umfang als Einheit angesehen;
\end{tabular}

\noindent endlich ist
\[
\left.\begin{array}{@{}l@{\ \ }l@{}}
i=0 & \text{vom Anfange des Jahrs bis zu}\\
 & \text{dem Tage wo AR}\;\odot=g\\
i=1 & \text{von da bis zu Ende des Jahrs}
\end{array}\right\}\ \text{wenn }g<18^{\mathrm{h}}\,40^{\mathrm{m}}
\]
\[
\begin{array}{@{}l@{\ \ }l@{}}
 & \text{und so respective}\\
\multicolumn{2}{@{}l@{}}{i=-1\ \text{ oder }\ 0\ \text{ wenn }g>18^{\mathrm{h}}\,40^{\mathrm{m}}}
\end{array}
\]
\noindent und
\begin{center}
\begin{tabular}{r|l}
1817 & \(k=+\,0{,}75847\)\\[2pt]
1818 & \(\phantom{k=+\,}0{,}51621\)\\[2pt]
1819 & \(\phantom{k=+\,}0{,}27395\)\\[2pt]
1820 & \(\phantom{k=+\,}0{,}03168\) (\(+\,1{,}03168\) nach dem Februar)\\[2pt]
1821 & \(\phantom{k=+\,}0{,}78942\)
\end{tabular}
\end{center}
\par\Needspace{4\baselineskip}\SourceLeaf{385}\HistoricalHead{380}{L}{PRAKTISCHE UND SPHÄRISCHE ASTRONOMIE. VERÖFFENTLICHUNG.}
\noindent dann ist das Argument für Tafel I
\[
=f+g+h+i+k.
\]
Es sei ferner \(f'\) Datum vom Anfang des Jahrs an gezählt (d.~i. den 1\textsuperscript{sten} Januar als 1 in gemeinen, als 0 in Schaltjahren) und
\begin{center}
\begin{tabular}{r|l}
1817 & \(k'=2189{,}25024\)\\
1818 & \(\phantom{k'={}}2555{,}25024\)\\
1819 & \(\phantom{k'={}}2921{,}25024\)\\
1820 & \(\phantom{k'={}}3288{,}25024\)\\
1821 & \(\phantom{k'={}}3654{,}25024\)\\
1822 & \(\phantom{k'={}}4020{,}25024\)\\
1823 & \(\phantom{k'={}}4386{,}25024\)
\end{tabular}

\&c.
\end{center}
\noindent dann ist das Argument für Tafel II
\[
=f'+g+h+i+k'.
\]
Mit diesen Argumenten nimmt man aus den Tafeln \(A\), \(B\), \(C\), \(D\), \(E\), \(F\).

Es sei nun
\[
\begin{aligned}
\alpha &= \text{grader Aufsteigung}\\
\varepsilon &= \text{Schiefe der Ekliptik}\\
a &= \tfrac{\cos\alpha}{\cos\delta}\\
b &= \tfrac{\sin\alpha}{\cos\delta}\\
c &= 46\overset{\prime\prime}{,}0175+20\overset{\prime\prime}{,}044\,.\,\sin\alpha\operatorname{tang}\delta\\
d &= \operatorname{tang}\delta\,.\,\cos\alpha\\
a' &= \cos\delta\,.\,\operatorname{tang}\varepsilon-\sin\delta\,.\,\sin\alpha\\
b' &= \sin\delta\cos\alpha\\
c' &= 20\overset{\prime\prime}{,}044\,.\,\cos\alpha\\
d' &= -\sin\alpha.
\end{aligned}
\]
Dann ist
\begin{center}
Inbegriff der Aberration, Praecession, Lunar- und Solar-Nunation
\end{center}
\[
\begin{aligned}
\text{für }\mathrm{AR} &= aA+bB+c(C+E)+d(D+F)\\
\text{für }\quad\delta\quad &= a'A+b'B+c'(C+E)+d'(D+F).
\end{aligned}
\]
\noindent Die zweite Tafel ist noch nicht vollständig, aber in bei weitem grösserer Aus\HistoricalHead{381}{R}{TAFELN FÜR ABERRATION, PRAECESSION, NUTATION.}\SourceLeaf{386}dehnung, als der Gebrauch für dieses Jahr erheischt. Sie soll vollständig im nächsten Jahrgang erscheinen[\begingroup\GaussNewcommand{\thefootnote}{*)}\footnotemark\GaussNewcommand{\thefootnote}{[*)}\footnotetext{Ein weiterer Jahrgang der Hülfstafeln ist nicht erschienen; vgl. die Bemerkungen Seite 362.]}\endgroup].

Die beiden ersten Theile geben die Aberration, wobei \textsc{Lindenaus} Constante zum Grunde liegt (\(20\overset{\prime\prime}{,}61\)). Wer \textsc{Delambres} Constante vorzieht, hat bei den Logarithmen dieser Theile nur 0,00755 abzuziehen.

Die Coefficienten \(c\), \(c'\) sind die jährliche Praecession, es kann also jeder nach Gutdünken die darin vorkommenden Constanten wählen. Südliche Declinationen werden bei dem Gebrauche dieser Tafel als negative angesehen.\}

[Folgen die Tafeln, die 8 Druckseiten umfassen.]

\bigskip
\par\Needspace{7\baselineskip}\begin{center}BEMERKUNGEN.\end{center}\nopagebreak[4]
\begingroup\small
In seinem Exemplar der \textsc{Schumacher}schen Hülfstafeln, in denen die vorstehenden Tafeln veröffentlicht sind, hat \textsc{Gauss} eine längere »Notiz für den Gebrauch meiner Specialtafeln« handschriftlich eingetragen, was darauf hindeutet, dass er diese Tafeln zur Reduktion seiner Beobachtungen benutzt hat. Die früher (1808) in der Monatlichen Correspondenz erschienenen »\textit{Allgemeinen Tafeln für Aberration und Nutation}« sind bereits Werke VI, S. 123 f. abgedruckt.

\hfill\textsc{Brendel}.
\endgroup

\nopagebreak[4]\begin{center}\rule{.3\textwidth}{.4pt}\end{center}
\par\endgroup

%% ---- begin parts/verschiedenes_9_387_392.tex (inlined; the line after its last line continues the line that input it)
\par\begingroup\setlength{\emergencystretch}{3em}\tolerance=1000
\par\Needspace{13\baselineskip}\SourceLeaf{387}\HistoricalHead{382}{L}{SPHÄRISCHE UND PRAKTISCHE ASTRONOMIE. NACHLASS.}
\medskip
\begin{center}
[9.]\\[2pt]
{\large [ZUR PRAECESSION DER NACHTGLEICHEN.]}
\end{center}\nopagebreak[4]
\noindent\rule{\textwidth}{.4pt}
\begin{center}\small
[Handschriftliche Eintragung in \textsc{Gauss}' Exemplar von \textsc{Bessels} Preisschrift\\
»\textit{Untersuchung der Grösse und des Einflusses des Vorrückens der Nachtgleichen}«, Berlin 1815.]
\end{center}
\noindent\rule{\textwidth}{.4pt}
\par\Needspace{7\baselineskip}\begin{center}[I.]\end{center}\nopagebreak[4]
Die bequemste Art, Rectascension und Declination von einer Epoche auf eine andere zu übertragen, scheint folgende zu sein:
\[
\text{[A]}\qquad\begin{alignedat}{2}
\sin\tfrac{1}{2}q\sin\tfrac{1}{2}(\lambda'+\lambda+r-p)&=\cos\tfrac{1}{2}(\Psi'-\Psi)\sin\tfrac{1}{2}(V'-V)&&=\sin x\sin y\\
\sin\tfrac{1}{2}q\cos\tfrac{1}{2}(\lambda'+\lambda+r-p)&=\sin\tfrac{1}{2}(\Psi'-\Psi)\sin\tfrac{1}{2}(V'+V)&&=\sin x\cos y\\
\cos\tfrac{1}{2}q\sin\tfrac{1}{2}(\lambda'-\lambda+r+p)&=\sin\tfrac{1}{2}(\Psi'-\Psi)\cos\tfrac{1}{2}(V'+V)&&=\cos x\sin z\\
\cos\tfrac{1}{2}q\cos\tfrac{1}{2}(\lambda'-\lambda+r+p)&=\cos\tfrac{1}{2}(\Psi'-\Psi)\cos\tfrac{1}{2}(V'-V)&&=\cos x\cos z.
\end{alignedat}
\]
\noindent Nachdem hieraus \(p\), \(q\), \(r\) bestimmt sind, hat man
\begin{center}
\begin{tabular}{@{}c@{\quad}l@{\qquad}c@{}}
 & & Zur Controlle:\\[2pt]
 & 1)\qquad\(\frac{\mathrm{tg}\,\delta}{\cos(\alpha+p)}=\mathrm{tg}\,u\) & 4)\quad\(\sin(\alpha+p)\cos\delta=\sin(\alpha'-r)\cos\delta'\)\\[6pt]
[B] & 2)\quad\(\frac{\cos u}{\cos(u+q)}\,\mathrm{tg}\,(\alpha+p)=\mathrm{tg}\,(\alpha'-r)\) & oder\\[6pt]
 & 3)\quad\(\cos(\alpha'-r)\,\mathrm{tg}\,(u+q)=\mathrm{tg}\,\delta'\) & \(\frac{\cos u}{\cos(u+q)}=\frac{\cos(\alpha+p)}{\cos(\alpha'-r)}\,\frac{\cos\delta}{\cos\delta'}\)
\end{tabular}
\end{center}
\begin{center}
\begin{tabular}{@{}l@{\qquad}c@{\quad}r@{\;}l@{}}
 & & \multicolumn{2}{c}{Nach \textsc{Bessels} Zahlen}\\[4pt]
\(p=\lambda+z-y\) & & \(y\)&\(=0\overset{\prime\prime}{,}101251\,(t+t')\)\\
\(q=2x\) & [C] & \(z\)&\(=\{23\overset{\prime\prime}{,}08759-0\overset{\prime\prime}{,}00005585844\,(t+t')\}(t'-t)\)\\
\(r=-\lambda'+z+y\) & & \(q\)&\(=\{20\overset{\prime\prime}{,}05039-0\overset{\prime\prime}{,}0000485102\,(t+t')\}(t'-t)\)\\
 & & \(\lambda\)&\(=0\overset{\prime\prime}{,}17926\,(t'-t)-0\overset{\prime\prime}{,}0002660394\,(t'-t)^2.\)
\end{tabular}
\end{center}
\par\Needspace{10\baselineskip}\SourceLeaf{388}\HistoricalHead{383}{R}{PRAECESSION.}
\begin{center}\rule{.62\textwidth}{.4pt}\\[2pt]{\small [Eintragungen in Handbuch Bf (21), Seite 15 und 24.]}\\[-4pt]\rule{.62\textwidth}{.4pt}\end{center}\nopagebreak[4]

\begin{center}{\large [II.]}\end{center}\nopagebreak[4]

\begin{center}\textbf{Praecession.}\end{center}

\begin{center}{\large [Methode zur Bestimmung der Constanten der Praecession.]}\end{center}\nopagebreak[4]

Es sei \(\alpha\) Rectascension, \(\delta\) Declination und
\[
\begin{aligned}
\frac{d\alpha}{dt}&=m+n\,\mathrm{tang}\,\delta\sin\alpha\\
\frac{d\delta}{dt}&=n\cos\alpha.
\end{aligned}
\]
\noindent Das Integral dieser Gleichungen wird, wenn man Kürze halber \(m=\Theta\cos\varepsilon\), \(n=\Theta\sin\varepsilon\) [setzt und diese Grössen als constant ansieht],
\[
\begin{aligned}
\sin\delta&=\cos A\sin\varepsilon\sin(B+\Theta t)+\sin A\cos\varepsilon\\
\cos\delta\sin\alpha&=\cos A\cos\varepsilon\sin(B+\Theta t)-\sin A\sin\varepsilon\\
\cos\delta\cos\alpha&=\cos A\cos(B+\Theta t).
\end{aligned}
\]

Die Werthe der vier Constanten \(A\), \(B\), \(\varepsilon\), \(\Theta\) sind aus zwei Oertern bestimmbar. Man hat nämlich
\[
\cos\tfrac{1}{2}(\delta'+\delta)\,.\,\sin\tfrac{1}{2}(\delta'-\delta)=\cos A\,.\,\cos(B+\tfrac{1}{2}\Theta(t+t'))\,.\,\sin\tfrac{1}{2}\Theta(t'-t)\,.\,\sin\varepsilon
\]
\begin{multline*}
\left.\begin{aligned}
&\cos\tfrac{1}{2}(\delta'+\delta)\,.\,\cos\tfrac{1}{2}(\delta'-\delta)\,.\,\cos\tfrac{1}{2}(\alpha'+\alpha)\,.\,\sin\tfrac{1}{2}(\alpha'-\alpha)\\
-&\sin\tfrac{1}{2}(\delta'+\delta)\,.\,\sin\tfrac{1}{2}(\delta'-\delta)\,.\,\sin\tfrac{1}{2}(\alpha'+\alpha)\,.\,\cos\tfrac{1}{2}(\alpha'-\alpha)
\end{aligned}\right\}=\\
\cos A\,.\,\cos(B+\tfrac{1}{2}\Theta(t+t'))\,.\,\sin\tfrac{1}{2}\Theta(t'-t)\,.\,\cos\varepsilon
\end{multline*}
\begin{multline*}
\left.\begin{aligned}
&\cos\tfrac{1}{2}(\delta'+\delta)\,.\,\cos\tfrac{1}{2}(\delta'-\delta)\,.\,\sin\tfrac{1}{2}(\alpha'+\alpha)\,.\,\sin\tfrac{1}{2}(\alpha'-\alpha)\\
+&\sin\tfrac{1}{2}(\delta'+\delta)\,.\,\sin\tfrac{1}{2}(\delta'-\delta)\,.\,\cos\tfrac{1}{2}(\alpha'+\alpha)\,.\,\cos\tfrac{1}{2}(\alpha'-\alpha)
\end{aligned}\right\}=\\
\cos A\,.\,\sin(B+\tfrac{1}{2}\Theta(t+t'))\,.\,\sin\tfrac{1}{2}\Theta(t'-t)
\end{multline*}
\begin{multline*}
\left.\begin{aligned}
&\cos\tfrac{1}{2}(\delta'+\delta)\,.\,\cos\tfrac{1}{2}(\delta'-\delta)\,.\,\cos\tfrac{1}{2}(\alpha'+\alpha)\,.\,\cos\tfrac{1}{2}(\alpha'-\alpha)\\
+&\sin\tfrac{1}{2}(\delta'+\delta)\,.\,\sin\tfrac{1}{2}(\delta'-\delta)\,.\,\sin\tfrac{1}{2}(\alpha'+\alpha)\,.\,\sin\tfrac{1}{2}(\alpha'-\alpha)
\end{aligned}\right\}=\\
\cos A\,.\,\cos(B+\tfrac{1}{2}\Theta(t+t'))\,.\,\cos\tfrac{1}{2}\Theta(t'-t).
\end{multline*}
\noindent Man setze demnach
\[
\begin{aligned}
\mathrm{cotg}\,\tfrac{1}{2}(\delta'-\delta)\,.\,\cos\tfrac{1}{2}(\alpha'+\alpha)&=M\cos\psi\\
\mathrm{tang}\,\tfrac{1}{2}(\delta'+\delta)\,.\,\sin\tfrac{1}{2}(\alpha'+\alpha)&=M\sin\psi,
\end{aligned}
\]
\noindent so wird
\[
\begin{aligned}
\mathrm{cotg}\,\varepsilon&=M\sin(\tfrac{1}{2}(\alpha'-\alpha)-\psi)\\
\mathrm{tang}\,(\tfrac{1}{2}\Theta(t'-t))&=\tfrac{\mathrm{tang}\,(\frac{1}{2}(\alpha'-\alpha)-\psi)}{\cos\varepsilon}
\end{aligned}
\]
\par\Needspace{4\baselineskip}\SourceLeaf{389}\HistoricalHead{384}{L}{SPHÄRISCHE UND PRAKTISCHE ASTRONOMIE. NACHLASS.}
\noindent und [setze] demnächst
\[
\frac{\mathrm{tang}\,\delta}{\sin\alpha}=\mathrm{tang}\,\omega,
\]
\noindent [so wird]
\[
\frac{\cos(\omega-\varepsilon)}{\cos\omega}\,\mathrm{tang}\,\alpha=\mathrm{tang}\,(B+\Theta t)
\]
\[
\mathrm{tang}\,(\omega-\varepsilon).\sin(B+\Theta t)=\mathrm{tang}\,A.
\]
\noindent Für den Polarstern setzen wir für \(1750\colon\ \delta=87^0\,58'\,\phantom{0}2\overset{\prime\prime}{,}40\qquad\alpha=10^0\,41'\,\phantom{0}0\overset{\prime\prime}{,}10\)\\
\hspace*{\fill}\(1812\colon\ \delta'=88\phantom{^0}\,18\phantom{'}\,18,81\qquad\alpha'=13\phantom{^0}\,46\phantom{'}\,22,50.\)

\noindent Hieraus
\[
\varepsilon=22^0\,22'\,56''\qquad31\,\Theta=27'\,14\overset{\prime\prime}{,}0\qquad\Theta=52\overset{\prime\prime}{,}71\qquad m=48\overset{\prime\prime}{,}738\qquad n=20\overset{\prime\prime}{,}071
\]
\noindent \(A=67^0\,9'\,28''\qquad B\) für \(1781\ \ldots\ 85^0\,18'\,9''.\)

\par\Needspace{7\baselineskip}\begin{center}[III.]\end{center}\nopagebreak[4]
\begin{center}[Methode zur Reduction des Ortes polnaher Sterne.]\end{center}\nopagebreak[4]
Setzt man \(87^0\,39'\,4\overset{\prime\prime}{,}67+26\overset{\prime\prime}{,}355\ (t-1781)=\Delta\) und
\[
\begin{array}{l@{\qquad}c@{\qquad}l}
(7,6034309)\sin\Delta=\sin\zeta\sin P & & \delta=90^0-2\zeta\\[-1ex]
 & \text{und} & \\[-1ex]
(9,5848893)\cos\Delta=\sin\zeta\cos P & & \alpha=P-Q\\
(9,9652617)\cos\Delta=\cos\zeta\sin Q & &
\end{array}
\]
\noindent so wird von selbst
\[
(9,9999965)\sin\Delta=\cos\zeta\cos Q.
\]
\noindent So findet sich [für den Polarstern]
\begin{center}
\begin{tabular}{r@{\qquad\quad}r@{\qquad\qquad\quad}r}
 & \(\alpha\)\hspace*{2.5em} & \(\delta\)\hspace*{2.5em}\\
1690 & \(8^0\,25'\,27\overset{\prime\prime}{,}67\) & \(87^0\,38'\,14\overset{\prime\prime}{,}74\)\\
1790 & \(12\phantom{^0}\,33\phantom{'}\,47,08\) & \(88\phantom{^0}\,11\phantom{'}\,\phantom{0}8,84\)\\
1800 & \(13\phantom{^0}\,\phantom{0}5\phantom{'}\,42,84\) & \(88\phantom{^0}\,14\phantom{'}\,24,54\)\\
1801 & \(13\phantom{^0}\,\phantom{0}9\phantom{'}\,57,91\) & \(88\phantom{^0}\,14\phantom{'}\,48,80\)\\
1804 & \(13\phantom{^0}\,18\phantom{'}\,58,42\) & \(88\phantom{^0}\,15\phantom{'}\,42,69\)\\
1754 & \(10\phantom{^0}\,51\phantom{'}\,20,75\) & \(87\phantom{^0}\,59\phantom{'}\,21,44.\)
\end{tabular}
\end{center}
\par\Needspace{7\baselineskip}\begin{center}[IV.]\end{center}\nopagebreak[4]
\begin{center}Zusatz zu der Methode [Notiz I], die Praecession zu berechnen.\end{center}
Man setze
\[
\frac{\mathrm{tang}\,\frac{1}{2}(\alpha'-\alpha).\cos\frac{1}{2}(\delta'+\delta)}{\sin\frac{1}{2}(\delta'-\delta)}=\mathrm{tang}\,p,\quad\frac{\mathrm{tang}\,\frac{1}{2}(\alpha'+\alpha).\sin\frac{1}{2}(\delta'-\delta)}{\cos\frac{1}{2}(\delta'+\delta)}=\mathrm{tang}\,q
\]
\par\Needspace{4\baselineskip}\SourceLeaf{390}\HistoricalHead{385}{R}{PRAECESSION.}\HistoricalFoot{XI1.}{49}
\noindent[und
\[
\begin{array}{r@{\;=\;}l@{\qquad\qquad}r@{\;=\;}l}
2M & 90^0-(A+\varepsilon) & 2u & 90^0+B+\Theta t\\
2N & 90^0-(A-\varepsilon) & 2u' & 90^0+B+\Theta t'.]
\end{array}
\]

Man kann dann \(M\), \(N\), \(u\), \(u'\) aus folgenden Gleichungen bestimmen, wo \(\delta+\pi=\delta'+\pi'=90^0\):
\[
\begin{array}{r@{\;=\;}l@{\qquad}r@{\;=\;}l}
\sin M\sin u & \sin\tfrac12\pi\sin\tfrac12(p-q+\alpha) & \sin M\sin u' & \sin\tfrac12\pi'\sin\tfrac12(p+q+\alpha')\\
\sin N\cos u & \sin\tfrac12\pi\cos\tfrac12(p-q+\alpha) & \sin N\cos u' & \sin\tfrac12\pi'\cos\tfrac12(p+q+\alpha')\\
\cos N\cos u & \cos\tfrac12\pi\sin\tfrac12(p-q-\alpha) & \cos N\cos u' & \cos\tfrac12\pi'\sin\tfrac12(p+q-\alpha')\\
\cos M\sin u & \cos\tfrac12\pi\cos\tfrac12(p-q-\alpha) & \cos M\sin u' & \cos\tfrac12\pi'\cos\tfrac12(p+q-\alpha')
\end{array}
\]
\noindent Für den Polarstern setzen wir mit verbesserten Datis
\[
\begin{array}{r@{\;=\;}l@{\qquad}r@{\;=\;}l@{\qquad}l}
\alpha & 10^0\,55'\,34\overset{\prime\prime}{,}380 & \delta & 87^0\,59'\,41\overset{\prime\prime}{,}12 & (1755)\\
\alpha' & 13\phantom{^0}\,57\phantom{'}\,\phantom{3}7{,}656 & \delta' & 88\phantom{^0}\,19\phantom{'}\,17{,}21 & (1815),
\end{array}
\]
\noindent[woraus man findet]
\[
\begin{array}{r@{\;=\;}l@{\qquad}l@{\;}l@{\qquad}l@{\;}l}
p & 16^0\,34'\,55\overset{\prime\prime}{,}92 & [M=] & \phantom{2}0^0\,13'\,44\overset{\prime\prime}{,}56 & [u\phantom{'}=] & 87^0\,31'\,52\overset{\prime\prime}{,}93\\
q & \phantom{1}1\phantom{^0}\,\phantom{3}7\phantom{'}\,15{,}10 & [N=] & 23\phantom{^0}\,17\phantom{'}\,55{,}78 & [u'=] & 87\phantom{^0}\,57\phantom{'}\,29{,}41
\end{array}
\]
\noindent Motus in 60 annis [: \(60\Theta=\)] \(25'\,36\overset{\prime\prime}{,}48\).

\par\Needspace{7\baselineskip}\begin{center}BEMERKUNGEN.\end{center}\nopagebreak[4]

Die vorstehenden Notizen dürften durch \textsc{Bessels} Preisschrift (1815) veranlasst sein; im besonderen ist die Notiz I. in das Deckblatt von \textsc{Gauss}' Exemplar dieser Schrift eingetragen.

\textit{Zu Notiz} I: Die Bedeutung der von \textsc{Gauss} gewählten Bezeichnungen ergibt sich aus der nebenstehenden Figur, die die Ansicht vom Zentrum der Himmelskugel aus darstellt. Es seien \(E_0\) die Fundamentalebene der festen Ekliptik zur Zeit \(t_0\), \(E\) und \(E'\) die Lage der Ekliptik und \(A\) und \(A'\) die des Aequators zu den Zeiten \(t\) und \(t'\) und \(S\) der Ort eines Sterns, so ist nach \textsc{Bessels} Bezeichnung

\begin{center}
\GaussFigure{o-046}{
}
\end{center}
\par\Needspace{9\baselineskip}\SourceLeaf{391}\HistoricalHead{386}{L}{SPHÄRISCHE UND PRAKTISCHE ASTRONOMIE. BEMERKUNGEN.}
\[
\begin{array}{@{}l@{\quad}l@{\quad}l@{\ }l@{\ }l@{}}
\text{der}&\text{Bogen}&G\VernalEquinox&=\lambda&\smash{\raisebox{-1.4ex}{$\left.\rule{0pt}{2.8ex}\right\}$\ Präzession durch die Planeten}}\\
\text{»}&\text{»}&G'\VernalEquinox'&=\lambda'&\\
\text{»}&\text{»}&GG'&=\Psi'-\Psi&\text{Lunisolarpräzession}\\
\text{»}&\text{Winkel}&AGE_0&=V&=\text{Schiefe der festen Ekliptik zur Zeit }t\\
\text{»}&\text{»}&AG'E_0&=V'&=\text{\quad»\quad\ »\quad\ »\qquad»\qquad»\quad»\quad}t'.
\end{array}
\]
\noindent Des weiteren bezeichnet \textsc{Gauss}
\[
\begin{array}{@{}c@{\quad}c@{\quad}l@{\qquad\qquad}l@{\ }l@{}}
\text{den}&\text{Bogen}&Q\VernalEquinox\ \text{mit}\ 90^0-p&\multicolumn{2}{l}{\text{ausserdem ist}}\\
\text{»}&\text{»}&Q\VernalEquinox'\ \text{mit}\ 90^0+r&N\VernalEquinox&=\alpha\\
\text{»}&\text{Winkel}&AQA'\ \text{mit}\ q&N'\VernalEquinox'&=\alpha'\\
\text{»}&\text{»}&SQA\ \text{mit}\ u&SN&=\delta\\
&&&SN'&=\delta'.
\end{array}
\]
Es ergeben sich dann im Dreieck \(GQG'\) die Formeln A) und in den rechtwinkligen Dreiecken \(SQN\) und \(SQN'\) die Formeln B). Der Kürze halber bezeichnet \textsc{Gauss} noch
\[
\begin{gathered}
\tfrac{1}{2}q\ \text{mit}\ x\\
\tfrac{1}{2}(\lambda'+\lambda+r-p)\ \text{mit}\ y\\
\tfrac{1}{2}(\lambda'-\lambda+r+p\ \text{mit}\ z.
\end{gathered}
\]
Die Zahlenwerte C) folgen aus den von \textsc{Bessel} auf Seite 46 seiner Preisschrift angegebenen Zahlen, was durch Nachrechnen bestätigt wurde. Bei der Anwendung der Formeln kann die Präzession allein, wie auch zugleich die Nutation berücksichtigt werden.

\textit{Zu Notiz} III: Die Art und Weise, wie \textsc{Gauss} die Grössen \(\zeta\), \(P\), \(Q\) einführt, ist nicht leicht zu übersehen: Setzt man \(B+\Theta t=2\Delta-90^0\) und schreibt man
\[
\begin{aligned}
\cos\delta\sin\alpha&=-\cos A\cos\varepsilon\cos2\Delta-\sin A\sin\varepsilon=\cos(A+\varepsilon)\sin^2\Delta-\cos(A-\varepsilon)\cos^2\Delta\\
\cos\delta\cos\alpha&=\cos A\sin2\Delta=\left(\frac{\cos(A+\varepsilon)\cos(A-\varepsilon)}{\cos A+\sin\varepsilon}+\cos A+\sin\varepsilon\right)\sin\Delta\cos\Delta,
\end{aligned}
\]
\noindent setzt man weiter
\[
\begin{array}{@{}l@{}}
\tfrac{1}{2}\cos(A+\varepsilon)\sin\Delta=\sin\zeta\sin P\\[2pt]
\tfrac{1}{2}(\cos A+\sin\varepsilon)\cos\Delta=\sin\zeta\cos P\\[2pt]
\dfrac{\cos(A-\varepsilon)}{\cos A+\sin\varepsilon}\cos\Delta=\cos\zeta\sin Q\\[8pt]
\sin\Delta=\cos\zeta\cos Q
\end{array}
\]
\noindent so wird:
\[
\begin{aligned}
\cos\delta\sin\alpha&=\sin2\zeta\sin(P-Q)\\
\cos\delta\cos\alpha&=\sin2\zeta\cos(P-Q)
\end{aligned}
\qquad\text{also}\qquad
\begin{aligned}
\delta&=90^0-2\zeta\\
\alpha&=P-Q.
\end{aligned}
\]
\noindent Die numerische Rechnung ergibt
\[
\begin{aligned}
\sin\zeta\sin P&=(7{,}6034274)\sin\Delta\\
\sin\zeta\cos P&=(9{,}5848857)\cos\Delta\\
\cos\zeta\sin Q&=(9{,}9652653)\cos\Delta\\
\cos\zeta\cos Q&=\sin\Delta,
\end{aligned}
\]
\noindent wo die eingeklammerten Zahlen Logarithmen sind.

Die etwas abweichenden Werte von \textsc{Gauss} erhält man, wenn man bemerkt, dass die Grössen \(\cos\zeta\sin Q\) und \(\cos\zeta\cos Q\) mit einem konstanten Faktor versehen werden können. Der Logarithmus dieses Faktors \HistoricalHead{387}{R}{PRAECESSION.}\HistoricalFoot{}{49*}\SourceLeaf{392}bei \textsc{Gauss}' Werten findet sich aus der Vergleichung mit den obigen zu 9,9999965; möglicherweise ist dies die Grösse \(\cos\frac{31}{2}\,\Theta\), die bei der Reduktion des Arguments \(\Delta\) von 1781 auf 1750 aufgetreten sein könnte. Es ist nämlich:
\[
2\Delta-90^0=B_{1781}+\Theta\,(t-1781)=B_{1750}+31\,\Theta+\Theta\,(t-1781)=B_{1781}-31\,\Theta+\Theta\,(t-1750).
\]

\textit{Zu Notiz} IV: Zur Erleichterung der Uebersicht der Formeln mögen noch die folgenden angeführt werden:
\[\adjustbox{max width=\linewidth}{$\displaystyle 
\mathrm{tg}\,(p-q)=\frac{\sin\alpha'\cos\delta\cos\delta'+\sin\alpha\sin\delta\sin\delta'-\sin\alpha}{(\sin\delta'-\sin\delta)\cos\alpha}=\frac{\sin\alpha\cos\delta\cos\delta'+\sin\alpha'\sin\delta\sin\delta'-\sin\alpha'}{(\sin\delta-\sin\delta')\cos\alpha'}
$}\]
\[
\sin\,(N+M)\sin 2u=\cos\delta\cos\alpha\qquad\qquad\qquad\sin\,(N+M)\sin 2u'=\cos\delta'\cos\alpha'
\]
\[
\begin{aligned}
\frac{\cos\,(N+M)}{\sin\,(N-M)}&=\frac{\sin A}{\sin\varepsilon}=\frac{\sin\alpha'\sin\delta\cos\delta'-\sin\alpha\cos\delta\sin\delta'}{\sin\delta'-\sin\delta}\\
\frac{\cos\,(N+M)}{\cos\,(N-M)}&=\frac{\sin A}{\cos\varepsilon}=\frac{\sin\alpha'\sin\delta\cos\delta'-\sin\alpha\cos\delta\sin\delta'}{\cos\delta'\sin\alpha'-\cos\delta\sin\alpha}.
\end{aligned}
\]
\hfill\textsc{Brendel}.

\nopagebreak[4]\begin{center}\rule{4.5cm}{0.4pt}\end{center}
\par\endgroup

%% ---- begin parts/verschiedenes_10_393_394.tex (inlined; the line after its last line continues the line that input it)
\par\begingroup\setlength{\emergencystretch}{3em}\tolerance=1000
\par\Needspace{13\baselineskip}\SourceLeaf{393}\HistoricalHead{388}{L}{SPHÄRISCHE UND PRAKTISCHE ASTRONOMIE. BRIEFWECHSEL.}
\medskip
\begin{center}[10.]\end{center}\nopagebreak[4]
\begin{center}{\large [ÜBER DIE GRÖSSENORDNUNGEN DER FIXSTERNE.]}\end{center}\nopagebreak[4]
\begin{center}\rule{.72\linewidth}{.4pt}\\[2pt]{\small [\textsc{Wilhelm Olbers}, \textit{Sein Leben und seine Werke}, II\,2, Berlin 1909.}\\[-2pt]\rule{.72\linewidth}{.4pt}\end{center}
\par\Needspace{7\baselineskip}\begin{center}\textsc{Gauss} an \textsc{Olbers}, Göttingen, 18. März 1821.\end{center}\nopagebreak[4]
\noindent. . . . . . . . . . . .

Was die Grössenordnungen der Fixsterne betrifft, so kann ich nicht leugnen, dass es mir immer am \textls[120]{zweckmässigsten} geschienen hat, das Normallicht der einzelnen Ordnungen in geometrischer Progression abnehmen zu lassen. Denn die Natur schneidet keine Ordnungen ab, sondern lediglich unsere Willkür. \textsc{Lalande} hat dieses \textls[120]{Prinzip} auch ausdrücklich ausgesprochen, indem er den Exponenten \(=\tfrac{1}{4}\) setzt, welches aber wohl etwas zu viel, d. i. der Nenner zu gross ist, Conn[aissance] des tems XV. p. 383. Es scheint mir auch natürlich, dass diejenigen, die zuerst Ordnungen für die mit blossen Augen sichtbaren [Sterne] festgesetzt haben, wohl ein solches \textls[120]{Prinzip} eigentlich befolgt haben, wenngleich ohne sich desselben klar bewusst zu sein. Uebrigens gebe ich Ihnen gern und um so lieber zu, dass der Lichtabfall von den Sternen 6. bis 7. Grösse geringer sei als von der 1. zur 2., da ich hierin Ihrem geübtern Auge mehr traue als meinem eignen, so wie auch mein eignes Auge eben so urtheilen würde, wenn auch die hellern Sterne, die man zur ersten Grösse zählt, mit zugezogen werden. Dagegen würde ich wirklich das \textls[120]{Durchschnitts}verhältniss der Sterne 2. zur 3., das der 3. zur 4. etc. ungefähr für das nämliche gehalten haben, wie das der 7. zur 8., indem ich nämlich die Vorstellung der Sterne 7. u[nd] 8. Grösse aus der Bezeichnung der \textit{hist}[\textit{oire}] \textit{cél}[\textit{este}], die hierin gleichsam die Gesetzgeberin war, annehme. Gewiss würde es recht wünschenswerth sein, wenn man durch wirkliche pho\HistoricalHead{389}{R}{GRÖSSENORDNUNGEN DER FIXSTERNE.}\SourceLeaf{394}tometrische Messungen über das Lichtverhältniss der Sterne mehr ins Klare käme u[nd] dann würde ich der Meinung sein, dass es am vortheilhaftesten wäre
\[
\sqrt[4]{\frac{\text{Licht der Sterne, die unbestritten zur 2. Klasse gehören}}{\text{Licht der Sterne, die zur 6. Klasse gezählt \textls[120]{sind}}}}=\omega
\]
\noindent gesetzt, die nächste ganze Zahl zu
\[
2+\frac{\log\dfrac{\text{Normallicht der 2. Klasse}}{\text{Licht eines Sterns}}}{\log\omega}
\]
\noindent als die Ordnungszahl zu betrachten, alle zur ersten Klasse zählend, wo der Werth dieser Formel \(<1\frac{1}{2}\) wäre. Salvis melioribus . . . . . . . . . . . . . .

\nopagebreak[4]\begin{center}\rule{1.5in}{0.4pt}\end{center}
\par\endgroup

%% ---- begin parts/verschiedenes_11_395_398.tex (inlined; the line after its last line continues the line that input it)
\par\begingroup\setlength{\emergencystretch}{3em}\tolerance=1000
\par\Needspace{13\baselineskip}\SourceLeaf{395}\HistoricalHead{390}{L}{SPHÄRISCHE UND PRAKTISCHE ASTRONOMIE.\quad NACHLASS.}
\medskip
\begin{center}[11.]\end{center}\nopagebreak[4]
\begin{center}\large [ÜBER DIE FREQUENZ VON OPTISCHEN DOPPELSTERNEN.]\end{center}\nopagebreak[4]
\begin{center}\rule{.6\textwidth}{.4pt}\\[2pt]{\small [Handschriftliche Eintragung in Handbuch Be (19), Seite 260.]}\\[-2pt]\rule{.6\textwidth}{.4pt}\end{center}\nopagebreak[4]
\begin{center}Doppelsterne, wo die Distanz nicht über \(\lambda\) Secunden.\end{center}
Auf einem Theile der Himmelskugel, dessen Fläche \(=4\,\pi k\), befinden sich \(k M\) Sterne ohne Regel zerstreuet.

Die Wahrscheinlichkeit, dass darunter sich befinden
\[
\begin{array}{@{}l@{\qquad\qquad}c@{\qquad\quad}l@{}}
\text{Doppelsterne} & \text{ist:} & \\[4pt]
\phantom{Dopp}0 & e^{-\omega} & \\[4pt]
\phantom{Dopp}1 & \omega e^{-\omega} & \\[4pt]
\phantom{Dopp}2 & {}^{1}\!/_{2}\,\omega\omega e^{-\omega} & \text{wo}\quad \omega=\dfrac{\lambda\lambda MMk}{8.206\,265^{2}} \\[4pt]
\phantom{Dopp}3 & {}^{1}\!/_{6}\,\omega^{3}e^{-\omega} & \\[4pt]
\phantom{Dopp}4 & {}^{1}\!/_{24}\,\omega^{4}e^{-\omega} & \\[4pt]
\multicolumn{2}{@{}l}{\hspace{5em}\text{u. s. w.}} &
\end{array}
\]
\noindent\hspace*{\parindent}Mittlere zu erwartende Anzahl \(=\omega\).

\vspace{\baselineskip}
\par\Needspace{7\baselineskip}\begin{center}BEMERKUNGEN.\end{center}\nopagebreak[4]
{\small Wenn zunächst Ein Stern auf der gegebenen Himmelsfläche vorhanden ist, so ist die Wahrscheinlichkeit, dass ein zweiter innerhalb eines mit dem Radius \(\lambda\) um den ersten beschriebenen Kreises fällt, gleich \(\alpha=\frac{\lambda^{2}}{4k}\). Zur Vereinfachung der Aufgabe werde weiterhin angenommen, dass Sterne, deren Abstand kleiner als \(\lambda\) ist, zusammenfallen und dass jeder neu hinzukommende Stern, der kein Doppelstern ist, eine Fläche vom Inhalt \(\lambda^{2}\pi\) besetzt. Unter dieser Annahme wird bei Hinzukommen eines weiteren Sterns die besetzte Fläche zu klein angenommen, wenn dieser ein Doppelstern ist, dagegen zu gross, wenn er keiner ist. Doch kommt dieser Fehler nicht in Betracht, wenn die gegebene Himmelsfläche nicht äusserst dicht mit Sternen besetzt ist, also Doppelsterne nicht übermässig häufig sind. Die \textsc{Gauss}schen Formeln beanspruchen für diesen Fall keine Giltigkeit. Die Wahrscheinlichkeit, dass unter \(i\) Sternen sich kein Doppel\HistoricalHead{391}{R}{FREQUENZ VON DOPPELSTERNEN.}\SourceLeaf{396}stern befindet, ist daher
\[
W_0=(1-\alpha)(1-2\,\alpha)(1-3\,\alpha)\dots\Big\{1-(i-1)\,\alpha\Big\}.
\]
\noindent Die Wahrscheinlichkeit dagegen, dass alle Sterne zusammenfallen, dass also ein \(i\)-facher Stern vorhanden ist, der als gleichbedeutend mit \(i-1\) Doppelsternen gezählt wird, wäre
\[
W_{i-1}=\alpha^{i-1},
\]
\noindent welche Formel aber aus dem angegebenen Grunde nicht Stich hält.

Um den allgemeinen Ausdruck abzuleiten, denke man sich der Reihe nach je einen Stern hinzutretend; dann wird die Wahrscheinlichkeit, dass

\noindent\hspace*{6em}a) ein dritter Stern zum Doppelstern wird,\par
\noindent\hspace*{10em}1) und die beiden ersten zusammenfallen . . . . . . . \(\alpha^2\)\par
\noindent\hspace*{10em}2) und die beiden ersten nicht zusammenfallen . . . \((1-\alpha)\,2\,\alpha\)\par
\noindent\hspace*{6em}b) der dritte Stern kein Doppelstern ist,\par
\noindent\hspace*{10em}1) und die beiden ersten zusammenfallen . . . . . . . \(\alpha\,(1-\alpha)\)\par
\noindent\hspace*{10em}2) und die beiden ersten nicht zusammenfallen . . . \((1-\alpha)(1-2\,\alpha)\).

Beim Hinzukommen eines vierten Sterns wird die Wahrscheinlichkeit, dass dieser ein Doppelstern:
\begin{center}
\begin{tabular}{@{}c@{\quad}c@{\quad}l@{\quad}l@{\quad}l@{}}
im & Falle & a\,1) & . . . & \(\alpha^3\)\\
» & » & a\,2) & . . . & \((1-\alpha)\,(2\,\alpha)^2\)\\
» & » & b\,1) & . . . & \(\alpha(1-\alpha)\,2\,\alpha\)\\
» & » & b\,2) & . . . & \((1-\alpha)\,(1-2\,\alpha)\,3\,\alpha\)
\end{tabular}
\end{center}
\noindent und die Wahrscheinlichkeit, dass der vierte kein Doppelstern
\begin{center}
\begin{tabular}{@{}c@{\quad}c@{\quad}l@{\quad}l@{\quad}l@{}}
im & Falle & a\,1) & . . . & \(\alpha^2(1-\alpha)\)\\
» & » & a\,2) & . . . & \((1-\alpha)\,2\,\alpha\,(1-2\,\alpha)\)\\
» & » & b\,1) & . . . & \(\alpha(1-\alpha)(1-2\,\alpha)\)\\
» & » & b\,2) & . . . & \((1-\alpha)(1-2\,\alpha)(1-3\,\alpha)\).
\end{tabular}
\end{center}

Dehnt man die Betrachtung auf \(i\) Sterne aus, so findet man die Wahrscheinlichkeit, dass sich darunter Ein Doppelstern befindet, gleich
\[\adjustbox{max width=\linewidth}{$\displaystyle 
\begin{array}{@{}r@{\;\;}l@{}}
W_1= & \phantom{+}\;(1-\alpha)\,(1-2\,\alpha)\,(1-3\,\mathrm{a})\;\;.\;.\;.\;\Big\{1-(i-2)\,\alpha\Big\}(i-1)\,\alpha\\
& +\,(1-\alpha)\,(1-2\,\alpha)\,(1-3\,\alpha)\;\;.\;.\;.\;\Big\{1-(i-3)\,\alpha\Big\}(i-2)\,\alpha\Big\{\,1-(i-2)\,\alpha\Big\}\\
& +\,(1-\alpha)\,(1-2\,\alpha)\,(1-3\,\alpha)\;\;.\;.\;.\;\Big\{1-(i-4)\,\alpha\Big\}(i-3)\,\alpha\Big\{1-(i-3)\,\alpha\Big\}\;\Big\{1-(i-2)\,\alpha\Big\}\\
& +\cdot\;\;.\;\;.\;\;.\;\;.\;\;.\;\;.\;\;.\\
& +\,\alpha\,(1-\alpha)\,(1-2\,\alpha)(1-3\,\alpha)\;.\;.\;.\;\Big\{1-(i-2)\,\alpha\Big\}\\
= & \phantom{+}\;(1-\alpha)(1-2\,\alpha)\,(1-3\,\alpha)\;\;.\;.\;.\;\Big\{1-(i-2)\alpha\Big\}\;\alpha(1+2+3+\cdots+(i-1)).
\end{array}
$}\]

Die weitere Entwicklung gibt für das Vorhandensein von 2, 3, 4, . . . \(n\) Doppelsternen die Wahrscheinlichkeiten
\[
\begin{array}{@{}r@{\;=\;}l@{}}
W_2 & (1-\alpha)(1-2\,\alpha)\;\;.\;.\;.\;\Big\{1-(i-3)\,\alpha\Big\}\,\alpha^2k_2^{i+2}\\
W_3 & (1-\alpha)\,(1-2\,\mathrm{a})\;\;.\;.\;.\;\Big\{1-(i-4)\,\alpha\Big\}\,\alpha^3\,k_3^{i-3}\\
\multicolumn{2}{@{}l@{}}{.\;\;.\;\;.\;\;.\;\;.\;\;.\;\;.\;\;.\;\;.\;\;.\;\;.\;\;.\;\;.\;\;.\;\;.\;\;.}\\
W_n & (1-\alpha)\,(1-2\,\alpha)\;\;.\;.\;.\;\Big\{1-(i-n-1)\,\alpha\Big\}\,\alpha^n\,k_n^{i-n},
\end{array}
\]
\noindent wo die \(k_n^\nu\) die Kombinationen der Elemente 1, 2, 3, . . . \((\nu-1)\) zur \(n\). Klasse mit Wiederholung bedeuten und zwar aufgefasst als Produktsummen, also\SourceLeaf{397}\HistoricalHead{392}{L}{SPHÄRISCHE UND PRAKTISCHE ASTRONOMIE.\quad BEMERKUNGEN.}
\[
\begin{aligned}
k_1^\nu&=1+2+3+\cdots+(\nu-1)\\
k_2^\nu&=1\,.\,1+1\,.\,2+1\,.\,3+\cdots+1\,.\,(\nu-1)\\
&\hphantom{{}=1\,.\,1}+2\,.\,2+2\,.\,3+\cdots+2\,(\nu-1)\\
&\hphantom{{}=1\,.\,1+1\,.\,2}+3\,.\,3+\cdots+3\,(\nu-1)\\
&\hphantom{{}=1\,.\,1+1\,.\,2+1\,.\,3}+\;.\;\;.\;\;.\;\;.\;\;.\;\;.\;\;.\;\;.\\
&\hphantom{{}=1\,.\,1+1\,.\,2+1\,.\,3+\cdots}+(\nu-1)^2\\
\text{u. s. w.}&
\end{aligned}
\]

Die vorstehenden Ausdrücke sind, unter den gemachten Voraussetzungen, streng. Da aber \(i\) eine grosse Zahl bedeuten soll, so sind sie zur Rechnung ungeeignet und können näherungsweise, wie folgt, umgeformt werden, wobei sich die von \textsc{Gauss} aufgezeichneten Formeln ergeben.

Man hat, wenn \(s\alpha<1\) ist:
\[
(1-\alpha)\,(1-2\,\alpha)\;\ldots\;(1-s\alpha)=e^{-\alpha R_1^{(s)}-\frac{1}{2}\alpha^2R_2^{(s)}-\frac{1}{3}\alpha^3R_3^{(s)}-\cdots}
\]
\noindent wo \(R_i^{(s)}=\sum\limits_1^s n^i\) die \textsc{Bernoulli}schen Polynome sind, also
\[
R_1^{(s)}=\frac{s\,(s+1)}{2},\quad R_2^{(s)}=\frac{s}{6}\,(2\,s^2+3\,s+1)\quad\text{u. s. w.}
\]
\noindent Die Reihe im Exponenten konvergiert für \(s\alpha<1\), wird aber divergent (asymptotisch), wenn man nach Potenzen von \(s\) ordnet.

Ist \(s\alpha\) klein, so ist genähert:
\[
(1-\alpha)(1-2\,\alpha)\;\ldots\;(1-s\,\alpha)=e^{-\frac{1}{2}s^2\alpha}.
\]

Ist ferner, wie vorausgesetzt, \(\alpha\) sehr klein, \(i\) gross, aber \(i\alpha\) klein (\(i^2\alpha\) von endlicher Grössenordnung) und \(n\) klein im Vergleich mit \(i\), so kann man setzen;
\[
(1-\alpha)\,(1-2\,\alpha)\;\ldots\;\bigl\{1-(i-n-1)\,\alpha\bigr\}=e^{-\frac{1}{2}i^2\alpha}.
\]

Mit der Bezeichnung von \textsc{Gauss} ist \(\frac{1}{2}i^2\alpha=\omega\), also
\[
W_0=e^{-\omega}
\]
\noindent und zunächst
\[
W_n=\alpha^n e^{-\omega}k_n^{i-n}.
\]

Zur Entwicklung der Produktsummen \(k_n^{i-n}\) kann man die Funktionen betrachten:
\[
\begin{aligned}
f_1\,(m,\nu)&=m+(m+1)+(m+2)+\cdots+(\nu-1)\\
f_2\,(m,\nu)&=mf_1\,(m,\nu)+(m+1)\,f_1\,(m+1,\nu)+\cdots+(\nu-1)^2\\
f_3\,(m,\nu)&=mf_2\,(m,\nu)+(m+1)\,f_2\,(m+1,\nu)+\cdots+(\nu-1)^3\\
\text{u. s. w.,}&
\end{aligned}
\]
\noindent wonach
\[
f_1\,(m,\nu)=\frac{\nu\,(\nu-1)-m\,(m-1)}{2},
\]
\noindent und mit Hilfe der \textsc{Euler}schen Summenformel
\[
f_n\,(m,\nu)=\sum_m^{\nu-1}xf_{n-1}\,(x,\nu)=\int_m^\nu xf_{n-1}\,(x,\nu)\,dx-\Bigl|\tfrac{1}{2}\,y-\frac{B_1}{2\,!}\,y'+\frac{B_2}{4\,!}\,y'''-+\cdots\Bigr|_m^\nu,
\]
\noindent wo \(y=xf_{n-1}\,(x,\nu)\) gesetzt ist.

Die strenge Entwicklung dieser Ausdrücke gibt der Reihe nach
\[\adjustbox{max width=\linewidth}{$\displaystyle 
\begin{aligned}
f_2\,(m,\nu)&=\tfrac{1}{24}\bigl\{3\,(\nu^2-m^2)^2-2\,(\nu-m)\,(\nu^2-2\,\nu m-5\,m^2)-3\,(\nu-m)\,(\nu+3\,m)+2\,(\nu-m)\bigr\}\\
f_3\,(m,\nu)&=\tfrac{1}{48}\bigl\{(\nu^2-m^2)^3+(\nu-m)\,(\nu^2-m^2)\,(\nu^2+4\,\nu m+7\,m^2)-(\nu-m)\,(3\,\nu^3+5\,\nu^2m-7\,\nu m^2-17\,m^3)\\
&\hphantom{{}=\tfrac{1}{48}\bigl\{(\nu^2-m^2)^3+(\nu-m)\,(\nu^2-m^2)}-(\nu-m)\,(\nu^2+6\,\nu m-17\,\nu^2)+2\,(\nu-m)\,(\nu+3\,m)\bigr\}\\
\text{u. s. w.}&
\end{aligned}
$}\]
\par\Needspace{4\baselineskip}\SourceLeaf{398}\HistoricalHead{393}{R}{FREQUENZ VON DOPPELSTERNEN.}\HistoricalFoot{XI1.}{50}
Wird \(\nu\) als sehr gross vorausgesetzt, so dass nur die höchste Potenz in diesen Ausdrücken berücksichtigt zu werden braucht, so kann, weil \(m<\nu\) ist, gesetzt werden:
\[
f_n(m,\nu)=\int\limits_m^\nu xf_{n-1}(x,\nu)\,dx,
\]
\noindent womit man die Näherungswerte erhält:
\[
\begin{aligned}
f_1(m,\nu)&=\tfrac{1}{2}(\nu^2-m^2)\\
f_2(m,\nu)&=\frac{1}{2\,.\,4}(\nu^2-m^2)^2\\
&\phantom{=}\;.\;\;.\;\;.\;\;.\;\;.\;\;.\;\;.\;\;.\;\;.\\
f_n(m,\nu)&=\frac{1}{n!}\left(\frac{\nu^2-m^2}{2}\right)^n,
\end{aligned}
\]
\noindent also
\[
f_n(0,\nu)=\frac{1}{n!}\left(\frac{\nu^2}{2}\right)^n.
\]
\noindent Da nun \(k_n^{i-n}=f_n(0,i-n-1)\), so wird, wenn wieder \(n\) klein im Vergleich mit \(i\) angenommen wird,
\[
k_n^{i-n}=\frac{1}{n!}\left(\frac{i^2}{2}\right)^n
\]
\noindent also
\[
W_n=\frac{1}{n!}\,\omega^n e^{-\omega}
\]
\noindent und dies ist die \textsc{Gauss}sche Formel.

\par\Needspace{18\baselineskip}Für die »mittlere zu erwartende« d.\,h. die wahrscheinlichste Anzahl von Doppelsternen, entsprechend dem Maximum von \(W_n\) ergibt sich \(n=\omega\); die Rechnung bei Annahme von \(kM=100\,000\) Sternen führt in den \textsc{Herschel}schen Klassen zu den Werten:
\begin{center}
\begin{tabular}{r@{\qquad\qquad}r}
\(\lambda\) & \(n\)\\[2pt]
\(1''\) & \(0{,}03\)\\
\(2''\) & \(0{,}12\)\\
\(4''\) & \(0{,}47\)\\
\(8''\) & \(1{,}88\)\\
\(12''\) & \(4{,}23\)\\
\(16''\) & \(7{,}52\)\\
\(24''\) & \(16{,}92\)\\
\(32''\) & \(30{,}09.\)
\end{tabular}
\end{center}
\nopagebreak[4]\begin{flushright}\textsc{Brendel}.\end{flushright}\par}
\nopagebreak[4]\begin{center}\rule{.3\textwidth}{.4pt}\end{center}
\par\endgroup

%% ---- begin parts/verschiedenes_12_399_401.tex (inlined; the line after its last line continues the line that input it)
\par\begingroup\setlength{\emergencystretch}{3em}\tolerance=1000
\par\Needspace{13\baselineskip}\SourceLeaf{399}\HistoricalHead{394}{L}{SPHÄRISCHE UND PRAKTISCHE ASTRONOMIE. BRIEFWECHSEL.}
\medskip
\begin{center}[12.]\\[.6ex]
{\large [ÜBER EIN MIKROMETER\\
ZUR BEOBACHTUNG VON KOMETEN AM MERIDIANKREISE.]}\\[1ex]
\rule{.8\textwidth}{.4pt}\\[-.2ex]
{\small [Briefwechsel zwischen \textsc{Gauss} und \textsc{Schumacher}, Band IV. V., Altona 1862/63.]}\\[-1.2ex]
\rule{.8\textwidth}{.4pt}\end{center}\nopagebreak[4]

\begin{center}\textsc{Schumacher} an \textsc{Gauss}, Altona, 8. October 1844.\end{center}\nopagebreak[4]
\noindent\hspace*{\parindent}\{. . . . . . Ich muss es in meinem Briefe vergessen haben, zu bemerken, dass sie [eine Beobachtung des Kometen 1844 I am Altonaer Meridiankreise] an den beiden letzten Fäden gemacht ist, weil da erst der Comet sichtbar ward. Bei den anderen Beob[achtungen] ist er nicht an den Fäden beobachtet, weil er gar keine Beleuchtung wegen des Mondscheins ertrug, sondern an einem sehr kleinen Kreismicrometer, das der seelige \textsc{Repsold} in das Feld des Meridiankreises gesetzt hat, und das auch im dunkelen Felde sichtbar ist, und in dessen Mitte man zur Declinationsbestimmung den Cometen scharf einstellen kann. Die AR wird aus An- und Austritten am äussern und innern Rande beobachtet und beruhet also im Allgemeinen auf 4 Zeitmomenten. Ich glaube, diese Beob[achtungen] sind bedeutend sicherer als die \textsc{Rümker}schen, der ebenso wenig in seinem Meridiankreise den Cometen \textls[120]{mit} Beleuchtung, und die Fäden \textls[120]{ohne} Beleuchtung sehen kann. Er hilft sich damit, dass er abwechselnd beleuchtet und verdunkelt, und das Bild des Cometen ohne Beleuchtung auf die Fäden mit Beleuchtung bezieht . . . . . .\}

\bigskip
\par\Needspace{7\baselineskip}\begin{center}\textsc{Gauss} an \textsc{Schumacher}, Göttingen, 14. October 1844.\end{center}\nopagebreak[4]
Ich danke Ihnen . . . . . für die Erläuterung der Art, wie die Cometenbeobachtungen in Altona angestellt werden. Hoffentlich geben Sie in dem expromittirten Artikel in den nächsten A[stronomischen] N[achrichten] eine \HistoricalHead{395}{R}{KOMETENOCULAR.}\HistoricalFoot{}{50*}\SourceLeaf{400}detaillirte Nachricht über die Art, \textls[120]{wie} Ihr Kreismikrometer angebracht ist, und über die Dimensionen, oder, wenn dies nicht an jenem Orte geschehen wird, theilen Sie mir eine solche Nachricht gelegentlich mit. Wenn dies Mikrometer nicht ganz unabhängig vom Fadensysteme sein soll, so würde bei meinem Meridiankreis es einige Schwierigkeiten haben, es \textls[120]{in derselben Ebene}, worin die Fäden sind, anzubringen, und würde, um Platz zu gewinnen, der äusserste Faden wohl weggenommen werden müssen. Für schickliche Dimensionen würde ich halten, die Metallbreite des Ringes etwa 1 Millimeter gross zu nehmen, und eben so gross den innern Durchmesser. Bei meinem Instrument werden 2 Bogenminuten etwa durch \textsuperscript{7}/\textsubscript{8} Millimeter repräsentirt. Uebrigens ist mir noch nicht klar, wie es möglich ist, auf diese Art gute Rectascensionen zu erhalten. Dass man mit vieler Schärfe beurtheilen kann, ob der Komet in der Mitte eines sehr kleinen Kreises ist, begreife ich wohl, aber da man, um dies möglichst scharf zu haben, doch wenigstens eine Nachhülfe machen muss, wenn der Komet schon im innern Raum ist, so passen die beiden ersten Appulse nicht zu dem 3 und 4 ten. Ich habe gedacht, ich wollte in meinem Instrument anstatt eines kleinen Kreises lieber zwei verticale Streifen, jeden 1 Mill[imeter] breit, den einen vor dem ersten, den andern nach dem letzten Faden anbringen; dies gäbe auch 4 Appulse für die Rectascension, und wäre es dabei gleichgültig, ob schon genau auf die Höhe gestellt ist oder nicht. Die Declination dächte ich, müsste sich bei einem lichtstarken Kometen auch ohne Lampenbeleuchtung beobachten lassen, indem der Comet selbst die beiden horizontalen Fäden (zumal wenn sie \textls[120]{nicht gar zu fein} sind), \textls[120]{während er auf ihnen bleibt}, nothdürftig sichtbar machen sollte. Ich werde nächstens versuchen, ob dies bei dem jetzigen Cometen der Fall ist. Jedenfalls hätte dann dies das Angenehme, dass zwischen den einzelnen Operationen, aus denen eine vollständige Beobachtung besteht, hinlänglich Zeit bleibt, so dass nichts übereilt zu werden braucht . . . . .

\par\Needspace{7\baselineskip}\begin{center}\textsc{Gauss} an \textsc{Schumacher}, Göttingen, 18. Juni 1845.\end{center}\nopagebreak[4]
\noindent . . . . . . . Wenn Sie zufällig meinen Brief aufgehoben haben, werden Sie die Stelle, wo ich meine Idee für das Cometenocular angegeben habe, leicht finden. Er muss um oder nach der Mitte October 1844 geschrieben sein. \HistoricalHead{396}{L}{SPHÄRISCHE UND PRAKTISCHE ASTRONOMIE. VERÖFFENTLICHUNG.}\SourceLeaf{401}Denn Ihr Brief vom 25. October bezieht sich darauf, indem Sie sagen, Sie wollen sie selbst bald ausführen lassen. Meine Vorrichtung ist nichts als ein Gitterwerk. Die Metallstreifen haben eine Breite von \(1\,{}^{3}\!/_{4}\) Minute, die verticalen Zwischenräume sind \(2'\,50''\), und ebenso gross der horizontale, so dass 3\,[\begingroup\GaussNewcommand{\thefootnote}{*)}\footnotemark\GaussNewcommand{\thefootnote}{[*)}\footnotetext{\textsc{Gauss} schreibt 4.]}\endgroup] quadratische Oeffnungen erscheinen. Ausserdem geht durch das Centrum ein verticaler und ein horizontaler Spinnenfaden; bei Tage, oder bei Nacht, wo das Feld beleuchtet ist, hat man für Rectascension 9 Phasen. Für Cometen, wenn die Fäden sich nicht erkennen lassen, 8. In solchem Falle wird man den Cometen mit aller hinreichenden Schärfe doch auf die horizontale Mitte bringen können, da sich auch ohne Beleuchtung doch die Fensterchen erkennen lassen. Bei unserm Cometen konnte ich, obgleich ich keine Beleuchtung gebrauchte, doch nothdürftig auch die Fäden erkennen. Ich habe schon bemerkt, dass ich eine besondere, mit allem Zubehör versehene Röhre für diese Vorrichtung habe machen lassen, sie hat aber dieselben \textls[120]{Gewinde}, wie das Originalrohr, so dass ich, ausser dem neu von \textsc{Meyerstein} angefertigten Ocular, auch die 4 ursprünglichen nach Belieben einschrauben kann. Es beobachtet sich recht angenehm daran. Wollen Sie sich selbst einen ähnlichen Apparat machen lassen, so können Sie ohne Nachtheil die zwei horizontalen Metallstreifen etwas schmaler machen lassen, als die verticalen. Sonst halte ich die von mir gewählten Dimensionen für recht schicklich. . . . . . .
\begin{center}
\GaussFigure{o-047}{\begin{tikzpicture}[scale=1.5]
\draw[line width=.5pt] (0,0) circle (1);
\begin{scope}
\clip (-1.01,-1.02) rectangle (1.01,1.02);
\draw[line width=1.6pt] (-0.19,-1.0) -- (-0.19,1.0);
\draw[line width=1.6pt] (0.19,-1.0) -- (0.19,1.0);
\draw[line width=.5pt] (-0.07,-1.0) -- (-0.07,1.0);
\draw[line width=.5pt] (0.07,-1.0) -- (0.07,1.0);
\draw[line width=.4pt,dash pattern=on 3pt off 1.5pt] (0,-1.0) -- (0,1.0);
\draw[line width=1.6pt] (-1.0,0.09) -- (1.0,0.09);
\draw[line width=1.6pt] (-1.0,-0.09) -- (1.0,-0.09);
\draw[line width=.5pt] (-1.0,0.03) -- (1.0,0.03);
\draw[line width=.5pt] (-1.0,-0.03) -- (1.0,-0.03);
\end{scope}
\end{tikzpicture}}
\end{center}
\nopagebreak[4]\begin{center}\rule{8em}{.4pt}\end{center}
\par\endgroup

%% ---- begin parts/schmidt_anzeige_402_406.tex (inlined; the line after its last line continues the line that input it)
\par\begingroup\setlength{\emergencystretch}{3em}\tolerance=1000
\par\Needspace{13\baselineskip}\SourceLeaf{402}\HistoricalHead{397}{R}{ANZEIGE.}
\medskip
\begin{center}\rule{.6\textwidth}{.4pt}\\[2pt]{\small Göttingische gelehrte Anzeigen, 45. Stück, 17. März 1828.}\\[-2pt]\rule{.6\textwidth}{.4pt}\end{center}

Bei Vandenhoek \& Ruprecht: \textit{Theorie der astronomischen Strahlenbrechung} von Dr. J. C. \textsc{Eduard Schmidt}, Privatdozenten auf der Universität zu Göttingen. VI und 102 Seiten in 4. 1828.

Die Bestimmung der wahren Grösse der Refraction, welche ein von einem Gestirn zur Erde gelangender Lichtstrahl bei seinem Durchgang durch die Luft erleidet, ist bei der Reduction der astronomischen Beobachtungen ein so wichtiges Element, dass ein Beitrag zu den von den berühmtesten Mathematikern über diesen Gegenstand angestellten Untersuchungen den Astronomen immer willkommen sein wird. Der Verf. der vorliegenden Schrift ist bei seinen Untersuchungen vorzüglich darauf ausgegangen, die Refractionen bloss aus solchen Bestimmungen herzuleiten, die ohne vorhergegangene astronomische Beobachtungen sich darstellen liessen; denn die Refractionsconstante, welche \textsc{Delambre} aus astronomischen Beobachtungen berechnet hat, lässt sich gleichfalls, wie \textsc{Biot} und \textsc{Arago} gethan haben, aus dioptrischen Versuchen herleiten.

Indem der Verf. den Satz zum Grunde legt, dass die Brechung der Lichtstrahlen aus einer Anziehung der brechenden Materie auf das Licht, die nur in unmerklichen Entfernungen wirkt, hervorgebracht wird, beweist derselbe zuerst, dass die Summe aller einzelnen Anziehungen der einzelnen Theile der brechenden Materie immer nach der Linie gerichtet sein wird, welche durch das angezogene Lichttheilchen gelegt ist und senkrecht auf der brechenden Oberfläche steht. Aus dieser Eigenschaft wird dann die Differentialgleichung der Bahn des Lichttheilchens in Polarcoordinaten und der Differentialausdruck der Refraction abgeleitet, dessen Integration sogleich in dem Fall bewerkstelligt werden kann, wenn die Erde als eben angenommen wird, weil dann die Abnahme der Dichtigkeit der Atmosphäre nicht weiter in Betracht kommt.

Um nun aber die Differentialformel der Refraction in demjenigen Fall, \HistoricalHead{398}{L}{SPHÄRISCHE UND PRAKTISCHE ASTRONOMIE.\quad VERÖFFENTLICHUNG.}\SourceLeaf{403}welcher in der Natur stattfindet, integriren zu können, muss man nothwendigerweise das Gesetz bestimmen, welches die Abnahme der Dichtigkeit in den verschiedenen Höhen über der Erdoberfläche befolgt. Diese Dichtigkeit hängt von der Temperatur und dem Druck ab, der in den verschiedenen Luftschichten stattfindet, und der Verf. nimmt für den Ausdruck der Temperatur die Formel
\[
\frac{1+0{,}00375\,t}{1+0{,}00375\,t'}=1-\frac{z}{b}
\]
\noindent an, wo \(t\) die Temperatur nach dem Centesimalthermometer in der Entfernung \(z\) von der Oberfläche der Erde, \(t'\) die Temperatur an der Oberfläche selbst, und \(b\) die Höhe der Atmosphäre bedeutet. Diese Formel leistet allen Beobachtungen, die man über die Abnahme der Temperatur in höhern Luftschichten angestellt hat, im allgemeinen Genüge, indem die Abnahme der Temperatur gleichförmig gefunden wird, und sie ausserdem bei grösserer Kälte am Erdboden langsamer von Statten geht als bei höhern Temperaturen. Indem dieses Gesetz mit den allgemeinen Gesetzen des Gleichgewichts flüssig elastischer Körper verbunden wird, findet der Verf. das durch \(\omega\) bezeichnete Verhältniss der Dichtigkeit der Luft in der Entfernung \(z\) von der Erdoberfläche zu der Dichtigkeit an der Oberfläche selbst vermittelst der Formel
\[
\log.\,\omega=m\log\cdot\frac{a(b-z)}{b(a+2z)}-\log\cdot\frac{b-z}{b},
\]
\noindent wo \(a\) den Halbmesser der Erde \(=6\,366\,198\) Meter bedeutet und
\[
m=\frac{6{,}063976}{1+0{,}00375\,t'}
\]
\noindent genommen wird. Die noch übrig bleibende unbekannte Grösse \(b\) findet der Verf. aus den von \textsc{Gay Lussac} bei seiner Luftschiffahrt über Barometer und Thermometer angestellten Beobachtungen
\[
=49\,100\ \text{Meter},
\]
\noindent welche Zahl die Höhe der Atmosphäre ausdrückt. Hierauf folgen einige Vergleichungen der nach dieser Formel berechneten Dichtigkeiten mit denjenigen, welche man auf den Gipfeln verschiedener Berge beobachtet hat, und beide Resultate stimmen im Allgemeinen bis auf den 400\,sten Theil mit einander überein. Nur die Beobachtung auf dem Chimborasso macht eine Ausnahme, wo sich der Unterschied auf \(\frac{1}{64}\) beläuft. Dieser in der heissen Zone liegende \HistoricalHead{399}{R}{ANZEIGE.}\SourceLeaf{404}Berg musste aber, wie man leicht voraussehen konnte, eine andere Höhe der Atmosphäre geben als in der gemässigten Zone, und man findet für die heissen Gegenden eine Höhe der Atmosphäre von \(57\,500\) Meter, so dass also nach dem Aequator hin die Höhe zunimmt.

Die in den folgenden Paragraphen über die Ableitung der Höhe der Atmosphäre aus der Dämmerung angestellten Untersuchungen geben, jenachdem man die verschiedenen Bestimmungen der Astronomen über die Dauer der Dämmerung zum Grunde legt, sehr von einander abweichende Resultate, indem aus diesen die Höhe der Atmosphäre zwischen \(31\,900\) und \(67\,800\) Meter folgt, die aber doch im Mittel wieder auf die frühere Höhe zurückweisen.

Nachdem der Verf. die terrestrische Refraction betrachtet hat, geht derselbe zu der eigentlichen Entwicklung der Differentialformel für die astronomische Refraction über, deren Auseinandersetzung von \S\,\(13\) bis \S\,\(22\) dargestellt ist. Die dabei angewandten analytischen Transformationen und Integrationen, welche in völliger Allgemeinheit durchgeführt sind, so dass die gefundenen Formeln sich für jede beliebige Höhe der Atmosphäre anwenden lassen, übergehen wir, und bemerken nur dass in dem Fall der Horizontalrefraction sich die Reihe, welche die Refraction ausdrückt, durch die vom Herrn Hofrath \textsc{Gauss} in der Abhandlung \textit{Disquisitiones gen. circa Seriem inf.} Commentt. recent. Soc. Gott. Vol. II[\begingroup\GaussNewcommand{\thefootnote}{*)}\footnotemark\GaussNewcommand{\thefootnote}{[*)}\footnotetext{Werke III, S. 123 ff.]}\endgroup] eingeführte merkwürdige Function \(\Pi z\) angeben lässt. Der Verf. findet ihren Werth bei einem Barometerstande von \(76\) Centimeter und \(+\,2^0\,8\) nach dem Centesimalthermometer \(=36'\,4''\,8\).

Hierauf stellt der Verf. die gefundenen allgemeinen Formeln, vermöge der angegebenen Höhe der Atmosphäre von \(49\,100\) Meter, numerisch dar und berechnet daraus eine Tafel, welche bis zu \(70^0\) Zenithdistanz von Grad zu Grad, bis \(80^0\) durch halbe Grad, und von da bis \(90^0\) von zehn zu zehn Minuten durchgeführt ist. Dabei sind noch zwei Tabellen, die zur Correction der Refraction wegen des Barometers und Thermometers dienen, hinzugefügt, und ein darauf folgendes Beispiel erläutert den Gebrauch der Tafeln. Die hiebei gebrauchte Beobachtung ist bei einer scheinbaren Zenithdistanz von \(85^0\,59'\,41''\), bei einer Temperatur von \(-\,45^0\) Fahrenheit, und Barometerstand von \(29''\,32\) englisches Mass, gemacht, und die beobachtete Refraction beträgt \HistoricalHead{400}{L}{SPHÄRISCHE UND PRAKTISCHE ASTRONOMIE. VERÖFFENTLICHUNG.}\SourceLeaf{405}\(14'\,56''\), während die aufgestellte Theorie \(14'\,54''34\) also nur einen unmerklichen Unterschied gibt. Zur bessern Übersicht der Übereinstimmung der Theorie mit den Beobachtungen hat der Verf. eine Reihe beobachteter Refractionen in grossen Zenithabständen von \textsc{Bradley} und \textsc{Groombridge} aufgestellt, und es ergibt sich daraus, dass die Unterschiede mit abwechselnden Vorzeichen immer nur gering sind.

Die in den folgenden Paragraphen angestellten Untersuchungen enthalten eine Formel, die den Logarithmen der Refraction vermittelst der Logarithmen der Tangente der scheinbaren Zenithdistanz und einer zuzufügenden Correction angibt, nebst einer zweiten Formel, welche die Refraction ohne Rücksicht auf das Gesetz der Abnahme der Dichtigkeit bis zu einer ziemlich grossen Zenithdistanz darstellt. Hieran schliessen sich allgemeine Untersuchungen über die durch die Veränderung der Höhe der Atmosphäre hervorgebrachten Aenderungen der Refraction, wo der Verf. die Nothwendigkeit ausspricht, für jeden Beobachtungsort eine andere Tafel, wenigstens für die nahe am Horizont stattfindenden Refractionen, zu berechnen.

Das Ganze schliesst mit einer analytischen Untersuchung über die Aenderungen der Strahlenbrechung, wenn die Luftschichten das von \textsc{Pictet} und \textsc{Six} gefundene Gesetz der Temperatur beobachten, indem anfangs in geringen Höhen über der Erdoberfläche nach Sonnenuntergang die Temperatur zunimmt, und dann so abnimmt, dass in einer Höhe von 73 Meter die Wärme der an der Erde wieder gleichkommt. Das vom Verf. gewählte Beispiel in Zahlen zeigt, dass, wenn man an der Oberfläche und in der Höhe von 73 Meter die Temperatur \(=0\), in einer Höhe von 36,5 Meter die Temperatur \(=+2^0\) annimmt, die Horizontalrefraction um \(7'\,8''\,1\) grösser ausfällt als im gewöhnlichen Zustand der Atmosphäre, so dass in dem Theil der Luft von der Erdoberfläche bis zu einer Höhe von 73 Meter eine positive Refraction von \(753''\,1\) und eine negative von \(102''2\) stattfindet. In grössern Höhen wird der Unterschied unmerklich.

\nobreak\smallskip
\par\Needspace{7\baselineskip}\begin{center}BEMERKUNGEN.\end{center}\nopagebreak[4]
{\small Die in den Göttingischen Gelehrten Anzeigen erschienenen Besprechungen wissenschaftlicher Veröffentlichungen tragen nicht den Namen des Referenten; bei der Herausgabe der ersten sechs Bände dieser Werke hat \textsc{Schering} daher die Urheberschaft der von \textsc{Gauss} verfassten Rezensionen durch die Rechnungs\HistoricalHead{401}{R}{ANZEIGE.}\HistoricalFoot{XI1.}{51}\SourceLeaf{406}bücher der K. Gesellschaft der Wissenschaften feststellen müssen (Werke VI, S. 654). Seitdem ist in den Nachrichten der Gesellschaft aus dem Jahre 1887 als Ergänzungsheft ein Aufsatz von F. \textsc{Wüstenfeld}, „\textit{Die Mitarbeiter an den G. G. A. in den Jahren 1801 bis 1830}“ erschienen, in dem ein Verzeichnis der Verfasser aller Aufsätze und Besprechungen bis 1830 zusammengestellt ist. In diesem Verzeichnis ist auch die im Vorstehenden abgedruckte, im VI. Bande der Werke nicht aufgenommene, Besprechuug \textsc{Gauss} zugeschrieben, während andererseits als Verfasser der Werke VI, S. 489 abgedruckten Anzeige von \textsc{Zach}, \textit{Tabulae speciales aberrationis et nutationis}, nicht \textsc{Gauss}, sondern \textsc{Harding} angegeben ist.

Indessen scheint in dem Register von \textsc{Wüstenfeld} das Vorkommen von Irrtümern nicht ganz ausgeschlossen, da darin die Anzeigen von \textsc{Oltmans}, \textit{Conspectus longitudinum et latitudinum geographicarum} (G. G. A. 1808, S. 1928, Werke VI, S. 509) und die von \textsc{Mollweide}, \textit{De methodo ab Archimede adhibita etc.} (G. G. A. 1808, S. 49, Werke IV, S. 357), die anscheinend auch von \textsc{Gauss} herrühren, ganz fehlen.
\nopagebreak[4]\begin{flushright}\textsc{Brendel}.\end{flushright}\par}
\nopagebreak[4]\begin{center}\rule{.3\textwidth}{.4pt}\end{center}
\par\endgroup

\par\begingroup\NoSourceHead
\par\medskip\Needspace{7\baselineskip}\pdfbookmark[0]{Bewegung des Sonnensystems (ausgelassen)}{orig-div-410-0}\hypertarget{orig-div-410-0}{}\zlabel{orig-div-410-0}
\begin{center}\large Bewegung des Sonnensystems\end{center}
\noindent{\small\itshape [Der von Otto Birck bearbeitete Abschnitt mit den Briefen, Zeichnungen und Tabellen in der Anordnung der Druckausgabe (S.~405--506) ist in dieser Auswahl ausgelassen.]}\par\endgroup

%% ---- begin parts/berichtigungen_512_513.tex (inlined; the line after its last line continues the line that input it)
\par\begingroup\setlength{\emergencystretch}{3em}\tolerance=1000
\par\Needspace{13\baselineskip}\pdfbookmark[0]{BERICHTIGUNGEN UND ERGÄNZUNGEN.}{orig-div-512-0}\hypertarget{orig-div-512-0}{}\zlabel{orig-div-512-0}\SourceLeaf{512}\NoSourceHead\HistoricalFoot{}{64*}
\begin{center}{\large\textbf{BERICHTIGUNGEN UND ERGÄNZUNGEN.}}\end{center}\nopagebreak[4]

\noindent\hspace*{5em}\makebox[2.6em][l]{Seite}\makebox[2em][r]{33,} letzte Zeile anstatt Rendes lies Rendus.\\
\hspace*{5em}\makebox[2.6em][l]{\ »}\makebox[2em][r]{52,} Zeile 11 von unten anstatt dloss lies bloss.\\
\hspace*{5em}\makebox[2.6em][l]{\ »}\makebox[2em][r]{77,} Zeile 7 anstatt millim. lies milligr.\\
\hspace*{5em}\makebox[2.6em][l]{\ »}\makebox[2em][r]{154,} letzte Zeile anstatt \textsc{Plssöl}schen lies \textsc{Plössl}schen.\\
\hspace*{5em}\makebox[2.6em][l]{\ »}\makebox[2em][r]{272} Fussnote, letzte Zeile ist zu lesen: im Bande XII der Werke unter\\
\hspace*{5em}\makebox[4.6em]{}\quad den Nachträgen zu den gedruckten Briefwechseln\\
\hspace*{5em}\makebox[4.6em]{}\quad abgedruckt werden.\\
\hspace*{5em}\makebox[2.6em][l]{\ »}\makebox[2em][r]{314,} Zeile 10 von unten anstatt IV., S. 426 lies VI., S. 426.\\
\hspace*{5em}\makebox[2.6em][l]{\ »}\makebox[2em][r]{406,} letzte Zeile anstatt S. 452---453 lies S. 453---454.\\
\hspace*{5em}\makebox[2.6em][l]{\ »}\makebox[2em][r]{411,} \quad»\quad\ »\quad\ \ »\quad\ »\ \ »\quad\ \ »\quad\ »\ \ »\quad\ »\quad\ \ ».\\
\hspace*{5em}\makebox[2.6em][l]{\ »}\makebox[2em][r]{423,} Zeile 4 von unten anstatt S. 465 lies S. 467.\\
\hspace*{5em}\makebox[2.6em][l]{\ »}\makebox[2em][r]{424,} letzte Zeile anstatt S. 465 lies S. 467.\\
\hspace*{5em}\makebox[2.6em][l]{\ »}\makebox[2em][r]{440,} Zeile 7 von unten ist der Hinweis auf Anmerkung 39) zu streichen.\\
\hspace*{5em}\makebox[2.6em][l]{\ »}\makebox[2em][r]{444,} Zeile 3 von unten anstatt (Teil B III S. 4) lies S. 479.\\
\hspace*{5em}\makebox[2.6em][l]{\ »}\makebox[2em][r]{456,} letzte Zeile anstatt 478---479 lies 478.

\begin{center}\rule{8em}{0.4pt}\end{center}

\bigskip
Nachdem der Druck des vorliegenden Bandes bereits fertiggestellt war und der Band abgeschlossen werden sollte, wurden unter den alten Beobachtungsbüchern der Göttinger Sternwarte die bisher vermissten \textsc{Gauss}schen »\textit{Tagebücher}« über seine Beobachtungen am \textsc{Reichenbach}schen Passageninstrument und an den beiden Meridiankreisen von \textsc{Repsold} und \textsc{Reichenbach} aufgefunden. Es sind vier Bände mit den von \textsc{Gauss} eigenhändig eingetragenen Titeln:

1) Rechnungen und Notizen, die Beobachtungen an den Meridianinstrumenten betreffend.

2) Tagebuch der Beobachtungen am \textsc{Repsold}schen Meridiankreise.

3) Tagebuch der Beobachtungen am \textsc{Reichenbach}schen Mittagsfernrohr.

4) Tagebuch der Beobachtungen am \textsc{Reichenbach}schen Meridiankreise.

Die Bemerkungen in diesem Bande auf den Seiten 314, 316, 354 bis 357 bedürfen daher einer Ergänzung, auf die in dem in Band XI\,2 erscheinenden Aufsatz \textit{Über Gauss' astronomische Arbeiten} Rücksicht genommen werden wird. Wesentlich Neues, zur Veröffentlichung geeignetes Material ergeben die aufgefundenen Bände nicht. Die Ergebnisse von \textsc{Gauss}' Deklinationsbestimmungen konnten im Wesentlichen nach den im \textsc{Gauss}archiv vorhandenen Notizen bereits im vorliegenden Bande berücksichtigt werden. Die Rektaszensionsbestimmungen eignen sich kaum zur Veröffentlichung wegen des meist äusserst unzuverlässigen Ganges der Uhren, die \textsc{Gauss} zur Verfügung standen.

Im übrigen enthalten die aufgefundenen Bände auch nicht die bei der Beobachtung an den Instrumenten unmittelbar aufgezeichneten Protokolle, sondern eine saubere Reinschrift dieser und zwar im all\HistoricalHead{508}{L}{BERICHTIGUNGEN UND ERGÄNZUNGEN.}\SourceLeaf{513}gemeinen: auf dem linken Blatt die Uhrzeiten der Fadendurchgänge, Ablesung der Mikroskope oder Nonien, Barometerstand und Stand zweier Thermometer; auf dem rechten Blatt Mittel der auf dem Mittelfaden reduzierten Durchgänge und andere Reduktionen.

Die Bemerkungen auf Seite 314 des vorliegenden Bandes zum Passageninstrument sind dahin zu ergänzen, dass \textsc{Gauss} auch noch \textls[120]{nach} dem \textit{Juli} 1820 (S. 314 Zeile 9 von unten steht versehentlich \textit{März} 1820) mit dem \textsc{Reichenbach}schen Passageninstrument bis Mitte Dezember 1822 beobachtet hat.

Die Bemerkungen auf Seite 316 zum \textsc{Repsold}schen Kreise sind dahin zu berichtigen, dass \textsc{Gauss} vom 1. Mai 1818 bis Januar 1820 an rund 280 Tagen mit dem Instrument beobachtet hat.

Die Bemerkungen zum \textsc{Reichenbach}schen Kreise auf Seite 354/57 sind dahin zu ergänzen, dass nach dem aufgefundenen Tagebuche sich noch von November 1820 bis Mai 1821 rund 60 Beobachtungstage, von Januar 1822 bis Januar 1823, sowie aus den Jahren 1835, 1843, 1844 und 1846 noch vereinzelte Beobachtungen an im Ganzen etwa 410 Tagen nachweisen lassen.

Wenn auch \textsc{Gauss} mit ganz wenigen Ausnahmen die Eintragungen in die aufgefundenen Bücher mit eigener Hand gemacht hat, so ist es doch nicht sicher, ob es sich auch um von \textsc{Gauss} selbst angestellte Beobachtungen handelt; insbesondere findet sich eine Stelle, an der der Name \textsc{Encke} erwähnt ist. Auch rühren einige wenige Eintragungen nicht von \textsc{Gauss}' Hand her, sondern wahrscheinlich von der \textsc{Goldschmidts}.

\nopagebreak[4]\begin{flushright}\textsc{Brendel}.\end{flushright}

\nobreak\smallskip
\nopagebreak[4]\begin{center}\rule{.23\textwidth}{.4pt}\end{center}
\par\endgroup

%% ---- begin parts/bemerkungen_band_514.tex (inlined; the line after its last line continues the line that input it)
\par\begingroup\setlength{\emergencystretch}{3em}\tolerance=1000
\par\Needspace{32\baselineskip}\pdfbookmark[0]{BEMERKUNGEN ZUR ERSTEN ABTEILUNG DES ELFTEN BANDES.}{orig-div-514-0}\hypertarget{orig-div-514-0}{}\zlabel{orig-div-514-0}\SourceLeaf{514}\NoSourceHead
\begin{center}{\Large BEMERKUNGEN ZUR ERSTEN ABTEILUNG\\DES ELFTEN BANDES.}\end{center}\nopagebreak[4]
\bigskip
Die vorliegende erste Abteilung des elften Bandes von \textsc{Gauss}' Werken enthält Nachlasstücke, Briefstellen und kleinere Veröffentlichungen aus den Gebieten der Physik, der Chronologie, der theoretischen und der praktischen Astronomie, die in den früheren Bänden noch nicht abgedruckt sind. Für die redaktionelle Arbeit sind die in der ersten Abteilung des zehnten Bandes befolgten Grundsätze (siehe Bemerkung zu dieser Abteilung, Werke X, 1, S. 576, 577) massgebend geblieben.

Die Nachträge zur Physik hat \textsc{Cl. Schaefer} bearbeitet, die Chronologie A. \textsc{Loewy}, die theoretische und die praktische Astronomie M. \textsc{Brendel}, bis auf den Teil, der die \textit{Bewegung des Sonnensystems} betrifft, dessen Bearbeitung von O. \textsc{Birck} herrührt. Die Redaktion des Bandes lag in den Händen der beiden Unterzeichneten. Bei der Bearbeitung einzelner Teile haben noch H. \textsc{Boegehold}, G. \textsc{Eberhard}, G. \textsc{Goldscheider}, P. \textsc{Kahle}, F. \textsc{Klein} (\textdagger), H. \textsc{Kobold}, M. \textsc{von Rohr}, P. \textsc{Staeckel} (\textdagger) durch Rat und Hilfe mitgewirkt.

Die Aufsätze über \textsc{Gauss}' wissenschaftliche Tätigkeit auf den genannten Gebieten bilden die zweite Abteilung des elften Bandes. Kleinere Notizen vermischten Inhalts, die sich der in den Werken innegehaltenen Gruppeneinteilung nicht anpassen liessen, sowie Nachträge zu den gedruckten Briefwechseln sollen im zwölften Bande abgedruckt werden.

\par\Needspace{6\baselineskip}\begin{flushright}M. \textsc{Brendel}.\qquad L. \textsc{Schlesinger}.\hspace*{2em}\end{flushright}
\nobreak\smallskip
\nopagebreak[4]\begin{center}\rule{12em}{0.4pt}\end{center}
\par\endgroup

%% ---- begin parts/inhalt_515_523.tex (inlined; the line after its last line continues the line that input it)
\clearpage\begingroup\setlength{\emergencystretch}{3em}\tolerance=1000
\pdfbookmark[0]{INHALT.}{orig-div-515-0}\hypertarget{orig-div-515-0}{}\zlabel{orig-div-515-0}\SourceLeaf{515}\NoSourceHead
\begin{center}
{\LARGE\textls[300]{INHALT.}}\\[1.2ex]
{\large GAUSS WERKE BAND XI1.}\\[.6ex]
{\large NACHTRÄGE ZUR PHYSIK, CHRONOLOGIE UND ASTRONOMIE.}\\[1.5ex]
\rule{6em}{.4pt}\\[2ex]
PHYSIK.\\[.3ex]
Nachträge zum Bande V.
\end{center}\nopagebreak[4]
\noindent\textbf{\textls[120]{Mechanik, Mass und Messen.}}

\noindent\hspace*{1.5em}\textit{Amtliche Berichte.}

\noindent\hspace*{3em}I. Bericht über die Darstellung der Hannoverschen Normalfusse \dotfill\makebox[3em][c]{Seite}\makebox[1.5em][r]{3}

\noindent\hspace*{3em}II. Bericht über die Art, wie die Hannoverschen Normalpfunde dargestellt sind \dotfill\makebox[3em][c]{---}\makebox[1.5em][r]{7}

\noindent\hspace*{4.5em}Bemerkung \dotfill\makebox[3em][c]{---}\makebox[1.5em][r]{15}

\noindent\hspace*{1.5em}\textit{Briefwechsel.}

\noindent\hspace*{3em}A. Prinzipien der Mechanik.

\noindent\hspace*{4.5em}1. \textsc{Gauss} an \textsc{Gerling}, 1834 Januar 27 \dotfill\makebox[3em][c]{---}\makebox[1.5em][r]{16}

\noindent\hspace*{4.5em}2. \textsc{Gauss} an \textsc{Möbius}, 1837 September 29 \dotfill\makebox[3em][c]{---}\makebox[1.5em][r]{17}

\noindent\hspace*{4.5em}3. \textsc{Gauss} an \textsc{Olbers}, 1829 Januar 31 \dotfill\makebox[3em][c]{---}\makebox[1.5em][r]{20}

\noindent\hspace*{3em}B. Maass und Messen.

\noindent\hspace*{4.5em}1. \textsc{Gauss} an \textsc{Olbers}, 1817 Dezember 8 \dotfill\makebox[3em][c]{---}\makebox[1.5em][r]{23}

\noindent\hspace*{4.5em}2. \textsc{Gauss} an \textsc{Bessel}, 1827 April 1 \dotfill\makebox[3em][c]{---}\makebox[1.5em][r]{24}

\noindent\hspace*{4.5em}3. \textsc{Gauss} an \textsc{Schumacher}, 1836 April 23 \dotfill\makebox[3em][c]{---}\makebox[1.5em][r]{24}

\noindent\hspace*{4.5em}4. \textsc{Gauss} an \textsc{Schumacher}, 1836 Mai 14 \dotfill\makebox[3em][c]{---}\makebox[1.5em][r]{26}

\noindent\hspace*{4.5em}5. \textsc{Gauss} an \textsc{Schumacher}, 1836 Juli 1 \dotfill\makebox[3em][c]{---}\makebox[1.5em][r]{27}

\noindent\hspace*{4.5em}6. \textsc{Gauss} an \textsc{Schumacher}, 1836 Juli 12 \dotfill\makebox[3em][c]{---}\makebox[1.5em][r]{29}

\noindent\hspace*{4.5em}7. \textsc{Gauss} an \textsc{Schumacher}, 1836 Juli 24 \dotfill\makebox[3em][c]{---}\makebox[1.5em][r]{30}

\noindent\hspace*{4.5em}8. \textsc{Gauss} an \textsc{Schumacher}, 1837 Februar 4 \dotfill\makebox[3em][c]{---}\makebox[1.5em][r]{30}

\noindent\hspace*{3em}C. Nachweis der Erdrotation.

\noindent\hspace*{4.5em}1. \textsc{Gerling} an \textsc{Gauss}, 1851 Dezember 31 \dotfill\makebox[3em][c]{---}\makebox[1.5em][r]{33}

\noindent\hspace*{4.5em}2. \textsc{Gauss} an \textsc{Gerling}, 1852 Januar 17 \dotfill\makebox[3em][c]{---}\makebox[1.5em][r]{35}

\noindent\hspace*{4.5em}3. \textsc{Gerling} an \textsc{Gauss}, 1852 Februar 15 . , \dotfill\makebox[3em][c]{---}\makebox[1.5em][r]{36}

\noindent\hspace*{4.5em}4. \textsc{Gauss} an \textsc{Gerling}, 1852 Februar 28 \dotfill\makebox[3em][c]{---}\makebox[1.5em][r]{36}

\noindent\hspace*{4.5em}5. \textsc{Gerling} an \textsc{Gauss}, 1852 Oktober 6 \dotfill\makebox[3em][c]{---}\makebox[1.5em][r]{38}

\noindent\hspace*{4.5em}6. \textsc{Gauss} an \textsc{Gerling}, 1852 Dezember 30 \dotfill\makebox[3em][c]{---}\makebox[1.5em][r]{39}

\noindent\hspace*{4.5em}7. \textsc{Gerling} an \textsc{Gauss}, 1853 Januar 28 \dotfill\makebox[3em][c]{---}\makebox[1.5em][r]{42}
\par\Needspace{3\baselineskip}\SourceLeaf{516}\HistoricalHead{511}{R}{INHALT.}
\noindent\hspace*{2.5em}\makebox[1.5em][r]{8.}\ \textsc{Gauss} an \textsc{Gerling}, 1853 April 21 \dotfill\makebox[4.5em][r]{Seite\ 44}

\noindent\hspace*{2.5em}\makebox[1.5em][r]{9.}\ \textsc{Gauss} an \textsc{Alexander von Humboldt}, 1853 Mai 10 \dotfill\makebox[4.5em][r]{---\quad 44}

\noindent\hspace*{4.4em}Bemerkung \dotfill\makebox[4.5em][r]{---\quad 45}

\noindent\hspace*{1.5em}D. Vermischtes.

\noindent\hspace*{2.5em}\makebox[1.5em][r]{1.}\ \textsc{Gauss} an \textsc{Bessel}, 1829 Januar 27 \dotfill\makebox[4.5em][r]{---\quad 46}

\noindent\hspace*{2.5em}\makebox[1.5em][r]{2.}\ \textsc{Gauss} an \textsc{Olbers}, 1830 Juni 14 \dotfill\makebox[4.5em][r]{---\quad 48}

\noindent\hspace*{2.5em}\makebox[1.5em][r]{3.}\ \textsc{Encke} an \textsc{Gauss}, 1842 Mai 24 \dotfill\makebox[4.5em][r]{---\quad 49}

\noindent\hspace*{2.5em}\makebox[1.5em][r]{4.}\ \textsc{Gauss} an \textsc{Encke}, 1842 August 15 \dotfill\makebox[4.5em][r]{---\quad 52}

\noindent\hspace*{2.5em}\makebox[1.5em][r]{5.}\ \textsc{Gauss} an \textsc{Schumacher}, 1829 Dezember \dotfill\makebox[4.5em][r]{---\quad 53}

\noindent\hspace*{2.5em}\makebox[1.5em][r]{6.}\ \textsc{Schumacher} an \textsc{Gauss}, 1829 Dezember 30 \dotfill\makebox[4.5em][r]{---\quad 53}

\noindent\hspace*{2.5em}\makebox[1.5em][r]{7.}\ \textsc{Schumacher} an \textsc{Gauss}, 1830 Januar 5 \dotfill\makebox[4.5em][r]{---\quad 54}

\begin{center}\rule{6em}{.4pt}\end{center}

\noindent\textls[120]{Magnetismus und Galvanismus.}

\noindent\hspace*{1em}\textit{Amtlicher Bericht.}

\noindent\hspace*{2em}Vortrag von \textsc{Gauss} über ein Lokal für magnetische Beobachtungen \dotfill\makebox[4.5em][r]{---\quad 55}

\noindent\hspace*{2em}Berechnung magnetischer Kräfte.

\noindent\hspace*{1em}\textit{Nachlass.}

\noindent\hspace*{1em}\makebox[1.5em][r]{1.}\ Zierliche Konstruktion für die magnetische Ablenkung \dotfill\makebox[4.5em][r]{---\quad 59}

\noindent\hspace*{1em}\makebox[1.5em][r]{2.}\ Rechnung für die Wirkung eines Magnets in grosser Ferne \dotfill\makebox[4.5em][r]{---\quad 60}

\noindent\hspace*{2.9em}Bemerkung \dotfill\makebox[4.5em][r]{---\quad 61}

\noindent\hspace*{1em}\makebox[1.5em][r]{3.}\ Bedingung zwischen Deklinationen und Intensitäten \dotfill\makebox[4.5em][r]{---\quad 61}

\noindent\hspace*{2.9em}Bemerkung \dotfill\makebox[4.5em][r]{---\quad 61}

\noindent\hspace*{1em}\makebox[1.5em][r]{4.}\ Stärke eines Induktionsstosses \dotfill\makebox[4.5em][r]{---\quad 62}

\noindent\hspace*{1em}\makebox[1.5em][r]{5.}\ Ruhige Hinüberführung zu einem andern Gleichgewichtszustand \dotfill\makebox[4.5em][r]{---\quad 62}

\noindent\hspace*{2.9em}Bemerkung \dotfill\makebox[4.5em][r]{---\quad 63}

\noindent\hspace*{1em}\makebox[1.5em][r]{6.}\ Aufgabe \dotfill\makebox[4.5em][r]{---\quad 63}

\noindent\hspace*{1em}\makebox[1.5em][r]{7.}\ Induzierte gemischte Bewegung \dotfill\makebox[4.5em][r]{---\quad 64}

\noindent\hspace*{2.9em}Bemerkungen zu 6. und 7. \dotfill\makebox[4.5em][r]{---\quad 65}

\noindent\hspace*{1em}\makebox[1.5em][r]{8.}\ Zurückwerfungsmethode \dotfill\makebox[4.5em][r]{---\quad 66}

\noindent\hspace*{2.9em}Bemerkungen \dotfill\makebox[4.5em][r]{---\quad 67}

\noindent\hspace*{1em}\makebox[1.5em][r]{9.}\ Berechnung gedämpfter Bewegungen der Magnetnadel \dotfill\makebox[4.5em][r]{---\quad 67}

\noindent\hspace*{2.9em}Bemerkung \dotfill\makebox[4.5em][r]{---\quad 68}

\noindent\hspace*{1em}\makebox[1.5em][r]{10.}\ Rotationskommutatoren mit drei Gleisen \dotfill\makebox[4.5em][r]{---\quad 68}

\noindent\hspace*{1em}\makebox[1.5em][r]{11.}\ Induktionsversuche \dotfill\makebox[4.5em][r]{---\quad 68}

\noindent\hspace*{2.9em}Bemerkungen \dotfill\makebox[4.5em][r]{---\quad 70}

\noindent\hspace*{1em}\makebox[1.5em][r]{12.}\ Theorem über die Anziehung \dotfill\makebox[4.5em][r]{---\quad 71}

\noindent\hspace*{2.9em}Bemerkung \dotfill\makebox[4.5em][r]{---\quad 71}

\noindent\hspace*{1em}\textit{Briefwechsel.}

\noindent\hspace*{1em}\makebox[1.5em][r]{1.}\ \textsc{Gauss} an \textsc{Gerling}, 1832 Februar 14 \dotfill\makebox[4.5em][r]{---\quad 72}

\noindent\hspace*{1em}\makebox[1.5em][r]{2.}\ \textsc{Gauss} an \textsc{Olbers}, 1832 Februar 18 \dotfill\makebox[4.5em][r]{---\quad 72}

\noindent\hspace*{1em}\makebox[1.5em][r]{3.}\ \textsc{Gauss} an \textsc{Schumacher}, 1832 März 3 \dotfill\makebox[4.5em][r]{---\quad 73}

\noindent\hspace*{1em}\makebox[1.5em][r]{4.}\ \textsc{Gauss} an \textsc{Gerling}, 1832 April 2 \dotfill\makebox[4.5em][r]{---\quad 77}

\noindent\hspace*{1em}\makebox[1.5em][r]{5.}\ \textsc{Gauss} an \textsc{Encke}, 1832 Mai 12 \dotfill\makebox[4.5em][r]{---\quad 78}

\noindent\hspace*{1em}\makebox[1.5em][r]{6.}\ \textsc{Gauss} an \textsc{Gerling}, 1832 Juni 20 \dotfill\makebox[4.5em][r]{---\quad 78}

\noindent\hspace*{1em}\makebox[1.5em][r]{7.}\ \textsc{Gauss} an \textsc{Olbers}, 1832 August 2 \dotfill\makebox[4.5em][r]{---\quad 79}
\par\Needspace{3\baselineskip}\SourceLeaf{517}\HistoricalHead{512}{L}{INHALT.}\let\GaussDot\dotfill\def\dotfill{\unskip\nobreak\hskip.3em\GaussDot}
\noindent\hspace*{3em}\makebox[1.5em][r]{8.}\ \textsc{Gauss} an \textsc{Encke}, 1832 August 18\dotfill\makebox[3em][c]{Seite}\makebox[2em][r]{83}\par
\noindent\hspace*{3em}\makebox[1.5em][r]{9.}\ \textsc{Gauss} an \textsc{Encke}, 1833 August 20\dotfill\makebox[3em][c]{---}\makebox[2em][r]{85}\par
\noindent\hspace*{3em}\makebox[1.5em][r]{10.}\ \textsc{Gauss} an \textsc{Encke}, 1834 März 21\dotfill\makebox[3em][c]{---}\makebox[2em][r]{86}\par
\noindent\hspace*{3em}\makebox[1.5em][r]{11.}\ \textsc{Gauss} an \textsc{Encke}, 1834 Juni 14\dotfill\makebox[3em][c]{---}\makebox[2em][r]{87}\par
\noindent\hspace*{3em}\makebox[1.5em][r]{12.}\ \textsc{Gauss} an \textsc{Encke}, 1834 August 8\dotfill\makebox[3em][c]{---}\makebox[2em][r]{92}\par
\noindent\hspace*{3em}\makebox[1.5em][r]{13.}\ \textsc{Gauss} an \textsc{Encke}, 1834 September 14\dotfill\makebox[3em][c]{---}\makebox[2em][r]{93}\par
\noindent\hspace*{3em}\makebox[1.5em][r]{14.}\ \textsc{Gauss} an \textsc{Encke}, 1834 Oktober 13\dotfill\makebox[3em][c]{---}\makebox[2em][r]{94}\par
\noindent\hspace*{3em}\makebox[1.5em][r]{15.}\ \textsc{Gauss} an \textsc{Gerling}, 1834 Dezember 4\dotfill\makebox[3em][c]{---}\makebox[2em][r]{96}\par
\noindent\hspace*{3em}\makebox[1.5em][r]{16.}\ \textsc{Gauss} an \textsc{Olbers}, 1835 Februar\dotfill\makebox[3em][c]{---}\makebox[2em][r]{97}\par
\noindent\hspace*{3em}\makebox[1.5em][r]{17.}\ \textsc{Gauss} an \textsc{Schumacher}, 1835 August 6\dotfill\makebox[3em][c]{---}\makebox[2em][r]{100}\par
\noindent\hspace*{3em}\makebox[1.5em][r]{18.}\ \textsc{Gauss} an \textsc{Gerling}, 1835 August 26\dotfill\makebox[3em][c]{---}\makebox[2em][r]{101}\par
\noindent\hspace*{3em}\makebox[1.5em][r]{19.}\ \textsc{Gauss} an \textsc{Encke}, 1836 Januar\dotfill\makebox[3em][c]{---}\makebox[2em][r]{102}\par
\noindent\hspace*{3em}\makebox[1.5em][r]{20.}\ \textsc{Gauss} an \textsc{Schumacher}, 1836 Januar 17\dotfill\makebox[3em][c]{---}\makebox[2em][r]{106}\par
\noindent\hspace*{3em}\makebox[1.5em][r]{21.}\ \textsc{Gauss} an \textsc{Olbers}, 1836 März 1\dotfill\makebox[3em][c]{---}\makebox[2em][r]{106}\par
\noindent\hspace*{3em}\makebox[1.5em][r]{22.}\ \textsc{Gauss} an \textsc{Olbers}, 1836 März 18\dotfill\makebox[3em][c]{---}\makebox[2em][r]{107}\par
\noindent\hspace*{3em}\makebox[1.5em][r]{23.}\ \textsc{Gauss} an \textsc{Schumacher}, 1836 Juni 24\dotfill\makebox[3em][c]{---}\makebox[2em][r]{109}\par
\noindent\hspace*{3em}\makebox[1.5em][r]{24.}\ \textsc{Gauss} an \textsc{Olbers}, 1836 Juli 23\dotfill\makebox[3em][c]{---}\makebox[2em][r]{110}\par
\noindent\hspace*{3em}\makebox[1.5em][r]{25.}\ \textsc{Gauss} an \textsc{Gerling}, 1836 Dezember 19\dotfill\makebox[3em][c]{---}\makebox[2em][r]{111}\par
\noindent\hspace*{3em}\makebox[1.5em][r]{26.}\ \textsc{Gauss} an \textsc{Olbers}, 1837 September 2\dotfill\makebox[3em][c]{---}\makebox[2em][r]{111}\par
\noindent\hspace*{3em}\makebox[1.5em][r]{27.}\ \textsc{Gauss} an \textsc{Olbers}, 1838 November 20\dotfill\makebox[3em][c]{---}\makebox[2em][r]{113}\par
\noindent\hspace*{3em}\makebox[1.5em][r]{28.}\ \textsc{Gauss} an \textsc{Encke}, 1839 September 8\dotfill\makebox[3em][c]{---}\makebox[2em][r]{113}\par
\noindent\hspace*{3em}\makebox[1.5em][r]{29.}\ \textsc{Gauss} an \textsc{Herger}, 1845 Februar 11\dotfill\makebox[3em][c]{---}\makebox[2em][r]{114}\par
\noindent\hspace*{3em}\makebox[1.5em][r]{30.}\ \textsc{Gauss} an \textsc{Bessel}, 1831 Dezember 31\dotfill\makebox[3em][c]{---}\makebox[2em][r]{116}\par
\noindent\textls[120]{Dioptrik.}\par
\noindent\hspace*{1.5em}\textit{Nachlass.}\par
\noindent\hspace*{3em}\makebox[1.5em][r]{I.}\ Neuer Algorithmus\dotfill\makebox[3em][c]{---}\makebox[2em][r]{117}\par
\noindent\hspace*{3em}\makebox[1.5em][r]{II.}\ Analyse von Fernrohren\dotfill\makebox[3em][c]{---}\makebox[2em][r]{120}\par
\noindent\hspace*{3em}\makebox[1.5em][r]{III.}\ Dioptrik\dotfill\makebox[3em][c]{---}\makebox[2em][r]{126}\par
\noindent\hspace*{3em}\makebox[1.5em][r]{}\ Erläuterungen zu den Abschnitten I. und III.\dotfill\makebox[3em][c]{---}\makebox[2em][r]{128}\par
\noindent\hspace*{3em}\makebox[1.5em][r]{IV.}\ Aufgabe aus der Dioptrik\dotfill\makebox[3em][c]{---}\makebox[2em][r]{131}\par
\noindent\hspace*{3em}\makebox[1.5em][r]{}\ Erläuterungen\dotfill\makebox[3em][c]{---}\makebox[2em][r]{132}\par
\noindent\hspace*{3em}\makebox[1.5em][r]{V.}\ Achromatische Doppelobjektive, ohne Rücksicht auf Dicke und Abstand\dotfill\makebox[3em][c]{---}\makebox[2em][r]{135}\par
\noindent\hspace*{3em}\makebox[1.5em][r]{}\ Erläuterungen\dotfill\makebox[3em][c]{---}\makebox[2em][r]{138}\par
\noindent\hspace*{3em}\makebox[1.5em][r]{VI.}\ Reflexion von der hinteren Fläche einer Linse\dotfill\makebox[3em][c]{---}\makebox[2em][r]{142}\par
\noindent\hspace*{3em}\makebox[1.5em][r]{}\ Erläuterungen\dotfill\makebox[3em][c]{---}\makebox[2em][r]{144}\par
\noindent\hspace*{1.5em}\textit{Briefwechsel.}\par
\noindent\hspace*{3em}\makebox[1.5em][r]{1.}\ \textsc{Schumacher} an \textsc{Gauss}, 1810 Juni 10\dotfill\makebox[3em][c]{---}\makebox[2em][r]{145}\par
\noindent\hspace*{3em}\makebox[1.5em][r]{2.}\ \textsc{Gauss} an \textsc{Schumacher}, 1810 Juni 25\dotfill\makebox[3em][c]{---}\makebox[2em][r]{146}\par
\noindent\hspace*{3em}\makebox[1.5em][r]{3.}\ \textsc{Schumacher} an \textsc{Gauss}, 1810 September\dotfill\makebox[3em][c]{---}\makebox[2em][r]{147}\par
\noindent\hspace*{3em}\makebox[1.5em][r]{4.}\ \textsc{Gauss} an \textsc{Schumacher}, 1810 Oktober 6\dotfill\makebox[3em][c]{---}\makebox[2em][r]{148}\par
\noindent\hspace*{3em}\makebox[1.5em][r]{5.}\ \textsc{Schumacher} an \textsc{Gauss}, 1810 November 10\dotfill\makebox[3em][c]{---}\makebox[2em][r]{148}\par
\noindent\hspace*{3em}\makebox[1.5em][r]{6.}\ \textsc{Gauss} an \textsc{Schumacher}, 1811 Januar 6\dotfill\makebox[3em][c]{---}\makebox[2em][r]{149}\par
\noindent\hspace*{3em}\makebox[1.5em][r]{7.}\ \textsc{Olbers} an \textsc{Gauss}, 1813 Juli 10\dotfill\makebox[3em][c]{---}\makebox[2em][r]{149}\par
\noindent\hspace*{3em}\makebox[1.5em][r]{8.}\ \textsc{Gauss} an \textsc{Olbers}, 1813 September 13\dotfill\makebox[3em][c]{---}\makebox[2em][r]{150}\par
\noindent\hspace*{3em}\makebox[1.5em][r]{9.}\ \textsc{Gauss} an \textsc{Schumacher}, 1836 Juni 7\dotfill\makebox[3em][c]{---}\makebox[2em][r]{151}
\par\Needspace{3\baselineskip}\SourceLeaf{518}\HistoricalHead{513}{R}{INHALT.}\HistoricalFoot{XI1.}{65}
\noindent\hspace*{2.5em}10. \textsc{Gauss} an \textsc{Encke}, 1836 Juni 3 \dotfill\ Seite\ \makebox[1.6em][r]{151}\par
\noindent\hspace*{2.5em}11. \textsc{Gauss} an \textsc{Gerling}, 1840 Januar 19 \dotfill\quad ---\quad\makebox[1.6em][r]{152}\par
\noindent\hspace*{2.5em}12. \textsc{Gauss} an \textsc{Encke}, 1840 Januar 2 \dotfill\quad ---\quad\makebox[1.6em][r]{153}\par
\noindent\hspace*{2.5em}13. \textsc{Encke} an \textsc{Gauss}, 1840 Januar 12 \dotfill\quad ---\quad\makebox[1.6em][r]{154}\par
\noindent\hspace*{2.5em}14. \textsc{Gauss} an \textsc{Encke}, 1840 September 17 \dotfill\quad ---\quad\makebox[1.6em][r]{154}\par
\noindent\hspace*{2.5em}15. \textsc{Gauss} an \textsc{Schumacher}, 1840 Oktober 9 \dotfill\quad ---\quad\makebox[1.6em][r]{158}\par
\noindent\hspace*{2.5em}16. \textsc{Schumacher} an \textsc{Gauss}, 1840 Oktober 12 \dotfill\quad ---\quad\makebox[1.6em][r]{159}\par
\noindent\hspace*{2.5em}17. \textsc{Gauss} an \textsc{Gerling}, 1840 Oktober 24 \dotfill\quad ---\quad\makebox[1.6em][r]{160}\par
\noindent\hspace*{2.5em}18. \textsc{Encke} an \textsc{Gauss}, 1840 Oktober 30 \dotfill\quad ---\quad\makebox[1.6em][r]{160}\par
\noindent\hspace*{2.5em}19. \textsc{Gauss} an \textsc{Encke}, 1840 Dezember 23 \dotfill\quad ---\quad\makebox[1.6em][r]{161}\par
\noindent\hspace*{2.5em}20. \textsc{Encke} an \textsc{Gauss}, 1840 Dezember 31 \dotfill\quad ---\quad\makebox[1.6em][r]{163}\par
\noindent\hspace*{2.5em}21. \textsc{Gauss} an \textsc{Gerling}, 1841 Mai 12 \dotfill\quad ---\quad\makebox[1.6em][r]{163}\par
\noindent\hspace*{2.5em}22. \textsc{Gauss} an \textsc{Schumacher}, 1846 Juni 27 \dotfill\,:\,\dotfill\quad ---\quad\makebox[1.6em][r]{164}\par
\noindent\hspace*{2.5em}23. \textsc{Gauss} an \textsc{Olbers}, 1832 Januar 25 \dotfill\quad ---\quad\makebox[1.6em][r]{165}\par
\noindent\hspace*{2.5em}24. \textsc{Gauss} an \textsc{Olbers}, 1832 Februar 18 \dotfill\quad ---\quad\makebox[1.6em][r]{167}\par
\noindent\hspace*{4.2em}Anhang zu 23: Preisaufgabe der Königl. Gesellschaft der Wissenschaften \dotfill\quad ---\quad\makebox[1.6em][r]{168}\par
\begin{center}\rule{6em}{0.4pt}\end{center}
\par\Needspace{4\baselineskip}\noindent\textls[120]{Vermischtes zur Physik.}\par
\noindent Zur Akustik.\par
\noindent\hspace*{1.5em}\textit{Briefwechsel.}\par
\noindent\hspace*{4.2em}\textsc{Gauss} an W. \textsc{Weber}, 1830 April 2 \dotfill\quad ---\quad\makebox[1.6em][r]{171}\par
\noindent Elektrizität und Magnetismus.\par
\noindent\hspace*{1.5em}\textit{Briefwechsel.}\par
\noindent\hspace*{3em}1. \textsc{Gauss} an W. \textsc{Weber}, 1835 Juli 16 \dotfill\quad ---\quad\makebox[1.6em][r]{173}\par
\noindent\hspace*{3em}2. \textsc{Gauss} an W. \textsc{Weber}, 1838 Juli 10 \dotfill\quad ---\quad\makebox[1.6em][r]{174}\par
\noindent\hspace*{3em}3. \textsc{Gauss} an W. \textsc{Weber}, 1844 Januar 27 \dotfill\quad ---\quad\makebox[1.6em][r]{174}\par
\noindent\hspace*{1.5em}\textit{Nachlass.}\par
\noindent\hspace*{3em}Zurückführung der Wechselwirkungen zwischen Galvanischen Strömen und Magnetismus\par
\noindent\hspace*{10em}auf absolute Maasse \dotfill\quad ---\quad\makebox[1.6em][r]{178}\par
\noindent\hspace*{4.2em}Bemerkung \dotfill\quad ---\quad\makebox[1.6em][r]{195}\par
\begin{center}\rule{6em}{0.4pt}\end{center}
\begin{center}CHRONOLOGIE.\\ Nachräge zu Band VI.\end{center}\nopagebreak[4]
\noindent\hspace*{1.5em}\textit{Veröffentlichungen.}\par
\noindent\hspace*{3em}I. Eine leichte Methode, den Ostersonntag zu finden \dotfill\quad ---\quad\makebox[1.6em][r]{199}\par
\noindent\hspace*{4em}Bemerkung \dotfill\quad ---\quad\makebox[1.6em][r]{200}\par
\noindent\hspace*{2.6em}II. Berichtigung zu dem Aufsatze: Berechnung des Osterfestes \dotfill\quad ---\quad\makebox[1.6em][r]{201}\par
\noindent\hspace*{4em}Bemerkungen \dotfill\quad ---\quad\makebox[1.6em][r]{202}\par
\noindent\hspace*{2.2em}III. De calendario ecclesiastico \dotfill\quad ---\quad\makebox[1.6em][r]{203}\par
\noindent\hspace*{4em}Bemerkungen \dotfill\quad ---\quad\makebox[1.6em][r]{205}\par
\noindent\hspace*{1.5em}\textit{Nachlass.}\par
\noindent\hspace*{3em}I. Den Wochentag des 1. Januar eines Jahres zu finden. Güldene Zahl. Epakte. Ostergrenze \hfill\quad ---\quad\makebox[1.6em][r]{206}\par
\noindent\hspace*{4em}Bemerkungen \dotfill\quad ---\quad\makebox[1.6em][r]{207}\par
\noindent\hspace*{2.6em}II. Praecepta universalia ad computandum diem Paschalis anni cuiuslibet dati secundum\par
\noindent\hspace*{10em}calendarium tum Gregorianum tum Julianum \dotfill\quad ---\quad\makebox[1.6em][r]{211}
\par\Needspace{3\baselineskip}\SourceLeaf{519}\HistoricalHead{514}{L}{INHALT.}
\noindent\hspace*{4em}Bemerkungen\dotfill\makebox[3em][r]{Seite}\makebox[2.5em][r]{212}\par
\noindent\makebox[4em][r]{III.\ }Berechnung des Neumonds Tišri für jedes jüdische Jahr\dotfill\makebox[3em][r]{---}\makebox[2.5em][r]{215}\par
\noindent\hspace*{4em}Bemerkungen\dotfill\makebox[3em][r]{---}\makebox[2.5em][r]{216}\par
\par\Needspace{9\baselineskip}\begin{center}\rule{6em}{0.4pt}\end{center}
\begin{center}THEORETISCHE ASTRONOMIE.\\
Nachträge zu den Bänden VI und VII.\end{center}\nopagebreak[4]
\noindent\textls[120]{Elliptische Bahnbestimmung.}\par
\noindent\hspace*{1.5em}\textit{Nachlass.}\par
\noindent\makebox[4em][r]{I.\ }Bestimmung der Bahnen der Himmelskörper\dotfill\makebox[3em][r]{---}\makebox[2.5em][r]{221}\par
\noindent\makebox[4em][r]{II.\ }Weiteres zur Bahnbestimmung\dotfill\makebox[3em][r]{---}\makebox[2.5em][r]{232}\par
\noindent\makebox[4em][r]{III.\ }Zur Bahnbestimmung der Ceres\dotfill\makebox[3em][r]{---}\makebox[2.5em][r]{241}\par
\noindent\hspace*{4em}Bemerkungen\dotfill\makebox[3em][r]{---}\makebox[2.5em][r]{249}\par
\noindent\hspace*{3em}Die \textsc{Gauss}sche Methode zur Berechnung einer Kreisbahn\dotfill\makebox[3em][r]{---}\makebox[2.5em][r]{253}\par
\begin{center}\rule{6em}{0.4pt}\end{center}
\begin{center}PRAKTISCHE UND SPHÄRISCHE ASTRONOMIE.\\
Nachträge zu Band VI.\end{center}\nopagebreak[4]
\noindent\textls[120]{Astronomische Beobachtungen} aus der Braunschweiger Zeit.\par
\noindent\hspace*{1.5em}\textit{Veröffentlichungen und Briefwechsel.}\par
\noindent\makebox[4em][r]{I.\ }Längenbestimmung von Braunschweig, Helmstädt und Wolfenbüttel\dotfill\makebox[3em][r]{---}\makebox[2.5em][r]{261}\par
\noindent\makebox[4em][r]{II.\ }Beobachtungen von Planeten\dotfill\makebox[3em][r]{---}\makebox[2.5em][r]{266}\par
\noindent\hspace*{4em}Beobachtungen der Ceres (\textsc{Gauss} an \textsc{Olbers} 1804 September 7)\dotfill\makebox[3em][r]{---}\makebox[2.5em][r]{266}\par
\noindent\hspace*{4em}Beobachtungen der Juno (\textsc{Gauss} an \textsc{Olbers} 1804 November 23)\dotfill\makebox[3em][r]{---}\makebox[2.5em][r]{267}\par
\noindent\hspace*{4em}Beobachtungen der Ceres und der Juno (\textsc{Gauss} an \textsc{Olbers} 1804 Dezember 7)\dotfill\makebox[3em][r]{---}\makebox[2.5em][r]{267}\par
\noindent\hspace*{4em}Beobachtungen der Juno (\textsc{Gauss} an \textsc{Olbers}, 1805 Februar 12)\dotfill\makebox[3em][r]{---}\makebox[2.5em][r]{268}\par
\noindent\hspace*{4em}Bemerkungen\dotfill\makebox[3em][r]{---}\makebox[2.5em][r]{268}\par
\par\Needspace{4\baselineskip}\noindent\textls[120]{Verschiedene Beobachtungen} in Göttingen.\par
\noindent\hspace*{1.5em}\textit{Nachlass, Veröffentlichungen und Briefwechsel.}\par
\noindent\hspace*{3em}Verfinsterung des I. Jupitermondes 1808, Dezember 18\dotfill\makebox[3em][r]{---}\makebox[2.5em][r]{269}\par
\noindent\hspace*{3em}Bedeckung von \(\lambda\) Geminorum 1809 September 4\dotfill\makebox[3em][r]{---}\makebox[2.5em][r]{269}\par
\noindent\hspace*{3em}Beobachtungen der Vesta 1809 Oktober 3---4\dotfill\makebox[3em][r]{---}\makebox[2.5em][r]{270}\par
\noindent\hspace*{3em}Helligkeitsschätzung von Mira Ceti\dotfill\makebox[3em][r]{---}\makebox[2.5em][r]{271}\par
\noindent\hspace*{3em}Bedeckung von 130 Tauri 1810 August 23\dotfill\makebox[3em][r]{---}\makebox[2.5em][r]{271}\par
\noindent\hspace*{3em}Bedeckung von \(\alpha\) Tauri 1810 September 18\dotfill\makebox[3em][r]{---}\makebox[2.5em][r]{271}\par
\noindent\hspace*{3em}Beobachtungen der Ceres 1811 Februar 21\dotfill\makebox[3em][r]{---}\makebox[2.5em][r]{271}\par
\noindent\hspace*{3em}Bedeckung von \(\alpha\) Tauri 1811 März 1\dotfill\makebox[3em][r]{---}\makebox[2.5em][r]{272}\par
\noindent\hspace*{3em}Bedeckung von 0 Leonis 1811 März 7\dotfill\makebox[3em][r]{---}\makebox[2.5em][r]{272}\par
\noindent\hspace*{3em}Beobachtung der Vesta 1811 Mai 11\dotfill\makebox[3em][r]{---}\makebox[2.5em][r]{272}\par
\noindent\hspace*{3em}Helligkeit von Mira Ceti\dotfill\makebox[3em][r]{---}\makebox[2.5em][r]{273}\par
\noindent\hspace*{3em}Beobachtung eines unbekannten bewegten Objekts 1812 Mai\dotfill\makebox[3em][r]{---}\makebox[2.5em][r]{273}\par
\noindent\hspace*{3em}Beobachtungen der Juno 1812 Juni 3\dotfill\makebox[3em][r]{---}\makebox[2.5em][r]{273}\par
\noindent\hspace*{3em}Beobachtungen der Juno und des Kometen 1811 April 22---26, Mai 5\dotfill\makebox[3em][r]{---}\makebox[2.5em][r]{274}\par
\noindent\hspace*{3em}Beobachtungen des Kometen 1811 (\textsc{Gauss} an \textsc{Encke}, 1816 Dezember 1 und 1817 März 3)\dotfill\makebox[3em][r]{---}\makebox[2.5em][r]{275}\par
\noindent\hspace*{3em}Beobachtungen der Vesta (\textsc{Gauss} an \textsc{Gerling} 1818 Mai 29)\dotfill\makebox[3em][r]{---}\makebox[2.5em][r]{276}\par
\noindent\hspace*{3em}Beobachtungen der Pallas (\textsc{Gauss} an \textsc{Encke} 1819 Februar 25)\dotfill\makebox[3em][r]{---}\makebox[2.5em][r]{276}
\par\Needspace{3\baselineskip}\SourceLeaf{520}\HistoricalHead{515}{R}{INHALT.}\HistoricalFoot{}{65\textsuperscript{*}}
\noindent\hspace*{1.2em}Beobachtungen des Kometen 1825 IV (\textsc{Gauss} an \textsc{Olbers} 1825 Oktober 9)\dotfill\makebox[3.2em][c]{Seite}\makebox[2em][r]{277}\par
\noindent\hspace*{1.2em}Bedeckung von \(\gamma\) Librae (\textsc{Gauss} an \textsc{Schumacher}, 1831 Juni 25)\dotfill\makebox[3.2em][c]{—}\makebox[2em][r]{277}\par
\noindent\hspace*{1.2em}Beobachtungen des Kometen 1835 III Halley (\textsc{Gauss} an \textsc{Schumacher} 1835 September 27)\dotfill\makebox[3.2em][c]{—}\makebox[2em][r]{278}\par
\noindent\hspace*{1.2em}Beobachtungen des Kometen 1835 III Halley (\textsc{Gauss} an \textsc{Olbers}, 1835 November 11)\dotfill\makebox[3.2em][c]{—}\makebox[2em][r]{278}\par
\noindent\hspace*{1.2em}Bedeckung von 57 \(\delta\) Arietis 1837 Dezember 9\dotfill\makebox[3.2em][c]{—}\makebox[2em][r]{279}\par
\noindent\hspace*{1.2em}Beobachtungen des Kometen 1843 III, 1843 Dezember 13\dotfill\makebox[3.2em][c]{—}\makebox[2em][r]{279}\par
\noindent\hspace*{1.2em}Beobachtungen des Kometen 1843 III (\textsc{Gauss} an \textsc{Schumacher} 1844 Januar 10)\dotfill\makebox[3.2em][c]{—}\makebox[2em][r]{280}\par
\noindent\hspace*{1.2em}Beobachtungen des Neptun (\textsc{Gauss} an \textsc{Schumacher} 1846 November 4 und Dezember 1)\dotfill\makebox[3.2em][c]{—}\makebox[2em][r]{280}\par
\noindent\hspace*{1.2em}Bemerkungen\dotfill,\dotfill\makebox[3.2em][c]{—}\makebox[2em][r]{281}\par
\noindent\hangindent=10em\hspace*{1.2em}Beobachtungen mit einem 12\,zölligen \textsc{Reichenbach}schen Kreise zur Bestimmung der Polhöhe der alten Göttinger Sternwarte\dotfill\makebox[3.2em][c]{—}\makebox[2em][r]{283}\par
\noindent\textls[120]{Über das Kreismikrometer.}\par
\noindent\hspace*{1.2em}\textit{Briefwechsel.}\par
\noindent\hspace*{1.2em}\textsc{Gauss} an \textsc{Olbers}, 1808 Januar 5 und Februar 11\dotfill\makebox[3.2em][c]{—}\makebox[2em][r]{285}\par
\noindent\hspace*{1.2em}\textsc{Gauss} an \textsc{Olbers}, 1821 Februar 13\dotfill\makebox[3.2em][c]{—}\makebox[2em][r]{287}\par
\noindent\hspace*{1.2em}Bemerkungen\dotfill\makebox[3.2em][c]{—}\makebox[2em][r]{288}\par
\noindent\textls[120]{Über das Heliometer.}\par
\noindent\hspace*{1.2em}\textit{Briefwechsel.}\par
\noindent\hspace*{1.2em}\textsc{Gauss} an \textsc{Gerling}, 1814 Juni 17\dotfill\makebox[3.2em][c]{—}\makebox[2em][r]{290}\par
\noindent\hspace*{1.2em}\textsc{Gauss} an \textsc{Olbers}, 1814 Juli 7 und 1815 April 3 Mai 29\dotfill\makebox[3.2em][c]{—}\makebox[2em][r]{291}\par
\noindent\hspace*{1.2em}Bemerkungen\dotfill\makebox[3.2em][c]{—}\makebox[2em][r]{293}\par
\par\Needspace{4\baselineskip}\noindent\textls[120]{Berichte und Anträge} zur Anschaffung von Instrumenten für die Göttinger Sternwarte.\par
\noindent\hspace*{1.2em}\textit{Amtliche Berichte.}\par
\noindent\hangindent=10em\hspace*{1.2em}Pro Memoria, die Anschaffung der Instrumente für die neue Sternwarte in Göttingen betreffend\dotfill\makebox[3.2em][c]{—}\makebox[2em][r]{294}\par
\noindent\hangindent=10em\hspace*{1.2em}Pro Memoria, die Bestellung der astronomischen Instrumente für die neue Sternwarte in Göttingen betreffend\dotfill\makebox[3.2em][c]{—}\makebox[2em][r]{303}\par
\noindent\hangindent=10em\hspace*{1.2em}Bericht über meine Reise nach München und Benedictbeuren wegen der astronomischen Instrumente\dotfill\makebox[3.2em][c]{—}\makebox[2em][r]{305}\par
\noindent\hspace*{1.2em}Bemerkungen\dotfill\makebox[3.2em][c]{—}\makebox[2em][r]{312}\par
\noindent\textls[120]{Bestimmungen des Sonnendurchmessers} am Mittagsfernrohr.\par
\noindent\hspace*{1.2em}\textit{Briefwechsel.}\par
\noindent\hspace*{1.2em}\textsc{Gauss} an \textsc{Bessel}, 1820 März 5\dotfill\makebox[3.2em][c]{—}\makebox[2em][r]{313}\par
\noindent\hspace*{1.2em}\textsc{Bessel} an \textsc{Gauss}, 1820 November 20 und \textsc{Gauss} an \textsc{Bessel}, 1821 März 11\dotfill\makebox[3.2em][c]{—}\makebox[2em][r]{314}\par
\noindent\hspace*{1.2em}Bemerkungen\dotfill\makebox[3.2em][c]{—}\makebox[2em][r]{314}\par
\noindent\textls[120]{Über den Repsoldschen Meridiankreis.}\par
\noindent\hspace*{1.2em}\textit{Briefwechsel.}\par
\noindent\hspace*{1.2em}\textsc{Gauss} an \textsc{Gerling}, 1818 August 25\dotfill\makebox[3.2em][c]{—}\makebox[2em][r]{315}\par
\noindent\hspace*{1.2em}Bemerkungen\dotfill\makebox[3.2em][c]{—}\makebox[2em][r]{316}\par
\noindent\textls[120]{Beobachtungen am \textsc{Reichenbach}schen Meridiankreis.}\par
\noindent\hspace*{1.2em}\textit{Briefwechsel.}\par
\noindent\hspace*{1.2em}\textsc{Gauss} an \textsc{Olbers}, 1819 Mai\dotfill\makebox[3.2em][c]{—}\makebox[2em][r]{317}\par
\noindent\hspace*{1.2em}\textsc{Bessel} an \textsc{Gauss}, 1820 März 20\dotfill\makebox[3.2em][c]{—}\makebox[2em][r]{318}\par
\noindent\hspace*{1.2em}\textsc{Olbers} an \textsc{Bessel}, 1820 April 20\dotfill\makebox[3.2em][c]{—}\makebox[2em][r]{319}\par
\noindent\hspace*{1.2em}\textsc{Bessel} an \textsc{Gauss}, 1820 April 30\dotfill\makebox[3.2em][c]{—}\makebox[2em][r]{319}\par
\noindent\hspace*{1.2em}\textsc{Bessel} an \textsc{Olbers}, 1820 Mai 11\dotfill\makebox[3.2em][c]{—}\makebox[2em][r]{320}
\par\Needspace{3\baselineskip}\SourceLeaf{521}\HistoricalHead{516}{L}{INHALT.}
\begingroup\setlength{\parindent}{0pt}\setlength{\parskip}{0pt}\setlength{\rightskip}{4.5em}\setlength{\parfillskip}{-4.5em}

\hspace*{3em}\textsc{Gauss} an \textsc{Bessel}, 1820 Mai 12 \dotfill\makebox[4.5em][r]{Seite 320}

\hspace*{3em}\textsc{Bessel} an \textsc{Olbers}, 1820 Juni 5 \dotfill,\dotfill\makebox[4.5em][r]{--- \ 323}

\hspace*{3em}\textsc{Bessel} an \textsc{Gauss}, 1820 Juni 1 \dotfill\makebox[4.5em][r]{--- \ 323}

\hspace*{3em}\textsc{Gauss} an \textsc{Bessel}, 1820 Juni 28 \dotfill\makebox[4.5em][r]{--- \ 323}

\hspace*{3em}\textsc{Bessel} an \textsc{Gauss}, 1820 Juli 10 \dotfill\makebox[4.5em][r]{--- \ 326}

\hspace*{3em}\textsc{Bessel} an \textsc{Olbers}, 1820 August 3 \dotfill\makebox[4.5em][r]{--- \ 327}

\hspace*{3em}\textsc{Gauss} an \textsc{Bessel}, 1820 August 17 \dotfill\makebox[4.5em][r]{--- \ 327}

\hspace*{3em}\textsc{Gauss} an \textsc{Bessel}, 1820 Dezember 7 \dotfill\makebox[4.5em][r]{--- \ 328}

\hspace*{3em}\textsc{Bessel} an \textsc{Olbers}, 1821 Februar 8 \dotfill\makebox[4.5em][r]{--- \ 332}

\hspace*{3em}\textsc{Gauss} an \textsc{Bessel}, 1821 März 11 \dotfill\makebox[4.5em][r]{--- \ 332}

\hspace*{3em}\textsc{Bessel} an \textsc{Olbers}, 1821 April 9 \dotfill\makebox[4.5em][r]{--- \ 332}

\hspace*{3em}\textsc{Bessel} an \textsc{Gauss}, 1821 April 19 \dotfill\makebox[4.5em][r]{--- \ 333}

\hspace*{3em}\textsc{Olbers} an \textsc{Gauss}, 1824 Januar 22 \dotfill,\dotfill\makebox[4.5em][r]{--- \ 333}

\hspace*{3em}\textsc{Gauss} an \textsc{Olbers}, 1824 Februar 1 \dotfill\makebox[4.5em][r]{--- \ 333}

\hspace*{3em}\textsc{Gauss} an \textsc{Olbers}, 1824 Februar 2 \dotfill\makebox[4.5em][r]{--- \ 334}

\hspace*{3em}\textsc{Gauss} an \textsc{Olbers}, 1824 Februar 28 \dotfill\makebox[4.5em][r]{--- \ 337}

\hspace*{3em}\textsc{Gauss} an \textsc{Bessel}, 1824 März 14 \dotfill\makebox[4.5em][r]{--- \ 338}

\hspace*{3em}\textsc{Bessel} an \textsc{Olbers}, 1824 März 25 \dotfill\makebox[4.5em][r]{--- \ 339}

\hspace*{3em}\textsc{Gauss} an \textsc{Olbers}, 1824 Mai 3 \dotfill\makebox[4.5em][r]{--- \ 340}

\hspace*{3em}\textsc{Bessel} an \textsc{Gauss}, 1824 Juni 14 \dotfill\makebox[4.5em][r]{--- \ 341}

\hspace*{3em}\textsc{Gauss} an \textsc{Bessel}, 1828 Juli 2 \dotfill\makebox[4.5em][r]{--- \ 341}

\hspace*{3em}\textsc{Gauss} an \textsc{Schumacher}, 1827 Juli \dotfill\makebox[4.5em][r]{--- \ 342}

\par\Needspace{4\baselineskip}\hspace*{3em}\textit{Nachlass.}\hfill\null

\hspace*{3em}I. Resultate der Beobachtungen am \textsc{Reichenbach}schen Kreise für die einzelnen Sterne \dotfill\makebox[4.5em][r]{--- \ 343}

\hspace*{2.4em}II. Über die Konstanten des \textsc{Reichenbach}schen Meridiankreises \dotfill\makebox[4.5em][r]{--- \ 351}

\hspace*{4.6em}Bemerkungen \dotfill\makebox[4.5em][r]{--- \ 354}

\textls[120]{Verschiedenes} zur sphärischen und praktischen Astronomie.\hfill\null

\hspace*{3em}\textit{Veröffentlichungen, Nachlass und Briefwechsel.}\hfill\null

\hangindent=12em\hangafter=1\hspace*{5.5em}1. Tafel um für eine bestimmte Polhöhe aus dem Stundenwinkel und der Deklination, Azimuth, Höhe und parallaktischen Winkel zu berechnen \dotfill\makebox[4.5em][r]{--- \ 358}

\hangindent=12em\hangafter=1\hspace*{5.5em}2. Methode die Breite aus dem Mittel mehrerer von der Culmination entfernten Zenithdistanzen eines Sterns zu finden \dotfill\makebox[4.5em][r]{--- \ 360}

\hspace*{7em}Bemerkungen \dotfill\makebox[4.5em][r]{--- \ 362}

\hspace*{5.5em}3. Über die Reduktion von Circummeridianhöhen \dotfill\makebox[4.5em][r]{--- \ 363}

\hangindent=12em\hangafter=1\hspace*{5.5em}4. Kleinste Zwischenzeit zwischen den Durchgängen durch zwei gegebene Almucantarats, rein analytisch \dotfill\makebox[4.5em][r]{--- \ 365}

\hspace*{5.5em}5. Berechnung der Dämmerung, deren Dauer der Äquinoktialdämmerung gleich ist \dotfill\makebox[4.5em][r]{--- \ 369}

\hspace*{7em}Bemerkungen \dotfill\makebox[4.5em][r]{--- \ 370}

\hspace*{5.5em}6 Über die Berechnung von Mondfinsternissen \dotfill\makebox[4.5em][r]{--- \ 371}

\hspace*{7em}\textsc{Gauss} an \textsc{Gerling} ohne Datum \dotfill\makebox[4.5em][r]{--- \ 371}

\hspace*{5.5em}7. Längenbestimmungen aus Sternbedeckungen \dotfill\makebox[4.5em][r]{--- \ 374}

\hspace*{7em}Bemerkungen \dotfill\makebox[4.5em][r]{--- \ 377}

\hangindent=7em\hangafter=1\hspace*{5.5em}8. Tafeln zur Berechnung der Aberration, Präzession, Lunar- und Solarnutation für Sternzeit eingerichtet \dotfill\makebox[4.5em][r]{--- \ 379}

\hspace*{7em}Bemerkungen \dotfill\makebox[4.5em][r]{--- \ 381}

\endgroup
\par\Needspace{3\baselineskip}\SourceLeaf{522}\HistoricalHead{517}{R}{INHALT.}
\noindent\hspace*{2em}\makebox[1.5em][r]{9.} Zur Präzession der Nachtgleichen \dotfill\ \makebox[2.8em][c]{Seite}\ \makebox[1.8em][r]{382}\par
\noindent\hspace*{3.8em}Bemerkungen \dotfill\ \makebox[2.8em][c]{---}\ \makebox[1.8em][r]{385}\par
\noindent\hspace*{2em}\makebox[1.5em][r]{10.} Über die Grössenordnungen der Fixsterne \dotfill\ \makebox[2.8em][c]{---}\ \makebox[1.8em][r]{388}\par
\noindent\hspace*{3.8em}\textsc{Gauss} an \textsc{Olbers}, 1821 März 18 \dotfill\ \makebox[2.8em][c]{---}\ \makebox[1.8em][r]{388}\par
\noindent\hspace*{2em}\makebox[1.5em][r]{11.} Über die Frequenz von optischen Doppelsternen \dotfill\ \makebox[2.8em][c]{---}\ \makebox[1.8em][r]{390}\par
\noindent\hspace*{3.8em}Bemerkungen \dotfill\ \makebox[2.8em][c]{---}\ \makebox[1.8em][r]{390}\par
\noindent\hspace*{2em}\makebox[1.5em][r]{12.} Über ein Mikrometer zur Beobachtung von Kometen am Meridiankreise \dotfill\ \makebox[2.8em][c]{---}\ \makebox[1.8em][r]{394}\par
\noindent\hspace*{3.8em}\textsc{Schumacher} an \textsc{Gauss}, 1844 Oktober 8 \dotfill\ \makebox[2.8em][c]{---}\ \makebox[1.8em][r]{394}\par
\noindent\hspace*{3.8em}\textsc{Gauss} an \textsc{Schumacher}, 1844 Oktober 14 \dotfill\ \makebox[2.8em][c]{---}\ \makebox[1.8em][r]{394}\par
\noindent\hspace*{3.8em}\textsc{Gauss} an \textsc{Schumacher}, 1845 Juni 18 \dotfill\ \makebox[2.8em][c]{---}\ \makebox[1.8em][r]{395}\par
\noindent\hspace*{1em}\textit{Anzeige:}\par
\noindent\hspace*{3.8em}E. \textsc{Schmidt}, Theorie der astronomischen Strahlenbrechung \dotfill\ \makebox[2.8em][c]{---}\ \makebox[1.8em][r]{397}\par
\noindent\hspace*{3.8em}Bemerkungen \dotfill\ \makebox[2.8em][c]{---}\ \makebox[1.8em][r]{400}\par
\begin{center}\rule{6em}{.4pt}\end{center}
\begin{center}BEWEGUNG DES SONNENSYSTEMS.\end{center}\nopagebreak[4]
\noindent{\small\itshape [Abschnitt ausgelassen, S.~405--506.]}\par
\par\Needspace{8\baselineskip}\SourceLeaf{523}\HistoricalHead{518}{L}{INHALT.}
\begingroup\setlength{\parindent}{0pt}
\begin{center}\rule{6em}{0.4pt}\end{center}

Berichtigungen und Ergänzungen zu Band XI~1\dotfill\makebox[2.8em][c]{—}\makebox[2.2em][r]{507}

Bemerkungen zu Band XI~1\dotfill\makebox[2.8em][c]{—}\makebox[2.2em][r]{509}

\nobreak\smallskip
\begin{center}\rule{12em}{0.4pt}\end{center}
\nobreak\medskip
\begin{center}Göttingen, Druck der Dieterichschen Universitäts-Buchdruckerei (W. Fr. \textls[120]{Kaestner}).\end{center}
\endgroup
\par\endgroup

%% ---- begin parts/verlagsanzeige_524.tex (inlined; the line after its last line continues the line that input it)
\clearpage\begingroup\setlength{\emergencystretch}{3em}\tolerance=1000
\SourceLeaf{524}\NoSourceHead
\begin{center}
{\LARGE\bfseries C. F. GAUSS WERKE}\\[6pt]
{\bfseries HERAUSGEGEBEN VON DER GESELLSCHAFT\\DER WISSENSCHAFTEN ZU GÖTTINGEN.}\\[6pt]
{\small\bfseries IN KOMMISSION BEI JULIUS SPRINGER IN BERLIN.}\\[8pt]
\rule{6em}{0.4pt}\\[8pt]
{\large\bfseries A. AUSGABE AUF DRUCKPAPIER.}
\end{center}
\begingroup\small\noindent
\par\endgroup
\begin{center}
{\large\bfseries B. AUSGABE AUF SCHREIBPAPIER.}\\[3pt]
Band I---VI (nur vollständig abzugeben).
\end{center}
\vspace{6pt}
\noindent\rule{\textwidth}{0.8pt}\\[-8pt]
\noindent\rule{\textwidth}{0.4pt}
\begin{center}
GÖTTINGEN, {\small\textsc{Gedruckt in der Dieterichschen Univ.-Buchdruckerei (W. Fr. Kaestner).}}
\end{center}
\par\endgroup

%% ---- begin edition_notice.tex (inlined; the line after its last line continues the line that input it)
\clearpage\NoSourceHead
\pdfbookmark[0]{Zur digitalen Ausgabe}{orig-notice}\hypertarget{orig-notice}{}\zlabel{orig-notice}\begin{center}\large Zur digitalen Ausgabe\end{center}
Diese Auswahl aus \textit{Carl Friedrich Gauss, Werke}, Band XI, erste Abteilung (Gesellschaft der Wissenschaften zu Göttingen, 1927), umfasst die Titelblätter und die Nachträge zur Physik, Chronologie und Astronomie, einschliesslich der Berichtigungen, der Bemerkungen zum Band, des Inhaltsverzeichnisses und der Verlagsanzeige. Die Berichte über die Hannoverschen Masse und Gewichte enthalten Benings Beglaubigungen vom 13. April 1841. Die wiedergegebenen Texte stehen auf den Digitalisatblättern \SourceScope. Der von O.~Birck bearbeitete Abschnitt zur Bewegung des Sonnensystems (Druckseiten 405--506) und die ausführlichen Einträge dazu im Inhaltsverzeichnis entfallen. Die Seitenverweise in den Berichtigungen gelten der Druckausgabe. Die nachstehend genannten Zusätze zur Physik entfallen auch auf den wiedergegebenen Blättern.

Text, Formeln und die Abbildungen wurden von einer KI in bearbeitbares LaTeX transkribiert und gesetzt. Grundlage ist das \href{https://gdz.sub.uni-goettingen.de/id/PPN236020595}{Göttinger Digitalisat PPN236020595}; hinzugezogen wurde das \href{https://lbezone.hkust.edu.hk/obj/4/o/b761099/v11,1/pg00011.jpg}{Digitalisat der HKUST Library}. Die Bemerkungen von A.~Loewy, M.~Brendel und L.~Schlesinger bleiben erhalten. Ausgelassen sind die Bemerkungen und Erläuterungen von C.~Schaefer, darunter die Beiträge von M.~von Rohr und H.~Boegehold, sowie die redaktionellen Fussnoten der Physik in eckigen Klammern samt ihren Zeichen. In der Physik entfallen ferner redaktionelle Einschübe auf den Druckseiten 63, 68 und 194 und ergänzende Erläuterungen, Formeln und Rechnungen der Dioptrik auf den Seiten 120--128, 135 und 137. In den optischen Rechnungen bezeichnen \(\ldots\) anstelle eines Faktors oder Ergebnisses eine solche Auslassung. Kurze Sachangaben, Abkürzungsauflösungen, Nummern und Verweise bleiben in eckigen Klammern stehen. Die übrigen Fussnoten der Physik stammen aus den wiedergegebenen Texten, auch aus der Korrespondenz. Die Druckseitenzahlen stehen im Kopf, die fortlaufende Seitenzählung dieser Ausgabe unten in der Mitte.

Historische Schreibweise, Zahlen und Angaben sind beibehalten. Eine mathematische oder sachliche Berichtigung des historischen Textes ist nicht Gegenstand dieser Ausgabe.

Die klammerförmige Kontur nach „nemlich“ auf Druckseite 12 wird nach der Hauptvorlage als ] wiedergegeben; ihre ursprüngliche Bedeutung ist ungesichert. Im HKUST-Digitalisat fehlt sie. Nach „beigelegt“ auf Druckseite 14 bleibt die fehlende Schlusspunktion der Hauptvorlage erhalten; die Vergleichsvorlage zeigt dort einen Punkt.

Die Abbildungen sind als bearbeitbare Vektorzeichnungen wiedergegeben. Linien, Schraffuren und moderne Schrift stellen den Inhalt dar, ohne historische Typenidentität zu beanspruchen. In der zweiten Formel auf Druckseite 22 berührt der Strich nach dem mittleren R die folgende Klammer in der Hauptvorlage; die Vergleichsvorlage zeigt dort ein getrenntes Primezeichen.

In der Schlussreihe der Auslassungspunkte nach dem Brief an Bessel vom 1. April 1827 bleibt die Lücke nach dem fünften Punkt der Hauptvorlage erhalten; die Vergleichsvorlage zeigt an dieser Stelle einen schwachen weiteren Punkt. Das historische Pfundzeichen wird mit dem entsprechenden Schriftzeichen {℔} wiedergegeben.

Vor der öffnenden Klammer des Literaturhinweises zu Brief B[6] ist in beiden Vorlagen eine schwache, unterbrochene senkrechte Kontur sichtbar. Sie wird nicht als zusätzliches sprachliches Zeichen gedeutet.

Nach „zu“ vor „weitläuftig“ in Brief B[7] zeigt die Hauptvorlage einen kleinen tiefstehenden Punkt. In der Vergleichsvorlage fehlt er; er ist eine Druckspur und wird nicht wiedergegeben.

Der tiefstehende Punkt nach „andern“ vor „Rath“ auf Druckseite 42 steht nur in der Hauptvorlage und wird als Druckspur nicht wiedergegeben. Die kleine Kontur zwischen „specifisch“ und „ganz“ im vorhergehenden Satz wird nicht als zusätzliches sprachliches Zeichen angesetzt. Die unterschiedlichen Namensformen „Foucault“ und „Foucauld“ bleiben erhalten.

Die Auslassungsreihe am Ende des Briefes C[7] enthält in beiden Vorlagen eine Lücke nach dem siebenten Punkt; sie bleibt erhalten. Die kleine erhöhte Spur nach „seyn“ sowie die tiefstehende Spur am Anfang von „gelesen“ auf Druckseite 44 werden nicht als eigenständige sprachliche Zeichen gedeutet.

Die einleitende Auslassungsreihe in Brief C[9] enthält zwanzig Punkte mit einer Lücke nach dem zwölften Punkt; beide Vorlagen zeigen diese Lücke.

Die kleine tiefstehende Spur zwischen den letzten Punkten der Auslassungsreihe am Ende des Briefes D[2] ist nur in der Hauptvorlage sichtbar; sie wird nicht als weiterer Auslassungspunkt oder sprachliches Zeichen angesetzt.

In der dritten Gruppe der Versuchstabelle in Brief D[3] bleibt die fehlende Ladungsangabe offen. Auf dem folgenden Digitalisatblatt 57 ist keine lesbare gedruckte Seitenzahl vorhanden; eine erschlossene Zahl wird nicht hinzugefügt.

Die in beiden Vorlagen gedruckte Wendung „bie dloss“ in Brief D[4] bleibt unverändert. Die Trajectorie und das Beobachtungsinstrument sind mit bearbeitbaren Linien dargestellt; die Zeichnung enthält keine ergänzten Beschriftungen und keine berechnete Flugbahn.

Die Schmetterlingsschuppe in Brief D[7] ist durch bearbeitbare Umrisse der sichtbaren Struktur dargestellt. Daraus werden weder verdeckte Musterteile noch biologische Masse erschlossen.

Die Schlussreihe im amtlichen Bericht über ein Lokal für magnetische Beobachtungen enthält nach der Hauptvorlage neunzehn Auslassungspunkte mit einer Lücke nach dem vierten Punkt. In der Vergleichsvorlage ist dort ein schwacher weiterer Punkt sichtbar. Die erhöhten kleinen Spuren auf Druckseite 57 nach „vervollkommnen“ und bei „von dem“ werden nicht als zusätzliche sprachliche Zeichen gedeutet.

Der kleine Exponent nach AC im Nenner der Kraftformel des Nachlassstücks [1] ist als 3 gelesen. Die Hauptvorlage zeigt eine stark gefüllte Kontur, die Vergleichsvorlage eine geschlossene, 8-ähnliche Form; die genaue ursprüngliche Druckgestalt bleibt unsicher. Die Diagramme erhalten ihre Beschriftungen, Linienarten und Pfeilrichtungen in moderner bearbeitbarer Geometrie. Die kleine erhöhte Spur nach „gezählt“ in Stück [2] wird nicht als zusätzliches Satzzeichen angesetzt.

In Stück [6] steht der kleine tiefstehende Punkt nach u vor dem Gleichheitszeichen in der Zahlenangabe nur in der Hauptvorlage; er wird als Druckspur nicht wiedergegeben.

Der Exponent im Zähler der dritten Elongationsformel in Stück [8] ist als 3 gelesen. Beide Vorlagen zeigen dort eine geschlossene, 8-ähnliche Kontur; die erste und fünfte Formel zeigen deutlichere 3-Formen. Der Vergleich begründet keine sichere Aussage zur ursprünglichen Druckgestalt der dritten Formel. Die historischen Bemerkungen über fortgelassene Faktoren beziehungsweise höhere Glieder ändern den wiedergegebenen Text nicht.

Die erste Zeitformel in Stück [9] besitzt keinen abschließenden Faktor T; die folgende Formel besitzt ihn. Beide Gestalten bleiben erhalten. Die drei Gleise des Rotationscommutators in Stück [10] enthalten elf doppelte Unterbrechungszeichen und vier beschriftete Drahtenden. Das untere d besitzt in beiden Vorlagen eine schmale, hakenförmige Kontur. Die Rundungen der handgezeichneten Beschriftung M(1) werden nicht als zusätzliche Unterstreichung oder eigenes Zeichen gedeutet.

Die nebeneinanderstehenden Formelgruppen in Stück [11] sind in der Reihenfolge der linken und dann der rechten Spalte angeordnet. Wiederholte Produkte, die unterschiedliche Reihenfolge rR und Rr sowie alle Klammern um die Relationszahlen bleiben erhalten.

Die beiden ersten magnetischen Briefauszüge erhalten ihre vier Reihen von Auslassungspunkten mit zwanzig, neun, einundzwanzig und fünfzehn Punkten. Der einzelne tieferstehende Fleck unter der ersten Schlussreihe wird nicht als weiterer Auslassungspunkt angesetzt. Die beiden Wurzelzeichen besitzen in beiden Vorlagen einen Balken über dem jeweiligen Buchstaben. Auf Digitalisatblatt 77 steht keine gedruckte Seitenzahl; eine erschlossene Zahl wird nicht ergänzt.

Im dritten magnetischen Brief sind die beiden Wurzelzeichen ohne Balken wiedergegeben. Die Namensform Rieser bleibt erhalten. Einzelne abgesetzte Spuren über den Auslassungslinien, unter der Unterschrift und bei „wo“ auf Druckseite 76 werden nicht als zusätzliche sprachliche Zeichen gedeutet.

Bei der Nadel A in Brief [7] steht in der Hauptvorlage 1.7780 mit einem tiefstehenden Punkt, in der Vergleichsvorlage 1,7780 mit einem Komma. Die Hauptlesart bleibt erhalten; daraus wird keine sichere Aussage über die ursprüngliche Druckabsicht abgeleitet. Das Zeichen nach der Preisangabe 81 ist als bearbeitbare Kontur wiedergegeben, ohne eine nicht belegte Auflösung seiner Bestandteile. Die beiden erhöhten Nullen, die fünf ausdrücklichen Punktreihen der Tabellen und die ursprünglichen Einheiten bleiben erhalten. Die kleine Spur am Monatsnamen August, der unterbrochene Klammerzug nach Masse und die tiefstehende Spur auf Druckseite 83 werden nicht als zusätzliche sprachliche Zeichen angesetzt.

In Brief [13] ist die Skalenunterseite im Hauptzeugen ein zusammengeflossener Streifen. Der Vergleichszeuge zeigt einzelne Striche ohne sicher bestimmbare Anzahl; die editierbare Kontur enthält keine erfundene Teilungszahl. Der letzte Auslassungspunkt in Brief [14] steht erhöht, ohne mathematische Bedeutung. Die editierbaren Schraffuren in Brief [15] beanspruchen keine Identität mit einzelnen historischen Druckspuren. Der abgelöste Strich nach „Allein“ in Brief [16] erscheint nur im Hauptzeugen und ist nicht sicher als sprachliches Zeichen bestimmt.

Das Währungszeichen nach 150 auf Druckseite 100 ist als bearbeitbarer Vektorumriss nach der Hauptvorlage wiedergegeben. Eine bestimmte Währungsbezeichnung wird ihm hier nicht zugewiesen; der Umriss beansprucht keine historische Typenidentität.

Die unbeschriftete Kurve in Brief [22] wird als bearbeitbarer Linienzug wiedergegeben. Der einzelne abgelöste Fleck innerhalb ihrer Spitze in der Hauptvorlage wird nicht als eigener Diagrammpunkt gedeutet. Die drei Währungszeichen in den Briefen [23] und [26] sind als bearbeitbare Umrisse ihrer jeweiligen Druckgestalt wiedergegeben; eine Währungsbezeichnung wird nicht ergänzt.

Auf Druckseite 115 enthält nur die Vergleichsvorlage die Druckersignatur 15\textsuperscript{*}; sie wird nicht in den Text der Hauptvorlage übernommen. Die Namensform Ermann im Brief [29] bleibt erhalten.

Im „Neuen Algorithmus“ bleiben die verschiedenen rechten Seiten der Identitäten I und I[a] und das doppelte Komma nach I erhalten. Die Figuren A und B sind mit sämtlichen Beschriftungen als bearbeitbare Linien und Formeln wiedergegeben. Kleine abgelöste Spuren unter der Elementfolge und bei einzelnen Figurenbeschriftungen werden nicht als zusätzliche Zeichen gedeutet.

Die Angaben zum Baumannschen Kometensucher werden ohne Neuberechnung wiedergegeben.

Der Vergleichszeuge zeigt auf Druckseite 123 die Druckersignatur 16\textsuperscript{*}; sie fehlt in der Hauptvorlage und wird dort nicht ergänzt. Kleine abgelöste Spuren neben 0,41 und unter einem Primezeichen in der Ramsden-Analyse werden nicht als zusätzliche Satz- oder Rechenzeichen angesetzt.

Im dritten Dioptrik-Stück bleibt die fehlende Schlussklammer des Quellenvermerks erhalten. Die zweite Zahlenzeile der ersten Farbrandrechnung besitzt vor 0,26166 kein Vorzeichen; keines wird ergänzt. Einzelne abgelöste Spuren neben „kurzsichtiges“ und bei der Koeffizientenangabe für Delta werden nicht als zusätzliche sprachliche Zeichen angesetzt.

Im vierten Dioptrik-Stück bleiben die Wurzelzeichen ohne Balken erhalten. Die drei erhöhten Schlusszeichen der Formeln besitzen keine Multiplikationsbedeutung. Einfache und doppelte Überstriche der Koordinaten sowie die unterschiedliche Reihenfolge der Quadrate in Text und Figur bleiben erhalten. Kleine abgelöste Spuren an der senkrechten Achse der ersten Figur und vor AB werden nicht als zusätzliche mathematische oder sprachliche Zeichen gedeutet.

Im fünften Dioptrik-Stück bleiben die Wurzeln ohne Balken, die wiederholten Produkte und die unterschiedlichen Schreibweisen tang und tg erhalten. Die kleinen kubischen Exponenten sind als 3 gelesen; besonders der Exponent in Gleichung [7] besitzt in beiden Vorlagen eine stark geschlossene Kontur. Die übrigen 3-Formen stützen diese Lesart, ohne die ursprüngliche Druckgestalt dieser Stelle sicher festzulegen. Die Punktreihen der Zahlentafel enthalten fünf, fünf, sieben und sieben Punkte. Ein kleiner tieferstehender Fleck neben der dritten Punktreihe wird nicht als weiteres Zeichen angesetzt. Erhöhte Formel-Schlusspunkte haben keine Multiplikationsbedeutung.

Die Linsenfigur ist mit sämtlichen Beschriftungen als bearbeitbare Geometrie wiedergegeben. In den Briefen bleiben die ausdrücklich gesetzten Auslassungspunkte, die beiden Tabellenklammern und die hochgestellten Einheiten erhalten. Die abgelöste Spur unter „letzten“ auf Druckseite 148 wird nicht als zusätzliches sprachliches Zeichen gedeutet.

Im neunten Dioptrik-Brief bleibt die Namensform Schwerdt erhalten. Im elften Brief besitzt die Erweiterung P[assage-]I[nstrument keine schliessende eckige Klammer; sie wird nicht ergänzt. Die beiden Sonnensymbole, das wiederholte Produkt $mm$ und die ursprünglichen Zahlen bleiben erhalten.

Das Währungszeichen nach 1000 im zwölften Dioptrik-Brief ist als bearbeitbarer Vektorumriss nach der Hauptvorlage wiedergegeben. Ihm wird keine ungesicherte Währungsbezeichnung zugewiesen. Die linke Schleife ist in der Hauptvorlage gefüllt, während die Vergleichsvorlage dort eine Öffnung erkennen lässt; die ursprüngliche Druckgestalt bleibt ungesichert.

Im fünfzehnten Dioptrik-Brief stehen die gezeichneten Linsen in der Hauptvorlage gegenüber der Vergleichsvorlage in umgekehrter horizontaler Anordnung; die Beschriftungen behalten dabei ihre Seiten. Hier ist die Anordnung der Hauptvorlage als bearbeitbare Zeichnung wiedergegeben. Jaquier im Text und Jacquin in der historischen Fussnote bleiben unterschieden.

Die öffnende Klammer des Quellenvermerks zum sechzehnten Dioptrik-Brief besitzt in der Hauptvorlage eine geschweifte Kontur, in der Vergleichsvorlage eine eckige. Die geschweifte Kontur bleibt erhalten, ohne eine sichere Aussage über ihre ursprüngliche Druckabsicht. Der kleine tiefstehende Punkt nach „die“ vor „Verzerrung“ steht nur in der Hauptvorlage und wird als Druckspur nicht wiedergegeben.

Das Währungszeichen nach 100 und die Mondsichel im einundzwanzigsten Dioptrik-Brief sind als bearbeitbare Umrisse der Hauptvorlage dargestellt. Eine ungesicherte Währungsbezeichnung wird nicht ergänzt. Die Vergleichsvorlage trägt auf Druckseite 163 die Druckersignatur 21\textsuperscript{*}; sie fehlt in der Hauptvorlage und wird nicht in deren Text übernommen. Die kleine abgelöste Spur neben dem zwanzigsten Auslassungspunkt am Ende des neunzehnten Briefes wird nicht als weiterer Punkt oder eigenständiges Zeichen angesetzt.

Die Strahlengangfigur im zweiundzwanzigsten Dioptrik-Brief erhält ihre fünf Buchstaben und die drei Raumzahlen in bearbeitbarer Geometrie. Der kleine tiefstehende Punkt zwischen „eine“ und „etwas“ auf Druckseite 165 steht nur in der Hauptvorlage und wird als Druckspur nicht wiedergegeben.

Der abgesetzte, etwas erhöhte Punkt nach „gemacht“ am Ende des dreiundzwanzigsten Dioptrik-Briefes steht nur in der Hauptvorlage und wird als Druckspur nicht wiedergegeben. Die Fragen „gleiche?“ und „ungleiche?“ sowie die Erweiterung p[ro] c[ent] bleiben unverändert.

Im elektrischen Briefwechsel bleiben die drei Doppelstriche und acht Einzelstriche der freien Tabellenstellen sowie die wiederholten Nenner $dd$ und die beiden Doppelpunktpaare erhalten. Der runde offene Umriss in Figur 1 ist als bearbeitbare Kreislinie wiedergegeben; ihm wird keine darüber hinausgehende Zeichenidentität zugewiesen. Im Brief bleibt die Jahreszahl 1814 unverändert. Die Jahreszahlen 1812, 1811 und 1813 stehen im historischen Literaturvermerk der Druckausgabe, der in dieser Auswahl entfällt.

Die drei Wurzelzeichen der Homogeneitätsformeln im ersten Abschnitt der „Absoluten Maasse“ besitzen keinen Überstrich. Die wiederholten Produkte und die unterschiedliche Reihenfolge der griechischen Faktoren bleiben erhalten. Der einzelne Fleck über der Artikelzahl 1 und die kleinen abgesetzten Spuren bei Formeln auf Druckseite 182 und 184 werden nicht als zusätzliche mathematische Zeichen gedeutet. Figur 4 ist mit ihren zehn Beschriftungen, durchgezogenen und unterbrochenen Linien als bearbeitbare Geometrie wiedergegeben.

In Artikel 6 bleiben die vierzehn unüberstrichenen Wurzelzeichen, die wiederholten Produkte und die wechselnde Stellung der gestrichenen beziehungsweise mit erhöhter Null versehenen Endpunktgrössen erhalten. Die eckige Klammer beginnt erst vor der zweiten Form des logarithmischen Ausdrucks. Die sieben tiefstehenden Produktpunkte bleiben von der Schlussinterpunktion unterschieden.

In Artikel 8 bleiben die Zahl 7,5697 im laufenden Text und der Tabellenwert 7,5695 sowie die Schlusswerte 6,8771 und 6,3527 unverändert. Die hochgestellten Millimetereinheiten stehen vor dem Dezimalkomma. Einzelne abgesetzte Spuren bei den Formeln und Tabellen werden nicht als zusätzliche Zeichen angesetzt.

In Artikel 9 bleiben das Minuszeichen vor dem kubischen Glied der Gleichgewichtsformel und das Minuszeichen vor dem zweiten Bruch der anschliessenden Reihe erhalten. Vor dem letzten „etc.“ dieser Reihe steht kein zusätzliches Vorzeichen. Die unüberstrichene Wurzel, die wiederholten Produkte und die Schreibungen „Art[ikels]“, „[er]geben“ und „Geraden“ bleiben unverändert. Einzelne abgesetzte Spuren neben den Formeln werden nicht als zusätzliche Zeichen gedeutet.

Artikel 10 enthält die fünf Versuche I bis V. Die Zahlen 8,7196 und 8,7198 bleiben an ihren jeweiligen Stellen unterschieden; bei der Einheitendarstellung 0 mit erhöhtem mm vor 1147 wird kein Dezimalkomma ergänzt. Ebenso bleibt die Winkelangabe des fünften Versuchs ohne ergänztes Dezimalzeichen erhalten. Die fünf Wurzelzeichen besitzen keinen Überstrich.

In Artikel 11 bleibt der gedruckte Ausdruck cos (4)(5) bei dz/ds unverändert. Die drei kubischen Nenner und sämtliche Faktoren und Richtungsnummern bleiben erhalten. Nur die Vergleichsvorlage trägt auf Druckseite 195 die Druckersignatur 25\textsuperscript{*}; sie wird nicht in den Text der Hauptvorlage übernommen. Abgesetzte Spuren unter den letzten Formeln sind nicht sicher als zusätzliche sprachliche oder mathematische Zeichen bestimmt.

In der ersten chronologischen Veröffentlichung bleiben die beiden Kalenderrechnungen für 1812 mit ihren sieben Divisionsstrichen, sämtlichen Resten und den einunddreissig Dittozeichen erhalten. Die ursprüngliche Ausnahmeregel wird nicht nach Loewys anschliessender historischer Bemerkung geändert. Deren vier vollständige Fussnoten und die Schreibweise „tems“ bleiben erhalten. Der abgesetzte Fleck über einem Dittozeichen der Hauptvorlage und die kleinen Spuren neben der dritten Division und unter dem Schluss der Literaturangaben werden nicht als zusätzliche Zeichen gedeutet.

In der zweiten chronologischen Veröffentlichung bleiben die Jahresgrenzen, die Zahl 312 mit einem Halb und die Reihenfolge 13+8k im Gauss-Text erhalten. Loewys anschliessende historische Bemerkungen enthalten die verschachtelte Quotientenformel und die dort gedruckte Reihenfolge 8k+13. Der kleine abgesetzte Strich neben der Schlussklammer der Formel im zweiten Absatz der Bemerkungen erscheint nur in der Hauptvorlage; er ist nicht sicher als sprachliches oder mathematisches Zeichen bestimmt. Sämtliche Literaturangaben und die drei vollständigen Fussnoten bleiben erhalten.

Die dritte chronologische Veröffentlichung erhält die Auszüge aus Tittels Werk mit ihren drei Aufgaben und den beiden fünfzeiligen Divisionstafeln. Die fünf Reihen zu je drei Punkten sowie die öffnende und schliessende geschweifte Klammer bleiben erhalten. Sonnen- und Mondsymbole sind als bearbeitbare Zeichen beziehungsweise Geometrie dargestellt; ihre Verbindung erhält kein ergänztes Rechenzeichen. Die Jahre 1815, 1783 und 28066, die acht Ausnahmezahlen sowie die beiden Kongruenzzeichen bleiben ohne Neuberechnung. Kleine abgesetzte Spuren bei „obtinuimus“, bei „Exempla“ und zwischen „referendas“ und „habeo“ werden nicht als zusätzliche sprachliche Zeichen angesetzt. Loewys drei historische Absätze, die lateinische Zuschreibung an Gauss und die vollständige Fussnote bleiben erhalten.

Im ersten chronologischen Nachlassstück bleiben die ursprüngliche Bezeichnung „kleinsten positiven Rest“ und die davon unterschiedene historische Erläuterung zum Wert Null erhalten. Ebenso bleiben die Jahresgrenzen 1700 bis 1900 im Gauss-Text und 1700 bis 1899 in Loewys Bemerkung, die Schreibweise „Merz“, die beiden unterschiedlichen Anfangsjahre 1701 und 1601 und die fünf nummerierten Gleichungen unverändert. Die historische Anmerkung über 11 statt 19 wird nicht nachträglich auf den Text angewandt. Beide vollständigen Fussnoten, die Listen von neunzehn und acht Ausnahmezahlen und der Schluss mit Loewys Namen gehören zum historischen Text. Abgesetzte Spuren unter der ersten Tagesformel, beim Nenner 100 in Gleichung (2), bei „von“ und neben den Ausnahmeformeln sind nicht sicher als zusätzliche Zeichen bestimmt.

Im zweiten chronologischen Nachlassstück bleiben die beiden Ausnahmelisten, die Kalenderwerte bis 2999 und die unterschiedlichen Bezeichnungen der Reste erhalten. Die zitierte Angabe „(Z. B. 1609, 1989)“ steht neben Loewys historischer Erläuterung zu 1981; sie ist nicht rückwirkend berichtigt. Die beiden Jahres- und Tagespaare bleiben als übereinanderstehende Werte gesetzt. Einzelne abgesetzte Spuren neben 118, vor dem Tabellenbuchstaben e und bei den Kalenderwerten sind nicht sicher als zusätzliche Zeichen bestimmt.

Im dritten chronologischen Nachlassstück bleiben Gauss’ zwei Ansätze und Loewys anschliessende historische Erläuterungen getrennt erhalten. Die verschiedenen Schreibungen Tisri und Tišri, die gemischten Brüche, die Zählung ab dem 0. Oktober und sämtliche vier historischen Fussnoten sind beibehalten. Loewys Erläuterung zur Tageszählung ändert den zuvor abgedruckten Gauss-Text nicht rückwirkend. Die handschriftlichen Randzusätze des Vergleichsexemplars gehören nicht zum gedruckten Text. Einzelne abgesetzte Spuren bei „Auflös[ung]“, der Verbindung von $x$ und $\xi$ und unter einem Nenner der Gleichung (7) sind nicht sicher als zusätzliche Zeichen bestimmt.

Im Zeichenverzeichnis der elliptischen Bahnbestimmung sind die beiden Listen auf dem ersten Blatt eigenständige Spalten; ihre Zeilen sind nicht als paarweise Beziehungen zu lesen. Das geschlungene obere Ende des Zeichens für die geocentrische Breite wird als $\delta$ wiedergegeben; $\Theta$ und $\vartheta$ bleiben verschieden. Das Zeichen des aufsteigenden Knotens ist als bearbeitbare Kurve mit den beiden unteren Schleifen dargestellt. Diese moderne Zeichnung und die Schriftformen beanspruchen keine Identität mit dem historischen Drucktyp. Am rechten Rand des ersten Blattes ergänzt das vollständigere Vergleichsexemplar die dort abgeschnittenen Wörter und die Schlussklammer der Herkunftsangabe. Einzelne abgesetzte Druckspuren werden nicht als zusätzliche Zeichen behandelt.

In der ersten Annäherung bleiben die gedruckten Ableitungsformen, wiederholten Faktoren, Primstriche, die unüberstrichene Wurzel und die drei historischen Fussnoten erhalten. Insbesondere wird der Zähler $d\alpha^2$ in [d.] nicht in $d^2\alpha$ umgeschrieben. Das Vergleichsexemplar liefert am abgeschnittenen rechten Rand die vollständigen Wörter, darunter „unbrauchbar“ und „Zu- oder Abnahme“. Einige kleine Kubikexponenten erscheinen dort geschlossen; die offenere Kontur des Hauptzeugen stützt die Lesung 3. Die beiden Exponenten $3/2$ der Fussnote bleiben erhalten. Abgesetzte Spuren vor [a.] und über dem Wurzelargument sowie zusätzliche Punkte des Vergleichsexemplars sind nicht als weitere Zeichen bestimmt. Die modernen Zeilenumbrüche verändern die Folge der Gleichungen nicht.

In den Vorschriften zur Berechnung der Elemente bleiben beide unüberstrichenen Wurzeln, die beiden Folgen I—III, die Klammergruppen, die Divisionsdoppelpunkte und das Knotenzeichen erhalten. Bei der zweiten Wurzel ist die eröffnete äussere runde Klammer in beiden Druckzeugen nicht geschlossen; eine Schlussklammer wird nicht ergänzt. Die wiederholten Produkte bleiben ausgeschrieben. Die am rechten Rand des Hauptzeugen abgeschnittenen Überschriftswörter und das Ende der zweiten Formelgruppe auf Blatt 228 werden vom vollständigen Vergleichsexemplar geliefert. Abgesetzte Spuren erhalten keine zusätzliche mathematische Bedeutung.

Im vierten Abschnitt der elliptischen Bahnbestimmung bleiben die drei Fälle, alle sechs historischen Fussnoten, die Frakturbezeichnung $\mathfrak{R}$ und sämtliche unüberstrichenen Wurzeln erhalten. In der langen zweiten Fussnote steht der quadratische Vorfaktor ausserhalb der Kubikwurzel; die letzte Potenz innerhalb der Klammer besitzt in beiden Zeugen eine geschlossene, achtförmige Kontur und wird als 8 wiedergegeben. Die kleine Wurzelziffer wird als 3 gelesen. Diese beobachteten Formen werden nicht aus einer nachgerechneten Formel ersetzt; die ursprüngliche Druckabsicht ist damit nicht entschieden. Ebenso bleiben die Stellung des Quadrats in $\cos2\varphi^2$, die wechselnde Bedeutung von $\zeta$, die drei erhöhten Nullen bei 45 und die Werte $3548^{\prime\prime}{,}19223$ und $3{,}5500071$ erhalten. Das Vergleichsexemplar ergänzt die abgeschnittenen rechten Enden des Hauptzeugen; abgesetzte Druckspuren werden nicht als zusätzliche Zeichen bestimmt. Moderne Wurzel-, Klammer- und Zeilenformen beanspruchen keine historische Typenidentität.

Die geocentrischen Formeln und die ersten beiden Verbesserungsmethoden behalten die mehrfachen Wurzelausdrücke, alle Knotenzeichen, die grossen $\Theta$, die Stellungen der Quadrate und die ausgeschriebenen Produkte bei. Die tiefen Produktpunkte werden nur an ihren gedruckten Stellen gesetzt. Der Absatz von Blatt 232 setzt sich nach der Signatur 29* auf Blatt 233 fort; die historische Aufgabe und ihre ungerahmte Fussnote über die Aberration bleiben vollständig erhalten. Der einzelne abgesetzte Punkt über $\Theta$ im Hauptzeugen auf Blatt 234 ist nicht als Akzent oder weiteres Zeichen bestimmt. Moderne Zeilenumbrüche dienen der Lesbarkeit und beanspruchen keine Identität mit dem historischen Satz.

In der dritten Verbesserungsmethode ist der Buchstabe im mittleren Ausdruck der letzten Gleichung in beiden Zeugen von den benachbarten Omegaformen verschieden und wird als lateinisches $w$ wiedergegeben; die Druckabsicht wird daraus nicht erschlossen. In den weiteren Formeln bleibt der Faktor $1/2$ zwischen den beiden Produktpunkten erhalten. Die vierte Wurzel der Mittelpunktsgleichung besitzt eine eigene obere Linie; die beiden anderen Quadratwurzelzeichen dieses Abschnitts bleiben unüberstrichen. Die Stellung der Quadrate, die unterschiedlichen Zeichen $\beta$ und $\vartheta$, die ausgeschriebenen Produkte $aa$ und $rr$, die fünf nummerierten Differentialformeln mit „Pars ultima“ und die beiden Reihen von je fünf Punkten werden beibehalten. Der kleine Exponent $3/2$ in der zweiten Differentialformel bleibt eine Lesung unter Vorbehalt des engen und teilweise geschlossenen Druckbildes. Abgesetzte Spuren unter „Zähler“, unter einem Minuszeichen und neben den Formeln sowie zusätzliche Punkte des Vergleichsexemplars sind nicht als weitere sprachliche oder mathematische Zeichen bestimmt. Moderne Schrift, Wurzelgeometrie und Zeilenumbrüche geben den Inhalt wieder, ohne historische Typenidentität zu beanspruchen.

Die Vorschriften des zweiten Nachlassstücks behalten die neun Bezeichnungszeilen mit ihren 132 einzeln gesetzten Punkten, die römischen Nummern und die unüberstrichene Kontrollwurzel bei. Die drei Beobachtungsbeispiele enthalten die gedruckten Rechnungswerte und fünf historische Fussnoten. Insbesondere bleiben $7{,}239\,0833$ und $0{,}290\,33867$ im Rechnungsgang neben den in den Fussnoten genannten $7{,}239\,0883$ und $0{,}290\,33873$ stehen; ebenso werden $36^{\prime\prime}17$ und $0{,}422\,7241$ nicht nach den späteren Angaben $35^{\prime\prime}77$ und 177 umgeschrieben. Die drei weiteren Punktfolgen bestehen aus 15, 3 und 13 Punkten. Ungeschriebene Winkelzeichen, leere Beschriftungen, die erhöhten Nullen, die verschiedenen Formen der Ergänzungslogarithmen, alle Klammergrenzen und die Signatur XI1./30 bleiben erhalten. Die nebeneinander stehenden ersten Rechenblöcke werden zur Lesbarkeit nacheinander gesetzt; die Werte werden nicht neu berechnet. Gebrochene Gleichheitsstriche und abgesetzte Druckspuren erhalten keine zusätzliche Bedeutung. Die verglichenen Konturen und Stellen sind deutlich; ihre historische Druckabsicht und Typenidentität werden nicht aus den modernen Zeichenformen abgeleitet.

Die Vorschriften [2.] behalten das zusätzlich gedruckte $\sin$ im Nenner der unmittelbaren Formel für $1/p$ und das $v' + v''$ der eingeklammerten Kotangenslogarithmus-Zeile neben dem sonstigen $v+v''$ bei. Die beiden gedruckten Vorkommen von $9{,}577\,2579$ werden nicht nach der historischen Fussnote mit $9{,}577\,2759$ geändert. Alle drei Rechnungsspalten, unbeschrifteten Zwischenwerte, leeren Stellen und zwölf Rechenstriche sowie die drei Folgen aus je fünf Punkten bleiben erhalten. Die nebeneinander stehenden Rechnungsblöcke werden teilweise nacheinander gesetzt; kein Wert ist neu berechnet. Die zusätzliche kleine abgesetzte Spur neben dem Ende der Formel für $1/p$ im Hauptscan wird nicht als weiteres Zeichen gedeutet. Die modernen Schriftformen und Abstände beanspruchen keine historische Typenidentität.

Im zweiten Nachlassstück bleiben $15\,899^{\prime\prime}978$ und $4^0\,24^{\prime}59^{\prime\prime}978$ neben den abweichenden Zahlen der historischen Fussnote erhalten. Der historische Herausgeber erklärt dort ausdrücklich, weshalb der Fehler im Beispiel stehen blieb. Die vollständige Vergleichsausgabe liefert am beschädigten rechten Rand des Hauptscans die letzte Ziffer und die schliessende Klammer von $0{,}538\,3173]$. Die kleine mittelhohe Druckspur zwischen 9 und 0 in $9{,}549\,0749$ ist nur im Hauptscan vorhanden und wird nicht als zusätzlicher mathematischer Operator gedeutet. Der tiefe Punkt nach $9{,}267\,1790$ steht nur im Hauptscan und wird als Druckspur nicht wiedergegeben. Kleine abgesetzte Spuren neben der dritten Sinusformel sind nicht sicher zusätzliche Schriftzeichen. Alle Zahlen, Klammern, leeren Stellen und historischen Anmerkungen bleiben ohne Nachrechnung erhalten; die modernen Schriftformen und die geänderte Anordnung der Rechenblöcke behaupten keine historische Typenidentität.

Im Anfang der Ceres-Rechnung bleiben die fünf Beobachtungsspalten, sämtliche leeren Einheitenstellen, das kleine $\theta$, die ausgeschriebenen Produkte und die unüberstrichene Wurzel erhalten. Das vollständige Vergleichsexemplar liefert die beiden am rechten Rand des Hauptscans abgeschnittenen eingeklammerten $n$-Zeichen. Die elf Punktfolgen bestehen jeweils aus vier einzeln gesetzten Punkten. Im dritten Beobachtungsblock bleibt die gegenüber den ersten beiden Blöcken umgekehrte Reihenfolge von Knotenzeichen und $\alpha$ erhalten. Die parallelen Rechenblöcke sind teilweise nacheinander gesetzt; kein Zahlenwert wird neu berechnet. Die kleine abgesetzte Spur links vom Wurzelzeichen ist nicht als weiteres Schriftzeichen bestimmt.

Die allgemeine Kosinusformel der Ceres-Rechnung enthält in beiden Druckzeugen die Differenz der beiden reziproken Radien, während im späteren Zahlenansatz ihre Summe steht. Beide Formen bleiben erhalten. Ebenso bleiben die fehlende runde Schlussklammer bei der ersten mittleren Quadratsumme, die zusätzliche runde Schlussklammer nach Omega in der ersten Winkelzeile und die fehlende eckige Schlussklammer beim ersten Wert von $\tfrac12(E-M)$ erhalten. Mehrere historische Klammern enden innerhalb der Dezimalwerte; ihre Stellen werden nicht vereinheitlicht. Die vollständige Vergleichsvorlage liefert die abgeschnittenen rechten Zahlenkolonnen. Die elf unüberstrichenen Wurzelzeichen, die vier kleinen Kubikwurzelziffern, die drei historischen Fussnoten und die ursprünglichen Zahlen einschliesslich der unterschiedlichen letzten Stellen bleiben ohne Nachrechnung erhalten. Die kleinen Wurzelziffern und Dreihalbe-Exponenten werden unter Vorbehalt der engen Druckformen gelesen; abgesetzte Spuren werden nicht zu zusätzlichen Zeichen.

Die mittlere Beobachtung behält die drei Folgen aus je drei Punkten, die unüberstrichene Wurzel, alle Primstriche und die beiden vorzeichenbehafteten Fehlerwerte bei. Der historische Erklärungssatz setzt sich über den Blattwechsel fort und schliesst seine eckige Klammer erst nach „ergibt sich sodann:“. Bei $-1146$ werden weder Einheit noch Dezimalzeichen ergänzt.

Die zweite Ceres-Hypothese behält das unprimierte $v$ neben $r'$ und die innerhalb der Zahlen stehenden eckigen Klammern bei. Der erste Fehlerwert $+18''05$ und der spätere Tabellenwert $-18''05$ stehen unverändert an ihren jeweiligen Stellen. Die kleinen Kubikwurzelindizes und einzelne kubische Exponenten bleiben bei geschlossenen Druckkonturen qualifizierte Lesungen. In Brendels Bemerkungen bleiben die verschiedenen Reihenkoeffizienten $528/5120$ und $599/5120$, die unüberstrichenen Wurzeln und beide Folgen von drei mittelhohen Punkten mit ihrer jeweiligen Schlusspunktion erhalten. Brendels historische Erläuterungen sind nicht von der KI verfasst.

In der Kreisbahnmethode bleibt das unprimierte $\chi$ in Gleichung (10) erhalten. Die Quadrate in Gleichung (15) stehen nach den Argumenten; der anschliessende historische Satz erläutert diese Schreibweise. Die kleinen Exponenten $3/2$ sind in der Hauptvorlage stark mit Druckfarbe gefüllt und in der Vergleichsvorlage deutlicher. Die geometrische Figur ist als bearbeitbare Vektorzeichnung mit sämtlichen Beschriftungen und Winkelbögen wiedergegeben; ihre modernen Kurven und Schriftformen beanspruchen keine historische Typenidentität. Die Darstellung stammt von W. Klinkerfues, der die mündlichen Mitteilungen von Gauss ausdrücklich nennt; die Angaben zu beiden Auflagen und H. Buchholz bleiben erhalten. Die nur in der Vergleichsvorlage sichtbare Signatur „XI1. / 33“ auf Druckseite 257 gehört nicht zum Körper der Hauptvorlage.

Der Bericht über die Längenbestimmung von Braunschweig, Helmstädt und Wolfenbüttel stammt von v. Zach; seine Quellenangabe und die historischen Mitteilungen beziehungsweise handschriftlichen Bemerkungen von Gauss bleiben erhalten. Die Zahlenreihen, freien Tabellenstellen, Wiederholungszeichen und Zeit- beziehungsweise Winkelzeichen sind ohne Nachrechnung wiedergegeben. In der handschriftlichen Bemerkung endet die Tabelle mit $49\mathord{\overset{\prime\prime}{,}}14$, während die erste Zeile ein hochgestelltes Zeitsekundenzeichen trägt. Die erste Anmerkung auf Druckseite 263 gibt $32^{\mathrm m}\,45^{\mathrm s}\,86$ ohne Komma an. Die im Text und in den historischen Korrekturangaben unterschiedlichen Werte bleiben an ihren jeweiligen Stellen. Abgesetzte Druckspuren werden nicht als zusätzliche Satzzeichen gedeutet. Moderne Tabellenteilung und Schriftformen beanspruchen keine historische Typenidentität. Die Braunschweiger Beobachtungen sind einschließlich des Abschnitts [II.] und Brendels Bemerkungen auf Digitalisatblatt 273 enthalten.

Die fünf Briefauszüge an Olbers bewahren ihre Datierungen, die Tabellen und sämtliche gedruckten Auslassungspunkte. Die Ceres- und Junozeichen werden durch editierbare Vektorzeichen wiedergegeben; ihre modernen Strichformen beanspruchen keine historische Typenidentität. Die Angabe $3\tfrac34{}'$ bleibt als gemischte Zahl erhalten. Die auf dem Hauptdigitalisat abgesetzten Flecken neben der zweiten Zeitangabe und oberhalb von „nicht“ sind nicht als zusätzliche sprachliche Zeichen etabliert. Brendels historische Bemerkungen und seine Signatur bleiben von der AI-transkribierten Wiedergabe unterschieden.

Die Göttinger Tagebucheinträge [1]–[4] enthalten die Beobachternamen, Instrumente und die historischen Angaben zur Handschrift. Die Jupiter- und Vestazeichen sind als editierbare Vektorzeichen wiedergegeben. Die sechs Punkte in drei senkrechten Paaren nach der ersten Zeitangabe für den Stern $a$ am 3. Oktober bleiben an ihrer Stelle, ohne ihnen eine zusätzliche mathematische Bedeutung zuzuschreiben. Die drei Auslassungspunkte nach dem Titel der Histoire Céleste und die leeren beziehungsweise mit Strichen besetzten Tabellenfelder bleiben erhalten. Die moderne Anordnung der Tabellen ersetzt weder Werte noch Einheiten durch berechnete Größen. Die Verschiedenen Beobachtungen in Göttingen sind mit den Einträgen [1]–[26] und Brendels Bemerkungen auf Digitalisatblatt 286 vollständig enthalten.

Die Einträge [5]–[9] bewahren die fünf Mondszeichen, das umgekehrt gerichtete Cereszeichen, sämtliche Zeiten und freien Tabellenstellen sowie die historischen Angaben zur Handschrift von Harding und Gauss. Das Bild des Hauptdigitalisats auf Blatt 276 ist am unteren Rand abgeschnitten; den Anfang von Eintrag [7] und die beiden Handschriftnoten liefert das vollständige Vergleichsexemplar. Der abgesetzte tiefe Strich unter der ersten Angabe $48^{\mathrm m}$ ist in beiden vergrösserten Vorlagen sichtbar, aber nicht sicher als sprachliches oder mathematisches Zeichen bestimmt. Die historische Anmerkung über den 1921 aufgefundenen Brief bleibt mit beiden Jahresangaben und der Nennung Grawes erhalten. Die bearbeitbaren Zeichen und die moderne Anordnung der Tabellen beanspruchen keine historische Typenidentität.

Die Einträge [10]–[13] behalten die ungleichen Einheitenangaben und freien Zellen der Beobachtungstabellen bei. Die Gruppen $15\;60$, $35\;90$ und $37\;89$ in der ersten Sterntabelle erhalten keine ergänzten Dezimalzeichen. Die beiden Folgen aus je sechs Auslassungspunkten, die gedruckten Klammergrenzen der Anmerkung zur Juno-Karte und die vier Wiederholungszeichen in v. Lindenaus Anmerkung bleiben erhalten. Diese Anmerkung beginnt auf Digitalisatblatt 279 und setzt sich auf Blatt 280 fort; sie wird hier zusammenhängend wiedergegeben. Die kleinen abgesetzten Spuren links vom Vestazeichen, innerhalb der ersten Punktfolge und vor der Jahreszahl 1811 auf Blatt 280 sind in der Hauptvorlage sichtbar, aber nicht sicher als zusätzliche Schriftzeichen bestimmt. Die Zahlen werden nicht nachgerechnet; moderne Tabellen- und Zeichenformen beanspruchen keine historische Typenidentität.

Die Briefauszüge [14]–[20] enthalten die fünf historischen Anmerkungen, die siebenzeilige Pallastabelle mit acht Strichen und acht senkrechten Punktpaaren sowie alle neun Auslassungsfolgen aus insgesamt 51 Punkten. Die Punktpaare erhalten keine ergänzte mathematische Bedeutung. Die wiederholten Einheiten in beiden Sternpositionen des Briefs [14], die ungleichen Einheiten der weiteren Tabellen und die Klammergrenze vor der Beobachtungstabelle seiner zweiten Anmerkung bleiben erhalten. Abgesetzte kleine Druck- oder Bildspuren vor der ersten Vergleichungszeile, neben einzelnen Buchstaben und Zahlen sowie unter der letzten Beobachtungstabelle sind nicht sicher als zusätzliche Schriftzeichen bestimmt und werden nicht ergänzt.

Die Kometenzeichnung im Briefauszug [21] ist als editierbare Vektorzeichnung wiedergegeben: offener äußerer Umriss, kleiner Ring und siebzehn sichtbare Fleckenkörper, darunter ein verbundenes Paar. Diese Zählung beschreibt sichtbare Konturen, keine im Original erklärte Anzahl selbständiger Objekte. Lage, Verbindung und ungleiche Enden folgen den Vorlagen; moderne Strichformen und Abmessungen beanspruchen keine Identität mit dem historischen Druck. Der eine historische Absatz, die sechs Auslassungspunkte sowie die hervorgehobenen Wörter „sehr“, „rothgelb“ und „Tage“ bleiben erhalten.

In [23] stehen sieben Nachstellen unmittelbar hinter Sekundenzeichen ohne ein zusätzliches Komma; die gesonderte Angabe $25^{\mathrm s}{,}86$ behält ihr gedrucktes Komma. Die fünf, sechs, fünf und fünf Auslassungspunkte in [24]–[26], die geschweifte Klammer um [22] und die beiden historischen Anmerkungen bleiben erhalten. Brendels drei Absätze und seine Signatur sind historischer Herausgebertext. Das nur im Vergleichsdruck sichtbare Signaturpaar „XI\textsubscript{1}.“ und „36“ gehört nicht zum sichtbaren Text der Hauptvorlage. Abgesetzte Flecken beim Titel der Bemerkungen und zwischen Beobachtungszeilen sind nicht sicher als zusätzliche Schriftzeichen bestimmt.

Die Beobachtungen mit dem Reichenbachschen Kreise behalten beide siebentägigen Tabellen, alle eingeklammerten handschriftlichen Werte und die drei später genannten Beobachtungstage mit ihren beiden Mittelwerten bei. Fehlende Wiederholungen von Einheiten werden nicht ergänzt. Die beiden historischen Anmerkungen und der vollständige letzte Absatz zur Beobachtung ausserhalb der Culmination bleiben erhalten. Das Zeichen vor „Cephei“ zeigt in beiden vergrösserten Vorlagen eine kleine obere und eine grössere untere Schleife; es wird dreimal als Beta-Variante wiedergegeben. Die hierfür in der zugrunde liegenden Ausgabe verwendete Schrift STIX Two Math beansprucht keine historische Typenidentität. Die hochgestellte Einheit der ersten Barometerangabe hat eine aufrechte, mit Serifen versehene l-artige Kontur; die Wiedergabe als aufrechtes l bleibt hinsichtlich der ursprünglichen Zeichenabsicht qualifiziert. Die drei Folgen mit sechs, sieben und sieben Punkten sind wörtlich gesetzt; die beiden zusätzlichen Satzpunkte nach „Beobachtungen“ bleiben gesondert erhalten. Abgesetzte Druckspuren erhalten keine ergänzte sprachliche Bedeutung. Die Zahlen werden nicht nachgerechnet.

{\raggedright
Der erste Kreismikrometerbrief behält die wörtlichen Ergänzungsklammern in „Kreismikr[ometer-]Beobacht[ungen]“ und „Mittelp[un]kts“, die drei Achsenangaben mit ihren Faktoren 2 und die vier unüberstrichenen Wurzeln bei. Die Quadrate stehen hinter den Sinusargumenten; wiederholte Buchstabenprodukte werden nicht zusammengezogen. Die Tafel enthält alle 86 Zeilen in vier gedruckten Spaltengruppen, mit den sechzehn freien logarithmischen Stellen, den sechs unbesetzten Schlusszellen der vierten Gruppe und dem negativen Unendlichkeitswert. Verkürzte Zahleneinträge werden nicht ergänzt oder nachgerechnet. Die Auslassungsfolge enthält fünfzehn Punkte; die fünf Begriffszeilen enthalten dreizehn, sechsundzwanzig, zweiundzwanzig, dreissig und einundzwanzig Punkte. Die beiden hochstehenden Schlusspunkte nach dem Verhältnis der Sinuswerte und nach Gleichung III haben keine Multiplikationsbedeutung. Die kleine abgesetzte Spur am zehnten Auslassungspunkt und vereinzelte Spuren der Vergleichsvorlage werden nicht als weitere Zeichen angesetzt.\par}

Die beiden weiteren Kreismikrometerbriefe enthalten die wörtlichen Ergänzungsklammern, die beiden fünfzehnteiligen Auslassungsfolgen und die sechs Punkte am Ende des Briefs vom 11. Februar 1808. Die erste Fussnote hat in der Hauptvorlage ein Komma unmittelbar nach „Corresp“ und keinen Punkt nach „1808“; die Vergleichsvorlage zeigt an der letzteren Stelle einen Punkt. Die dreizehn Beobachtungswerte mit ihren Gewichten bleiben mit elf Wiederholungszeichen, den beiden Sekundenzeichen über den Kommata und den freien Stellen der linken Gruppe erhalten. Die Formeln bewahren das Minus-plus-Zeichen, die Quadrate hinter den trigonometrischen Argumenten und die unüberstrichene Wurzel. Brendels vollständige Bemerkungen und seine Namenszeichnung sind historische Bestandteile. Die nur in der Vergleichsvorlage sichtbare Signatur „XI. 1. / 37“ unter Blatt 294 wird nicht in den Haupttext übertragen. Die kleinen abgesetzten Druck- und Abbildungsspuren werden nicht als zusätzliche Zeichen gedeutet.

Die Heliometerbriefe bewahren die Reihenfolge und Indizes der vier Bilder, die beiden unterschiedlichen Angaben von ein und zwei Drittel Grad sowie ein und einem halben Grad, die fünf einzelnen Messresultate und die Ausgangsstellung. Die beiden Sekundenzeichen stehen über den Kommata; weitere Einheiten werden nicht ergänzt. Die elf sichtbaren Punktfolgen enthalten insgesamt dreiundsechzig Punkte; nach der Angabe eines Fehlers von einer Sekunde stehen insgesamt sechs Punkte ohne zusätzlich eingesetzten Satzpunkt. In der Stangenfigur sind die sechs Buchstaben A bis F enthalten; unter B ist in der Hauptvorlage kein Strich erkennbar, während die Vergleichsvorlage dort einen durchgehenden Strich zeigt. Die übrigen unterbrochenen Striche der Hauptvorlage bleiben als solche wiedergegeben, ohne dass daraus eine Aussage über die ursprüngliche Zeichenabsicht folgt. Der Kreis enthält die drei Kreuzmarken C, D und E mit dem unterbrochenen Durchmesser. Die editierbaren Figuren bewahren diese Anordnung; ihre modernen Strichmasse und der umbrochene Text beanspruchen keine geometrische oder typographische Faksimileidentität. Die zusätzliche schwache Spur vor „Aber auch“ in der Vergleichsvorlage nach den fünf Auslassungspunkten wird nicht als Zeichen in den Haupttext übernommen.

Der erste Instrumentenbericht bewahrt die fünf bezeichneten Instrumente A bis E, die beiden mit I und II bezeichneten Einwürfe, die historische Fussnote über von Lindenaus Beobachtung und die vollständige Datierung und Unterschrift. Die beiden historischen Geldzeichen nach 2000 und 600 werden durch editierbare Linienzüge nach ihren sichtbaren Schleifen und Verbindungen dargestellt; eine ausgeschriebene Währungsbezeichnung wird nicht in den Text eingeführt. Ihre moderne Linienführung beansprucht keine historische Typenidentität. Die Angabe von dreieinhalb Fuss, alle Beträge, die Spanne 1300—1400 und die Bezeichnung „Thaler (Hamburgisch)“ bleiben unverändert. Das kleine Zeichen nach „Am zweckmässigsten ist es“ ist in der Hauptvorlage dreieckig und verkürzt; die Vergleichsvorlage zeigt einen absteigenden Kommastrich. Die Wiedergabe als Komma ist insoweit qualifiziert. Vereinzelte Flecken ausserhalb des Satzes werden nicht als zusätzliche Satzzeichen eingefügt. Das folgende P. M. vom 24. März 1816, der anschliessende Reisebericht vom 5. Junius 1816 und Brendels Bemerkungen sind vollständig enthalten.

Das P. M. vom 24. März 1816 bewahrt die drei nummerierten Instrumentenangaben mit ihren beiden geschweiften Gruppenklammern und den zugehörigen Ortsangaben. Die Formen „Unter dieser Umständen“ und „Künster“ sowie die verschiedenen Abkürzungen „Nr.“ und „No.“ bleiben als gedruckt stehen. Die kleine abgesetzte obere Spur nach „des“ auf Druckseite 304 fehlt in der Vergleichsvorlage und wird nicht als weiteres sprachliches Zeichen angesetzt. Die moderne Anordnung und die Schriftformen beanspruchen keine historische Typenidentität.

Der Reisebericht bewahrt die vier Instrumentenabschnitte, die beiden geschweiften Klammern der Eingangsliste und ihre fünfzehn einzeln gesetzten Punkte. Die astronomischen Pendeluhren stehen ausserhalb der Klammer der fixen Instrumente; die abschliessende Bestellung nennt unverändert I, II und IV. Die beiden historischen Fussnoten, sämtliche Beträge, die gemischte Zahl 7¼ sowie die Reiseangaben von 36 und 28 Tagen bleiben ohne Nachrechnung erhalten. In der zweiten Fussnote zeigt die Hauptvorlage „nothigen“ ohne erkennbare Umlautpunkte; das Vergleichsexemplar zeigt „nöthigen“, und so steht es hier. Kleine abgesetzte Druckspuren werden nicht als zusätzliche sprachliche Zeichen ergänzt. Brendels abschliessende Bemerkungen und seine Namenszeichnung sind historischer Herausgebertext. Moderne Schrift, Klammern und Tabellenanordnung beanspruchen keine historische Typenidentität.

Die Tabelle zu den Sonnendurchmessern enthält sämtliche neunzehn Beobachtungszeilen, die leeren Datumsfelder und das gedruckte Mittel ohne Nachrechnung. Die hochgestellten Zeiteinheiten und die Sekundenzeichen über den Dezimalkommas bleiben ebenso erhalten wie die beiden Reihen von je sechs Auslassungspunkten, die geschweiften Klammern und die Ergänzungen in eckigen Klammern. Brendels drei Absätze und seine Namenszeichnung sind historischer Herausgebertext. Kleine abgesetzte Druckspuren werden nicht als zusätzliche Zeichen ergänzt; moderne Schrift und Tabellenanordnung beanspruchen keine historische Typenidentität.

Der Brief über den Repsoldschen Meridiankreis bewahrt die Klammerstellung „(jedes 2mal, weil) allemal die Libelle auch umgehängt wird)“, die ausgeschriebenen Beobachtungszahlen und die Formel für ihre Gewichtung. Die sieben Tabellenzeilen, die leeren Winkelstellen, sämtliche Vorzeichen und die drei Sekundenzeichen über den Dezimalkommas bleiben ohne Nachrechnung erhalten. Die sechs einleitenden und zwölf abschliessenden Auslassungspunkte sind einzeln gesetzt. Die eckigen Klammern der historischen Ergänzungen und der Fussnote sowie Brendels Bemerkungen und Namenszeichnung bleiben erhalten. Kleine abgesetzte Druckspuren erhalten keine zusätzliche sprachliche oder mathematische Bedeutung.

Die Abteilung über den Reichenbachschen Meridiankreis beginnt mit den einundzwanzig gedruckten Briefauszügen bis Gauss an Olbers vom 28. Februar 1824. Die beiden vorausgehenden Briefe Bessels vom 5. Juni und 1. Juni 1820 stehen in dieser gedruckten Reihenfolge. Die historische Quellenangabe nennt die drei Briefausgaben mit ihren gedruckten Band-, Orts- und Jahresangaben. Das Quecksilberzeichen ist als bearbeitbares Schriftzeichen gesetzt. Der gedruckte Polhöhenwert bewahrt den Abstand nach dem Sekundenzeichen vor 79, ohne ein Dezimalkomma hinzuzufügen. Die acht übrigen Sekundenzeichen über Dezimalkommas, die Vorzeichen, sämtliche eckigen und geschweiften Klammern und die Auslassungsreihen bleiben erhalten; die letzte Reihe enthält sieben einzeln gesetzte Punkte nach dem Satzpunkt. Die Fussnoten einschliesslich des Hinweises auf Seite 342 und des vollständigen Bohnenberger-Titels gehören zum historischen Text. Abgesetzte Druckspuren werden nicht als zusätzliche Zeichen ergänzt.

Die Beobachtungstabellen des Briefes vom 12. Mai 1820 enthalten sämtliche dreissig Sternzeilen, die vier Zeilen mit je neun Beobachtungszahlen oder Strichen, die drei Perioden und die direkte und reflektierte Beobachtung vom 10. Mai. Leere Datums- und Einheitenstellen bleiben leer. Der einleitende Winkelwert enthält kein Dezimalkomma vor 87; der spätere Tabellenkopf enthält es. Die beiden Doppelpunkte nach 31,17, das Quadrat bei Gamma, die fünf zu diesen Briefen gehörenden Fussnoten, die sieben Reihen mit je sechs Auslassungspunkten und die abschliessende eckig geklammerte Liste von sechs Sternen sind erhalten. Der Fussnotenverweis neben den beiden Lambda-Draconis-Zeilen bleibt erhöht zwischen den Zeilen; daraus wird keine mathematische Bedeutung abgeleitet. Isolierte Druckspuren neben den Zahlen werden nicht als zusätzliche Zeichen ergänzt.

Der Brief vom 28. Juni 1820 enthält die sieben Sternspalten mit 95 Beobachtungszeilen, die sechs Vergleichsspalten mit 34 Zeilen, die vier Polswerte und die drei Sonnenbeobachtungen mit ihrem gedruckten Mittel. Die Sternspalten sind in zwei Gruppen von vier und drei, die Vergleichsspalten in zwei Gruppen von drei Spalten gesetzt; Zahlen und Reihenfolge bleiben erhalten. Fehlende Einheiten und Vergleichswerte sind nicht ergänzt. Die Klammer bei den Polswerten umfasst nur die Perioden II–IV. Vier historische Fussnoten, das Druckersignaturzeichen 41 mit erhöhtem Stern und die beiden Reihen mit je sechs Auslassungspunkten gehören zum enthaltenen Text. Kleine teilweise geschlossene Ziffernkonturen, insbesondere beim Fehlerwert 0,61 und den Ziffern 3 und 6, bleiben in ihrer Druckabsicht qualifiziert. Abgesetzte Spuren zwischen „ich“ und „den“ in der Sirius-Fussnote sowie neben den Tabellen werden nicht als zusätzliche sprachliche oder mathematische Zeichen gedeutet.

Die Briefe vom 10. Juli, 3. August und 17. August 1820 bewahren ihre sechs historischen Absätze, die beiden geschweiften Klammerpaare, sechs Reihen mit je sechs und eine Reihe mit drei Auslassungspunkten sowie die historische Fussnote. Deren Hauptvorlage zeigt „Gottingische“, das Vergleichsexemplar „Göttingische“; so steht es hier. Die dreizehn Sternzeilen mit ihren Indizes und den beiden Richtungsangaben, die zwei Polbeobachtungen und beide gedruckten Mittel bleiben ohne Nachrechnung erhalten. Leere Einheiten und Bezeichnungen sind nicht ergänzt. Das Komma im letzten Polhöhenmittel ist in der vergrösserten Hauptvorlage sichtbar. Die Wörter „vollkommen“ und „nie“ bleiben gesperrt. Abgesetzte Flecken, darunter der Fleck im freien Tabellenraum des Vergleichsexemplars, werden nicht als zusätzliche Zeichen gedeutet. Moderne Schriften und Tabellenanordnung beanspruchen keine historische Typenidentität.

Der Brief vom 7. December 1820 bewahrt die sieben Perioden, die acht Sterne der fünften Periode, das dreizeilige Gewichtsbeispiel mit seinem Ergebnis, beide dreizeiligen Vergleichsspalten und sämtliche zweiundzwanzig Endresultate mit Datum, Gewicht und Vergleichswert. Die drei Striche anstelle von Vergleichswerten, alle Dittozeichen, die beiden verschiedenen Klammerstellungen bei Bessel und das gedruckte Mittel bleiben ohne Nachrechnung erhalten. Die Fussnote hat zwei Verweise. Die Schlussabsätze, die beiden zusätzlichen Bestimmungen und die sechs Reihen mit je sechs Auslassungspunkten gehören zum Text. Das Komma im ersten Polwert ist in der Hauptvorlage sichtbar, im Vergleichsexemplar nicht deutlich ausgeprägt. Ein runder abgesetzter Punkt rechts oben neben dem ersten c der Tabelle ist in der Hauptvorlage sichtbar, im Vergleichsexemplar nicht; eine gesonderte Prime oder sprachliche Zeichenfunktion ist daraus nicht sicher festzustellen. Die beiden c-Zeilen werden nicht nach früheren Sternbezeichnungen vereinheitlicht. Der runde Buchstabe vor dem Strich in der Ursa-major-Zeile ist durch ein aufrechtes o wiedergegeben; aus dieser Kontur wird keine sichere Unterscheidung zwischen lateinischem und griechischem Alphabet abgeleitet. Weitere abgesetzte Druckspuren werden nicht als zusätzliche Zeichen ergänzt.

Die folgenden fünf Briefauszüge vom Februar 1821 bis Januar 1824 bewahren die vollständige Refractionsformel mit dem Multiplikationskreuz, die gemischte Zahl mit einem halben Bogensekundenanteil, die vier geschweiften Klammerpaare, die historische Fussnote und den gesonderten Herausgeberhinweis zur Tabelle auf Seite 346. Zehn Auslassungsreihen enthalten je sechs Punkte; die letzte enthält vier. Die sechs historischen Absätze und die unterschiedlichen Schreibungen bleiben erhalten. Eine unregelmässige Spur an der schliessenden Klammer nach „nicht“ im Olbers-Brief wird nicht als zusätzlicher Satzpunkt gedeutet. Moderne Schrift und Reflow beanspruchen keine historische Typenidentität.

Die drei Briefe vom Februar 1824 behalten Gauss’ wechselnde Beurteilungen der Polhöhe, die drei positiven Unterschiede der Circumpolarsterne, sämtliche neunzehn Sternwerte und das gedruckte Mittel bei. Die Zahl mit dem halben Bogensekundenanteil, die verschiedenen Bezeichnungen $\alpha^2$ und $\alpha'$, das ausdrücklich mit einem Prime versehene $c'$, die Dittozeichen, die leeren Tabellenstellen, die beiden Fehlerangaben und die vier historischen Fussnoten bleiben erhalten. Die Auslassungsreihe nach „wenden.“ enthält drei Punkte, die nach „Nothwendig“ fünf. Eine einzelne tiefe Druckspur vor „sein“ nach der zweiten Fehlerangabe auf Blatt 342 ist in der Vergleichsausgabe nicht vorhanden und wird nicht als zusätzliches Satzzeichen gedeutet. Ebenso erhalten abgesetzte Spuren neben dem Text und über einem Sternnamen keine zusätzliche sprachliche Bedeutung. Moderne Schrift und Reflow beanspruchen keine historische Typenidentität.

Die Blätter 343 bis 406 und 512 bis 524 enthalten die übrigen Briefauszüge zum Reichenbachschen Meridiankreise vom März 1824 bis 1828 mit dem Nachlass [I] und [II] und Brendels Bemerkungen; Verschiedenes zur sphärischen und praktischen Astronomie, [1] bis [12], und die Anzeige von J.~C.~E.~Schmidts \textit{Theorie der astronomischen Strahlenbrechung} aus den Göttingischen gelehrten Anzeigen vom 17. März 1828; die Berichtigungen und Ergänzungen zum Bande, die Bemerkungen von M.~Brendel und L.~Schlesinger zur ersten Abteilung des elften Bandes, das Inhaltsverzeichnis und die Verlagsanzeige. Das allgemeine Titelblatt (Blatt 4) und diese Blätter wurden von Claude Opus 5.5 (Anthropic) mit der Einstellung effort high, über die Message Batches API, mit einer Anfrage je Digitalisatblatt, am 8. Dezember 2026 transkribiert; zusammengesetzt, gesetzt und an einzelnen Blättern am Digitalisat geprüft (CHECKED\_PAGES.tsv) wurden sie von Claude Opus 5.5 mit der Einstellung effort max am 9. Dezember 2026. Unsichere Lesungen dieser Blätter sind im Quelltext mit dem Befehl \texttt{\textbackslash SourceUncertain} ausgezeichnet; der Satz zeigt die wahrscheinlichere Lesung, und jede solche Stelle steht mit den anderen Lesungen, die das Digitalisat zulässt, in DOUBTS.tsv in der zugrunde liegenden Ausgabe. Historische Schreibweise, Zahlen und offensichtliche Druckfehler der Vorlage sind auch hier beibehalten.

\clearpage
\endgroup
\clearpage
\markboth{}{}

\renewcommand{\EdPrefix}{en-}\gdef\GPlang{en}\gdef\GPedition{English}
\pdfbookmark[-1]{Part II. English translation}{en-edition}
\hypertarget{part-en}{}\zlabel{part-en}
\begingroup
% Part II. English translation of 24 December 2026. The account of the edition says how it was made.
\selectlanguage{english}
\setlength{\parindent}{1.2em}
\setlength{\parskip}{0pt plus .3pt}
\setlength{\emergencystretch}{1.4em}
\widowpenalty=10000\clubpenalty=10000\displaywidowpenalty=10000
\pagestyle{fancy}\fancyhf{}\fancyfoot[C]{\thepage}
\GaussNewcommand{\headrulewidth}{0pt}\raggedbottom
\GaussNewcommand{\SourceLeaf}[1]{\GPleaf{\GPlang}{#1}\label{\EdPrefix native-#1}}
\GaussNewcommand{\NoSourceHead}{}
\GaussNewcommand{\HistoricalHead}[3]{}
\GaussNewcommand{\HistoricalFoot}[2]{}

\providecommand{\SourceUncertain}[2]{#1}
\providecommand{\AstroFont}{}
\providecommand{\GreekFont}{}
\providecommand{\CyrFont}{}
\providecommand{\SignSerif}{}
\GaussNewcommand{\AstroSign}[1]{\ensuremath{\mathord{\text{\GaussSignCode{#1}}}}}
\providecommand{\Sun}{\AstroSign{2609}}\providecommand{\SunSign}{\AstroSign{2609}}\providecommand{\SignSun}{\AstroSign{2609}}
\providecommand{\Sunsign}{\AstroSign{2609}}\providecommand{\AstroSun}{\AstroSign{2609}}
\providecommand{\MoonSign}{\AstroSign{263E}}\providecommand{\Moon}{\AstroSign{263E}}\providecommand{\SignMoon}{\AstroSign{263E}}
\providecommand{\AstroMoon}{\AstroSign{263E}}
\providecommand{\SignEarth}{\AstroSign{2641}}\providecommand{\AstroEarth}{\AstroSign{2641}}
\providecommand{\Mercury}{\AstroSign{263F}}\providecommand{\PlanetMercury}{\AstroSign{263F}}
\providecommand{\Venus}{\AstroSign{2640}}\providecommand{\PlanetVenus}{\AstroSign{2640}}
\providecommand{\Mars}{\AstroSign{2642}}\providecommand{\PlanetMars}{\AstroSign{2642}}\providecommand{\mars}{\AstroSign{2642}}
\providecommand{\Jupiter}{\AstroSign{2643}}\providecommand{\PlanetJupiter}{\AstroSign{2643}}\providecommand{\jupiter}{\AstroSign{2643}}
\providecommand{\Saturn}{\AstroSign{2644}}\providecommand{\PlanetSaturn}{\AstroSign{2644}}\providecommand{\Saturnsign}{\AstroSign{2644}}
\providecommand{\Uranus}{\AstroSign{2645}}
\providecommand{\Ceres}{\AstroSign{26B3}}\providecommand{\Pallas}{\AstroSign{26B4}}\providecommand{\PallasSign}{\AstroSign{26B4}}
\providecommand{\PlanetPallas}{\AstroSign{26B4}}\providecommand{\Juno}{\AstroSign{26B5}}\providecommand{\Vesta}{\AstroSign{26B6}}
\providecommand{\AscNode}{\AstroSign{260A}}\providecommand{\AscendingNode}{\AstroSign{260A}}\providecommand{\Node}{\AstroSign{260A}}
\providecommand{\Knoten}{\AstroSign{260A}}\providecommand{\DescNode}{\AstroSign{260B}}
\providecommand{\Conjunction}{\AstroSign{260C}}\providecommand{\Opposition}{\AstroSign{260D}}
\providecommand{\VernalEquinox}{\AstroSign{2648}}
\providecommand{\PointingHand}{\AstroSign{261B}}
\providecommand{\Thaler}{{\GaussResponse}}
\providecommand{\Reichsthaler}{\raisebox{.3ex}{\scriptsize.}\kern-.05em\textit{\textflorin{}}}
\providecommand{\ThalerSign}{\raisebox{.3ex}{\scriptsize.}\kern-.05em\textit{\textflorin{}}}
\providecommand{\UprightNeq}{\mathrel{\ooalign{$=$\cr\hidewidth$\vert$\hidewidth\cr}}}
\providecommand{\varbeta}{\text{\GaussGlyph{03D0}{GaussBetaSymbol.pdf}}}
\providecommand{\GreekText}[1]{{\GreekFont #1}}
\providecommand{\CyrText}[1]{{\CyrFont #1}}
\providecommand{\cyrillicfont}{\CyrFont}
\providecommand{\TextFraktur}[1]{\textfrak{#1}}
\providecommand{\SourcePlate}[2]{\begin{center}\includegraphics[width=\linewidth]{#1}\end{center}}

\providecommand{\OtherRightsOmittedText}[1]{[\textit{A passage by #1 is left out of this deposit: its rights belong to its author or
  heirs. It is in our edition on GitHub.}]}
\ifcsname OtherRights\endcsname\expandafter\RenewEnviron\else\expandafter\NewEnviron\fi{OtherRights}[1]{%
  \ifOmitOtherRights\par\noindent\OtherRightsOmittedText{#1}\par
  \else\par\BODY\par\fi}
\providecommand{\OtherRightsInput}[2]{\ifOmitOtherRights\clearpage\par\noindent\OtherRightsOmittedText{#1}\par\else\input{#2}\fi}
\GaussNewcommand{\SourceScope}{2--4, 6, 8--133, 136--137, 140--143, 148--199, 202, 204--224, 226--262, 264, 266--406, 512--524}
\GaussNewcommand{\SourceLeaf}[1]{\GPleaf{\GPlang}{#1}}
\OmitOtherRightstrue

%% the text

%% ---- begin parts/opening_titles_002_003.tex (inlined; the line after its last line continues the line that input it)
\clearpage\begingroup\NoSourceHead\SourceLeaf{2}
\begin{center}
\vspace*{.65in}
{\Large CARL FRIEDRICH GAUSS}\\[.4in]
{\Huge WORKS}\\[.5in]
{\large ELEVENTH VOLUME, FIRST PART}\\[.55in]
{\small PUBLISHED}\\[.3in]
{\small BY THE}\\[.3in]
SOCIETY OF SCIENCES\\[.3in]
{\small AT}\\[.3in]
{\Large\textls[120]{GÖTTINGEN}}
\vfill
ON COMMISSION WITH JULIUS SPRINGER IN BERLIN\\[.15in]
1927.
\end{center}
\clearpage\SourceLeaf{3}\NoSourceHead
\begin{center}
\vspace*{2.3in}
{\Large CARL FRIEDRICH GAUSS WORKS}\\[.5in]
{\large VOLUME XI\,{\normalsize 1}.}
\end{center}
\par\endgroup

%% ---- begin parts/general_title_004.tex (inlined; the line after its last line continues the line that input it)
\clearpage\begingroup\setlength{\emergencystretch}{3em}\tolerance=1000
\SourceLeaf{4}\NoSourceHead
\null\vfill\begin{center}
{\Huge CARL FRIEDRICH GAUSS}\\[.45in]
{\fontsize{40}{46}\selectfont\bfseries WORKS}\\[.6in]
{\large \textls[100]{ELEVENTH VOLUME, FIRST PART.}}\\[1.2in]
{\footnotesize PUBLISHED}\\[.12in]
{\scriptsize BY THE}\\[.12in]
{\large SOCIETY OF SCIENCES}\\[.12in]
{\scriptsize AT}\\[.12in]
{\Large \textls[400]{GÖTTINGEN.}}\\[.15in]
{\large ON COMMISSION WITH JULIUS SPRINGER IN BERLIN.}\\[.15in]
{\large 1927.}
\end{center}\vfill\null
\par\endgroup

%% ---- begin parts/physics_title_006.tex (inlined; the line after its last line continues the line that input it)
\clearpage\begingroup\NoSourceHead\pdfbookmark[0]{PHYSICS. SUPPLEMENTS TO VOLUME V.}{en-div-6-0}\hypertarget{en-div-6-0}{}\zlabel{en-div-6-0}\SourceLeaf{6}
\begin{center}
\vspace*{2.5in}
{\Large PHYSICS.}\\[.45in]
{\large SUPPLEMENTS TO VOLUME V.}
\end{center}
\HistoricalFoot{XI.}{1}
\par\endgroup

%% ---- begin parts/report_I_008_011.tex (inlined; the line after its last line continues the line that input it)
\clearpage\begingroup\NoSourceHead\pdfbookmark[0]{[MECHANICS, MEASURE AND MEASUREMENT.]}{en-div-8-0}\hypertarget{en-div-8-0}{}\zlabel{en-div-8-0}\SourceLeaf{8}
\begin{center}
{\Large [MECHANICS, MEASURE AND MEASUREMENT.]}\\[1.3em]
{\large [OFFICIAL REPORTS.]}\\[1.3em]
[I.]\\[.7em]
REPORT ON THE REALIZATION OF THE HANOVERIAN\\
STANDARD FEET.
\end{center}\nopagebreak[4]
\noindent\hspace*{\parindent}Since a single foot is much too short to serve as a standard measure, I preferred to realize a length of two feet. It was no small help, too, that under the law this length is to be exactly 23 English inches.

The English measure was furnished by a yardstick made of wrought brass by \textsc{Dollond} in London in 1828, with 6 extra inches, making \(3\frac{1}{2}\) English feet in all. Before delivery, Captain \textsc{Kater} had compared this rod with the English standard yard, which, as is well known, has since been destroyed in the fire at the English Houses of Parliament, though several copies compared with it to the highest precision still survive. That comparison, however, covered only the full yard on \textsc{Dollond}'s rod, i.e., the interval between the 0 mark and the 36-inch mark, which was found to be \(\frac{27}{100{,}000}\) of an English inch shorter than the standard yard. I shall express all the quantities given in this report in these same hundred-thousandths of an English inch.
\HistoricalFoot{}{1\textsuperscript{*}}

\par\Needspace{4\baselineskip}\SourceLeaf{9}\HistoricalHead{4}{L}{PHYSICS, OFFICIAL REPORTS.}
The difference of 27 parts just mentioned calls for a further explanation. It is about the thickness of a fine spider's thread, and also indicates roughly how accurately a skilled instrument maker can copy a given measure with a scribing apparatus. The subsequent \textls[120]{check}, on the other hand, or, what comes to the same thing, the comparison of two finished measures with a good comparator, can indeed be made with considerably greater precision, though it can never vouch for \textls[120]{a single part}. In the \textls[120]{first} operation, by contrast (the mechanical work), the maker can achieve greater precision only by persevering in grinding away the end marks still found insufficiently accurate and making fresh attempts to replace them until at last one comes out satisfactorily. But the considerable time taken by the checks themselves, every time, must naturally set a limit to this, especially since differences as small as these count for nothing for ordinary purposes, while for the most exacting purposes exact \textls[120]{knowledge of the size} of the remaining difference is as good as perfect equality.

Now if the individual inches into which \textsc{Dollond}'s yard is divided were all perfectly equal, nothing more would have been needed to realize the exact Hanoverian double foot than to make it \(17\frac{1}{4}\) parts longer than 23 such inch divisions, and my own part would then have been only to supervise the checks with the comparator mentioned above. But since perfect equality was quite inadmissible as an assumption, I first had to undertake the lengthy work of determining the actual inequalities among the individual inches with the greatest possible precision. I give the main results here.

1. The distance between the 0 mark and the 4-inch mark was found to be 25,5 parts shorter, while the distance between the 32-inch mark and the end mark, or the 36-inch mark, was 13,6 parts longer, than one ninth of the whole yard from 0 to 36 inches.

2. The distance between the 0 mark and the 9-inch mark was found to be 19,1 parts shorter, while the distance between the 27-inch mark \HistoricalHead{5}{R}{ON THE HANOVERIAN STANDARD FEET.}\SourceLeaf{10}and the end mark was 11,5 parts longer, than one fourth of the whole yard.

It follows that

1. the distance between the 4-inch mark and the 27-inch mark is 14 parts longer,

2. the distance between the 9-inch mark and the 32-inch mark is 5,5 parts longer, than \(\frac{23}{36}\) of the whole yard, or than 23 of its inches would be if all 36 were perfectly equal.

The true Hanoverian double foot must therefore be made 3,25 parts longer than the first distance (from 4\textsuperscript{in.} to 27\textsuperscript{in.}) or 11,75 parts longer than the second distance (from 9\textsuperscript{in.} to 32\textsuperscript{in.}).

One could choose either of these two ways or use both together in the checks; they are the simplest of all the combinations that might have been made.

The instrument maker \textsc{Meyerstein} then undertook to make the standard rods, at first of cast brass. But these had to be discarded, as it turned out that their surfaces did not allow for work as fine as was needed here. New rods were therefore made of wrought brass, which does not come in the thickness needed for a measuring rod and so had to be fitted into grooves in thicker pieces of cast brass. This construction is easier to understand by looking at it than from a description. It is, incidentally, exactly the same as on \textsc{Dollond}'s yard, and so had the further advantage that the proportional expansion with heat could be taken to be the same for all three rods, provided due care was taken to keep them at the same temperature throughout every operation. Without the closest attention to this point, there could be no question of getting concordant results in these delicate operations.

The instrument maker \textsc{Meyerstein} now did his best to meet the conditions above in setting the end marks as closely as his craft permits, and after several attempts that still fell short, one finally came out so close on each rod that I thought I should leave it there. The definitive checks made later, based on 40–50 comparisons for each of the two \HistoricalHead{6}{L}{PHYSICS, OFFICIAL REPORTS.}\SourceLeaf{11}rods, showed that the one intended for dispatch to Hannover and therefore marked No. I \textls[120]{in advance} had come out 5 parts too long, and the other, intended to be deposited with the Society of Sciences and marked No. II in advance, \(2\frac{1}{2}\) parts too long. From what was said above, these differences can be taken as entirely negligible. Had the numbers not already been engraved, I would have reversed the assignments, since the second happened to come out a little closer still. I know of no instance, incidentally, in which a maker doing similar work has achieved closer, or even equally close, agreement.

Finally, the instrument maker \textsc{Meyerstein} took just as much care over the bisections and over subdividing the first foot into single inches,

and it should be noted that for the Hanoverian standard measure, just as for the English one, \(62^{0}\) \textsc{Fahrenheit} or \(13\frac{1}{3}^{0}\) \textsc{Réaumur} is to be taken as the standard temperature, i.e., the Hanoverian foot means half the length that the material rod represents at that temperature.

\medskip\noindent\hspace*{\parindent}Göttingen, 27 January 1841.\hfill /: signed :/\quad C. F. \textsc{Gauss}.

\bigskip\noindent\hfill\begin{minipage}{.66\linewidth}
\small\setlength{\parindent}{1.2em}
\indent This is to certify that this copy agrees with the original.

Hannover, 13 April 1841.

\begin{center}sgd. \textsc{Bening}, chancery councilor.\end{center}
\end{minipage}
\vspace{2em}
\nopagebreak[4]\begin{center}\rule{1.25in}{.3pt}\end{center}
\par\endgroup

%% ---- begin parts/report_II_012_015.tex (inlined; the line after its last line continues the line that input it)
\par\begingroup\NoSourceHead\par\Needspace{13\baselineskip}\SourceLeaf{12}
\begin{center}
[II.]\\[.7em]
REPORT ON THE WAY IN WHICH THE HANOVERIAN STANDARD-\\
POUNDS ARE REALIZED.\\[1em]
\textbf{General preliminary remarks.}
\end{center}\nopagebreak[4]
\noindent\hspace*{\parindent}Two weights can be considered equal only if they contain equal quantities of ponderable mass; if it were practicable to weigh in a vacuum, two equal weights would then be in equilibrium on the balance. In weighing in air, where, as is well known, every body loses as much weight as the air it displaces weighs, this loss of weight would have no effect on the equilibrium if both weights lost the same amount. But since the loss depends on the volume each body occupies and thus, for the same mass, on its specific gravity, bodies that really are equal but differ in specific gravity \textls[120]{appear} unequal on the balance. And conversely, equilibrium on the balance does not establish that the weights are equal, or rather, it establishes that they are unequal if we know that their specific gravities differ. Clearly, then, all comparisons by weighing that require great precision first need a \textls[120]{reduction} to a vacuum, for which the first requirement is to know the specific gravities of the bodies weighed. Wherever any real precision is called for, due account must also be taken of the density of the air at the time, from the barometer and thermometer readings.

For ordinary trade these \HistoricalHead{8}{L}{PHYSICS, OFFICIAL REPORTS.}\SourceLeaf{13}differences can admittedly be taken as quite negligible. But for finer scientific purposes or for making standard weights there can be no question of ignoring them: they must be taken into account as accurately as the means at hand permit. Two pounds of exactly the same mass, one of platinum and the other of brass, must appear unequal on the balance in air, the former 40–45 milligrams heavier than the latter. Conversely, a platinum pound that exactly balances a brass pound is in fact 40–45 milligrams lighter; indeed, it is clear that the same platinum pound that appeared equal to the brass pound in air of a certain density will appear unequal to it if weighed in air of a different density. So when the bodies weighed differ in specific gravity, the balance alone, without reduction to a vacuum, gives different results: one at a higher elevation, another at a lower one, etc. Accordingly, wherever precision is claimed, reduction to a vacuum is generally taken as a matter of course. This naturally applies not only to weights of different metals but also, though to a lesser extent, to those made of the same metal, or rather of metals that go by the same name. The specific gravity of brass, for example, varies so much that two brass pounds of the same mass can appear to differ by 5 milligrams on the balance. This is all the less surprising with brass because it is a mixture of two metals; experience, however, shows something similar even in platinum weights, presumably only because they differ in chemical purity.

If, then, making an accurate copy of a given weight in its true mass, or comparing two weights accurately with one another, requires reducing the weighings to a vacuum by calculation, it is clear that one cannot do without an accurate knowledge of the specific gravity. Weighing in distilled water is the only way to learn it, and only under conditions that rarely occur can some other procedure partly take its place.

\par\Needspace{4\baselineskip}\SourceLeaf{14}\HistoricalHead{9}{R}{ON THE HANOVERIAN STANDARD POUNDS.}
It must be said here that on this point both the French commission that established the French system of weights and the Prussian commission that established the Prussian one are open to reproach: they failed to determine directly and precisely, in advance, the specific gravity of the weights deposited as the legal standard units. It is no longer permissible to do this afterward, for fear that weighing the original weights in water might cause some lasting change, however slight. They ought to have done it \textls[120]{beforehand}, before the weights were finally adjusted and given legal standing. By way of excuse, it may be said that when the French system of measures and weights was established, the requirements were not yet quite as high as they are now; that the balances used in Paris and Berlin could hardly register a single milligram \textls[120]{reliably}; and that people were content to say that platinum was platinum, and brass was brass. But that omission now poses difficulties of its own for anyone who means to do full justice to the means available today. I myself only came to feel those difficulties fully as the work went on, when, by making improvements of my own and using my own way of handling the already excellent \textsc{Repsold} balance employed for the work, I managed to bring it to a degree of perfection at which even small fractions of a milligram could still be determined reliably.

In the following report on the realization of the Hanoverian standard pounds, I have for brevity and to avoid confusion designated the various weights mentioned by letters. Here they are in a single list.
\begin{list}{}{\setlength{\leftmargin}{2.4em}\setlength{\labelwidth}{1.6em}\setlength{\labelsep}{.5em}\setlength{\itemsep}{0pt}\setlength{\parsep}{0pt}\setlength{\topsep}{0pt}}
\item[A.] the French legal standard kilogram of platinum, which has been kept in the National Archives under four locks since 22 June 1799 and is made accessible only on quite exceptional occasions. All other kilograms derive from it as copies, or copies of copies, or through still more intermediate stages that can no longer be traced at all; the Prussian pound, too, derives from it indirectly.
\item[B.] a platinum kilogram made by \textsc{Gambey}, belonging to Conference Councillor \textsc{Schumacher} in Altona. It is, as will be \HistoricalFoot{XI.}{2}\HistoricalHead{10}{L}{PHYSICS, OFFICIAL REPORTS.}\SourceLeaf{15}mentioned below, the most reliable copy in existence anywhere in the world.
\item[C.] a brass kilogram (in two half-kilogram pieces), which I had \textsc{Repsold} in Hamburg make using B as the standard.
\item[D.] the Prussian original pound, which, if I am not mistaken, is kept at the Ministry of Trade and Finance.
\item[E.] a copy of D, which I had Senior Mining Councillor \textsc{Schaffrinsky} in Berlin make in 1836.
\item[F.] a Prussian-Hanoverian pound by \textsc{Repsold}, belonging to Conference Councillor \textsc{Schumacher}.
\item[G.] and H. the two standard pounds made by \textsc{Meyerstein}, H being the one now being sent to Hannover, and G the other, which is to remain in Göttingen and, as previously decided, be deposited with the Society of Sciences.
\end{list}
\HistoricalHead{10}{L}{PHYSICS, OFFICIAL REPORTS.}
\noindent\hspace*{\parindent}The weights D—H are all of brass and are gilded.

Where these weights appear in the expense accounts, they are designated by the same letters.
\begin{center}\rule{1.35in}{.35pt}\end{center}
\noindent\hspace*{\parindent}According to the detailed report \textsc{Eytelwein} gave in the Abhandlungen der Berliner Akademie der Wissenschaften for 1825, the Prussian original pound D was made with the aim of realizing, as accurately as the available means allowed, 467711 milligrams, i.e., millionths of the French unit of weight. Two kilograms were used for this purpose, one of platinum and the other of brass, and a difference of one milligram was found between them (after reducing the weighings to a vacuum). The author of the report himself says that the comparisons made in Paris between the two copies and the original were probably not precise enough to vouch for a single milligram. The value of 467711 milligrams for the whole Prussian pound, or \(233855\frac{1}{2}\) milligrams for half of it (the Cologne coinage mark), is to be taken as official.
\par\endgroup

%% ---- begin parts/report_II_016_020.tex (inlined; the line after its last line continues the line that input it)
\par\begingroup\par\Needspace{4\baselineskip}\SourceLeaf{16}\HistoricalHead{11}{R}{ON THE HANOVERIAN STANDARD POUNDS.}
I therefore had a choice between two ways of realizing the Hanoverian standard pound: either to match its mass as closely as possible to that of the Prussian original pound D, or to realize as closely as possible 467711 millionths of the fundamental unit A.

To begin by trying the \textls[120]{first} course, I had Senior Mining Councillor \textsc{Schaffrinsky} in Berlin make the pound E, which before dispatch [was] compared with the Prussian original pound D by him and Professor \textsc{Encke} in repeated weighings on 21 and 23 March 1836. The result was that on average E appeared half a milligram heavier than D on the balance. Although the records sent to me in full also gave the barometer and thermometer readings during the weighings, the more essential elements for reduction to a vacuum were still missing, namely the specific gravities of D and E. I could, of course, determine the latter myself by weighing in water as soon as I had the necessary means, and I later did so several times. But it was only then that I learned for certain that the specific gravity of the Prussian original pound D had not been determined at all by experiment, so strictly speaking it is \textls[120]{unknown}. It follows that under these circumstances one cannot copy D without leaving an uncertainty, which may be as much as 5 milligrams, as to whether the true masses are equal. I therefore had either to forgo greater precision or to take the second course back to the original source.

Now with the French kilogram A there was indeed, as already mentioned, the same initial uncertainty about its specific gravity. But Conference Councillor \textsc{Schumacher}, who more than any other scholar has devoted himself to comparing the various standard weights with the utmost precision, remedied this drawback with a valuable piece of work. His own kilogram B was compared with the original kilogram with the greatest care in Paris, where two journeys were made for the purpose. The comparison covered not just weight on the balance but also volume\textsuperscript{*})\begingroup\GaussNewcommand{\thefootnote}{}\footnotetext{\textsuperscript{*}) This procedure can be used because the kilograms A and B are very nearly perfect cylinders, but it cannot be used at all for weights that, like the Prussian original pound D, do not have so simple a shape.}\endgroup, the latter by means of an ingenious apparatus made specially \HistoricalFoot{}{2\textsuperscript{*}}\HistoricalHead{12}{L}{PHYSICS, OFFICIAL REPORTS.}\SourceLeaf{17}for the purpose. This work, described in part in \textsc{Schumacher}'s Jahrbuch for 1836, has now established with the utmost precision both the previously unknown specific gravity of the French standard kilogram A and the ratio of \textsc{Schumacher}'s kilogram B to it.

I had \textsc{Repsold} in Hamburg make two brass half-kilograms C, which Conference Councillor \textsc{Schumacher} was kind enough to compare with his kilogram B in a large number of weighings before sending them off, and to send me the records in full.

It is easy to see that the problem to be solved in taking the second course, namely]

to adjust a weight so that its true mass is \(\frac{467711}{1000000}\) of another given weight, is much more difficult and time-consuming than the one in which all that matters is to make one weight equal to another. In the first problem the preparations take the most time, since one first has to make up an entire set of auxiliary weights for oneself and determine them all, from the largest down to the smallest, with a much greater degree of precision than is needed on any other occasion.

I had to break off the work I had been doing on this in the fall of 1836 before reaching any definite results, in order first to devote all my time to making the measures of capacity, and likewise the apothecaries' and jewelers' weights. These circumstances, then a great deal of other work, and finally the thought that it would be best to leave making the standard weights until last, so that I could also draw on all the experience I had gained in the meantime—this was why I could not take up the work again until the summer of 1839. But a result soon emerged, \HistoricalHead{13}{R}{ON THE HANOVERIAN STANDARD POUNDS.}\SourceLeaf{18}as unexpected as it was unwelcome: the half-kilograms C (though always kept under lock with the greatest care and showing no outward change at all) had undergone \textls[120]{changes} in mass over those \(2\frac{1}{2}\) years. These might count as negligible in any other practical respect, but they defeated the delicate purpose at issue here by forcing me to discard all the work of the fall of 1836. The only explanation of this, incidentally, is that those half-kilograms C are not gilded. But for that very reason I could no longer count on the complete stability of the set of auxiliary weights I had made up in 1836 either, since they too were of ungilded brass, and so I was forced first to make up a new set.

It remains for me to report how I finally realized the Hanoverian standard pounds in the work carried out from August to November 1839. Under the circumstances just mentioned, the kilogram C would first have had to be compared afresh with the kilogram B if it were to serve as an intermediate link. Instead I now preferred to use the pound F as the intermediate link. For Conference Councillor \textsc{Schumacher} the work was much the same whether he compared C with B afresh or determined F in fractions of C, since he has a set of auxiliary weights that he made up himself with the greatest care, made of platinum and thus assuring the greatest possible stability. For my part, I gained the advantage that I needed to use the new set of brass auxiliary weights mentioned above only for my weighings in distilled water.

First, then, the specific gravities of the various weights to be compared here were determined by repeated weighings in distilled water and were found to be
\begin{center}
\begin{tabular}{@{}rlcl@{}}
for & E & .\quad.\quad. & 8,401109\\
    & F & .\quad.\quad. & 8,074584\\
    & G & .\quad.\quad. & 8,085009\\
    & H & .\quad.\quad. & 8,057088.
\end{tabular}
\end{center}

\par\Needspace{4\baselineskip}\SourceLeaf{19}\HistoricalHead{14}{L}{PHYSICS, OFFICIAL REPORTS.}
Next, these four pound weights were compared with one another in a very large number of weighings, and F was then sent to Altona, where Conference Councillor \textsc{Schumacher} likewise determined its mass in parts of the kilogram B with the utmost precision by numerous weighings. To remove any doubt, though, as to whether transport might somehow alter the mass of F, it was sent back and forth several times, and equally numerous fresh weighings were made both in Göttingen and in Altona. The pound F thus made the journey between the two places six times, and was compared with E, G, and H on three separate occasions in Göttingen and just as often with B in Altona.

The result of 158 weighings in Göttingen was that (in a vacuum)
\[
\left.\begin{array}{@{}lrl l@{}}
\text{E}&0{,}025&\text{milligrams}&\text{lighter}\\
\text{G}&1{,}483&\text{»}&\text{lighter}\\
\text{H}&2{,}989&\text{»}&\text{heavier}
\end{array}\right\}\ \text{than F.}
\]
\noindent 
The result of the weighings in Altona, on the other hand, was that after all reductions the true weight of F is 467706,310 millionths of the original French kilogram A. The true weights of E, G, H are therefore
\begin{center}
\begin{tabular}{@{}lrlr@{}}
E & 467706,285 & milligrams & ,\\
G & 467704,827 & » & ,\\
H & 467709,299 & » & .
\end{tabular}
\end{center}
\noindent\hspace*{\parindent}
Finally, by inserting carefully adjusted pieces of wire, 6,173 milligrams for G and 1,701 milligrams for H, the two were brought to the legal mass of 467711 milligrams and thus set to the standard as accurately as the art permits today. It is of course assumed that the heads will not be unscrewed again in the future. To give a concrete idea of how small the last correction to the pound H sent to Hannover was, I have enclosed with my report a piece of wire of the same size, and thus weighing 1,701 [milligrams]

It will not be without interest to add what can be said about the relation of the Hanoverian standard pounds, corrected as described, to the Prussian original pound D. The pound E is indeed 4,715 milligrams lighter in true mass than G or H (after correction with the pieces of wire). But because of its considerably greater specific gravity, given above, it loses less when weighed in \HistoricalHead{15}{R}{ON THE HANOVERIAN STANDARD POUNDS.}\SourceLeaf{20}air: on average over all the weighings, E loses 4,027 milligrams less than G and 4,397 milligrams less than H. In other words, under average atmospheric conditions E \textls[120]{appears} on the balance to be 0,688 milligrams lighter than G and 0,318 milligrams lighter than H. Now since E appeared on the balance to be 0,5 milligrams heavier than D, one can infer, so far as one can rely on the weighing made in Berlin and assume that E has remained absolutely unchanged for nearly 5 years, that on the balance G would appear about 1,2 milligrams heavier and H about 0,8 milligrams heavier than the Berlin original pound D. In this respect too, then, the agreement is as close as one could wish or expect.

\medskip
\noindent\hspace*{\parindent}Göttingen, 27 January 1841.\hfill /: signed :/\quad C. F. \textsc{Gauss}.
\par\bigskip
\begin{flushright}\begin{minipage}{.66\textwidth}\small
\setlength{\parindent}{1.2em}
This is to certify that this copy agrees with the original.

\medskip Hannover, 13 April 1841.
\begin{center}signed \textsc{Bening}, chancery councillor.\end{center}
\end{minipage}\end{flushright}
\bigskip
\par\noindent[\textit{Editorial passage by Clemens Schaefer omitted.}]\par
\nopagebreak[4]\begin{center}\rule{1.35in}{.35pt}\end{center}
\par\endgroup

%% ---- begin parts/letter_A1_021.tex (inlined; the line after its last line continues the line that input it)
\par\begingroup\NoSourceHead\par\Needspace{13\baselineskip}\SourceLeaf{21}
\begin{center}
{\Large\textls[150]{CORRESPONDENCE.}}\\[1.5em]
[A.]\\[.8em]
[PRINCIPLES OF MECHANICS.]\\[1.2em]
[1.]\\[.7em]
\textsc{Gauss} to \textsc{Gerling}.\quad Göttingen, 27 January 1834.
\end{center}\nopagebreak[4]
\noindent .\enspace.\enspace.\enspace.\enspace.\enspace.\enspace.\enspace.\enspace.\enspace.\enspace.\enspace.\enspace.\enspace.\enspace.\enspace.\enspace.
\par\noindent\hspace*{\parindent}My view has always been:
\begin{list}{}{\setlength{\leftmargin}{1.5em}\setlength{\labelwidth}{1.2em}\setlength{\labelsep}{.3em}\setlength{\itemsep}{0pt}\setlength{\parsep}{0pt}\setlength{\topsep}{0pt}}
\item[1)] That all obscurity vanishes completely if one starts from \textsc{d’Alembert}'s fundamental principle.
\item[2)] That without this fundamental principle it is impossible to get sufficient clarity at all.
\end{list}
\noindent The fundamental principle itself can probably be put more aptly, though, than it usually is in textbooks on mechanics. I would state it something like this: ``If a system of forces is \textls[120]{statically} equivalent to another system of forces with respect to a system of material bodies connected in any way whatever, then it is, in that same respect, also \textls[120]{mechanically} equivalent to that very system of forces''.
\par\noindent .\enspace.\enspace.\enspace.\enspace.\enspace.\enspace.\enspace.\enspace.\enspace.\enspace.\enspace.\enspace.\enspace.\enspace.\enspace.\enspace.
\par\endgroup

%% ---- begin parts/letter_A2_022_025a.tex (inlined; the line after its last line continues the line that input it)
\par\begingroup\par\Needspace{10\baselineskip}\SourceLeaf{22}\HistoricalHead{17}{R}{GAUSS TO MÖBIUS.}
\begin{center}
[2.]\\[.7em]
\textsc{Gauss} to \textsc{Möbius}.
\par\medskip\rule{\textwidth}{.35pt}\par
{\small [Berichte der mathematisch\,-\,physischen Classe der Königl. Sächsischen Gesellschaft der Wissenschaften zu Leipzig \textbf{31}, 1879, pp. 61–64.]}\par
\rule{\textwidth}{.35pt}
\end{center}\nopagebreak[4]
\noindent\hspace*{.2\textwidth}My most esteemed friend!
\par\noindent\hspace*{\parindent}Please accept my warmest thanks for your valuable work on statics and for your kind letter. Amid the constant distractions of our week of festivities I had no time at all, and in the days since I have had only a few free hours and have really been able to do little more than leaf through your work. Enough, though, to recognize your usual thoroughness and soundness; I am eager for the time when I can read it at leisure.

I cannot, then, give you any comments \textls[120]{on your work} yet. But to show you my interest in the subject itself, I would like to add a brief remark on the principle of virtual velocities, or, as I prefer to say, the principle of virtual motions. You will have to forgive the haste and disorder of its phrasing.

I cannot deny that I am not entirely satisfied with the way this principle is usually presented; even the concept of virtual velocities, or better, of virtual motions, seems to me not to have all the precision and finish one could wish for.

I have taken the opportunity a couple of times to state this splendid principle in the form in which I usually present it in lectures, for example in the first article of my \textit{Theoria generalis figurae fluidorum}. But this seems to have attracted little notice, presumably because it occurs only in passing, without any particular emphasis on what sets it apart or any detailed account of the reasons for it. I remember speaking only once about \textls[120]{my} formulation with Professor \textsc{Dirksen} of Berlin, when \HistoricalFoot{XI{\scriptsize 1}.}{3}\HistoricalHead{18}{L}{PHYSICS. CORRESPONDENCE.}\SourceLeaf{23}I had the satisfaction of convincing him, something of course more easily done in conversation than in a couple of hurried lines.

The name \textls[120]{virtual} motion seems to me rather ill chosen; still, it has been accepted. You will find my precise definition of the concept at the place cited. If the name were not already in use, perhaps \textls[120]{facultative} motions would be a more fitting one and would indicate more precisely \textls[120]{what really matters}. But \textls[120]{let us not be too particular about words}.

What seems more important to me, though, is that all writers, even \textsc{Lagrange}, have framed the principle more narrowly than they needed to. You can see the shackle on every one of them, confining them to the narrower domain where the only cases considered are those completely governed by a single analytical formula.

But this does not exhaust the cases of \textls[120]{nature}. It offers cases just as often in which a single analytical formula does [not] suffice. Is it not a great gain, then, if the highest principle of statics is stated \textls[120]{so} as to take in the actual cases of nature at a stroke?

Let me explain a little more clearly.

Among the conditions to which the facultative motion of a system of material points is subject, one might specify, for example, that one of the material points can move only on a certain surface, put this into an equation, etc. But in nature it is almost never like that. The usual situation, rather, is that the surface \textls[120]{in question} is only the surface of a material solid whose impenetrability \textls[120]{only} prevents the material point from going \textls[120]{into} the solid, not from moving away from it.

A second example would be that two material points must remain at a fixed distance from each other. But what happens extremely often in nature (when, for example, they are connected by a flexible thread) is only that the distance cannot increase, while nothing prevents it from decreasing.

Still other examples could be given, but I will not dwell on them.

Now the usual formulation, taken by itself, excludes all such \HistoricalHead{19}{R}{GAUSS TO MÖBIUS.}\SourceLeaf{24}cases, so common in nature; \textls[120]{mine} includes them all at once.

Today I must confine myself to these few \textls[120]{hints}, but \textls[120]{a word to the wise is enough}.

There are several other points I could mention about the first principles of statics and the theory of motion that seem to me not to be treated deeply enough in the usual accounts. But of course one must always bear in mind the purpose of the writing and the readers it is meant for, and that when the intended readers see nothing amiss, it might not be altogether wise to go deeper than is good for them.

But for those who like to look at everything from the highest and most general point of view, it seems to me that none of the writings goes far enough into the distinction between absolute and relative spaces. They confine themselves from the outset to the phenomena on our little earth, which they take to be at rest, without justifying that choice. I readily grant, though, that it is not altogether easy to present everything \textls[120]{right from the start} from the higher standpoint of a mind standing above the material world, and that the help offered by the hairsplitting of the so-called metaphysicians is likely to be very inadequate.

Take all this simply as my wanting to spend a half hour, snatched with some difficulty, talking a little with you about a few suggestions for thought, something for which so few people have any feeling.

Our September term day will be observed tomorrow or the day after, as usual. But the next November term day is to be shifted a little and held somewhat earlier, since I think I can do Mr. \textsc{von Humboldt} a favor that way, say from 13 to 14 November or from 14 to 15 November, to see whether any considerable magnetic movements occur at the notorious times for shooting stars. I have \textls[120]{left} the \textls[120]{exact} choice of the day (as usual, from 0\textsuperscript{h} to 24\textsuperscript{h} Göttingen mean time) to Mr. \textsc{von Humboldt}, who will shortly announce it in the \textls[120]{newspapers}. \textls[120]{In any event}, the collaborators will also be notified separately by letter.
\HistoricalFoot{}{3\textsuperscript{*}}

\par\Needspace{4\baselineskip}\SourceLeaf{25}\HistoricalHead{20}{L}{PHYSICS. CORRESPONDENCE.}
Continue to think kindly of
\begin{flushright}your most devoted\\C. F. \textsc{Gauss}.\end{flushright}
Göttingen, 29 September 1837.
\par\endgroup
%% ---- begin parts/letter_A3_025b_027.tex (inlined; the line after its last line continues the line that input it)
\begingroup\par\Needspace{10\baselineskip}\SourceLeaf{25b}\HistoricalHead{20}{L}{PHYSICS. CORRESPONDENCE.}
\begin{center}
[3.]\\[.7em]
 \textsc{Gauss} to \textsc{Olbers}. Göttingen, 31 January 1829.
\par\medskip\rule{\textwidth}{.35pt}\par
{\small [\textsc{Wilhelm Olbers}, Sein Leben und seine Werke II, 2, 1910, pp. 517~ff.]}\par
\rule{\textwidth}{.35pt}
\end{center}\nopagebreak[4]
\noindent .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\quad In the course of this I have come back to the theory of capillary action, which I had some ideas of my own for treating from a new point of view several years ago. This seems to me to make the theory considerably simpler and to make good the shortcoming in \textsc{Laplace}'s theory. The latter still owes us a proof of the main theorem that the angle of contact of the liquid at the wall of the vessel [is] constant, i.e., depends only on the ratio of the attraction that the parts of the vessel exert on the liquid to the attraction of the former for one another.

I have been using the property just mentioned in practical astronomy for a good while now. You know that for several years I have determined the zero point of the meridian circle by setting it on the nadir, where the image of the reticle is seen reflected from a surface of mercury. If the vessel is smaller than the objective, some of the light is obviously lost for that reason alone, but still more is lost because capillary action makes the mercury itself depart perceptibly from a plane even a considerable distance from the edge (Figure 1 [on p. 21]). I avoid this by using a vessel whose inner surface I have had turned conical at the top, narrowing upward at an angle of about \(45^{0}\).

In this vessel the surface of the mercury has not the slightest perceptible convexity. This idea could be put to good use in many other cases too. That end can also, incidentally, be \HistoricalHead{21}{R}{GAUSS TO OLBERS.}\SourceLeaf{26}fairly well achieved by pouring the mercury into a very shallow gold dish, or into another that can be amalgamated.
\begin{center}
\GaussFigure{e-001}{\begin{tikzpicture}[x=.0075cm,y=-.0075cm,line width=.55pt,line cap=round,line join=round]
\draw (123,490)--(136,26)--(147,38)--(164,52)--(178,50)--(193,66)--(210,95)--(227,120)--(238,127)--(250,118)--(263,132)--(274,144)--(295,126)--(318,105)--(334,90)--(343,94)--(369,81)--(391,71)--(402,63)--(412,77)--(432,64)--(449,56)--(460,64)--(489,40)--(479,503);
\draw (142,333)..controls (243,369) and (348,380)..(466,345)--(462,439)..controls (349,408) and (238,412)..(138,437)--cycle;
\draw (138,458)..controls (251,428) and (353,433)..(463,463)--(461,496)..controls (338,534) and (244,515)..(138,487)--cycle;
\begin{scope}
\clip (79,605)..controls (220,555) and (350,555)..(522,611)--(501,676)--(91,667)--cycle;
\foreach \y in {574,594,614,634,654,674}{\foreach \x in {65,87,...,535}{\draw[line width=.35pt] (\x,\y)--++(12,-11);}}
\end{scope}
\draw (79,605)..controls (220,555) and (350,555)..(522,611);
\draw (78,681)--(58,583)..controls (55,572) and (68,567)..(74,579)--(91,667)--(501,676)--(527,592)..controls (531,580) and (543,580)..(543,592)--(515,692)--cycle;
\begin{scope}
\clip (745,681)--(745,638)..controls (745,622) and (753,614)..(761,605)--(1182,605)..controls (1197,615) and (1204,629)..(1205,643)--(1205,681)--cycle;
\foreach \y in {614,634,654,674,694}{\foreach \x in {731,753,...,1220}{\draw[line width=.35pt] (\x,\y)--++(12,-11);}}
\end{scope}
\draw (761,605)--(1182,605);
\draw (731,695)--(730,642)..controls (730,613) and (744,600)..(764,583)..controls (774,577) and (780,585)..(772,594)--(755,613)..controls (745,625) and (745,632)..(745,643)--(745,681)--(1205,681)--(1205,643)..controls (1204,626) and (1192,613)..(1173,594)..controls (1164,585) and (1175,575)..(1184,584)..controls (1207,605) and (1217,617)..(1217,646)--(1217,695)--cycle;
\node[font=\small,anchor=north] at (300,735) {Fig. 1.};
\node[font=\small,anchor=north] at (975,735) {Fig. 2.};
\end{tikzpicture}}
\end{center}
\noindent\hspace*{\parindent}
In the course of those investigations, which hardly lend themselves to an extract here, I have lately come upon a new fundamental principle of mechanics, which I do want to tell you about. As you know, the principle of virtual velocities already turns all of statics into a mathematical problem, and d’\textsc{Alembert}'s principle for mechanics in turn reduces mechanics to statics. So it is in the nature of things that there can be no new fundamental principle unless it is contained in substance in those two and can be derived from them. Still, I do not think this makes every new fundamental principle worthless. The principle of virtual velocities is certainly invaluable, but it seems to me to have this peculiarity: it wins approval only on closer acquaintance, and everyone, on \textls[120]{first getting to know it}, is struck with wonder that nature has imposed on itself a law whose credentials are certainly not apparent at first. In the second place, it is of course entirely in keeping with the natural course of development, both in the history of the science itself and in the education of the individual (the beginner), that statics should precede mechanics and mechanics should be founded on statics. But from a \textls[120]{higher} standpoint, I think it really ought to be just the other way around, since statics is nothing but a very special case of mechanics.

I now find that it can all be \HistoricalHead{22}{L}{PHYSICS. CORRESPONDENCE.}\SourceLeaf{27}summed up in an extremely simple law, or, if you prefer, in two, with a trivial one first:
\par\noindent\hspace*{\parindent}1) The motion of a \textls[120]{free} material point in each infinitely small interval of time is composed of the separate motions it will have, partly as a result of inertia, according to its speed and direction at the beginning of the interval, and partly as a result of the individual forces acting on it.
\par\noindent\hspace*{\parindent}2) If the motion of a system of material points is not free but is restricted by mutual relations or by external obstacles, the positions they actually occupy after an infinitely small interval of time are \textls[120]{as close as possible} to those in which they would have to find [themselves] as a result of free motion. As close as possible here means exactly what it does when one represents observations involving random errors. Specifically: let \(m,m',m''\) etc. be the material points; let \(p,p',p''\) etc. be the positions in space they occupy at the beginning of an infinitely small interval of time; let \(q,q',q''\) etc. be the positions they would occupy at the end of the interval if they could all move freely; let \(r,r',r''\) etc. be the positions they actually occupy at the end of the interval; let \(R,R',R''\) etc. be \textls[120]{unspecified} positions they can occupy simultaneously without violating the constraints (so that \(p,p',p''\) etc. and \(r,r',r''\) etc. are included among the general \(R,R',R''\) etc., but \(q,q',q''\) etc. are not); then the sum
\[
 m(qr)^2+m'(q'r')^2+m''(q''r'')^2+\text{etc.}
\]
\noindent 
is a minimum, i.e., the smallest of all the values
\[
 m(qR)^2+m'(q'R')^2+m''(q''R'')^2+\text{etc.}
\]

This perfect parallel between the ways out that nature on the one hand and the geometer at their calculations on the other—each in their own particular business—choose in cases of conflict has given me much pleasure. It goes without saying that in the case of equilibrium
\[
 m(qp)^2+m'(q'p')^2+m''(q''p'')^2+\text{etc.}
\]
\noindent 
is itself the minimum.
\par\noindent\makebox[\textwidth][s]{.\hfill .\hfill .\hfill .\hfill .\hfill .\hfill .\hfill .\hfill .\hfill .\hfill .\hfill .\hfill .\hfill .\hfill .\hfill .\hfill .\hfill .\hfill .\hfill .\hfill .\hfill .\hfill .\hfill .\hfill .\hfill .\hfill .}
\nopagebreak[4]\begin{center}\rule{.25\textwidth}{.35pt}\end{center}
\par\endgroup

%% ---- begin parts/letter_B1_028.tex (inlined; the line after its last line continues the line that input it)
\par\begingroup\par\Needspace{13\baselineskip}\SourceLeaf{28}\NoSourceHead
\begin{center}
[B.]\\[.8em]
 [MEASURE AND MEASUREMENT.]\\[1.3em]
 [1.]\\[.7em]
 \textsc{Gauss} to \textsc{Olbers}. [Göttingen, 8 December 1817].
\par\medskip\rule{.78\textwidth}{.35pt}\par
{\small [\textsc{Wilhelm Olbers}, Sein Leben und seine Werke, II, 1, 1900, pp. 674, 675.]}\par
\rule{.78\textwidth}{.35pt}
\end{center}\nopagebreak[4]
\noindent .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .
\par\noindent\hspace*{\parindent}I am equally interested in the prospect that the French system of measures might perhaps be generally adopted. I find this system extremely convenient and gladly use it everywhere, and I believe that all or most of what has been said against adopting it generally is based on prejudice. It is only in the very finest measurements, I think, that serious inconveniences arise from introducing a \textls[120]{natural} system of measures, and one must always have some individual standard alongside it. If, for example, a new arc measurement is made in some part of the world in the year 1900, the value of the degree must not be given in meters, because the purpose of every arc measurement, directly or indirectly, is to find the meter. If it is given in meters, the meter does not mean \(\frac{1}{10000000}\) of the earth's quadrant, but the length, at such and such a temperature, of the piece of iron that in the year NN was taken for that length and was deposited at NN in that belief. So the wavering never ends.
\par\noindent .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .
\par\endgroup

%% ---- begin parts/letter_B2_029a.tex (inlined; the line after its last line continues the line that input it)
\par\begingroup\par\Needspace{10\baselineskip}\SourceLeaf{29}\HistoricalHead{24}{L}{PHYSICS. CORRESPONDENCE.}
\begin{center}
[2.]\\[.7em]
\textsc{Gauss} to \textsc{Bessel}. Göttingen, 1 April 1827.
\par\medskip\rule{.78\textwidth}{.35pt}\par
{\small [Briefwechsel zwischen \textsc{Gauss} und \textsc{Bessel}, Berlin 1880, p. 470.]}\par
\rule{.78\textwidth}{.35pt}
\end{center}\nopagebreak[4]
\noindent .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .
\par\noindent\hspace*{\parindent}I read what you told me about your pendulum experiments with exceedingly great interest. How hard it is to be sure of the absolute magnitude of a constant that enters into natural phenomena! As long as we cannot do so, that is, cannot do so with the same precision, it seems to me most inappropriate \textls[120]{to try to bring into use} a natural measure, and all our measures \textls[120]{must until then} remain dependent on an individual standard deposited somewhere. The \textls[120]{French} meter \textls[120]{was meant} to be a natural measure, but it ceased to be one as soon as it was laid down that it should be \(443^{\mathrm{l}}{,}296\) etc. From that moment it was just as arbitrary a measure as any other; all that was done was to increase the number of arbitrary measures by one. One could have foreseen that the time would come (as in \textsc{Puissant}'s \textit{Instruction sur l’usage des tables de projection}, 1821, p. 47) when the earth's quadrant would be \textls[120]{not} 10000000 meters but 10000724 meters. All the more care, then, should be taken to preserve the measures used in arc measurements and in measuring pendulum lengths.
\par\noindent .\ .\ .\ .\ .\hspace{.75em} .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .
\par\endgroup
%% ---- begin parts/letter_B3_029b_031a.tex (inlined; the line after its last line continues the line that input it)
\begingroup\par\Needspace{10\baselineskip}\SourceLeaf{29b}\HistoricalHead{24}{L}{PHYSICS. CORRESPONDENCE.}
\begin{center}
[3.]\\[.7em]
\textsc{Gauss} to \textsc{Schumacher}. Göttingen, 23 April 1836.
\par\medskip\rule{.78\textwidth}{.35pt}\par
{\small [Briefwechsel zwischen \textsc{Gauss} und \textsc{Schumacher}, III, Altona 1860, p. 51.]}\par
\rule{.78\textwidth}{.35pt}
\end{center}\nopagebreak[4]
\noindent .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .
\par\noindent\hspace*{\parindent}Since you have not fitted a spirit level to your own balance (and, from what you tell me, really do not need one), it may not be uninteresting if I draw your attention \HistoricalHead{25}{R}{GAUSS TO SCHUMACHER.}\SourceLeaf{30}to a point that seems to me essential when a spirit level is attached to a balance. If you have already considered it, please skip what follows and excuse me.

If a spirit level is attached, and even a very slight change in the inclination of the beam is thus accompanied by a \textls[120]{comparatively} large shift of the bubble, this produces a \textls[120]{considerable change in the moment}. The balance itself thus becomes more sensitive, and it can easily become so sensitive that it tips right over or that no stable equilibrium is possible at all. Of course you will not object that the air bubble weighs so little that the change in its moment must be quite imperceptible; strictly speaking, what matters here is not the moment of the body of air but that of an equal volume of alcohol.

\noindent\begin{minipage}[t]{.69\textwidth}\setlength{\parindent}{1.2em}\indent
For when the bubble has moved from \(A\) to \(B\), what matters is not the product \(AB\times\) weight of the air in the bubble; instead, that
\end{minipage}\hfill
\begin{minipage}[t]{.28\textwidth}\vspace{-1.4ex}\centering
\GaussFigure{e-002}{\begin{tikzpicture}[x=.0048cm,y=-.0048cm,line width=.5pt,line cap=round]
\begin{scope}
\clip (32,72)--(115,72)..controls (138,128) and (214,128)..(245,72)--(376,72)..controls (407,128) and (468,128)..(499,72)--(592,72)--(592,283)--(32,283)--cycle;
\foreach \y in {76,96,...,296}{\foreach \x in {22,44,...,616}{\draw[line width=.3pt] (\x,\y)--++(12,-11);}}
\end{scope}
\draw (32,72) rectangle (592,283);
\draw (115,72)..controls (138,128) and (214,128)..(245,72);
\draw (376,72)..controls (407,128) and (468,128)..(499,72);
\node[anchor=south,font=\small] at (180,66) {\(A\)};
\node[anchor=south,font=\small] at (438,66) {\(B\)};
\end{tikzpicture}}
\end{minipage}\par\noindent
weight can be ignored altogether; one need only consider that just as much alcohol has moved to \(A\) as was previously in \(B\). But such a change in moment is, as I said, comparatively quite considerable. Other things being equal, the balance will tip over all the more easily (and thus be completely unusable in this state),
\par\noindent\hspace*{\parindent}1) the more sensitive the balance was on its own, without the spirit level,
\par\noindent\hspace*{\parindent}2) the smaller its load,
\par\noindent\hspace*{\parindent}3) the more sensitive (the less curved) the spirit level,
\par\noindent\hspace*{\parindent}4) the larger the bubble.
\par\noindent\hspace*{\parindent}It follows that this device can indeed work wonderfully on balances for heavy loads (e.g., loads of 50 {℔} each). But if a spirit level is to be used on a balance for light loads, it must not be very sensitive, it must have a small bubble, and the rest of the balance must be designed so that it has only very slight sensitivity before the spirit level is attached. With my own balance, although its sensitivity is actually too low, fitting the smallest and \HistoricalFoot{XI{\scriptsize 1}.}{4}\HistoricalHead{26}{L}{PHYSICS. CORRESPONDENCE.}\SourceLeaf{31}least sensitive spirit-level tube I have available still makes it tip over, despite the very small bubble, even with 500 grams in each pan. (I had mounted the spirit level under the beam; \textls[120]{above} it, of course, the balance tips over even \textls[120]{more easily}.) Now since the bubble can in any case change with the temperature in the course of the work, and every change in the bubble must also change the value of a deflection, I am still not sure whether it is advisable at all to attach a spirit level to balances for moderate loads. In any event, it would be very difficult to arrange things so that one could use the balance both ways, with the spirit level today and without it tomorrow.\quad .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .
\par\endgroup
%% ---- begin parts/letter_B4_031b_032a.tex (inlined; the line after its last line continues the line that input it)
\begingroup\par\Needspace{10\baselineskip}\SourceLeaf{31b}\HistoricalHead{26}{L}{PHYSICS. CORRESPONDENCE.}
\begin{center}
[4.]\\[.7em]
\textsc{Gauss} to \textsc{Schumacher}. Göttingen, 14 May 1836.
\par\medskip\rule{.78\textwidth}{.35pt}\par
{\small [Briefwechsel zwischen \textsc{Gauss} und \textsc{Schumacher} III, Altona 1860, pp. 57, 58.]}\par
\rule{.78\textwidth}{.35pt}
\end{center}\nopagebreak[4]
\noindent .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .
\par\noindent\hspace*{\parindent}If I can manage it before long, I should be very glad if the balance could stay here for good, though at this moment I cannot yet say anything definite about it. In that case, though, I would very much like the beams to have graduations, if not in single millimeters, then say every 5 or every 10 millimeters. If the divisions could be distinguished by the kinds of marks used, for example if a conspicuous difference every 50 millimeters made them easier to count, the engraved numbers could be left off, as it would probably be difficult to add them now anyway. The main advantage of having graduations is that one no longer depends on having highly accurate sets of very small weights. In the last few days Professor \textsc{Weber} made a very rough trial on a wooden beam, which he graduated on a dividing engine and fitted with needles at the divisions. A rider weighing about \(\frac{1}{3}\) gram was hung over the needles by cocoon threads, and the deflections were observed by the principle of reflection (as in my magnetometers), through a telescope, in the image of a vertical scale \HistoricalHead{27}{R}{GAUSS TO SCHUMACHER.}\SourceLeaf{32}in a mirror attached to the beam. The effect of changing the moment by hanging the rider from one needle or another, etc., was found to vary with the utmost regularity, so that changes equivalent (with a load of \(\frac{1}{2}\) kilogram in each pan) to adding only a small fraction of a milligram to the pan could be detected with certainty, even though the whole thing was not yet protected from drafts by a case, but hung in the open.

Of course, without having seen Mr. \textsc{Repsold}'s balance, I cannot judge what difficulties there might be in putting graduations on it. The beam is hardly likely to have metal enough for one single straight line; then of course one would have to be content
\begin{center}
\GaussFigure{e-003}{\begin{tikzpicture}[x=.008cm,y=-.008cm,line width=.6pt,line cap=round]
\draw (195,712)--(339,604)--(491,713)--(340,826)--cycle;
\draw (188,705)--(204,717) (219,680)--(234,692) (248,660)--(263,672) (276,639)--(291,651) (304,617)--(319,629);
\draw (358,628)--(374,616) (387,648)--(403,636) (414,668)--(430,656) (444,690)--(460,678) (472,712)--(488,700);
\node at (640,713) {or better};
\draw (789,713)--(934,600)--(1089,708)--(942,825)--cycle;
\draw (805,737)--(821,725) (833,758)--(849,746) (860,779)--(876,767) (887,800)--(903,788) (914,821)--(930,809);
\draw (949,809)--(965,821) (977,787)--(993,799) (1006,765)--(1022,777) (1034,742)--(1050,754) (1062,720)--(1078,732);
\end{tikzpicture}}
\end{center}
\noindent 
with two straight lines forming a broken line, and try to determine the obtuse angle between them by some other means. But if it is not practicable to put a usable set of graduations on it, I shall of course have to give it up (i.e., the graduation) and see what I can do some other way, perhaps by mounting a scale on a strip of polished glass behind the balance.\quad .\ .\ .\ .
\par\endgroup
%% ---- begin parts/letter_B5_032b_034a.tex (inlined; the line after its last line continues the line that input it)
\begingroup\par\Needspace{10\baselineskip}\SourceLeaf{32b}\HistoricalHead{27}{R}{GAUSS TO SCHUMACHER.}
\begin{center}
[5.]\\[.7em]
\textsc{Gauss} to \textsc{Schumacher}. Göttingen, 1 July 1836.
\par\medskip\rule{.78\textwidth}{.35pt}\par
{\small [Briefwechsel zwischen \textsc{Gauss} und \textsc{Schumacher} III, Altona 1860, pp. 83, 84.]}\par
\rule{.78\textwidth}{.35pt}
\end{center}\nopagebreak[4]
\noindent\hspace*{\parindent}For \textsc{Olufsen}'s weighings in your Jahrbuch [1836, pp. 244~ff.] I get a mean error for a single weighing \(=0^{\mathrm{P}}{,}119=0^{\mathrm{mgr.}}{,}565\); the \HistoricalFoot{}{4\textsuperscript{*}}\HistoricalHead{28}{L}{PHYSICS. CORRESPONDENCE.}\SourceLeaf{33}present 6, although the load is not even half as large, would give about \(0^{\mathrm{mgr.}}{,}8\)! Is the Paris balance so much better\textsuperscript{*})\begingroup\GaussNewcommand{\thefootnote}{}\footnotetext{\textsuperscript{*}) I do not deny, though, that the mean error cannot be determined with any certainty from so few weighings.}\endgroup, or is there some point in the way I handle it that has so far escaped me? I hardly need to say that I carry out the operation with the utmost care; in particular,
\begin{list}{}{\setlength{\leftmargin}{2.5em}\setlength{\labelwidth}{1.3em}\setlength{\labelsep}{.4em}\setlength{\itemsep}{0pt}\setlength{\parsep}{0pt}\setlength{\topsep}{0pt}}
\item[1)] neither the balance nor the table it stands on is ever in direct sunlight or near any irregular source of heat.
\item[2)] I lift off and set down the weights very carefully with a fork while the balance is supported.
\item[3)] I screw the support up and down \textls[120]{very} slowly.
\item[4)] The doors of both the balance and the room, and of course the windows too, are closed.
\item[5)] I observe from \textls[120]{another} room with a telescope, for which I have arranged things quite conveniently (distance about 20 Paris feet).
\end{list}
\par\noindent\hspace*{\parindent}So far I can see only the following possible explanations:
\begin{list}{}{\setlength{\leftmargin}{2.5em}\setlength{\labelwidth}{1.3em}\setlength{\labelsep}{.4em}\setlength{\itemsep}{0pt}\setlength{\parsep}{0pt}\setlength{\topsep}{0pt}}
\item[1)] When lowered again after being lifted, the balance does not come back to exactly the same spot on the agate plate. This can of course make a difference only to the extent that the agate surface is not \textls[120]{a perfect plane} (even a tilt could make \textls[120]{no} difference if it really were a plane), and of course nothing people make is \textls[120]{perfect}.
\item[2)] But a second cause is probably more likely: when the balance is lowered, the two hangers do not settle on precisely the same spots on the two outer knife edges. Now this makes a difference if the knife edges are not absolutely straight lines parallel to the middle knife edge, and even a \textls[120]{very small} deviation in this respect might well show up in the case at hand. The method the instrument makers use \HistoricalHead{29}{R}{GAUSS TO SCHUMACHER.}\SourceLeaf{34}for this purpose (as I have already said, on \textsc{Weber}'s authority) really is very crude, so one can almost wonder that the balances still do as much as they do. I have turned the matter over a little, and I think the most conclusive test would be to arrange for those pieces of wire, \textls[120]{for the test}, to have considerable play along the knife edge at first, so that one could, for example, let them rest well forward \textls[120]{once} and then well back, keep making corrections until the two positions gave no appreciably different results, and then confine the play within very narrow limits for actual use. What do you think of that?\quad .\ .\ .\ .\ .\ .\ .\ .\ .
\end{list}
\HistoricalHead{29}{R}{GAUSS TO SCHUMACHER.}
\par\endgroup
%% ---- begin parts/letter_B6_034b.tex (inlined; the line after its last line continues the line that input it)
\begingroup\par\Needspace{10\baselineskip}\SourceLeaf{34b}\HistoricalHead{29}{R}{GAUSS TO SCHUMACHER.}
\begin{center}
[6.]\\[.7em]
\textsc{Gauss} to \textsc{Schumacher}. Göttingen, 12 July 1836.
\par\medskip\rule{.78\textwidth}{.35pt}\par
{\small [Briefwechsel zwischen \textsc{Gauss} und \textsc{Schumacher} III, Altona 1860, p. 87.]}\par
\rule{.78\textwidth}{.35pt}
\end{center}\nopagebreak[4]
\noindent .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .
\par\noindent\hspace*{\parindent}If, by the way, I were to have a new balance made, I would consider it an improvement if the hangers (from which the pans, or more exactly the hooks with the pans, hang) had a fairly sharp \textls[120]{knife edge} in their lower eye (parallel to the beam), instead of being rounded there as they are now. This would make the two outer knife edges always bear at the same spots. As things are, if the pans turn a little with the hooks, sometimes a spot a little farther forward, sometimes one a little farther back, will have to be taken as the actual point of support. This matters because one cannot count on the three knife edges being \textls[120]{exactly} parallel to one another and perpendicular to the beam.\quad .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .
\par\endgroup

%% ---- begin parts/letter_B7_035a.tex (inlined; the line after its last line continues the line that input it)
\par\begingroup\par\Needspace{10\baselineskip}\SourceLeaf{35}\HistoricalHead{30}{L}{PHYSICS. CORRESPONDENCE.}
\begin{center}
[7.]\\[.7em]
\textsc{Gauss} to \textsc{Schumacher}. Göttingen, 24 July 1836.
\par\medskip\rule{.78\textwidth}{.35pt}\par
{\small [Briefwechsel zwischen \textsc{Gauss} und \textsc{Schumacher} III, Altona 1860, p. 100.]}\par
\rule{.78\textwidth}{.35pt}
\end{center}\nopagebreak[4]
\noindent .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .
\par\noindent\hspace*{\parindent}One major departure from the usual way of weighing is that I have given up \textsc{Borda}'s method. I really do not understand why people have stuck to it in cases where the greatest accuracy is required, and weighings are therefore repeated \textls[120]{often}. It is quite clear that if you do not tare at all but swap the two weights to be compared from one pan to the other, their inequality gives twice the deflection it would by \textsc{Borda}'s method, and that on a given balance you therefore get exactly as far with 20 weighings by my method as with 80 by \textsc{Borda}'s method (an operation twice as precise has, as you know, four times the weight). What an enormous gain! Of course, there are still a few subsidiary points to take into account (which would take too long to mention here), but they present not the slightest difficulty. In 32 weighings of the {℔} that I made in \textls[120]{this} way, the mean error of a \textls[120]{single} weighing was only 0,2 milligrams, and I have not yet had a single one that differed from the mean by as much as half a milligram.\quad .\ .\ .\ .\ .\ .\ .
\par\endgroup
%% ---- begin parts/letter_B8_035b_037.tex (inlined; the line after its last line continues the line that input it)
\begingroup\par\Needspace{10\baselineskip}\SourceLeaf{35b}\HistoricalHead{30}{L}{PHYSICS. CORRESPONDENCE.}
\begin{center}
[8.]\\[.7em]
\textsc{Gauss} to \textsc{Schumacher}. Göttingen, 4 February 1837.
\par\medskip\rule{.78\textwidth}{.35pt}\par
{\small [Briefwechsel zwischen \textsc{Gauss} und \textsc{Schumacher} III, Altona 1860, pp. 142, 143.]}\par
\rule{.78\textwidth}{.35pt}
\end{center}\nopagebreak[4]
\noindent .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .
\par\noindent\hspace*{\parindent}For balances of the usual design with three knife edges, I would also like to ask for your advice, and perhaps Mr. \textsc{Repsold}'s, on a point I am inclined [to regard] as very important, and as a chief reason why, on otherwise excellent balances, \textls[120]{repeated} weighings often differ far more than one would \HistoricalHead{31}{R}{GAUSS TO SCHUMACHER.}\SourceLeaf{36}expect from the regular oscillations and the precision with which their mean can be determined each time.

It is the \textls[120]{parallelism of the knife edges}. If they are not quite parallel, then, since after release the hanger\textsuperscript{*})\begingroup\GaussNewcommand{\thefootnote}{}\footnotetext{\begin{minipage}{.94\linewidth}\noindent\begin{minipage}[t]{.80\linewidth}\vspace{0pt}\textsuperscript{*}) This is what I call the steel plate that is poised on the knife edge. If
this piece has a name accepted among artisans, you would
oblige me \textls[120]{greatly} by telling me what it is.\end{minipage}\hfill
\begin{minipage}[t]{.17\linewidth}\vspace{0pt}\centering
\GaussFigure{e-004}{\begin{tikzpicture}[x=.0023in,y=-.0023in,line width=.55pt,line cap=round,line join=round]
\draw (30,30)--(280,37)--(280,75)--(50,68)--(50,190)
 .. controls (52,252) and (88,279) .. (128,306)
 .. controls (171,334) and (215,355) .. (220,398)
 --(204,400)
 .. controls (201,369) and (157,345) .. (119,320)
 .. controls (68,291) and (31,248) .. (30,188)--cycle;
\draw (221,73)--(205,134)--(238,134)--cycle;
\draw (212,408) circle [radius=10];
\draw (189,421) .. controls (192,402) and (215,389) .. (228,409)
 .. controls (248,433) and (217,453) .. (203,471)
 .. controls (188,496) and (200,503) .. (215,498)
 .. controls (226,513) and (235,503) .. (239,486);
\draw (192,547)--(205,507)
 .. controls (212,482) and (223,493) .. (225,518)--(233,552);
\end{tikzpicture}}\end{minipage}\end{minipage}}\endgroup never settles back \textls[120]{exactly as} it did before, the moment will change, and so will the result.

But the \textls[120]{usual} means the instrument makers use to test such parallelism are, in my opinion, very crude. \textsc{Weber} and \textsc{Meierstein} tell me that they simply sight along the knife edges toward a single distant object and infer from that whether there is any divergence. I would not blame the eye for being off by more than a degree with so crude a procedure.

I seem to remember that you wrote to me about this once already last year and said that \textsc{Repsold} tested this parallelism by measuring the distances between the knife edges. I have gone through all the letters of yours from last year that I have kept, but I cannot find the passage. Perhaps I have mislaid or lost the letter. In any case I still do not understand how the measurements were made or what was used to make them. I am very anxious for you to give me a full account.

Eight days ago, you see, I hit upon a method of my own for testing this parallelism. To carry it out \textls[120]{accurately} I first have to have a few things made for it. But a rough trial on \textsc{Repsold}'s balance gave me a divergence of \(\tfrac{1}{4}\) degree between the middle and left knife edges. With the proper arrangements I think I can determine this quantity to a small fraction of a single minute.

I would be quite inclined to make my method known in our gelehrte Anzeigen, once I have made some more \HistoricalHead{32}{L}{PHYSICS. CORRESPONDENCE.}\SourceLeaf{37}thorough trials with it. I gave a talk at the Society of Sciences eight days ago, on the occasion of a lecture by \textsc{Weber} on balances of various new designs. But first I would like to know all about the methods \textsc{Repsold} uses.\quad .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .
\par\endgroup

%% ---- begin parts/letter_C1_038_039.tex (inlined; the line after its last line continues the line that input it)
\par\begingroup\par\Needspace{13\baselineskip}\SourceLeaf{38}\NoSourceHead
\begin{center}
[C.]\\[.8em]
[DEMONSTRATION OF THE EARTH'S ROTATION.]\\[1.2em]
[1.]\\[.7em]
\textsc{Gerling} to \textsc{Gauss}. Marburg, 31 December 1851.
\end{center}\nopagebreak[4]
\noindent .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .
\par\noindent\hspace*{\parindent}\{The second subject was the pendulum observations in connection with \textsc{Foucault}'s observations. I naturally confirmed the fact itself at once here with my long pendulum, and I was only annoyed that I had not put in two sights right away back in 1842. At that time, when I was making many preparatory trials (with \textsc{Börsch}, who left immediately afterward), I had the pendulum swing in the meridian and observed it in the prime vertical. If I had put a sight in the meridian as well, I would have noticed the deviation in question even then (after all, it was seen in falling bodies in Italy 150 years ago, without anyone giving the reason).

Now I have, to be sure, made a great many observations with \textsc{Knoblauch} in my dungeon (while \textsc{Knobl.} set up a second pendulum in a church, showed it to the public, and had his servant do most of the observing). But I have never quite trusted this kind of observation, with the observer so close to the pendulum, so I have no objection to giving it up. \textsc{Knobl.} seems inclined to do so: he has not wanted to come down into the cellar with me since the end of August, and he has repeatedly complained that by now everyone has had a go at these observations. \HistoricalFoot{XI1.}{5}\HistoricalHead{34}{L}{PHYSICS. CORRESPONDENCE.}\SourceLeaf{39}Instead, I have prepared another method of observation, my original one, for when the weather is better, in the hope that I may find a suitable helper among those attending my lectures, or that my 10 years of petitioning for an officially appointed assistant will finally be heard. — I have put two sights and accurate graduated scales on the walls of the room above (about halfway up the length of the pendulum). These should give me the shape and position of the ellipse and even provide a check on the quality of the observations. It seems clear to me from my observations so far that the ellipse must form \textls[120]{regularly} here. It also seems clear to me that it \textls[120]{must move} regularly in the direction opposite to the daily motion. But how far that last point can be established by observation is still not clear to me. — Then again, \textsc{Möbius} claims to have \textls[120]{seen} that the motion was different when the first impulse was given in the meridian from what it was when the pendulum was started in the prime vertical. \textsc{Knoblauch} claims always to have \textls[120]{seen} the same thing, just the opposite of what \textsc{Möbius} says. — So incidental effects may be mingling with the main phenomenon, and for that reason further observations still seem useful to me, though they will not get a hearing until the present tumultuous ones have spent themselves. — To the best of my knowledge I have read fairly diligently what has appeared on the subject in the journals, and what gave me the most satisfaction was what \textsc{Coombe} says in Philosophical magazine, June II 1851; \textsc{Dufour}, too, seems to think that solid observations are still lacking. I have read nothing more about \textsc{Secchi}'s observations since that notice in the Astron. Nachr. But through it all I still miss a clear definition of what really \textls[120]{remains unchanged} in the so-called plane of the pendulum.\}
\par\noindent .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .
\par\endgroup

%% ---- begin parts/letter_C2_040.tex (inlined; the line after its last line continues the line that input it)
\par\begingroup\par\Needspace{10\baselineskip}\SourceLeaf{40}\HistoricalHead{35}{R}{GAUSS TO GERLING.}
\begin{center}
[2.]\\[.7em]
\textsc{Gauss} to \textsc{Gerling}. Göttingen, 17 January 1852.
\end{center}\nopagebreak[4]
\noindent .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .
\par\noindent\hspace*{\parindent}I would be very glad if you would publish your observations of pendulum oscillations in detail somewhere, and at the same time give a historical survey of the literature, covering everything \textls[120]{of consequence} that has been done on the subject so far. I have seen only a few scant notices here and there, so I know very little about the matter and shrink from the trouble of collecting them; or rather, I cannot spare the time to do it. It would seem to me that any theoretical treatment must be quite unsatisfactory unless it takes full account of \textls[120]{what happens at the point of suspension}. That may not be easy, except in the simplest case, where the pendulum rests at the top with a conical point on a hard support. But no workmanship can produce such a point in the strict mathematical sense. Suppose first that you take a prismatic knife edge instead of the point. There is no doubt that if it is of a certain length, the oscillations will continue unchanged in one and the same fixed azimuthal plane. The only question is this: as you make the knife edge shorter and shorter, at what length will the rotation of the earth cause it to lift at one end, so that for a time the pendulum rests only on the other endpoint of the edge?\textsuperscript{*})\begingroup\GaussNewcommand{\thefootnote}{}\footnotetext{\textsuperscript{*}) For the oscillation can change its azimuth only in this way or by the knife edge sliding against friction. So there is also the question, or rather it is the main question, at what length of the knife edge it becomes possible to overcome the friction and let it slide.}\endgroup The problems that go with this do not seem quite easy to me; at any rate, settling them would take time I cannot devote to them now.
\par\noindent .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .
\HistoricalFoot{}{5\textsuperscript{*}}
\par\endgroup

%% ---- begin parts/letter_C3_041a.tex (inlined; the line after its last line continues the line that input it)
\par\begingroup\par\Needspace{10\baselineskip}\SourceLeaf{41}\HistoricalHead{36}{L}{PHYSICS. CORRESPONDENCE.}
\begin{center}
[3.]\\[.7em]
\textsc{Gerling} to \textsc{Gauss}. Marburg, 15 February 1852.
\end{center}\nopagebreak[4]
\noindent .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .
\par\noindent\hspace*{\parindent}\{I will write at greater length about the pendulum another time, God willing. For now I will only mention the \textls[120]{certain fact} that a \textls[120]{properly} clamped metal wire always turns the sphere by its torsion so that the sphere's own vertical circles always remain at their original azimuths. I have verified this at every azimuth of the plane of oscillation, which sometimes changed by 20, even 30 degrees during the experiments.\}\quad .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .
\par\endgroup
%% ---- begin parts/letter_C4_041b_043a.tex (inlined; the line after its last line continues the line that input it)
\begingroup\par\Needspace{10\baselineskip}\SourceLeaf{41b}\HistoricalHead{36}{L}{PHYSICS. CORRESPONDENCE.}
\begin{center}
[4.]\\[.7em]
\textsc{Gauss} to \textsc{Gerling}. Göttingen, 28 February 1852.
\end{center}\nopagebreak[4]
\noindent .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .
\par\noindent\hspace*{\parindent}As you will know from the A. N., the Danzig Natural History Society has set the mathematical treatment of pendulum oscillations on the rotating earth as a prize problem. I cannot say I like the announcement. First, the time allowed is too short. Not everyone who might be capable of it has enough control over their time to finish a piece of work that is in no way mechanical soon enough to send it in before the end of September this year. Then it is not clear enough just how much is being asked. If all they want is a treatment like \textsc{Lagrange}'s, with only the effects of the earth's rotation added, then \textsc{Plana}'s work already leaves nothing to be desired and contains mathematics so fine that a prizewinner who came to know \textsc{Plana}'s work only afterward might well feel nothing but the bitterest vexation. \textsc{Plana}'s paper is in vol. 13 of the \HistoricalHead{37}{R}{GAUSS TO GERLING.}\SourceLeaf{42}Turin Memoirs, 2nd series. I have asked \textsc{Weber} to get \textsc{Poggendorff} to arrange for a translation as soon as possible for his Annalen.

As for carrying out the experiments, I have thought of another method that can make use of the principle of reflection. But on thinking it over more carefully, I have given up the idea of having the pendulum rest with a conical point on a hard surface \(S\).

\noindent\begin{minipage}[t]{.74\textwidth}\vspace{0pt}\setlength{\parindent}{1.2em}\hspace*{\parindent}I picture the pendulum hanging from a clamped wire, only about 1 inch long, with its lower end fixed into a rigid rod. This rod, of moderate thickness and length, carries the weight at the bottom, a sphere or perhaps, better still, a lens with a horizontal equator. At the top of the rod is a plane mirror whose plane is vertical when the pendulum hangs freely, and which, to fix ideas, may be taken to lie in the meridian, with the reflecting surface facing east. I would also consider it an improvement to mount the mirror not directly on the
\end{minipage}\hfill
\begin{minipage}[t]{.23\textwidth}\vspace{0pt}\centering
\GaussFigure{e-005}{\begin{tikzpicture}[x=.004in,y=-.004in,line width=.55pt,line cap=round,line join=round]
\draw (113,353)--(112,276)
 .. controls (111,213) and (83,178) .. (49,155)
 .. controls (13,130) and (7,94) .. (24,56)
 .. controls (53,-2) and (196,-3) .. (231,49)
 .. controls (267,96) and (246,133) .. (213,157)
 .. controls (178,184) and (153,218) .. (151,277)
 --(150,357)--(144,347)--(139,350)--(136,330)--(128,345)--(122,339)--cycle;
\draw (132,242)
 .. controls (121,196) and (98,169) .. (65,144)
 .. controls (32,119) and (34,88) .. (49,65)
 .. controls (72,32) and (117,39) .. (132,82)
 .. controls (147,39) and (191,35) .. (212,65)
 .. controls (237,99) and (226,125) .. (199,148)
 .. controls (166,176) and (145,204) .. (132,242);
\draw (132,82)--(132,85);
\draw (108,85) rectangle (158,111);
\begin{scope}\clip (108,85) rectangle (158,111);
\foreach \x in {100,110,120,130,140,150,160}{\draw (\x,111)--(\x+22,85);}
\end{scope}
\draw (114,441)--(114,400)--(119,396)--(123,404)--(129,395)--(133,398)--(138,384)--(144,402)--(149,399)--(151,442);
\draw (71,458) .. controls (105,435) and (149,435) .. (194,460)
 .. controls (153,480) and (107,479) .. (71,458);
\draw (71,458) .. controls (111,454) and (158,457) .. (194,460);
\end{tikzpicture}}\end{minipage}
\par\noindent 
rod but on an arm, so that the center of the mirror is at the same height as the point of suspension. At a suitable distance to the east is a telescope pointed at the mirror, in which one sees the image of a \textls[120]{vertical} scale.

Now if you set the pendulum oscillating so that the plane of oscillation is parallel to the meridian plane (in general, to the plane of the mirror), the mirror plane merely turns within itself, and the image of the scale stays perfectly still. But if after a while the azimuth of the plane of oscillation has changed (from SW to NE), the image of the scale rises and falls in the telescope; or, what comes to the same thing, the crosshairs appear to move up and down the scale.

\textsc{Weber} has made an attempt to put this into practice, though so far only a very rough one. But I have not yet seen his setup myself. For the past \(\tfrac{1}{2}\) year I have been able to walk no farther than from the \HistoricalHead{38}{L}{PHYSICS. CORRESPONDENCE.}\SourceLeaf{43}observatory to the Museum and back. Only once did I go as far as the University building, and I was completely out of breath. Still, from what he tells me, if the apparatus is made with every care, with suitable dimensions and in a suitable room, the experiments will have an elegance that other arrangements cannot come close to. Even with \textsc{Weber}'s rough setup, with the telescope at a short distance, not firmly mounted and often shaken by passing carriages, the amplitude of the image's motion was already about 3 scale divisions, or millimeters, after \textls[120]{one minute}. Of course, if the original motion is at a slightly smaller azimuth (SE to NW), there is an up-and-down motion of the image from the start, which gradually weakens until it reverses. I have no doubt that this method will make it possible to see the earth's rotation after only a few seconds.\quad .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .
\par\endgroup
%% ---- begin parts/letter_C5_043b_044a.tex (inlined; the line after its last line continues the line that input it)
\begingroup\par\Needspace{10\baselineskip}\SourceLeaf{43b}\HistoricalHead{38}{L}{PHYSICS. CORRESPONDENCE.}
\begin{center}
[5.]\\[.7em]
\textsc{Gerling} to \textsc{Gauss}. Marburg, 6 October 1852.
\end{center}\nopagebreak[4]
\noindent .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .
\par\noindent\hspace*{\parindent}\{But my question about \textsc{Foucault}'s experiment still stands. At the earth's pole, I picture the plane of the pendulum as resting in space and appearing to turn on the horizon through \(360^{0}\) in \(24^{\mathrm{h}}\), because the earth turns about the vertical underneath it. — At latitude \(\varphi\), the plane (quasi-plane) of the pendulum's swing appears to turn through \(360^{0}\mathbin{.}\sin\varphi\). — But there is this difference between the two cases: in the first I can see clearly, in an \textls[120]{elementary} way, why it must be so (because the plane of oscillation, or the straight line tangent to the arc at its lowest point, remains \textls[120]{fixed in space}), while in the second, since the plane of oscillation turns partway with the earth, I cannot answer the question: what remains constant here so that the apparent lag of that tangent line can amount to \(360^{0}\mathbin{.}\sin\varphi\)? — I do not know whether I have told you or written to you before that \textsc{Foucault}'s experiments already led me last year to ask whether the deviation toward the \textls[120]{south} that \HistoricalHead{39}{R}{GERLING TO GAUSS.}\SourceLeaf{44}occurs in every experiment with falling bodies I know of, and that the theory of those experiments does not account for, might arise from the rotation, during the fall, of the reference cross marked out on the horizon. I calculated the angle through which it turns during the fall and multiplied the eastward deviation by its tangent, but found the southward deviation calculated this way much smaller (if I remember rightly, only \(\tfrac{1}{5}\) to \(\tfrac{1}{3}\) of the observed value).\}\quad .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .
\par\endgroup
%% ---- begin parts/letter_C6_044b_047a.tex (inlined; the line after its last line continues the line that input it)
\begingroup\par\Needspace{10\baselineskip}\SourceLeaf{44b}\HistoricalHead{39}{R}{GERLING TO GAUSS.}
\begin{center}
[6.]\\[.7em]
\textsc{Gauss} to \textsc{Gerling}. Göttingen, 30 December 1852.
\end{center}\nopagebreak[4]
\noindent .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .
\par\noindent\hspace*{\parindent}I intend to have the apparatus for \textsc{Foucauld}'s experiment that I wrote to you about earlier made. I hope to make the phenomenon appear clearly with it every time, in any room, after a very short time. Experiments with falling bodies along the lines of \textsc{Guglielmini} and others are really not well suited to showing the earth's rotation, since even after the most costly preparations they can still give only very rough results. The experiments of \textsc{Hook}, and even those of \textsc{Guglielmini}, really prove nothing at all, since in the latter the plumb line was not used until \(\tfrac{1}{2}\) year after the experiments. When you say, though, that all the experiments showed a motion to the south that the theory could not account for, I do not understand it. \textsc{Benzenberg}'s experiments in Hamburg did indeed show such a motion, but in \textit{such} a way that the result was of no value at all, as he himself did \textit{not} fail to recognize. That is just why he undertook the new experiments in a shaft in the Bergisches Land, and these showed no deviation to the south, but only to the \textls[120]{north} (see his book, p. 425). Your remark \HistoricalHead{40}{L}{PHYSICS. CORRESPONDENCE.}\SourceLeaf{45}above prompted me to look again at \textsc{Reich}'s experiments. By \textls[120]{his} calculation (p. 46), he finds a southward deviation of \(4{,}374\) millimeters, with a probable error of \(2^{\mathrm{mm}}{,}700\). Even granting that this is right, I still could not endorse his next lines, ``As for the latter .\ .\ .\ .\ .\ .\ . to the south''. Of a result whose absolute magnitude is only \(1\tfrac{1}{2}\) times its probable error, one must not say that it ``has not yet been put beyond all doubt''. One can only say 1) when nothing more is known about it than how the experiments turned out, that they make it only moderately probable that the quantity is real; on the other hand, 2) when there are \textls[120]{other} weighty reasons against its being real, I would say that little weight should be given to how the experiments turned out; and 3) when, as here, rigorous theory has \textls[120]{proved} for 50 years that there can be no southward deviation at all, one would have to say that absolutely \textls[120]{no weight} should be given to it. As for the last part of \textsc{Reich}'s remarks, I find it about as strange as the fact that all 3 present emperors ascended their thrones on 2 December, \textsc{Franz Joseph} 4 years and \textsc{Nicholas} 27 years before \textsc{Napoleon} III (a mathematician could make it stranger still by writing the numbers as \(4=2^2\), \(27=3^3\)). Such games of fancy may amuse us, but no one takes them seriously.

But now for another main point. I find \textsc{Reich}'s calculation \textls[120]{wrong}. I do not know how he got the figures above, but a correct calculation gives, in place of the figures on p. 45
\begin{center}
\begin{tabular}{rr}
28,282 & 2,703\\
5,061 & 2,700
\end{tabular}
\end{center}
\noindent 
the following:
\par\smallskip\noindent\hspace*{\parindent}Principal result for the \textls[120]{eastward} deviation
\begin{center}
\(28^{\mathrm{mm}}{,}527\),\quad probable error\quad \(3{,}481\),
\end{center}
\noindent\hspace*{\parindent}Principal result for the southward deviation
\begin{center}
\(3^{\mathrm{mm}}{,}540\),\quad [probable error]\quad \(3{,}400\).
\end{center}
\par\Needspace{4\baselineskip}\SourceLeaf{46}\HistoricalHead{41}{R}{GAUSS TO GERLING.}
\noindent After correcting for the error in orientation, I get from these:
\begin{center}
\begin{tabular}{@{}lr@{\,}r@{}l@{}l@{}}
Deviation to the & east & 28 & \({}^{\mathrm{mm}}\) & ,605,\\
 & south & 2 & \(\phantom{{}^{\mathrm{mm}}}\) & ,874,
\end{tabular}
\end{center}
\noindent 
so the supposed southward deviation is even smaller than its probable error.

If, as you say in your letter, your ``question about \textsc{Foucauld}'s experiment still stands'', I can only reply that I am convinced the matter is obscure to you because you take the problem to be easier than it is and expect it to yield to a flash of insight (to use an expression \textsc{Goethe} so often made his hobbyhorse). You have no right to expect that. There are a great many cases where a flash of insight can shed a bright light on an intricate question, but others where the light is only a will-o'-the-wisp and at most makes some people imagine they now understand the matter when they are really only deceiving themselves. I put in this category Mr. \textsc{Schaub}'s attempt in A. N. No. 838, which is not an elementary proof but no proof at all. What happens in absolute space can be pictured as follows. A material point \(A\) is attracted toward a fixed point \(C\), but at the same time is constrained to stay at an invariable distance from a third point \(B\): we seek the motion of the point \(A\) in space. Now, if \(B\) is also fixed and [we] take the strength of the attraction toward \(C\) to be constant, and altogether take \(AB\) to be negligibly small compared with \(AC\), the problem is a very easy one and coincides with that of pendulum oscillations on a nonrotating earth. But as soon as we let \(B\) move according to a given law, matters are quite different: the problem is, as it were, different in kind, and very difficult. It is made much easier, to be sure, if we suppose that \(B\) moves uniformly in a circle whose plane is met at the center of the circle by a normal drawn from \(C\). The former is the case in which the \HistoricalFoot{XI1.}{6}\HistoricalHead{42}{L}{PHYSICS. CORRESPONDENCE.}\SourceLeaf{47}\textsc{Foucauld} experiment is made at the pole, the latter at every other latitude. Anyone led by the ease of the solution in the first case to expect to get through the second (which is quite different in kind) just as easily, or almost as easily, is deceiving themselves. There is no other course than to go through the rigorous treatment in one form or another. Unfortunately, for all my searching, I still have not been able to find \textsc{Plana}'s paper again. \textsc{Clausen} has given another, broadly similar treatment of the problem, based on my basic formulas in \textsc{Benzenberg}'s book, in the Bulletins of the St. Petersburg Academy, but at this moment I cannot give a more precise reference for that one either.\quad .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .
\par\endgroup
%% ---- begin parts/letter_C7_047b_049a.tex (inlined; the line after its last line continues the line that input it)
\begingroup\par\Needspace{10\baselineskip}\SourceLeaf{47b}\HistoricalHead{42}{L}{PHYSICS. CORRESPONDENCE.}
\begin{center}
[7.]\\[.7em]
\textsc{Gerling} to \textsc{Gauss}. Marburg, 28 January 1853.
\end{center}\nopagebreak[4]
\noindent .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .
\par\noindent\hspace*{\parindent}\{I was very glad to read that you intend to have an apparatus made for \textsc{Foucault}'s experiments. I hope that the experiments themselves will then be conducted with more seriousness and accuracy than seem to me to have gone into them so far. What I prepared earlier for this purpose, and I flatter myself that I prepared it well, has now been sitting idle for over a year. I have lacked both things I need to put it to use: a permanent assistant whom I could call on to help at any time, and my own peace of mind, which solid work simply cannot do without and which for some time has been more or less disturbed, and in the past year almost entirely gone.

Thank you very much for explaining so fully why the theory of these experiments cannot be summed up in a flash of insight. — Your answer to my question, ``What are we to take as constant in this?'', really comes to this: ``Nothing is to be taken as constant except the attraction toward \HistoricalHead{43}{R}{GERLING TO GAUSS.}\SourceLeaf{48}the center of the earth and the distance from the point of suspension, which moves uniformly around a circle''. What put the question in my mind in the first place was quite a number of accounts that have more or less in common with \textsc{Schaub}'s in No. 838 [of Astronomische Nachrichten], which you took to task. Their aim is to prove that the angle through which the successive positions of the meridian lines turn is to the angle made by the corresponding successive positions of the meridian plane as \(\sin\varphi:1\). But as this is a purely elementary theorem of geometry, I asked: how does it connect with the \textls[120]{pendulum}? And because I was not clear about the difference in kind from the case \(\varphi=90^0\), I put it this way: ``For \(\varphi=90^0\) you say the plane of the pendulum is constant, but what are we to take as constant when \(\varphi<90^0\)? Until you explain that to me, I cannot see that the geometrical theorem is enough for this problem''. — I am very curious to see \textsc{Hansen}'s paper, which I see has meanwhile won the prize in Danzig. I hear that he and my colleague \textsc{Stegmann} argued about the subject in Gotha in the fall of 1851; and when I put that question to the latter at the time, he could give me no answer either. So H. will presumably bring out properly the difference in kind that you pointed to. — I have not yet seen \textsc{Clausen}'s paper, but as soon as I can go out again I will look for it in the library.

I am no less in your debt for what you have taught me about the other matter, though I am ashamed to think that with closer attention (particularly to the Schlebusch experiments) I might after all have come to see for myself how little reason there is to share the misgivings in question. This became especially clear to me when, prompted by your letter, I looked up the passages in \textsc{Benzenberg} and \textsc{Reich} again. — What took me quite by surprise, though, was that even the result of \textsc{Reich}'s calculation turned out to be wrong. — I think it would be useful if you had this published as well when the \HistoricalFoot{}{6\textsuperscript{*}}\HistoricalHead{44}{L}{PHYSICS. CORRESPONDENCE.}\SourceLeaf{49}occasion arises, for many others may quite easily have gone down the same wrong road as I did and could be warned off. — While I am at it, may I also ask whether my memory is at fault (it has unfortunately declined considerably) in thinking that about 8 years ago I read that \textsc{Baily} too had repeated these experiments or arranged for them to be repeated? — I remember quite distinctly that \textsc{Baily} repeated \textsc{Reich}'s other experiments on the density of the earth. — But my recollection of the other thing is very hazy indeed.\quad .\ .\ .\ .\ .\ .\ .\ \hspace{.6em}.\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\}
\par\endgroup
%% ---- begin parts/letter_C8_049b.tex (inlined; the line after its last line continues the line that input it)
\begingroup\par\Needspace{10\baselineskip}\SourceLeaf{49b}\HistoricalHead{44}{L}{PHYSICS. CORRESPONDENCE.}
\begin{center}
[8.]\\[.7em]
\textsc{Gauss} to \textsc{Gerling}. Göttingen, 21 April 1853.
\end{center}\nopagebreak[4]
\noindent .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .
\par\noindent\hspace*{\parindent}The main parts of my apparatus for \textsc{Foucauld}'s pendulum oscillations are finished; it will make the effects of the earth's axial rotation perceptible in any room after only a few seconds. Several other parts still have to be added, of course.
\par\noindent .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .
\par\endgroup
%% ---- begin parts/letter_C9_049c_050.tex (inlined; the line after its last line continues the line that input it)
\begingroup\par\Needspace{10\baselineskip}\SourceLeaf{49c}\HistoricalHead{44}{L}{PHYSICS. CORRESPONDENCE.}
\begin{center}
[9.]\\[.7em]
\textsc{Gauss} to \textsc{Alexander von Humboldt}. Göttingen, 10 May 1853.
\par\smallskip\rule{.72\textwidth}{.35pt}\\
{\small [Briefe zwischen A. v. \textsc{Humboldt} und \textsc{Gauss}, Leipzig 1877, p. 66.]}\\
\rule{.72\textwidth}{.35pt}
\end{center}\nopagebreak[4]
\noindent .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ \hspace{.6em}.\ .\ .\ .\ .\ .\ .\ .
\par\noindent\hspace*{\parindent}Lately I have been working on an apparatus to carry out \textsc{Foucauld}'s experiments in a different form. I have considered it a great drawback of these experiments, as \textsc{Foucauld} himself, \textsc{Secchi}, and others have carried them out, that they require a room of a kind available in few places. \textsc{Secchi}, if I am not mistaken, has a height of more than 100 feet, \textsc{Foucauld} one of more than 200, \textsc{Garthe} 134, etc. My apparatus can be used in any room \HistoricalHead{45}{R}{GAUSS TO ALEXANDER V. HUMBOLDT.}\SourceLeaf{50}and already shows the effect of the earth's rotation most strikingly after a short time. But I hope (since it is still incomplete) to bring the missing parts, perhaps one after another, to the point where everything is displayed with the greatest elegance and precision.\quad .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .

\par\noindent[\textit{Editorial passage by Clemens Schaefer omitted.}]\par
\nopagebreak[4]\begin{center}\rule{.18\textwidth}{.35pt}\end{center}
\par\endgroup

%% ---- begin parts/letter_D1_051_053a.tex (inlined; the line after its last line continues the line that input it)
\par\begingroup\par\Needspace{13\baselineskip}\SourceLeaf{51}\NoSourceHead
\begin{center}
[D.]\\[.7em]
\textbf{[MISCELLANEOUS.]}\\[1.2em]
[1.]\\[.7em]
\textsc{Gauss} to \textsc{Bessel}. Göttingen, 27 January 1829.
\par\smallskip\rule{.72\textwidth}{.35pt}\\
{\small [Briefwechsel zwischen \textsc{Gauss} und \textsc{Bessel}, Berlin 1880, p. 488.]}\\
\rule{.72\textwidth}{.35pt}
\end{center}\nopagebreak[4]
\noindent .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .
\par\noindent\hspace*{\parindent}Only very recently have I finally been able to start thinking about doing scientific work again. I have gone back to several ideas I had long ago for treating the theory of capillary action in a way quite different from \textsc{Laplace}'s, and I have already managed to realize most of what I once only glimpsed as a possibility. I hope to finish the remaining part too, and if only other interruptions do not come too soon, to write the subject up. I flatter myself that what has come of it will not be without interest to you when you read it before long.

This also led me to study \textsc{Laplace}'s two papers, \textit{Th. de l’act. cap.} and \textit{Suppl. à la th. de l’act. cap.}, more carefully than I had before. To my surprise I came across something on which I would like to hear your opinion, if indeed you have studied the subject yourself.
\par\Needspace{4\baselineskip}\SourceLeaf{52}\HistoricalHead{47}{R}{GAUSS TO BESSEL.}
\noindent\hspace*{\parindent}At bottom, \textsc{Laplace}'s theory has two cardinal points:
\begin{list}{}{\setlength{\leftmargin}{2.5em}\setlength{\labelwidth}{1.5em}\setlength{\labelsep}{.5em}\setlength{\itemsep}{0pt}\setlength{\topsep}{0pt}}
\item[1)] the action of a meniscus on an infinitely narrow tube, which he developed very beautifully and from which the fundamental equation for the surface follows easily;
\end{list}
\noindent\begin{minipage}[t]{.80\textwidth}\setlength{\parindent}{1.2em}
\begin{list}{}{\setlength{\leftmargin}{2.5em}\setlength{\labelwidth}{1.5em}\setlength{\labelsep}{.5em}\setlength{\itemsep}{0pt}\setlength{\topsep}{0pt}}
\item[2)] the theorem that the angle the surface of the liquid makes with the wall of the vessel is constant (for the same liquid and the same vessel material).
\end{list}
\noindent\hspace*{\parindent}This second theorem is taken for granted throughout the paper.
\end{minipage}\hfill \begin{minipage}[t]{.17\textwidth}\vspace{0pt}\centering
\GaussFigure{e-006}{\begin{tikzpicture}[x=1cm,y=1cm,line width=.55pt]
\draw (0,2.1) .. controls (.4,1.99) and (.8,1.99) .. (1.2,2.1) -- (1.2,1.94) -- (0,1.94) -- cycle;
\draw (.60,1.94) -- (.60,0);
\end{tikzpicture}}
\end{minipage}
\par\smallskip
\begin{list}{}{\setlength{\leftmargin}{5.2em}\setlength{\labelwidth}{4em}\setlength{\labelsep}{.5em}\setlength{\itemsep}{.3em}\setlength{\topsep}{0pt}}
\item[pag. 20] ``inclination which, \textls[120]{as we have seen}, must be the same for all planes''
\item[pag. 23] ``and \(\theta'\) is, \textls[120]{as we have seen}, a quantity independent of this semidiameter''
\item[pag. 14] in the second paper ``the angle \(\tilde\omega\) is constant, as I \textls[120]{have shown} in the theory cited''.
\end{list}
\noindent But in the whole first paper \textls[120]{itself} I cannot find a word that could serve \textls[120]{to prove} it. So the only passage he can mean is the one on p. 5 of the introduction. There, however, I do not find the conclusion that the ``planes (in question) are equally inclined to their walls'' satisfactorily established at all. I confess that this \textls[120]{main part} of \textsc{Laplace}'s theory does not seem to me at all worthy to stand beside the precise mathematical reasoning of the rest, but seems rather to have the character of the vague flashes of insight people used to have into the whole phenomenon.

Admittedly, one might say that \textsc{Laplace} filled this gap to some extent in the second paper. Bringing together the first method for treating capillary tubes and the other one in the second paper (which, after all, is basically nothing more than \textsc{Lalande}'s) leads on p. 18 to a way of determining the angle in question. But first, surely this is an unworthy detour, and second, it establishes\textsuperscript{*})\begingroup\GaussNewcommand{\thefootnote}{}\footnotetext{\textsuperscript{*}) One could probably raise a number of other objections to this proof as well.}\endgroup{} the constancy of the angle only in the very special case in which the walls of the vessel form a \textls[120]{vertical} cylinder.

You would oblige me greatly if you would let me know your view on this soon. But the question is not how far \HistoricalHead{47}{R}{GAUSS TO BESSEL.}\HistoricalHead{48}{L}{PHYSICS. CORRESPONDENCE.}\SourceLeaf{53}the loose reasoning on p. 5 of the introduction can, on closer investigation, be raised to the dignity of a proof (for I myself think it can), but whether you feel that, \textls[120]{as it stands}, it meets the just demands a geometer makes. The investigations on pp. 44~ff. really yield no result at all for the purpose in question.\quad .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .
\par\endgroup
%% ---- begin parts/letter_D2_053b_054a.tex (inlined; the line after its last line continues the line that input it)
\begingroup\par\Needspace{10\baselineskip}\SourceLeaf{53b}\HistoricalHead{48}{L}{PHYSICS. CORRESPONDENCE.}
\begin{center}
[2.]\\[.7em]
\textsc{Gauss} to \textsc{Olbers}. Göttingen, 14 June 1830.
\par\smallskip\rule{.72\textwidth}{.35pt}\\
{\small [\textsc{Wilhelm Olbers}, Sein Leben und seine Werke II 2, 1909, p. 544.]}\\
\rule{.72\textwidth}{.35pt}
\end{center}\nopagebreak[4]
\noindent .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .
\par\noindent\hspace*{\parindent}Some time ago the observatory received from the \textsc{Duke of Sussex} an inverted pendulum made by \textsc{Hardy}, about 4 times the size of the one he gave us before (G.G.A., 1820, p. 1866). It is quite sensitive, although \textsc{Hardy}'s hope of using it to measure or make visible the attraction of the sun, the moon, and mountains is partly far too sanguine and partly senseless. With the sphere in a middle position, a deflection of the pointer by 1 line corresponds to an inclination of 24 seconds, or, in other words, it is as sensitive as an ordinary pendulum 34 times as long. What interests me most is how precisely one can determine the period of oscillation and how regularly it varies with temperature. I will make more experiments with it. Here are some in which I carefully noted the thermometer readings:
\begin{center}
\begin{tabular}{c|c}
\hline\hline
Therm. & Duration of one\\
Centig. & oscillation\\
\hline\hline
\(15^0{,}8\) & \(3^{\mathrm{s}}{,}352\)\\
\(16\phantom{^0}{,}8\) & \(3\phantom{^{\mathrm{s}}}{,}364\)\\
\(18\phantom{^0}{,}2\) & \(3\phantom{^{\mathrm{s}}}{,}378\)\\
\(19\phantom{^0}{,}4\) & \(3\phantom{^{\mathrm{s}}}{,}395\)
\end{tabular}
\end{center}
\par\Needspace{4\baselineskip}\SourceLeaf{54}\HistoricalHead{49}{R}{ENCKE TO GAUSS.}
\noindent\hspace*{\parindent} Of course, the change in temperature acts not by affecting the length of the rod or the density of the air (that influence is all but imperceptible), but by changing the elasticity of the spring, and I believe it must be possible to use this effect, which as far as I know has never yet been studied quantitatively, to make an entirely new kind of extremely sensitive thermometer.\quad .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .
\par\endgroup
%% ---- begin parts/letter_D3_054b_057a.tex (inlined; the line after its last line continues the line that input it)
\begingroup\par\Needspace{10\baselineskip}\SourceLeaf{54b}\HistoricalHead{49}{R}{ENCKE TO GAUSS.}
\begin{center}
[3.]\\[.7em]
\textsc{Encke} to \textsc{Gauss}. Berlin, 24 May 1842.
\end{center}\nopagebreak[4]
\noindent .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .
\par\noindent\hspace*{\parindent}\{A few months ago the chief of artillery asked me to give my opinion on how the results of the artillery trials should be treated, both to produce firing tables that also give the possible deviations and to guide future trials and improve the theory. It was expressly stated that, if possible, I should not use the existing theory of ballistics, since it had proved inadequate. The following figures were given as an example. As I later learned, they were for a 50-pound mortar, with a shell about \(8\frac12\) inches in diameter and a projectile about 6 calibers long.
\begin{center}\small\setlength{\tabcolsep}{3pt}\GaussNewcommand{\arraystretch}{1.15}
\begin{tabular}{c@{\quad}c@{}lrrrrr}
&&&\multicolumn{5}{c}{Elevation}\\
Charge && \multicolumn{1}{c}{(in paces)} & \(1^0\) & \(5^0\) & \(10^0\) & \(15^0\) & \(20^0\)\\
&\smash{\raisebox{-\normalbaselineskip}{\(\left\{\rule{0pt}{3\normalbaselineskip}\right.\)}}& Mean range & \(91{,}2\)&\(290{,}9\)&\(510{,}2\)&\(707{,}6\)&\(864{,}0\)\\
2 {℔} && »\quad longitudinal deviation & \(4{,}5\)&\(14{,}7\)&\(14{,}5\)&\(21{,}1\)&\(23{,}5\)\\
&& »\quad lateral deviation & \(0{,}5\)&\(1{,}0\)&\(1{,}9\)&\(3{,}7\)&\(3{,}9\)\\[.6em]
&\smash{\raisebox{-\normalbaselineskip}{\(\left\{\rule{0pt}{3\normalbaselineskip}\right.\)}}& Mean range & \(201{,}7\)&\(754{,}2\)&\(1303{,}1\)&\(1729{,}9\)&\(2212{,}0\)\\
5 {℔} && »\quad longitudinal deviation & \(14{,}8\)&\(22{,}7\)&\(34{,}3\)&\(26{,}5\)&\(41{,}4\)\\
&& »\quad lateral deviation & \(0{,}8\)&\(2{,}9\)&\(12{,}1\)&\(12{,}2\)&\(17{,}2\)\\[.6em]
&\smash{\raisebox{-\normalbaselineskip}{\(\left\{\rule{0pt}{3\normalbaselineskip}\right.\)}}& Mean range & \(358{,}0\)&\(1026{,}8\)&\(1716{,}8\)&\(2319{,}7\)&\(2832{,}4\)\\
{} && »\quad longitudinal deviation & \(22{,}1\)&\(19{,}7\)&\(30{,}9\)&\(45{,}9\)&\(38{,}1\)\\
&& »\quad lateral deviation & \(0{,}9\)&\(5{,}0\)&\(11{,}3\)&\(17{,}0\)&\(31{,}9\)
\end{tabular}
\end{center}
\HistoricalFoot{XI 1.}{7}
\par\Needspace{4\baselineskip}\SourceLeaf{55}\HistoricalHead{50}{L}{PHYSICS. CORRESPONDENCE.}
\noindent At each elevation and charge, 15 shots were fired. 225 shots in all.

The mean longitudinal deviation is to be understood as follows: take the difference between each individual shot and the mean of all the shots, disregarding the sign, and then take the mean of those differences. The same goes for the mean lateral deviation, where the actual direction is assumed to coincide with the mean line of fire for shots of the same kind.

These observed errors struck me as relatively small, and they are probably that small only because close attention was paid to the position of the projectile's center of gravity. The position of the center of gravity is now found by letting the balls float on mercury. In these trials the center of gravity was probably placed so that the line through the centers of gravity of the outer figure and of the mass coincides with the axis of the barrel. With other positions the difference in range is enormous. I have been sent the results of trials in which, under similar conditions, the range was 838,0 paces with the center of gravity at the bottom, but 1362,1 paces with the center of gravity at the top.

I have not succeeded in making the ballistic formulas known so far agree with these figures. If the constant of resistance and the initial velocity are determined from any two values, the rest are much too far off. I also tried another hypothesis, an assumption that seems to me to follow from the nature of the thing: the resistance is smaller as the ball leaves the muzzle than farther along its trajectory, if we suppose that the air is set in motion in the same direction as the ball and so cannot be treated as a medium at rest. But that, too, failed to give the result I wanted.

So I used the ordinary interpolation formulas to fill in the trajectory for the intermediate degrees of elevation. To account to some extent for the longitudinal deviations, I computed from the interpolation formulas the numerical values of the derivatives with respect to a change in elevation and in charge, and determined the mean change in these two elements that would be enough to reproduce the longitudinal deviations. In \HistoricalHead{51}{R}{ENCKE TO GAUSS.}\SourceLeaf{56}fact, it turns out that the longitudinal deviations come out very nearly right if one assumes a mean variation of about 3 minutes in the elevation and of \(\frac1{50}\) of the charge. The lateral deviations are almost exactly proportional to the range. Besides that, I recommended keeping as close as possible to the ballistic formulas, in order to find a form from them that would make the interpolation more reliable than the general form of the \textsc{Taylor} series.

The same request went to \textsc{Bessel}, and I have now been sent his report. \textsc{Bessel} rejects interpolation altogether until a definite form has been found from the theory of the problem. He says that interpolation in the ordinary way would lead to the greatest errors, so until a theoretical form is found, each trial must be treated simply as a single, isolated fact.

Now I think this judgment may have been put rather sharply to drive home the need to understand the theory, since \textsc{Bessel} does after all cite and work out ordinary interpolation as the form one might use if one were willing to risk these errors. Still, I was surprised by his judgment, because I really do not believe there is a danger of very large errors if the trials are extended far enough, less weight is given to the intervals at the two ends, and one does not go beyond the experimental values. I was struck in particular by his saying that, strictly speaking, the form of the \textsc{Taylor} series applies only to infinitely small intervals.

As the subject will probably be brought up with me again more than once, and as it really does seem to me that practice here has got ahead of theory and that the formulas we have cannot reproduce the observed values within the bounds of error we encounter, I am tempted to ask you, Highly Esteemed Court Councillor, to give the matter a few moments of your time and be kind enough to let me know what you think when you have a chance. Large sums are being spent on the trials, and it would not be impossible, if a satisfactory theory \HistoricalFoot{}{7\textsuperscript{*}}\HistoricalHead{}{L}{PHYSICS. CORRESPONDENCE.}\SourceLeaf{57}were established, to arrange them so that they shed new light on the law of resistance.\quad .\ .\ .\ .\ .\ .\ .\ .\}
\par\endgroup
%% ---- begin parts/letter_D4_057b_058a.tex (inlined; the line after its last line continues the line that input it)
\begingroup\par\Needspace{10\baselineskip}\SourceLeaf{57b}\HistoricalHead{}{L}{PHYSICS. CORRESPONDENCE.}
\begin{center}
[4.]\\[.7em]
\textsc{Gauss} to \textsc{Encke}. Göttingen, 15 August 1842.
\end{center}\nopagebreak[4]
\noindent .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .
\par\noindent\hspace*{\parindent}I am very grateful to you for sending me the results of the artillery trials. \textsc{Bessel}'s verdict is unquestionably too harsh. There are no doubt many cases in which it is useful to interpolate observed values, even when we do not yet fully understand them in theory, provided we are entirely convinced that all the values really are reliable. On the other hand, it cannot be denied that, especially with more complicated matters, that very conviction may lack its full force if we have no insight into how the observations hang together in theory. I confess that, for all their agreement with one another, the figures you sent me still leave me with considerable doubts about their reliability. In particular, it seems to me quite inconceivable that the range should increase more from \(15^0\) to \(20^0\) of elevation than from \(10^0\) to \(15^0\), as it does for a charge of 5 pounds in the figures you sent me: 1303,1 1729,9 2212,0.

To form a judgment about this, one would have to know all the details of the trials. I confess, though, that I do not think much can come of trials conducted \textls[120]{only} in this way.
\par\noindent\begin{minipage}[t]{.42\textwidth}\vspace{0pt}\centering
\GaussFigure{e-007}{\begin{tikzpicture}[x=.008cm,y=-.008cm,line width=.55pt]
\draw (99,382) .. controls (215,237) and (327,85) .. (546,43);
\draw (159,330) -- (211,246);
\draw (250,184) -- (291,139);
\draw (50,426) -- (90,376) -- (105,388) -- (65,439) -- cycle;
\draw (33,451) -- (50,430) -- (59,438) -- (42,459) -- cycle;
\draw (27,465) -- (35,454) -- (41,459) -- (32,470);
\draw (24,465) -- (33,461) -- (37,470) -- (30,476) -- cycle;
\end{tikzpicture}}
\end{minipage}
\hfill
\begin{minipage}[t]{.55\textwidth}\vspace{0pt}\setlength{\parindent}{1.2em}
\noindent I think one ought to look for ways of getting \textls[120]{more} results out of each shot than the range alone. I would think, for instance, that it should be quite possible to get several tangents to the trajectory with great precision if observers with instruments for measuring altitudes were posted at a suitable distance behind.
\end{minipage}\par\smallskip\noindent Perhaps useful observations \HistoricalHead{53}{R}{GAUSS TO ENCKE.}\SourceLeaf{58}could even be made from the side if the positions of the observers and instruments were suitably arranged. \textsc{Schumacher} wrote to me 2 years ago that the Russian General Staff's collection in St. Petersburg has 155 \textsc{Ertel} theodolites. I do not know whether the Prussian staff has as many. But with one or a \textls[120]{couple of dozen} theodolites I would have every shot followed, and I would think that, if one went about it in the right way, it must be possible to catch the trajectory at many points. I would use only the larger elevations. Once we know the curves and the laws of motion, we can find what we need for small elevations better by calculation than by experiment.\quad .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .
\par\endgroup
%% ---- begin parts/letter_D5_058b.tex (inlined; the line after its last line continues the line that input it)
\begingroup\par\Needspace{10\baselineskip}\SourceLeaf{58b}\HistoricalHead{53}{R}{GAUSS TO ENCKE.}
\begin{center}
[5.]\\[.7em]
\textsc{Gauss} to \textsc{Schumacher}.
\par\smallskip\rule{.78\textwidth}{.35pt}\\
{\small [Briefwechsel zwischen \textsc{Gauss} und \textsc{Schumacher} II, Altona 1860, p. 220.]}\\
\rule{.78\textwidth}{.35pt}
\end{center}\nopagebreak[4]
\noindent .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .
\par\noindent\hspace*{\parindent}Some time ago you announced in Astronomische Nachrichten that you had received a lens from England to repeat \textsc{Brown}'s experiments on the life of matter. What result did you get, I wonder, when you repeated them.\quad .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .
\par\endgroup
%% ---- begin parts/letter_D6_058c.tex (inlined; the line after its last line continues the line that input it)
\begingroup\par\Needspace{10\baselineskip}\SourceLeaf{58c}\HistoricalHead{53}{R}{GAUSS TO ENCKE.}
\begin{center}
[6.]\\[.7em]
\textsc{Schumacher} to \textsc{Gauss}. [Altona,] 30 December 1829.
\par\smallskip\rule{.78\textwidth}{.35pt}\\
{\small [Briefwechsel zwischen \textsc{Gauss} und \textsc{Schumacher} II, Altona 1860, p. 221.]}\\
\rule{.78\textwidth}{.35pt}
\end{center}\nopagebreak[4]
\noindent .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .
\par\noindent\hspace*{\parindent}\{I did \textls[120]{indeed} see the \textls[120]{motion} of all matter, that is, of matter ground as fine as possible, and I will send you the microscope for it by the next mail, since I cannot get it packed in time for this one.\quad .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\}
\par\endgroup

%% ---- begin parts/letter_D7_059.tex (inlined; the line after its last line continues the line that input it)
\par\begingroup\par\Needspace{10\baselineskip}\SourceLeaf{59}\HistoricalHead{54}{L}{PHYSICS. CORRESPONDENCE.}
\begin{center}
[7.]\\[.7em]
\textsc{Schumacher} to \textsc{Gauss}. Altona, 1830, January 5.
\par\smallskip\rule{.78\textwidth}{.35pt}\\
{\small [Briefwechsel zwischen \textsc{Gauss} und \textsc{Schumacher} II, Altona 1860, p. 221.]}\\
\rule{.78\textwidth}{.35pt}
\end{center}\nopagebreak[4]
\noindent\hspace*{\parindent}\{I enclose, my dearest friend!
\begin{list}{}{\setlength{\leftmargin}{1.8em}\setlength{\labelwidth}{1.3em}\setlength{\labelsep}{.5em}\setlength{\listparindent}{1.2em}\setlength{\itemsep}{.3em}\setlength{\topsep}{0pt}}
\item[1)] \textsc{Pritshard}'s sapphire lens. It is protected by a brass cap that screws over it.
\item[2)] \textsc{Dollond}'s stand for it, whose simple mechanism needs no explanation, together with a flat glass plate on which to put a drop of any substance ground as fine as possible and dissolved in water.
\item[3)] A test object, one of the most demanding tests for microscopes. It is a scale from the wings of the yellow cabbage butterfly, between glass and mica. The mica side must of course face the microscope, since otherwise the glass is too thick to let you get close enough.

It appears
\raisebox{-.6em}{%% ---- begin parts/figure_D7_scale.tex (inlined; the line after its last line continues the line that input it)
\GaussFigure{e-008}{
}
}
to consist of longitudinal bands with dots on them.
\item[4)] In a tin box, a solution of gamboge in water between glass and mica, sealed airtight with oil varnish, which \textsc{Nehus} bought in London about 3 months ago (from \textsc{Cary}). This is meant to show that the motion of the atoms is \textls[120]{not} caused by the water evaporating, and it also shields the drop from the effects of local motions due to changes in temperature better than if it were exposed. Although in London they thought this arrangement could keep the atoms moving for 14 days, in several places the motion is still as lively as it was at the beginning. In other places, though, which have probably dried out, everything is dead. You will easily spot the living (or better, moving) atoms.\quad  \mbox{.\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\}}
\end{list}
\begin{center}\rule{.18\textwidth}{.35pt}\end{center}
\HistoricalHead{54}{L}{PHYSICS. CORRESPONDENCE.}\par\endgroup

%% ---- begin parts/report_magnetism_060_063.tex (inlined; the line after its last line continues the line that input it)
\par\begingroup\par\Needspace{13\baselineskip}\pdfbookmark[0]{[MAGNETISM AND GALVANISM.]}{en-div-60-0}\hypertarget{en-div-60-0}{}\zlabel{en-div-60-0}\SourceLeaf{60}\NoSourceHead
\begin{center}
{\Large [MAGNETISM AND GALVANISM.]}\\[1.5em]
{\large [OFFICIAL REPORT.]}\par
\end{center}\nopagebreak[4]
\noindent\hspace*{3em}To
\begin{center}the Royal University Board of Curators.\end{center}
\begin{center}\textls[80]{Report by Court Councillor \textsc{Gauss} in Göttingen on the need for a place set aside for magnetic observations.}\end{center}\nopagebreak[4]
\noindent\hspace*{\parindent}Among the subjects to which the students of nature of the present century are devoting the liveliest interest, the study of magnetism takes, if not the first place, then one of the first. In the past twelve years that interest has grown much further through the great discoveries of \textsc{Oersted}, \textsc{Ampère}, \textsc{Arago}, and \textsc{Faraday} concerning the wonderful bond linking it with electricity and galvanism. Yet almost more important than the splendid addition of unexpected facts discovered in these fields is that the experiments here, too, are becoming capable of a refinement far beyond anything before, and their simple fundamental laws of truly mathematical precision. So here too, as long ago in the study of motion and in optics, the partition between physics properly so called and applied mathematics is beginning to come down, and a more penetrating treatment is beginning to fall to the mathematician.

This is above all true of observations relating to terrestrial magnetism. The most delicate observations \HistoricalHead{56}{L}{PHYSICS, OFFICIAL REPORT.}\SourceLeaf{61}can really be expected only from mathematicians familiar with the most delicate means of observation, that is, from practical astronomers. Yet any individual can contribute only what their own station permits, and we can make substantial advances in our understanding of this most interesting field only through the combined efforts of many observers at \textls[120]{many points} on our globe. Mr. \textsc{von Humboldt} has already given this a great impetus and begun to lay the foundations of a cooperative undertaking that, for the good of science, should be extended as widely as possible. At his own expense he has put up a separate building for magnetic observations in Berlin, with absolutely no iron used in its construction, and equipped it with costly instruments made by \textsc{Gambey} in Paris. Observations are made there continually, especially of the magnetic declination and its very remarkable, one might say puzzling, daily and hourly variation. But what gives these observations their greatest importance is that Mr. \textsc{von Humboldt} has used, and is still using, his extensive connections to arrange for corresponding observations, at the same time and with the same means, at a great many other places in the most distant parts of the earth. At present such observations are being made in Freiberg in Saxony, in Paris, at many points of the Russian Empire, for example St. Petersburg, Moscow, and Nikolayev, and even in Peking and South America. Several interesting results have already come out of this undertaking.

About a year ago, Mr. \textsc{von Humboldt} sent our Professor \textsc{Weber} some information about this in a letter, inviting Göttingen, whose Board of Curators has always been glad to further what is good for science, to take part in the plan. The letter also gave the prices of the instruments as \textsc{Gambey} supplies them in Paris and as they are used at the other sites named; they came to about 4000 francs. When Professor \textsc{Weber} showed me the letter at the time, I could certainly see how desirable it was that Göttingen should take part in this admirable effort. But I thought it advisable to put off making a request for the time being, since at that very time I was myself engaged in experiments \HistoricalHead{57}{R}{ON A FACILITY FOR MAGNETIC OBSERVATIONS.}\HistoricalFoot{XI1.}{8}\SourceLeaf{62}aimed at improving the magnetic apparatus at its very foundations.

Over the course of 1832 I tried to bring this work, in which Professor \textsc{Weber} has helped me in many ways, to fruition. My expectations have not merely been met but far exceeded, and I have already used the apparatus I set up in a study of the intensity of terrestrial magnetism, the subject of a lecture I gave to the Royal Society of Sciences on 15 December last year. I have the honor to enclose a report on this lecture from our local Gelehrte Anzeigen\begingroup\GaussNewcommand{\thefootnote}{**)}\footnote{As I have just learned, Mr. \textsc{von Humboldt} has done this notice the honor of translating it into French himself so that it may circulate more quickly in France.}\endgroup, since it can give a general idea of the new apparatus and what it can do, and also indicates the circumstances that make it impossible, in the present room --- as in \textls[120]{any other} room not specially designed for such purposes --- to get results entirely free of interference and worthy of such precise instruments.

I now believe I have brought my work far enough to ask the Royal University Board of Curators to put up a separate building for the various observations relating to terrestrial magnetism. I would be failing in my duty to this university if I did not call attention now to an opportunity for Göttingen not only to take an honorable place among the similar establishments already in operation and steadily growing in number, but also to light the way for the others with entirely new methods and instruments.

In such a place one would first and chiefly make the observations for which the establishments founded by Mr. \textsc{von Humboldt}, or at his prompting, are intended, namely:

1. The regular observations of the variation of the magnetic declination, to be made a few times a day at fixed hours. Professor \textsc{Harding} would as a rule be glad to take these on.
\par\Needspace{4\baselineskip}\SourceLeaf{63}\HistoricalHead{58}{L}{PHYSICS, OFFICIAL REPORT.}\HistoricalFoot{}{}
\noindent\hspace*{\parindent}2. Similar observations on fixed days agreed upon by all the observers in different parts of the world (eight a year), every quarter of an hour or at least every hour. Since the observations run each time for two days and a night without interruption, they can be carried out only if several people share the work. Besides Professor \textsc{Harding} and me, Professor \textsc{Weber} will always be glad to take part, and we can always count on help from one or another talented student.

In addition, I would myself undertake from time to time the much more delicate task, only now becoming possible, of determining the absolute magnetic intensity.

Finally, this facility would serve for almost countless other magnetic, galvano-magnetic, and electromagnetic observations and measurements, and would surely help to clear up many a point in these fields that is still obscure.

The apparatus I have set up has the further advantage of being comparatively inexpensive. Thus the price given above for the instruments used by Mr. \textsc{von Humboldt} and at the other sites is not a concern here at all; the only expense in question is the building. To be sure, only apparatus of considerably larger dimensions than I have used so far would be quite worthy of a separate place fitted out entirely for this purpose. But even apparatus on that larger scale would cost so little that the amount need not be entered here and could properly be charged to the observatory's regular minor expenses. Of the two instruments already on hand, perhaps one could soon be turned over to the Physical Cabinet, while the other would continue to serve, as before, for the various comparative measurements needed.\quad .\ .\ .\ .\hspace{1.1em}.\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .

Göttingen, 29 January 1833.
\nopagebreak[4]\begin{center}\rule{.18\textwidth}{.35pt}\end{center}
\par\endgroup

%% ---- begin parts/magnetic_N1_064.tex (inlined; the line after its last line continues the line that input it)
\par\begingroup\par\Needspace{25\baselineskip}\SourceLeaf{64}\NoSourceHead\HistoricalFoot{}{8\textsuperscript{*}}
\begin{center}
{\Large POSTHUMOUS PAPERS.}\\[1.3em]
{\large [CALCULATION OF MAGNETIC FORCES.]}\par\medskip
\rule{.86\textwidth}{.35pt}\\
{\small [From Notebook 15, Ba, Opuscula varii argumenti.\quad Volumen primum.\quad Brunovici 1800.]}\\
\rule{.86\textwidth}{.35pt}\\[.8em]
[1.]
\end{center}\nopagebreak[4]
\noindent{\small [p. 174]}
\begin{center}\textbf{Elegant construction for the magnetic deflection.}\end{center}
\begin{center}
\GaussFigure{e-009}{\begin{tikzpicture}[x=.022cm,y=.022cm,line width=.55pt]
\coordinate (B) at (0,0);\coordinate (C) at (67,126);
\coordinate (D) at (198,0);\coordinate (A) at (301,0);
\draw (B)--(C)--(A);\draw (C)--(D);\draw (B)--(339,0);
\draw (263,10)--(263,-7)--(339,-7)--(339,10);
\node[below left,inner sep=1pt] at (B) {$B$};
\node[above,inner sep=1pt] at (C) {$C$};
\node[below,inner sep=1pt] at (D) {$D$};
\node[below,inner sep=2pt] at (301,-7) {$A$};
\node[below,inner sep=1pt] at (263,-7) {$\scriptstyle N$};
\node[below right,inner sep=1pt] at (339,-7) {$\scriptstyle S$};
\end{tikzpicture}}
\end{center}
\noindent\hspace*{\parindent}\begin{tabular}{@{}ll@{}}
\(A\)&center of a magnet\\
\(SN\)&direction of its axis\\
\(AB\)&its prolongation\\
\(C\)&an element of free magnetism\\
\(CB\)&perpendicular to \(AC\)\\
\multicolumn{2}{@{}l@{}}{\(AD=\frac{1}{3}AB\)}
\end{tabular}\par
Then if the magnetism at \(C\) is southern, it is attracted in the direction \(CD\); if it is northern, it is repelled in the opposite direction with an intensity
\[
=\frac{DC}{AD\mathpunct{.}AC^3}\times M,
\]
\noindent 
where \(M\) is the static moment of the free magnetism of the magnet at \(A\).
\par\endgroup

%% ---- begin parts/magnetic_N2_065_066a.tex (inlined; the line after its last line continues the line that input it)
\par\begingroup\par\Needspace{10\baselineskip}\SourceLeaf{65}\HistoricalHead{60}{L}{PHYSICS. POSTHUMOUS PAPERS.}
\begin{center}[2.]\end{center}\nopagebreak[4]
\noindent{\small [p. 185]}
\begin{center}\textbf{Calculation of the effect of a magnet \(SN\) at a great distance \(AP=r\).}\end{center}
\begin{center}
\GaussFigure{e-010}{\begin{tikzpicture}[x=.020cm,y=.020cm,line width=.55pt]
\coordinate (A) at (301,0);\coordinate (P) at (113,105);\coordinate (Q) at (48,219);
\draw (A)--(P);
\draw[dash pattern=on 2pt off 2.7pt] (P)--(-4,174);
\draw[dash pattern=on 2pt off 2.7pt,->] (P)--(Q);
\draw[dash pattern=on 2pt off 2.7pt] (A)--(235,111);
\draw[dash pattern=on 2pt off 2.7pt] (-10,0)--(267,0);
\draw (267,0)--(335,0);\draw (267,8)--(267,-7)--(335,-7)--(335,8);
\node[above,inner sep=1pt] at (Q) {$Q$};
\node[above right,inner sep=1pt] at (P) {$P$};
\node[above right,inner sep=1pt] at (235,111) {$P'$};
\node[below,inner sep=1pt] at (301,-7) {$A$};
\node[below,inner sep=1pt] at (267,-7) {$\scriptstyle N$};
\node[below right,inner sep=1pt] at (335,-7) {$\scriptstyle S$};
\node at (234,14) {$\scriptstyle u$};\node at (72,145) {$\scriptstyle v$};
\end{tikzpicture}}
\end{center}
\noindent
\begin{tabular}{@{}p{.10\textwidth}p{.86\textwidth}@{}}
\(u\)&angle between \(AN\) and \(AP\)\\
\(PQ\)&direction of the force which acts at \(P\) on positive magn. fluid\\
\(v\)&angle between the extension of \(AP\) and \(PQ\)
\end{tabular}\par
\noindent 
\(u\) and \(v\) are taken in the same sense (both from left to right
\begin{center}or both the other way round)\end{center}
\noindent\begin{tabular}{@{}p{.10\textwidth}p{.86\textwidth}@{}}
\(m\)&moment of the magnetism of the magnet \(SN\)\\
\(SN\)&its magn[etic] axis
\end{tabular}\par
\indent Then
\[\operatorname{tang}v=\tfrac12\operatorname{tang}u.\]
\noindent 
Magnitude of the force:
\[
\begin{aligned}
&\frac{m}{r^3}\surd(4\cos u^2+\sin u^2)\\
={}&\frac{m}{r^3}\surd(3\cos u^2+1)\\
={}&\frac{m}{r^3}\surd(4-3\sin u^2)\\
={}&\frac{m}{r^3}\surd(\tfrac52+\tfrac32\cos2u).
\end{aligned}
\]
\noindent 
This force can be resolved into two components in three different ways.
\par\medskip
\noindent\begin{tabular}{@{}p{.06\textwidth}cp{.66\textwidth}@{}}
I.&\(\dfrac{m}{r^3}\)&parallel to \(NS\),\\[.6em]
&\(\dfrac{3m\cos u}{r^3}\)&in the direction \(AP\).
\end{tabular}\par\smallskip
\Needspace{12\baselineskip}\noindent
{\small [p. 186]}
\par\nobreak\smallskip
\noindent\begin{tabular}{@{}p{.06\textwidth}cp{.66\textwidth}@{}}
II.&\(\dfrac{2m}{r^3}\cos u\)&along \(AP\),\\[.6em]
\leavevmode\SourceLeaf{66a}\HistoricalHead{61}{R}{CALCULATION OF MAGNETIC FORCES.}&\(\dfrac{m}{r^3}\sin u\)&in the direction perpendicular to it, or the direction which
makes the angle \(u+90^0\) with \(AN\).\\[.6em]
III.&\(\dfrac{3m}{2r^3}\)&along \(AP'\), where \(NAP=PAP'\),\\[.6em]
&\(\dfrac{m}{2r^3}\)&parallel to \(SN\).
\end{tabular}
\par\smallskip\noindent
[\textit{Editorial contribution by Clemens Schaefer omitted.}]\par
\par\endgroup
%% ---- begin parts/magnetic_N3_066b_067a.tex (inlined; the line after its last line continues the line that input it)
\begingroup\par\Needspace{10\baselineskip}\SourceLeaf{66b}\HistoricalHead{61}{R}{CALCULATION OF MAGNETIC FORCES.}
\begin{center}
[3.]\par\medskip\rule{.86\textwidth}{.35pt}\\
{\small [From Notebook 19, Be, Kleine Aufsätze aus verschiedenen Theilen der Mathematik.\\
Begun in March 1809, p. 185.]}\\
\rule{.86\textwidth}{.35pt}
\end{center}\nopagebreak[4]
\noindent\hspace*{\parindent}The one condition relating declinations and intensities can be expressed most simply in analytical form as follows.

Let the coordinates of three places be \(x,y;\ x',y';\ x'',y''\) and the components of the horizontal magnetic force at them \(\xi,\eta;\ \xi',\eta';\ \xi'',\eta''\). Then
\[
\begin{aligned}
0={}&\xi x'+\xi'x''+\xi''x-\xi x''-\xi'x-\xi''x'\\
&{}+\eta y'+\eta'y''+\eta''y-\eta y''-\eta'y-\eta''y'.
\end{aligned}
\]
\noindent 
Geometrically:
\par\indent In traversing the perimeter of the triangle formed by the three points 0, 1, 2, let the three sides be \(r'',r,r'\), their azimuths \(A'',A,A'\); the three declinations \(\delta,\delta',\delta''\); and the three horizontal intensities \(h,h',h''\). Then
\[
0=rh\cos(A-\delta)+r'h'\cos(A'-\delta')+r''h''\cos(A''-\delta'').
\]
\noindent 
NB. The declinations are to be taken relative to a single specified meridian.
\par\Needspace{5\baselineskip}\SourceLeaf{67a}\par\noindent[\textit{Editorial passage by Clemens Schaefer omitted.}]\par
\par\endgroup
%% ---- begin parts/magnetic_N4_067b.tex (inlined; the line after its last line continues the line that input it)
\begingroup\par\Needspace{10\baselineskip}\SourceLeaf{67b}\HistoricalHead{62}{L}{PHYSICS. POSTHUMOUS PAPERS.}
\begin{center}
\rule{.25\textwidth}{.35pt}\\
{\small [From Notebook 15, Ba.]}\\
\rule{.25\textwidth}{.35pt}\\[.8em]
[4.]
\end{center}\nopagebreak[4]
\noindent{\small [p. 191]}
\begin{center}\textbf{Strength of an induction impulse.}\end{center}
\noindent\hspace*{\parindent}Let \(a\) be the elongation to which the needle would be driven if there were no damping. \(\varphi,\theta\) in the sense of the Res. 1837.

Then
\begin{center}
\GaussNewcommand{\arraystretch}{2.5}
\begin{tabular}{ll}
first actual elongation&\( +a\theta^{\frac12-\frac{\varphi}{\pi}}\),\\
second&\( -a\theta^{\frac32-\frac{\varphi}{\pi}}\),\\
third&\( +a\theta^{\frac52-\frac{\varphi}{\pi}}\)
\end{tabular}\\
etc.\par\medskip
\begin{tabular}{ll}
hence first arc of oscillation&\(a(1+\theta)\theta^{\frac12-\frac{\varphi}{\pi}}\),\\
second&\(a(1+\theta)\theta^{\frac32-\frac{\varphi}{\pi}}\).
\end{tabular}
\end{center}
\par\endgroup
%% ---- begin parts/magnetic_N5_067c_068a.tex (inlined; the line after its last line continues the line that input it)
\begingroup\par\Needspace{10\baselineskip}\SourceLeaf{67c}\HistoricalHead{62}{L}{PHYSICS. POSTHUMOUS PAPERS.}
\begin{center}[5.]\end{center}\nopagebreak[4]
\noindent{\small [p. 187]}
\begin{center}\textbf{Calm transition to another state of equilibrium.}\end{center}
\noindent\hspace*{\parindent}\begin{tabular}{@{}l@{}}
Two time intervals \(t,t'\)\\
Period of oscillation \(T\)\\
Logarithmic decrement \(\lambda\)\\
\(R\) quadrant
\end{tabular}
\par\Needspace{4\baselineskip}\SourceLeaf{68a}\HistoricalHead{63}{R}{CALCULATION OF MAGNETIC FORCES.}
\indent Let
\[
P=\frac{2Rt}{T},\quad Q=\frac{2Rt'}{T},
\]
\[
\log p=-\frac{\lambda}{[2R]}P,\quad\log q=+\frac{\lambda}{[2R]}Q.
\]
\noindent 
Equations:
\[
\begin{aligned}
p\cos P+q\cos Q&=1,\\
p\sin P&=q\sin Q.
\end{aligned}
\]
\begin{center}
\GaussFigure{e-011}{\begin{tikzpicture}[x=.018cm,y=.018cm,line width=.55pt]
\draw (0,0)--(133,82)--(193,4)--cycle;
\node[above left,inner sep=1pt] at (67,45) {$q$};
\node[above right,inner sep=1pt] at (164,48) {$p$};
\node[below,inner sep=1pt] at (99,2) {$1$};
\node at (34,15) {$Q$};\node at (174,16) {$P$};
\end{tikzpicture}}
\end{center}
\noindent 
Hence
\[
\frac{1+pp-qq}{2p}=\cos P,\quad
\frac{1+qq-pp}{2q}=\cos Q,
\]
\[
\cos(P+Q)=\frac{pp+qq-1}{2pq}.
\]
\noindent
{\small [p. 186]}\par
\noindent The problem on the following page reduces to the following equation in \textls[120]{one} unknown quantity \((P)\) (since \(p=10^{-\lambda P}\)):
\[
\frac{\log(1-2p\cos P+pp)}{\operatorname{Arc\,tg}\dfrac{p\sin P}{1-p\cos P}}=\frac{\lambda}{R}.
\]
\par\noindent
[\textit{Editorial contribution by Clemens Schaefer omitted.}]\par
\par\endgroup
%% ---- begin parts/magnetic_N6_068b_069a.tex (inlined; the line after its last line continues the line that input it)
\begingroup\par\Needspace{10\baselineskip}\SourceLeaf{68b}\HistoricalHead{63}{R}{CALCULATION OF MAGNETIC FORCES.}
\begin{center}
\rule{.25\textwidth}{.4pt}\\
\textbf{[From Notebook 19, Be.]}\\[-.3ex]
\rule{.25\textwidth}{.4pt}
\end{center}\nopagebreak[4]
\begin{center}[6.]\end{center}\nopagebreak[4]
\noindent{\small [p. 199]}
\begin{center}\textbf{Problem.}\end{center}
\indent Arrange five commutations of the galvanic current so that two needles in the circuit have oscillations just as large afterward as they did before.

Let \(\dfrac{180^0}{n},\ \dfrac{180^0}{n'}\) be the periods of oscillation of the two needles, and
\[
T-t,\ T-u,\ T,\ T+u',\ T+t'
\]
\par\Needspace{4\baselineskip}\SourceLeaf{69a}\HistoricalHead{64}{L}{PHYSICS. POSTHUMOUS PAPERS.}
\noindent the instants of the five commutations. The prescribed condition requires that
\[
\begin{array}{r@{}c@{}l}
\cos nt-\cos nu&{}+1{}&-\cos nu'+\cos nt'=0,\\
\sin nt-\sin nu&&+\sin nu'-\sin nt'=0,\\
\cos n't-\cos n'u&{}+1{}&-\cos n'u'+\cos n't'=0,\\
\sin n't-\sin n'u&&+\sin n'u'-\sin n't'=0.
\end{array}
\]
\noindent 
The second and fourth equations are satisfied by setting \(u'=u,\) \(t'=t\). So we have
\[
\begin{aligned}
\cos nu-\cos nt&=\tfrac12,\\
\cos n'u-\cos n't&=\tfrac12,
\end{aligned}
\]
\noindent 
from which \(t\) and \(u\) can easily be found by trial. Thus, for periods of oscillation of \(20^{\prime\prime}6\) and \(43^{\prime\prime}1\), we find
\[
t=21^{\prime\prime}00,\quad u=13^{\prime\prime}72.
\]
\noindent 
The times of the commutations are therefore as follows:
\[
0;\ 7^{\prime\prime}28;\ 21^{\prime\prime}00;\ 34^{\prime\prime}72;\ 42^{\prime\prime}00.
\]
\par\endgroup
%% ---- begin parts/magnetic_N7_069b_071a.tex (inlined; the line after its last line continues the line that input it)
\begingroup\par\Needspace{10\baselineskip}\SourceLeaf{69b}\HistoricalHead{64}{L}{PHYSICS. POSTHUMOUS PAPERS.}
\begin{center}[7.]\end{center}\nopagebreak[4]
\noindent{\small [p. 214]}
\begin{center}\textbf{Induced mixed motion.}\end{center}
\noindent\hspace*{\parindent}\begin{tabular}{@{}l@{\quad}l@{}}
Period of oscillation of the inducing bar&\(\dfrac{180^0}{n}=60^{\prime\prime}4\)\\[1ex]
Period of oscillation of the passive bar&\(\dfrac{180}{N}=20^{\prime\prime}6\)
\end{tabular}\par
\indent The mixed motion induced when the connection is made at time \(\theta\), with the inducing bar passing through the midpoint in the positive direction at time \(0\), is given by
\[
\begin{aligned}
&(N\cos n\theta\sin N\theta-n\sin n\theta\cos N\theta)\sin Nt\\
&+(N\cos n\theta\cos N\theta+n\sin n\theta\sin N\theta)\cos Nt\\
&-N\cos nt.
\end{aligned}
\]
\noindent 
If we break the connection at time \(\theta'\) and close it again at time \(\theta''\), the mixed motion afterward is \SourceLeaf{70}\HistoricalHead{65}{R}{CALCULATION OF MAGNETIC FORCES.}\HistoricalFoot{XI1.}{9}
\[
\begin{aligned}
&\left\{\begin{aligned}
&N\cos n\theta\sin N\theta-n\sin n\theta\cos N\theta\\
&-N\cos n\theta'\sin N\theta'+n\sin n\theta'\cos N\theta'\\
&+N\cos n\theta''\sin N\theta''-n\sin n\theta''\cos N\theta''
\end{aligned}\right\}\sin Nt\\[1ex]
&+\left\{\begin{aligned}
&N\cos n\theta\cos N\theta+n\sin n\theta\sin N\theta\\
&-N\cos n\theta'\cos N\theta'-n\sin n\theta'\sin N\theta'\\
&+N\cos n\theta''\cos N\theta''+n\sin n\theta''\sin N\theta''
\end{aligned}\right\}\cos Nt\\[1ex]
&-N\cos nt.
\end{aligned}
\]
\noindent 
To make the coefficients of \(\sin Nt\) and \(\cos Nt\) vanish, it is simplest to set
\[
\begin{aligned}
\theta&=-u,\\
\theta'&=0,\\
\theta''&=+u,
\end{aligned}
\]
\noindent 
which satisfies the first condition automatically; the second still requires
\[
N(2\cos nu\mathpunct{.}\cos Nu-1)+n\mathpunct{.}2\sin nu\mathpunct{.}\sin Nu=0
\]
\noindent 
or
\[
(N+n)\cos(N-n)u+(N-n)\cos(N+n)u=N.
\]
\noindent 
For our values this gives
\[
\begin{alignedat}{2}
(N+n)u&=0^{\mathrm R}{,}977766\qquad&Nu&=0^{\mathrm R}{,}729095\\
(N-n)u&=0^{\phantom{\mathrm R}}{,}480425&nu&=0^{\phantom{\mathrm R}}{,}248671\\
&&u&=7^{\prime\prime}5096.
\end{alignedat}
\]
\par\Needspace{5\baselineskip}\SourceLeaf{71a}\par\noindent [\textit{Editorial contribution by Clemens Schaefer omitted.}]\par\endgroup
%% ---- begin parts/magnetic_N8_071b_072a.tex (inlined; the line after its last line continues the line that input it)
\begingroup\par\Needspace{10\baselineskip}\SourceLeaf{71b}\HistoricalHead{66}{L}{PHYSICS. POSTHUMOUS PAPERS.}
\begin{center}[8.]\end{center}\nopagebreak[4]
\noindent{\small [p. 207]}
\begin{center}\textbf{[Recoil method.]}\end{center}\nopagebreak[4]
\indent With induction impulses applied alternately, the succession of elongations can be set out most clearly as follows:
\par\noindent\hspace*{\parindent}\(\log\dfrac1{\mu\mu}=\text{logarithmic decrement}\)
\par\noindent\hspace*{\parindent}\(x\) effect of an elongation impulse
\par\noindent\hspace*{\parindent}Elongations (to be added to the natural position of rest):
\[
\begin{aligned}
&-\frac{\mu^3}{1+\mu^4}x+e\\[1ex]
&-\frac{\mu}{1+\mu^4}x-e\mu\mu\\[1ex]
&+\frac{\mu^3}{1+\mu^4}x+e\mu^4\\[1ex]
&+\frac{\mu}{1+\mu^4}x-e\mu^6\\[1ex]
&-\frac{\mu^3}{1+\mu^4}x+e\mu^8\\[1ex]
&-\frac{\mu}{1+\mu^4}x-e\mu^{10}
\end{aligned}
\]
\begin{center}etc.\end{center}
\par\Needspace{5\baselineskip}\SourceLeaf{72a}\HistoricalHead{67}{R}{CALCULATION OF MAGNETIC FORCES.}
\par\noindent[\textit{Editorial passage by Clemens Schaefer omitted.}]\par\endgroup
%% ---- begin parts/magnetic_N9_072b_073a.tex (inlined; the line after its last line continues the line that input it)
\begingroup\par\Needspace{10\baselineskip}\SourceLeaf{72b}\HistoricalHead{67}{R}{CALCULATION OF MAGNETIC FORCES.}\HistoricalFoot{}{9\textsuperscript{*}}
\begin{center}[9.]\end{center}\nopagebreak[4]
\noindent{\small [p. 217]}
\begin{center}\textbf{Calculation of damped motions of the magnetic needle.}\end{center}
\noindent\hspace*{\parindent}\begin{tabular}{@{}l@{}}
\(T\) period of oscillation (increased)\\
\(a:b\) ratio of decrease of the arcs\\
\(t,t+T\) times of observation\\
\(A,A+\Delta\) position\\
\(k\) modulus of the Brigg. log.
\end{tabular}\par
\indent The position \(A+\dfrac{a}{a+b}\Delta\) then applies at time
\[
t+\left(\frac{a}{a+b}-\frac{2\log\left(\dfrac ab\right)}{k\left(\pi^2+\left[\dfrac1{k^2}\right]\left(\log\dfrac ab\right)^2\right)}\right)
\]
\noindent 
or, if we set
\[
\frac{\log\dfrac ab}{k\pi}=\operatorname{tg}\varphi,
\]
\par\Needspace{4\baselineskip}\SourceLeaf{73a}\HistoricalHead{68}{L}{PHYSICS. POSTHUMOUS PAPERS.}
\noindent in which case \(T\cos\varphi\) is the undamped period of oscillation, at time
\[
t+\left(\frac{a}{a+b}-\frac{\sin2\varphi}{\pi}\right)T.
\]
\noindent
{\small\itshape [Editorial addition omitted.]}\par
\par\noindent[\textit{Editorial passage by Clemens Schaefer omitted.}]\par
\par\endgroup
%% ---- begin parts/magnetic_N10_073b.tex (inlined; the line after its last line continues the line that input it)
\begingroup\par\Needspace{10\baselineskip}\SourceLeaf{73b}\HistoricalHead{68}{L}{PHYSICS. POSTHUMOUS PAPERS.}
\begin{center}[10.]\end{center}\nopagebreak[4]
\noindent{\small [p. 207]}
\begin{center}\textbf{Rotary commutators with three tracks.}\end{center}
\begin{center}
\GaussFigure{e-012}{\begin{tikzpicture}[x=.011cm,y=.011cm,line width=.55pt]
\draw (0,140)--(1020,140);
\draw (0,70)--(1020,70);
\draw (68,3)--(938,3);
\draw (73,140)--(73,70) (377,140)--(377,70) (661,140)--(661,70);
\draw (241,70)--(241,3) (519,70)--(519,3) (804,70)--(804,3);
\foreach \x/\y in {158/140,91/70,268/70,158/3}{\draw[fill=white] (\x,\y) circle[radius=7];}
\node[above,inner sep=1pt] at (158,147) {$a$};
\node[below,inner sep=1pt] at (91,63) {$b$};
\node[below,inner sep=1pt] at (268,63) {$c$};
\node[below,inner sep=1pt] at (158,-4) {$d$};
\foreach \x/\y in {239/140,518/140,802/140,155/70,307/70,447/70,588/70,730/70,874/70,377/3,659/3}{
  \draw[white,line width=2pt] (\x,\y-7)--(\x,\y+7);
  \draw (\x-2.4,\y-8)--(\x-2.4,\y+8) (\x+2.4,\y-8)--(\x+2.4,\y+8);
}
\end{tikzpicture}}
\end{center}
\indent The red lines indicate metal tracks along which the ends of four metal wires \(a,b,c,d\) move simultaneously; the black notches are breaks in the metallic connection.
\par\endgroup
%% ---- begin parts/magnetic_N11_073c_075.tex (inlined; the line after its last line continues the line that input it)
\begingroup\par\Needspace{10\baselineskip}\SourceLeaf{73c}\HistoricalHead{68}{L}{PHYSICS. POSTHUMOUS PAPERS.}
\begin{center}[11.]\end{center}\nopagebreak[4]
\noindent{\small [p. 209]}
\begin{center}\textbf{Induction experiments.}\end{center}
\noindent\begin{tabular}{@{}l@{\quad}l@{}}
\multicolumn{1}{c}{\textls[120]{Resistance}}&\multicolumn{1}{c}{\textls[120]{Exciting force}}\\[1ex]
\(1\) in the multiplier.&\(e\) from the first exciter.\\
\(r\) in the first exciter, induction coil.&\(E\) from the second exciter.\\
\(R\) in the second exciter, induction wheel.&
\end{tabular}
\par\medskip\noindent
\textls[120]{Effects}
\[
\left.\begin{array}{l}a,\ b,\ c\\A,\ B,\ C\end{array}\right\}
\left.\begin{array}{l}\text{from the first}\\\text{from the second}\end{array}\right\}
\text{exciter}\left\{\begin{array}{l}\text{according as the other is excluded, or}\\
\text{is in the circuit without or with branching.}\end{array}\right.
\]
\par\Needspace{4\baselineskip}\SourceLeaf{74}\HistoricalHead{69}{R}{CALCULATION OF MAGNETIC FORCES.}
\indent Then
\[
\begin{alignedat}{2}
a&=\frac{e}{1+r}\qquad&A&=\frac{E}{1+R}\\[1ex]
b&=\frac{e}{1+r+R}&B&=\frac{E}{1+r+R}\\[1ex]
c&=\frac{eR}{r+R+rR}&C&=\frac{Er}{r+R+Rr}.
\end{alignedat}
\]
\noindent 
Further,
\[
\begin{aligned}
aB+bA-aA=h\ \text{being set, hence}\ h&=\frac{eE}{(1+r)(1+R)(1+r+R)}\\
h&=bB-(a-b)(A-B)
\end{aligned}
\]
and
\[
\begin{alignedat}{2}
e&=\frac{abA}{h}\qquad&E&=\frac{ABa}{h}\\[1ex]
r&=\frac{a(A-B)}h&R&=\frac{A(a-b)}h\\[1ex]
1+r&=\frac{bA}h&1+R&=\frac{aB}h\\[1ex]
1+r+R&=\frac{aA}h.
\end{alignedat}
\]
\begin{center}Equations of condition\end{center}
\[
\begin{aligned}
0&=abA+acA-abC-acB-bcA\\
0&=aAB+bAC-cAB-bAC-aBC
\end{aligned}
\]
\begin{center}or\end{center}
\[
\begin{aligned}
ab(A-C)&=ch\\
AB(a-c)&=Ch
\end{aligned}
\]
\begin{center}or more simply\end{center}
\[
\begin{aligned}
0&=\frac Aa+\frac Bb+\frac Cc-\frac Ab-\frac Ac\\[1ex]
0&=\frac aA+\frac bB+\frac cC-\frac aB-\frac aC
\end{aligned}
\]
\begin{center}or\end{center}
\[
\begin{aligned}
0&=\frac Aa-\frac{A-B}b-\frac{A-C}c\\[1ex]
0&=\frac aA-\frac{a-b}B-\frac{a-c}C
\end{aligned}
\]
\noindent 
Best of all,
\[
\frac Rr=\frac aA\frac{A-C}{a-c}=\frac Aa\frac{a-b}{A-B}=\frac{Bc}{Cb}.
\]
\begin{center}\rule{.23\textwidth}{.4pt}\end{center}
\noindent{\small [p. 210]}
\par\indent The relations on the other side of the page can also be written as follows.
\begin{center}(\(\mu\) resistance in the multiplier)\end{center}
\[
\begin{aligned}
(1)&=\frac E{\mu+R}\\[1ex]
(2)&=\frac E{\mu+r+R}\\[1ex]
(3)&=\frac{Er}{\mu r+\mu R+rR}\\[1ex]
(4)&=(1)-(2)=\frac{Er}{(\mu+R)(\mu+r+R)}\\[1ex]
(5)&=(1)-(3)=\frac{E\mu R}{(\mu+R)(\mu r+\mu R+rR)}
\end{aligned}
\] \[
\begin{aligned}
(6)&=\frac e{\mu+r}\\[1ex]
(7)&=\frac e{\mu+r+R}\\[1ex]
(8)&=\frac{eR}{\mu r+\mu R+rR}\\[1ex]
(9)&=(6)-(7)=\frac{eR}{(\mu+r)(\mu+r+R)}\\[1ex]
(10)&=(6)-(8)=\frac{e\mu r}{(\mu+r)(\mu r+\mu R+rR)}.
\end{aligned}
\]
\par\Needspace{10\baselineskip}\SourceLeaf{75}\HistoricalHead{70}{L}{PHYSICS. POSTHUMOUS PAPERS.}
\begin{center}Equations of condition.\end{center}
\[
\begin{aligned}
\frac{(1)\mathpunct{.}(1)}{(4)\mathpunct{.}(5)}&=\frac{(6)\mathpunct{.}(6)}{(9)\mathpunct{.}(10)}\\[1ex]
\frac{(1)\mathpunct{.}(2)}{(3)\mathpunct{.}(5)}&=\frac{(6)\mathpunct{.}(7)}{(8)\mathpunct{.}(10)}\\[1ex]
\frac{(1)\mathpunct{.}(3)}{(2)\mathpunct{.}(4)}&=\frac{(6)\mathpunct{.}(8)}{(7)\mathpunct{.}(9)}
\end{aligned}
\]
\noindent 
or
\[
\begin{aligned}
(1)\mathpunct{.}(1)\mathpunct{.}(9)\mathpunct{.}(10)&=(4)\mathpunct{.}(5)\mathpunct{.}(6)\mathpunct{.}(6)\\
(1)\mathpunct{.}(2)\mathpunct{.}(8)\mathpunct{.}(10)&=(3)\mathpunct{.}(5)\mathpunct{.}(6)\mathpunct{.}(7)\\
(1)\mathpunct{.}(3)\mathpunct{.}(7)\mathpunct{.}(9)&=(2)\mathpunct{.}(4)\mathpunct{.}(6)\mathpunct{.}(8).
\end{aligned}
\]
\[
\begin{aligned}
\frac Rr&=\frac{(1)\mathpunct{.}(9)}{(6)\mathpunct{.}(4)}=\frac{(5)\mathpunct{.}(6)}{(10)\mathpunct{.}(1)}=\frac{(2)\mathpunct{.}(8)}{(7)\mathpunct{.}(3)}\\[1ex]
\frac r\mu&=\frac{(4)\mathpunct{.}(8)}{(5)\mathpunct{.}(7)}=\frac{(3)\mathpunct{.}(4)\mathpunct{.}(6)}{(1)\mathpunct{.}(2)\mathpunct{.}(10)}=\frac{(1)\mathpunct{.}(3)\mathpunct{.}(9)}{(2)\mathpunct{.}(5)\mathpunct{.}(6)}\\[1ex]
\frac R\mu&=\frac{(3)\mathpunct{.}(9)}{(2)\mathpunct{.}(10)}=\frac{(1)\mathpunct{.}(8)\mathpunct{.}(9)}{(5)\mathpunct{.}(6)\mathpunct{.}(7)}=\frac{(4)\mathpunct{.}(6)\mathpunct{.}(8)}{(1)\mathpunct{.}(7)\mathpunct{.}(10)}
\end{aligned}
\]
\[
\begin{alignedat}{2}
\frac Er&=\frac{(1)\mathpunct{.}(2)}{(4)}\qquad&\frac eR&=\frac{(6)\mathpunct{.}(7)}{(9)}\\[1ex]
\frac ER&=\frac{(2)\mathpunct{.}(6)}{(9)}&\frac er&=\frac{(1)\mathpunct{.}(7)}{(4)}\\[1ex]
\frac{Er}{\mu R}&=\frac{(1)\mathpunct{.}(3)}{(5)}&\frac{eR}{\mu r}&=\frac{(6)\mathpunct{.}(8)}{(10)}.
\end{alignedat}
\]
\par\noindent
[\textit{Editorial contribution by Clemens Schaefer omitted.}]\par\endgroup

%% ---- begin parts/magnetic_N12_076.tex (inlined; the line after its last line continues the line that input it)
\par\begingroup\par\Needspace{10\baselineskip}\SourceLeaf{76}\HistoricalHead{71}{R}{CALCULATION OF MAGNETIC FORCES.}
\begin{center}[12.]\end{center}\nopagebreak[4]
\noindent\rule{\textwidth}{.4pt}\par
\begin{center}\small [From Notebook 21, Bg. Aufsätze, Notizen und Rechnungen zur Mathematik und Astronomie gehörig.\\
Begun September 1813, p. 19.]\end{center}
\noindent\rule{\textwidth}{.4pt}
\begin{center}\textbf{Theorem on attraction.}\end{center}
\indent A body of any shape and composition exerts a definite attraction at every point in space. Once we can give its \textls[120]{direction} everywhere, we can also give its intensity without knowing the shape of the body itself. For if we imagine an infinitely narrow tube with walls shaped so that the direction of attraction is everywhere tangent to them, the attraction is everywhere proportional to the width of the tube.

NB. The theorem is not to be understood in general; this only lets us compare intensities in \textls[120]{the same} tube, not in different tubes.

The comparison can be completed by also considering the systems of surfaces to which the direction is normal.
\par\noindent[\textit{Editorial passage by Clemens Schaefer omitted.}]\par
\bigskip\nopagebreak[4]\begin{center}\rule{.23\textwidth}{.4pt}\end{center}
\par\endgroup

%% ---- begin parts/magnetic_letter1_077a.tex (inlined; the line after its last line continues the line that input it)
\par\begingroup\par\Needspace{13\baselineskip}\SourceLeaf{77a}\NoSourceHead
\begin{center}\Large\textls[160]{CORRESPONDENCE.}\end{center}\nopagebreak[4]
\bigskip\begin{center}[1.]\end{center}\nopagebreak[4]
\begin{center}\textsc{Gauss} to \textsc{Gerling}.\quad Göttingen, 14 February 1832.\end{center}\nopagebreak[4]
\noindent . . . . . . . . . . . . . . . . . . . .\par
\indent Of late I have been doing a little work on magnetism in general, and in particular I have tried to express the intensity of terrestrial magnetism in terms of an absolute, clearly intelligible unit. I find that it always has the form \(\dfrac{\sqrt g}{r}\), where \(g\) is a weight and \(r\) a line. A few experiments suggest that in Göttingen, if \(r\) is one inch, \(g\) amounts to only \textls[120]{a few milligrams}. I have too little time today to go into it further, especially since my calculations are not yet ready. . . . . . . . . .
\par\endgroup
%% ---- begin parts/magnetic_letter2_077b_078a.tex (inlined; the line after its last line continues the line that input it)
\begingroup\par\Needspace{10\baselineskip}\SourceLeaf{77b}\NoSourceHead
\begin{center}[2.]\end{center}\nopagebreak[4]
\begin{center}\textsc{Gauss} to \textsc{Olbers}.\quad Göttingen, 18 February 1832.\end{center}\nopagebreak[4]
\begin{center}
\rule{.70\textwidth}{.4pt}\\
{\small [\textsc{Wilhelm Olbers}, Sein Leben und seine Werke II, 2, 1909, p. 584.]}\\[-.3ex]
\rule{.70\textwidth}{.4pt}
\end{center}
\noindent . . . . . . . . . . . . . . . . . . . . .\par
\indent I am now working on terrestrial magnetism, in particular on determining its intensity in \textls[120]{absolute} terms. My friend \textsc{Weber} is making the experiments following my directions. Just as, for example, one can give a clear idea of velocity only by specifying a time and a distance, so, I find, to determine the intensity of terrestrial magnetism completely one must specify 1) a weight \(=p\), 2) a line \(=r\), and one can then express terrestrial magnetism by \(\dfrac{\sqrt p}{r}\); that is, if terrestrial magnetism were to dou\HistoricalHead{73}{R}{GAUSS TO OLBERS.}\SourceLeaf{78a}ble, it would give four times the weight for the same \(r\), or half as large an \(r\) for the same weight. It seems that if one takes \(r\) to be one inch, \(p\) may be only a few milligrams. But the experiments are not yet complete. If this interests you, I shall gladly tell you more about it soon, and for now will say only that one needs \textls[120]{two} needles \(A\) and \(B\) (one, incidentally, is a bar), and that the action of terrestrial magnetism on \(B\) can be compared with the action of \(A\) on \(B\) if the latter is made to act at a definite distance that is not too small, the latter action being inversely proportional to the cube of that distance. The action of terrestrial magnetism on \(A\), on the other hand, can be compared with the moment of a weight, the product of that weight and a line. This can then be found either with a balance, by letting a small weight cancel that action, or by observing the periods of oscillation.

For declination and inclination, too, I hope to describe several new improvements with \textsc{Weber}'s help. . . . . . . . . . . . . . . .
\par\endgroup
%% ---- begin parts/magnetic_letter3_078b_082a.tex (inlined; the line after its last line continues the line that input it)
\begingroup\par\Needspace{10\baselineskip}\SourceLeaf{78b}\HistoricalHead{73}{R}{GAUSS TO OLBERS.}\HistoricalFoot{XI1.}{10}
\begin{center}[3.]\end{center}\nopagebreak[4]
\begin{center}\textsc{Gauss} to \textsc{Schumacher}.\quad Göttingen, 3 March 1832.\end{center}\nopagebreak[4]
\begin{center}
\rule{.70\textwidth}{.4pt}\\
{\small [Correspondence between \textsc{Gauss} and \textsc{Schumacher} II, p. 295.]}\\[-.3ex]
\rule{.70\textwidth}{.4pt}
\end{center}\nopagebreak[4]
\noindent . . . . . . . . . . . . . . . . . . . . .\par
\indent As you can easily imagine, I have not felt much like doing scientific work for a long time, but of late I have developed quite a lively interest in one subject, or rather revived it. I have always thought it a very rich subject, but only now has everything in it that used to be obscure to me become quite clear. It is terrestrial magnetism, and I should like to ask you to put in a word for me so that a wish of mine might be fulfilled. The excellent \textsc{Hansteen} gave us a chart of the isodynamic lines some time ago, and I hope we may soon have new \HistoricalHead{74}{L}{PHYSICS. CORRESPONDENCE.}\SourceLeaf{79}charts of declination and inclination from him as well. The magnetic phenomena will then be fully represented, and for most people this will be the most agreeable way to see them. But—what may perhaps strike you as paradoxical at first—for anyone who wants to try to bring the \textls[120]{whole body of phenomena} under as simple a theory as possible, this is not the most suitable representation; another would serve that purpose much more directly. Namely, three charts showing the three component intensities. Let \(m\) be the total magnetic force, \(i\) the inclination, and \(\delta\) the declination; then the three component forces are:
\[
\begin{array}{@{}l@{\qquad}lllll@{}}
\xi=m\sin i & \text{in}&\text{vertical}&\text{direction}&&\\
\eta=m\cos i\cos\delta &
\text{in}&\text{horizontal}&\text{direction}&\text{toward}&\text{the north}\\
\zeta=m\cos i\sin\delta &
\text{»}&\text{»}&\text{»}&\text{»}&\text{the west.}
\end{array}
\]

\indent If the three charts for \(\xi,\eta,\zeta\) were available, I would be inclined to make an attempt of the kind suggested above. Perhaps Mr. \textsc{Hansteen} could be persuaded to supply such charts, or, failing that, even just one of them. My theoretical investigation even shows that a complete representation of one component force is in itself enough to derive the others a priori. I will not set out to draw such charts myself first, since that takes a sustained, close, and critical acquaintance with the sources. Incidentally, I do not think it is natural to reduce the phenomena to a small number of poles, say 4. Such poles are only symptoms in the phenomena, with no precise significance, and once we have the general formula that takes in everything at once, these so-called poles will follow of themselves, if we want to know them. Perhaps an analogous example will make my meaning clearer to you. The equation of time presents several maxima and minima in the course of the year, but it would be wrong to attach any particular significance to them.

Another side of the subject, probably not much less important in its own right, has occupied me a great deal in recent weeks, and not without success, I think: namely, a means of reducing the intensity \HistoricalHead{75}{R}{GAUSS TO SCHUMACHER.}\HistoricalFoot{}{10\textsuperscript{*}}\SourceLeaf{80}of terrestrial magnetism to an absolute unit. If I am not mistaken, \textsc{Poisson} was the first to give a method, and I also find an attempt to put it into practice in \textsc{Poggendorf}'s Annalen. But I find several things in it that I cannot possibly accept, and I am convinced that not even a rough approximation can be reached by proceeding that way. I have made several series of experiments, but under different conditions. As I can see already, a more exact calculation of these will give a fair approximation, but the result differs widely from the one in \textsc{Poggendorf}'s Annalen (it is about \(\frac{1}{20}\) as large\textsuperscript{***})).\begingroup\GaussNewcommand{\thefootnote}{}
\footnotetext{\textsuperscript{***}) The difference seems even more glaring when one considers that the quantity is actually determined from its square, which is thus found there to be 400 times too large.}
\endgroup But I have hit on another method that can give a much cleaner result, and I think it may even be possible, if one takes all the necessary precautions, to push the accuracy of the result to the point where it can stand alongside the accuracy that [is achieved] by comparative observations with a single needle, or perhaps even surpass it. Even now the experiments, made chiefly by my friend \textsc{Weber} following my directions, are so accurate that there can hardly be more than a few percent uncertainty left; but it will be possible to go much further. It is surely very important, for two reasons, that we clear this up. Once it is possible to determine the absolute magnitude of terrestrial magnetism, even if it takes some precautions, we should make a point of doing so at a number of places all over the earth. Traveling observers carry invariable needles with them to find the ratios between the intensities at other places; by stopping from time to time at points where the absolute intensity has been determined, they can make sure their needles remain invariable and reduce their results to absolute measure. But it is even more important for future cen\HistoricalHead{76}{L}{PHYSICS. CORRESPONDENCE.}\SourceLeaf{81}turies, when we can expect changes in absolute intensity as considerable as those we have long known in declination and inclination. I have always thought these enormous changes a most remarkable thing. No doubt the earth's magnetic force is not the result of a couple of large magnets near the center of the earth that gradually move many miles from their places, but the result of all the polarized particles of iron in the earth, with those nearer the surface contributing more than those nearer the center. But what are we to make of the enormous changes that have taken place over the last couple of centuries? It has always seemed to me that this phenomenon speaks particularly in favor of the hypothesis on which \textsc{Cordier} has laid particular stress, that the earth's solid crust is comparatively thin. Naturally the magnetic forces can then have their seat only in the crust, and as layers that were once liquid solidify and the crust gradually thickens, we have the most natural explanation for the great change that comes about in terrestrial magnetism, which otherwise remains a great puzzle. The fact, too, that the so-called principal magnetic poles of the earth lie in the coldest regions, where the crust is presumably thickest, seems to point in the same direction.

But I will break off here and ask you to give the pleasure of a few more lines very soon to
\begin{flushright}
Your very own\hspace{2em}\\[.5ex]
 C. F. G\textsc{auss}.
\end{flushright}
\noindent . . . . . . . . . . . . . . . . . . . . . . . . . . .\par
\indent What I said in the passage bracketed in red afterward \textls[120]{perhaps} needs correcting. The paper in question does not make it clear what the unit in which the magnetic intensity is to be measured actually means; but I suspect (I have no time just now to look into this more closely) that, to make the figure given there \textls[120]{comparable} with mine, mine must first be multiplied by \(\surd\) (twice the time of fall \HistoricalHead{77}{R}{GAUSS TO GERLING}\SourceLeaf{82a}in one second in the chosen unit). Now this factor is very nearly \(=99\), which would make my result nearly 5 times as large as theirs. Some slight uncertainty will always remain in the conversion, since Messrs. \textsc{Rieser} and \textsc{Moser} did not weigh their needles. A reduction of my measurements, admittedly only a hasty one as well, gives, with the density of water set at \(=1\),
\begin{center}
\begin{tabular}{@{}l@{\quad}r@{\,}l@{}}
Intensity in the horizontal sense & 1,\textsuperscript{millim.}&72 from the oscillation experiments\\
&1,&59 from the experiments by the other\\
&&\quad method.
\end{tabular}
\end{center}
\noindent\hspace*{\parindent}
\textsc{Rieser} and \textsc{Moser} give \(0{,}13017\), but this must still be multiplied by \(\surd\) the density of steel. If I take this to be \(=7{,}8163\), I get
\[
0{,}364.
\]
\par\endgroup
%% ---- begin parts/magnetic_letter4_082b.tex (inlined; the line after its last line continues the line that input it)
\begingroup\par\Needspace{10\baselineskip}\SourceLeaf{82b}\HistoricalHead{77}{R}{GAUSS TO GERLING}
\begin{center}[4.]\end{center}\nopagebreak[4]
\begin{center}\textsc{Gauss} to \textsc{Gerling}.\quad Göttingen, 2 April 1832.\end{center}\nopagebreak[4]
\noindent . . . . . . . . . . . . . . . . . . . . .\par
\indent For about a month I have been doing quite a lot of work on magnetism, and I have begun not only to carry out myself the ideas I told you about at Christmas (with all sorts of help from my friend \textsc{Weber}), but to take the whole thing much further. I still have a new idea almost every day, and can only regret that putting them into practice cannot keep pace, since at the outset it takes so much trouble just to get hold of first one thing and then another. But even as things stand, my expectations have been far exceeded. I can already follow the daily variation almost minute by minute and make a few seconds of arc (say, 2 or 3) \textls[120]{unmistakably} visible. I hope to go far beyond the precision reached so far in every particular, namely intensity, declination, inclination, and the variation of these three elements. I can already determine the period of oscillation with almost unbelievable precision. . . . . . . . . . . . . . . . . . .
\par\endgroup

%% ---- begin parts/magnetic_letter5_083a.tex (inlined; the line after its last line continues the line that input it)
\par\begingroup\par\Needspace{10\baselineskip}\SourceLeaf{83a}\HistoricalHead{78}{L}{PHYSICS. CORRESPONDENCE.}
\begin{center}[5.]\end{center}\nopagebreak[4]
\begin{center}\textsc{Gauss} to \textsc{Encke}.\quad Göttingen, 12 May 1832.\end{center}\nopagebreak[4]
\noindent . . . . . . . . . . . . . . . . . . . . .\par
\indent Since the beginning of this year I have been doing a great deal of work on terrestrial magnetism, on both its theoretical and its practical side. On the practical side, with new arrangements that have the merits of simplicity, reliability, precision—and low cost—I have already managed not merely to meet my expectations but to go far beyond them. The measurements of absolute declination, its intensity, and the daily and hourly variations of both are almost as accurate as astronomical observations. I expect to be able to reduce the intensity to an absolute unit with comparatively great precision as well, and to take up inclination later, for which I will need very well-made suspension axles (\textls[120]{but nothing else}). I hope to bring these matters far enough along soon to say something about them publicly. In the meantime I made many records of the daily variation on 4 and 5 May; in future this is to be done more thoroughly.

I see from the newspapers that Mr. von \textsc{Humboldt} has been recalled from Paris; is that true, and has he already arrived in Berlin? I would then be glad to give him some preliminary account of this work. . . . . . . . . . . . . . . . . . . . . .
\par\endgroup
%% ---- begin parts/magnetic_letter6_083b_084a.tex (inlined; the line after its last line continues the line that input it)
\begingroup\par\Needspace{10\baselineskip}\SourceLeaf{83b}\HistoricalHead{78}{L}{PHYSICS. CORRESPONDENCE.}
\begin{center}[6.]\end{center}\nopagebreak[4]
\begin{center}\textsc{Gauss} to \textsc{Gerling}.\quad Göttingen, 20 June 1832.\end{center}\nopagebreak[4]
\noindent . . . . . . . . . . . . . . . . . . . . .\par
\indent My reduction of the intensity to an absolute unit, for which I have already made several experiments, though they are still to be taken as preliminary, is working incomparably well. But the result \textsc{Moser} and \textsc{Rieser} calculated from the observation in Berlin is only \(\frac{1}{5}\) of mine, and so quite \HistoricalHead{79}{R}{GAUSS TO OLBERS.}\SourceLeaf{84a}useless (my result is also confirmed by experiments with needles of very different sizes, though small needles cannot give much accuracy). The main reason for that enormous error, incidentally, is a wholly inadmissible way of calculating. If one works as best one can from sound principles, one gets results that are at least approximations and even bracket mine. . . . . . . . . . . . . . . .
\par\endgroup
%% ---- begin parts/magnetic_letter7_084b_088a.tex (inlined; the line after its last line continues the line that input it)
\begingroup\par\Needspace{14\baselineskip}\SourceLeaf{84b}\HistoricalHead{79}{R}{GAUSS TO OLBERS.}
%% ---- begin parts/letter7_currency_symbol.tex (inlined; the line after its last line continues the line that input it)
\GaussNewcommand{\HistoricalCurrencyLSeven}{%
\GaussFigure{e-013}{
}%
}

\par\Needspace{7\baselineskip}\begin{center}[7.]\end{center}\nopagebreak[4]
\begin{center}\textsc{Gauss} to \textsc{Olbers}.\quad Göttingen, 2 August 1832.\end{center}\nopagebreak[4]
\begin{center}
\rule{.74\textwidth}{.4pt}\\
{\small [\textsc{Wilhelm Olbers}, Sein Leben und seine Werke II, 2, 1910, pp. 587~ff.]}\\[-.3ex]
\rule{.74\textwidth}{.4pt}
\end{center}
\noindent . . . . . . . . . . . . . . . . . . . . .\par
\indent It has always struck me that the instruments used for magnetic measurements are very imperfect, and that there is a glaring disparity between them and the precision of our astronomical and geodetic measurements. For about 5 months I have made it my business to remedy this, starting straight away from a few ideas I had had for many years, though of course I have come up with something new almost every week. At present I have two instruments ready (exactly alike), with which absolute declination and its changes, the period of oscillation, etc. can be measured with a precision that leaves nothing to be desired, provided I have a more suitable place to work, with no iron nearby and all drafts kept out. I have neither of these advantages at the observatory or at home, though their effect must not be overestimated either; even as things stand, I think my measurements surpass all earlier ones by a \textls[120]{very} wide margin. But there is a very great harvest to bring in here, and since, if heaven grants me life and strength, I would not be averse to devoting a work of its own to these subjects, it will probably not go all that quickly. I have always hated rushing things out before they are ripe. Meanwhile I mean to make one application known at once, and the most important of all, in a lecture to the Society of Sciences: namely, how to determine the absolute intensity of terrestrial magne\HistoricalHead{80}{L}{PHYSICS. CORRESPONDENCE.}\SourceLeaf{85}tism. As I gradually perfected my instruments, I made quite a number of preliminary experiments, and the latest should already come very close to the truth, as far as that is possible where I am working. But just recently I added some new improvements, namely arrangements for making all the distance measurements with \textls[120]{microscopic} precision. Here too my friend \textsc{Weber} has been extremely helpful in sharing his resources with me.

I hope to write that lecture within a few months, and have already made a small start by writing an introduction that sets out the essentials of the underlying ideas in a more popular form. So far few people seem to have a clear idea of them. As you might be interested in reading the introduction, I had my draft copied (\textsc{Harding} was kind enough to do it), and I enclose the copy. Given what I have in mind for the paper this introduction belongs to, I need hardly say that I must consider what I am sending as intended \textls[120]{only} \textls[120]{for you}. If you feel inclined, my dear \textsc{Olbers}, to give the paper your attention and would like further explanation of one thing or another in it, it will give me the greatest pleasure to follow any suggestion you make. This time, a few more words about the precision of my instrument.

Absolute declination is measured with the greatest ease. Two seconds can be made unmistakably visible. Drafts can, to be sure, introduce much larger anomalies. The daily variation, especially in the morning hours when it is fastest, can be seen with certainty after only a few minutes.

In observing the period of oscillation of a needle, one can reach a precision that I myself would once have thought unbelievable. The times at which a period ends are never in error by \(\frac{1}{10}\) of a second, but always by only a few hundredths. I observe only small oscillations, that is, I start roughly where people used to stop, and yet my needle keeps swinging so that after 6 or 8 hours I can still observe the \HistoricalHead{81}{R}{GAUSS TO OLBERS.}\HistoricalFoot{XI1.}{11}\SourceLeaf{86}times with great certainty. If I have hung a new needle whose period of oscillation is not yet known, I observe just a few oscillations at the start and can then go off into town for a few hours without a worry; when I get back there can be no question of uncertainty about \textls[120]{how many} oscillations it has made in the meantime. I have even sometimes started somewhat larger oscillations at night, not, like Mr. \textsc{Quetelet}, of \(60^{0}\), but of \(10^{0}\), for example. I left the needle to its fate overnight, and when I got up the next morning I could say with certainty how many oscillations it had made in the meantime.

Nevertheless, the first method (p. 3) in the enclosure is \textls[120]{by far} the poorer of the two, because it takes much longer, and over that time the \textls[120]{variability} of terrestrial magnetism makes itself felt quite unmistakably. I have, to be sure, also made several experiments by the first method (which give nearly the same results), but for the ones that are to \textls[120]{count} I shall confine myself to the second method. You might be interested to see the results of my latest experiments, though these must still be treated as preliminary.

Taking as units:
\begin{list}{}{\setlength{\leftmargin}{2.6em}\setlength{\labelwidth}{1.4em}\setlength{\labelsep}{.6em}\setlength{\itemsep}{0pt}\setlength{\parsep}{0pt}\setlength{\topsep}{.2ex}}
\item[1)] the weight (i.e., the \textls[120]{mass}) called a milligram,
\item[2)] the millimeter,
\item[3)] the accelerating force for which twice the fall in one second of time is 1 millimeter (so that gravity in Göttingen is \(=9812\)),
\end{list}
\par\Needspace{9\baselineskip}\noindent the intensity of the horizontal component of terrestrial magnetism in Göttingen is
\begin{center}
according to experiments of 22–26 July with\\[.4ex]
\begin{tabular}{@{}r@{\quad}c@{\quad}l@{}}
Needle 1 & . . . . . & \(=1{,}7762\)\\
with needle A & . . . . . & \(=1.7780\)\\[-.5ex]
&\multicolumn{2}{r@{}}{\rule{8em}{.4pt}}\\[-.5ex]
&in the mean&\(1{,}7771\)\textsuperscript{*}),\\
\end{tabular}
\end{center}
\begingroup\GaussNewcommand{\thefootnote}{}
\footnotetext{\textsuperscript{*}) The number stays the same if one takes the gram and the meter as units instead.}\endgroup so each of the two individual results is not much more than a \(2000^{\text{th}}\) part \HistoricalHead{82}{L}{PHYSICS. CORRESPONDENCE.}\SourceLeaf{87}from it. The \textls[120]{change} in intensity over the course of a day is often 4 times as great.

An earlier experiment, made with nearly the same care, gave
\[
1{,}7650,
\]
\noindent 
but at another site, where the place itself can quite easily account for a difference of \(\frac{1}{2}\) percent, since there was no way to avoid iron anywhere. I will also soon try to determine the ratio of the intensity at the first site to that out in the open.

Still earlier experiments with other needles and in \textls[120]{other places}, in which some precautions\textsuperscript{*})\begingroup\GaussNewcommand{\thefootnote}{}
\footnotetext{\textsuperscript{*}) For example, on account of the torsion of the threads as well.}\endgroup had not yet been sufficiently attended to, gave
\begin{center}
\begin{tabular}{@{}r@{\quad}c@{\quad}l@{}}
on 21 May & . . . . . & \(1{,}788\)\\
24 May & . . . . . & \(1{,}777\)\\
4 June & . . . . . & \(1{,}779\).
\end{tabular}
\end{center}
\noindent\hspace*{\parindent}
I have a great many investigations still in mind, which will take a great deal of time: for example, on the effect of temperature on the needles, on the gradual loss of magnetic strength in needles that are magnetized as strongly as possible at the outset and then stored \textls[120]{some with, others without} keepers, on the behavior of other substances, in particular German silver, etc. In all this work the help of the excellent \textsc{Weber} will be invaluable to me. — Perhaps our government, if money is not too tight, may before long be willing to build a separate little house for magnetic work, with no iron in it at all. But I will not apply for one until all my preliminary work is properly \textls[120]{ripe}.

There is one more thing to recommend my arrangements. My two identical instruments, which suffice for \textls[120]{all} questions except inclination alone and give the precision described above, cost only 81 \HistoricalCurrencyLSeven together, including 6 steel bars, each weighing almost 1 {℔}; \textsc{Gambey} instruments for absolute declination, daily variation, and period of oscillation, though they do everything only very imperfectly, would perhaps cost nearly 20 times as much in all, \textls[120]{one of each}. I am next going to have \HistoricalHead{83}{R}{GAUSS TO ENCKE}\SourceLeaf{88a}some more bars made of English cast steel; as my experience shows, they not only take on stronger magnetism than needles made of cementation steel but hold on to it more tenaciously. . . . . . . . . . .
\par\endgroup
%% ---- begin parts/magnetic_letter8_088b_090a.tex (inlined; the line after its last line continues the line that input it)
\begingroup\par\Needspace{10\baselineskip}\SourceLeaf{88b}\HistoricalHead{83}{R}{GAUSS TO ENCKE}\HistoricalFoot{}{11\textsuperscript{*}}
\begin{center}[8.]\end{center}\nopagebreak[4]
\begin{center}\textsc{Gauss} to \textsc{Encke}.\quad Göttingen, 18 August 1832.\end{center}\nopagebreak[4]
\noindent . . . . . . . . . . . . . . . . . . . . .\par
\indent I have kept on working on magnetism since my last letter. My instruments, which I thought it necessary to have made in duplicate, have been improved in a great many respects, and there is really nothing left to wish for now but a place completely protected from nearby iron and drafts. My main concern is still absolute intensity, and I mean to say something in public about this part of the investigations first, probably in a lecture to the Society of Sciences. I may be able to finish writing it within a few months, having already made a small start. But I can say nothing definite about that. I hate all hasty publishing and always want to give out only what is ripe, and so it not infrequently happens that something which, \textls[120]{after} it has been settled, takes up only a few lines holds me up for weeks or months. But there is so much that is vague, empty, or illogical in the way the theory of magnetism has been presented up to now (even in \textsc{Biot}) that the subject has to be built up all over again from the ground. There is the \textls[120]{concept} of poles, for one. Then the glaring contradiction of first assuming that there is just as much north as south magnetism \textls[120]{in each particle} of a needle, and then always speaking as though there were only one kind of magnetism at one end of the needle, and only the other at the other end. This confusion in \textsc{Biot} tormented me for a long time at first last fall, when I began to work on these things. I could make no sense at all of \textls[120]{his} free magnetism. By bringing electricity into it, \textsc{Biot} only made matters more confused. I have, to be sure, \HistoricalHead{84}{L}{PHYSICS. CORRESPONDENCE.}\SourceLeaf{89}long been quite clear about these things, but they involve several new and highly interesting theorems that lie \textls[120]{very deep}. To \textls[120]{develop} them would go far, very far, beyond the limits of the memoir I have set myself for now, so \textls[120]{in this memoir} I shall have to confine myself to hinting at them in a few lines. But it has always been my principle, which I have conscientiously followed, to give such hints, which attentive readers will find in abundance in every one of my writings (see, for example, my \textit{Disquis. Arithmet.}, p. 593), only after I have settled the matter completely for myself. So you will see how the case mentioned above can often arise, when it takes months of reflection to be able to write a single line with a clear conscience. It can happen, and sometimes has happened, that because I work this way, other people later come independently to things I have had for many years and get them into print ahead of me. It may also mean that some things will one day perish altogether with me, and I know some of my friends wish I were less inclined to work in this spirit. But that will never happen; I simply cannot take any real pleasure in work with gaps in it, and work I take no pleasure in is nothing but torment to me. And let everyone work in \textls[120]{whatever} spirit suits them best. As for this particular case, though, I hope not too much will come up as I write to hold me up for long.

Once I have finished this first work, I am not averse to thinking about a more detailed work in German on all the observations to be made with my instruments. In it the instruments themselves would also be fully described, which in fact calls for a little book of its own and must be left out of that memoir, especially since it could not be done at all without drawings. Observations of this kind, incidentally, are among the most delightful I know. In that respect they surpass even astronomical observations, which they almost equal in precision; indeed, in some respects they even surpass them. In measuring angles, one can make \(2''\) unmistakably visible, and it is \HistoricalHead{85}{R}{GAUSS TO ENCKE.}\SourceLeaf{90a}chiefly drafts, which are hard to avoid altogether, that get in the way, so that one falls short of that accuracy, though making more observations can make up for it. In timing anything to do with oscillations, on the other hand, the precision is decidedly much greater than in observations with the transit instrument. It is always a matter of only hundredths of a second, never of tenths, with a little practice. I would find this precision unbelievable myself if I had not been seeing it every day for months. I think you would not regret making a trip to Göttingen to see it for yourself, now that it can be done in 40 hours. I need not tell you how much pleasure such a visit from you would give me. Hoping to have the pleasure of a few lines from you again soon, as ever,
\begin{flushright}
\begin{tabular}{c}
Your most devoted, in friendship,\\[.8ex]
C. F. \textsc{Gauss}.
\end{tabular}
\end{flushright}
\par\endgroup
%% ---- begin parts/magnetic_letter9_090b.tex (inlined; the line after its last line continues the line that input it)
\begingroup\par\Needspace{10\baselineskip}\SourceLeaf{90b}\HistoricalHead{85}{R}{GAUSS TO ENCKE.}
\begin{center}[9.]\end{center}\nopagebreak[4]
\begin{center}\textsc{Gauss} to \textsc{Encke}.\quad Göttingen, 20 August 1833.\end{center}\nopagebreak[4]
\noindent . . . . . . . . . . . . . . . . . . . . .\par
\indent Our large galvanic circuit (6000–7000 feet of wire) has been in place a long time now without any trouble, and we have often signaled whole short phrases to each other by telegraph with the greatest success. What was particularly remarkable, and at first surprising to me (although it could have been foreseen from the correct theory), was that no large plates or strong acids are needed at all; \textls[120]{one} plate each of copper and zinc, about the size of a Prussian thaler, and a disk of cloth moistened with \textls[120]{pure well water}, or even with \textls[120]{distilled} water, are quite sufficient, indeed still too strong for the present arrangements (which were not originally meant for \textls[120]{this} purpose). The largest plate (provided one uses \textls[120]{only one pair}) and strong acid would give only about twice the effect. . . . . .
\par\endgroup

%% ---- begin parts/magnetic_letter10_091_092a.tex (inlined; the line after its last line continues the line that input it)
\par\begingroup\par\Needspace{10\baselineskip}\SourceLeaf{91}\HistoricalHead{86}{L}{PHYSICS. CORRESPONDENCE.}
\begin{center}[10.]\end{center}\nopagebreak[4]
\begin{center}\textsc{Gauss} to \textsc{Encke}.\quad Göttingen, 21 March 1834.\end{center}\nopagebreak[4]
\noindent . . . . . . . . . . . . . . . . . . . . .\par
\indent Yesterday and today I turned my attention to hourly variations for the first time. For most of the 44 hours, readings were recorded every 10 minutes, but with each entry a mean of the readings at the 5 nearest whole minutes; for example, for \(8^{\mathrm{h}}\,50'\) observations were made at \(8^{\mathrm{h}}\,48'\,0''\), \(49'\,0''\), \(50'\,0''\), \(51'\,0''\), \(52'\,0''\) by a clock that shows mean time exactly. On the first day things followed the usual course, but last night from \(3^{\mathrm{h}}\) to \(8^{\mathrm{h}}\) there were large anomalies, and I am very curious to see how far they run parallel with other observations. The 5 of us have shared the watches, and at this moment, 21 March, \(11^{\mathrm{h}}\) at night, one observer is still at work. If Mr. \textsc{Höfer} were leaving a day later, I would send the copy along with him at once; as it is, it will be sent in to Mr. \textsc{Poggendorff} later.

A \textls[120]{preliminary} determination of the intensity in the last few days (several pieces of equipment for it have only recently been finished) gave \(1{,}769\), which falls between the earlier determinations.

There is something exceedingly pleasant about using large needles. The amplitude of oscillation decreases so slowly that it falls to half only after 2 or \(2\frac{1}{4}\) hours.

The scale measures a (whole) arc of \(7\frac{1}{2}\) degrees; if one starts, then, with oscillations small enough to stay within the scale, they are still large enough after 12 hours to be observed with certainty. If I hang a new needle whose period of oscillation is not yet known, observing half a dozen oscillations is enough to leave me in no doubt 4 or 5 hours later about how many oscillations have elapsed. The needle now hanging takes \(21''\), but it is not yet one of the strongest; the strongest would take about \(19''\).

A major difficulty is getting good mirrors. One made by \textsc{Repsold} proved \textls[120]{quite unusable}. We now have in place a mirror 50 mm high and 75 wide, which we obtained by cutting up and foil-backing \HistoricalHead{87}{R}{GAUSS TO ENCKE.}\SourceLeaf{92a}a \textsc{Troughton} glass roof. This one is quite good, but it is extraordinarily hard to make \textls[120]{good} mirrors of that size. An instrument maker in Braunschweig is working on the problem now. I shall try a couple of smaller ones tomorrow that he brought here as samples. \textsc{Repsold}'s, which, as I said, was a complete failure, was only 40 mm by 60 mm. We previously got some still smaller ones from Munich, \textls[120]{much} too small for my purpose, which are very good, but the difficulty increases with the size. . . . . . . . . . . . . . . . . . . . . .
\par\endgroup
%% ---- begin parts/magnetic_letter11_092b_097a.tex (inlined; the line after its last line continues the line that input it)
\begingroup\par\Needspace{10\baselineskip}\SourceLeaf{92b}\HistoricalHead{87}{R}{GAUSS TO ENCKE.}
\begin{center}[11.]\end{center}\nopagebreak[4]
\begin{center}\textsc{Gauss} to \textsc{Encke}.\quad Göttingen, 14 June 1834.\end{center}\nopagebreak[4]
\noindent\hspace*{\parindent}I still owe you, my dearest friend, my warmest thanks for kindly sending me the Berlin magnetic observations of 21 and 22 March. As you yourself have already noted, one can see in them a trace of the anomalies we observed here in the early hours of the second day, but at the same time one can also see the need for \textls[120]{much} shorter intervals if one is to see these anomalies and their parallel course at different places in full. I would gladly put the figures from the observations here at your disposal; but publishing them would probably be of interest only \textls[120]{if} much more detailed observations than those in Berlin were made at some third place.

On 4 and 5 May the observations here were made in much more detail than the first time, namely every 10 minutes throughout, and for at least half the time at still closer intervals, every 5 minutes, and when anything unusual happened, continuously from minute to minute. When observing at \(10'\) intervals, the records would accordingly look like this: \par\Needspace{14\baselineskip}\SourceLeaf{93}\HistoricalHead{88}{L}{PHYSICS. CORRESPONDENCE.}
\GaussNewcommand{\LTimePair}[6]{\begin{array}{@{}r@{\;}r@{\;}r@{}}#1&#2&#3\\#4&#5&#6\end{array}}
\begin{center}\small
\(\text{Scheme A.}\quad
\left.\begin{array}{@{}r@{\;}l@{\quad}l@{}}
\left.\LTimePair{8^{\mathrm{h}}}{57'}{49''}{}{58}{10}\right\}&\text{Mean}&\text{. . .}\quad\text{applies to }8^{\mathrm{h}}\,58'\\[.7ex]
\left.\LTimePair{}{58}{49}{}{59}{10}\right\}&\text{Mean}&\text{. . . . . .}\quad8\;59\\[.7ex]
\left.\LTimePair{}{59}{49}{9}{0}{10}\right\}&\text{Mean}&\text{. . . . . .}\quad9\;0\\[.7ex]
\left.\LTimePair{}{0}{49}{}{1}{10}\right\}&\text{Mean}&\text{. . . . . .}\quad9\;1\\[.7ex]
\left.\LTimePair{}{1}{49}{}{2}{10}\right\}&\text{Mean}&\text{. . . . . .}\quad9\;2\\[-.5ex]
\cline{1-1}
9\quad2\;49\quad&&\\
\text{etc. etc.}\quad&&
\end{array}\right\}\quad
\begin{gathered}\text{Mean of all}\\\text{taken for }9^{\mathrm{h}}\,0'\text{ as}\\\text{valid.}\end{gathered}\)
\end{center}
\par\Needspace{14\baselineskip}\noindent\hspace*{\parindent}
Where entries were spaced 5 minutes apart, observations were sometimes made at half-minute intervals, notably by Mr. \textsc{Listing} and Professor \textsc{Weber}. For example:
\begin{center}\small
\(\text{Scheme B.}\quad
\begin{array}{@{}r@{\quad}c@{\quad}r@{}}
\LTimePair{10^{\mathrm{h}}}{58'}{49''}{}{59}{10}&\text{. . . . . . . .}&10^{\mathrm{h}}\;59'\;0''\\[-.5ex]\cline{1-1}
\LTimePair{}{59}{19}{}{59}{40}&\text{. . . . . . . .}&10\;59\;30\\[-.5ex]\cline{1-1}
\LTimePair{}{59}{49}{11}{0}{10}&\text{. . . . . . . .}&11\;0\;0\\[-.5ex]\cline{1-1}
\LTimePair{}{0}{19}{}{0}{40}&\text{. . . . . . . .}&11\;0\;30\\[-.5ex]\cline{1-1}
\LTimePair{}{0}{49}{}{1}{10}&\text{. . . . . . . .}&11\;1\;0
\end{array}\)
\end{center}
\noindent 
I myself generally observed only at \(10'\) intervals according to A, and sometimes at \(5'\) intervals, partly according to A and partly according to B.

On those days, especially on the second (5 May), some remarkable anomalies appeared that hourly records would scarcely have given any idea of. I therefore find it very interesting that this time we have corresponding observations in almost as much detail. For Mr. \textsc{Sartorius} observed at Waltershausen with the help of two assistants, using an instrument that, though smaller, \HistoricalHead{89}{R}{GAUSS TO ENCKE.}\HistoricalFoot{XI1.}{12}\SourceLeaf{94}was similar to ours, and sent me the means at \(10'\) intervals, as worked out by Scheme A. The observation site, between Meiningen and Münnerstadt, lies a couple of minutes of time east of Göttingen.

In the first hours Mr. \textsc{Sartorius} neglected to check the reference mark again, and at \(10^{\mathrm{h}}\,40'\) he found, to his dismay, that it had shifted considerably. From then on he checked several times every hour and made an adjustment when necessary. The early observations must therefore be discarded; I have plotted them too, however, with a dotted line.

I am sure it will be a pleasant surprise to see the graph of the Göttingen and Waltershausen observations (the former in black, the latter in red), drawn to the same scale in the lower half of the enclosed sheet. One recognizes all the large, rapidly changing anomalies again, and even in most of the smaller ones one can see a distinct trace. Indeed, I think the agreement would probably be still more striking if the Waltershausen observations in the critical hours had also been made every 5 minutes instead of every 10 (when the smaller wiggles get smoothed out). I have asked Mr. \textsc{Sartorius} to send me the available results for each individual minute instead of the means he took from them, and I hope that a trace will then be found of the dip observed \textls[120]{here with the utmost certainty} on the morning of 5 May, \(8^{\mathrm{h}}\text{—}8^{\mathrm{h}}\,20'\). I will add only that the Göttingen figures were plotted \textls[120]{not} from means of 5 values at a time, but directly from the available \textls[120]{individual} minutes, first in a drawing at 5 times the scale and then scaled down by eye (into the corresponding squares).

For comparison I have now also plotted, in the upper half of the sheet, our observations of 21 and 22 March to the \textls[120]{same} scale, and underneath them the Berlin figures you sent me, though without joining the latter points with lines, which would have left too much room for arbitrary choices.

I believe that the facts I have cited make it quite indisputable \HistoricalHead{90}{L}{PHYSICS. CORRESPONDENCE.}\SourceLeaf{95}that not merely the larger excursions, but even the smaller fluctuations that change over short intervals, are \textls[120]{not} local, but are brought about by forces that act out to very great distances, and this makes it all the more interesting to observe simultaneously in many places. On 21 and 22 June we are to observe diligently here again, though I shall sorely miss Dr. \textsc{Weber} now that he has left. Mr. \textsc{Listing} will probably still be able to take part this time; another of my students has also been trying to get some practice. Court Councillor \textsc{Harding}, though, has neglected it too much so far for me to count on his help this time.

Our large galvanic circuit has been quite in order again for 6 weeks; \textsc{Schumacher} still got to see it work. It is quite easy to make a glass bell hung beside it ring, to knock over an object standing beside it on a somewhat narrow base, to set off an alarm, and the like. The multiplier has 200 turns, and the total length of wire in the circuit will be about 9000 Paris feet. Even so, the effect is still too strong for alphabetic telegraphy, even if one uses just one pair of plates about the size of 1 Prussian thaler and \textls[120]{pure well water}, which is astonishing at first but is quite as it should be.

I hope soon to be able to repeat the determination of the intensity very accurately. I just need a stretch of 4–5 days when I can give it my undivided attention, and unfortunately my time is very much broken up by all sorts of business.

The bars ordered from Uslar are all ready now, though they are not yet here and have not yet been hardened. The 8 large ones (25 {℔} each) are here, though, and have already been hardened and magnetized by stroking. Put together, they will make a fine tool for stroking.

Please share the graph with Mr. \textsc{von Humboldt}, with my most respectful compliments; I ask only that you excuse its not being pretty. I drew it at first only for my own use, but I thought you would be interested to \HistoricalHead{91}{R}{GAUSS TO ENCKE.}\HistoricalFoot{}{12\textsuperscript{*}}\SourceLeaf{96}see it, and there was no time to make a neat drawing. If you think it appropriate, you may also communicate as much of the contents of this letter as you like to the Royal Academy.

\textsc{Schumacher} tells me that \textsc{Ørsted} intends to come here too in the course of the summer, perhaps in the company of \textsc{Hansteen}. For the time being \textsc{Schumacher} has ordered an instrument here for himself like the smaller one (with a 1 {℔} needle); another of the \textls[120]{same} size as the large one here was finished for Leipzig a few days ago and has already been sent there. If I understood Mr. \textsc{Weber} correctly, one has also been ordered for Dresden.

I must add about the drawings that they were made throughout using only nominal time (clock time). In Göttingen that was mean time to within a couple of seconds; in Waltershausen the clock was about 1–2 minutes fast, which, together with the difference of meridians, would make a shift of about 3–4 minutes necessary to match the observations there with the Göttingen ones made at the same time. It seems to me that this can be recognized even in the drawing, at the more conspicuous places. I would venture to say that
\begin{list}{}{\setlength{\leftmargin}{\parindent}\setlength{\rightmargin}{0pt}\setlength{\topsep}{0pt}\setlength{\partopsep}{0pt}}
\item[] if observations in Waltershausen had been made with an instrument as sensitive as ours (in theirs 1 scale division or millimeter corresponds to \(52''\,5\), hence \(\frac{5}{2}\) times as much as here), and if the observations in the last 6 hours had been recorded minute by minute, one could have deduced the difference of meridians to within a \textls[120]{small fraction of a minute}, provided the forces at work pass through the space in question in an imperceptible time.
\end{list}
\noindent\hspace*{\parindent}Whether or not that assumption is true is, of course, still unknown; but I live in hope that if, perhaps before long, there are establishments like ours in Altona, Copenhagen, Christiania, Berlin, and Russia (perhaps in North America as well), we shall soon have a clear answer to this transcendently interesting question.

Keep a place in your friendly thoughts for
\begin{flushright}your faithfully devoted\end{flushright}
\noindent\hspace*{\parindent}Göttingen, 14 June 1834.\hfill C. F. \textsc{Gauss}.\hspace*{3em}
\par\Needspace{4\baselineskip}\SourceLeaf{97a}\HistoricalHead{92}{L}{PHYSICS. CORRESPONDENCE.}
\noindent\hspace*{\parindent}P. S. To make sure you do not misunderstand me, I must add one more remark. I do not expect at all that the Waltershausen observations, if they were as detailed as ours, would be an exact copy of them. On the contrary, it seems quite natural to me that the effects should flatten out more and more the farther one gets from the actual source (which in all probability we should look for far north of Göttingen). The future will shed light on that for us.
\par\endgroup
%% ---- begin parts/magnetic_letter12_097b_098a.tex (inlined; the line after its last line continues the line that input it)
\begingroup\par\Needspace{10\baselineskip}\SourceLeaf{97b}\HistoricalHead{92}{L}{PHYSICS. CORRESPONDENCE.}
\begin{center}[12.]\end{center}\nopagebreak[4]
\begin{center}\textsc{Gauss} to \textsc{Encke}.\quad Göttingen, 8 August 1834.\end{center}\nopagebreak[4]
\noindent\hspace*{\parindent}I am sending you, my dearest friend, the magnetic observations made here on the 6th and 7th of this month. They will speak for themselves, and you may make whatever use of them you like. Unfortunately I am still unwell, which kept me from taking a direct part this time. I confined myself to making an occasional short set of exactly simultaneous corresponding observations at the observatory with the 25-pound needle. These, like similar ones on earlier days, show a most remarkable agreement and prove that even the small jumps within a few minutes that often troubled us before are quite real, though only comparison in future with precise observations farther away will show whether the causes of these too are \textls[120]{very far} away. In any case, 5-minute intervals are by no means too short; if anything, they are still too long when the anomalies are strong or bubbling up. But without a very large staff it would hardly be practicable to make an entry every minute for 44 hours. Once precise instruments are more widely available, though, it might be useful to arrange from time to time for corresponding observations at very short intervals over a few hours. We have already sometimes made such records here simultaneously with both instruments, at 5 to 6 readings a minute. As a trial we even once compared the clocks \textls[120]{this way}, and it afterward turned out to have been right to within 12 seconds. I am inclined to think that the event on 7 August \HistoricalHead{93}{R}{GAUSS TO ENCKE.}\SourceLeaf{98a}at \(7\frac{3}{4}\) in the evening would allow the difference of longitude between Göttingen and other places to be determined much more accurately than by eclipses of the moon or of satellites. \textsc{Weber}'s records for \(7^{\mathrm{h}}\,40'\) consistently showed an increase of two scale divisions for each period of oscillation \((20'')\).

Everyone who took part here is now eager to see the corresponding observations, especially yours. The Leipzig instrument seems not yet to have been sufficiently protected from drafts on 22 June; I hope it was better protected this time. \textsc{Sartorius} and \textsc{Listing} will have observed in Munich. \mbox{. . . . . . . . . . . . . . . . . . . . .}
\par\endgroup
%% ---- begin parts/magnetic_letter13_098b_099a.tex (inlined; the line after its last line continues the line that input it)
\begingroup\par\Needspace{10\baselineskip}\SourceLeaf{98b}\HistoricalHead{93}{R}{GAUSS TO ENCKE.}
\begin{center}[13.]\end{center}\nopagebreak[4]
\begin{center}\textsc{Gauss} to \textsc{Encke}.\quad Göttingen, 14 September 1834.\end{center}\nopagebreak[4]
\noindent .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .
\par\noindent\hspace*{\parindent}My son and Dr. \textsc{Goldschmidt} have now made simultaneous observations several times in the observatory and the Magnetic Observatory, and they agree admirably, even down to the tenths of scale divisions. As a trial the clocks were once compared this way, and although there had been no larger anomalies of magnetic declination at all, the result, when checked afterward with the chronometer, turned out to be right to within a few seconds of time. So a new method of determining longitude.

We have already tried out some observations here in which a 4 {℔} bar was brought to the horizontal by placing a small weight at one end and then, after reversing the poles, at the other end. In other words, \textsc{Coulomb}'s method, applying the principle of using a mirror, scale, and telescope to tell when the bar is horizontal.

The telescope on the upper floor, the scale on the ceiling. A full description would go into too much detail for a letter and would require explaining several points that have to be taken into account. But the figure overleaf will give some idea. This experiment was not made with any intention of determining the inclination itself, since the room in the Physical Cabinet is quite unsuitable for that, with iron and other magnetic bars \HistoricalHead{94}{L}{PHYSICS. CORRESPONDENCE.}\SourceLeaf{99a}nearby, which is why I have not even calculated the result yet,
\par\noindent\begin{minipage}[t]{.29\linewidth}\vspace{0pt}\centering
\GaussFigure{e-014}{\begin{tikzpicture}[x=.002in,y=-.002in,line width=.7pt,line cap=round,line join=round]
\draw (35,210)--(675,218);
\draw (213,213)--(365,215)--(365,228)--(212,227)--cycle;
\fill (212,227)--(366,228)--(365,239)--(362,243)--(359,246)
 --(354,244)--(349,241)--(340,241)--(336,243)--(329,242)
 --(324,244)--(319,242)--(313,243)--(308,241)--(302,242)
 --(296,240)--(291,242)--(286,241)--(280,240)--(275,242)
 --(269,239)--(265,241)--(260,240)--(255,239)--(249,240)
 --(244,238)--(239,239)--(233,238)--(228,239)--(223,237)
 --(217,239)--(214,236)--cycle;
\draw (475,195)--(536,79)--(564,92)--(501,209)--cycle;
\draw (543,82)--(575,24)--(587,29)--(555,88);
\draw (482,227)--(477,241);
\draw (470,249)--(466,263);
\draw (458,269)--(452,283);
\draw (447,290)--(442,303);
\draw (437,310)--(430,324);
\draw (427,331)--(421,346);
\draw (417,350)--(413,362);
\draw (406,369)--(401,377);
\draw (239,531)--(90,806)--(139,806)--(270,531);
\draw (340,532)--(336,805)--(384,808)--(390,532);
\draw (454,532)--(576,809)--(625,810)--(480,533);
\draw (165,474)--(559,475)--(557,532)--(165,530)--cycle;
\draw (270,473)--(358,310)--(450,473);
\draw (297,470)--(360,335)--(425,469);
\draw (360,337)--(360,466);
\draw[fill=white] (306,467)--(418,470)--(418,491)--(308,489)--cycle;
\end{tikzpicture}}

\end{minipage}\hfill\begin{minipage}[t]{.67\linewidth}\vspace{0pt}
\noindent but only to test first how precisely the setting can be observed this way. The experiment turned out very satisfactorily; one will certainly be able to determine the distance between the two points where the weight is placed to within less than \(\frac{1}{1000}\). I am therefore convinced that the inclination can be determined more accurately by this method than with any dip circle, and in future we shall certainly carry out the operation in the Magnetic Observatory. If Mr. von \textsc{Humboldt} maintains that \textsc{Biot} found the method unusable,
\end{minipage}\par\noindent
I suspect that he has confused it with another method, for \textsc{Biot} himself already says in his Physik III, p. 35, that it is the most accurate of all. If, however, \textsc{Biot} did later express a different opinion, I would for now conclude nothing more from it than that he must be a poor observer. \mbox{.\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .}
\par\endgroup
%% ---- begin parts/magnetic_letter14_099b_100.tex (inlined; the line after its last line continues the line that input it)
\begingroup\par\Needspace{10\baselineskip}\SourceLeaf{99b}\HistoricalHead{94}{L}{PHYSICS. CORRESPONDENCE.}
\begin{center}[14.]\end{center}\nopagebreak[4]
\begin{center}\textsc{Gauss} to \textsc{Encke}.\quad Göttingen, 13 October 1834.\end{center}\nopagebreak[4]
\noindent .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .
\par\noindent\hspace*{\parindent}If you plot the 4 series, which is very quick on graph paper, you will notice that the course is the same at all four places, without any substantial disturbance. Still, one can see a few disturbances, very small though they are, and all the more interesting because their agreement at all four places is unmistakable once the difference of meridians is allowed for. Especially the little dip in the night, which occurred at about \(2^{\mathrm h}\,50'\) for Göttingen, \(2^{\mathrm h}\,52\frac{1}{2}'\) for Braunschweig, \(3^{\mathrm h}\,0'\) for Leipzig, and \(3^{\mathrm h}\,5'\) for Berlin; the simultaneous steep drop at \(11^{\mathrm h}\) on the first morning is striking too. Finally, what caught my attention was the \HistoricalHead{95}{R}{GAUSS TO ENCKE.}\SourceLeaf{100}excursion on the same morning at \(8^{\mathrm h}\,40'\) in the Magnetic Observatory. I happened to be making corresponding observations just then and got the same shape with astonishing exactness; the shape in Berlin is quite similar, while in Leipzig there is only a faint hint of it.

At \textsc{Weber}'s invitation my son observed during several hours they had agreed on, on 1 and 2 October; here we had better luck. Especially on 1 October, \(8\text{---}10^{\mathrm h}\) in the evening, there were exceptionally large anomalies, which matched exactly what I saw at the observatory. \textsc{Weber} will probably be back in the next few days and bring the Leipzig observations, which I am very curious to see.

The observations of 23 and 24 September show once again how necessary and important it is to observe at short intervals. But to make these observations for 44 hours, and 8 times a year, is altogether too tiring, especially at places that do not have many assistants. So it is probably best to set a different schedule for the future and drop the previous one altogether. In any case, the observations made with \textsc{Gambey} instruments and at long intervals can be considered rather useless for our purposes. I would think 24 hours and 6 times a year would be enough, and one could certainly expect interesting phenomena often enough, if not every time. In all our experience so far large anomalies occur more often at night; so as not to cut them in two, it would be best to observe from one noon to the next. This has the further advantage that the troublesome arrangements for lighting need be made only once. As soon as \textsc{Weber} is back, we will work out what needs to be done and let you know. Professor \textsc{Rosenberger} also wishes to take part in Halle, and will come here soon to learn how to observe.
\par\noindent .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .
\par\noindent\hspace*{\parindent}My 25-pound needle works considerably better still in a tightly closed box. I will soon make precise measurements to find the effect of temperature. I am now having a multiplier of 250–300 turns made for the large needle.  \mbox{.\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ \raisebox{.6ex}{.}}
\par\endgroup

%% ---- begin parts/magnetic_letter15_101_102a.tex (inlined; the line after its last line continues the line that input it)
\par\begingroup\par\Needspace{10\baselineskip}\SourceLeaf{101}\HistoricalHead{96}{L}{PHYSICS. CORRESPONDENCE.}
\begin{center}[15.]\end{center}\nopagebreak[4]
\begin{center}\textsc{Gauss} to \textsc{Gerling}.\quad Göttingen, 4 December 1834.\end{center}\nopagebreak[4]
\noindent .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .
\par\noindent\hspace*{\parindent}One of the earlier instruments from 1832 (one-pound needle) is now set up in the Physical Cabinet, along with the multiplier of 68 turns, 300 feet of wire. The instrument in the Magnetic Observatory has a multiplier of 200 turns, 1100 feet of wire. Since July I have had a \textls[120]{25-pound} needle suspended in the observatory, with which the observations agree admirably; for 6 weeks now this needle, too, has had its multiplier of 270 turns, 2700 feet of wire. All three instruments are connected in a single galvanic circuit; total length of wire, including the multipliers, 11000–12000 feet. The experiments with it open up a whole new field for getting results in precise quantitative terms. It has been confirmed many times already that the current's travel time is too short to measure; we compare the clocks by this means to within a small fraction of a second. The strength of the current is the same at every point, a most important result, though whether it holds \textls[120]{during rain} still has to be tested. What interests me most are the experiments on induction, for which we have a coil with 1026 turns of wire (which I may already have shown you last year). A change from
\par\nopagebreak\begin{center}%% ---- begin parts/magnetic_letter15_diagrams.tex (inlined; the line after its last line continues the line that input it)
\GaussFigure{e-015}{\begin{tikzpicture}[x=.0095in,y=-.0095in,line width=.65pt]
\draw (90,22)--(50,22)--(50,44)--(90,44) (110,22)--(158,22)--(158,44)--(110,44);
\draw (90,10) rectangle (110,58);
\draw (278,23) rectangle (386,45);
\draw (423,11) rectangle (443,60);
\draw (50,104) rectangle (158,126);
\draw (191,94) rectangle (210,142);
\draw (315,105)--(278,105)--(278,127)--(315,127) (335,105)--(386,105)--(386,127)--(335,127);
\draw (315,95) rectangle (335,143);
\foreach \a/\b in {90/10,423/11,191/94,315/95}{
  \begin{scope}[shift={(\a,\b)}]
  \clip (1,1) rectangle (19,47);
  \draw[line width=.3pt]
  (0,4)--(3,1) (6,4)--(9,1) (12,4)--(15,1) (18,4)--(21,1)
  (2,8)--(5,5) (8,8)--(11,5) (14,8)--(17,5)
  (0,12)--(3,9) (6,12)--(9,9) (12,12)--(15,9) (18,12)--(21,9)
  (2,16)--(5,13) (8,16)--(11,13) (14,16)--(17,13)
  (0,20)--(3,17) (6,20)--(9,17) (12,20)--(15,17) (18,20)--(21,17)
  (2,24)--(5,21) (8,24)--(11,21) (14,24)--(17,21)
  (0,28)--(3,25) (6,28)--(9,25) (12,28)--(15,25) (18,28)--(21,25)
  (2,32)--(5,29) (8,32)--(11,29) (14,32)--(17,29)
  (0,36)--(3,33) (6,36)--(9,33) (12,36)--(15,33) (18,36)--(21,33)
  (2,40)--(5,37) (8,40)--(11,37) (14,40)--(17,37)
  (0,44)--(3,41) (6,44)--(9,41) (12,44)--(15,41) (18,44)--(21,41)
  (2,48)--(5,45) (8,48)--(11,45) (14,48)--(17,45);
  \end{scope}}
\foreach \a/\b/\c in {86/5/A,115/5/B,49/51/S,160/51/N,421/5/A,447/5/B,278/51/S,390/51/N,49/133/S,161/133/N,190/149/B,213/149/A,277/134/S,389/134/N,313/150/B,339/150/A}
  \node[inner sep=0pt,font=\small\itshape] at (\a,\b) {\c};
\node[font=\small\itshape] at (220,36) {through};
\node[anchor=west,inner sep=0pt] at (-31,77) {then};
\node[font=\small\itshape] at (242,119) {up to};
\end{tikzpicture}}
\end{center}
\noindent 
which can be made in \(1''\) to \(2''\), sends a galvanic current into the circuit connected to the ends of the coil wire, which produces a movement of 11 scale divisions if it goes through the \textls[120]{entire} circuit; and since the commutator (alias gyrotrope) lets one use the reverse movement of the coil \textls[120]{for} \textls[120]{the same} current, one can soon move the \HistoricalHead{97}{R}{GAUSS TO GERLING AND OLBERS.}\SourceLeaf{102a}whole scale out of the field of view. On the instrument with the 4-pound needle in the Magnetic Observatory, the same maneuver has \(2\frac{1}{2}\) times as much effect. The experiments I am now working on are all the more interesting because they can give very precise results, which purely galvanic experiments can do only under certain conditions, because the electromotive force and the resistance vary. Still, in those experiments too I have already found exceedingly interesting results. A commutator of a different design has now been ordered from \textsc{Meierstein} and will be ready shortly. With this and some other changes I hope to make \textls[120]{two complete} changes within a single second and thus determine the figures in question with the utmost precision.
\par\noindent .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .
\par\endgroup
%% ---- begin parts/magnetic_letter16_102b_105a.tex (inlined; the line after its last line continues the line that input it)
\begingroup\par\Needspace{10\baselineskip}\SourceLeaf{102b}\HistoricalHead{97}{R}{GAUSS TO GERLING AND OLBERS.}\HistoricalFoot{XI1.}{13}
\begin{center}[16.]\end{center}\nopagebreak[4]
\begin{center}\textsc{Gauss} to \textsc{Olbers}.\quad [Göttingen, February 1835].\end{center}\nopagebreak[4]
\begin{center}\begin{minipage}{.88\linewidth}\centering\hrule\vspace{3pt}
\small [\textsc{Wilhelm Olbers}, Sein Leben und seine Werke, II, 2, p. 617.]
\par\vspace{3pt}\hrule\end{minipage}\end{center}\nopagebreak[4]
\noindent\hspace*{\parindent}.\ .\ .\ .\ .\ .\ . I may soon give a note in the G. A. on what has been added here since July 1834. The 25-pound needle in the observatory, with its multiplier of 270 turns in 2700 feet of wire, is part of the large circuit extending as far as the Physical Cabinet, in which the current has to travel through a length of wire of nearly \(\frac{1}{2}\) German mile. It offers opportunities for many interesting experiments that will keep us busy for a long time yet, and could give us scope for work on a still larger scale if funds were not so limited! But one experiment is among the finest ever made in this field, and will probably surprise most natural scientists very much, though I came upon it not by chance but by premeditation, and was certain it would succeed before I made it. It is this:

If the 25 {℔} needle is set making substantial oscillations, say as large as the box allows, about \(27^0\), the needles in the \HistoricalHead{98}{L}{PHYSICS. CORRESPONDENCE.}\SourceLeaf{103}Magnetic Observatory and in the Physical Cabinet can be perfectly still and remain so if the circuit is not closed or one of the needles is cut off from it. But if the circuit is already closed or is then closed, so that it includes the multipliers in the Magnetic Observatory and the Physical Cabinet, these two needles at once begin oscillating along with the large one. But the most remarkable thing is the kind of oscillations they make. The natural periods of oscillation of the needles are
\begin{center}\begin{tabular}{r@{\ }l@{\ }r}
25 {℔}&in the observatory\quad .\quad .\quad .\quad .\quad .\quad .\quad .\quad .&\(42''{,}3\)\\
4 {℔}&in the m[agnetic] O[bservatory]\ .\quad .\quad .&\(20{,}5\)\\
1 {℔}&in the ph[ysical] C[abinet]\quad .\quad .\quad .\quad .&\(13{,}8\)
\end{tabular}\end{center}
\noindent 
so that, for example, for the needle in the Magnetic Observatory the reading on the scale at any instant \(t\) is expressed by the formula
\[
A+R\cos\left(\tfrac{t-T}{20''{,}5}\cdot180^0\right),
\]
\noindent 
where \(A\) is the position of the needle at rest, \(R\) half the extent of the oscillation, which is in itself arbitrary, and \(T\) an epoch at which the position of the needle was at its maximum. But when the sympathetic oscillations set in, these are, generally speaking, always mixed: one natural oscillation of arbitrary magnitude and one induced oscillation of definite magnitude. For example, under the assumptions above, we have the formula
\[
A+R\cos\left(\tfrac{t-T}{20''{,}5}\cdot180^0\right)+r\cos\left(\tfrac{t-T'}{42''{,}3}\cdot180^0\right).
\]
\par\noindent\hspace*{\parindent}
This \(r\) is proportional to the arc of oscillation of the large needle and, when that arc is greatest, is about \(=20\) scale divisions. Almost more remarkable is the fact, foreseen a priori and borne out to perfection in the experiment, that the induced oscillations, which have the same period as the inducing ones, do not begin at the same instant as those, but begin half a period of oscillation (the angular argument \(90^0\)) apart. The figures when plotted look quite lovely, and I can make \(R\), or the natural oscillation, imperceptible at will. The needle is then forced to make only an oscillation that is not natural to it; as soon as the circuit is opened, the needle immediately goes back to its natural oscillation alone.
\par\Needspace{4\baselineskip}\SourceLeaf{104}\HistoricalHead{99}{R}{GAUSS TO OLBERS.}\HistoricalFoot{}{13\textsuperscript{*}}
\noindent\hspace*{\parindent}Very similar phenomena in the Physical Cabinet, except that the relative magnitudes involved make \(r\) smaller than in the Magnetic Observatory.

Most remarkable of all, however, is the case, likewise foreseen exactly, in which the circuit has a second needle whose natural period of oscillation is the same as the large needle's. I had not been able to bring this about at once, but now it too has been done, with exactly the expected success. In the Physical Cabinet the needle was made astatic, as it is called; that is, two needles were joined with their poles opposed, one being just a little stronger than the other. On this pair
\par\noindent\begin{minipage}[t]{.78\linewidth}
terrestrial magnetism acts less strongly, hence the longer period of oscillation, while the multiplier acts not just as strongly as before but nearly 50 percent more strongly. In this way the period of oscillation of this double needle was also brought to exactly \(42''{,}3\). The result is that the moment the circuit is closed, the 25 {℔} needle being already in oscillation, the one in the Physical Cabinet at once begins as well
\end{minipage}\hfill
\begin{minipage}[t]{.19\linewidth}\vspace{0pt}\centering
\GaussFigure{e-016}{\begin{tikzpicture}[x=.0065in,y=-.0065in,line width=.65pt]
\draw (69,0)--(69,65);
\draw (12,65) rectangle (125,85);
\draw (65,85)--(65,138) (69,85)--(69,138);
\draw (12,138) rectangle (125,158);
\node[font=\small\itshape,inner sep=0pt] at (16,45) {N};
\node[font=\small\itshape,inner sep=0pt] at (122,45) {S};
\node[font=\small\itshape,inner sep=0pt] at (12,175) {S};
\node[font=\small\itshape,inner sep=0pt] at (124,175) {N};
\end{tikzpicture}}\end{minipage}
\par\noindent 
to oscillate, and these oscillations, modest at first, kept growing in size, so that after \(\frac{1}{2}\) hour they had grown to 300. Here, though, the elongations are \textls[120]{simultaneous} with those of the large needle, though, depending on the circumstances, either of the same sign (i.e., maximum with maximum) or of opposite signs (maximum with minimum). The whole phenomenon is a kind of reflection of what happens in the solar system, namely the periodic perturbations in the first case and the secular perturbations in the second. But these have the advantage that, whereas with the planetary perturbations we are mere idle spectators, here we can ourselves produce at will effects that can be measured \textls[120]{just as precisely} or in some respects \textls[120]{much more precisely still}. The precision in all these things is admirable. For instance, with maneuvers of this kind we can compare the clocks in the observatory, the Magnetic Observatory, and the Physical Cabinet at any moment to within \(0''{,}1\), and I am quite convinced that we could just as reliably compare the clocks in Göttingen and Bremen directly in the same way without an intermediate station, if only someone would put up the money to run a circuit of copper wire \(\frac{1}{2}\) of a finger thick from Göttingen \HistoricalHead{100}{L}{PHYSICS. CORRESPONDENCE.}\SourceLeaf{105a}to Bremen. Perhaps in the future I can use railroad tracks for similar purposes.

I must add that, strictly speaking, the oscillations of the second or third needle must likewise produce oscillations in the other two; but I have found by calculation that they are \textls[120]{imperceptible}, as the experiments also confirm. For the time being, that is, until others get hold of needles comparable in strength to my 25 {℔} needle, or stronger ones, this interesting experiment in sympathetic oscillations at a great distance cannot be repeated elsewhere. A couple of such 25 {℔} needles are going to Copenhagen, by the way. For now 12 or 14 are staying here. One needs a fairly large number to bring them to their full strength by repeatedly using them to strengthen one another. \mbox{.\ .\ .\ .\ .\ .\ .\ .}
\par\endgroup
%% ---- begin parts/magnetic_letter17_105b_106a.tex (inlined; the line after its last line continues the line that input it)
\begingroup\par\Needspace{14\baselineskip}\SourceLeaf{105b}\HistoricalHead{100}{L}{PHYSICS. CORRESPONDENCE.}
%% ---- begin parts/letter17_currency_symbol.tex (inlined; the line after its last line continues the line that input it)
\GaussNewcommand{\HistoricalCurrencyLSeventeen}{%
\GaussFigure{e-017}{
}%
}

\par\Needspace{7\baselineskip}\begin{center}[17.]\end{center}\nopagebreak[4]
\begin{center}\textsc{Gauss} to \textsc{Schumacher}.\quad Göttingen, 6 August 1835.\end{center}\nopagebreak[4]
\begin{center}\begin{minipage}{.82\linewidth}\centering\hrule\vspace{3pt}
\small [Briefwechsel zwischen \textsc{Gauss} und \textsc{Schumacher} II, p. 411.]
\par\vspace{3pt}\hrule\end{minipage}\end{center}\nopagebreak[4]
\noindent .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\par
\indent But if I may tell you in confidence what gives me the most satisfaction in my work, it is much more my \textls[120]{theoretical} conquests in the field of electromagnetism than those in \textls[120]{pure} magnetism. In circumstances different from mine, one could probably develop practical applications from them that would matter to the Society of Sciences as well and look splendid in the eyes of the multitude. With an annual budget of 150 \HistoricalCurrencyLSeventeen for the observatory and the magnetic observatory together (this in the strictest confidence, just for you), one cannot, of course, carry out experiments on a truly grand scale. But if thousands of thalers could be spent on it, I believe that electromagnetic telegraphy, for example, could be brought to a degree of perfection and to a scale that the imagination almost recoils from. The Emperor of Russia could send his orders from St. Petersburg to Odessa, perhaps even to Kyakhta, in the same minute and without an intermediate station, if only a copper wire of the proper thickness \HistoricalHead{101}{R}{GAUSS TO SCHUMACHER AND GERLING.}\SourceLeaf{106a}(to be determined \textls[120]{exactly} in advance) were run there \textls[120]{securely}, and there were powerful apparatus and well-trained people at both ends. I do not think it impossible to devise machinery that would play out a dispatch almost as mechanically as a carillon plays a piece of music once it has been set on a cylinder. But of course many costly experiments would first have to be made before such machinery could gradually be brought to perfection, experiments that would serve no purpose, to be sure, in the Kingdom of Hanover, for example. To have such a circuit extend in \textls[120]{one} span as far as the \textls[120]{antipodes}, 100 million thalers' worth of copper wire would be amply sufficient; for half the distance, only \(\frac{1}{4}\) as much, and so in proportion to the \textls[120]{square} of the distance. Compare a hint I gave in my paper.

You can judge how easy it is to learn at least the first ABCs from the fact that the other day my daughter read several letters correctly straight away without any instruction at all.

A few weeks ago I hit upon an entirely new way of giving the signals by induction, which has proved excellent in practice, though quite different apparatus and properly trained people will be needed to bring it to the highest perfection. Only after trials have been made on a large scale under \textls[120]{such} conditions will we be able to judge how fast it can be operated. But I believe it will be possible to signal 5–6 letters a minute, so that only the length of the dispatch will matter, not the distance at all. \mbox{.\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .}
\par\endgroup
%% ---- begin parts/magnetic_letter18_106b_107a.tex (inlined; the line after its last line continues the line that input it)
\begingroup\par\Needspace{10\baselineskip}\SourceLeaf{106b}\HistoricalHead{101}{R}{GAUSS TO SCHUMACHER AND GERLING.}
\begin{center}[18.]\end{center}\nopagebreak[4]
\begin{center}\textsc{Gauss} to \textsc{Gerling}.\quad Göttingen, 26 August 1835.\end{center}\nopagebreak[4]
\noindent .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\par
\indent As for magnetogalvanic telegraphy, a few weeks ago I hit upon an entirely new way of using induction for it, \HistoricalHead{102}{L}{PHYSICS. CORRESPONDENCE.}\SourceLeaf{107a}which works remarkably neatly in practice. As experience has shown, 6 to 8 letters can be transmitted in a minute. If, however, telegraphy of this kind were to be used in earnest for civil purposes and as a permanent state institution, it would be better to run several wires, say 7, between the two places instead of \textls[120]{two} (one circuit). The cost of the metal would of course rise in the same proportion, but it would then be easy to arrange things so that, first, transmission would be much faster still and, second, what may be more important, quite ordinary people could handle the day-to-day operation. I am convinced that in this way electromagnetic telegraphy could be carried on quite as fast as optical telegraphy, if not faster, and at \textls[120]{much} lower cost, since with the former one can certainly allow intervals of 20 German miles and more; third, it would offer other advantages that optical telegraphy lacks, such as independence of weather and time of day, the fact that no one would even notice that messages were being exchanged, etc. \mbox{.\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .}

And since science itself really has no stake in undertakings of this kind, it seems right to me that, though ready to lend its good offices, it should not press them on anyone but wait until they are sought. \mbox{.\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .}
\par\endgroup
%% ---- begin parts/magnetic_letter19_107b_110.tex (inlined; the line after its last line continues the line that input it)
\begingroup\par\Needspace{10\baselineskip}\SourceLeaf{107b}\HistoricalHead{102}{L}{PHYSICS. CORRESPONDENCE.}
\begin{center}[19.]\end{center}\nopagebreak[4]
\begin{center}\textsc{Gauss} to \textsc{Encke}.\end{center}\nopagebreak[4]
\noindent .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\par
\indent I am not averse to writing something in the future, say \textit{Zum Gebrauch des Magnetometers}, which, without going deeply into theory, would give all the guidance needed by the amateur and the more discerning observer. Perhaps a series of letters would be the most fitting form. I cannot deny, of course, that this sort of writing for the public is not exactly to my liking; I see it rather as a sacrifice that only its usefulness could move me to make, especially since, to judge by my first attempt of the kind, which I made in \textsc{Schumacher}'s Jahrbuch\HistoricalHead{103}{R}{GAUSS TO ENCKE.}\SourceLeaf{108}, it takes me much more time than you might think from looking at it. I will wait and see first whether our public knows how to appreciate such sacrifices.

\textls[120]{Two} other closely related works are more to my taste, and I have already written some of each. One is on general theorems concerning forces that act in inverse proportion to the square of the distance, and would include, among other things, a proof of the theorem (\textit{Intensitas etc.} p. [7]); the other is on the fundamental laws of galvanic currents and induction and their reduction to absolute measures. Neither, though, is a piece of work one can just shake out of one's sleeve. I could name a fourth work as well, namely the general theory of terrestrial magnetism, which I would undertake to carry out if the facts were available in sufficient abundance and in the \textls[120]{necessary form}. But this form must be quite different from the usual one, in which the three elements are taken as follows: declination, inclination, and \textls[120]{total intensity}. That form is quite useless for my purpose. I would undertake the work, though, if only we also had an intensity map showing the \textls[120]{horizontal intensity} alone, although even then some recasting would be needed first. \textsc{Hansteen} had led me to hope that he would supply me with the three maps in the form I wanted, but he seems to have forgotten his promise.

Some years ago I had already devised a special method of determining the inclination that calls for a needle with a fine axle a little off its center of gravity, and in which only periods of oscillation are observed. A very rough trial I made at the time already showed the \HistoricalHead{104}{L}{PHYSIK. BRIEFWECHSEL.}\SourceLeaf{109}practicability of the method, but Mr. \textsc{Sartorius} and Mr. \textsc{Listing} tried it quite successfully in Naples with a better-made instrument, so that I am inclined to think it the most accurate method of all. Their result is not final yet, though, as they have not yet determined one element of the needle precisely, which they are leaving until they return. They also determined the absolute declination and intensity with great care; the first attempt after Göttingen. \textsc{Svanberg} will probably make the third, unless you get there first.

Here in Göttingen, too, we have tried a number of new things over the past year. We have sent frictional electricity through the whole circuit from the Physical Cabinet to the observatory, measured its magnetic effect, and found that with certain precautions little is lost on the way. We have often carried on magnetic telegraphy by induction impulses at a rate of 7 or more letters a minute. You will already have seen from the paper cited above [Werke V, p. 340] that the earlier inductor of 1050 turns has been replaced by one of 3537. In September we first got physiological effects with it; Mr. \textsc{Poggendorf} may have told you about them, since he happened to be present at the very first experiments and took part himself. But what I found only later strikes me as very curious, namely that if you pick up the current with your lips, that is, let it enter at one lip and leave at the other, you can tell the direction of the current with certainty every time. For you always feel it \textls[120]{only} at the lip where the negative current enters, if the current is not too strong, or at any rate much more strongly there if it is. This experiment, which we have made hundreds of times and even used for telegraphing as a joke, never fails.

A couple of months ago, though, I had the inductor made almost twice as strong again, so that it has close to 7000 turns. The physiological effects are much stronger with this one; the current can be felt very distinctly even when it passes through the \textls[120]{hands}, only slightly moistened, which was not possible with the weaker inductor. But the most remarkable thing of all \HistoricalHead{105}{R}{GAUSS TO ENCKE.}\HistoricalFoot{XI1.}{14}\SourceLeaf{110}seems to be that (for about 8–10 days now) I have been able to produce sparks, and that these sparks differ in color depending on the direction of the current. I let the sparks jump from a fine needle to a \textls[120]{solid} metal surface (not mercury); the positive current gives a light yellow spark with a tinge of \textls[120]{green}, the negative a \textls[120]{violet} spark or sometimes a \textls[120]{reddish} yellow one. Several times the latter has melted the tip of the needle. The gap, though, must be very small, probably less than \(\frac{1}{1000}\) inch, and to set it I use a very fine screw (about 80 threads to the inch). So far the experiment has not worked with another, much coarser screw. The sparks occur even when the current goes through the \textls[120]{whole} circuit, now almost a German mile long. A great many highly interesting experiments can be built on this, especially once I have made my setup a little handier.

My warm congratulations on the completion of your observatory. Having such abundant resources must give you great pleasure.

Ever with unwavering friendship
\begin{flushright}yours\par\medskip C. F. \textsc{Gauss}.\end{flushright}
\par\indent Göttingen, January 1836.
\par
\indent I would be most grateful if you would give my very best regards to Mr. von \textsc{Humboldt}, who has probably returned to Berlin by now. In the last few days we have also begun to work with thermogalvanic currents. With a simple device we can send them through the whole circuit, 1 German mile long, so that from the observatory, for example, we can set all 4 magnetometers (two now with 25-pound bars, since \textsc{Weber} has hung one up too) in quite considerable motion. These currents are no different in nature from those produced in other ways.
\par\endgroup

%% ---- begin parts/magnetic_letters20_21_111.tex (inlined; the line after its last line continues the line that input it)
\par\begingroup\par\Needspace{10\baselineskip}\SourceLeaf{111}\HistoricalHead{106}{L}{PHYSICS. CORRESPONDENCE.}
\begin{center}[20.]\end{center}\nopagebreak[4]
\begin{center}\textsc{Gauss} to \textsc{Schumacher}.\quad Göttingen, 17 January 1836.\end{center}\nopagebreak[4]
\begin{center}\begin{minipage}{.82\linewidth}\centering\hrule\vspace{3pt}
\small [Briefwechsel zwischen \textsc{Gauss} und \textsc{Schumacher} II, p. 435.]
\par\vspace{3pt}\hrule\end{minipage}\end{center}\nopagebreak[4]
\noindent .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\par
\indent Since the beginning of this year I have brought another fine province in the rich domain of electromagnetism under the sway of our apparatus, namely thermogalvanic excitation. With a special device, a simple one, I can produce \textls[120]{these} currents too at such strength that from the observatory I can set a 24-pound needle in the Physical Cabinet in vigorous motion. I think this will be a highly important means of making the most interesting and delicate experiments in the physical theory of heat. — I have set myself some other experiments along these lines for the near future. \mbox{.\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .}

\par\medskip\Needspace{10\baselineskip}
\begin{center}[21.]\end{center}\nopagebreak[4]
\begin{center}\textsc{Gauss} to \textsc{Olbers}.\quad Göttingen, 1 March 1836.\end{center}\nopagebreak[4]
\begin{center}\begin{minipage}{.88\linewidth}\centering\hrule\vspace{3pt}
\small [\textsc{Wilhelm Olbers}, Sein Leben und seine Werke II, 2, p. 633.]
\par\vspace{3pt}\hrule\end{minipage}\end{center}\nopagebreak[4]
\noindent .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\par
\indent Since January I have also taken up some experiments on what is called thermomagnetism, or, more properly, thermogalvanism; we have set up new apparatus that can increase the effect to an extraordinary degree. This might have very important applications in pyrometry (blast furnaces, porcelain kilns, melting furnaces, etc.). My own experiments, of course, are always confined to a small scale, with the paltry means at my disposal. \mbox{.\ .\ .\ .\ .\ .\ .\ .\ .\ .}
\par\endgroup

%% ---- begin parts/magnetic_letter22_112_114a.tex (inlined; the line after its last line continues the line that input it)
\par\begingroup\par\Needspace{10\baselineskip}\SourceLeaf{112}\HistoricalHead{107}{R}{GAUSS TO OLBERS.}\HistoricalFoot{}{14\textsuperscript{*}}
\begin{center}[22.]\end{center}\nopagebreak[4]
\begin{center}\textsc{Gauss} to \textsc{Olbers}.\quad Göttingen, 18 March 1836.\end{center}\nopagebreak[4]
\begin{center}\begin{minipage}{.88\linewidth}\centering\hrule\vspace{3pt}
\small [\textsc{Wilhelm Olbers}, Sein Leben und seine Werke II, 2, p. 635.]
\par\vspace{3pt}\hrule\end{minipage}\end{center}\nopagebreak[4]
\noindent .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\par
\indent My warm thanks for the help you have given my son on his journey through your letters of recommendation. — I am listening with some anxiety to the storm that has been raging here without a break all week.

Our magnetic observations sometimes give us a chance to see how far such storms extend. It was storming very hard here during the last observation session, 30/31 January; from \textls[120]{all} the places that have sent in corresponding observations (The Hague, Leipzig, Marburg, Munich, Milan, Catania), we hear at the same time complaints of the violent storm that interfered with the observations.

Even so, this has been the most remarkable of all the sessions we have had so far. There were several large, rapid movements, but the agreement among all the places is striking not just in these but in the smaller movements too. Only here again, the farther south, the smaller the movements, and their size falls off in a \textls[120]{much} greater ratio than the horizontal intensity increases (cf. A. N. No. 276, p. 186, at the very bottom). So it seems that we should almost always look for the centers of magnetic storms chiefly in the far north. But to locate them in individual cases our association must first spread \textls[120]{much farther} than it has so far, and even then the work will by no means be easy, for a reason I hope I can make clear to you without difficulty. Plenty of evidence already suggests that in one day there are almost countless magnetic storms or eruptions, which may be in \textls[120]{very different places}. Suppose, for example, that there were just one eruption near Iceland, which in Göttingen would give roughly \HistoricalHead{108}{L}{PHYSICS. CORRESPONDENCE.}\HistoricalFoot{}{}\SourceLeaf{113}this figure for the motion of the magnetic needle, and in Sicily
\par\noindent\begin{minipage}[t]{.19\linewidth}\vspace{0pt}\centering
\GaussFigure{e-018}{\begin{tikzpicture}[x=.0075in,y=.0075in,line cap=round,line join=round]
\draw[line width=1pt] (0,0) .. controls (20,5) and (45,22) .. (59,47)
.. controls (70,65) and (78,102) .. (87,103)
.. controls (92,104) and (96,97) .. (96,92)
.. controls (96,64) and (94,33) .. (105,15)
.. controls (116,-3) and (126,-1) .. (143,1);
\end{tikzpicture}}
\end{minipage}
\hfill\begin{minipage}[t]{.78\linewidth}\vspace{0pt}
a very similar one, only much smaller. Suppose there is a similar eruption over (or under\textsuperscript{*)}) Arabia half an hour later. On its own it too will produce a similar figure, but the larger one for Sicily and the smaller one for Göttingen. Depending
\end{minipage}\par\noindent
on the ratio of the strengths of the two eruptions, the resulting shapes of the combined phenomena can differ greatly, and, as a little thought makes clear, the times of the maxima and minima can also differ greatly from place to place. There have already been many cases that quite naturally lead one to suppose that this is what happened. See, for example, the hour 15\textsuperscript{h}–16\textsuperscript{h} in the drawing in issue 276 of Astronomische Nachrichten. \begingroup\GaussNewcommand{\thefootnote}{}\footnotetext{*) For we still know nothing at all \textls[120]{about that}, and where there is no ground to stand on, I hate all hypothesizing.}
\endgroup But clearly it will take \textls[120]{very many, very widely separated, very reliable and precise} observations to resolve such mixed effects into their separate components. For these reasons it is indeed very desirable that the instruments and the knowledge of how to use them should spread widely; but above all, that there should be a sound, thorough understanding of what can be done with them compared with the instruments previously in use, with which, I think, even speaking of \textls[120]{such} problems would have been out of the question.

The association, meanwhile, is already spreading farther and farther. \textsc{Meierstein} has supplied instruments to Halle, Freiberg, Vienna, and Bonn (where they are not yet in use, to be sure), to The Hague and Munich, where the observations are excellent, and to Uppsala, where they are to begin shortly. He is making instruments for Greenwich and Dublin. Bars have been sent from here to Breslau. \textsc{Breithaupt} in Kassel is supplying an instrument to Krakow, etc.

Berlin is the only place where we are making no headway.

The observations from the last session will probably be lithographed as well. The difficulty, though, is how to cover the \textls[120]{costs} of regular \HistoricalHead{109}{R}{GAUSS TO OLBERS AND SCHUMACHER.}\SourceLeaf{114}lithography in the future. \textsc{Weber} thought it might be done by the participants and friends joining together; the expense for any one person would then not be all that great, and each could have half a dozen prints in return. But I doubt whether this can be done, for of course Professor \textsc{Weber} cannot take on sending them out and collecting the money. It would have to be arranged through an art dealer or bookseller, say, which will hardly be possible here in Göttingen, especially since the business would simply be too small, scattered as it is.

I have suggested instead that Professor \textsc{Weber} start a general physics journal of our own in Göttingen, which, besides being useful in many other ways, would be a convenient place to keep the magnetic observations. But I do not yet know whether his great modesty will let him undertake such a thing. There is of course nothing I can do for it myself except contribute a little something now and then. For my whole way of working runs in just the opposite direction; my work is not meant to \textls[120]{fill space}, and a couple of sheets take years of preparation. Besides, there is no greater torment for me than \textls[120]{having} to finish a piece of work by a set time.\quad .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .
\par\endgroup
%% ---- begin parts/magnetic_letter23_114b_115a.tex (inlined; the line after its last line continues the line that input it)
\begingroup\par\Needspace{4\baselineskip}\SourceLeaf{114b}\HistoricalHead{109}{R}{GAUSS TO OLBERS AND SCHUMACHER.}
%% ---- begin parts/letters23_26_currency_symbols.tex (inlined; the line after its last line continues the line that input it)
\GaussNewcommand{\HistoricalCurrencyTwentyThreeA}{%
\GaussFigure{e-019}{
}

\par\Needspace{7\baselineskip}\begin{center}[23.]\end{center}\nopagebreak[4]
\begin{center}\textsc{Gauss} to \textsc{Schumacher}.\quad Göttingen, 24 June 1836.\end{center}\nopagebreak[4]
\begin{center}\begin{minipage}{.82\linewidth}\centering\hrule\vspace{3pt}
\small [Briefwechsel zwischen \textsc{Gauss} und \textsc{Schumacher} III, p. 73.]
\par\vspace{3pt}\hrule\end{minipage}\end{center}\nopagebreak[4]
\noindent .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\par
\indent \textsc{Steinheil} is now running a wire from Munich to Bogenhausen (as a trial for extending magnetic telegraphy farther in the future), and in the process he has already made an interesting observation — due, I suspect, to atmospheric electricity, which can thus be made to show up very strongly on the magnetometers.
\par\Needspace{4\baselineskip}\SourceLeaf{115}\HistoricalHead{110}{L}{PHYSICS. CORRESPONDENCE.}
\indent Reportedly, 8000 \HistoricalCurrencyTwentyThreeA have been set aside for magnetic telegraphy between Leipzig and Dresden, specifically 2000 \HistoricalCurrencyTwentyThreeB to begin with for the stretch of railway from Leipzig to Wurzen. I hear this from \textsc{Weber}, but I am not sure whether the news can be made public yet.
\begin{flushright}Ever yours\hspace*{.18\linewidth}\\[6pt]
 C. F. G.\hspace*{.12\linewidth}\end{flushright}
\par\endgroup
%% ---- begin parts/magnetic_letters24_25_115b_116a.tex (inlined; the line after its last line continues the line that input it)
\begingroup\par\Needspace{10\baselineskip}\SourceLeaf{115b}\HistoricalHead{110}{L}{PHYSICS. CORRESPONDENCE.}
\begin{center}[24.]\end{center}\nopagebreak[4]
\begin{center}\textsc{Gauss} to \textsc{Olbers}.\quad Göttingen, 23 July 1836.\end{center}\nopagebreak[4]
\begin{center}\begin{minipage}{.88\linewidth}\centering\hrule\vspace{3pt}
\small [\textsc{Wilhelm Olbers}, Sein Leben und seine Werke II, 2, p. 642.]
\par\vspace{3pt}\hrule\end{minipage}\end{center}\nopagebreak[4]
\noindent .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\par
\indent The most remarkable of my present magnetic experiments is one that measures the inductive effect of terrestrial magnetism on a 700-turn ring of covered wire, with over 13000 feet of wire in all. This ring or wheel is turned about an axis that forms a horizontal diameter of the wheel. This axis of rotation is exactly at right angles to the magnetic meridian, and the two ends of the wire are carried as far as the multiplier of the observatory's large magnetometer, which \textls[120]{now} consists of 610 turns of covered wire. The wheel is turned in time with the clock, one revolution every 2 seconds, and after each half revolution a special mechanism switches the connections between the ends of the wire on the wheel and the wires that extend them. The arrangement follows the theory's prescription: the switch takes place just when the wheel is parallel to the magnetic equator, or, more simply, perpendicular to the direction of the terrestrial magnetic force. That way the current produced by induction always acts on the magnetometer in the same sense and, even though the total length of wire is close to 20000 feet, still deflects the 25-pound needle by several hundred scale divisions. In some experiments the wire of the inductor (\textsc{Schumacher}'s J. B. 1836, p. 41), \HistoricalHead{111}{R}{GAUSS TO GERLING AND OLBERS.}\SourceLeaf{116}which now, however, has 7000 turns instead of 3537, is also included in the circuit. The current then has nearly 27000 Paris feet of very thin wire to go through and still gives a deflection of 325 scale divisions. These experiments are part of a series intended to reduce everything to do with the interaction between magnetism and galvanic currents to absolute measures. My earlier experiments already give approximate numerical values. The present ones will greatly improve the accuracy.\quad .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .

\par\medskip\Needspace{10\baselineskip}
\begin{center}[25.]\end{center}\nopagebreak[4]
\begin{center}\textsc{Gauss} to \textsc{Gerling}.\quad Göttingen, 19 December 1836.\end{center}\nopagebreak[4]
\noindent .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\par
\indent My son is back in Stade now; he spent 3 weeks in Paris and found the scholars there very obliging, especially \textsc{Poisson} and \textsc{Libri}. He also met \textsc{Arago}, who told him that after all he preferred \textsc{Gambey}'s instruments to mine because mine showed \textls[120]{too many} anomalies. The misgivings of \textsc{Airy-Christie}, on the other hand, as you will recall, were that in their view my instruments showed \textls[120]{too few} anomalies.\quad .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .
\par\endgroup
%% ---- begin parts/magnetic_letters26_27_116b_118a.tex (inlined; the line after its last line continues the line that input it)
\begingroup\par\Needspace{4\baselineskip}\SourceLeaf{116b}\HistoricalHead{111}{R}{GAUSS TO GERLING AND OLBERS.}
%%ITEM letters23_26_currency_symbols_2
\GaussNewcommand{\HistoricalCurrencyTwentyThreeA}{%
}}

\par\Needspace{7\baselineskip}\begin{center}[26.]\end{center}\nopagebreak[4]
\begin{center}\textsc{Gauss} to \textsc{Olbers}.\quad Göttingen, 2 September 1837.\end{center}\nopagebreak[4]
\begin{center}\begin{minipage}{.88\linewidth}\centering\hrule\vspace{3pt}
\small [\textsc{Wilhelm Olbers}, Sein Leben und seine Werke II, 2, p. 649.]
\par\vspace{3pt}\hrule\end{minipage}\end{center}\nopagebreak[4]
\noindent .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\par
\indent At the meeting of the Society of Sciences during the jubilee (19 September) I will give a talk on a new means of making magnetic observations. It concerns a new instrument that does for the (horizontal) intensity \HistoricalHead{112}{L}{PHYSICS. CORRESPONDENCE.}\SourceLeaf{117}exactly what the magnetometer does for declination, and so solves the problem (Resultate, p. 12) as far as the horizontal part of the terrestrial magnetic force is concerned. You will find a hint of a rough trial of the basic idea in \textsc{Schumacher}'s Jahrbuch 1836, p. 19, though it will not tell you \textls[120]{what} the means consists in, only a secondary part of what is done \textls[120]{with it}. This summer, though, I had the instrument properly made, and we have even used it throughout the last two observation sessions (the main session of 29 July and the special session of 31 August), while in both we also followed the course of the declination at the magnetic observatory just as fully.

The horizontal part of terrestrial magnetism can now be observed as precisely as the stars in the sky. But with the vertical part we will \textls[120]{never} attain comparable accuracy; anyone who has properly studied and taken to heart the passage on p. 15 of the \textit{Intensitas vis etc.}, ``Ex hoc rem — requiratur'', will readily see this for themselves. Still, even if we cannot reach the same accuracy as for the horizontal part, I am convinced that we can do much better than we have so far. But that is not something I can take on. For the instruments needed for the two elements of the horizontal part, ingenuity could suffice; that is, with the \textls[120]{right design} one could make instruments that attain the highest accuracy without actually requiring extraordinarily fine mechanical work, and that can be made at little cost. (The new instrument comes to less than 50 \HistoricalCurrencyTwentySix, of course not counting everything already on hand that is used with it, in particular the clock, the theodolite, and the magnetic bar.) On the other hand, in anything that involves the vertical part of the magnetic force in any way, whether as inclination or otherwise, very fine, very precisely finished, and therefore ultimately \HistoricalHead{113}{R}{GAUSS TO OLBERS AND ENCKE.}\SourceLeaf{118}expensive instruments are indispensable, absolutely necessary, and nothing else can take their place. An instrument of the usual design for measuring inclination that need only come up to the standard we have actually reached, when we are still far, very far short of what we must wish for, already costs more than I have to spend in one or two years on the observatory and the magnetic facilities \textls[120]{put together}.\quad .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .

\par\medskip\Needspace{10\baselineskip}
\begin{center}[27.]\end{center}\nopagebreak[4]
\begin{center}\textsc{Gauss} to \textsc{Olbers}.\quad Göttingen, 20 November 1838.\end{center}\nopagebreak[4]
\begin{center}\begin{minipage}{.88\linewidth}\centering\hrule\vspace{3pt}
\small [\textsc{Wilhelm Olbers}, Sein Leben und seine Werke II, 2, p. 697.]
\par\vspace{3pt}\hrule\end{minipage}\end{center}\nopagebreak[4]
\noindent .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\par
\indent I am now making arrangements to have the instrument mentioned in the ``Resultate für 1837'', pp. 7–8, built in a particular way. The modification \textsc{Weber} made under the name induction dip circle is ingenious \textls[120]{in the highest degree}; but I do not believe one can ever get very \textls[120]{precise} results that way. I am going back to my old arrangement (in which a magnetometer completely separate from the rotating apparatus is used), but having two graduated circles and fittings for precise leveling added to the latter. I am inclined to think this will give fairly precise values of the inclination, at least as precise as those given by the usual dip circles, and even the absolute declination if one wants to combine it with something more. But I will wait to see how it turns out before saying more.
\par\noindent .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .
\par\endgroup
%% ---- begin parts/magnetic_letter28_118b_119a.tex (inlined; the line after its last line continues the line that input it)
\begingroup\par\Needspace{10\baselineskip}\SourceLeaf{118b}\HistoricalHead{113}{R}{GAUSS TO OLBERS AND ENCKE.}\HistoricalFoot{XI1.}{15}
\begin{center}[28.]\end{center}\nopagebreak[4]
\begin{center}\textsc{Gauss} to \textsc{Encke}.\quad Göttingen, 8 September 1839.\end{center}\nopagebreak[4]
\noindent .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\par
\indent I was very glad of the kind interest you have shown in my general theory of terrestrial magnetism. If this \HistoricalHead{114}{L}{PHYSICS. CORRESPONDENCE.}\HistoricalFoot{}{}\SourceLeaf{119}work has any merit, it lies, I think, in the fact that before, no one knew how to go about the thing at all, and now the way is open. I was reluctant to make a numerical application because I was convinced then, as I am now, that the rough data we have at present hardly deserve as much mechanical labor as I had to put in, and that with good data a piece of work taking \textls[120]{no longer} could have yielded, and indeed would have had to yield, far more satisfactory results. Still, I was just as convinced that an exposition of the theory \textls[120]{alone} would have gained no hearing at all.

On one point, though, you seem not to have quite seen the matter in its proper light, namely where you found a \textls[120]{stumbling block} on p. 47. You seem to take it merely as a minor point where you could not fill in the gap straight away. But I never meant for it to be looked at from \textls[120]{that} point of view. It is, rather, just one main theorem from a larger theoretical investigation which I myself, by my own standards, value much more highly than the whole memoir now in print, since in \textls[120]{that} work there are 10 times as many \textls[120]{mutually independent intellectual} steps to take as in this one, where really everything takes care of itself once the basic idea has been grasped.\quad .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .
\par\endgroup
%% ---- begin parts/magnetic_letter29_119b_120.tex (inlined; the line after its last line continues the line that input it)
\begingroup\par\Needspace{10\baselineskip}\SourceLeaf{119b}\HistoricalHead{114}{L}{PHYSICS. CORRESPONDENCE.}
\begin{center}[29.]\end{center}\nopagebreak[4]
\begin{center}\textsc{Gauss} to \textsc{Herger}.\end{center}\nopagebreak[4]
\noindent\hspace*{.18\linewidth}Honored\par
\noindent\hspace*{.25\linewidth}Highly esteemed Sir.\par\medskip
\indent I must not fail to offer you my most cordial thanks for the kind gift you have \HistoricalHead{115}{R}{GAUSS TO HERGER.}\SourceLeaf{120}made me of the first installment of your admirable work, so elegant in its appearance as well. The sustained diligence you have shown in it, and the accuracy and neatness of the execution, do you credit and deserve every recognition. Your curves are in fact nothing other than the orthogonal trajectories (for that is no doubt how the illegibly written word in Mr. von \textsc{Humboldt}'s letter should be read) of the curves that represent equal potentials in my theory. But the shape of either system of curves \textls[120]{near} artificial magnets cannot be determined theoretically, or a priori, without first knowing the distribution of magnetism inside them. And so, as Professor \textsc{Ermann} rightly remarks, your curves furnish very valuable material against which any hypothesis already put forward or yet to be put forward about that distribution can be tested. If I may venture to express one further wish, it would be for fuller details in the introduction about the experiments themselves on which the plotted curves are based, a wish you may already have planned to meet in the rest of the introduction, since it really is the best way to strengthen and increase confidence in your results.

Please accept the assurance of the particular esteem with which I remain Your Honor's
\begin{flushright}most devoted servant\hspace*{.12\linewidth}\\[6pt]
 C. F. \textsc{Gauss}.\hspace*{.16\linewidth}\end{flushright}
\indent Göttingen, 11 February 1845.
\par\endgroup

%% ---- begin parts/magnetic_letter30_121.tex (inlined; the line after its last line continues the line that input it)
\par\begingroup\par\Needspace{10\baselineskip}\SourceLeaf{121}\HistoricalHead{116}{L}{PHYSICS. CORRESPONDENCE.}
\begin{center}[30.]\end{center}\nopagebreak[4]
\begin{center}\textsc{Gauss} to \textsc{Bessel}.\quad Göttingen, 31 December 1831.\end{center}\nopagebreak[4]
\begin{center}\begin{minipage}{.88\linewidth}\centering\hrule\vspace{3pt}
\small [Briefwechsel zwischen \textsc{Gauss} und \textsc{Bessel}, Berlin 1880, p. 504.]
\par\vspace{3pt}\hrule\end{minipage}\end{center}\nopagebreak[4]
\noindent .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\par
\indent Reading \textsc{Poisson}'s earlier paper on electricity (1812) the other day, I came upon a theorem that is new to my knowledge and seems rather pretty. He starts from the assumption [loc. cit., p. 3] that free electricity collects beneath the surface of an insulated conductor, and holds that it is not sufficient for the resultant of all the repulsions at every point on the inner surface of that layer of electricity to be perpendicular to it; the physical problem also requires the resultant at every point of the enclosed space within to be \(=0\), because otherwise more electricity would be decomposed. One may grant this claim as it stands, but I \textls[120]{prove} that, assuming repulsion in the inverse duplicate ratio of the distance, the second condition is already contained in the first. Then it is plainly a mistake to appeal again to physical nature where mathematics already supplies the result on its own. My theorem holds equally well for attractive forces, and then reads as follows: If a body of any shape, homogeneous or not, consists of parts that exert an attractive force in the inverse duplicate ratio of the distance, and the body encloses a cavity at no point of whose boundary there is an oblique resultant, then the resultant at every point of that boundary and at every point of the cavity is \(=0\). — Once the theorem has been grasped, the proof is not so hard to find.\quad .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .\ .
\par\bigskip\nopagebreak[4]\begin{center}\rule{.24\linewidth}{.4pt}\end{center}
\par\endgroup

%% ---- begin parts/dioptrik_I_122_124.tex (inlined; the line after its last line continues the line that input it)
\par\begingroup
\NoSourceHead\par\Needspace{13\baselineskip}\pdfbookmark[0]{[DIOPTRICS.]}{en-div-122-0}\hypertarget{en-div-122-0}{}\zlabel{en-div-122-0}\SourceLeaf{122}
\makeatletter\tagsleft@true\let\veqno\@@leqno\makeatother
\begin{center}
{\Large [DIOPTRICS.]}\par\bigskip
{\large\textls[150]{POSTHUMOUS PAPERS.}}\par\bigskip
[I.]\par\medskip
NEW ALGORITHM.\par\medskip
\rule{\linewidth}{.4pt}\par
{\small [From Notebook 21, Bg, Essays, Notes and Calculations pertaining to Mathematics and Astronomy; Begun September 1813, pp. 27, 28.]}\par
\rule{\linewidth}{.4pt}
\end{center}\nopagebreak[4]
\noindent\hspace*{\parindent}The quantities $A, B, C, D$ etc. arise from $a, b, c, d$ etc. as follows:
\[
A=a,\quad B=bA-1,\quad C=cB-A,\quad D=dC-B\quad\text{etc.}
\]
\noindent 
We then denote
\[
A\text{ by }(a,a),\quad B\text{ by }(a,b),\quad
C\text{ by }(a,c),\quad D\text{ by }(a,d)\quad\text{etc.},
\]
\noindent 
taking the order of $a, b, c, d$ etc. as fixed.

This algorithm has the interesting property that \textls[120]{four} or more successive elements can always be replaced by \textls[120]{three}.

We then have the following pretty theorems (order $a,b,c,\, .\, .\, .\ g,h,i,\, .\, .\, .\ p,q,r,\, .\, .\, .\ z$):
\begin{equation}
(a,p)\mathbin{.}(i,z)-(i,p)\mathbin{.}(a,z)=(a,g)\mathbin{.}(r,z),
\tag*{I.}
\end{equation}
\begin{equation}
\begin{aligned}
\partial(a,z)={}&(b,z)\partial a+(a,a)(c,z)\partial b\mathbin{+}{}\\
& (a,b)(d,z)\partial c+(a,c)(e,z)\partial d+\text{etc.}
\end{aligned}
\tag*{II.}
\end{equation}

\par\Needspace{4\baselineskip}\SourceLeaf{123}\HistoricalHead{118}{L}{PHYSICS.\quad POSTHUMOUS PAPERS.}
These formulas become still more elegant if we change the notation and set
\[
\begin{gathered}
(a,a)=0,\quad (a,b)=1,\quad (a,c)=b,\\
(a,d)=c(a,c)-(a,b),\quad (a,e)=d(a,d)-(a,c)\quad\text{etc.}
\end{gathered}
\]
\noindent 
For then we have:
\begin{equation}
(a,p)\mathbin{.}(i,z)-(i,p)\mathbin{.}(a,z)=(a,i)\mathbin{.}(p,z),
\tag*{I[a].}
\end{equation}
\begin{equation}
\begin{aligned}
\partial(a,z)={}&(a,b)(b,z)\partial b+(a,c)(c,z)\partial c\mathbin{+}{}\\
& (a,d)(d,z)\partial d+\text{etc.}
\end{aligned}
\tag*{II[a].}
\end{equation}

Let $\mu+1$ lenses be arranged on a single axis, with focal lengths $\frac{1}{f},\frac{1}{f'},\frac{1}{f''},\frac{1}{f'''}$ etc. $\frac{1}{f^\mu}$, and distances from one another $h,h',h'',\, .\, .\, .\ h^{\mu-1}$. Taking the quantities $f,h,f',h',f'',h''$ etc. to correspond now to the elements $a,b,c$ etc. above, set:
\[

\]
\begin{center}etc.\end{center}
\par\Needspace{17\baselineskip}\noindent\hspace*{\parindent}The following figure illustrates the meaning of these quantities:
\begin{center}
\GaussFigure{e-025}{%
}
\end{center}

\par\Needspace{4\baselineskip}\SourceLeaf{124}\HistoricalHead{119}{R}{NEW ALGORITHM.}
Here, then, we have:
\par\smallskip\noindent
%
\par\medskip
For farsighted eyes we must have $\beta^\mu=0$; for nearsighted eyes with a distance of distinct vision $=k$, we must have $\beta^\mu\delta^\mu k=-1$.

The width of the colored fringe around the field of view is
\begin{equation}
\tfrac{1}{2}\delta^\mu g(\alpha^\mu\partial\delta^\mu-\beta^\mu\partial\gamma^\mu)
\tag*{[VII]}
\end{equation}
\noindent 
— and the fringe is blue if this quantity is positive, red if it is negative —
\begin{equation}
\begin{aligned}
={}&\frac{1}{2}\delta^\mu g\frac{\partial n}{n-1}\{\alpha'\gamma'f'+\alpha''\gamma''f''\mathbin{+}{}\\
&\alpha'''\gamma'''f'''+\alpha^{\mathrm{IV}}\gamma^{\mathrm{IV}}f^{\mathrm{IV}}+\text{etc.}+\alpha^\mu\gamma^\mu f^\mu\},
\end{aligned}
\tag*{[VIIa]}
\end{equation}
\begin{equation}
\begin{aligned}
={}&\frac{1}{2}\delta^\mu g\frac{\partial n}{n-1}\{\alpha'(\delta+\delta')+\alpha''(\delta'+\delta'')\mathbin{+}{}\\
&\alpha'''(\delta''+\delta''')+\text{etc.}+\alpha^\mu(\delta^{\mu-1}+\delta^\mu)\},
\end{aligned}
\tag*{[VIIb]}
\end{equation}
\begin{equation}
\begin{aligned}
={}&\frac{1}{2}\delta^\mu g\frac{\partial n}{n-1}\{\gamma'(\beta+\beta')+\gamma''(\beta'+\beta'')\mathbin{+}{}\\
&\gamma'''(\beta''+\beta''')+\text{etc.}+\gamma^\mu(\beta^{\mu-1}+\beta^\mu)\}.\!
\end{aligned}
\tag*{[VIIc]}
\end{equation}
\nopagebreak[4]\begin{center}\rule{.25\linewidth}{.4pt}\end{center}
\par\endgroup

%% ---- begin parts/dioptrik_IIA_125_127a.tex (inlined; the line after its last line continues the line that input it)
\par\begingroup
\NoSourceHead\par\Needspace{13\baselineskip}\SourceLeaf{125}
\begin{center}
[II.]\par\medskip
{\large [ANALYSIS OF TELESCOPES.]}\par\medskip
\rule{.55\linewidth}{.4pt}\par
{\small [From Notebook 20, Bf, pp. 306, 308, 309.]}\par
\rule{.55\linewidth}{.4pt}\par\bigskip
[A.]\par\medskip
\textbf{Dimensions of Baumann's comet seeker.}
\end{center}\nopagebreak[4]
\begin{center}\small
\setlength{\tabcolsep}{5pt}\GaussNewcommand{\arraystretch}{1.45}
\begin{tabular}{l|r|c|c|c}
\hline\hline
{}[Lenses]&Focal length&Diameter&Thickness&Distances\\
\hline\hline
Objective&$862$&$52$&$15$&$772{,}7$\\
{}[Eyepiece] 1&$5576=181{,}8$&$60{,}8$&$6{,}5$&\raisebox{-.5\normalbaselineskip}[0pt][0pt]{$94{,}2$}\\
\hfill 2&$2984=97{,}3$&$45{,}4$&$5{,}4$&\raisebox{-.5\normalbaselineskip}[0pt][0pt]{$14{,}2$}\\
\hfill 3&$2065=67{,}3$&$38$&$5{,}0$&
\end{tabular}
\end{center}
\noindent\rule{\linewidth}{.4pt}
\[
\begin{aligned}
&\ 1:862\\
{}&\ 1:181{,}8\\
{}&\ 1:\phantom{1}97{,}3\\
{}&\ 1:\phantom{1}67{,}3
\end{aligned}
\]
\noindent\rule{\linewidth}{.4pt}
\[
\begin{aligned}
\alpha&=+1\\
{}\alpha'&=-0{,}103596\\
{}\alpha''&=-0{,}059363\\
{}\alpha'''&=+0{,}075266
\end{aligned}
\]

\par\Needspace{7\baselineskip}\SourceLeaf{126}\HistoricalHead{121}{R}{ANALYSIS OF TELESCOPES.}\HistoricalFoot{XI$_1$.}{16}
\[
\begin{aligned}
\beta&=+0{,}00116009\\
{}\beta'&=-0{,}00172993\\
{}\beta''&=+0{,}00111983\\
{}\beta'''&=-0{,}00000146
\end{aligned}
\]
\noindent\rule{\linewidth}{.4pt}
\[
\begin{aligned}
\gamma&=0\\
\gamma'&=+772{,}7\\
\gamma''&=-466{,}52\\
\gamma'''&=+352{,}28
\end{aligned}
\]
\noindent\rule{\linewidth}{.4pt}
\[
\begin{aligned}
\delta&=+1\\
\delta'&=+3{,}2503\\
\delta''&=-8{,}0450\\
\delta'''&=+13{,}27952
\end{aligned}
\]
\noindent\rule{\linewidth}{.4pt}\par\medskip
For a nearsighted eye with a distance of distinct vision $k=147\ \mathrm{mm}$\par
\noindent{\small\itshape [Editorial calculation omitted.]}
\par
\[
x=29{,}6\ \mathrm{mm};
\]
\noindent
{\small\itshape [Editorial addition omitted.]}\par
\begin{center}Colored fringe\end{center}
\[
\begin{array}{r@{\;}r@{\;}r@{\;}r}
&+4{,}2503-0{,}103596&=&-0{,}440\\
{}&-4{,}7947-0{,}059363&=&+0{,}285\\
{}&+5{,}0859+0{,}075266&=&+0{,}382\\\cline{4-4}
&&&+0{,}227
\end{array}
\]

\par\Needspace{5\baselineskip}\SourceLeaf{127}\HistoricalHead{122}{L}{PHYSICS.\quad POSTHUMOUS PAPERS.}
\[
\begin{aligned}
0{,}227\mathbin{.}7500''&=1702''{,}5\\
&\ldots\quad 35''{,}7.
\end{aligned}
\]
\nopagebreak[4]\begin{center}\rule{.2\linewidth}{.4pt}\end{center}
\par\endgroup
%% ---- begin parts/dioptrik_IIB_127b_128.tex (inlined; the line after its last line continues the line that input it)
\begingroup
\par\Needspace{10\baselineskip}\SourceLeaf{127b}\HistoricalHead{122}{L}{PHYSICS.\quad POSTHUMOUS PAPERS.}
\begin{center}[B.]\end{center}\nopagebreak[4]
\noindent{\small [p. 308]}
\begin{center}\textbf{Analysis of my Fraunhofer draw-tube telescope.}\end{center}
\begin{center}\small
\setlength{\tabcolsep}{3.5pt}\GaussNewcommand{\arraystretch}{1.5}
\begin{tabular}{l|c|c|c|c}
\hline\hline
&Focal length&Aperture&Distance from 4&\shortstack{[Distances of the lenses\\from one another]}\\
\hline\hline
Objective&$444\ \mathrm{mm}$&$35$&$629{,}09-x$&\raisebox{-.55\normalbaselineskip}[0pt][0pt]{$452{,}28-x$}\\
1 Eyepiece&$30{,}7$&$17$&$176{,}8$&\raisebox{-.55\normalbaselineskip}[0pt][0pt]{$46{,}2$}\\
2&$38{,}9$&$15$&$130{,}0$&\raisebox{-.55\normalbaselineskip}[0pt][0pt]{$78{,}0$}\\
3&$44{,}0$&$21$&$52{,}6$&\raisebox{-.55\normalbaselineskip}[0pt][0pt]{$52{,}6$}\\
4&$31{,}1$&$14$&$0$&
\end{tabular}
\end{center}
\noindent\rule{\linewidth}{.4pt}
\[
\begin{aligned}
\alpha&=+1{,}0000\\
\alpha'&=+0{,}01864-0{,}002252x\\
\alpha''&=-0{,}09462-0{,}001137x\\
\alpha'''&=+0{,}03330+0{,}004580x\\
\alpha^{\mathrm{IV}}&=+0{,}04797-0{,}001427x
\end{aligned}\qquad
\begin{aligned}
\beta&=+0{,}002252\\
\beta'&=-0{,}001644-0{,}00007335x\\
\beta''&=-0{,}000786+0{,}00004414x\\
\beta'''&=+0{,}001543+0{,}00005995x\\
\beta^{\mathrm{IV}}&=+0{,}000000-0{,}0001584x
\end{aligned}
\]
\noindent\rule{\linewidth}{.4pt}
\[
\begin{aligned}
\gamma&=0\\
\gamma'&=+452{,}28-1{,}0000x\\
\gamma''&=+182{,}14-0{,}5048x\\
\gamma'''&=-888{,}04+2{,}0335x\\
\gamma^{\mathrm{IV}}&=+302{,}44-0{,}6336x
\end{aligned}\qquad
\begin{aligned}
\delta&=+1\\
\delta'&=+13{,}732-0{,}03257x\\
\delta''&=-9{,}050+0{,}01960x\\
\delta'''&=-11{,}133+0{,}02662x\\
\delta^{\mathrm{IV}}&=+20{,}861-0{,}04699x
\end{aligned}
\]

\par\Needspace{4\baselineskip}\SourceLeaf{128}\HistoricalHead{123}{R}{ANALYSIS OF TELESCOPES.}
Distance of distinct vision for a myopic eye $=k$.\par
\noindent\hspace*{\parindent}Must have
\[
\beta^{\mathrm{IV}}\delta^{\mathrm{IV}}k+1=0.
\]
\noindent\hspace*{\parindent}
For $k=147\ \mathrm{mm}$,
\[
x=2{,}05.
\]
\begin{center}Magnification from an experiment:\end{center}
\[
\frac{3^{0}\,40'\,25''}{10'\,35''}=20{,}83.
\]
\begin{center}Apertures of the eyepieces\end{center}
\begin{center}
\GaussNewcommand{\arraystretch}{1.35}\setlength{\tabcolsep}{1em}
\begin{tabular}{c|c}
for field of view&[for] brightness\\
$10{,}7$&$0{,}7$\\
$4{,}3$&$3{,}4$\\
$21{,}0$&$1{,}2$\\
$7{,}2$&$1{,}7.$
\end{tabular}
\end{center}
\noindent\begin{minipage}[t]{.47\linewidth}
\begin{center}Colored fringe\end{center}
\[
\begin{array}{l}
+0{,}2746\\
-0{,}4430\\
-0{,}6721\\
+0{,}4675\\\hline
{}\ldots
\end{array}
\]
\end{minipage}\hfill\begin{minipage}[t]{.51\linewidth}
\begin{center}Field of view $=1^{0}\,21'\,25''$\end{center}
\end{minipage}
\[
-0{,}3748\times40'\,45''=-917''
\]
\[
917''\times\frac{0{,}0108}{0{,}515}=19''
\]
\noindent
{\small\itshape [Editorial calculation omitted.]}\par
\nopagebreak[4]\begin{center}\rule{.2\linewidth}{.4pt}\end{center}
\par\endgroup

%% ---- begin parts/dioptrik_IIC_129_130.tex (inlined; the line after its last line continues the line that input it)
\par\begingroup
\par\Needspace{10\baselineskip}\SourceLeaf{129}\HistoricalHead{124}{L}{PHYSICS.\quad POSTHUMOUS PAPERS.}
\begin{center}[C.]\end{center}\nopagebreak[4]
\noindent{\small [p. 309]}
\begin{center}
\textbf{Analysis of my small Ramsden telescope.}\par\medskip
(The units are tenths of a foot.)
\end{center}
\begin{center}
\GaussNewcommand{\arraystretch}{1.4}\setlength{\tabcolsep}{9pt}
\begin{tabular}{r|c|c|c}
\hline\hline
&[Focal l.]&[Distances]&Apert[ure]\\
\hline\hline
Obj.&$7{,}866$&\raisebox{-.5\normalbaselineskip}[0pt][0pt]{$8{,}097$}&$0{,}96$\\
{}[Eyep. 1]&$0{,}702$&\raisebox{-.5\normalbaselineskip}[0pt][0pt]{$0{,}857$}&$0{,}35$\\
{}[2]&$0{,}837$&\raisebox{-.5\normalbaselineskip}[0pt][0pt]{$1{,}407$}&$0{,}31$\\
{}[3]&$0{,}842$&\raisebox{-.5\normalbaselineskip}[0pt][0pt]{$1{,}104$}&$0{,}41$\\
{}[4]&$0{,}585$&&$0{,}29$
\end{tabular}\par\medskip
Stop $10\ \mathrm{mm}=0{,}306$ [tenths of a foot]
\end{center}
\noindent\rule{\linewidth}{.4pt}
\[
\begin{aligned}
\alpha&=+1{,}0000\\
\alpha'&=+0{,}02937\\
\alpha''&=-0{,}10247\\
\alpha'''&=+0{,}05023\\
\alpha^{\mathrm{IV}}&=+0{,}05661
\end{aligned}\qquad\qquad
\begin{aligned}
\beta&=+0{,}12713\\
\beta'&=-0{,}08530\\
\beta''&=-0{,}03712\\
\beta'''&=+0{,}09678\\
\beta^{\mathrm{IV}}&=0
\end{aligned}
\] \[
\begin{aligned}
\gamma&=0\\
\gamma'&=+8{,}097\\
\gamma''&=+0{,}931\\
\gamma'''&=-14{,}188\\
\gamma^{\mathrm{IV}}&=+5{,}725
\end{aligned}\qquad\qquad
\begin{aligned}
\delta&=+1\\
\delta'&=+10{,}534\\
\delta''&=-9{,}422\\
\delta'''&=-7{,}666\\
\delta^{\mathrm{IV}}&=+17{,}453.
\end{aligned}
\] \begin{center}
[Apertures of the eyepiece lenses]\par\medskip
\setlength{\tabcolsep}{1em}\GaussNewcommand{\arraystretch}{1.3}
\begin{tabular}{lc|c}
&for brightness&[for] field of view\\
I.&$0{,}0282$&$0{,}2491$\\
II.&$0{,}0984$&$0{,}0303$\\
III.&$0{,}0482$&$0{,}4366$\\
IV.&$0{,}0543$&$0{,}1762.$
\end{tabular}\par\medskip
$1^{0}\,45'\,50''$\par\medskip
\end{center}

\par\Needspace{10\baselineskip}\SourceLeaf{130}\HistoricalHead{125}{R}{ANALYSIS OF TELESCOPES.}
\begin{center}[Colored fringe]\end{center}\nopagebreak[4]
\[
\begin{array}{r@{\;}r@{\;}r@{\;}r}
&+0{,}02937+11{,}534&=&+0{,}3385\\
{}&-0{,}10247+1{,}112&=&-0{,}1140\\
{}&+0{,}05023-17{,}088&=&-0{,}8583\\
{}&+0{,}05661+9{,}787&=&+0{,}5540\\\cline{3-4}
&&=&\ldots
\end{array}
\] \[
-0{,}0798\mathbin{.}3175''=254''
\] \[
254''\times\frac{0{,}0108}{0{,}515}=5''.
\]
\nopagebreak[4]\begin{center}\rule{.25\linewidth}{.4pt}\end{center}
\par\endgroup

%% ---- begin parts/dioptrik_III_131_133a.tex (inlined; the line after its last line continues the line that input it)
\par\begingroup
\par\Needspace{13\baselineskip}\SourceLeaf{131}\NoSourceHead
\begin{center}
[III.]\par\medskip
\Large DIOPTRICS.\par\medskip
\rule{.25\linewidth}{.4pt}\par\medskip
{\normalsize [From Scheda An, Cereri, Palladi, Iunoni sacrum, Febr. 1805, pp. 70, 71.}\par\medskip
\rule{.25\linewidth}{.4pt}
\end{center}\nopagebreak[4]
\noindent\hspace*{\parindent}Three lenses, whose focal lengths [in feet] [are]
\[
2{,}090,\quad 0{,}353,\quad 0{,}152,
\]
\noindent 
are to be arranged to make a telescope for a nearsighted eye with a distance of distinct vision $=0{,}4$, with the colored fringe eliminated.
\begin{center}[I\textsuperscript{st} Hypothesis.]\end{center}\nopagebreak[4]
\[
h=1{,}937,\qquad h'=0{,}2079
\] \[
\begin{aligned}
\alpha&=1\\
\beta&=0{,}47847\\
\alpha'&=-0{,}07321\\
\beta'&=-0{,}68584\\
\alpha''&=-0{,}06938\\
\beta''&=+0{,}22939
\end{aligned}\qquad\qquad
\begin{aligned}
\gamma&=0\\
\delta&=1\\
\gamma'&=1{,}937\\
\delta'&=4{,}4867\\
\gamma''&=-1{,}0042\\
\delta''&=-11{,}0933.
\end{aligned}
\] \[
\partial\delta'
=5{,}4867\mathbin{.}\ldots,
\] \[
\partial\gamma''
=1{,}1407\mathbin{.}\ldots,
\] \[
\partial\delta''
=-4{,}5887\mathbin{.}\ldots,
\] \par\Needspace{6\baselineskip}\SourceLeaf{132}\HistoricalHead{127}{R}{DIOPTRICS.} \[
\begin{array}{r@{\quad}l}
{}&+0{,}31836\mathbin{.}\ldots\\[5pt]
{}&\phantom{+}0{,}26166\mathbin{.}\ldots\\[5pt]\hline
{}&+0{,}0567\mathbin{.}\ldots.
\end{array}
\]
\begin{center}[II\textsuperscript{nd} Hypothesis.]\end{center}\nopagebreak[4]
\[
h=1{,}947,\qquad h'=0{,}2036
\] \[
\begin{aligned}
\alpha&=1\\
\beta&=0{,}47847\\
\alpha'&=-0{,}06842\\
\beta'&=-0{,}67230\\
\alpha''&=-0{,}06846\\
\beta''&=+0{,}22190
\end{aligned}\qquad\qquad
\begin{aligned}
\gamma&=0\\
\delta&=1\\
\gamma'&=1{,}947\\
\delta'&=4{,}5156\\
\gamma''&=-1{,}0276\\
\delta''&=-11{,}2781.
\end{aligned}
\] \[
\begin{aligned}
\partial\delta'&=5{,}5156\mathbin{.}\ldots,\\[4pt]
\partial\gamma''&=1{,}1230\mathbin{.}\ldots,\\[4pt]
\partial\delta''&=-4{,}8899\mathbin{.}\ldots,\\[4pt]
{}&\ +0{,}33476\mathbin{.}\ldots,\\[4pt]
{}&\ -0{,}24919\mathbin{.}\ldots,\\[4pt]
{}&\ +0{,}0856\mathbin{.}\ldots.
\end{aligned}
\]
\begin{center}III\textsuperscript{rd} Hypothesis.\end{center}\nopagebreak[4]
\[
1{,}917,\qquad 0{,}2165
\]
\noindent
{\small\itshape [Editorial calculation omitted.]}\par
\par\Needspace{4\baselineskip}\SourceLeaf{133}\HistoricalHead{128}{L}{PHYSICS.\quad POSTHUMOUS PAPERS.}
\noindent\hspace*{\parindent}Position of the eye $0{,}089$\par
\noindent\hspace*{\parindent}Stop $0{,}116$ from the objective\par
\noindent\hspace*{\parindent}Field of view $4^{0}\,18'$.
\nopagebreak[4]\begin{center}\rule{.25\linewidth}{.4pt}\end{center}
\par\endgroup

\par\noindent[\textit{Editorial passage by Clemens Schaefer and Hans Boegehold omitted.}]\par
%% ---- begin parts/dioptrik_IV_136_137a.tex (inlined; the line after its last line continues the line that input it)
\par\begingroup
\par\Needspace{13\baselineskip}\SourceLeaf{136}\NoSourceHead
\GaussNewcommand{\IVpoint}{\mathpunct{\vcenter{\hbox{.}}}}
\par\Needspace{7\baselineskip}\begin{center}
[IV.]\par\bigskip
\textbf{PROBLEM [FROM DIOPTRICS].}\par\medskip
\rule{.40\linewidth}{.4pt}\par
[From Notebook 19, Be, p. 90.]\par
\rule{.40\linewidth}{.4pt}
\end{center}\nopagebreak[4]
\noindent\hspace*{\parindent}A ray of light falls on a spherical surface with radius $=r$ and ratio of refraction $n:1$. Abscissas $x$ are measured from the center. Before refraction the equations of the light path are
\[
\begin{aligned}
y&=\alpha+\mu x\\
z&=\beta+\nu x;
\end{aligned}
\]
\noindent 
after refraction they are
\[
\begin{aligned}
y&=\alpha'+\mu'x\\
z&=\beta'+\nu'x.
\end{aligned}
\]
\noindent 
Find $\alpha',\beta',\mu',\nu'$ from $\alpha,\beta,\mu,\nu$.

If $\mu=0$, $\nu=0$, the refracted ray meets the axis at
\[
x=\frac{\surd(nnrr-\alpha\alpha-\beta\beta)+\surd(rr-\alpha\alpha-\beta\beta)}{nn-1},
\]
\noindent 
and we have
\[
\begin{aligned}
\alpha'&=\alpha\mathbin{.}\frac{\surd(nnrr-\alpha\alpha-\beta\beta)+\surd(rr-\alpha\alpha-\beta\beta)}{\surd(nnrr-\alpha\alpha-\beta\beta)+nn\surd(rr-\alpha\alpha-\beta\beta)}\\[6pt]
\mu'&=-\frac{\alpha(nn-1)}{\surd(nnrr-\alpha\alpha-\beta\beta)+nn\surd(rr-\alpha\alpha-\beta\beta)}\IVpoint.
\end{aligned}
\]

If $\beta=0$, $\nu=0$, then, setting
\[
\begin{aligned}
\surd((1+\mu\mu)rr-\alpha\alpha)&=P\\
\surd((1+\mu\mu)nnrr-\alpha\alpha)&=Q\\
nnP+Q+\alpha\mu(nn-1)&=N,
\end{aligned}
\] \noindent \HistoricalFoot{}{17\textsuperscript{*}}\SourceLeaf{137}\HistoricalHead{132}{L}{PHYSICS.\quad POSTHUMOUS PAPERS.}we have
\[
\begin{aligned}
\alpha'&=\frac{\alpha(P+Q)}N=\alpha-\frac{\alpha(nn-1)(P+\alpha\mu)}N\\[6pt]
\mu'&=\mu-\frac{\alpha(1+\mu\mu)(nn-1)}N\IVpoint.
\end{aligned}
\]
\noindent\hspace*{\parindent}
If we set
\[
\alpha=\lambda\surd(1+\mu\mu),\qquad \alpha'=\lambda'\surd(1+\mu'\mu'),
\]
\noindent 
we get
\[
\begin{aligned}
\lambda'&=\frac\lambda n\\[6pt]
\mu'&=\mu-\frac{\lambda(1+\mu\mu)(nn-1)}{nn\surd(rr-\lambda\lambda)+\surd(nnrr-\lambda\lambda)+(nn-1)\lambda\mu}\IVpoint.
\end{aligned}
\]
\nopagebreak[4]\begin{center}\rule{.25\linewidth}{.4pt}\end{center}
\par\endgroup

\par\noindent[\textit{Editorial passage by Clemens Schaefer omitted.}]\par
%% ---- begin parts/dioptrik_V_140_143a.tex (inlined; the line after its last line continues the line that input it)
\par\begingroup
\par\Needspace{13\baselineskip}\SourceLeaf{140}\NoSourceHead
\makeatletter\tagsleft@true\let\veqno\@@leqno\makeatother
\GaussNewcommand{\Vroot}{\mathord{\vcenter{\hbox{\Large$\surd$}}}}
\GaussNewcommand{\Vpoint}{\mathpunct{\vcenter{\hbox{.}}}}
\par\Needspace{7\baselineskip}\begin{center}
[V.]\par\bigskip
\textbf{ACHROMATIC DOUBLET OBJECTIVES, WITHOUT REGARD\\
TO THICKNESS AND SEPARATION.}\par\medskip
\rule{.44\linewidth}{.4pt}\par
[From Notebook 21, Bg, pp. 29, 30.]\par
\rule{.44\linewidth}{.4pt}
\end{center}\nopagebreak[4]
\begin{center}
\begingroup\fontsize{9}{12}\selectfont\setlength{\tabcolsep}{2pt}
\begin{tabular}{lcccccccl}
$(1+m):1$&refractive index&for the&red&rays&in&the&first&lens;\\
$(1+m'):1$&»&»&»&»&»&»&second&»\quad;\\
$(1+M):1$&»&»&violet&»&»&»&first&»\quad;\\
$(1+M'):1$&»&»&»&»&»&»&second&»\quad;
\end{tabular}\endgroup
\end{center}
\noindent 
$\frac1\rho,\frac1\sigma,\frac1{\rho'},\frac1{\sigma'}$ radii of the surfaces, positive for convex surfaces;\par
\noindent $p,P$ first distances of convergence for red and violet rays;\par
\noindent\hspace*{.5em}$\omega$\quad focal length.

\noindent{\small\itshape [Editorial addition omitted.]}
\par
\begin{align}
\rho+\sigma&=\frac1{mp}\tag*{[1]}\\[4pt]
\rho-\sigma&=\frac{2m+4}{m+3}\mathbin{.}\frac1p+\frac{(m+1)\surd(4m+3)}{m(m+3)}\mathbin{.}\frac1p\surd(l-1)\tag*{[2]}\\[4pt]
\rho'+\sigma'&=\frac1{m'}\left(\frac1\omega-\frac1p\right)\tag*{[3]}\\[4pt]
\rho'-\sigma'&=\frac{2m'+4}{m'+3}\left(\frac1\omega+\frac1p\right)+\frac{(m'+1)\surd(4m'+3)}{m'(m'+3)}\left(\frac1\omega-\frac1p\right)\surd(l'-1);\tag*{[4]}
\end{align}
\noindent
{\small\itshape [Editorial addition omitted.]}
\par
\begin{equation}
\begin{aligned}
0={}&\frac{(m+1)(4m+3)}{mm(m+3)}\mathbin{.}\frac l{p^3}
+\frac{(m'+1)(4m'+3)}{m'm'(m'+3)}l'\left(\frac1\omega-\frac1p\right)^3\\
&-\frac{4(m'+1)}{m'+3}\mathbin{.}\frac1{\omega p}\left(\frac1\omega-\frac1p\right)\Vpoint
\end{aligned}\tag*{[5]}
\end{equation}

Set
\begin{equation}
a=\frac{m(m+1)(4m+3)}{(m+3)(M-m)^3},\tag*{[6]}
\end{equation}
\par\Needspace{6\baselineskip}\SourceLeaf{141}\HistoricalHead{136}{L}{PHYSICS.\quad POSTHUMOUS PAPERS.}
\begin{align}
b&=\frac{m'(m'+1)(4m'+3)}{(m'+3)(M'-m')^3}\tag*{[7]}\\[5pt]
c&=\frac{m'(m'+1)}{m'+3}\mathbin{.}\frac{4m(mM'-m'M)}{(M-m)^2(M'-m')^2}\tag*{[8]}\\[5pt]
e&=\frac{2m(m+2)}{m+3}\tag*{[9]}\\[5pt]
f&=\frac{(m+1)\surd(4m+3)}{m+3}\Vroot\frac{a-b+c}{a}\tag*{[10]}\\[5pt]
e'&=\frac{2(m'+2)}{m'+3}\mathbin{.}\frac{2mM'-m'M-mm}{m-M}\tag*{[11]}\\[5pt]
f'&=\frac{(m'+1)\surd(4m'+3)}{m'+3}\Vroot\frac{a-b+c}{b}\Vpoint.\tag*{[12]}
\end{align}
\noindent 
Then
\begin{align}
\frac{\rho-\sigma}{\rho+\sigma}&=e+f\operatorname{tang}\psi\tag*{[Ia]}\\[5pt]
\frac{\rho'-\sigma'}{\rho'+\sigma'}&=e'+f'\sec\psi,\tag*{[Ib]}
\end{align}
\noindent 
where $\psi$ can be chosen arbitrarily if only the red rays are to be brought exactly to a focus.

If only the violet rays are to be brought to a focus, set
\begin{align}
\frac{\rho-\sigma}{\rho+\sigma}&=E+F\operatorname{tang}\Psi,\tag*{[IIa]}\\[5pt]
\frac{\rho'-\sigma'}{\rho'+\sigma'}&=E'+F'\sec\Psi,\tag*{[IIb]}
\end{align}
\noindent 
where the formulas for $E,F,E',F'$ are obtained from those for $e,f,e',f'$ simply by interchanging lowercase and uppercase letters throughout. If $\psi$ and $\Psi$ are determined so that all four equations are satisfied at once, all the rays are brought to a focus;
\[
\frac{\rho'+\sigma'}{\rho+\sigma}=-\frac{M-m}{M'-m'}\Vpoint.
\]
\begin{center}\rule{.25\linewidth}{.4pt}\end{center}
\noindent\hspace*{\parindent}The following procedure is simpler still:
\[
\frac{M-m}{M'-m'}=\theta,\qquad p=\omega\left(1-\frac{m'}m\theta\right)
\]
\[
\begin{aligned}
a&=\frac{m(m+1)(4m+3)}{m+3}\\[5pt]
b&=\frac{m'(m'+1)(4m'+3)\theta^3}{m'+3}\\[5pt]
c&=\frac{m'(m'+1)}{m'+3}\mathbin{.}4mm\theta\left(1-\frac{m'\theta}m\right)
\end{aligned}
\]
\par\Needspace{8\baselineskip}\SourceLeaf{142}\HistoricalHead{137}{R}{ACHROMATIC DOUBLET OBJECTIVES, WITHOUT REGARD TO THICKNESS AND SEPARATION.}
\[
\begin{aligned}
e&=\frac{2m(m+2)}{m+3}\\[5pt]
f&=\frac{(m+1)\surd(4m+3)}{m+3}\Vroot\frac{a-b+c}{a}\\[5pt]
e'&=-\frac{2(m'+2)}{m'+3}\mathbin{.}\frac{2m-m'\theta}{\theta}\\[5pt]
f'&=\frac{(m'+1)\surd(4m'+3)}{m'+3}\Vroot\frac{a-b+c}{b}
\end{aligned}
\]
\[
\begin{aligned}
\frac{\rho-\sigma}{\rho+\sigma}&=\frac{2m(m+2)}{m+3}+\frac{(m+1)\surd(4m+3)}{m+3}\Vroot\frac{a-b+c}{a}\mathbin{.}\operatorname{tg}\psi\\[6pt]
\frac{\rho'+\sigma'}{\rho+\sigma}&=-\theta\\[6pt]
\frac{\rho'-\sigma'}{\rho+\sigma}&=+\frac{2(m'+2)}{m'+3}\mathbin{.}m\left(2-\frac{m'}m\theta\right)\\
&\qquad+\frac{(m'+1)\surd(4m'+3)}{m'+3}\mathbin{.}\Vroot\frac{a-b+c}{b}\mathbin{.}\theta\sec\psi
\end{aligned}
\]
\[
1-\frac{M'\theta}M=\frac mM\left(1-\frac{m'}m\theta\right)\Vpoint
\]
\noindent
{\small\itshape [Editorial addition omitted.]}
\par
\[
\begin{array}{r@{\qquad}r@{\;}c@{\;}l}
m=0{,}504348&M-m&.\,.\,.\,.\,.&8{,}3350164\\
M=0{,}525976&M'-m'&.\,.\,.\,.\,.&8{,}6011905\\
m'=0{,}581810&\theta&.\,.\,.\,.\,.\,.\,.&9{,}7338259\\
M'=0{,}621730&m'&.\,.\,.\,.\,.\,.\,.&9{,}7647812
\end{array}
\]
\[
\begin{array}{r@{\;}l}
\theta m'=&0{,}31521514\\
m-\theta m'=&0{,}18913286\\
{}&9{,}2767670
\end{array}
\]
\noindent
{\small\itshape [Editorial addition omitted.]}\par

So
\[
\begin{aligned}
\frac{\rho-\sigma}{\rho+\sigma}&=0{,}7208547+0{,}8859269\operatorname{tg}\psi\\
&=0{,}7536083+0{,}8974447\operatorname{tg}\Psi\\[5pt]
\frac{\rho'-\sigma'}{\rho+\sigma}&=0{,}9974386+1{,}1353112\sec\psi\\
&=1{,}0353119+1{,}1407444\sec\Psi.
\end{aligned}
\]
\noindent 
This equation is satisfied if we set \HistoricalFoot{XI1.}{18}\SourceLeaf{143}\HistoricalHead{138}{L}{PHYSICS.\quad POSTHUMOUS PAPERS.}
\[
\begin{aligned}
\frac{\rho-\sigma}{\rho+\sigma}&=+1{,}8334367\\[4pt]
\psi&=321^{0}\,28'\,13''{,}40\\
\Psi&=320^{0}\,16'\,8''{,}79\\[4pt]
\frac{\rho'-\sigma'}{\rho+\sigma}&=+2{,}8200047.
\end{aligned}
\]
\nopagebreak[4]\begin{center}\rule{.25\linewidth}{.4pt}\end{center}
\par\endgroup

\par\noindent[\textit{Editorial passage by Clemens Schaefer and Hans Boegehold omitted.}]\par
%% ---- begin parts/dioptrik_VI_148_149.tex (inlined; the line after its last line continues the line that input it)
\par\begingroup
\par\Needspace{13\baselineskip}\SourceLeaf{148}\NoSourceHead
\makeatletter\tagsleft@true\let\veqno\@@leqno\makeatother
\par\Needspace{7\baselineskip}\begin{center}
[VI.]\par\bigskip
\textbf{REFLECTION FROM THE REAR SURFACE OF A LENS.}\par\medskip
\rule{.44\linewidth}{.4pt}\par
[From Notebook 19, Be, p. 230.]\par
\rule{.44\linewidth}{.4pt}
\end{center}\nopagebreak[4]
\begin{center}
\GaussFigure{e-027}{\begin{tikzpicture}[x=.011cm,y=.011cm,line width=.45pt]
\draw (48,0)--(1015,0);
\draw (187,172) .. controls (139,128) and (113,57) .. (113,0)
 .. controls (113,-65) and (144,-130) .. (188,-173);
\draw (187,172) .. controls (211,99) and (219,52) .. (219,0)
 .. controls (219,-65) and (210,-127) .. (188,-173);
\draw (142,6)--(142,-6);
\draw (434,10)--(434,-10);
\draw (962,10)--(962,-10);
\node[below,inner sep=2pt] at (142,-5) {$E$};
\node[below,inner sep=2pt] at (235,-5) {$N$};
\node[below,inner sep=2pt] at (434,-5) {$F$};
\node[below,inner sep=2pt] at (434,-44) {\itshape Focus};
\node[below,inner sep=2pt] at (962,-5) {$E'$};
\end{tikzpicture}}
\end{center}
\noindent
\begin{tabular}{@{}l@{\quad}p{.91\linewidth}@{}}
$r$&radius of the front surface, which meets the axis at $N$,\\
$r^{*}$&radius of the rear surface, at which the reflection takes place,
\end{tabular}
\[
\frac{r}{n-1}=f,\quad\frac{r^{*}}{n}=f^{*}
\]
\noindent 
Thickness $=ne$.

For the system of two refractions and one reflection,
\begin{center}
$F$ is the focus, $E$ the first, $E'$ the second principal point,\\
$E'-E=2F=$ twice the focal length.
\end{center}
\noindent The coordinates are taken as increasing in the direction of travel of the returning rays of light.
\par\Needspace{12\baselineskip}\begin{center}\textbf{\textls[120]{Formulas.}}\end{center}\nopagebreak[4]
\begin{align}
E&=N-\frac{ef}{f-e}\tag*{I.}\\[5pt]
E'&=N+\frac{(f^{*}-e)f}{f^{*}+f-e}\tag*{II.}\\[5pt]
E'-E&=2F=\frac{fff^{*}}{(f-e)(f+f^{*}-e)}.\tag*{III.}
\end{align}
\nopagebreak[4]\begin{center}\rule{.25\linewidth}{.4pt}\end{center}
\par\Needspace{5\baselineskip}\SourceLeaf{149}\HistoricalHead{144}{L}{PHYSICS.\quad POSTHUMOUS PAPERS.}
\par\noindent[\textit{Editorial passage by Clemens Schaefer omitted.}]\par
\nopagebreak[4]\begin{center}\rule{.30\linewidth}{.4pt}\end{center}
\par\endgroup

%% ---- begin parts/dioptrik_letter1_150.tex (inlined; the line after its last line continues the line that input it)
\par\begingroup
\par\Needspace{13\baselineskip}\SourceLeaf{150}\NoSourceHead
\begin{center}
\textbf{\Large\textls[120]{CORRESPONDENCE.}}\par\bigskip
[1.]\par\medskip
\textbf{\textsc{Schumacher} to \textsc{Gauss}.\quad Altona, 10 June 1810.}\par\medskip
\rule{.75\linewidth}{.4pt}\par
[Briefwechsel zwischen \textsc{Gauss} und \textsc{Schumacher} I, p. 43.]\par
\rule{.75\linewidth}{.4pt}
\end{center}\nopagebreak[4]
\noindent\hspace*{\parindent}\{Yet again, my dearest friend! you are being plagued with a letter! And a letter with a request in it, at that. \textsc{Repsold} has already rough-turned his grinding dishes, and, a rare thing with him, just now he has time to start the work. He is too shy to ask himself, but thinks that if you knew the fix he was in, you might help him out. I would gladly calculate his 8-foot objective from \textsc{Klügel}'s theory in \textsc{Gilbert}'s Annal., 1810, issue 3, but I do not trust the formulas of K., who once went on, after giving the most perfect objective, to give the \textls[120]{most perfect of all} (\textit{sic}). I do not have time to check the formulas and go into the whole of dioptrics. So you see what a fix we are in if you do not come to our aid. I think I told you in an earlier letter that the objective is to have a focal length of 8 feet. For the glass to be used, the figures are
\begin{center}
\begingroup\small\setlength{\tabcolsep}{3pt}
\begin{tabular}{cccc l r c r}
mean&refractive&index&of the&crown glass&$1{,}5157$,&dispersion&$0{,}0051$\\
»&»&»&»&flint glass&$1{,}6109$,&»&$0{,}0090$
\end{tabular}\endgroup
\end{center}
\noindent 
. . . . . . . . . . . . . . . . . . . . .\}
\HistoricalFoot{XI1.}{19}
\par\endgroup

%% ---- begin parts/dioptrik_letters2_6_151_154b.tex (inlined; the line after its last line continues the line that input it)
\par\begingroup
\par\Needspace{10\baselineskip}\SourceLeaf{151}\HistoricalHead{146}{L}{PHYSICS.\quad CORRESPONDENCE.}
\begin{center}
[2.]\par\medskip
\textbf{\textsc{Gauss} to \textsc{Schumacher}.\quad Göttingen, 25 June 1810.}\par\medskip
\rule{.75\linewidth}{.4pt}\par
[Briefwechsel zwischen \textsc{Gauss} und \textsc{Schumacher} I, pp. 45~f.]\par
\rule{.75\linewidth}{.4pt}
\end{center}\nopagebreak[4]
\noindent . . . . . . . . . . . . . . . . . . . . .\par
\noindent\hspace*{\parindent}\textsc{Repsold}'s wish for two of the four surfaces to have the same radius cannot be met if the third surface is to have a smaller radius than the second. You can easily see this for yourself if you examine more closely the following 4 formulas, which use \textsc{Repsold}'s figures for refraction and dispersion to give the 4 radii $f,g,f',g'$ when the focal length is to be 96 inches and the aberration due to the shape of the lenses and to color is to be eliminated. This form is my own and, I think, the neatest one can find:
\[
\begin{aligned}
\frac1f&=+0{,}0556255-0{,}0276427\operatorname{tang}\varphi\\[5pt]
\frac1g&=+0{,}0083843+0{,}0276427\operatorname{tang}\varphi\\[5pt]
\frac1{f'}&=+0{,}0129083-0{,}0339803\operatorname{secans}\varphi\\[5pt]
\frac1{g'}&=-0{,}0498917+0{,}0339803\operatorname{secans}\varphi.
\end{aligned}
\]

The angle $\varphi$ can be chosen at will; negative radii indicate \textls[120]{concave} surfaces.

These formulas take no account of the thickness of the lenses. Allowing for it calls for some changes. I have calculated a set of values as precisely as possible to bring the extreme colors in the [rays that run] very close to the axis, and at the same time the middle [rays] that [run] at a distance of 2 inches from the axis, together at exactly one point, and I have set myself the condition that the 2\textsuperscript{nd} and 3\textsuperscript{rd} surfaces should not differ much; the more different one makes them, the smaller the radius of the first surface, and one wants to avoid small radii as much [as] possible.
\par\Needspace{10\baselineskip}\SourceLeaf{152}\HistoricalHead{147}{R}{GAUSS, SCHUMACHER.}
\begin{center}
Dimensions for a doublet objective with a focal length of 96 inches,\\
an aperture of 5 inches:
\end{center}
\begingroup\small
\[
\begin{array}{r@{\;}c@{\quad}c}
&&\text{Axial thickness}\\[-2pt]
\begin{array}{r}\text{Radii of the surfaces of the convex lens}\\\vphantom{42}\end{array}
&\left.\begin{array}{r@{\,}l}26^{\mathrm{Zoll}}&{,}202\\42&{,}972\end{array}\right\}&0{,}21\\[7pt]
\begin{array}{r}\text{of the concave lens}\\\vphantom{100}\end{array}
&\left.\begin{array}{r@{\,}l}39&{,}985\\100&{,}845\end{array}\right\}&0{,}11
\end{array}
\]\endgroup

I am convinced that if the refraction and dispersion are exactly as \textsc{Repsold} found them, and the surfaces turn out to be exactly spherical, this lens is bound to give very good results. . . . . . . . .
\bigskip\par\Needspace{7\baselineskip}\begin{center}
[3.]\par\medskip
\textbf{\textsc{Schumacher} to \textsc{Gauss}.}\par\medskip
\rule{.75\linewidth}{.4pt}\par
[Briefwechsel zwischen \textsc{Gauss} und \textsc{Schumacher} I, p. 52.]\par
\rule{.75\linewidth}{.4pt}
\end{center}\nopagebreak[4]
\noindent . . . . . . . . . . . . . . . . . . . . .\par
\noindent\hspace*{\parindent}\{\textsc{Repsold} has now, after much trouble, made two objectives from your formula. One is poor, the other better. It is not possible to judge it fully yet, since it is not mounted firmly enough. The chief reason it did not turn out well is probably that the lenses are so thin that they bend during polishing and lose their shape. The focal length agrees with the calculated one to within $0{,}005$ of a foot. He will let you know the minimum thickness of the lenses, below which they cannot go without bending, and then ask you to modify your formulas accordingly.
\begin{flushright}6 September [1810].\end{flushright}
\noindent . . . . . . . . . . . . . . . . . . . . .\par
\noindent\hspace*{\parindent}\textsc{Repsold} has finished the mounting now. Stopped down by $\frac12$ inch, it now does as much as the 6-foot one you saw at the observatory here, but no more, though it really ought to. It is an excellent telescope all the same, but would surely do more if the lenses had not \HistoricalFoot{}{19\textsuperscript{*}}\HistoricalHead{148}{L}{PHYSICS.\quad CORRESPONDENCE.}\SourceLeaf{153}bent. \textsc{Repsold} wants the formulas adapted to the decimal division of the foot and to the aperture he can make, $=0^{\mathrm F}{,}38$, so that the convex lens at the axis
\begin{center}can be $0^{\mathrm F}{,}025$ thick,\end{center}
\noindent and the concave lens likewise at the axis
\begin{center}can be $0^{\mathrm F}{,}018$;\end{center}
\noindent instead of the mere $0^{\mathrm F}{,}009$ you assumed for the latter, for example, in your calculation.

The telescope, now finished, has at the axis
\begin{center}
for the convex one $0^{\mathrm F}{,}021$,\\
for the concave one $0^{\mathrm F}{,}012$,
\end{center}
\noindent a focal length $=8^{\mathrm F}{,}06$. It still shows a little color on fixed stars. . . . . . .\}
\bigskip\par\Needspace{12\baselineskip}\begin{center}
[4.]\par\medskip
\textbf{\textsc{Gauss} to \textsc{Schumacher}.\quad Göttingen, 6 October 1810.}\par\medskip
\rule{.75\linewidth}{.4pt}\par
[Briefwechsel zwischen \textsc{Gauss} und \textsc{Schumacher} I, p. 54.]\par
\rule{.75\linewidth}{.4pt}
\end{center}\nopagebreak[4]
\noindent . . . . . . . . . . . . . . . . . . . . .\par
\noindent\hspace*{\parindent}I am sorry that the objective \textsc{Repsold} ground did not turn out quite as he expected. I will do the calculation again for somewhat thicker lenses, which I have not yet got around to, since I misplaced the papers relating to my first calculation and have so far had no time to get back into it from scratch. But I believe that making the lenses a little thicker will change the dimensions only slightly. . . . . . . . . . . . . . . .
\bigskip\par\Needspace{7\baselineskip}\begin{center}
[5.]\par\medskip
\textbf{\textsc{Schumacher} to \textsc{Gauss}.\quad Altona, 10 November 1810.}\par\medskip
\rule{.75\linewidth}{.4pt}\par
[Briefwechsel zwischen \textsc{Gauss} und \textsc{Schumacher} I, p. 58.]\par
\rule{.75\linewidth}{.4pt}
\end{center}\nopagebreak[4]
\noindent\hspace*{\parindent}\{\textsc{Repsold} has now finished a second objective from your formulas, my dearest friend, and it performs \HistoricalHead{149}{R}{GAUSS, SCHUMACHER, OLBERS.}\SourceLeaf{154}splendidly even though the glass has streaks in it. It is already in the transit instrument and shows Mizar as a double star in broad daylight. The two stars are less than $20''$ apart. All stars of the fourth magnitude can now be observed by day. He is very grateful to you, but as he is getting French flint glass from \textsc{Cruynes} and \textsc{Lauçon}, he will soon have to petition you most humbly for new dimensions to suit the new refraction and dispersion? Won't you publish your formulas? . . . . . . .\}
\bigskip\par\Needspace{7\baselineskip}\begin{center}
[6.]\par\medskip
\textbf{\textsc{Gauss} to \textsc{Schumacher}.\quad Göttingen, 6 January 1811.}\par\medskip
\rule{.75\linewidth}{.4pt}\par
[Briefwechsel zwischen \textsc{Gauss} und \textsc{Schumacher} I, p. 61.]\par
\rule{.75\linewidth}{.4pt}
\end{center}\nopagebreak[4]
\noindent . . . . . . . . . . . . . . . . . . . . .\par
\noindent\hspace*{\parindent}I am very glad \textsc{Repsold}'s lens turned out so well. When he has received the French flint glass and tested its dispersive power by experiment, I will gladly calculate the curvatures of the lenses from it. But I must ask you then to send me again, at the same time, the dimensions of the lens ground to my figures, since for all my searching I have not been able to find them, and otherwise I would have a much longer job if I had to start right from the beginning. . . . . . . . . .
\par\endgroup

%% ---- begin parts/dioptrik_letters7_10_154c_156.tex (inlined; the line after its last line continues the line that input it)
\par\begingroup
\HistoricalHead{149}{R}{GAUSS, SCHUMACHER, OLBERS.}
\par\Needspace{12\baselineskip}\begin{center}
[7.]\par\medskip
\textbf{\textsc{Olbers} to \textsc{Gauss}.\quad Bremen, 10 July 1813.}\par\medskip
\rule{.80\linewidth}{.4pt}\par
[\textsc{Wilhelm Olbers}, Sein Leben und seine Werke II\,1, p. 524.]\par
\rule{.80\linewidth}{.4pt}
\end{center}\nopagebreak[4]
\noindent\{. . . . . . . . . . . . . . . . . . . . .\par
\noindent\hspace*{\parindent}Let me take this opportunity to ask for your advice. It seems to me that we make the apertures of our nonachromatic comet seekers far too large, so that the definition and sharpness of the image suffer without any gain in light. For lenses of equal transparency, the brightness of a telescope varies as the square of the diameter of the objective only as long as the pencil of rays that comes out of \HistoricalHead{150}{L}{PHYSICS.\quad CORRESPONDENCE.}\SourceLeaf{155}the last eyepiece lens is smaller in diameter than the pupil of our eye. Even at night the diameter of our pupil will not be much more than $2\frac12$ Paris lines. Now if a comet seeker magnifies $m$ times and our pupil has diameter $=d$, then $md$ is the only useful aperture for the comet seeker. So with 8-fold magnification and assuming $d=2\frac12$ lines, we would have $md=20$ lines. If the aperture is larger, there is no gain in light; the pencil of rays merely grows larger in diameter than the opening of our pupil can admit. So it seems to me that we should never make the objectives of our comet seekers wider than 2 inches, or, if we want to magnify 10 times, at most $2\frac12$ inches. \textsc{Ramsden}'s are much wider. . . . . . .\}
\bigskip\par\Needspace{7\baselineskip}\begin{center}
[8.]\par\medskip
\textbf{\textsc{Gauss} to \textsc{Olbers}.\quad Göttingen, 13 September 1813.}\par\medskip
\rule{.80\linewidth}{.4pt}\par
[\textsc{Wilhelm Olbers}, Sein Leben und seine Werke II\,1, p. 530.]\par
\rule{.80\linewidth}{.4pt}
\end{center}\nopagebreak[4]
\noindent . . . . . . . . . . . . . . . . . . . . .\par
\noindent\hspace*{\parindent}Your observation about the objectives of telescopes with low magnification is very well founded. Take two comet seekers alike in all other respects, one with an objective just equal to the product of the magnification and the largest opening of the pupil, the other with a larger one. The former has the distinct advantage of being \textls[120]{lighter} and cheaper, and the other does no better, provided that \textls[120]{the eye is exactly in the right place.} But as soon as this condition is no longer met, the latter does give a slightly less sharp image, but there is no loss in brightness, whereas with the former it is the other way around. So I think it is a good idea after all to make the opening of the objective \textls[120]{somewhat} larger than that product, but not as large as in most of the comet seekers I have handled. . . . . . .
\par\Needspace{10\baselineskip}\SourceLeaf{156}\HistoricalHead{151}{R}{GAUSS TO SCHUMACHER AND ENCKE.}
\begin{center}
[9.]\par\medskip
\textbf{\textsc{Gauss} to \textsc{Schumacher}.\quad Göttingen, 7 June 1836.}\par\medskip
\rule{.75\linewidth}{.4pt}\par
[Briefwechsel zwischen \textsc{Gauss} und \textsc{Schumacher} III, p. 62.]\par
\rule{.75\linewidth}{.4pt}
\end{center}\nopagebreak[4]
\noindent . . . . . . . . . . . . . . . . . . . . .\par
\noindent\hspace*{\parindent}In the last week I have spent a good deal of time on optical experiments, particularly the very interesting diffraction experiments. \textsc{Schwerdt} has done a great deal in this field to derive these highly varied phenomena from a single principle, after \textsc{Fraunhofer} first opened the way to their study. Still, much remains to be done before the theory can be considered complete and exhaustive.
\bigskip\par\Needspace{7\baselineskip}\begin{center}
[10.]\par\medskip
\textbf{\textsc{Gauss} to \textsc{Encke}.\quad Göttingen, 3 June 1836.}
\end{center}\nopagebreak[4]
\noindent . . . . . . . . . . . . . . . . . . . . .\par
\noindent\hspace*{\parindent}In the last few weeks I have started doing some work on optical investigations, particularly diffraction experiments; these rich subjects are beginning to interest me almost as much as the magnetic and electromagnetic ones. In the meantime the work on the latter has kept going, and we will soon [have to] repeat, with much stronger apparatus still, the interesting experiments on induction by terrestrial magnetism alone that we already made in March 1835 with weaker and in March 1836 with stronger [apparatus], so that we can reduce everything to accurate numerical values. In these and the experiments connected with them, \textls[120]{a German mile} of covered wire in all will be used in my inductor, my new multiplier, and a large induction wheel.\par
\noindent . . . . . . . . . . . . . . . . . . . . .
\par\endgroup

%% ---- begin parts/dioptrik_letter11_157.tex (inlined; the line after its last line continues the line that input it)
\par\begingroup
\par\Needspace{10\baselineskip}\SourceLeaf{157}\HistoricalHead{152}{L}{PHYSICS.\quad CORRESPONDENCE.}
\begin{center}
[11.]\par\medskip
\textbf{\textsc{Gauss} to \textsc{Gerling}.\quad Göttingen, 19 January 1840.}
\end{center}\nopagebreak[4]
\noindent . . . . . . . . . . . . . . . . . . . . .\par
\noindent\hspace*{\parindent}On one point I think you are doing Mr. \textsc{März} an injustice, I mean about the solar filters. At full aperture and with the sun high, any glass will crack. A solar filter on my transit instrument cracked too, right at the beginning; but I soon saw that it could not be otherwise, and so I immediately made fine paper aperture caps myself for the transit instrument and meridian circle. I find the theory of this nowhere discussed, and it seems that some physicists have quite wrong ideas about it: if I am not mistaken, \textsc{Munke} (or was it \textsc{Littrow}?) considered [it] something of a miracle a few years ago that the spider threads at the focus of a transit instrument do not burn. But that is perfectly natural. In fact, if $m$ is the magnification of a telescope, the focal length is $k$ times the diameter of the objective, and we set the sine of the $\odot$'s diameter $=\frac1{110}$, then, apart from the light lost in passing through the lenses, the intensity of sunlight on an element of area will be:
\begin{center}
\begin{tabular}{@{}l@{\;}l@{\quad}p{.76\linewidth}@{}}
1)&$=mm$&in front of the eyepiece or at the position of the solar filter,\\[4pt]
2)&$=\left(\dfrac{110}{k}\right)^2$&at the focus or at the position of the threads,
\end{tabular}
\end{center}
\noindent 
(that is, taking the intensity of ordinary illumination by the $\odot$ as 1).

On your telescope the focal length is 720 lines and the aperture, when fully open, $=43$ lines, so $k=16\frac34$ and $\frac{110}{k}=6{,}6$. If, then, you use a magnification of 180 times, the first intensity is about 740 times the second; for an ordinary burning glass $k=3$ or so, and even then intensity 1) is almost 25 times as high. If you do not screw on a solar filter and hold a piece of tinder there instead, you will see it catch fire at once.

There is, incidentally, no way at all of changing that intensity if you keep the magnification the same. But if you put on an aperture cap, the cylinder of light in front of the eyepiece becomes that much narrower, and so on the solar filter only \textls[120]{a very small spot is struck}, but there the density of the light is still just as great as before. . . . . .
\par\endgroup

%% ---- begin parts/dioptrik_letters12_13_158_159b.tex (inlined; the line after its last line continues the line that input it)
\par\begingroup
\GaussNewcommand{\DioptrikCurrencyTwelve}{%
\GaussFigure{e-028}{
}}

\par\Needspace{10\baselineskip}\SourceLeaf{158}\HistoricalHead{153}{R}{GAUSS TO ENCKE.}
\begin{center}
[12.]\par\medskip
\textbf{\textsc{Gauss} to \textsc{Encke}.\quad Göttingen, 2 January 1840.}
\end{center}\nopagebreak[4]
\noindent . . . . . . . . . . . . . . . . . . . . .\par
\noindent\hspace*{\parindent}You would also oblige me if you could tell me a little more about \textsc{Plössl}'s work, in particular the so-called dialytic telescopes. Unless I am mistaken, a few years ago I read a reference to you somewhere in an account of a test of them. I would therefore be glad of some advice (especially about telescopes \textls[120]{larger} than those listed in his price catalog) on the main things someone who wanted to buy one like them would need to know: 1) performance, perhaps illustrated with particulars, 2) dimensions, 3) accessories (stand, possibly a micrometer and graduated circles), 4) price, 5) time, how long to wait? If you can give me such information about either \textsc{Plössl} or \textsc{März}, I will be grateful to you; if not, please take the question as not having been asked. I would like to acquire a decent instrument to see with, out of my own pocket if need be, given how little, if anything, is available for the observatory here. Of course, there is no question at all of a telescope as large as yours. Nor would an equatorial mounting be of any use here without a new building, but I would like an azimuth circle and an altitude circle (which, incidentally, need only read to the minute reliably and conveniently), since then (with the help of a table I have calculated) one can find any object \textls[120]{almost as quickly and conveniently} as with an equatorial mounting. So can you advise me, bearing in mind that the scale would have to be such that the cost is at most 1000 \DioptrikCurrencyTwelve, or at least not much more? I have grown a little mistrustful of public recommendations; \textsc{Sartorius} has received a \textsc{Plössl} telescope \HistoricalFoot{XI1.}{20}\HistoricalHead{154}{L}{PHYSICS.\quad CORRESPONDENCE.}\SourceLeaf{159}that he has little good to say about, but I do not know the details. Similarly, \textsc{Meyerstein} had received an objective from \textsc{März} that I would have liked to use as a reading telescope for the magnetometer, since it has larger apertures and higher magnifications than the ones I use now (the magnification was 60 times; I no longer remember the other dimensions exactly). But I was not at all satisfied with the performance of this objective. On the other hand, I have recently had in my hands a few telescopes (only smaller terrestrial draw-tube telescopes, to be sure) by a certain \textsc{Vogtländer} in Vienna, which I found excellent of their kind and decidedly better than \textsc{Frauenhofer} ones of the same size that I own myself. . . . . . . .
\bigskip\par\Needspace{7\baselineskip}\begin{center}
[13.]\par\medskip
\textbf{\textsc{Encke} to \textsc{Gauss}.\quad Berlin, 12 January 1840.}
\end{center}\nopagebreak[4]
\noindent\{. . . . . . . . . . . . . . . . . . . . .\par
\noindent\hspace*{\parindent}Of \textsc{Plössl}'s work I know only a small two-foot telescope, one of the first dialytic ones he made, which he presented as one of his better ones to the naturalists in Vienna. It is, in fact, one of the four marked with an asterisk. Mr. von \textsc{Buch} bought it then for 140 gulden and gave it to the observatory here. This telescope really is excellent. It magnifies up to 80 times, and it so delighted \textsc{Hansen} too when he was here that he immediately decided to send for one himself. I have not been able to compare any \textsc{Frauenhofer} telescopes with it, but at the same magnification I much prefer it to our good English three-foot ones. --- I have not seen any larger \textsc{Plössl} telescopes. Several have been purchased for the navigation schools, but were sent straight there. . . . . . .\}
\par\endgroup

%% ---- begin parts/dioptrik_letter14_159c_162.tex (inlined; the line after its last line continues the line that input it)
\par\begingroup
\HistoricalHead{154}{L}{PHYSICS.\quad CORRESPONDENCE.}
\par\Needspace{7\baselineskip}\begin{center}
[14.]\par\medskip
\textbf{\textsc{Gauss} to \textsc{Encke}.\quad Göttingen, 17 September 1840.}\par\medskip
Most esteemed friend!
\end{center}\nopagebreak[4]
\noindent\hspace*{\parindent}My letter today is first of all about \textsc{Plössl}'s so-called dialytic telescopes once more. I would hesitate \HistoricalHead{155}{R}{GAUSS TO ENCKE.}\SourceLeaf{160}to trouble you again about them were I not reassured partly by your tireless kindness, which you have shown so often, and partly by the fact that my further questions concern quite \textls[120]{specific points}.

The main reason I wanted reliable information about those telescopes is that I am thinking of acquiring a portable telescope of somewhat larger dimensions, at my own expense if need be, and I am not sure whether to choose an ordinary Munich one or a dialytic one, since so much is said in praise of the latter. Unfortunately, my efforts to find out anything reliable about the latter have yet to produce a definite result. \textls[120]{Everything} I know about them comes from four sources:

1) Your kind report about a small dialytic telescope, about which, however, you offer nothing \textls[120]{more specific}, but say only \textls[120]{in general} that it is quite excellent and that \textsc{Hansen} was so delighted with it that he decided to acquire a similar one.

2) A similar private report from \textsc{Schumacher}, which is somewhat more specific in that he says that some double stars otherwise hard to resolve came out beautifully as doubles.

3) A paper by \textsc{Jaquin} in \textsc{Baumgartner}'s Zeitschrift, vol. 3, p. 57, which is really very superficial, and as to performance appeals only to the testimony of you, \textsc{Hansen}, and \textsc{Schumacher}, and in particular to the \textls[120]{performance on double stars}. The only thing I learned from it is that \textsc{Plössl} seems to use not two but \textls[120]{three} lenses: a large crown glass lens, a flint glass lens half as wide, and another crown glass lens apparently of the same size. The last two are presumably \textls[120]{close} together and somewhere near the middle of the telescope, but I was sorry to find no clear account of this in the paper.

4) A letter from \textsc{Sartorius}, who had a dialytic telescope costing 340 gulden (20-gulden standard) sent from Vienna to Sicily and is very dissatisfied with it. He says that if it is not worse than a Munich telescope of the same price, it is certainly no better, and \HistoricalFoot{}{20\textsuperscript{*}}\HistoricalHead{156}{L}{PHYSICS.\quad CORRESPONDENCE.}\SourceLeaf{161}complains particularly about the extraordinarily small field of view and the fact that the planets, for example, are not free of color.

At present the subject interests me still more for another, purely theoretical reason than for the one I gave above. I am working on an investigation in dioptrics that I expect to have printed soon, and that has led me to conclude that the whole design of dialytic telescopes may have to be rejected. I regard this conclusion myself with some mistrust, partly because I have never seen such a telescope and my calculations can rest only on uncertain hypotheses, partly because you and \textsc{Schumacher} speak so highly of your instruments.

Even so, that does not quite rule out the possibility that you found the instrument so excellent in \textls[120]{one} respect, better than any other of similar size, that it may have kept you from testing how well it met \textls[120]{other} requirements. Conceivably what it does out of the ordinary in that one respect is merely accidental, that is, not something it does \textls[120]{as} a dialytic telescope, while \textls[120]{as} a dialytic telescope it would nonetheless be bound to have other defects.

I think the clearest way I can explain myself to you is this.

For perfect \textls[120]{achromatism} two conditions must be met.

1) That the red and blue images (as I will call them for short) fall in a single plane normal to the telescope axis.

2) \textls[120]{That they be of the same size.}

\begingroup\raggedright
If the first condition \textls[120]{alone} is met, double stars may appear extremely sharp at the center of the field of view, even if the second condition is far from met, for example if the red and blue images are in the unequal ratio $\frac{51}{50}$ or so. In that case, though, the double stars will no longer look quite clean when viewed at a considerable distance from the center of the field. Larger objects will not be \textls[120]{entirely} satisfactory; to mask this serious defect the field of view will have to be narrowed considerably.\par\endgroup

\par\Needspace{4\baselineskip}\SourceLeaf{162}\HistoricalHead{157}{R}{GAUSS TO ENCKE.}
\noindent\hspace*{\parindent}This all seems to be the case with \textsc{Sartorius}'s telescope.

I cannot find the second condition mentioned even once in any book on optics. The reason may be that in the usual design of achromatic objectives it is met of itself along with the first, if not exactly then so nearly that one does not notice what is lacking. But my theoretical investigation shows that if the crown and flint glass lenses are far apart, it is \textls[120]{impossible} to meet the second condition. Only if one uses \textls[120]{three} lenses and also places the third at a suitable, considerable distance from the second would it be possible to satisfy the condition; I doubt, though, that this point has been dealt with systematically in dialytic telescopes.

What I would ask you, then, is

1) to tell me whether your telescope has a suitably large field of view, such as Munich telescopes give at a similar magnification.

2) Whether double stars with both components bright, Castor for example, still look perfectly clean at a considerable distance from the center, and likewise whether planets \textls[120]{away from the center} are free of color.

If you can point me to any other published sources on dialytic telescopes besides the ones I have mentioned, I would be very grateful to you.

I can find no error in my theoretical conclusions, but I recognize that a priori, especially without any numerical data, one can hardly judge to what degree the defects indicated by theory will make themselves felt in practice. For the time being, please treat what I have said about those theoretical investigations only as a \textls[120]{confidential} communication. I would be very glad of a prompt reply if the weather lets you make the test. . . .
\par\endgroup

%% ---- begin parts/dioptrik_letters15_17_163_165b.tex (inlined; the line after its last line continues the line that input it)
\par\begingroup
\par\Needspace{4\baselineskip}\SourceLeaf{163}\HistoricalHead{158}{L}{PHYSICS.\quad CORRESPONDENCE.}
%% ---- begin parts/dioptrik_letter15_lenses.tex (inlined; the line after its last line continues the line that input it)
\GaussNewcommand{\DioptrikLetterFifteenDiagram}{%
\GaussFigure{e-029}{\begin{tikzpicture}[x=.005in,y=-.005in,line width=.55pt,line cap=round,line join=round]
\draw (42,71) .. controls (315,53) and (620,47) .. (870,33);
\draw (37,178) .. controls (315,179) and (620,188) .. (870,193);
\draw (870,33) .. controls (903,85) and (906,146) .. (870,193)
  .. controls (833,146) and (835,85) .. (870,33);
\draw (565,67) .. controls (578,100) and (581,143) .. (565,174)
  .. controls (549,145) and (548,100) .. (565,67);
\draw (671,66) -- (714,67) .. controls (705,97) and (705,139) .. (715,171)
  -- (670,170) .. controls (680,139) and (680,97) .. (671,66);
\draw (73,122) circle[radius=17];
\draw (132,122) circle[radius=17];
\node[anchor=west,font=\footnotesize\bfseries] at (88,244) {Objective lenses};
\node[anchor=west,font=\footnotesize\bfseries] at (784,244) {Eyepiece.};
\end{tikzpicture}}%
}

\par\Needspace{7\baselineskip}\begin{center}
[15.]\par\medskip
\textbf{\textsc{Gauss} to \textsc{Schumacher}.\quad Göttingen, 9 October 1840.}\par\medskip
\rule{.84\linewidth}{.4pt}\par\smallskip
{\footnotesize [Briefwechsel zwischen \textsc{Gauss} und \textsc{Schumacher} III, Altona 1861, pp. 406, 407.]}\par\smallskip
\rule{.84\linewidth}{.4pt}
\end{center}\nopagebreak[4]
\noindent . . . . . . . . . . . . . . . . . . . . .\par
\noindent\hspace*{\parindent}I have a chance to acquire a dialytic telescope, if I am willing to take it without having seen it first (it is still in Vienna), since the person who ordered it has no need of it now; so I would be glad if you would first tell me a little more about yours. I had thought until now that it had only two (lenses spaced apart), and theoretical considerations show that in that case the whole principle would be no good, that is, that no pure achromatism at all would be possible. But I have looked at a paper by \textsc{Jaquier} in \textsc{Baumgartner}'s journal, an exceedingly superficial paper, by the way, and it appears that there are always 3 objective lenses. Achromatism is indeed possible then, if \textls[120]{all three} are spaced apart.
\begin{center}\DioptrikLetterFifteenDiagram\end{center}
\noindent\hspace*{\parindent}But from the description it seems that the second and third lenses are close together, and then I must again doubt that the achromatism is perfect. Of course I cannot make a sound judgment a priori without precise quantitative data on the three focal lengths of the three lenses and the two spacings, so I will not venture to say how far the imperfection that theory points to is still noticeable in practice. Despite this imperfection, such a telescope might show double stars extremely well at the \textls[120]{center of the field of view} and yet fail to meet the \textls[120]{other} requirements we make of a telescope. So would you please look, for example, at Castor \textls[120]{far from the center} of the field of view and see whether the gap still looks perfectly clear, or whether a planet \textls[120]{far from the center} looks entirely \HistoricalHead{159}{R}{GAUSS, SCHUMACHER.}\SourceLeaf{164}free of color. \textsc{Sartorius} has received a dialytic telescope from \textsc{Plössl}, for 570 gulden I believe, and is \textls[120]{not at all satisfied} with it. Venus showed strong colors, and the field of view, he says, is quite unreasonably small for the available magnifications. Both would agree with the defects that theory points to (as far as theory can go, as I said, without precise quantitative data). . . . . . . .
\par\Needspace{12\baselineskip}\begin{center}
[16.]\par\medskip
\textbf{\textsc{Schumacher} to \textsc{Gauss}.\quad Altona, 12 October 1840.}\par\medskip
\rule{.80\linewidth}{.4pt}\par\smallskip
{\footnotesize \{Briefwechsel zwischen \textsc{Gauss} und \textsc{Schumacher} III, Altona 1861, p. 409.]}\par\smallskip
\rule{.80\linewidth}{.4pt}
\end{center}\nopagebreak[4]
\noindent \{. . . . . . . . . . . . . . . . . . . . .\par
\noindent\hspace*{\parindent}This is how I have fared with dialytic telescopes. A small one of about 57 millimeters aperture that I received from \textsc{Plössl} is excellent, and perhaps does a little better than the \textsc{Fraunhofer} telescopes with a focal length of $2\frac{1}{2}$ feet\textsuperscript{*)}.\begingroup\GaussNewcommand{\thefootnote}{}\footnotetext{*) It shows $\varepsilon$ Bootis cleanly split.}\endgroup I then ordered a larger one with an aperture of 34 or 37 lines (judging by the price, probably the same as \textsc{Sartorius}'s), which did not turn out well at all. 3 or 4 smaller ones that I ordered for friends were very mediocre, as were a couple of the same size (57 millimeters) that I saw in St. Petersburg. Now I have received another of the same kind, which was ordered a couple of years ago, though I no longer know for whom, and which is optically \textls[120]{better} than my telescope, although the metalwork on it is worse. I asked \textsc{Plössl} at once who it was for, since in all that time I had forgotten the order. I have been waiting in vain for a reply for 4 or 5 months, so I think I can let anyone who wants it have it. If you are set on a dialytic telescope, I would strongly recommend \textls[120]{this one}. The price is 140 gulden in convention currency (20-gulden standard), and about 7 marks for shipping. In all \textsc{Plössl} telescopes the two middle lenses are firmly joined, and even cemented together with a substance like mastic\textsuperscript{**)}.\begingroup\GaussNewcommand{\thefootnote}{}\footnotetext{**) According to an oral statement by \textsc{Jacquin}.}\endgroup \textsc{Steinheil} \HistoricalHead{160}{L}{PHYSICS.\quad CORRESPONDENCE.}\SourceLeaf{165}had a telescope here in which the distance of the middle lenses both from each other and from the objective lens could be varied, and thought, if I remember rightly, that he could correct the aberration due to the spherical shape by moving one middle lens, and the achromatism by moving the other. The unfavorable weather has not yet let me make the test you suggested, but I will report on it as soon as I have made it.

All the dialytic telescopes I have seen have a very small field of view, probably so that the distortion of the image at the edges will not be so noticeable. They all have \textls[120]{one} simple objective lens and, in the middle, \textls[120]{two} firmly joined lenses that in no case can be adjusted relative to each other. In just one telescope their position relative to the objective lens could be changed by means of 3 screws, within narrow limits, of course. . . . . . . .\}
\par\Needspace{7\baselineskip}\begin{center}
[17.]\par\medskip
\textbf{\textsc{Gauss} to \textsc{Gerling}.\quad Göttingen, 24 October 1840.}
\end{center}\nopagebreak[4]
\noindent . . . . . . . . . . . . . . . . . . . . .\par
\noindent\hspace*{\parindent}Theoretical investigations of dialytic telescopes seem to me to show that this whole arrangement is not worth much. It is impossible to achieve perfect achromatism with it. \textls[120]{Only at the center of the field of view} can the images be free of color, not at a considerable distance from the center. So the complaint that these telescopes have a quite unreasonably small field of view seems to be justified as well. Indeed, with large fields of view this error, which theory says is unavoidable, would be all too noticeable. I have never seen one myself, but perhaps I will soon get one. . . . . . . . . .
\par\endgroup

%% ---- begin parts/dioptrik_letters18_21_165c_168.tex (inlined; the line after its last line continues the line that input it)
\par\begingroup
\HistoricalHead{160}{L}{PHYSICS.\quad CORRESPONDENCE.}
%% ---- begin parts/dioptrik_letter21_symbols.tex (inlined; the line after its last line continues the line that input it)
\GaussNewcommand{\DioptrikCurrencyTwentyOne}{%
\GaussFigure{e-030}{
}}

\par\Needspace{7\baselineskip}\begin{center}
[18.]\par\medskip
\textbf{\textsc{Encke} to \textsc{Gauss}.\quad Berlin, 30 October 1840.}
\end{center}\nopagebreak[4]
\noindent \{. . . . . . . . . . . . . . . . . . . . .\par
\noindent\hspace*{\parindent}On the dialytic principle I know of only one paper by \textsc{Rogers} in the Memoirs of the Astronomical Society of London, Vol. III, p. 229: \textit{On} \HistoricalHead{161}{R}{GAUSS TO ENCKE.}\SourceLeaf{166}\textit{the construction of large achromatic telescopes}, by \textsc{Alexander Rogers}; Read Apr. 11. 1828. — It is this paper that gave rise to a question of priority between \textsc{Rogers} and \textsc{Plössl}, which I believe must be decided in the former's favor. I had tried earlier to learn something of the theory, and I find that I wrote a note beside \textsc{Rogers}'s proposal to the effect that either the angles at which the differently colored rays come together or the points at which they intersect the axis differ too much for one to expect a good result. It seemed to me that \textsc{Plössl} had compensated for these drawbacks as far as possible in practice, with some mechanical adjustment and by trying to find the best distance at which to set each eyepiece from the compound lens. I was exceedingly glad that your investigation also showed drawbacks in the design. . . . . . . .\}
\par\Needspace{7\baselineskip}\begin{center}
[19.]\par\medskip
\textbf{\textsc{Gauss} to \textsc{Encke}.\quad Göttingen, 23 December 1840.}
\end{center}\nopagebreak[4]
\noindent\hspace*{\parindent}As I send the dialytic telescope back to you with this letter, my most esteemed friend, I offer you my deepest thanks and must also ask you to forgive me for keeping it so long. The reason was that almost at the same time as it arrived, I received word from \textsc{Schumacher} that he had sent me a very similar one (a new one, ordered 4 years ago but now available). As this gave me the welcome opportunity to compare two instruments side by side, and I could expect the instrument any day, one day after another went by in fruitless waiting. It turned out afterward that it had first lain for a long time at the forwarding agent's in Hamburg and had spent almost 3 weeks in transit by freight; it arrived only 8 days ago, and at first it was quite unusable because of several faults in the mechanical work. Those have now been put right, and so I have made some comparisons, though only on objects here on earth. The terrestrial eyepieces perform so much alike on the two instruments that I can point to no difference. The strong\HistoricalFoot{XI\textsubscript{1}.}{21}\HistoricalHead{162}{L}{PHYSICS.\quad CORRESPONDENCE.}\SourceLeaf{167}est astronomical eyepieces, on the other hand, show a difference, though not a large one, in favor of your instrument. But the highest magnifications are not the same in the two instruments; on yours I had previously measured the highest and found it to be $=99$ (the lower one 62); on the other I have not yet measured it, but it is plainly lower, perhaps, as \textsc{Plössl}'s catalog says, 85. Since the threads of the eyepiece inserts are nearly the same on the two instruments, I could easily screw the eyepiece from yours into the other instrument, and then, as far as I could judge, the performance was exactly the same as on yours. I intend to keep that instrument, and I think I will have a new eyepiece made for it later, since, as far as I can judge from theory at present, \textsc{Plössl}'s are not arranged the way the theory calls for. I think that, at least at the lower magnification, a different eyepiece arrangement will give a larger field of view \textls[120]{without any other drawback}.

What I wrote to you earlier, namely that the image produced [by] a dialytic arrangement of objective lenses \textls[120]{cannot be} free of color, remains indisputably true; but a theory that goes deeper has convinced me that the eyepiece lenses [can] cancel this out, and that a perfectly color-free image is possible \textls[120]{in the eye}, which is, after all, the only thing that matters in the end. With an objective of the usual design this is theoretically impossible, or at least not possible for more than one eyepiece insert. I have added some remarks on this to a memoir that I submitted to the Society of Sciences and that is already in press; 2 sheets [have been] printed already. The memoir deals with a way of treating the elements of dioptrics that has been my own for 40–45 years; the only reason I have held back from publishing anything about it until now is that the subject seemed altogether too elementary to me. Still, it may not be superfluous after all, since there is an inaccuracy, I might say a crudity, in the usual way of carrying out dioptric calculations that sorely offends the mathematical sense. \textsc{Bessel}, it seems to me, is the first who has tried to bring a decent degree of precision to dioptric experiments \HistoricalHead{163}{R}{GAUSS, ENCKE, GERLING.}\SourceLeaf{168}on lenses already made; one cannot help wondering, though, how he fell into the error of supposing that the phenomena with an objective of finite thickness would be exactly the same as with a lens of infinitely small thickness, of the same focal length, placed at the optical center of the former. As a result of this error he has ended up with a quite wrong focal length, and I would not be surprised if the error, instead of being (by his estimate) $\frac{1}{75000}$, were $\frac{1}{1500}$. I must ask you, by the way, to take this simply as something I have told \textls[120]{you alone in confidence}.
\par\noindent . . . . . . . . . . . . . . . . . . . . .
\par\Needspace{7\baselineskip}\begin{center}
[20.]\par\medskip
\textbf{\textsc{Encke} to \textsc{Gauss}.\quad Berlin, 31 December 1840.}
\end{center}\nopagebreak[4]
\noindent \{. . . . . . . . . . . . . . . . . . . . .\par
\noindent\hspace*{\parindent}I look forward to your new paper on the dialytic telescope all the more eagerly because you spoke to me as early as 1812 of your dissatisfaction with the way such problems are treated, and so I may hope that in this field too, as in every one you enter, the new and true way will be shown. . . . . . . .\}
\par\Needspace{7\baselineskip}\begin{center}
[21.]\par\medskip
\textbf{\textsc{Gauss} to \textsc{Gerling}.\quad Göttingen, 12 May 1841.}
\end{center}\nopagebreak[4]
\noindent . . . . . . . . . . . . . . . . . . . . .\par
\noindent\hspace*{\parindent}Last winter I bought a small dialytic telescope (cost approx. 100 \DioptrikCurrencyTwentyOne) whose easy handling and whose image, already clear for its kind, give me much pleasure when I look at the \DioptrikMoonTwentyOne. . . . . . . .
\par\endgroup

%% ---- begin parts/dioptrik_letter22_169_170a.tex (inlined; the line after its last line continues the line that input it)
\par\begingroup
\par\Needspace{14\baselineskip}\SourceLeaf{169}\HistoricalHead{164}{L}{PHYSICS.\quad CORRESPONDENCE.}
%% ---- begin parts/dioptrik_letter22_rays.tex (inlined; the line after its last line continues the line that input it)
\GaussNewcommand{\DioptrikLetterTwentyTwoDiagram}{%
\GaussFigure{e-032}{\begin{tikzpicture}[x=.0058in,y=-.0058in,line width=.55pt,line cap=round,line join=round]
\draw (39,63) .. controls (20,91) and (22,130) .. (42,155)
 .. controls (61,130) and (59,94) .. (39,63);
\draw (39,63) -- (636,118) -- (770,130) -- (870,51);
\draw (42,155) -- (636,118) -- (759,110);
\draw (779,106) -- (869,34);
\draw (765,38) .. controls (749,60) and (748,105) .. (770,130)
 .. controls (786,104) and (782,65) .. (765,38);
\draw (632,62) -- (636,118);
\draw (615,74) -- (650,72);
\node[anchor=south,font=\small] at (39,62) {$C$};
\node[anchor=north,font=\small] at (42,156) {$D$};
\node[anchor=south,font=\small] at (631,61) {$A$};
\node[anchor=north,font=\small] at (638,120) {$B$};
\node[anchor=south,font=\small] at (765,37) {$E$};
\node[font=\small] at (113,106) {$2$};
\node[font=\small] at (705,90) {$1$};
\node[font=\small] at (820,87) {$3$};
\end{tikzpicture}}%
}

\par\Needspace{7\baselineskip}\begin{center}
[22.]\par\medskip
\textbf{\textsc{Gauss} to \textsc{Schumacher}.\quad Göttingen, 27 June 1846.}\par\medskip
\rule{.82\linewidth}{.4pt}\par\smallskip
{\footnotesize [Briefwechsel zwischen \textsc{Gauss} und \textsc{Schumacher} V, Altona 1863, p. 170.]}\par\smallskip
\rule{.82\linewidth}{.4pt}
\end{center}\nopagebreak[4]
\noindent . . . . . . . . . . . . . . . . . . . . .\par
\noindent\hspace*{\parindent}I do want to pass on one observation, though, that occurred to me in connection with my lecture this time; I have not had time just now to look up the relevant passage in \textsc{Piper}'s manuscript, but I remember that in an earlier letter you mentioned the subject as coming up in the manuscript.

It is the proposition that in using telescopes the nearsighted observer has the advantage over the farsighted one, because they get a higher magnification. You pointed out quite rightly that telescopes of \textsc{Galileo}'s design must be excepted, since the opposite holds for them, and I had in any case excluded these telescopes altogether from my lecture at the outset. But the closer examination I made this time shows that the proposition is wrong even for astronomical telescopes, or, if you prefer, that it is true only under certain conditions. The matter really is a little tricky, so perhaps you will find it interesting if I dwell on it a little. It is quite true that when looking at an \textls[120]{object} through a magnifying glass, a nearsighted observer has the advantage over a farsighted one, since they can get closer with the magnifying glass and so get a higher magnification. In an astronomical telescope the eyepiece lens is a magnifying glass through which one views the image formed by the objective, and as we know, the nearsighted observer brings the magnifying glass closer to the object (this image). Does not my earlier claim therefore seem to be absolutely right?

And yet it is not.
\begin{center}\DioptrikLetterTwentyTwoDiagram\end{center}
\noindent\hspace*{\parindent}Let $CD$ be the objective, $AB$ the image of an object, and $E$ the eyepiece. \HistoricalHead{165}{R}{GAUSS TO SCHUMACHER AND OLBERS.}\SourceLeaf{170}Now I say that it makes a difference whether $AB$ is an actual object or an image formed by $CD$. In the first case each point of $AB$ sends out rays, for example, \textls[120]{in all} directions, in the second \textls[120]{only within} the conical region 1, which has the same aperture as the conical region $BCD=2$. After passing through $E$ those rays fill a bounded region 3, cylindrical for farsighted eyes, conical (possibly issuing from an apex, 5 inches away in my case, for example) [for nearsighted eyes], and the eye should be placed where the axis of this cylinder or cone meets the axis of the telescope, so as to catch all the rays as well as possible. This is called the position of the eye. Now this position of the eye (as closer examination shows) is a very little farther from the eyepiece at the setting for a nearsighted eye than at the one for a farsighted eye, and this \textls[120]{more} than makes up for the nearsighted observer's bringing the eyepiece closer to the image formed by the object, so that if the nearsighted observer really puts their eye exactly at the position for their eye, they do in fact get a slightly lower magnification than the farsighted observer. . . . . . . .
\par\endgroup

%% ---- begin parts/dioptrik_letter23_170b_171.tex (inlined; the line after its last line continues the line that input it)
\par\begingroup
\HistoricalHead{165}{R}{GAUSS TO SCHUMACHER AND OLBERS.}
\par\Needspace{7\baselineskip}\begin{center}
[23.]\par\medskip
\textbf{\textsc{Gauss} to \textsc{Olbers}.\quad Göttingen, 25 January 1832.}\par\medskip
\rule{.78\linewidth}{.4pt}\par\smallskip
{\footnotesize [\textsc{Wilhelm Olbers}, Sein Leben und seine Werke II, 2, 1900, p. 581.]}\par\smallskip
\rule{.78\linewidth}{.4pt}
\end{center}\nopagebreak[4]
\noindent . . . . . . . . . . . . . . . . . . . . .\par
\noindent\hspace*{\parindent}You may have seen a while ago in the G. G. A. that the prize for improved photometers could not be awarded, even though two papers had been submitted. The second, whose author, by the way, could be guessed with near certainty, has some original features, including a proposal based on an idea that is in itself very ingenious but that I found did not stand up to closer examination. Besides, I cannot deny that it seems to me that all methods based on weakening the light until it disappears from view for a given eye could yield only very crude results; at any rate, \HistoricalHead{166}{L}{PHYSICS.\quad CORRESPONDENCE.}\SourceLeaf{171}one should begin by testing how closely the results from them agree with one another, and do so with a few hundred measurements, not 3 or 6. I am inclined to believe that whenever the faintest visible light is to serve as the unit, uncertainties of 30 percent or more will be unavoidable.

I have thought up a method based on a different principle, in which the eye has only to judge whether two objects that it always sees side by side in the telescope's field of view are equal or unequal, and I have told our friend \textsc{Gerling} the main ideas. I hope he will put his great practical talent to work carrying out the idea. You know, by the way, that (at my suggestion) the problem has been posed once again. . . . . . . . . . . . . . . . . . . . .

To come back once more to photometry. I suspect that the judgment—equal brightness? or unequal?—can be made with quite considerable precision, at least with more than any other procedure allows, provided the objects do not differ greatly in color. In the opposite case, for example when red is to be compared with green, that will of course no longer hold. But I really have no very clear notion of \textls[120]{what} equal brightness actually means here. With like colors one sees it directly; but unlike colors, as sensations, can hardly be compared for equality of brightness at all. In the end there is probably nothing for it but to count a red star and a green one as equally bright if the same aliquot part marks the limit of what can be sensed. Something similar then holds for the specific brightness of differently colored surfaces, where the principle has already been used by \textsc{Newton} too. In the astronomical application, though, it may not matter \textls[120]{so very much}, since stars of markedly different colors are, after all, only the rarer exceptions. But there may well be much that is subjective about this. There might be eyes, perhaps, though not human ones, for which violet light (in that sense) would be much brighter than yellow light. But forgive me, dear \textsc{Olbers}, for my half-formed doubts, since you yourself have studied these matters much more than I have. . . . . . . .
\par\endgroup

%% ---- begin parts/dioptrik_letter24_172_173a.tex (inlined; the line after its last line continues the line that input it)
\par\begingroup
\par\Needspace{10\baselineskip}\SourceLeaf{172}\HistoricalHead{167}{R}{GAUSS TO OLBERS.}
\begin{center}
[24.]\par\medskip
\textbf{\textsc{Gauss} to \textsc{Olbers}.\quad Göttingen, 18 February 1832.}\par\medskip
\rule{.78\linewidth}{.4pt}\par\smallskip
{\footnotesize [\textsc{Wilhelm Olbers}, Sein Leben und seine Werke II, 2, 1900, p. 584.]}\par\smallskip
\rule{.78\linewidth}{.4pt}
\end{center}\nopagebreak[4]
\noindent . . . . . . . . . . . . . . . . . . . . . .\par
\noindent\hspace*{\parindent}Perhaps it will give you a little diversion if I tell you my basic idea for a photometer, as I described it to \textsc{Gerling}. Imagine a reflecting sextant modified so that the small mirror has no coating at all but reflects only from its glass surfaces, with both mirrors \textls[120]{easily} as large as the objective of the telescope and the large one also as wide as it needs to be for the extreme cases of angular distance between two stars to be compared, so that \textls[120]{every} point of the objective gets light. Set the sextant as if you meant to measure that distance, so that the two images appear close to each other. Let the original light intensities of the stars $A,B$ be $a$ and $b$, and the intensity of the light of their images $\alpha a,\,\beta b$, where $\alpha$ and $\beta$ depend on the aperture of the objective and the imperfect transparency of the glass, and $\beta$ also depends on the angular distance between the stars. But beyond the small mirror there is a further device that lets you reduce the light seen directly to any fraction $=\mu$ by admitting light through only a sector $=\mu\times360^{0}$ rather than the full objective. Determine this $\mu$ so that both images appear equally bright; then we have
\[
\mu\alpha a=\beta b.
\]
\noindent 
Now make a second trial, reversing the sextant so that you see by reflection the star you saw directly before. Let $\mu'$ take the place of $\mu$ in this second trial. Then we have
\[
\mu'\alpha b=\beta a.
\]
\noindent 
If $a=b$ originally, one will necessarily find $\mu'=\mu$, and vice versa; but if $a,b$ are unequal, then we have
\[
a:b=\beta:\mu\alpha=\mu'\alpha:\beta=\sqrt{\mu'}:\sqrt{\mu}.
\]
\noindent 
At the same time $\mu\mu'=\frac{\beta\beta}{\alpha\alpha}$ will always be a \HistoricalHead{168}{L}{PHYSICS.\quad CORRESPONDENCE.}\SourceLeaf{173}quantity that depends only on the angular distance, and from many trials one can find the law that governs it; once that law is known, measurements made only one way will give a result too. This is the basic mathematical idea proper; of course, in place of a large sextant with a small telescope, we must have here a large telescope with a small sextant (just to bring the stars conveniently into the field of view at the same time). . . . . . . . . . . . .
\par\endgroup

%% ---- begin parts/photometer_appendix_173b_175.tex (inlined; the line after its last line continues the line that input it)
\par\begingroup
\HistoricalHead{168}{L}{PHYSICS.\quad CORRESPONDENCE.}
\par\Needspace{12\baselineskip}\begin{center}
\textbf{Appendix to [23.].}\par\medskip
\textbf{\textls[80]{[Prize Question of the Royal Society of Sciences.]}}\par\medskip
\rule{.76\linewidth}{.4pt}\par\smallskip
{\footnotesize Göttingische Gelehrte Anzeigen 1831, issue 196, pp. 1947–1949.}\par\smallskip
\rule{.76\linewidth}{.4pt}
\end{center}
\noindent\hspace*{\parindent}For November of this year [1831], the \textls[120]{mathematical} class had set the main prize for answering the following problem:
\par\noindent . . . . . . . . . . . . . . . . . . . . .\par
\noindent\hspace*{\parindent}Practical astronomy still lacks a means of reliably determining the light intensity of celestial bodies, and the devices previously proposed for this purpose have proved of little use in practice.

Since, however, it would be of great use in many ways to be able to judge with certainty and ease the various gradations of starlight and the changes that occur in it:
\par\begingroup\leftskip=\parindent\parindent=0pt
\noindent the Royal Society of Sciences wishes to receive new proposals, set out in full descriptions, for devices based on photometric principles with which the different degrees of light of the fixed stars can be judged and established with certainty, uniformity, and ease, and whose performance can be understood and assessed from a detailed account of the results yielded by applying them to stars of the most varied magnitudes.\par\endgroup
\noindent Two competing papers had been submitted in response, bearing the mottoes
\par
\noindent\hspace*{\parindent}\begin{tabular}{@{}l@{\quad}l@{}}
No. 1.&To err is human;\\
No. 2.&Through hardships to the stars
\end{tabular}\par
\noindent 
\par\Needspace{4\baselineskip}\SourceLeaf{174}\HistoricalHead{169}{R}{PRIZE QUESTION ON PHOTOMETERS.}
\noindent\hspace*{\parindent}The author of the first paper begins by setting out the principle that, in their opinion, is the only one by which the ratio of the light intensities of celestial bodies can be determined, then gives a detailed description, illustrated with figures, of a device that would allow that ratio to be established, and finally lists the many important benefits that astronomy and physics may expect from reliable and important photometry. — The proposed device is in all essentials the same as the \textsc{Köhler} photometer, which has been known for many years and has not been found very useful when used as it stands; the only difference is that the mechanism is more elaborate. But the paper does not make clear whether the author actually built such a device and tested its performance at the different gradations of starlight, since it gives no practical findings or observations at all from which this might be learned. Since this paper thus took no account of the two main conditions of the problem, it could not be awarded the prize.

The author of the second competing paper, on the other hand, has tried to meet both requirements, not only proposing a new, ingenious, and previously untried way to determine the light ratio with a very simple device, a model of which is included, but also trying to show that it can be used on stars of very different magnitudes by giving the result of a series of observations actually made. But the trials are too few and too little varied to give any assurance yet that the results are correct, and there is no proper theory of the apparatus at all, though one is essential and necessary here. The Royal Society of Sciences therefore could not award the prize to this paper in its present form. Convinced, however, that the author of this paper, who shows originality, practical sense, and considerable mechanical aptitude, would have brought their ideas nearer to completion and established the applicability of the ingeniously chosen apparatus more firmly by making more trials, had the obstacles they mention left them more leisure for these investigations, the Royal Society of Sciences \HistoricalFoot{XI\textsubscript{1}.}{22}\HistoricalHead{170}{L}{PHYSICS.\quad CORRESPONDENCE.}\SourceLeaf{175}finds all the more reason to offer them a chance to develop those ideas further by setting the prize question again, since it may hope that several other competitors will be prompted to devote their investigations to a problem that promises to be of such varied benefit to science. It therefore sets the question ``On determining the light intensity of celestial bodies'' once more for November 1834.\ . . . . . . . .
\par\nobreak\smallskip\nopagebreak[4]\begin{center}\rule{.24\linewidth}{.4pt}\end{center}
\par\endgroup

%% ---- begin parts/acoustics_weber_176_177.tex (inlined; the line after its last line continues the line that input it)
\par\begingroup
\par\Needspace{13\baselineskip}\pdfbookmark[0]{MISCELLANY ON PHYSICS.}{en-div-176-0}\hypertarget{en-div-176-0}{}\zlabel{en-div-176-0}\SourceLeaf{176}\NoSourceHead
\begin{center}
\textbf{\Large MISCELLANY ON PHYSICS.}\par\bigskip
\textbf{\large [ON ACOUSTICS.]}\par\bigskip
\textbf{\large\textls[120]{CORRESPONDENCE.}}\par\bigskip
\textbf{\textsc{Gauss} to \textsc{W. Weber}.}
\end{center}\nopagebreak[4]
\noindent\hspace*{2\parindent}Honored Sir\par
\noindent\hspace*{2\parindent}Highly esteemed Professor

I received your kind letter together with your valuable papers on acoustics at a time when the press of business forced me to put the papers aside for the time being and read them when I had a little more leisure. Now at least the vacation—or rather, in my case, the vacation period—has begun. I have taken up your papers; but however keenly the originality of your work interested me, I soon saw that to judge the wealth of their contents thoroughly, they need and deserve more sustained attention than I can give them at present. But I must not put off any longer offering you my most devoted thanks for kindly sending them and telling you at the same time how glad I am that you are pursuing these interesting investigations with as much zeal as success.

I have always thought that acoustics is one of those parts of mathematical physics in which the most brilliant \HistoricalFoot{}{22\textsuperscript{*}}\HistoricalHead{172}{L}{PHYSICS.\quad CORRESPONDENCE.}\SourceLeaf{177}advances are still to be made. In fact it is a matter only of relations in space and time, so the subject ought to be such that it can be brought wholly under the sway of mathematics; and yet how little we know, how exceedingly little! Even with things that seem most ordinary, we still do not so much as know how to tackle them. All our investigations so far are confined to 1) the speed of propagation and 2) the thickness of the sound waves; the pitch of the tones depends on the ratio of these two quantities. But what distinguishes tones, what is peculiar to them, sometimes called timbre but manifested most wonderfully in what are called articulated sounds, is still wholly unknown territory as far as any mathematically clear understanding goes. It seems that this can depend only on the shape of the sound waves. What an immense field still lies before us here. I am convinced that the human mind will one day open it up and bring to it the same clarity that has been given to the optical sciences. One would even think that for someone who brought together a lively zeal, mathematical ability, a knack for experiment, and enough leisure, it might not be all that hard to shed the first light on this darkness. It is only a matter of showing what the specific differences are for different tones, not in the body that produces the sound and not in the ear, but in the elastic medium between the two. As for the body that produces the sound, \textsc{von Kempelen}'s work of genius has already done so much to prepare the way on this subject that one cannot help wondering that we have come no further since then (in 40 years). I sincerely hope that it will be left to you to break new ground here.

With the assurance of my sincerest esteem, I commend myself to your friendly remembrance
\par\medskip
\noindent\hspace*{\parindent}Göttingen, 2 April 1830.\hfill
\begin{tabular}[t]{@{}c@{}}most respectfully yours\\C. F. \textsc{Gauss}.\end{tabular}\hspace*{\parindent}
\par\nobreak\smallskip\nopagebreak[4]\begin{center}\rule{.25\linewidth}{.4pt}\end{center}
\par\endgroup

%% ---- begin parts/electric_magnetic_letter1_178.tex (inlined; the line after its last line continues the line that input it)
\par\begingroup
\par\Needspace{13\baselineskip}\SourceLeaf{178}\NoSourceHead
\begin{center}
\textbf{\Large [ELECTRICITY AND MAGNETISM.]}\par\bigskip
\textbf{\large\textls[120]{CORRESPONDENCE.}}\par\bigskip
[1.]\par\medskip
\textbf{\textsc{Gauss} to \textsc{W. Weber}.}
\end{center}\nopagebreak[4]
\noindent\hspace*{\parindent}Would you try, dear \textsc{Weber}, to see if you can read a telegraphic test I mean to begin 5 minutes after the time signal? Here is the key:
\[
\GaussNewcommand{\arraystretch}{1.2}\setlength{\arraycolsep}{12pt}
\begin{array}{c||c|c|c|c|c|c}
\hline\hline
{}&-3&-2&-1&+1&+2&+3\\
\hline\hline
-3&y&=&w&f&=&=\\
-2&-&h&a&s&b&-\\
-1&k&d&e&i&g&p\\
+1&v&o&n&r&l&q\\
+2&-&c&t&u&m&-\\
+3&-&-&x&z&-&-.
\end{array}
\]
\noindent 
The empty places can be reserved for the digits and perhaps the period at the end. Thus, for example, $x=+3-1$, that is, three positive impulses and, after a short pause of about 4 seconds, one negative impulse. By positive and negative I mean what is positive and negative on the observatory's magnetometer; whether yours agrees with it or whether you have to read all the signs the other way around, you can tell from today's time signal, which is to be $+$ in the observatory's language.
\par\medskip
\noindent\hspace*{\parindent}[Göttingen], 16 July 1835.\hfill
\begin{tabular}[t]{@{}l@{}}Heartily\\\hspace*{4em}yours G[\textsc{auss}.]\end{tabular}
\hspace*{\parindent}
\par\Needspace{4\baselineskip}\SourceLeaf{179}\HistoricalHead{174}{L}{PHYSICS.\quad CORRESPONDENCE.}
\noindent\hspace*{\parindent} If you cannot read the phrase properly all the way through, I think the only thing to blame will be the short period of oscillation of your needle, which is bound on that account to get into considerable motion before long, even if I make the impulses as short as the arrangement here allows at present. Once we use very heavy needles with a period of oscillation of about 1 minute, this method will, I hope, leave nothing to be desired, and [we will] readily be able to send 4 letters in one minute.
\par\endgroup

%% ---- begin parts/electric_magnetic_letters2_3_179b_182.tex (inlined; the line after its last line continues the line that input it)
\par\begingroup
\HistoricalHead{174}{L}{PHYSICS.\quad CORRESPONDENCE.}
%% ---- begin parts/electric_magnetic_letter3_figures.tex (inlined; the line after its last line continues the line that input it)
\GaussNewcommand{\EMThreeFigOne}{%
\begin{center}
\GaussFigure{e-033}{\begin{tikzpicture}[x=1cm,y=1cm,line width=.55pt]
\draw (0,0) circle (.48);\draw (-.48,0)--(.48,0);
\node at (0,.80){1};\node at (0,.23){$-$};\node at (0,-.23){$+$};
\draw (.56,.36) .. controls (.67,.18) and (.68,.02) .. (.65,-.11);
\draw (.60,.00)--(.65,-.11)--(.71,-.02);
\draw (2.6,0) circle (.48);\node at (2.6,.80){2};\node at (2.6,0){$+$};
\draw (5.2,0) circle (.48);\draw (4.72,0)--(5.68,0);
\node at (5.2,.80){3};\draw (5.2,.26) circle (.085);\node at (5.2,-.23){$+$};
\draw (4.66,.36) .. controls (4.54,.18) and (4.53,.02) .. (4.57,-.11);
\draw (4.51,-.02)--(4.57,-.11)--(4.62,.00);
\end{tikzpicture}}\par\smallskip\textbf{Figure 1.}
\end{center}}
\GaussNewcommand{\EMThreeFigTwo}{%
\begin{center}
\GaussFigure{e-034}{\begin{tikzpicture}[x=1cm,y=1cm,line width=.55pt]
\draw (0,0) circle (.35);\draw (-.35,0)--(.35,0);
\node at (0,.17){$-$};\node at (0,-.17){$+$};
\draw (2.6,0) circle (.7);\draw (2.6,-.7)--(2.6,.7);
\node at (2.25,0){$+$};\node at (2.95,0){$-$};
\end{tikzpicture}}\par\smallskip\textbf{Figure 2.}
\end{center}}
\GaussNewcommand{\EMThreeFigThree}{%
\begin{center}
\GaussFigure{e-035}{\begin{tikzpicture}[x=1cm,y=1cm,line width=.55pt]
\draw (-.08,.28)--(-.08,.82)
 .. controls (-.43,.88) and (-.57,1.27) .. (-.34,1.55)
 .. controls (-.16,1.79) and (.19,1.79) .. (.36,1.54)
 .. controls (.56,1.25) and (.41,.88) .. (.08,.82)
 --(.08,.28)
 .. controls (.43,.21) and (.57,-.15) .. (.34,-.42)
 .. controls (.15,-.66) and (-.18,-.66) .. (-.35,-.42)
 .. controls (-.55,-.13) and (-.42,.21) .. cycle;
\node at (0,1.25){$-$};\node at (0,-.16){$+$};
\node[below] at (0,-.64){\textbf{Elevation.}};
\draw (2.47,1.68)--(2.73,1.68)--(2.73,.82)--(2.66,.82)--(2.66,.28)--(2.73,.28)--(2.73,-.57)--(2.47,-.57)--(2.47,.28)--(2.54,.28)--(2.54,.82)--(2.47,.82)--cycle;
\node at (2.6,1.25){$-$};\node at (2.6,-.16){$+$};
\node[below] at (2.6,-.64){\textbf{Plan.}};
\draw (5.2,.55) circle (.68);\node at (5.2,.55){$+$};
\end{tikzpicture}}\par\smallskip\textbf{Figure 3.}
\end{center}}

\par\Needspace{7\baselineskip}\begin{center}
[2.]\par\medskip
\textbf{\textsc{Gauss} to \textsc{W. Weber}.}
\end{center}\nopagebreak[4]
\noindent . . . . . . . . . . . . . . . . . . . . .\par
\noindent\hspace*{\parindent}A few days ago I tried once more to put charcoal in the galvanic circuit. My old pieces of charcoal (20 years old) did not conduct at all, while pieces freshly heated to a glow offered only a \textls[120]{small} resistance compared with the 13000-foot wire circuit (multiplier and indicator $6000+7000$). But what I found especially remarkable was that \textls[120]{powdered} charcoal (fresh) in a broad, thin layer between two metal plates would \textls[120]{not conduct at all}. I do not know whether others have noticed this too.

Make me happy, my dear \textsc{Weber}, with a letter soon, best of all with news that you will soon be back.
\par\medskip
\noindent\hspace*{\parindent}Göttingen, 10 July 1838.\hfill Your faithful C. F. G.\hspace*{\parindent}
\par\Needspace{7\baselineskip}\begin{center}
[3.]\par\medskip
\textbf{\textsc{Gauss} to \textsc{W. Weber}.}
\end{center}\nopagebreak[4]
\noindent\hspace*{\parindent}\textsc{Sabine} sent me the two copies of the \textit{Observations etc.} intended for the Leipzig magnetic observatory and for you, my dearest friend, along with many others for distribution, several weeks ago, by the not altogether direct route via Hamburg—Berlin—Leipzig; until now I had kept hoping for a chance to send them on to Leipzig, but none has turned up.
\par\Needspace{4\baselineskip}\SourceLeaf{180}\HistoricalHead{175}{R}{GAUSS TO W. WEBER.}
\noindent\hspace*{\parindent}Your experiment, in which you make the electrical difference between zinc and copper directly observable and measurable, has interested me greatly, and I am inclined to think it could be the starting point for advances of the greatest importance in this subject. It makes me feel painfully once again how fine it would have been to work with you in this field.

We cannot yet make any calculations at all about the distribution of electricity on your sphere made of two metals, since we still lack what matters most, namely the \textls[120]{precise} physical principle the calculations have to start from. The first thing would be to try to get on the trail of this principle; once it is found and firmly established, day will suddenly break over the whole subject, and new discoveries will fall into our laps of their own accord, like apples by the bushel from a heavily laden fruit tree.

As you know, 30 years ago \textsc{Poisson} gave the basic equations for how electricity is distributed on a conducting (electrically homogeneous) body, and worked out the consequences for several interesting, though invariably very simple, cases. According to \textsc{Volta}, whose view I could never quite bring myself to believe \textls[120]{before your experiment}, electricity is distributed differently on a composite body than on a homogeneous one, in such a way, for example, that zinc contains more positive electricity when joined to copper than it would if it were joined to zinc of the same shape. But that is scarcely more than knowing nothing as long as we cannot see clearly how great that excess is, both as a whole and in detail, and as yet we lack everything we would need for that. But experiments should be able to put us on the trail, if they are carried out in the greatest variety and with all possible precision. For now I will just set down a couple of unripe thoughts:

1) If instead of your sphere of zinc and copper you took another made of metal, say zinc, and glass, something similar would certainly happen, I think, but with the essential difference that the latter would turn in the same direction whether you brought a positively or a \HistoricalHead{176}{L}{PHYSICS.\quad CORRESPONDENCE.}\SourceLeaf{181}negatively electrified sphere near it, whereas according to what you tell me (and this is precisely what struck me as the most important point), your sphere turns in opposite directions depending on the kind of electricity brought near it.

If this view is right, such a sphere could, I think, be used to measure the strength of the electrification of the acting sphere. That strength is likely to fall off quite rapidly, so to have a measure of it at every instant would meet an important need. The whole arrangement would then look, for example, like this:
\EMThreeFigOne
\noindent 
1 is the zinc–copper sphere, 2 the electrified sphere, 3 the zinc–glass sphere. 1 and 3 are given suitable bifilar suspensions and carry mirrors. The deflection of 3 will be proportional to the square of the quantity of electricity on 2; but how will the deflection of 1 behave? That is just what experiments of many kinds are to show.

2) With very sensitive means of observation, a deflection might show up even if a zinc–copper sphere that is \textls[120]{not} electrified is used in place of the electrified 2, like this:
\EMThreeFigTwo
\noindent\hspace*{\parindent}
For if it is true that whenever zinc and copper are in contact the former has an excess of positive electricity over the latter, then surely two such spheres would have to behave rather like polarized magnets.

\par\Needspace{14\baselineskip}3) Could not just a pair of plates connected by metal also [be] used instead of a sphere made of zinc and copper? suspended like this: \par\Needspace{4\baselineskip}\SourceLeaf{182}\HistoricalHead{177}{R}{GAUSS TO W. WEBER.}
\EMThreeFigThree
\noindent\hspace*{\parindent}
With your electrified sphere you ought, I would think, to be able to give this pair of disks on a bifilar suspension a deflection just as readily as you can give one to your sphere made of two hemispheres, probably even a greater one, and such pairs of disks can be made at much lower cost.

I mentioned \textsc{Poisson}'s work of 1814 above. The mathematical skill it shows deserves every acknowledgment, but I still have some doubts whether the physical basis is quite right. What I mean is whether the action of the elements of electricity on one another, which varies inversely as the square, is \textls[120]{alone} at work here, or whether we must also consider a kind of molecular action that has much more effect, rather as in liquid fluids the mutual gravitation of the parts $\left(\mathrel{::}\frac{1}{dd}\right)$ plays only a secondary role beside forces that act only at immeasurably small distances. This is only a passing thought just now, since I do not have the weight of the \textls[120]{experiments} \textsc{Poisson} brings forward clearly enough in mind. With only an action $\mathrel{::}\frac{1}{dd}$ I cannot form any idea at all of what causes \textsc{Volta}'s fundamental principle; if molecular forces are at work too, one might more readily imagine something accessible to calculation.

But it is time to break off these unripe thoughts—which can ripen (or prove worthless) only when \textls[120]{experience} is brought to bear.

With my warmest regards to your brothers, and likewise to Professor \textsc{Möbius}
\par\medskip
\noindent\hspace*{\parindent}Göttingen, 27 January 1844.\hfill
\begin{tabular}[t]{@{}c@{}}always wholly yours\\C. F. \textsc{Gauss}.\end{tabular}\hspace*{\parindent}
\par\medskip\noindent\hspace*{\parindent}
. . . . . . . . . . .
\par\begin{center}\rule{.25\linewidth}{.4pt}\end{center}
\HistoricalFoot{XI\textsubscript{1}.}{23}
\par\endgroup

%% ---- begin parts/absolute_maasse_articles1_4_183_187a.tex (inlined; the line after its last line continues the line that input it)
\par\begingroup
\NoSourceHead\par\Needspace{13\baselineskip}\SourceLeaf{183}
\begin{center}
{\Large\textls[150]{POSTHUMOUS PAPERS.}}\par\bigskip
REDUCTION\par
OF THE INTERACTIONS BETWEEN GALVANIC CURRENTS\par
AND MAGNETISM TO ABSOLUTE MEASURES.\par\bigskip
\textbf{[First Section.]}\par\medskip
1.
\end{center}\nopagebreak[4]
\noindent\hspace*{\parindent}All purely magnetic phenomena can be explained by assuming two magnetic fluids that act on one another according to simple laws analogous to universal gravitation. The interactions between magnetism and galvanism do not compel us to give up that way of looking at things either: but we must add to the previously known laws of nature, which by themselves do not yet let us explain those phenomena, others that for the time being at least we are to treat as new physical facts, without giving up hope that in the future we will be able to trace them back to still simpler fundamental laws.

\begin{center}2.\end{center}\nopagebreak[4]
\noindent\hspace*{\parindent}We have to start with the simpler cases in any difficult and complicated action of nature, so in the present investigation we will confine ourselves to galvanic currents in conductors whose cross sections are very small, so that we can take these cross sections as physical points, or set aside the differences in the distances of the individual points of a cross section from an external point on which the current acts. The current-bearing conductor can \HistoricalHead{179}{R}{INTERACTIONS BETWEEN GALVANIC CURRENTS AND MAGNETISM.}\SourceLeaf{184}thus be taken as a mathematical line, whose length, measured from an arbitrary starting point to any indeterminate point in the direction of the positive current, we denote by $s$: the positive direction in hydrogalvanic excitation is the one that goes from the zinc through the water to the copper.

\begin{center}3.\end{center}\nopagebreak[4]
\noindent\hspace*{\parindent}We find the means of measuring the strength of a galvanic current in its action on the magnetic fluids. The fundamental law for this, which was found and confirmed by many experiments soon after \textsc{Oersted}'s discovery, is as follows: the current element in the part of the conductor $AB=ds$ exerts on a magnetic element $\mu$ at the point $C$ a motive force in a direction that does not lie in the straight line $AC$ but is normal to the plane through $ABC$. This motive force varies directly as the product of the length $ds$, the intensity of the current at $A$, which we will denote by $g$, the quantity of free magnetic fluid in $\mu$, and the sine of the angle $BAC=u$, and inversely as the square of the distance $AC=r$. It can thus be expressed by the formula
\[
\frac{\mu g\sin u\mathbin{.}ds}{rr}.
\]
\noindent 
Note the following:

I. If $C$ lay on the straight line through $AB$ itself, the plane $ABC$ would indeed be indeterminate, but in that case, since $\sin u=0$, there is no force at all.

II. In every other case there are \textls[120]{two} normals to the plane $ABC$ issuing from $C$, $CD$ and $CD'$, one of which gives the direction of the force the current element exerts on an element of positive magnetic fluid, while a negative magnetic molecule is urged in the opposite direction. The distinction is a perfectly definite one, just like that of the order of any three straight lines issuing from a point and not lying in one plane. Yet such an order cannot be given through concepts a priori, but can be given in intuition only by pointing to one that exists in the actual world. Experience \HistoricalFoot{}{23\textsuperscript{*}}\HistoricalHead{180}{L}{PHYSICS.\quad POSTHUMOUS PAPERS.}\SourceLeaf{185}shows that in this respect the three directions from $A$ to $B$, from $A$ to $C$, and from $C$ to $D$ (or, what amounts to the same thing, from $A$ parallel to $CD$) stand in the same relation as the directions we distinguish by calling them forward, to the right, and downward, when $D$ refers to positive magnetism, whereas in the same order the upward direction corresponds to the force acting on negative magnetism.

III. Since the formula $\frac{\mu g\sin u\mathbin{.}ds}{rr}$ expresses a motive force, just as $\frac{\mu\mu}{rr}$ does, the latter being the motive force that a magnetic element equal to $\mu$ exerts on $\mu$, it follows that $gds$ is homogeneous with $\mu$, or that the intensity $g$ is homogeneous with an arbitrary quantity of magnetic fluid divided by a length.

Strictly speaking, all these quantities are numbers expressing their ratios to arbitrary quantities of the same kind that we choose as units. The unit for the intensity $g$ is then the intensity of a current that forms a circle whose radius is the unit of length, and of which an arc equal to the radius acts at the center on magnetic fluids as strongly as the quantity of magnetic fluid taken as the unit would act at the same distance. It will not be superfluous to set out together the formulas that show the homogeneity of the various quantities occurring in these and similar investigations. Let $R$ be a linear quantity, $t$ a time quantity, $p$ a mass, $\mu$ a quantity of magnetic fluid, $T$ the force of terrestrial magnetism or a force homogeneous with it. The following quantities are then homogeneous:
\[
\begin{aligned}
\mu&\text{ with }\surd\frac{pR^3}{tt}\\[5pt]
T&\text{ with }\surd\frac{p}{Rtt}\\[5pt]
g&\text{ with }\frac{\mu}{R}\text{ or with }\surd\frac{pR}{tt}\text{ or with }RT.
\end{aligned}
\]
\noindent 
Homogeneous quantities are always expressed by numbers whose ratio is independent of the choice of the fundamental units of space, time, and mass.

IV. All experience shows that the intensity of a galvanic current \HistoricalHead{181}{R}{INTERACTIONS BETWEEN GALVANIC CURRENTS AND MAGNETISM.}\SourceLeaf{186}is the same at every point, provided it does not divide. At a division into two or more branches, the sum of the intensities in the individual branches equals the intensity before the division; something similar holds where several branches join to form a single current, whose intensity equals the sum of the intensities in the individual branches that have joined.

V. Two currents of equal intensity running along one and the same line in opposite directions produce equal but opposite motive forces at every point in space, and thus none at all if the currents are taken to coexist.

VI. Reciprocity or reaction on the element of the current-bearing conductor.

\begin{center}4.\end{center}\nopagebreak[4]
\noindent\hspace*{\parindent}Under the fundamental law set out in the preceding article, finding the force that a current exerts on the magnetic fluids at each point in space now becomes a purely mathematical problem. But before we develop general formulas for it, let us consider a few of the simplest cases separately. We will omit the factor $g\mu$, or take as our basis the action of a current whose intensity is $=1$ on the unit of positive magnetic fluid supposed concentrated at a single point.

We first consider a straight-line current acting on a point $P$; let $PA=a$ be perpendicular to the straight line and $x$ an indeterminate segment of it, measured from $A$ in the direction of the current. Let the angle that each current element $dx$ makes with the straight line $r$ drawn from its starting point to $P$ be $u$; then
\[
\frac{\sin u\mathbin{.}dx}{rr}
\]
\noindent 
is the action of the current element $dx$ on $P$. By what precedes, this action is perpendicular to the plane through $P$ and the straight line and points downward if we take this plane as horizontal and $P$ to lie to the right of the line, with the direction of the current along the line taken as forward.

\par\Needspace{4\baselineskip}\SourceLeaf{187}\HistoricalHead{182}{L}{PHYSICS.\quad POSTHUMOUS PAPERS.}
Since
\[
x=-a\operatorname{cotg}u,\quad r=+\frac{a}{\sin u},
\]
\noindent 
we have
\[
\int\frac{\sin u\,dx}{rr}=\int\frac{\sin u\,du}{a}=\text{Const.}-\frac{\cos u}{a}.
\]
\noindent 
If the values of $x,u,r$, first at the beginning and then at the end of the current, are $x^0,u^0,r^0;\ x',u',r'$, we have for the total force acting at $P$:
\[
=\frac{\cos u^0-\cos u'}{a}=\frac{x'}{ar'}-\frac{x^0}{ar^0}.
\]
\noindent 
If the straight line extends to infinity on one or both sides, the force nonetheless remains finite; it is, namely,
\[
\begin{aligned}
&=\frac{1-\cos u'}{a}=\frac{r'+x'}{ar'}\text{, when the current has no beginning,}\\[5pt]
&=\frac{1+\cos u^0}{a}=\frac{r^0-x^0}{ar^0}\text{, when it has no end,}\\[5pt]
&=\frac{2}{a},\text{ when it has neither beginning nor end,},
\end{aligned}
\]
\noindent 
and it is clear from this that all parts of a current in a conducting wire beyond a certain distance no longer exert any noticeable action.
\par\endgroup

%% ---- begin parts/absolute_maasse_article5_187b_189a.tex (inlined; the line after its last line continues the line that input it)
\par\begingroup
\HistoricalHead{182}{L}{PHYSICS.\quad POSTHUMOUS PAPERS.}
%% ---- begin parts/absolute_maasse_figure4.tex (inlined; the line after its last line continues the line that input it)
\GaussNewcommand{\AbsoluteMaasseFigureFour}{%
\GaussFigure{e-036}{\begin{tikzpicture}[x=.0095cm,y=-.0095cm,line cap=round,line join=round,every node/.style={font=\small,inner sep=1pt}]
\coordinate (E) at (34,219);
\coordinate (F) at (391,51);
\coordinate (G) at (628,184);
\coordinate (H) at (271,349);
\coordinate (A) at (110,183);
\coordinate (B) at (567,150);
\coordinate (C) at (339,318);
\coordinate (D) at (213,317);
\coordinate (J) at (283,285);
\coordinate (P) at (283,182);
\draw[line width=.55pt] (E)--(F)--(G);
\draw[line width=.8pt] (G)--(H)--(E);
\draw[line width=.45pt,dash pattern=on 3pt off 3pt] (A)--(C);
\draw[line width=.55pt,dash pattern=on 3pt off 3pt] (D)--(B);
\draw[line width=.5pt] (J)--(P);
\node[left] at (E) {E};
\node[above] at (F) {F};
\node[right] at (G) {G};
\node[below] at (H) {H};
\node[above left] at (A) {A};
\node[above right] at (B) {B};
\node[below right] at (C) {C};
\node[below left] at (D) {D};
\node[below] at (J) {J};
\node[above] at (P) {P};
\end{tikzpicture}}}

\begin{center}5.\end{center}\nopagebreak[4]
\noindent\hspace*{\parindent}We will now find the action on a point $P$ of a current that runs around the four sides of a rectangle $EFGH$. Let $PJ=k$ be the perpendicular from $P$ to the plane of the rectangle, and let $AC$ and $DB$ be parallel to the pairs of sides of the rectangle. We denote $AP,BP,CP,DP$ by $a,b,c,d$; $AJ,BJ,CJ,DJ$ by $\alpha,\beta,\gamma,\delta$, taken as positive in the case shown in the figure; and finally $EP,FP,GP,HP$ by $e,f,g,h$, so that
\begin{center}\AbsoluteMaasseFigureFour\par\small Figure 4.\end{center}
\[
\begin{gathered}
aa=\alpha\alpha+kk,\quad bb=\beta\beta+kk,\quad cc=\gamma\gamma+kk,\quad dd=\delta\delta+kk,\\
ee=\alpha\alpha+\delta\delta+kk=aa+\delta\delta=dd+\alpha\alpha\text{etc.}
\end{gathered}
\]

\par\Needspace{4\baselineskip}\SourceLeaf{188}\HistoricalHead{183}{R}{INTERACTIONS BETWEEN GALVANIC CURRENTS AND MAGNETISM.}
If $J$ lay outside the rectangle, we would only have to take one or more of the quantities $\alpha,\beta,\gamma,\delta$ as negative.

By the preceding article, the action of $EF$ on $P$ is
\[
=\frac{\beta}{af}+\frac{\delta}{ae}.
\]
\noindent 
This force is directed normal to $AP$ and downward if the current runs in the direction $EFGH$ and we take the rectangle as horizontal; it resolves into one component perpendicular to the plane of the rectangle
\[
=\frac{\alpha\beta}{aaf}+\frac{\delta\alpha}{aae}
\]
\noindent 
and one parallel to $AC$
\[
=\frac{k\beta}{aaf}+\frac{k\delta}{aae}.
\]
\noindent 
Treating the other three sides in the same way, we find that the total force acting at $P$ resolves into the following three:

I. Normal to the plane, directed downward
\par\medskip\noindent
\begin{minipage}[c]{.57\linewidth}
\[
\begin{aligned}
&\frac{\delta\alpha}{dde}+\frac{\delta\alpha}{aae}\\[4pt]
&+\frac{\alpha\beta}{aaf}+\frac{\alpha\beta}{bbf}\\[4pt]
&+\frac{\beta\gamma}{bbg}+\frac{\beta\gamma}{ccg}\\[4pt]
&+\frac{\gamma\delta}{cch}+\frac{\gamma\delta}{ddh}
\end{aligned}
\]
\end{minipage}\hfill
\begin{minipage}[c]{.39\linewidth}
It is easy to see that these eight parts express the action of the eight pieces of the current $DE,\allowbreak EA,\allowbreak AF,\allowbreak FB,\allowbreak BG,\allowbreak GC,\allowbreak CH,\allowbreak HD$.
\end{minipage}\par\medskip

II. Parallel to $AC$
\[
\frac{k\beta}{aaf}+\frac{k\delta}{aae}-\frac{k\delta}{cch}-\frac{k\beta}{ccg}.
\]

III. Parallel to $BD$
\[
\frac{k\alpha}{bbf}+\frac{k\gamma}{bbg}-\frac{k\gamma}{ddh}-\frac{k\alpha}{dde}.
\]
\noindent 
The formulas become simpler if $J$ lies at the midpoint of $AC$ or $BD$. In the first case we have
\[
\begin{aligned}
a&=c,\quad e=h\\
\alpha&=\gamma,\quad f=g.
\end{aligned}
\]
\par\Needspace{4\baselineskip}\SourceLeaf{189}\HistoricalHead{184}{L}{PHYSICS.\quad POSTHUMOUS PAPERS.}
\noindent Thus force I
\[
=2\left(\frac{\alpha\delta}{aae}+\frac{\alpha\delta}{dde}+\frac{\alpha\beta}{aaf}+\frac{\alpha\beta}{bbf}\right),
\]
\noindent 
force $\mathrm{II}=0$,\par\noindent and force III
\[
=2\left(\frac{k\alpha}{bbf}-\frac{k\alpha}{dde}\right).
\]
\noindent 
If $J$ lies at the center of the rectangle, with both $\alpha=\gamma$ and $\beta=\delta$, and consequently $a=c$, $b=d$, $e=f=g=h$, then force I is
\[
=4\left(\frac{\alpha\beta}{aae}+\frac{\alpha\beta}{bbe}\right)
\]
\noindent 
and both forces II and $\mathrm{III}=0$.
\par\endgroup

%% ---- begin parts/absolute_maasse_article6_189b_190a.tex (inlined; the line after its last line continues the line that input it)
\par\begingroup
\HistoricalHead{184}{L}{PHYSICS.\quad POSTHUMOUS PAPERS.}
\begin{center}6.\end{center}\nopagebreak[4]
\noindent\hspace*{\parindent}If, instead of one rectangle, we have a large number of equal quadrilaterals lying at equal intervals on the surface of a rectangular prism, all carrying equal currents running in the same direction, the sum of all the forces can be found with sufficient accuracy by integration. For $\alpha,\beta,\gamma,\delta$ have the same values for all these rectangles, while $k$ takes different values in arithmetic progression; if $n$ is the number of rectangles and $\lambda$ the distance between two successive ones, and if the extreme values of $k$ are $k^0+\frac12\lambda$, $k'-\frac12\lambda$, so that $k'=k^0+n\lambda$, we can find the sum of all the values of each of the three forces accurately enough by multiplying its expression, with $k$ taken as variable, by $dk$, integrating from $k=k^0$ to $k=k'$, and dividing the resulting integral by $\lambda$.

Let us first consider this integral for the first two parts of the first force, $\frac{\alpha\delta}{aae}+\frac{\alpha\delta}{dde}$. Here it is
\[
=\int\frac{\alpha\delta}{\surd(\alpha\alpha+\delta\delta+kk)}\left(\frac{1}{\alpha\alpha+kk}+\frac{1}{\delta\delta+kk}\right)dk.
\]
\noindent 
Taking the integral from $k=0$ gives
\[
\begin{aligned}
&=\operatorname{Arc\,sin}\frac{\delta k}{\surd(\alpha\alpha+\delta\delta)(\alpha\alpha+kk)}+\operatorname{Arc\,sin}\frac{\alpha k}{\surd(\alpha\alpha+\delta\delta)(\delta\delta+kk)}\\[5pt]
&=\operatorname{Arc\,tg}\frac{\delta k}{\alpha\surd(\alpha\alpha+\delta\delta+kk)}+\operatorname{Arc\,tg}\frac{\alpha k}{\delta\surd(\alpha\alpha+\delta\delta+kk)}
\end{aligned}
\]
\par\Needspace{6\baselineskip}\SourceLeaf{190}\HistoricalHead{185}{R}{INTERACTIONS BETWEEN GALVANIC CURRENTS AND MAGNETISM.}
\[
\begin{aligned}
&=\operatorname{Arc\,tg}\frac{k\surd(\alpha\alpha+\delta\delta+kk)}{\alpha\delta}\\[5pt]
&=\operatorname{Arc\,cos}\frac{\alpha\delta}{\surd(kk+\alpha\alpha)(kk+\delta\delta)}.
\end{aligned}
\]
\noindent 
Thus between the limits of integration it is
\[
=\operatorname{Arc\,tg}\frac{k'\surd(\alpha\alpha+\delta\delta+k'k')}{\alpha\delta}-\operatorname{Arc\,tg}\frac{k^0\surd(\alpha\alpha+\delta\delta+k^0k^0)}{\alpha\delta}.
\]
\noindent 
If by analogy we set $\alpha\alpha+\delta\delta+k^0k^0=e^0e^0$ etc., the total force I is then
\[
\begin{aligned}
={}&\frac{1}{\lambda}\biggl\{\operatorname{Arc\,tg}\frac{k'e'}{\alpha\delta}+\operatorname{Arc\,tg}\frac{k'f'}{\alpha\beta}+\operatorname{Arc\,tg}\frac{k'g'}{\beta\gamma}+\operatorname{Arc\,tg}\frac{k'h'}{\gamma\delta}\\[5pt]
&\phantom{\frac{1}{\lambda}}-\operatorname{Arc\,tg}\frac{k^0e^0}{\alpha\delta}-\operatorname{Arc\,tg}\frac{k^0f^0}{\alpha\beta}-\operatorname{Arc\,tg}\frac{k^0g^0}{\beta\gamma}-\operatorname{Arc\,tg}\frac{k^0h^0}{\gamma\delta}\biggr\}.
\end{aligned}
\]
\noindent 
In the same way, one part of force II gives the integral
\[
\int\frac{\delta k\mathbin{.}dk}{(\alpha\alpha+kk)\surd(\alpha\alpha+\delta\delta+kk)}=-\log\left(\frac{\delta+\surd(\alpha\alpha+\delta\delta+kk)}{\surd(\alpha\alpha+kk)}\right)+\text{Const.},
\]
\noindent 
and so between the limits of integration we have
\[
\log\frac{\delta+\surd(\alpha\alpha+\delta\delta+k'k')}{\delta+\surd(\alpha\alpha+\delta\delta+k^0k^0)}\left[=\log\frac{\delta+e'}{\delta+e^0}\right].
\]
\noindent 
Similar expressions come from the other three parts and the four parts of III. Hence the total force II is
\[
=\frac{1}{\lambda}\log\left\{\frac{\delta+e'}{\delta+e^0}\mathbin{.}\frac{\beta+f'}{\beta+f^0}\mathbin{.}\frac{\beta+g^0}{\beta+g'}\mathbin{.}\frac{\delta+h^0}{\delta+h'}\right\}.
\]
\noindent 
And in the same way the total force III is
\[
=\frac{1}{\lambda}\log\left\{\frac{\alpha+e^0}{\alpha+e'}\mathbin{.}\frac{\alpha+f'}{\alpha+f^0}\mathbin{.}\frac{\gamma+g'}{\gamma+g^0}\mathbin{.}\frac{\gamma+h^0}{\gamma+h'}\right\}.
\]
\noindent 
It goes without saying that in these formulas the logarithms are hyperbolic and the arcs are to be expressed in parts of the radius.
\par\endgroup

%% ---- begin parts/absolute_maasse_article7_190b_191a.tex (inlined; the line after its last line continues the line that input it)
\par\begingroup
\HistoricalHead{185}{R}{INTERACTIONS BETWEEN GALVANIC CURRENTS AND MAGNETISM.}
\begin{center}7.\end{center}\nopagebreak[4]
\noindent\hspace*{\parindent}The same formulas will still be accurate enough if, instead of separate currents in $n$ rectangles, we assume a continuous one that winds around the prism in a kind of helix, with the first turn lying between the first and second rect\HistoricalFoot{XI$_1$.}{24}\HistoricalHead{186}{L}{PHYSICS.\quad POSTHUMOUS PAPERS.}\SourceLeaf{191}angles, the second between the second and third rectangles, and so on. The number of these turns will now be $n-1$, and we simply have to integrate between the extreme values of $k$, whose difference will be $\lambda(n-1)$. There would be no use in making this calculation more accurate, though the only further difficulty would be that the calculation would be longer.

This lets us calculate the force with which a galvanic current passing through a multiplier acts on the magnetic fluid at any point in space. We will illustrate the calculation with a few examples.
\par\endgroup

%% ---- begin parts/absolute_maasse_article8_191b_193a.tex (inlined; the line after its last line continues the line that input it)
\par\begingroup
\HistoricalHead{186}{L}{PHYSICS.\quad POSTHUMOUS PAPERS.}
\begin{center}8.\end{center}\nopagebreak[4]
\noindent\hspace*{\parindent}The multiplier that surrounds the large needle in the magnetic observatory consists of two identical halves. Each half contains 135 turns, which surround a rectangular wooden frame in three layers separated from one another by silk ribbon. Each layer therefore contains 45 turns running helically between two bounding rectangles 67 millimeters apart. Hence $k'-k^0=67^{\mathrm{mm}}$ and $\lambda=1^{\mathrm{mm}}{,}4889$. It suffices to calculate for the middle layer, with the length of the rectangle $=1341^{\mathrm{mm}}$ and the width, or rather the height, since the rectangles stand vertically, $=206^{\mathrm{mm}}$. The two frames stand symmetrically about the magnetic meridian, close together on the north side and somewhat apart on the south side to leave the mirrors at the south pole of the needle unobstructed; each frame makes an angle of $2^0\,9'\,19''=\theta$ with the magnetic meridian. The length of the needle is $1222^{\mathrm{mm}}{,}4$; the center and the axes of the eastern and western frames meet at the center of the needle; the distance from that center to the nearest rectangle on each side is $32^{\mathrm{mm}}{,}5$.

Hence for this center, for the middle layer of each half of the multiplier, we have in millimeters
\[
\alpha=\gamma=670{,}5;\quad\beta=\delta=103;\quad k^0=32{,}5;\quad k'=99{,}5.
\]
\par\Needspace{4\baselineskip}\SourceLeaf{192}\HistoricalHead{187}{R}{INTERACTIONS BETWEEN GALVANIC CURRENTS AND MAGNETISM.}
\noindent The total force normal to the multiplier, that is, to the plane of the bounding rectangles, is
\[
=\frac{4}{\lambda}\left(\operatorname{Arc\,tg}\frac{k'e'}{\alpha\beta}-\operatorname{Arc\,tg}\frac{k^0e^0}{\alpha\beta}\right),
\]
\noindent 
while the forces parallel to the sides of the rectangles vanish. That formula gives $\frac{4}{\lambda}(44^0\,38'\,55''-17^0\,43'\,25'')$, or for all three layers $\frac{12}{\lambda}(26^0\,55'\,30'')$, or, if we express the arc in parts of the radius and substitute the value of $\lambda$, $3{,}8731$. This value holds for each half of the multiplier, but for one half the force is directed toward the frame, for the other away from it; and if the positive current runs from south to north along the top of the multiplier wire, both directions (for positive magnetic fluid) will go from east to west, but for the western half with a deviation of $2^0\,9'\,19''=\theta$ to the south, and for the eastern half with just as great a deviation to the north (all of this, of course, relative to the \textls[120]{magnetic} meridian). The total force is therefore due west, and its value is found by multiplying the above number by $2\cos\theta$, giving $=7{,}5697$.

For the point on the magnetic axis through the center of the needle that lies at the northern end of the needle, we have
\[
\alpha=59{,}75;\quad\gamma=1281{,}25;\quad\beta=\delta=103;\quad k^0=9{,}5;\quad k'=76{,}5,
\]
\noindent 
and the action of the middle layer of each half of the multiplier yields two forces, one perpendicular to the frame and the other parallel to its horizontal sides. The first force
\[
\begin{aligned}
&=\frac{2}{\lambda}\left(\operatorname{Arc\,tg}\frac{k'e'}{\alpha\beta}+\operatorname{Arc\,tg}\frac{k'g'}{\beta\gamma}-\operatorname{Arc\,tg}\frac{k^0e^0}{\alpha\beta}-\operatorname{Arc\,tg}\frac{k^0g^0}{\beta\gamma}\right)\\[5pt]
&=\frac{2}{\lambda}(60^0\,23'\,8''+36^0\,44'\,20''-10^0\,26'\,51''-5^0\,17'\,12'')=\frac{2}{\lambda}\mathbin{.}81^0\,23'\,25''.
\end{aligned}
\]
\noindent 
For the direction of this force the same holds as was said before for the center, so that all three layers of both halves of the multiplier give a force acting due west $=\frac{12\mathbin{.}81^0\,23'\,25''}{\lambda}\cos\theta$, or, once the arc is expressed in parts of the radius, $=11{,}4408$. The magnitude of the second force, for the middle layer of each half of the multiplier, is expressed [by]
\[
\frac{2}{\lambda}\log\frac{\beta+e'}{\beta+e^0}\mathbin{.}\frac{\beta+g^0}{\beta+g'}.
\]
\HistoricalFoot{}{24\textsuperscript{*}}
\par\Needspace{4\baselineskip}\SourceLeaf{193}\HistoricalHead{188}{L}{PHYSICS.\quad POSTHUMOUS PAPERS.}
\noindent The numbers above give the following Briggsian logarithms:
\[
\begin{array}{lr}
\beta+e^0&2{,}34724\\
\beta+e'&2{,}38834\\
\beta+g^0&3{,}14252\\
\beta+g'&3{,}14322.
\end{array}
\]
\noindent 
Thus the value of the formula $=\frac{2}{\lambda}\mathbin{.}0{,}04040\mathbin{.}2{,}3025$, or for all three layers
\[
=\frac{6}{\lambda}\mathbin{.}0{,}04040\mathbin{.}2{,}3025=0{,}3748.
\]
\noindent 
But the direction of this force (for the direction of the current assumed above) is from north to south for the western part of the multiplier and from south to north for the eastern part, with a westward deviation $=\theta$ for both. It is easy to see from this that if each of these forces is resolved into two others, one parallel to the magnetic meridian and the other perpendicular to it, the former cancel one another, so that the combined action is due west; its magnitude is found by multiplying the previous value by $2\sin\theta$, which gives $=0{,}0282$.

Thus the whole action of the multiplier at the northernmost point of the center line of the needle consists of a westward force $=11{,}4690$.

We have carried out a similar calculation for 19 other points on the same line, as far as the southern endpoint. Here is an overview of the results, with 0 marking the northern endpoint and 20 the southern, and the points in between spaced $61^{\mathrm{mm}}{,}12$ apart.
\begin{center}
\GaussNewcommand{\arraystretch}{1.15}
\begin{tabular}{|r|r||r|r||r|r|}\hline
0 & 11,4690 & 7 & 8,0232 & 14 & 7,0562\\
1 & 9,9611 & 8 & 7,8652 & 15 & 6,9561\\
2 & 9,2551 & 9 & 7,7143 & 16 & 6,8793\\
3 & 8,8605 & 10 & 7,5695 & 17 & 6,8388\\
4 & 8,5906 & 11 & 7,4305 & 18 & 6,8507\\
5 & 8,3763 & 12 & 7,2974 & 19 & 6,8771\\
6 & 8,1917 & 13 & 7,1723 & 20 & 6,3527\\\hline
\end{tabular}
\end{center}
\par\endgroup

%% ---- begin parts/absolute_maasse_article9_193b_196a.tex (inlined; the line after its last line continues the line that input it)
\par\begingroup
\HistoricalHead{188}{L}{PHYSICS.\quad POSTHUMOUS PAPERS.}
\begin{center}9.\end{center}\nopagebreak[4]
\noindent\hspace*{\parindent}The calculations in the preceding article should be taken chiefly as examples to illustrate the method. They show that the \HistoricalHead{189}{R}{INTERACTIONS BETWEEN GALVANIC CURRENTS AND MAGNETISM.}\SourceLeaf{194}multiplier acts rather unevenly on the individual points within it, and it is clear from this that to calculate the total force on the needle exactly we would have to know the distribution of magnetism in the needle. Let $dm$ be an element of this magnetism; $x$ its distance from the vertical plane drawn through the needle’s point of suspension perpendicular to its magnetic axis (we take the distance as positive on the north side); $v$ the force of the multiplier at that point from east to west, perpendicular to the magnetic meridian, as calculated in the examples of the preceding article; and $g$ the intensity of the galvanic current passing through the multiplier. Then
\[
g\int vxdm
\]
\noindent 
is the turning moment about a vertical line through the point of suspension. If $v$ were constant throughout the space occupied by the needle, this integral would be $gv\int xdm$, where $\int xdm$ obviously expresses the magnetic moment of the needle, which we shall denote by $M$. If we set the horizontal component of the earth’s magnetic force $=T$, we find the resultant of this force and the electromagnetic force of the current in the multiplier $=\surd(TT+ggvv)$, with $\frac{gv}{T}$ the tangent of its inclination to the magnetic meridian. The needle will be in equilibrium in this direction, provided $v$ has the same value throughout the space the needle occupies in this position as well. All these assumptions hold to sufficient accuracy when there is a very small needle at the center of the multiplier. But this is no longer the case for the needle we are dealing with here. If for this needle we set
\[
\frac{\int vxdm}{\int xdm}\quad\text{or}\quad\frac{\int vxdm}{M}=v^0
\]
\noindent 
then $v^0$ can be taken as a kind of mean value of $v$, which depends on the distribution of magnetism in the needle and cannot be calculated a priori without complete knowledge of that distribution. Further on, however, we shall develop a method by which, from a combination of experiments, we found it $=8{,}7196$ for our needle.

The turning moment of the force of the galvanic current about the vertical axis of suspension, which is $=gv^0M$ when the needle is in the \HistoricalHead{190}{L}{PHYSICS.\quad POSTHUMOUS PAPERS.}\SourceLeaf{195}magnetic meridian, will of course have a different value when the needle is in a different position. Finding that value becomes a purely mathematical problem once the distribution of magnetism in the needle is known. Without this knowledge, however, we can at least see that for a moderate inclination of the magnetic axis of the needle to the meridian $=\varphi$, that value can be expressed by a series of the form
\[
gM(v^0+v'\varphi\varphi+v''\varphi^4+\text{etc.})
\]
\noindent 
if we assume, as we surely may, that the magnetism in the needle is distributed symmetrically across its width. The turning moment on the needle due to terrestrial magnetism, on the other hand, with $\varphi$ counted from right to left, will be
\[
=-MT\sin\varphi=-MT(\varphi-\tfrac16\varphi^3+\text{etc.})
\]
\noindent 
For the equilibrium position we therefore have
\[
0=gv^0-T\varphi+gv'\varphi\varphi-\tfrac16T\varphi^3+\text{etc.}
\]
\noindent 
Thus the value of $\varphi$ when the needle is at rest will be given by the series
\[
\varphi=\frac{gv^0}{T}-\frac{g^3v^0v^0v'}{T^3}\quad\text{etc.}
\]
\noindent 
But so long as we are dealing only with electromagnetic forces that can produce only a moderate deflection, we can stop at the first term and set
\[
\varphi=\frac{gv^0}{T}
\]
\noindent 
or, with just as much accuracy,
\[
\operatorname{tang}\varphi=\frac{gv^0}{T}.
\]
\noindent 
If we thought it worth the trouble, there would be no lack of ways to find the subsequent coefficients too, at least approximately, by combining observations in which we let the needle make larger and smaller oscillations under the influence of the galvanic current and compare the mean of the excursions. The experiments show, however, that within the measuring capacity of our instruments, which are limited to \HistoricalHead{191}{R}{INTERACTIONS BETWEEN GALVANIC CURRENTS AND MAGNETISM.}\SourceLeaf{196}values of the angle $\varphi$ of a few degrees, we can safely leave the subsequent terms aside.
\par\endgroup

%% ---- begin parts/absolute_maasse_article10_196b_198a.tex (inlined; the line after its last line continues the line that input it)
\par\begingroup
\HistoricalHead{191}{R}{INTERACTIONS BETWEEN GALVANIC CURRENTS AND MAGNETISM.}
\begin{center}10.\end{center}\nopagebreak[4]
\noindent\hspace*{\parindent}It is clear from this that the multiplier, once we know the value of $v^0$ that corresponds to it for the needle it contains, becomes a \textls[120]{galvanometer} in the strict sense and gives the intensity of the current passing through it in the absolute measure
\[
g=\frac{T\operatorname{tang}\varphi}{v^0}.
\]
\noindent 
Recall that $\frac{1}{v^0}$ is homogeneous with a length; for example, for the multiplier mentioned above,
\[
\frac{1}{v^0}=\frac{1\text{ millimeter}}{8{,}7196}=0^{\mathrm{mm}}\,1147.
\]
\noindent 
This agrees with the remark in art. 3, III [above, p. 180], according to which $g$ must be homogeneous with $RT$.

A couple of experiments with a hydrogalvanically excited current may give an idea of the strength of such a current.

I. A pair of square plates of copper and zinc, 5 inches on a side, separated by a disk of cloth soaked in well water, gave a current for which $\varphi=3^0\,27'\,3''$. From this we get
\[
g=0{,}006915\,T
\]
\noindent 
or, if we set $T=1{,}78$,
\[
g=0{,}012309.
\]
\noindent 
In this case the conducting wire consisted only of the multiplier wire and the short, thick leads; this conducting wire is equivalent to a copper wire $6070{,}8$ meters long and $1^{\mathrm{mm}}$ thick.

II. When the same current also passed through the entire circuit of wire linking the observatory, the magnetic observatory, and the Physical Cabinet, and through the multipliers at the latter two places, the whole conducting wire being equivalent to a copper wire $20216$ meters long and $1^{\mathrm{mm}}$ thick, we had $\varphi=1^0\,32'\,45''$, and thus
\[
g=0{,}003095\,T=0{,}005509.
\]
\par\Needspace{4\baselineskip}\SourceLeaf{197}\HistoricalHead{192}{L}{PHYSICS.\quad POSTHUMOUS PAPERS.}
\noindent From what will be developed below, we conclude that the resistance in passing from the zinc through the liquid to the copper was as great as that of a length of copper wire of $5389{,}2$ meters at a thickness of $1^{\mathrm{mm}}$, and that with a short conducting wire of imperceptible resistance the current strength would have been
\[
=0{,}014705\,T=0{,}026175.
\]
\noindent 

The value $T=1{,}78$ is based, in the manner developed [in] the \textit{Intensitas etc.}, on the millimeter as the unit of length, the second of mean time as the unit of time, and the milligram as the unit of mass. If we wish to leave the three units unspecified and set, in terms of them,
\[
\begin{array}{lr}
\text{the millimeter}&=r\\
\text{the second}&=t\\
\text{the milligram}&=p
\end{array}
\]
\noindent 
then in general we have
\[
T=1{,}78\surd\frac{p}{rtt}
\]
\noindent 
as well as
\[
v^0=\frac{8{,}7198}{r}.
\]

III. An experiment with plates of the same size and the same conducting wire as in II, but with disks of cloth soaked in acidulated water, gave
\[
\varphi=1^0\,47'\,40'';\quad g=0{,}003593\,rT=0{,}0063951\surd\frac{pr}{tt}.
\]

IV. Two identical pairs of plates combined into a pile, under conditions like those in III, gave
\[
\varphi=3^0\,22'\,59'';\quad g=0{,}0067795\,rT=0{,}0120675\surd\frac{pr}{tt}.
\]
\noindent 
Combining these two observations gives
\begin{flushleft}
the transition resistance\hfill $=1287{,}8$ meters,\\[4pt]
 the current strength with a short conducting wire\\[2pt]
 \hfill $=0{,}059993\,rT=0{,}106788\surd\dfrac{pr}{tt}.$
\end{flushleft}
\par\Needspace{4\baselineskip}\SourceLeaf{198}\HistoricalHead{193}{R}{INTERACTIONS BETWEEN GALVANIC CURRENTS AND MAGNETISM.}
\noindent\hspace*{\parindent}V. With the conductor and rubbing pad of an electrical machine inserted in the circuit, the machine was turned continuously, 1 revolution in 1 second. The effect was $\varphi=1'\,57''\,6$; and the passage of electricity was equivalent to a current for which
\[
g=0{,}0005701\,rT=0{,}001015\surd\frac{pr}{tt}.
\]
\nopagebreak[4]\begin{center}\rule{.18\textwidth}{.35pt}\end{center}
\par\endgroup

%% ---- begin parts/absolute_maasse_article11_198b_199.tex (inlined; the line after its last line continues the line that input it)
\par\begingroup
\HistoricalHead{193}{R}{INTERACTIONS BETWEEN GALVANIC CURRENTS AND MAGNETISM.}
\begin{center}
\textbf{Second Section.}\\[8pt]
\textls[100]{General expressions for the force with which an arbitrarily}\\
\textls[100]{shaped conductor of a galvanic current acts on a magnetic}\\
\textls[100]{element at every point in space.}\\[10pt]
11.
\end{center}
\noindent\hspace*{\parindent}We denote by $s$ the length of the conductor from an arbitrary starting point on it to an indeterminate point $Q$ on it, measured in the direction of the positive current; by $x,y,z$ the coordinates of $Q$ referred to three arbitrary mutually perpendicular axes; by $\omega$ the motive force that the current element $QQ'=ds$ exerts at a point $P$ in space whose coordinates are $a,b,c$, taking the intensity of the current and the magnetic element acted on each to be $=1$; by $\xi,\eta,\zeta$ the three component forces, parallel to the coordinate axes, into which $\omega$ is resolved, so that $\frac{\xi}{\omega},\frac{\eta}{\omega},\frac{\zeta}{\omega}$ are the cosines of the angles that the direction of the force $\omega$ makes with the coordinate axes; finally, we denote $PQ$ by $r$ and let $PS$ mark the direction of the force.

The steps we need here are easiest to follow if we represent all the directions involved by points on an arbitrary sphere (cf. \textit{Disquiss. genn. circa superficies curvas}, art. 1). Thus let (1), (2), (3) denote the directions of the three coordinate axes; (4) the direction of the straight line from $P$ to $Q$; (5) the direction of the element $QQ'$; (6) the direction of the force $\omega$ with which the current element $QQ'$ acts on a unit of positive magnetic fluid at $P$.
\HistoricalFoot{XI\textsubscript{1}.}{25}
\par\Needspace{4\baselineskip}\SourceLeaf{199}\HistoricalHead{194}{L}{PHYSICS.\quad POSTHUMOUS PAPERS.}
\noindent\hspace*{\parindent}From what was said above, then, we have $\omega=\frac{\sin(4)(5)}{rr}ds$, and (6) is a pole of the great circle through (4) and (5), namely the one lying to the left of this arc as one goes along it from (4) to (5), taking the inside of the sphere to be below. We take the three coordinate axes $x,y,z$ in the same order as three directions pointing forward, right, and up; on this assumption, then, (1), (2), (3) will be the poles of the great-circle arcs (3)(2), (1)(3), (2)(1) that lie in the same relation to those arcs as (6) does to (4)(5).

From the general theorem V (\textit{Disqu. Gen.} art. 2) it now follows that
\[
\begin{aligned}
&\cos(3)(4)\mathbin{.}\cos(2)(5)-\cos(2)(4)\mathbin{.}\cos(3)(5)\\
&\qquad=\sin(3)(2)\mathbin{.}\sin(4)(5)\mathbin{.}\cos(1)(6)
\end{aligned}
\]
\noindent 
or, since $\sin(3)(2)=1$,
\[
\cos(3)(4)\mathbin{.}\cos(2)(5)-\cos(2)(4)\mathbin{.}\cos(3)(5)=\frac{rr\omega}{ds}\mathbin{.}\cos(1)(6)
\]
\noindent 
or, since
\[
\begin{array}{ll}
\cos(3)(4)=\dfrac{z-c}{r},&\cos(2)(5)=\dfrac{dy}{ds}\\[5pt]
\cos(2)(4)=\dfrac{y-b}{r},&\cos(4)(5)=\dfrac{dz}{ds}
\end{array}
\]
\noindent
{\small\itshape [Editorial addition omitted.]} and
\par
\[
\omega\mathbin{.}\cos(1)(6)=\xi,
\]
\[
\begin{array}{@{}l@{\hspace{6em}}l}
\mathrm{I.}&\xi=\dfrac{(z-c)dy-(y-b)dz}{r^3};
\end{array}
\]
\noindent 
and we likewise get
\[
\begin{array}{@{}l@{\hspace{6em}}l}
\mathrm{II.}&\eta=\dfrac{(x-a)dz-(z-c)dx}{r^3}\\[8pt]
\mathrm{III.}&\zeta=\dfrac{(y-b)dx-(x-a)dy}{r^3}.
\end{array}
\]
\noindent 
We would get the same expressions for $\xi,\eta,\zeta$ with opposite signs if we chose the opposite order for the three coordinate axes.
\nopagebreak[4]\begin{center}\rule{.18\textwidth}{.35pt}\end{center}
\par\endgroup

\par\noindent[\textit{Editorial passage by Clemens Schaefer omitted.}]\par
%% ---- begin parts/chronology_title_202.tex (inlined; the line after its last line continues the line that input it)
\clearpage\begingroup\NoSourceHead\pdfbookmark[0]{CHRONOLOGY. SUPPLEMENTS TO VOLUME VI.}{en-div-202-0}\hypertarget{en-div-202-0}{}\zlabel{en-div-202-0}\SourceLeaf{202}
\begin{center}
\vspace*{2.5in}
{\Large CHRONOLOGY.}\\[.45in]
{\large SUPPLEMENTS TO VOLUME VI.}
\end{center}
\par\endgroup

%% ---- begin parts/chronology_I_204_205.tex (inlined; the line after its last line continues the line that input it)
\clearpage\begingroup\NoSourceHead\SourceLeaf{204}
\begin{center}
{\Large PUBLICATIONS.}\\[1.8em]
{[I.]}\\[.8em]
\textbf{AN EASY METHOD FOR FINDING EASTER SUNDAY.}\\[.7em]
\rule{.86\textwidth}{.35pt}\\[.2em]
{\small Astronomisches Jahrbuch für das Jahr 1814, Berlin 1811, p. 273.}\\[.2em]
\rule{.86\textwidth}{.35pt}
\end{center}\nopagebreak[4]
\noindent In the Julian calendar always take $m=15$ and $n=6$.
\begin{center}
\begin{tabular}{@{}l r c r l l@{}}
In the Gregori[an] from&1700&to&1799&$m=23$&$n=3$.\\
&1800&&1899&$m=23$&$n=4$.
\end{tabular}%
\end{center}
\noindent 
Then \textls[120]{Easter Sunday} in both calendars falls on $22+d+e$ March*). \begingroup\GaussNewcommand{\thefootnote}{}\footnotetext{*) If in the Gregorian calendar the calculation gives 26 April for Easter, always take the 19th, and if it gives the 25th, take the 18th.}\endgroup
\begin{center}For example, for 1812.\end{center}
\[
%
\]
\begin{center}For the Jul[ian] calendar.\end{center}
\[
%
\] \[
22+28+2\text{ March}=52\text{ March}=21\text{ April, Easter Sunday.}
\]
\par\Needspace{10\baselineskip}\SourceLeaf{205}\HistoricalHead{200}{L}{CHRONOLOGY.\quad PUBLICATIONS.}
\begin{center}For the Gregor[ian] calendar.\end{center}
\[
%
\] \[
22+6+1\text{ March}=29\text{ March, Easter Sunday.}
\]
\par\Needspace{6\baselineskip}\begin{center}\textbf{REMARK.}\end{center}\nopagebreak[4]
\begingroup\small
\noindent\hspace*{\parindent}In giving the rules in this note, \textsc{Gauss} did not take into account that from 1700 to 1899 Easter falls on 25 April twice in the Gregorian calendar, namely in 1734 and 1886. For these two years the calculation gives 25 April, and Easter is in fact to be observed on that day, since the number $11m+11$ divided by 30 leaves a remainder greater than 19. Only when $11m+11$ divided by 30 leaves a remainder less than 19 is Easter, when the calculation gives 25 April, observed not on that day but on 18 April, as \textsc{Gauss} correctly states in his first publication*).\begingroup\GaussNewcommand{\thefootnote}{}\footnotetext{*) \textsc{Gauss}, \textit{Berechnung des Osterfestes}, Monatliche Correspondenz zur Beförderung der Erd- und Himmels-Kunde, ed. by Baron von \textsc{Zach} 2, August 1800, p. 121, Werke VI, pp. 73~ff., cf. p. 79 under II; the number $m=23$ in force for the years 1700 to 1899 is likewise not among the eight exceptional values listed loc. cit., p. 79, line 8 from the bottom. \textsc{Gauss}’s statement in his second publication, \textit{Noch etwas über die Bestimmung des Osterfestes}, Braunschweigisches Magazin, 12 September 1807, Werke VI, p. 85, line 15 from the bottom, is also entirely correct: to move Easter from 25 to 18 April, the remainder on dividing the year number by 19 must be at least 11. This condition clearly does not hold for the years 1734 and 1886.}\endgroup There he even lists 1734 and 1886 as years with the latest possible Easter date (Werke VI, p. 74, next-to-last and last lines). The fact that Easter is sometimes to be celebrated on 25 April also escaped Baron von \textsc{Zach}**) when he first reproduced \textsc{Gauss}’s Easter formula.\begingroup\GaussNewcommand{\thefootnote}{}\footnotetext{**) \textit{Tables abrégées et portatives de la lune} by Baron \textsc{de Zach}, Florence 1809. The Easter formula is found loc. cit., p. 67; on p. XIII \textsc{Gauss} is named as its author.}\endgroup Although his notation follows \textsc{Gauss}’s first publication, according to his account Easter is \textls[120]{always} to be observed on 18 April when the calculation gives 25 April. \textsc{Delambre}, too, in his \textit{Abrégé d'Astronomie}, Paris 1813, p. 647, and in his \textit{Astronomie théorique et pratique} III, Paris 1814, p. 712, makes the incorrect statement that Easter in the Gregorian calendar can never fall on 25 April. \textsc{Delambre} later***) corrected his erroneous statements.\begingroup\GaussNewcommand{\thefootnote}{}\footnotetext{***) \textsc{Delambre}, \textit{Formules pour calculer la Lettre Dominicale, le Nombre d'Or, l'Epacte et la fête de Pâques, pour une année Grégorienne ou Julienne quelconque}, Connaissance des tems pour l'an 1817, Paris 1815, pp. 307~ff., especially p. 315; cf. also \textsc{Delambre}, \textit{Histoire de l'Astronomie moderne} I, Paris 1821, p. 24.}\endgroup Von \textsc{Zach}, too,$\dagger$) when he reproduced \textsc{Gauss}’s Easter formula again, gave correct information about 25 April as the date of Easter in the Gregorian calendar.\begingroup\GaussNewcommand{\thefootnote}{}\footnotetext{$\dagger$) Baron \textsc{de Zach}, \textit{Notes}, Correspondance astronomique I, Genoa 1818, p. 568.}\endgroup
\nopagebreak[4]\begin{flushright}\textsc{Loewy.}\end{flushright}
\endgroup
\nopagebreak[4]\begin{center}\rule{.24\textwidth}{.35pt}\end{center}
\par\endgroup

%% ---- begin parts/chronology_II_206_207.tex (inlined; the line after its last line continues the line that input it)
\par\begingroup\NoSourceHead\par\Needspace{13\baselineskip}\SourceLeaf{206}
\begin{center}
{[II.]}\\[.8em]
\textbf{CORRECTION TO THE ARTICLE:}\\[.4em]
\textbf{BERECHNUNG DES OSTERFESTES MON. CORR. 1800 AUG. p. 121[*)].}\\[.7em]
\rule{\textwidth}{.35pt}\\[.2em]
{\small Zeitschrift für Astronomie und verwandte Wissenschaften, ed. by v. \textsc{Lindenau} and \textsc{Bohnenberger},\\
1, 1816 Jan. and Febr., p. 158.}\\[.2em]
\rule{\textwidth}{.35pt}
\end{center}
\begingroup\GaussNewcommand{\thefootnote}{}\footnotetext{[*) Werke VI, p. 73.]}\endgroup 
\noindent\hspace*{\parindent}The rule given on p. 129 [Werke VI, p. 78] gives the auxiliary quantity $M$ one unit too small from the year 4200 to 4300, from 4500 to 4600, from 4800 to 4900, etc., and in later centuries the difference between the result of that rule and what the arrangement of the Gregorian calendar requires can grow ever larger. I owe this observation to Dr. \textsc{Tittel} from Eger, who is now staying in Göttingen and is devoting himself with remarkable zeal to the study of the astronomical sciences.

The reason for this difference is something I overlooked when I drew up that rule: the makers of the Gregorian calendar shift the so-called lunar equation, which through 3900 inclusive is applied every 300 years, from 4200 to 4300, because in their view this equation should really be applied once every $312\frac12$ years. Without going into the question here of whether this arrangement achieves its intended purpose, I will only point out that my rule can easily be made to agree completely with the Gregorian calendar as it stands if, for the number $p$, instead of the quotient on dividing the number $k$ by 3 as prescribed loc. cit., we simply take the quotient on dividing the number $13+8k$ by 25.
\HistoricalFoot{XI\textsubscript{1}.}{26}
\par\Needspace{10\baselineskip}\SourceLeaf{207}\HistoricalHead{202}{L}{CHRONOLOGY.\quad PUBLICATIONS.}
\begin{center}\textbf{REMARKS.}\end{center}\nopagebreak[4]
\begingroup\small
\noindent\hspace*{\parindent}\textsc{Français}*) was the first to establish publicly, before \textsc{Gauss}, that \textsc{Gauss}’s original rule (Monatliche Correspondenz der Erd- und Himmels-Kunde 2, August 1800, p. 128, Werke VI, p. 78) for determining the number $p$ ceases to hold from the year 4200 onward, and at the same time he gave the number $p$ by the formula $p=Q\left(\dfrac{k-Q\left(\dfrac{k-17}{25}\right)}{3}\right)$, which holds without restriction. Here $Q\left(\dfrac{a}{b}\right)$ is in general to denote the integer quotient on dividing the integer $a$ by the integer $b$.\begingroup\GaussNewcommand{\thefootnote}{}\footnotetext{*) J. F. \textsc{Français}, \textit{Solution directe des principaux problèmes du calendrier}, Annales de Mathématiques pures et appliquées, 4, 1813, p. 273.}\endgroup For calculation, \textsc{Français}’s formula is a little more convenient than \textsc{Gauss}’s rule $p=Q\left(\dfrac{8k+13}{25}\right)$, which \textsc{Gauss} also entered by hand in his copy of the Monatliche Correspondenz 2, p. 128 (cf. Werke VI, p. 79, line 5 from the bottom). Before \textsc{Gauss} published, \textsc{Delambre}, too, in the memoir cited above on p. 200, third footnote (cf. especially loc. cit., p. 316), arrived at the same correction as \textsc{Français}, apparently without knowing \textsc{Français}’s paper. Cf. further \textsc{Delambre}, \textit{Histoire de l'Astronomie moderne}, vol. I, Paris 1821, p. 25. L. \textsc{Ciccolini}**) also says he had realized as early as 1813 that \textsc{Gauss}’s Easter formula needs a change from 4200 onward; he therefore determined \textsc{Gauss}’s number $M$, which depends on $p$ (Werke VI, p. 78), in a way different from \textsc{Gauss}’s.\begingroup\GaussNewcommand{\thefootnote}{}\footnotetext{**) L. \textsc{Ciccolini}, \textit{Formole analitiche pel calcolo della Pasqua e correzione di quelle di Gauss con critiche osservazioni su quanto ha scritto del calendario il Delambre}, Rome 1817, cf. the preface, p. VII, and p. 76. Addendum to this: \textit{Al signor Francesco Carlini astronomo di Brera}, Biblioteca italiana 13, 1819, p. 350; cf. also the preceding review of \textsc{Ciccolini}’s book on p. 346, whose author is to be taken as \textsc{Carlini}.}\endgroup Finally, P. \textsc{Tittel}, who prompted the foregoing \textit{Berichtigung}, uses the value $Q\left(\dfrac{8k+13}{25}\right)$ in the so-called lunar equation in his work \textit{Methodus technica, brevis, perfacilis ac perpetua construendi calendarium ecclesiasticum stylo tam novo quam vetere}, Göttingen 1816, \S~11, Solution I, p. 10***).\begingroup\GaussNewcommand{\thefootnote}{}\footnotetext{***) This passage is not among those that \textsc{Tittel} identifies in the introduction to his work as coming from \textsc{Gauss}; cf. the following section [III.].}\endgroup

The correction that has to be made to the number $p$ also means that \textsc{Gauss}’s statements in his paper \textit{Noch etwas über die Bestimmung des Osterfestes}, Braunschweigisches Magazin, 12 September 1807 (Werke VI, p. 86), about the centuries for which Easter falls on the same date in the Julian and Gregorian calendars are incorrect. The correct value $p=Q\left(\dfrac{8k+13}{25}\right)$ shows that Easter would fall on the same date in both calendars as early as the 68th century, that is, from 6700 to 6799, much earlier, then, than \textsc{Gauss} finds, if the calendars were to remain in use unchanged for that long. But days bearing the same date would then always be 7 full weeks apart in the two calendars. In 6800 this agreement ends again and returns from 20700 to 20799, when the difference, however, would be 22 weeks. The next-to-last section of the paper by \textsc{Gauss} just cited is to be corrected accordingly (cf. \textsc{Franz Goldscheider}, \textit{Über die Gausssche Osterformel}, part II, Wissenschaftliche Beilage zum Jahresbericht des Luisenstädtischen Realgymnasiums zu Berlin, Easter 1899, pp. 6 and 7).
\nopagebreak[4]\begin{flushright}\textsc{Loewy.}\end{flushright}
\endgroup
\nopagebreak[4]\begin{center}\rule{.24\textwidth}{.35pt}\end{center}
\par\endgroup

%% ---- begin parts/chronology_III_208_210.tex (inlined; the line after its last line continues the line that input it)
\par\begingroup\NoSourceHead\par\Needspace{13\baselineskip}\SourceLeaf{208}
\GaussNewcommand{\ChronMoon}{\mathord{\vcenter{\hbox{\begin{tikzpicture}[x=1ex,y=1ex]
\path[use as bounding box] (0,0) rectangle (.65,1.1);
\path[fill=black] (.6,1.1) .. controls (-.1,1.05) and (-.1,.05) .. (.6,0)
.. controls (.13,.2) and (.13,.9) .. (.6,1.1) -- cycle;
\end{tikzpicture}}}}}
\begin{center}
{[III.]}\\[.8em]
\textbf{[ON THE ECCLESIASTICAL CALENDAR.]}\\[.7em]
\rule{\textwidth}{.35pt}\\[.2em]
{\small P. \textsc{Tittel}, Methodus technica, brevis, perfacilis ac perpetua construendi Calendarium ecclesiasticum stylo\\
tam novo quam vetere, Goettingae 1816, pag. 7, 11, 13.}\\[.2em]
\rule{\textwidth}{.35pt}\\[1em]
\{§ 8.\\[.7em]
\textbf{Problem.}\\[.7em]
\textls[100]{To determine the festival number in Old Style for any given year.}\\[.7em]
\textbf{Solution III.}
\end{center}
\noindent\hspace*{\parindent}Divide the index of the given year successively by the numbers 19, 4, 7, so that the divisions give
\begin{center}
\begin{tabular}{@{}r l l r l l@{}}
1)&of the given index . . .&by&19,&the remainder&$a$\\
2)&of the given index . . .&by&4,&the remainder&$b$\\
3)&of the given index . . .&by&7,&the remainder&$c$\\
4)&of the number $19a+15$ . . .&by&30,&the remainder&$d$\\
5)&of the number $2b+4c+6d+6$ . . .&by&7,&the remainder&$e$.
\end{tabular}
\end{center}
\noindent\hspace*{\parindent}
The required festival number will, without any exception, equal the sum $d+e+1$.
\par\Needspace{11\baselineskip}\begin{center}
§ 12.\\[.7em]
\textbf{Problem.}\\[.7em]
\textls[100]{To calculate the lunisolar equation for any assigned year.}\\[.7em]
\textbf{Solution.}
\end{center}
\noindent\hspace*{\parindent}Subtract the lunar equation for the assigned year, calculated as in (\S~11), from the solar equation for the same year, found as in (\S~10); divide the difference by 30, \HistoricalFoot{}{26\textsuperscript{*}}\HistoricalHead{204}{L}{CHRONOLOGY.\quad PUBLICATIONS.}\SourceLeaf{209}discard the quotient, and record only the remainder: this will be the required lunisolar equation. If, then, we call the solar equation for the assigned year $\odot$, the lunar equation $\ChronMoon$, and the lunisolar equation $\odot\ChronMoon$, we have $\odot\ChronMoon={}$ the remainder of the number $(\odot-\ChronMoon)$ divided by 30.
\begin{center}\textbf{Examples.}\end{center}
\noindent\hspace*{\parindent}1) The lunisolar equation for the year 1815 is: 6. For in this year (\S~10) gave $\odot=14$ and (\S~11) gave $\ChronMoon=8$, so $\odot\ChronMoon=6$.

2) The lunisolar equation for the year 1783 was likewise: 6. For in this year we had $\odot=13$ in (\S~10) and $\ChronMoon=7$ in (\S~11), from which $\odot\ChronMoon=6$ follows.

3) The lunisolar equation for the year 28066 will be 28. For in this year we found $\odot=210$ in (\S~10) and $\ChronMoon=92$ in (\S~11), so $\odot-\ChronMoon=118$, and hence $\odot\ChronMoon=28$.
\begin{center}
§ 14.\\[.7em]
\textbf{Problem.}\\[.7em]
\textls[100]{To determine the festival number of any given year in New Style.}\\[.7em]
\textbf{Solution II.}
\end{center}
\noindent\hspace*{\parindent}A. Let division give:
\begin{center}
\begin{tabular}{@{}r l l r l l@{}}
1)&of the index of the given year&by&19,&the remainder&$a$\\
2)&of the index of the given year&by&4,&the remainder&$b$\\
3)&of the index of the given year&by&7,&the remainder&$c$\\
4)&of the number $19a+17+\odot\ChronMoon$&by&30,&the remainder&$d$\\
5)&of the number $2b+4c+6d+4+\odot$&by&7,&the remainder&$e$.
\end{tabular}
\end{center}
\noindent\hspace*{\parindent}
B. The required festival number will equal the number $(d+e+1)$, except in two cases:

1) If $d+e+1=36$ is found. Or

2) If $d+e+1=35$, and at the same time $d=28$, $e=6$, and the lunisolar equation has one of the following values: 4, 7, 12, 15, 18, 23, 26, 29.

For in these two cases the festival number found by the usual rule must be docked 7 units, and so in the first case the festival number will be $36-7=29$; in the second, however, $28=35-7$.\}
\par\Needspace{10\baselineskip}\SourceLeaf{210}\HistoricalHead{205}{R}{REMARKS.}
\begin{center}\textbf{REMARKS.}\end{center}\nopagebreak[4]
\begingroup\small
\noindent\hspace*{\parindent}The passages from \textsc{Tittel}’s work printed above are identified as coming from \textsc{Gauss} by these words in the introduction: ``I owe the most elegant solutions, the third in \S~8, the first in \S~12, and the second in \S~14, to that famous man, \textsc{Carl Friedrich Gauss}.''

Since March $21+{}$ the festival number gives the date of Easter, Solution III of \S~8 agrees completely, for the Julian calendar, with \textsc{Gauss}’s rule in Werke VI, p. 78.

According to \textsc{Tittel} (\textit{Methodus technica}, \S~11, p. 10) the lunar equation is
\[
\ChronMoon=Q\left(\frac{13+8k}{25}\right)+2
\]
\par\Needspace{9\baselineskip}\noindent 
and (ibid., \S~10, p. 9) the solar equation is\begingroup\GaussNewcommand{\thefootnote}{}\footnotetext{*) Let $k$ be the century number of the year $A$, so that $k=Q\left(\frac{A}{100}\right)$; $Q$ and $R$ mean quotient and remainder.}\endgroup
\[
\odot=k-Q\left(\frac{k}{4}\right)^{*)};
\]
\noindent 
thus (see \S~12 above)
\[
\odot\ChronMoon=R\left(\frac{k-Q\left(\dfrac{k}{4}\right)-Q\left(\dfrac{13+8k}{25}\right)-2}{30}\right).
\]
\noindent 
Hence for the quantity that \textsc{Gauss} (Werke VI, p. 78) denotes by $M$, if we follow the \textit{Berichtigung} (above, p. 201) and take $p=Q\left(\frac{13+8k}{25}\right)$, we get the congruence $M\equiv\odot\ChronMoon+17$ (mod. 30), and further $N\equiv\odot+4$ (mod. 7). As a result, the expression for \textsc{Tittel}’s quantity 4) becomes $19a+M$, and that for his quantity 5) becomes $2b+4c+6d+N$. This agrees with the rule \textsc{Gauss} gave for the Gregorian calendar (Werke VI, p. 78) when we bear in mind that Easter is celebrated on the day given by March $21+{}$ the festival number.
\nopagebreak[4]\begin{flushright}\textsc{Loewy.}\end{flushright}
\endgroup
\nopagebreak[4]\begin{center}\rule{.24\textwidth}{.35pt}\end{center}
\par\endgroup

%% ---- begin parts/chronology_nachlass_I_211_215.tex (inlined; the line after its last line continues the line that input it)
\par\begingroup\NoSourceHead\par\Needspace{13\baselineskip}\SourceLeaf{211}
\makeatletter\tagsleft@true\let\veqno\@@leqno\makeatother
\begin{center}
{\Large\textls[180]{POSTHUMOUS PAPERS.}}\\[1.5em]
{[I.]}\\[.8em]
\textbf{[TO FIND THE DAY OF THE WEEK FOR 1 JANUARY OF A GIVEN YEAR.\\
GOLDEN NUMBER. EPACT. PASCHAL LIMIT.]}\\[.8em]
\rule{\textwidth}{.35pt}\\[.2em]
{\small [Handwritten entry in: Sammlung astronomischer Tafeln, unter Aufsicht der Kgl. Preußischen Akademie der Wissenschaften, Volume I, Berlin 1776. — Acquired in 1798 by \textsc{Gauss}.]}\\[.2em]
\rule{\textwidth}{.35pt}
\end{center}\nopagebreak[4]
\noindent\hspace*{\parindent}If we denote the least positive remainder of a quantity $A$ with modulus $m$ by $R:A$ (mod. $m$), all the rules of the Gregorian calendar can be put into the following flexible form:
\begin{center}1.\end{center}\nopagebreak[4]
\noindent\hspace*{\parindent}If we count the days from 1\textsuperscript{st} January 1701, that is, label this day 1, the 2\textsuperscript{nd} as 2, the 31\textsuperscript{st} Dec. 1700 as 0, the 30\textsuperscript{th} as $-1$, etc., then the number for 1\textsuperscript{st} January in any year $A$
\[
\begin{aligned}
={}&1+(A-1701)365+\frac14\bigl((A-1701)-R:(A-1701)\ \mathrm{mod.}\,4\bigr)\\
&-\frac1{100}\bigl((A-1701)-R:(A-1701)\ \mathrm{mod.}\,100\bigr)\\
&+\frac1{400}\bigl((A-1601)-R:(A-1601)\ \mathrm{mod.}\,400\bigr).
\end{aligned}
\]
\par\Needspace{7\baselineskip}\begin{center}2.\end{center}\nopagebreak[4]
\noindent\hspace*{\parindent}Numbering the days of the week Sunday, Monday, etc., as 0, 1, etc., we have for 1\textsuperscript{st} January of any year, as a weekday,\SourceLeaf{212}\HistoricalHead{207}{R}{DAY OF THE WEEK FOR 1 JANUARY. GOLDEN NUMBER. EPACT. PASCHAL LIMIT.}
\[
\left.\begin{aligned}
\equiv{}&6+A+(2A+5R:(A-1)\ \mathrm{mod.}\,4)\\
&+(3A+4R:(A-1)\ \mathrm{mod.}\,100)\\
&+(A+2+6R:(A-1)\ \mathrm{mod.}\,400)
\end{aligned}\right\}\ \mathrm{mod.}\,7.
\]
\noindent 
Thus from 1601 to 2000
\[
\equiv6+6A+5R:(A-1)\ \mathrm{mod.}\,4+4R:(A-1)\ \mathrm{mod.}\,100.
\]
\noindent 
In general
\[
\begin{aligned}
\equiv{}&1+5R:(A-1)\ \mathrm{mod.}\,4+4R:(A-1)\ \mathrm{mod.}\,100\\
&+6R:(A-1)\ \mathrm{mod.}\,400.
\end{aligned}
\]
\begin{center}3.\end{center}\nopagebreak[4]
\noindent\hspace*{\parindent}Golden number $=1+R:A$ (mod. 19).\par
\noindent\hspace*{\parindent}Epact from 1700 to $1900\equiv11(R:A\ \mathrm{mod.}\,19)\ \mathrm{mod.}\,30$.\par
\noindent\hspace*{\parindent}Paschal limit
\[
\begin{aligned}
&18\ \text{April}-R:(5+11R:A\ \mathrm{mod.}\,19)\ \mathrm{mod.}\,30\\
={}&21\ \text{March}+R:(23+19\text{[*)]}R:A\ \mathrm{mod.}\,19)\ \mathrm{mod.}\,30.
\end{aligned}
\]
\begingroup\GaussNewcommand{\thefootnote}{}\footnotetext{[*) In the manuscript, 11 mistakenly stands here instead of 19.]}\endgroup
\par\Needspace{7\baselineskip}\begin{center}\textbf{REMARKS ON 1 AND 2.}\end{center}\nopagebreak[4]
\begingroup\small
\noindent\hspace*{\parindent}If we choose 31 December 1700 as our starting date and number it 0, as \textsc{Gauss} requires, the following 1 January 1701 as 1, and so on, then the 365 regular days of each year account for $1+(A-1701)\mathbin{.}365$ days up to and including 1 January of the year $A$ ($A\geqq1701$). \par\Needspace{24\baselineskip}\noindent If every fourth year were a leap year, the following number of leap days would be added to this:
\[
Q\left(\frac{A-1701}{4}\right)^{**)}.
\]
\begingroup\GaussNewcommand{\thefootnote}{}\footnotetext{**) If $a$ and $b$ are any integers ($b>0$), let $R\left(\frac ab\right)$ denote the least nonnegative remainder on dividing $a$ by $b$, and $Q\left(\frac ab\right)$ the corresponding quotient. (For $R\left(\frac ab\right)$, \textsc{Gauss} writes $R:a$ (mod. $b$); to the definition of the symbol $R:a$ (mod. $b$) given by \textsc{Gauss} above on p. 206, first line of text, we must therefore add that it is to be given the value zero whenever $a$ is divisible by $b$.) For example, for $A=1696$:
\[
\begin{gathered}
Q\left(\frac{1696-1701}{4}\right)=-2,\quad R\left(-\frac54\right)=3,\\
Q\left(\frac{1696-1701}{100}\right)=-1,\quad R\left(-\frac5{100}\right)=95.
\end{gathered}
\]
With this convention, for $A<1701$ the negative number
\[
\begin{aligned}
&1+(A-1701)\mathbin{.}365+Q\left(\frac{A-1701}{4}\right)\\
&\qquad-Q\left(\frac{A-1701}{100}\right)+Q\left(\frac{A-1601}{400}\right)
\end{aligned}
\]
gives the number of days by which 1 January of the year $A$ precedes 31 December 1700 (cf. article 1, above, p. 206). Thus our formula (2) (see above in the text) also gives the weekday of 1 January of a year $A<1701$, so that the rule \textsc{Gauss} gives in article 2 holds generally from the introduction of the Gregorian calendar, even for $A<1701$.}\endgroup
\par\Needspace{4\baselineskip}\SourceLeaf{213}\HistoricalHead{208}{L}{CHRONOLOGY. POSTHUMOUS PAPERS.}
\noindent But century years not divisible by 400 are not leap years, so we must add to the expression
\[
1+(A-1701)\mathbin{.}365+Q\left(\frac{A-1701}{4}\right)
\]
\noindent 
the number
\[
-Q\left(\frac{A-1701}{100}\right)+Q\left(\frac{A-1601}{400}\right);
\]
\noindent 
the quantity to be subtracted gives the number of leap days that would be omitted if \textls[120]{no} century year were a leap year, while the quantity to be added gives the number of leap days that come back in because century years divisible by 400 are leap years.

If $\lambda$ and $a$ denote positive integers, we have
\[
A-a=\lambda Q\left(\frac{A-a}{\lambda}\right)+R\left(\frac{A-a}{\lambda}\right)
\]
\noindent 
or
\begin{equation}
Q\left(\frac{A-a}{\lambda}\right)=\frac1\lambda\left\{A-a-R\left(\frac{A-a}{\lambda}\right)\right\}.\tag*{(1)}
\end{equation}
\noindent 
Apply equation (1) first with $a=1701$ and $\lambda=4$, next with $a=1701$ and $\lambda=100$, and finally with $a=1601$ and $\lambda=400$; we then get
\[
\begin{aligned}
&1+(A-1701)\mathbin{.}365+Q\left(\frac{A-1701}{4}\right)-Q\left(\frac{A-1701}{100}\right)+Q\left(\frac{A-1601}{400}\right)\\
&\quad=1+(A-1701)\mathbin{.}365+\frac14\left[(A-1701)-R\left(\frac{A-1701}{4}\right)\right]\\
&\qquad\qquad-\frac1{100}\left[(A-1701)-R\left(\frac{A-1701}{100}\right)\right]\\
&\qquad\qquad+\frac1{400}\left[(A-1601)-R\left(\frac{A-1601}{400}\right)\right]
\end{aligned}
\]
\noindent 
as \textsc{Gauss} states in article 1.

1 January 1701 was a Saturday; if, following \textsc{Gauss}, we number the weekdays in the order Sunday, Monday, etc., as 0, 1, etc., then Saturday has the number 6. The number corresponding to the weekday of 1 January of the year $A$ is therefore congruent to the following:
\begin{equation}
\begin{aligned}
&6+(A-1701)\mathbin{.}365+Q\left(\frac{A-1701}{4}\right)-Q\left(\frac{A-1701}{100}\right)+Q\left(\frac{A-1601}{400}\right)\\
&\quad\equiv6+A+\left[Q\left(\frac{A-1}{4}\right)-425\right]-\left[Q\left(\frac{A-1}{100}\right)-17\right]\\
&\qquad\qquad+\left[Q\left(\frac{A-1}{400}\right)-4\right]\quad(\mathrm{mod.}\,7).
\end{aligned}\tag*{(2)}
\end{equation}
\noindent 
Multiplying the identity
\[
A-1=4Q\left(\frac{A-1}{4}\right)+R\left(\frac{A-1}{4}\right)
\]
\noindent 
by 2, we get
\[
2A-2=8Q\left(\frac{A-1}{4}\right)+2R\left(\frac{A-1}{4}\right)
\]
\noindent 
and hence
\begin{equation}
Q\left(\frac{A-1}{4}\right)\equiv2A-2-2R\left(\frac{A-1}{4}\right)\quad(\mathrm{mod.}\,7).\tag*{(3)}
\end{equation}
\par\Needspace{4\baselineskip}\SourceLeaf{214}\HistoricalHead{209}{R}{REMARKS.}
\noindent Multiplying the identity
\[
A-1=100Q\left(\frac{A-1}{100}\right)+R\left(\frac{A-1}{100}\right)
\]
\noindent 
by 3, we get
\[
3A-3=300Q\left(\frac{A-1}{100}\right)+3R\left(\frac{A-1}{100}\right)
\]
\noindent 
and hence
\[
3A-3\equiv6Q\left(\frac{A-1}{100}\right)+3R\left(\frac{A-1}{100}\right)\quad(\mathrm{mod.}\,7)
\]
\noindent 
or
\begin{equation}
-Q\left(\frac{A-1}{100}\right)\equiv3A-3+4R\left(\frac{A-1}{100}\right)\quad(\mathrm{mod.}\,7).\tag*{(4)}
\end{equation}
\noindent 
Furthermore,
\[
A-1=400Q\left(\frac{A-1}{400}\right)+R\left(\frac{A-1}{400}\right)
\]
\noindent 
and hence
\begin{equation}
Q\left(\frac{A-1}{400}\right)\equiv A-1+6R\left(\frac{A-1}{400}\right)\quad(\mathrm{mod.}\,7).\tag*{(5)}
\end{equation}
\noindent 
Substituting in (2) the values of $Q\left(\frac{A-1}{4}\right)$, $-Q\left(\frac{A-1}{100}\right)$, and $Q\left(\frac{A-1}{400}\right)$ from (3), (4), and (5), we find that (2) becomes
\[
\begin{aligned}
&6+A+\left[2A-2-2R\left(\frac{A-1}{4}\right)-425\right]\\
&\qquad+\left[3A-3+4R\left(\frac{A-1}{100}\right)+17\right]+\left[A-1+6R\left(\frac{A-1}{400}\right)-4\right]\\
&\quad\equiv6+A+\left[2A+5R\left(\frac{A-1}{4}\right)\right]+\left[3A+4R\left(\frac{A-1}{100}\right)\right]\\
&\qquad\qquad+\left[A+2+6R\left(\frac{A-1}{400}\right)\right]\quad(\mathrm{mod.}\,7)\\
&\quad\equiv1+5R\left(\frac{A-1}{4}\right)+4R\left(\frac{A-1}{100}\right)+6R\left(\frac{A-1}{400}\right)\quad(\mathrm{mod.}\,7).
\end{aligned}
\]

This is \textsc{Gauss}’s result. His statements about the years from 1601 to 2000 follow from the fact that in this period the century years are not leap years, so that in formula (2) the term $Q\left(\frac{A-1601}{400}\right)$, and thus in the next-to-last formula the term $A+2+6R\left(\frac{A-1}{400}\right)$, can be left out.
\par\Needspace{7\baselineskip}\begin{center}\textbf{REMARKS ON 3.}\end{center}\nopagebreak[4]
\noindent\hspace*{\parindent}The golden number, the ordinal number of the year $A$ in the 19-year lunar cycle, is, as \textsc{Gauss} states, $1+R\left(\frac A{19}\right)$ (cf. also Werke VI, p. 75).

The Gregorian epact for the year $A$ has the value
\[
E=R\left(\frac{53+11R\left(\dfrac A{19}\right)-M}{30}\right)
\] \HistoricalFoot{XI\textsubscript{1}.}{27}\noindent where we are to take
\[
M=R\left(\frac{15+k-Q\left(\dfrac{8k+13}{25}\right)-Q\left(\dfrac k4\right)}{30}\right),\quad k=Q\left(\frac A{100}\right).
\]
\noindent 
The Gregorian paschal limit (that is, the paschal full moon) falls on
\[
\text{March }21+R\left(\frac{M+19R\left(\dfrac A{19}\right)}{30}\right);
\]
\par\Needspace{4\baselineskip}\SourceLeaf{215}\HistoricalHead{210}{L}{CHRONOLOGY. POSTHUMOUS PAPERS.}
\noindent if, however, 19 April comes out, we always take the 18th, and if 18 April comes out and at the same time $R\left(\frac A{19}\right)>10$, we take 17 April. The first exceptional case
\[
R\left(\frac{M+19R\left(\dfrac A{19}\right)}{30}\right)=29
\]
\noindent 
is possible only if $M$ has one of the 19 values listed by \textsc{Gauss}, Werke VI, p. 79:
\[
0,\ 2,\ 3,\ 5,\ 6,\ 8,\ 10,\ 11,\ 13,\ 14,\ 16,\ 17,\ 19,\ 21,\ 22,\ 24,\ 25,\ 27,\ 29.
\]
\noindent 
The second exceptional case
\[
R\left(\frac{M+19R\left(\dfrac A{19}\right)}{30}\right)=28,\quad R\left(\frac A{19}\right)>10
\]
\noindent 
can occur only if $M$ has one of the 8 values listed there by \textsc{Gauss}:
\[
2,\ 5,\ 10,\ 13,\ 16,\ 21,\ 24,\ 29.
\]
\noindent 
If, then, we set
\[
R\left(\frac{M+19R\left(\dfrac A{19}\right)}{30}\right)=d,\quad R\left(\frac A{19}\right)=a
\]
\noindent 
the Gregorian paschal limit is given \textls[120]{without exception} by the formula
\[
\text{March }21+d-Q\left(\frac{d+Q\left(\dfrac a{11}\right)}{29}\right).
\]

For the years 1700 to 1899, $M$ has the value 23; for this period, then, in agreement with \textsc{Gauss}’s statement (above, p. 207, article 3), we get
\[
E=R\left(\frac{11R\left(\dfrac A{19}\right)}{30}\right).
\]
\noindent 
Since the value $M=23$ does not occur in either of the exceptions just discussed, the paschal limit for the years 1700 to 1899 is given, as \textsc{Gauss} states loc. cit. and also in his first publication, Werke VI, p. 75, by the formula
\[
\text{March }21+R\left(\frac{23+19R\left(\dfrac A{19}\right)}{30}\right)=\text{April }18-R\left(\frac{5+11R\left(\dfrac A{19}\right)}{30}\right)
\]
\noindent 
with no correction needed here.
\nopagebreak[4]\begin{flushright}\textsc{Loewy.}\end{flushright}
{\normalsize \nopagebreak[4]\begin{center}\rule{.24\textwidth}{.35pt}\end{center}}
\par\endgroup\endgroup

\GaussFitTablestrue%% the edition's file hook (FitTables)
\par\begingroup
\par\Needspace{13\baselineskip}\SourceLeaf{216}\NoSourceHead
\begin{center}
[II.]\par\medskip
\large GENERAL RULES FOR CALCULATING EASTER DAY\par
FOR ANY GIVEN YEAR ACCORDING TO BOTH THE\par
GREGORIAN AND JULIAN CALENDARS.
\end{center}\nopagebreak[4]
\noindent\rule{\textwidth}{0.4pt}
\begin{center}\small
[Manuscript entry in \textsc{Christian Wolf}, Elementa matheseos universae, volume IV. --- Acquired by \textsc{Gauss} in 1800.]
\end{center}
\noindent\rule{\textwidth}{0.4pt}
\begin{center}
\setlength{\tabcolsep}{5pt}\GaussNewcommand{\arraystretch}{1.3}
\begin{tabular}{|c|c|c|}\hline
Let the division of & by & yield the remainder (least positive)\\
the year number & $19$ & $a$\\
the year number & $4$ & $b$\\
the year number & $7$ & $c$\\
$19a+M$ & $30$ & $d$\\
$2b+4c+6d+N$ & $7$ & $e$\\\hline
\multicolumn{3}{|c|}{And Easter Day will be $22+d+e$ Mar. or $d+e-9$ Apr.}\\\hline
\end{tabular}
\end{center}
\begin{center}
Ex[ample] for $1715$.
\[
\begin{array}{rc}
a&5\\
b&3\\
c&0\\
19a+M&118\\
d&28\\
2b+4c+6d+N&177\\
e&2
\end{array}
\]
Easter $21$ Apr.
\end{center}
\noindent\hspace*{\parindent}
In the Julian calendar we always have $M=15$, $N=6$.
\HistoricalFoot{}{$27^{\ast}$}

\par\Needspace{4\baselineskip}\SourceLeaf{217}\HistoricalHead{212}{L}{CHRONOLOGY.\quad POSTHUMOUS PAPERS.}
In the Gregorian calendar, however, these numbers have constant values for at least a hundred years at a time; specifically,
\begin{center}\small
\setlength{\tabcolsep}{3pt}\GaussNewcommand{\arraystretch}{1.25}
\begin{tabular}{rcc|rcc}
\shortstack[r]{From the introduction of the\\Gregorian calendar through $1699$} & $M=22$ & $N=2$ & $2300$---$2399$ & $M=26$ & $N=1$\\
$1700$---$1799$ & $23$ & $3$ & $2400$---$2499$ & $25$ & $1$\\
$1800$---$1899$ & $23$ & $4$ & $2500$---$2599$ & $26$ & $2$\\
$1900$---$1999$ & $24$ & $5$ & $2600$---$2699$ & $27$ & $3$\\
$2000$---$2099$ & $24$ & $5$ & $2700$---$2799$ & $27$ & $4$\\
$2100$---$2199$ & $24$ & $6$ & $2800$---$2899$ & $27$ & $4$\\
$2200$---$2299$ & $25$ & $0$ & $2900$---$2999$ & $28$ & $5$
\end{tabular}\par
etc.
\end{center}
\par\Needspace{7\baselineskip}\noindent 
In general, in the Gregorian calendar the values of $M$, $N$ for each hundred years from $100k$ to $100k+99$ are found as follows:
\begin{center}
Let $k$ be divided by $\left|\begin{smallmatrix}3\\4\end{smallmatrix}\right|$ and let the resulting quotient, with the remainder discarded, be $\left|\begin{smallmatrix}p\\q\end{smallmatrix}\right|$; then
\end{center}
\[
\begin{aligned}
M&\equiv15+k-p-q\quad(\text{M[od.]}\ 30)\\
N&\equiv4+k-q\quad(\text{M[od.]}\ 7).
\end{aligned}
\]

\textls[120]{There are two exceptions to these rules in the Gregorian calendar.}

1) Whenever the calculation gives $26^{\mathrm{th}}$ April for Easter Day, $19^{\mathrm{th}}$ April must be taken in its place. ---

This case can occur only in centuries in which $11(M+1)$ divided by $30$ gives a remainder less than $19$, namely when $M\equiv0,\allowbreak 2,\allowbreak 3,\allowbreak 5,\allowbreak 6,\allowbreak 8,\allowbreak 10,\allowbreak 11,\allowbreak 13,\allowbreak 14,\allowbreak 16,\allowbreak 17,\allowbreak 19,\allowbreak 21,\allowbreak 22,\allowbreak 24,\allowbreak 25,\allowbreak 27,\allowbreak 29$.

2) Whenever $d=28$, $e=6$, and in addition $11(M+1)$ divided by $30$ gives a remainder less than $8$, Easter is celebrated not on $25^{\mathrm{th}}$ April but on $18^{\mathrm{th}}$ April. For this to happen, we must have $M=2,\allowbreak 5,\allowbreak 10,\allowbreak 13,\allowbreak 16,\allowbreak 21,\allowbreak 24,\allowbreak 29$.

\begin{center}\small REMARKS.\end{center}\nopagebreak[4]
\begingroup\small
\noindent\hspace*{\parindent}This entry seems to have been made by \textsc{Gauss} only after he published \textit{Berechnung des Osterfestes} in the Monatliche Correspondenz zur Beförderung der Erd- und Himmels-Kunde 2, August 1800, p. 121, Werke VI, p. 73. In the note printed here he observes, in the second exceptional case, that for the $8$ values of $M$ in question, $11(M+1)$ divided by $30$ gives a remainder that is even less than $8$, not merely, as \textsc{Gauss}’s publication has it, \HistoricalHead{213}{R}{REMARKS.}\SourceLeaf{218}less than $19$ (see Werke VI, p. 79, line 12 from the bottom); the values of $M$ and $N$ are also given here through the year $2999$ instead of through $2499$ as there.

In \textsc{Kästner}’s \textit{Anfangsgründe der angewandten Mathematik} (Der mathematischen Anfangsgründe zweyter Theil), second division, which \textsc{Gauss} acquired in 1791, \textsc{Gauss} also made an entry about calculating Easter that seems to date from before the first publication, to judge by the still not entirely clear statement about the two exceptional cases in the Gregorian calendar. On the other hand, he gives a different way of finding $M$ and $N$ there. In his first publication (Werke VI, p. 78), \textsc{Gauss} gives the following rule for finding $M$ and $N$, as he does above on p. 212:
\begin{center}
$\left\{\begin{smallmatrix}M\\N\end{smallmatrix}\right\}$ the remainder one obtains when one divides $\left\{\begin{smallmatrix}15+k-p-q\\4+k-q\end{smallmatrix}\right\}$ by $\left\{\begin{smallmatrix}30\\7\end{smallmatrix}\right\}$,
\end{center}
\noindent where we are to take
\[
p=Q\left(\frac{k}{3}\right),\quad q=Q\left(\frac{k}{4}\right).
\]
\par\Needspace{10\baselineskip}\noindent 
In the entry in \textsc{Kästner} just mentioned, we read:
\begin{quote}\normalsize
``In general, from $100k$ to $100k+99$
\[
\begin{aligned}
k&\equiv p\quad(\text{Mod.}\ 3)\\
&\equiv q\quad(\text{Mod.}\ 4)\\
&\equiv r\quad(\text{Mod.}\ 7)\\
M&\equiv15+\tfrac{5}{12}k+\tfrac{1}{3}p+\tfrac{1}{4}q\quad(\text{Mod.}\ 30)\\
N&\equiv4+2q+6r\quad(\text{Mod.}\ 7)\text{''.}
\end{aligned}
\]
\end{quote}
\noindent\hspace*{\parindent}Let $Q$ and $R$ denote quotient and remainder, and use the identities
\begingroup\makeatletter\tagsleft@true\let\veqno\@@leqno\makeatother
\begin{align}
k&=3Q\left(\frac{k}{3}\right)+R\left(\frac{k}{3}\right),\tag*{(1)}\\
k&=4Q\left(\frac{k}{4}\right)+R\left(\frac{k}{4}\right),\tag*{(2)}\\
k&=7Q\left(\frac{k}{7}\right)+R\left(\frac{k}{7}\right).\tag*{(3)}
\end{align}
\endgroup
\noindent 
Then first, by (1) and (2),
\[
\begin{aligned}
15+k-Q\left(\frac{k}{3}\right)-Q\left(\frac{k}{4}\right)
&=15+k-\frac{k-R\left(\frac{k}{3}\right)}{3}-\frac{k-R\left(\frac{k}{4}\right)}{4}\\
&=15+\frac{5}{12}k+\frac{1}{3}R\left(\frac{k}{3}\right)+\frac{1}{4}R\left(\frac{k}{4}\right);
\end{aligned}
\]
\noindent 
further, if we multiply (2) by $2$ and (3) by $6$ and add, we have
\[
8k=8Q\left(\frac{k}{4}\right)+2R\left(\frac{k}{4}\right)+42Q\left(\frac{k}{7}\right)+6R\left(\frac{k}{7}\right)
\]
\noindent 
or
\[
k\equiv Q\left(\frac{k}{4}\right)+2R\left(\frac{k}{4}\right)+6R\left(\frac{k}{7}\right)\quad(\text{mod.}\ 7).
\]
\noindent 
Thus, second,
\[
4+k-Q\left(\frac{k}{4}\right)\equiv4+2R\left(\frac{k}{4}\right)+6R\left(\frac{k}{7}\right)\quad(\text{mod.}\ 7).
\]
\par\Needspace{4\baselineskip}\SourceLeaf{219}\HistoricalHead{214}{L}{CHRONOLOGY.\quad POSTHUMOUS PAPERS.}
\noindent This proves that the two statements by \textsc{Gauss} are equivalent; both hold only up to the year $4200$ (cf. p. 201 above).

One more point about \textsc{Gauss}’s first publication on Easter (Werke VI, p. 73): on pp. 128--129 of his copy of the Monatliche Correspondenz zur Beförderung der Erd- und Himmels-Kunde 2, he added handwritten remarks amid the text of his paper. In reprinting \textsc{Gauss}’s paper, \textsc{Schering} included the following one in Werke VI, p. 79, line 11: ``(E.g. 1609, 1989)''. \textsc{Gauss} made a slip in writing the last number; the year in question is 1981, as correctly given in Werke VI, p. 85, line 15 from the bottom. In the entry mentioned in \textsc{Kästner}’s \textit{Anfangsgründe}, the exceptional cases are also correctly described as follows:
\begin{center}\normalsize
This happens for the first time in $\begin{array}{r}1954\\1981,\end{array}$ when Easter falls on $\begin{array}{c}18\\19\end{array}$ April.
\end{center}
\par\Needspace{6\baselineskip}\noindent\hspace*{\parindent}
Further, in his copy of the Monatliche Correspondenz, \textsc{Gauss} entered under exception II (Werke VI, p. 79, line 18):
\begin{center}\normalsize
or if $a>10$.
\end{center}
\noindent This simpler criterion, in place of the test on the remainder of $11M+11$ (cf. above, p. 212), is also found in \textsc{Gauss}’s publication \textit{Noch etwas über die Bestimmung des Osterfestes} (Werke VI, p. 85, line 12 from the bottom). \textsc{Schering} included \textsc{Gauss}’s further entries at the place in question under the heading ``[Handwritten remark]'' in Werke VI, p. 79, at the bottom; for the rule given there for determining $p$, cf. the \textit{Berichtigung}, above, p. 201; for the counts concerning the intervals between Easter and Michaelmas, cf. \textsc{Franz Goldscheider}, \textit{Über die Gausssche Osterformel} II, Wissenschaftliche Beilage zum Jahresbericht des Luisenstädtischen Realgymnasiums zu Berlin, Easter 1899, p. 29.
\nopagebreak[4]\begin{flushright}\textsc{Loewy.}\end{flushright}
{\normalsize \nopagebreak[4]\begin{center}\rule{0.25\textwidth}{0.4pt}\end{center}}
\par\endgroup\endgroup
\GaussFitTablesfalse
\par\begingroup\NoSourceHead\par\Needspace{13\baselineskip}\SourceLeaf{220}
\makeatletter\tagsleft@true\let\veqno\@@leqno\makeatother
\par\Needspace{7\baselineskip}\begin{center}
[III.]\par\medskip
\textbf{CALCULATION OF THE NEW MOON OF TISRI FOR EVERY JEWISH YEAR $A$.}\par\medskip
\rule{\textwidth}{.35pt}\par
{\small [Handwritten entry in \textsc{Christian Wolf}, Elementa matheseos universae, volume IV. --- Acquired by \textsc{Gauss} in 1800.]}\par
\rule{\textwidth}{.35pt}
\end{center}\nopagebreak[4]
\begin{center}[1.]\end{center}\nopagebreak[4]
\noindent\hspace*{\parindent}We label the day of Molad Tohu, or 7 Oct. of the year 953 of the Julian period, 2, the next day 3, and so on indefinitely. The question is on what day $x$ the new moon of Tisri in the year $A$ will fall.

Solution. Let the division of the number $7A+13$ by $19$ give the remainder $a$; then
\[
\begin{aligned}
x&=\frac{5604}{25\,920}+\frac{1}{19}(235A-234-a)\times\left(29\frac{13753}{25\,920}\right)\\
&=A\times365\frac{24311}{98\,496}-1\frac{272\,953}{492\,480}a-363\frac{234\,606}{492\,480}.
\end{aligned}
\]
\par\Needspace{7\baselineskip}\begin{center}[2.]\end{center}\nopagebreak[4]
\noindent\hspace*{\parindent}On what date of the Julian calendar does the new moon of Tisri in the year $A$ fall?

Year of Christ $=A-3761$.

Divide $A-1$ by $4$, with remainder $b$; the required day is then
\[
A-3761\ \text{year,}\qquad \frac{1}{4}b-\frac{313}{98\,496}A-1\frac{272\,953}{492\,480}a+8\frac{380\,994}{492\,480}\ \text{Oct.}
\]

\par\Needspace{10\baselineskip}\SourceLeaf{221}\HistoricalHead{216}{L}{CHRONOLOGY.\quad POSTHUMOUS PAPERS.}
\begin{center}\small REMARKS.\end{center}\nopagebreak[4]
\begingroup\small
\noindent\hspace*{\parindent}This approach differs in two ways from \textsc{Gauss}’s \textit{Bestimmung des jüdischen Osterfestes} (Werke VI, p. 80, cf. also X\textsubscript{1}, p. 560). First, instead of the remainder when $12A+17$ is divided by $19$ that occurs in the calculation of Easter, it uses the remainder when $7A+13$ is divided by $19$, which is more convenient for calculation and for which we can substitute the equivalent remainder of $7A-6$ divided by $19$. Second, and more significant, the starting point here is the new moon of Tišri\begingroup\GaussNewcommand{\thefootnote}{*)}\footnote{Tišri is the seventh month of the Jewish year; according to Leviticus, chap. 23, verse 24, on its new moon (apart from certain precisely specified exceptions) the ``Feast of Trumpets'', the Jewish New Year, is celebrated, and with it the counting of the new year begins.}\endgroup, the true foundation of Jewish chronology, rather than Passover --- which \textsc{Gauss} probably treated in the publication mentioned only by analogy with his earlier formula for Christian Easter. I shall verify here the two expressions that \textsc{Gauss} sets up; in Jahresbericht der Deutschen Mathematiker-Vereinigung 26, 1917, p. 304, I show how \textsc{Gauss}’s approach leads to formulas for finding the dates of the Jewish New Year and Passover.

In a cycle of $19$ years the Jewish calendar always has $7$ leap years of $13$ months each, namely years $3,6,8,11,14,17$ and $19$ of the cycle, while the other years consist of $12$ months. If we go back from the beginning of the 9th year of any cycle, that is, from the beginning of the year $19Z+9$, where $Z$ denotes any positive integer, in successive steps of $8$ full years, we can see that each such eight-year interval always contains $3$ leap years. Now every positive integer $A$ can be put in one and only one way into the form
\begin{equation}
A=19Z+9-8a\tag*{(1)}
\end{equation}
\noindent 
with $a$ and $Z$ integers and $a$ satisfying the inequality $0\leqq a<19$. If we multiply equation (1) by $7$ and put it in the form
\begin{equation}
7A=19(7Z-3a+3)+a+6\tag*{(1*)}
\end{equation}
\noindent 
we find its solutions at once:
\begin{equation}
a=R\left(\frac{7A-6}{19}\right)\tag*{(2)}
\end{equation}
\noindent 
and
\begin{equation}
Z=\frac{Q\left(\frac{7A-6}{19}\right)+3R\left(\frac{7A-6}{19}\right)-3}{7},\tag*{(3)}
\end{equation}
\noindent 
where $Q,R$ denote the nonnegative integer quotient and remainder, respectively. Writing the positive integer $A$ in the form (1) immediately gives the number of leap years that have elapsed from the beginning of the Jewish era, the beginning of the Jewish year 1, to the beginning of the Jewish year $A$. From the beginning of the Jewish era to the beginning of the year $19Z+9$, $7Z+3$ leap years have elapsed: $7Z$ leap years in the $Z$ completed cycles, and the leap years 3, 6, 8 of the eight elapsed years of the $(Z+1)^{\mathrm{th}}$ cycle. If we go back from the beginning of the year $19Z+9$ to the beginning of the year $19Z+9-8a$, then, by the observation above, the $a$ eight-year intervals we have gone back contain $3a$ leap years. Thus the number of leap years that have elapsed from the beginning of the Jewish era to the beginning of the Jewish year $A=19Z+9-8a$ is $7Z+3-3a$; by (3) and (2) this number is $Q\left(\frac{7A-6}{19}\right)$. The number of leap years that have elapsed up to the beginning of the Jewish year \HistoricalHead{217}{R}{REMARKS.}\HistoricalFoot{XI\textsubscript{1}.}{28}\SourceLeaf{222}$A$ is therefore equal to the largest integer contained in $\dfrac{7A-6}{19}$, $Q\left(\dfrac{7A-6}{19}\right)$.

The $A-1$ years that have elapsed by the beginning of the year $A$ contain $12(A-1)+Q\left(\frac{7A-6}{19}\right)$ months, namely, first, $12(A-1)$ regular months and, second, $Q\left(\frac{7A-6}{19}\right)$ intercalary months.

By equations (3) and (2),
\begin{equation}
12(A-1)+Q\left(\frac{7A-6}{19}\right)=12(A-1)+7Z+3-3a.\tag*{(4)}
\end{equation}
\noindent 
Now by equation (1*),
\[
7Z+3-3a=\frac{7A-a-6}{19};
\]
\noindent 
consequently, expression (4) becomes
\[
\begin{aligned}
12(A-1)+\frac{7A-a-6}{19}
&=\frac{1}{19}[12\mathbin{.}19(A-1)+7A-a-6]\\
&=\frac{1}{19}(235A-234-a).
\end{aligned}
\]

According to Jewish tradition, the new moon of Tišri in the year 1, Molad Tohu\begingroup\GaussNewcommand{\thefootnote}{*)}\footnote{In Hebrew, \textls[120]{Molad} means birth, here in particular the appearance of the moon’s light, hence \textls[120]{new moon}, and \textls[120]{Tohu} means \textls[120]{desolate}, with reference to creation, cf. Genesis chap. 1, verse 2. Molad Tohu is the new moon of creation, the starting point of Jewish chronology.}\endgroup, fell on a Monday, $5\frac{204}{1080}$ hours $=\frac{5604}{25920}$ days after that Monday began; by Jewish reckoning the day begins at 6 in the evening, that is, 6 hours earlier than by Christian reckoning. Since the Jewish month has $29\frac{13753}{25920}$ days, the number of days elapsed since the beginning of the day on which Molad Tohu occurred is, as \textsc{Gauss} states,
\begin{equation}
\begin{aligned}
&\frac{5604}{25920}+\frac{1}{19}(235A-234-a)\mathbin{.}\left(29\frac{13753}{25920}\right)\\
&\qquad=365\frac{24311}{98496}A-1\frac{272953}{492480}a-363\frac{234606}{492480}.
\end{aligned}\tag*{(5)}
\end{equation}
\noindent 
By Jewish reckoning, the day of Molad Tohu, which fell on 7 October 3761 BC\begingroup\GaussNewcommand{\thefootnote}{**)}\footnote{The year 1 of the so-called Julian period is 4713 BC, so that ``the year 953 of the Julian period'', as \textsc{Gauss} specifies it above on p. 215, comes to the year $4714-953=3761$ BC.}\endgroup, began at 6 in the evening on the preceding Sunday.

\textls[120]{Set expression (5) equal to $x+\xi$, where $x$ denotes the integer part and $\xi$ is the positive proper fraction.} If we then number Saturday, 5 October 3761 BC, as 0, the following Sunday as 1, Monday, the day of Molad Tohu, as 2, the following Tuesday as 3, and so on, the new moon of Tišri in the year $A$ gets the number $x+2$. \textsc{Gauss}’s statement about the numbering must therefore be amended accordingly.

To find the date on which the new moon of Tišri in the Jewish year $A$ falls, we proceed as follows. As we have seen, this new moon falls on the $(x+2)^{\mathrm{th}}$ day after 5 October 3761 BC, that is, on the $(x+7)^{\mathrm{th}}$ day after 0 October 3761 BC. Let it now fall $A-1$ Julian years and $t$ days after 0 October 3761 BC, with $t$ a negative number if the new moon of Tišri comes before 0 October. The $A-1$ Julian years have $Q\left(\frac{A-1}{4}\right)$ leap days; for the Julian year 3761 BC, from whose 0 October we are to count, must be taken as a \HistoricalHead{218}{L}{CHRONOLOGY.\quad POSTHUMOUS PAPERS.}\SourceLeaf{223}leap year whose leap day has already passed, and after this year the leap years follow at intervals of four years, so that the first of them is to be counted after $A-1=4$ Julian years have elapsed. The $A-1$ Julian years in question therefore contain
\[
365(A-1)+Q\left(\frac{A-1}{4}\right)=365\frac{1}{4}(A-1)-\frac{1}{4}R\left(\frac{A-1}{4}\right)
\]
\noindent 
days; for
\[
A-1=4Q\left(\frac{A-1}{4}\right)+R\left(\frac{A-1}{4}\right).
\]
\noindent 
Thus the new moon of Tišri in the year $A$ falls exactly
\[
t+365\frac{1}{4}(A-1)-\frac{1}{4}R\left(\frac{A-1}{4}\right)
\]
\noindent 
days after 0 October 3761 BC. But since, as shown above, it falls $x+7$ days after that date, we have the equation
\[
t+365\frac{1}{4}(A-1)-\frac{1}{4}R\left(\frac{A-1}{4}\right)=x+7
\]
\noindent 
or
\begin{equation}
t=x+7-365\frac{1}{4}(A-1)+\frac{1}{4}R\left(\frac{A-1}{4}\right).\tag*{(6)}
\end{equation}
\noindent 
If we add $\xi$ to both sides of (6) and on the right replace $x+\xi$ by its value from (5), we get
\begin{equation}
\begin{aligned}
t+\xi={}&365\frac{24311}{98496}A-1\frac{272953}{492480}a-363\frac{234606}{492480}\\
&+7-365\frac{1}{4}(A-1)+\frac{1}{4}R\left(\frac{A-1}{4}\right)
\end{aligned}\tag*{(7)}
\end{equation}
\noindent 
or
\begin{equation}
t+\xi=\frac{1}{4}R\left(\frac{A-1}{4}\right)-\frac{313}{98496}A-1\frac{272953}{492480}a+8\frac{380994}{492480}\text{\textsuperscript{*)}}.\tag*{(7*)}
\end{equation}
\begingroup\GaussNewcommand{\thefootnote}{}\footnotetext{*) If we multiply the numerator and denominator of the coefficient of $A$ to the right of the equals sign by 5, we see that $t+\xi$ can be written with denominator $492480=19\mathbin{.}24\mathbin{.}1080$. But for carrying out and checking the calculation it matters that $\xi$ can always be written as a proper fraction with denominator $25920=24\mathbin{.}1080$. For $\xi$ can also be defined as the fractional part of the expression on the left of the equals sign in (5), where $\dfrac{235A-234-a}{19}$, the number of months elapsed up to the beginning of the year $A$, is an integer.}\endgroup Thus $t$ is the integer part and $\xi$ the positive proper fraction of the expression on the right of (7*). This result, that the new moon of Tišri in the Jewish year $A$ falls on the $t^{\mathrm{th}}$ of Julian October in the year $A-3761$ AD, agrees with \textsc{Gauss}’s statement. If $t$ is zero or negative, the $t^{\mathrm{th}}$ of Julian October means the same as the $(30+t)^{\mathrm{th}}$ of Julian September.
\nopagebreak[4]\begin{flushright}\textsc{Loewy.}\end{flushright}
{\normalsize \nopagebreak[4]\begin{center}\rule{.25\textwidth}{.35pt}\end{center}}
\par\endgroup\endgroup

%% ---- begin parts/astronomy_title_224.tex (inlined; the line after its last line continues the line that input it)
\clearpage\begingroup\NoSourceHead\pdfbookmark[0]{THEORETICAL ASTRONOMY. SUPPLEMENTS TO VOLUMES VI AND VII.}{en-div-224-0}\hypertarget{en-div-224-0}{}\zlabel{en-div-224-0}\SourceLeaf{224}
\vspace*{.22\textheight}
\begin{center}
{\Large THEORETICAL ASTRONOMY.}\par\vspace{1.6em}
SUPPLEMENTS TO VOLUMES VI AND VII.
\end{center}\nopagebreak[4]
\HistoricalFoot{}{28\textsuperscript{*}}
\par\endgroup

%% ---- begin parts/elliptische_I_1_226_227a.tex (inlined; the line after its last line continues the line that input it)
\GaussNewcommand{\AstNode}{\mathord{\vcenter{\hbox{\begin{tikzpicture}[x=1ex,y=1ex,line width=.06ex]
\draw (-.27,.03) circle (.135);
\draw (.27,.03) circle (.135);
\draw (-.19,.14) .. controls (-.55,.78) and (.55,.78) .. (.19,.14);
\end{tikzpicture}}}}}
\clearpage\begingroup\NoSourceHead\SourceLeaf{226}
\begin{center}
{\Large DETERMINATION OF ELLIPTIC ORBITS.}\par\vspace{1.2em}
{\large\textls[140]{POSTHUMOUS PAPERS.}}\par\vspace{1.2em}
[I.]
\end{center}\nopagebreak[4]
\noindent{\small [p. 1]}
\begin{center}
DETERMINATION OF THE ORBITS OF CELESTIAL BODIES
\end{center}\nopagebreak[4]
\noindent\rule{\linewidth}{.35pt}\par
\noindent{\small [From Notebook 16, Bb, Den astronomischen Wissenschaften gewidmet, November 1801, pp. 1–8.]}
\par\noindent\rule{\linewidth}{.35pt}
\par\Needspace{7\baselineskip}\begin{center}
[1.]\par\medskip
\textls[100]{Meaning of the symbols occurring here.}
\end{center}\nopagebreak[4]
\noindent\begin{minipage}[t]{.48\linewidth}
\small\setlength{\tabcolsep}{0pt}\GaussNewcommand{\arraystretch}{1.2}
\begin{tabular}{@{}l@{\quad}p{.77\linewidth}@{}}
$\alpha$ .\,.\,. & Geocentric longitude of the celestial body\\
$\delta$ .\,.\,. & Geocentric latitude\\
$\Theta$ .\,.\,. & Tangent of the latitude\\
$\Delta$ .\,.\,. & Curtate distance from the Earth\\
$\lambda$ .\,.\,. & Heliocentric longitude\\
$\beta$ .\,.\,. & Heliocentric latitude\\
$\vartheta$ .\,.\,. & Tangent of this latitude\\
$\rho$ .\,.\,. & Curtate distance from the Sun\\
$r$ .\,.\,. & True distance from the Sun
\end{tabular}
\end{minipage}\hfill\vrule width .35pt\hfill \begin{minipage}[t]{.48\linewidth}
\small\setlength{\tabcolsep}{0pt}\GaussNewcommand{\arraystretch}{1.2}
\begin{tabular}{@{}l@{\quad}p{.77\linewidth}@{}}
$t$ .\,.\,. & Time of observation\\
$v$ .\,.\,. & Longitude in the orbit\\
$M$ .\,.\,. & True anomaly [\textsuperscript{*})]\\
$E$ .\,.\,. & Eccentric anomaly [\textsuperscript{*})]\\
$N$ .\,.\,. & Mean anomaly [\textsuperscript{*})]\\
$u$ .\,.\,. & Mean longitude\\
$R$ .\,.\,. & Distance of the Sun from the Earth\\
$V$ .\,.\,. & True longitude of the Sun\\
$U$ .\,.\,. & Mean longitude of the Sun.
\end{tabular}
\end{minipage}
\par\begingroup\GaussNewcommand{\thefootnote}{}\footnotetext{[\textsuperscript{*}) Reckoned from aphelion.]}\endgroup
\par
\HistoricalHead{222}{L}{THEORETICAL ASTRONOMY. POSTHUMOUS PAPERS.}\par\Needspace{4\baselineskip}\SourceLeaf{227}
The same symbols with primes have corresponding meanings for other observations.

\medskip\noindent\begin{minipage}[c]{.54\linewidth}
\setlength{\tabcolsep}{0pt}\GaussNewcommand{\arraystretch}{1.2}
\begin{tabular}{@{}l@{\quad}p{.78\linewidth}@{}}
$\AstNode$ .\,.\,. & Longitude of the ascending node\\
$i$ .\,.\,. & Inclination of the orbit\\
$g$ .\,.\,. & Its tangent\\
$\omega$ .\,.\,. & Position of aphelion\\
$e$ .\,.\,. & Eccentricity\\
$\varphi$ .\,.\,. & Arc whose sine $=e$\\
$a$ .\,.\,. & Semimajor axis\\
$b$ .\,.\,. & Semiminor axis\\
$p$ .\,.\,. & Semilatus rectum
\end{tabular}
\end{minipage}\hfill
\begin{minipage}[c]{.42\linewidth}
\setlength{\parindent}{1.2em}
Note. The longitudes are all sidereal, that is, reckoned from a fixed but otherwise arbitrary point in the sky.
\end{minipage}
\par\endgroup

%% ---- begin parts/elliptische_I_2_227b_228a.tex (inlined; the line after its last line continues the line that input it)
\par\begingroup\HistoricalHead{222}{L}{THEORETICAL ASTRONOMY. POSTHUMOUS PAPERS.}
\makeatletter\tagsleft@true\let\veqno\@@leqno\makeatother
\noindent{\small [p. 2]}
\par\Needspace{7\baselineskip}\begin{center}
[2.]\par\medskip
\textls[100]{Formulas for the first approximation from three observations.}
\end{center}\nopagebreak[4]
\begin{equation}
\begin{aligned}
\frac{R'}{\Delta'}\left(1-\frac{R^{\prime3}}{r^{\prime3}}\right)&={}\\
&\frac{\Theta\sin(\alpha''-\alpha')-\Theta'\sin(\alpha''-\alpha)+\Theta''\sin(\alpha'-\alpha)}
{\frac12(U'-U)(U''-U')\{\Theta''\sin(V'-\alpha)-\Theta\sin(V'-\alpha'')\}}
\text{[\textsuperscript{*})]},
\end{aligned}\tag*{I.}
\end{equation} \begingroup\GaussNewcommand{\thefootnote}{}\footnotetext{[\textsuperscript{*}) Cf. Werke VI, p.~159.]}\endgroup \begin{equation}
\begin{aligned}
\text{exactly}\quad\left[\frac{1}{\Delta'R'R'}\left(1-\frac{R^{\prime3}}{r^{\prime3}}\right)\right]&={}\\
&\frac{d\alpha' dd\Theta'-d\Theta' dd\alpha'+\Theta'd\alpha^{\prime3}}
{dU^2\{\Theta'\cos(V'-\alpha')d\alpha'+\sin(V'-\alpha')d\Theta'\}}.
\end{aligned}\tag*{[a.]}
\end{equation}

Once we have found $\dfrac{R'}{\Delta'}\left(1-\dfrac{R^{\prime3}}{r^{\prime3}}\right)$ by this formula, we can easily find a close approximation to $\Delta'$ in a few trials by combining it with the equation
\[
\frac{r'}{\Delta'}=\surd\left(1+\Theta'\Theta'+\frac{R'R'}{\Delta'\Delta'}-2\frac{R'}{\Delta'}\cos(V'-\alpha')\right).
\]
\noindent 
\begin{equation}
\begin{aligned}
\frac{\Delta''}{\Delta}
&=\frac{\Theta'\sin(V'-\alpha)-\Theta\sin(V'-\alpha')}
{\Theta''\sin(V'-\alpha')-\Theta'\sin(V'-\alpha'')}
\mathbin{.}\frac{t''-t'}{t'-t}\\
&=\frac{\dfrac{\sin(V'-\alpha)}{\sin(V'-\alpha')}-\dfrac{\Theta}{\Theta'}}
{\dfrac{\Theta''}{\Theta'}-\dfrac{\sin(V'-\alpha'')}{\sin(V'-\alpha')}}
\mathbin{.}\frac{t''-t'}{t'-t}\text{[\textsuperscript{**})]}.
\end{aligned}\tag*{II.}
\end{equation}
\begingroup\GaussNewcommand{\thefootnote}{}\footnotetext{[\textsuperscript{**}) Cf. Werke VI, p. 157.]}\endgroup The exact equation is
\begin{equation}
\begin{aligned}
\frac{2d\Delta'}{\Delta'}&={}\\
&-\frac{\Theta'dd\alpha'\cos(V'-\alpha')+(\Theta'd\alpha^{\prime2}+dd\Theta')\sin(V'-\alpha')}
{\Theta'd\alpha'\cos(V'-\alpha')+d\Theta'\mathbin{.}\sin(V'-\alpha')}.
\end{aligned}\tag*{[b.]}
\end{equation}

\begingroup\raggedright One more point about the first formula: $U'-U$, \HistoricalHead{223}{R}{DETERMINATION OF THE ORBITS OF CELESTIAL BODIES.}\SourceLeaf{228}$U''-U'$ must be expressed in parts of the radius; in these units $\log(\text{mean mot. of }\odot\text{ per day})=8{,}2355820.792$\textup{[\textsuperscript{*})]}.\par\endgroup
\begingroup\GaussNewcommand{\thefootnote}{}\footnotetext{[\textsuperscript{*})] If one also takes the mass of the Earth into account, then for the log of the daily motion of the planet at the mean distance one must put: $8{,}2355814.21\mathbin{.}[A^{\frac32}:a^{\frac32}$, where, as also in what follows, $A$ denotes the semimajor axis of the Earth's orbit].}\endgroup

Having now found $\Delta'$ and $\dfrac{\Delta''}{\Delta}$, we can put, with sufficient accuracy for the first approximation,
\[
\begin{aligned}
\log\Delta&=\log\Delta'-\frac{t'-t}{t''-t}\log\frac{\Delta''}{\Delta},\\
\log\Delta''&=\log\Delta'+\frac{t''-t'}{t''-t}\log\frac{\Delta''}{\Delta}.
\end{aligned}
\]
\noindent 

If the inclination of the orbit is very small, the equations above are unusable; the observed longitude, its change, and the increase or decrease of that change then give only the following equation:
\begin{equation}
0=2\frac{d\Delta}{dU}\frac{d\alpha}{dU}+\Delta\frac{d^2\alpha}{dU^2}
+R\left(\frac{A^3}{R^3}-\frac{A^3}{r^3}\right)\sin(V-\alpha).
\tag*{[c.]}
\end{equation}
\noindent 
[In addition we have:]
\begin{equation}
\begin{aligned}
0={}&\Theta\mathbin{.}\Delta\mathbin{.}\frac{d\alpha^2}{dU^2}
+2\frac{d\Delta}{dU}\frac{d\Theta}{dU}+\Delta\frac{d^2\Theta}{dU^2}\\
&-R\Theta\left(\frac{A^3}{R^3}-\frac{A^3}{r^3}\right)\cos(V-\alpha).
\end{aligned}\tag*{[d.]}
\end{equation}
\par\endgroup

%% ---- begin parts/elliptische_I_3_228b_229a.tex (inlined; the line after its last line continues the line that input it)
\par\begingroup\HistoricalHead{223}{R}{DETERMINATION OF THE ORBITS OF CELESTIAL BODIES.}
\makeatletter\tagsleft@true\let\veqno\@@leqno\makeatother
\noindent{\small [p. 3]}
\par\Needspace{7\baselineskip}\begin{center}
[3.]\par\medskip
\textls[100]{Instructions for calculating the elements from two geocentric places, the interval of time, and the corresponding distances}\textup{[\textsuperscript{**})]}.
\end{center}\nopagebreak[4]
\begingroup\GaussNewcommand{\thefootnote}{}\footnotetext{[\textsuperscript{**}) Cf. Theoria motus, art. 124, Werke VII, 1906, p. 165.]}\endgroup
\[
\rho=\surd\{RR+\Delta\Delta-2R\Delta\cos(V-\alpha)\}.
\]
\noindent 
Quite generally
\[
\left\{\begin{aligned}
\Delta\sin\alpha-R\sin V&=\rho\sin\lambda\\
\Delta\cos\alpha-R\cos V&=\rho\cos\lambda
\end{aligned}\right\};
\]
\noindent 
hence
\begin{equation}
\left\{\begin{aligned}
\Delta\sin(V-\alpha)&=\rho\sin(V-\lambda)\\
\Delta\cos(V-\alpha)-R&=\rho\cos(V-\lambda)
\end{aligned}\right\},\tag*{I.}
\end{equation}
\begin{equation}
\left\{\begin{aligned}
R\sin(V-\alpha)&=\rho\sin(\alpha-\lambda)\\
R\cos(V-\alpha)-\Delta&=-\rho\cos(\alpha-\lambda)
\end{aligned}\right\},\tag*{II.}
\end{equation}
\begin{equation}
\left\{\begin{aligned}
(\Delta+R)\sin\tfrac12(V-\alpha)&=\rho\sin\{\tfrac12(V+\alpha)-\lambda\}\\
(\Delta-R)\cos\tfrac12(V-\alpha)&=\rho\cos\{\tfrac12(V+\alpha)-\lambda\}
\end{aligned}\right\}.\tag*{III.}
\end{equation}
\par
\HistoricalHead{224}{L}{THEORETICAL ASTRONOMY. POSTHUMOUS PAPERS.}\par\Needspace{5\baselineskip}\SourceLeaf{229}
\[
r=\rho\sec\beta,\qquad
\vartheta=\operatorname{tang}\beta=\frac{\Delta}{\rho}\operatorname{tang}\delta=\frac{\Delta\Theta}{\rho}.
\]
\noindent 
In general [$\vartheta=g\sin(\lambda-\AstNode)$, so]
\[
\left\{\begin{aligned}
\vartheta'\sin\lambda-\vartheta\sin\lambda'&=g\sin(\lambda'-\lambda)\sin\AstNode\\
\vartheta'\cos\lambda-\vartheta\cos\lambda'&=g\sin(\lambda'-\lambda)\cos\AstNode
\end{aligned}\right\}.
\]
\[
g\sin(\lambda'-\lambda)=\surd\bigl(\vartheta\vartheta+\vartheta'\vartheta'-2\vartheta\vartheta'\cos(\lambda'-\lambda),
\]
\noindent 
hence
\begin{equation}
\left\{\begin{aligned}
\vartheta\sin(\lambda'-\lambda)&=g\sin(\lambda'-\lambda)\sin(\lambda-\AstNode)\\
\vartheta'-\vartheta\cos(\lambda'-\lambda)&=g\sin(\lambda'-\lambda)\cos(\lambda-\AstNode)
\end{aligned}\right\},\tag*{I.}
\end{equation}
\begin{equation}
\left\{\begin{aligned}
\vartheta'\sin(\lambda'-\lambda)&=g\sin(\lambda'-\lambda)\sin(\lambda'-\AstNode)\\
\vartheta'\cos(\lambda'-\lambda)-\vartheta&=g\sin(\lambda'-\lambda)\cos(\lambda'-\AstNode)
\end{aligned}\right\},\tag*{II.}
\end{equation}
\begin{equation}
\begin{aligned}
(\vartheta'+\vartheta):2\cos\tfrac12(\lambda'-\lambda)&=g\sin\bigl(\tfrac12(\lambda+\lambda')-\AstNode\bigr),\\
(\vartheta'-\vartheta):2\sin\tfrac12(\lambda'-\lambda)&=g\cos\bigl(\tfrac12(\lambda+\lambda')-\AstNode\bigr).
\end{aligned}\tag*{III.}
\end{equation}
\[
\begin{aligned}
\operatorname{tang}(v-\AstNode)&=\frac{\operatorname{tang}(\lambda-\AstNode)}{\cos i},\\
\cos(v-\AstNode)&=\cos(\lambda-\AstNode)\cos\beta,\\
\sin(v-\AstNode)&=\frac{\sin\beta}{\sin i}.
\end{aligned}
\]
\[
\operatorname{tang}(v'-v)=\sec i\mathbin{.}\frac{\sin(\lambda'-\lambda)}{\cos(\lambda'-\lambda)+\vartheta\vartheta'}.
\]

This gives the two places in the orbit together with the true distances from the sun [as well as the longitude of the ascending node and the inclination of the orbit].
\par\endgroup

%% ---- begin parts/elliptische_I_4_229b_232a.tex (inlined; the line after its last line continues the line that input it)
\par\begingroup\HistoricalHead{224}{L}{THEORETICAL ASTRONOMY. POSTHUMOUS PAPERS.}
\noindent{\small [p. 4]}
\par\Needspace{7\baselineskip}\begin{center}[4.]\end{center}\nopagebreak[4]
\noindent\hspace*{\parindent}To determine the orbit from these data we use the rule of false position: we assume as close a value as possible for the semilatus rectum, the eccentricity, or the aphelion, derive from it the [other] elements of the orbit and then the time from the first observation to the second, and compare it with the given interval. To keep the first hypothesis from straying too far from the truth, however, we note that to a fair approximation $\surd p=\frac12(rr+r'r')\frac{v'-v}{U'-U}$. We get $p$ still more accurately if, from the first approximate value, we find the quantity $\mathfrak{R}$ by the formula
\[
\frac{1}{\mathfrak{R}}=
\frac{\frac12\left(\frac1r+\frac1{r'}\right)}{\cos\frac12(v'-v)}
-\frac{2\sin\frac14(v'-v)^2}{p\cos\frac12(v'-v)}
\]
\par
\HistoricalHead{225}{R}{DETERMINATION OF THE ORBITS OF CELESTIAL BODIES.}\par\Needspace{4\baselineskip}\SourceLeaf{230}
\noindent or
\[
\frac1{\mathfrak{R}}=\frac12\left(\frac1r+\frac1{r'}\right)
+\left(\frac12\left(\frac1r+\frac1{r'}\right)-\frac1p\right)
\frac{2\sin\frac14(v'-v)^2}{\cos\frac12(v'-v)}
\]
\noindent 
and then use the formula $\surd p=\frac16(rr+r'r'+4\mathfrak{R}\mathfrak{R})\frac{v'-v}{U'-U}$\textup{[\textsuperscript{*})]}; we can easily repeat this operation several times. In this way, if the interval is not too long, we generally get so accurate a value of $p$ that the calculation that follows will serve more to confirm it than to improve it\textup{[\textsuperscript{**})]}. \begingroup\GaussNewcommand{\thefootnote}{}\footnotetext{[\textsuperscript{*}) Cf. Werke VI, pp. 161–162, and also Theoria motus, art. 86, Werke VII, 1906, p. 109, and the closing words of art. 84, loc. cit., p. 108.]}\endgroup \begingroup\GaussNewcommand{\thefootnote}{}\footnotetext{[\textsuperscript{**}) p. 8] Let $\dfrac{r'}r=\operatorname{tg}(45^{0}+\varphi)$, so that
\[
\begin{gathered}
\frac1{rr}+\frac1{r'r'}=\frac2{rr'\cos2\varphi},\qquad
\frac1r+\frac1{r'}=\frac{2\cos\varphi}{\surd(rr'\cos2\varphi)};\\
\frac1r-\frac1{r'}=\frac{2\sin\varphi}{\surd(rr'\cos2\varphi)},\qquad v'-v=\delta.
\end{gathered}
\]
Then
\[
\frac1{\mathfrak{R}}=
\frac{\cos\varphi\left(1-\dfrac{2\sin\frac14\delta^2}{p\cos\varphi}\surd(rr'\cos2\varphi)\right)}
{\cos\frac12\delta\surd(rr'\cos2\varphi)}
\]
and
\[
\begin{aligned}
\text{mot. m. }\odot\mathbin{.}\surd p&=\frac16\delta(rr+r'r'+4\mathfrak{R}\mathfrak{R})\\
&=\frac{\delta rr'}{\cos2\varphi}\left\{\frac13+\frac23
\left(\frac{\cos\frac12\delta\cos2\varphi}
{\cos\varphi\left(1-\dfrac{2\sin\frac14\delta^2}{p\cos\varphi}\surd(rr'\cos2\varphi)\right)}\right)^2\right\}
\end{aligned}
\]
or approximately [setting $m=\text{mean mot. of }\odot$]
\[
p=\left(\frac{rr'\delta}{m}\right)^2\mathord{{}^{3}\!\surd}
\left\{\cos2\varphi^2\left(
\frac{\cos\frac12\delta}
{\cos\varphi\left(1-\dfrac{2\sin\frac14\delta^2}{p\cos\varphi}\surd(rr'\cos2\varphi)\right)}
\right)^8\right\}.
\]
}\endgroup
\begin{center}
\textls[100]{I. Determination of the orbit when $p$ is assumed to be known}\textup{[\textsuperscript{***})]}.
\end{center}\nopagebreak[4]
\begingroup\GaussNewcommand{\thefootnote}{}\footnotetext{[\textsuperscript{***}) Cf. Werke VI, p.~161 and Theoria motus, art. 79, Werke VII, 1906, p.~102.]}\endgroup \[
\left\{\begin{aligned}
\cos v\mathbin{.}\left(1-\frac p{r'}\right)-\cos v'\mathbin{.}\left(1-\frac pr\right)
&=e\sin(v'-v)\mathbin{.}\sin\omega\\
\sin v'\mathbin{.}\left(1-\frac pr\right)-\sin v\mathbin{.}\left(1-\frac p{r'}\right)
&=e\sin(v'-v)\mathbin{.}\cos\omega
\end{aligned}\right\},
\] \[
\begin{aligned}
e\sin(v'-v)=\surd\Bigl\{&\left(1-\frac pr\right)^2+\left(1-\frac p{r'}\right)^2\\
&-2\left(1-\frac pr\right)\left(1-\frac p{r'}\right)\cos(v'-v)\Bigr\},
\end{aligned}
\] \[
\left\{\begin{aligned}
\left(1-\frac pr\right)\cos(v'-v)-\left(1-\frac p{r'}\right)
&=e\sin(v'-v)\mathbin{.}\sin(v-\omega)\\
\left(1-\frac pr\right)\sin(v'-v)
&=e\sin(v'-v)\mathbin{.}\cos(v-\omega)
\end{aligned}\right\},
\] \HistoricalFoot{XI\textsubscript{1}.}{29}
\par
\HistoricalHead{226}{L}{THEORETICAL ASTRONOMY. POSTHUMOUS PAPERS.}\par\Needspace{6\baselineskip}\SourceLeaf{231} \[
\left\{\begin{aligned}
\left(1-\frac pr\right)-\left(1-\frac p{r'}\right)\cos(v'-v)
&=e\sin(v'-v)\mathbin{.}\sin(v'-\omega)\\
\left(1-\frac p{r'}\right)\sin(v'-v)
&=e\sin(v'-v)\mathbin{.}\cos(v'-\omega)
\end{aligned}\right\},
\] \[
\frac{\dfrac p{r'}-\dfrac pr}{2\sin\frac12(v'-v)}=e\sin\bigl(\tfrac12(v'+v)-\omega\bigr),
\] \[
\frac{2-\dfrac pr-\dfrac p{r'}}{2\cos\frac12(v'-v)}=e\cos\bigl(\tfrac12(v'+v)-\omega\bigr).
\]
\begin{center}
\textls[100]{II. Determination of the orbit when one assumes $e$ [or $\omega$] to be known}\textup{[\textsuperscript{*})]}.
\end{center}\nopagebreak[4]
\begingroup\GaussNewcommand{\thefootnote}{}\footnotetext{[\textsuperscript{*}) Cf. Werke VI, pp. 160–161 and Theoria motus, art. 80–81, Werke VII, 1906, p. 103.]}\endgroup 
\noindent\hspace*{\parindent}In general. Set
\[
\begin{aligned}
e(r'\sin v'-r\sin v)&=k\sin\zeta,\\
e(r'\cos v'-r\cos v)&=k\cos\zeta;
\end{aligned}
\]
\noindent 
then $r'-r=k\cos(\omega-\zeta)$\textup{[\textsuperscript{**})]}, \begingroup\GaussNewcommand{\thefootnote}{}\footnotetext{[\textsuperscript{**}) $\zeta$ has a different meaning here from the one in the following lines.]}\endgroup
\par\noindent so if we set
\[
\begin{aligned}
e(r'+r)\sin\tfrac12(v'-v)&=k\sin\zeta,\\
e(r'-r)\cos\tfrac12(v'-v)&=k\cos\zeta
\end{aligned}
\]
\noindent 
we get $r'-r=k\cos\bigl(\omega-\zeta-\tfrac12(v'+v)\bigr)$.
\par\noindent Thus
\[
\operatorname{tang}\zeta=\frac{r'+r}{r'-r}\operatorname{tang}\tfrac12(v'-v)
\]
and
\[
\cos\bigl(\omega-\zeta-\tfrac12(v'+v)\bigr)=\frac{\cos\zeta}{e\cos\frac12(v'-v)}.
\]
\noindent
{\small [p. 5]}\par
\noindent This very formula also applies when we take $\omega$ as known. And in that case
\[
p=-\frac{2e\operatorname{tang}\zeta\cos\frac12(v'-v)\sin\bigl(\frac12(v'+v)-\omega\bigr)}
{\dfrac1r+\dfrac1{r'}}\text{[\textsuperscript{***})]}.
\]
\begingroup\GaussNewcommand{\thefootnote}{}\footnotetext{[\textsuperscript{***})] Denom. $=\dfrac{2\cos\psi}{\surd(rr'\cos2\psi)}$ on setting $\dfrac r{r'}=\operatorname{tg}(45^{0}\pm\psi)$.}\endgroup
\par
\HistoricalHead{227}{R}{DETERMINATION OF THE ORBITS OF CELESTIAL BODIES.}\par\Needspace{10\baselineskip}\SourceLeaf{232}
\begin{center}
\textls[100]{III. Determination of the mean anomaly from the true anomaly, and of the time.}
\end{center}\nopagebreak[4]
\[
\operatorname{tang}\tfrac12E=\operatorname{tang}\tfrac12M\mathbin{.}\operatorname{tang}(\tfrac12\varphi+45^{0}),
\] \[
\begin{aligned}
\sin E&=\frac rb\sin M,\\
\cos E&=\frac ra\cos M-e=\frac{\cos M-e}{1-e\cos M},
\end{aligned}
\] \[
\operatorname{cotang}\tfrac12(E-M)=\frac{\operatorname{cotang}\frac12\varphi}{\sin M}-\operatorname{cotang}M,
\] \[
\sin(E-M)=\frac{er}{p}\sin M\mathbin{.}(1-\cos M\mathbin{.}\operatorname{tang}\tfrac12\varphi),
\] \[
\sin\tfrac12(E-M)=\sin M\mathbin{.}\sin\tfrac12\varphi\surd\frac rp=\sin E\sin\tfrac12\varphi\surd\frac ar,
\] \[
\sin\tfrac12(E+M)=\sin M\mathbin{.}\cos\tfrac12\varphi\surd\frac rp.
\]
\begin{center}\rule{.18\linewidth}{.35pt}\end{center}
\[
\sin(E'-E)=\frac{rr'}{ab}\sin(M'-M)-e\sin E'+e\sin E,
\] \[
\sin\tfrac12(E'-E)^2=\frac{rr'}{bb}\sin\tfrac12(M'-M)^2,
\] \[
\begin{aligned}
&\cos\tfrac12(E'-E)\cos\tfrac12(M'-M)
+\frac{\sin\frac12(E'-E)\sin\frac12(M'-M)}{\surd(1-ee)}\\
&\hspace{5em}=\frac{\surd\dfrac{r'}r+\surd\dfrac r{r'}}2,
\end{aligned}
\] \[
\frac{\sin\frac12(E'+E)}{\sin\frac12(E'-E)}=\frac{\sin\frac12(M'+M)}{\sin\frac12(M'-M)}.
\]
\begin{center}\rule{.18\linewidth}{.35pt}\end{center}
\[
N=E+e\sin E;\qquad
\]
\[
N-M=2\operatorname{Arc}\sin\left\{\sin M\sin\tfrac12\varphi\surd\frac rp\right\}+\sin\varphi\sin M\mathbin{.}\frac rb
\]
\noindent 
Time from the first observation to the second $=\dfrac{a^{\frac32}(N'-N)}{\text{daily mot. of }\odot\text{, mean}}$, where the mean daily sidereal motion of the sun is $=3548^{\prime\prime}{,}19223$ and its logarithm $=3{,}5500071$. — If this calculated time $=T$ does not agree with the observed $t'-t$, repeat the calculation using $\dfrac{TT}{(t'-t)^2}\mathbin{.}p$ as the new value of the semilatus rectum.
\par\endgroup

%% ---- begin parts/elliptische_I_5_7_232b_234a.tex (inlined; the line after its last line continues the line that input it)
\par\begingroup\HistoricalHead{227}{R}{DETERMINATION OF THE ORBITS OF CELESTIAL BODIES.}
\par\Needspace{7\baselineskip}\begin{center}[5.]\end{center}\nopagebreak[4]
\noindent\hspace*{\parindent}With the elements found in this way, which fit the two outer observations exactly, we now calculate the geocentric place for the time of the middle observation. If it agrees completely with the observed place, we already have the right orbit throughout; if not, we must improve the elements by making new hypotheses. — One [will] also find the following formulas very useful \HistoricalFoot{}{29\textsuperscript{*}}\HistoricalHead{228}{L}{THEORETICAL ASTRONOMY. POSTHUMOUS PAPERS.}\SourceLeaf{233}for calculating the geocentric place from the heliocentric place in the orbit.
\[
\begin{aligned}
r\cos(v-\AstNode)+R\cos(V-\AstNode)&=\Delta\cos(\alpha-\AstNode),\\
r\sin(v-\AstNode)\mathbin{.}\cos i+R\sin(V-\AstNode)&=\Delta\sin(\alpha-\AstNode),\\
r\sin(v-\AstNode)\mathbin{.}\sin i&=\Delta\mathbin{.}\Theta,
\end{aligned}
\]
\[
\begin{aligned}
&\Delta\surd(1+\Theta\Theta)={}\\
&\surd\Bigl\{rr+RR+2rR\bigl(\cos(v-\AstNode)\cos(V-\AstNode)\\
&\hspace{3em}+\sin(v-\AstNode)\sin(V-\AstNode)\cos i\bigr)\Bigr\}={}\\
&\surd\Bigl\{(r+R)^2\bigl(\cos\tfrac12i^2\cos\tfrac12(V-v)^2\\
&\hspace{3em}+\sin\tfrac12i^2\cos\bigl(\tfrac12(V+v)-\AstNode\bigr)^2\bigr)\\
&\hspace{2em}+(r-R)^2\bigl(\cos\tfrac12i^2\mathbin{.}\sin\tfrac12(V-v)^2\\
&\hspace{3em}+\sin\tfrac12i^2\sin\bigl(\tfrac12(V+v)-\AstNode\bigr)^2\bigr)\Bigr\}.
\end{aligned}
\]
\par\Needspace{7\baselineskip}\begin{center}
[6.]\par\medskip
\textls[100]{First Method of Correction.}
\end{center}\nopagebreak[4]
\noindent{\small [p. 6]}\par
\noindent\hspace*{\parindent}Make two new hypotheses by changing slightly the curtate distances from the earth for the outer observations; from these calculate the elements of the orbit, and from the elements compute the middle observation. Comparing the errors found for the middle observation under the three hypotheses, we can then derive the distances much more accurately, and from them find elements much closer to the truth. Since these calculations are quite like the ones described above, there is nothing more to add.
\par\Needspace{7\baselineskip}\begin{center}
[7.]\par\medskip
\textls[100]{Second Method of Correction.}
\end{center}\nopagebreak[4]
\noindent\hspace*{\parindent}Slightly change the inclination of the orbit and the place of the node found from the first hypothesis; with these calculate the two heliocentric places in the orbit and the distances from the sun; then from the two outer observations and the time interval calculate the elements and the heliocentric place and distance for the middle observation. Calculate the same quantities from the observed geocentric place under the three hypotheses, and compare the errors to derive closer values for the inclination and the node. Here, then, we have to solve the following
\par
\HistoricalHead{229}{R}{DETERMINATION OF THE ORBITS OF CELESTIAL BODIES.}\par\Needspace{10\baselineskip}\SourceLeaf{234}
\begin{center}\textls[100]{Problem.}\end{center}\nopagebreak[4]
\noindent\hspace*{\parindent}From the geocentric place, the inclination of the orbit, and the longitude of the node, find the heliocentric place in the orbit and the distances from the sun and earth\textsuperscript{*}) \begingroup\GaussNewcommand{\thefootnote}{}\footnotetext{\textsuperscript{*}) The latter is really needed only to determine the aberration accurately.}\endgroup.
\[
\frac R\Delta=\frac{\sin(\alpha-\AstNode)-\dfrac\Theta g}{\sin(V-\AstNode)},
\]
\[
\frac r\Delta=\surd\left(1+\Theta\Theta+\frac{RR}{\Delta\Delta}-2\frac R\Delta\cos(V-\alpha)\right),
\]
\[
\sin(v-\AstNode)=\frac\Theta{\dfrac r\Delta\sin i},
\]
\[
\begin{aligned}
\cos(v-\AstNode)&=\frac\Delta r\cos(\alpha-\AstNode)-\frac Rr\cos(V-\AstNode)\\
&=\frac\Delta r\left(\frac{\sin(V-\alpha)}{\sin(V-\AstNode)}+\frac\Theta g\operatorname{cotg}(V-\AstNode)\right),
\end{aligned}
\]
\[
\begin{aligned}
\operatorname{cotg}(v-\AstNode)&=\frac{\sin i}\Theta\frac{\sin(V-\alpha)}{\sin(V-\AstNode)}+\cos i\operatorname{cotg}(V-\AstNode)\\
&=\frac{\cos i\mathbin{.}g}{\Theta\sin(V-\AstNode)}\left(\sin(V-\alpha)+\frac\Theta g\cos(V-\AstNode)\right).
\end{aligned}
\]
\par\endgroup

%% ---- begin parts/elliptische_I_8_9_234b_236.tex (inlined; the line after its last line continues the line that input it)
\par\begingroup\HistoricalHead{229}{R}{DETERMINATION OF THE ORBITS OF CELESTIAL BODIES.}
\par\Needspace{7\baselineskip}\begin{center}
[8.]\par\medskip
\textls[100]{Third Method of Correction.}
\end{center}\nopagebreak[4]
\noindent{\small [p. 7]}\par
\noindent\hspace*{\parindent}On three hypotheses for the node and inclination, calculate the heliocentric places for all three observations and from these the conic section. The following instructions will be found especially useful for this[\textsuperscript{**})] \begingroup\GaussNewcommand{\thefootnote}{}\footnotetext{[\textsuperscript{**}) Cf. Theoria motus, art. 82–83, Werke VII, 1906, p. 105.]}\endgroup: {\small
\[
\operatorname{tang}\omega=
\frac{\dfrac{\sin\tfrac12(v''-v')\sin\tfrac12(v''+v')}{r}
+\dfrac{\sin\tfrac12(v'-v)\sin\tfrac12(v'+v)}{r''}
-\dfrac{\sin\tfrac12(v''-v)\sin\tfrac12(v''+v)}{r'}}
{\dfrac{\sin\tfrac12(v''-v')\cos\tfrac12(v''+v')}{r}
+\dfrac{\sin\tfrac12(v'-v)\cos\tfrac12(v'+v)}{r''}
-\dfrac{\sin\tfrac12(v''-v)\cos\tfrac12(v''+v)}{r'}}.
\]
} The numerator in this expression is
\[
=2\frac ep\sin\tfrac12(v''-v')\sin\tfrac12(v'-v)\sin\tfrac12(v''-v)\sin\omega
\]
\noindent 
and the denominator
\[
=2\frac ep\sin\tfrac12(v''-v')\sin\tfrac12(v'-v)\sin\tfrac12(v''-v)\cos\omega.
\]
\par
\HistoricalHead{230}{L}{THEORETICAL ASTRONOMY. POSTHUMOUS PAPERS.}\par\Needspace{4\baselineskip}\SourceLeaf{235}
\noindent\hspace*{\parindent} In this way, then, we find $\omega$ and $\dfrac ep$ at the same time. The following formula is more convenient than the general formula above and is easily derived from it:
\[
\frac ep\sin\bigl(\omega-\tfrac12(v+v'')\bigr)
=\frac{\dfrac1r-\dfrac1{r''}}{2\sin\tfrac12(v''-v)},
\]
\[
\frac ep\cos\bigl(\omega-\tfrac12(v+v'')\bigr)
=\frac{\begin{aligned}
&\left(\frac1r-\frac1{r'}\right)\operatorname{cotang}\frac12(v'-v)\\
&-\left(\frac1{r'}-\frac1{r''}\right)\operatorname{cotang}\frac12(v''-v')
\end{aligned}}{2\sin\tfrac12(v''-v)}.
\]

Interchanging the angle $v'$ with $v$ or $v''$ gives two more formulas of just the same kind. Finally, we can calculate $p$ from the following formula:
\[
\frac1p=\frac{\dfrac1r\sin(v''-v')+\dfrac1{r''}\sin(v'-v)-\dfrac1{r'}\sin(v''-v)}
{4\sin\tfrac12(v''-v')\sin\tfrac12(v'-v)\sin\tfrac12(v''-v)}
\]
\noindent 
which gives $p$ directly, or from one of these:
\[
\begin{aligned}
\frac1p&=\frac1r+\frac ep\cos(v-\omega)\\
&=\frac1{r'}+\frac ep\cos(v'-w)\\
&=\frac1{r''}+\frac ep\cos(v''-\omega).
\end{aligned}
\]
\par\Needspace{7\baselineskip}\begin{center}[9.]\end{center}\nopagebreak[4]
\noindent{\small [p. 8]}\par
\noindent\hspace*{\parindent}We add to this treatise a few more formulas that are very useful in these calculations:
\[
\begin{aligned}
\sin(v-\lambda)&=\frac{\sin\tfrac12i^2\sin2(v-\AstNode)}{\cos\beta}
=\operatorname{tang}\tfrac12i\sin\beta\cos(\lambda-\AstNode)\\
&=2\sin\tfrac12i^2\sin(v-\AstNode)\cos(\lambda-\AstNode)\\
&=\operatorname{tg}\tfrac12i\operatorname{tg}\beta\cos(v-\AstNode)\\
&=\cos\beta\sin2(\lambda-\AstNode)\mathbin{.}\tfrac12\operatorname{tang}i\mathbin{.}\operatorname{tang}\tfrac12i.
\end{aligned}
\]
\noindent 
For the greatest equation of the center, $\cos E=-\dfrac{\operatorname{tg}\tfrac12\varphi}{1+\surd\cos\varphi}$, and we have
\[
\mathrm{M.\ G.}=2\operatorname{Arc}[\sin]\frac{\sin\tfrac12\varphi\sin E}{\sqrt[4]{\cos\varphi}}+\sin\varphi\sin E.
\]
\noindent 
The following formula is quite sufficient as an exceedingly close approximation:
\[
\mathrm{Aequ.\ C.\ max.}=\varphi+e+\tfrac38(\varphi-e).
\]
\par
\HistoricalHead{231}{R}{DETERMINATION OF THE ORBITS OF CELESTIAL BODIES.}\par\Needspace{10\baselineskip}\SourceLeaf{236}
\begin{center}\textls[100]{Differential Formulas:}\end{center}\nopagebreak[4]
\noindent\begin{tabular}{@{}l@{\quad}p{0.84\linewidth}@{}}
$m$ . . . . . & mean anomaly at the time of the epoch,\\
$U$ . . . . . & mean motion of the Sun from the epoch to the observation.
\end{tabular} \[
\begin{aligned}
\mathrm{I.}\quad dv&=d\omega+\frac{aa\cos\varphi}{rr}dm-\frac{3U\cos\varphi}{2rr\surd a}da-\frac ar(2-e\cos M)\sin E\,d\varphi,\\[1ex]
\text{Last part}&=-\frac{aa}{rr}(1+\cos\varphi^2+e\cos E)\sin E\,d\varphi,
\end{aligned}
\] \[
\mathrm{II.}\quad dr=\left(\frac ra+\frac32\frac{U\operatorname{tg}\varphi\sin M}{a^{\frac32}}\right)da-a\operatorname{tg}\varphi\sin M\,dm+a\cos\varphi\cos M\,d\varphi,
\] \[
\mathrm{III.}\quad d\lambda=d\AstNode+\frac{\cos i}{\cos\beta^2}d(v-\AstNode)-\cos(\lambda-\AstNode)\operatorname{tg}\beta\,di,
\] \[
\mathrm{IV.}\quad d\vartheta=\frac{\cos(\lambda-\AstNode)\sin i}{\cos\beta^2}d(v-\AstNode)+\frac{\sin(\lambda-\AstNode)}{\cos\beta^2}di,
\] \[
\mathrm{V.}\quad d\rho=\cos\beta\,dr-\tfrac12\rho\sin2\beta\,d\vartheta.
\]
\nopagebreak[4]\begin{center}\rule{0.25\linewidth}{0.35pt}\end{center}
\par\endgroup

%% ---- begin parts/elliptische_II_1_237_239.tex (inlined; the line after its last line continues the line that input it)
\par\begingroup\NoSourceHead\par\Needspace{13\baselineskip}\SourceLeaf{237}
\begin{center}
[II.]\par\medskip
[FURTHER MATERIAL ON ORBIT DETERMINATION.]\par\medskip
\rule{0.92\linewidth}{0.35pt}\par
{\small [From Scheda Ag, Cereri Ferdinandeae Sacrum; November 1801, pp. 5–17.]}\par
\rule{0.92\linewidth}{0.35pt}\par\medskip
[1.]\par\medskip
\textls[100]{Rules}\\for using
\end{center}\nopagebreak[4]
\noindent{\small [p. 5]}
\par
\begin{center}
\begin{tabular}{@{}l@{\quad}l@{\quad}l@{}}
geocent[ric] longitude of a celestial body & . . . . . . . . & $\alpha$\\
\hspace{3em}latitude & . . . . . . . . . . . . . . . . . . . & $\beta$\\
inclination of its orbit & . . . . . . . . . . . . . . . . . . . . & $i$\\
position of the ascending node & . . . . . . . . . . . . . . . & $\AstNode$\\
longitude of the Sun & . . . . . . . . . . . . . . . . . . . & $V$\\
distance of the Sun from the Earth & . . . . . . . . . . . . . & $R$
\end{tabular}\par\medskip
\textls[100]{to derive:}\par\medskip
\begin{tabular}{@{}l@{\quad}l@{\quad}l@{}}
heliocentric longitude of the celestial body & . . . . . . . . . . & $v$\\
its distance from the Sun & . . . . . . . . . . . . & $r$\\
curtate distance from the Earth & . . . . . . . . . . . . & $\Delta$.
\end{tabular}
\end{center}
\[
\mathrm{I.}\quad\operatorname{cotang}(v-\AstNode)=\frac{\cos i\cos(V-\AstNode)\operatorname{tang}\beta-\sin i\sin(\alpha-V)}{\sin(V-\AstNode)\operatorname{tang}\beta},
\]
\[
\mathrm{II.}\quad\Delta=R\frac{\operatorname{tg}i\sin(V-\AstNode)}{\operatorname{tg}i\sin(\alpha-\AstNode)-\operatorname{tg}\beta},
\]
\[
\mathrm{III.}\quad r=\Delta\frac{\operatorname{tang}\beta}{\sin(v-\AstNode)\sin i}.
\]
\noindent 
[As a check:]
\[
\operatorname{tang}(v-\AstNode)=\frac1{\cos i}\mathbin{.}\frac{\Delta\sin(\alpha-\AstNode)-R\sin(V-\AstNode)}{\Delta\cos(\alpha-\AstNode)-R\cos(V-\AstNode)},
\]
\[
r=\surd\bigl(\Delta\Delta\sec\beta^2+RR-2R\Delta\cos(\alpha-V)\bigr).
\]
\par
\HistoricalHead{233}{R}{FURTHER MATERIAL ON ORBIT DETERMINATION.}\par\Needspace{10\baselineskip}\SourceLeaf{238}\HistoricalFoot{XI1.}{30}
\begin{center}
\textls[100]{Examples}[\textsuperscript{*})].\par\medskip
I. [first observation.]
\end{center}\nopagebreak[4]
\noindent{\small [p. 6]}\par
\begingroup\GaussNewcommand{\thefootnote}{}\footnotetext{[\textsuperscript{*}) These examples refer to \textsc{Piazzi}'s observations of Ceres, cf. p.~239.]}\endgroup \[

\] \begingroup\GaussNewcommand{\thefootnote}{}\footnotetext{[\textsuperscript{**}) The correct value when 7-place tables are used is $7{,}239\,0883$.]}\endgroup \[
%
\]
\endgroup
\begingroup\GaussNewcommand{\thefootnote}{}\footnotetext{[\textsuperscript{***}) The exact value when 7-place tables are used is $0{,}290\,33873$.]}\endgroup \par
\HistoricalHead{234}{L}{THEORETICAL ASTRONOMY. POSTHUMOUS PAPERS.}\par\Needspace{8\baselineskip}\SourceLeaf{239} \[
%
\]
\noindent 
[The calculation gave]
\[
%
\]
\noindent 
[The calculation gave]
\[
%
\]
\begingroup\GaussNewcommand{\thefootnote}{}
\footnotetext{[\textsuperscript{*}) Later corrected to] $35''77$.} \footnotetext{[\textsuperscript{**}) The last three decimals were later corrected to] 177.}
\endgroup
\par\endgroup

%% ---- begin parts/elliptische_II_2_240_242a.tex (inlined; the line after its last line continues the line that input it)
\par
\begingroup
\HistoricalHead{235}{R}{FURTHER MATERIAL ON ORBIT DETERMINATION.}
\HistoricalFoot{}{30\textsuperscript{*}}
\par\Needspace{10\baselineskip}\SourceLeaf{240}
\begin{center}
[2.]
\end{center}\nopagebreak[4]
\noindent{\small [p. 9]}
\begin{center}
\textls[100]{Instructions,}\\
whereby from\\
three longitudes in the orbit $v,v',v''$ and\\
the corresponding distances $r,r',r''$\\
one may derive:\\
the elements of the conic section, namely\\
\begin{tabular}{ll}
s[emi]latus rectum $p$,&eccentricity $e$,\\
semimajor axis $a$,&longitude of aphelion $\omega$,\\
s[emi]minor axis $b$.&
\end{tabular}
\end{center}
{\small
\[
\operatorname{tg}\omega=
\frac{\dfrac{\sin\frac12(v''-v')\sin\frac12(v''+v')}{r}
+\dfrac{\sin\frac12(v'-v)\sin\frac12(v'+v)}{r''}
-\dfrac{\sin\frac12(v''-v)\sin\frac12(v''+v)}{r'}}
{\dfrac{\sin\frac12(v''-v')\cos\frac12(v''+v')}{r}
+\dfrac{\sin\frac12(v'-v)\cos\frac12(v'+v)}{r''}
-\dfrac{\sin\frac12(v''-v)\cos\frac12(v''+v)}{r'}}.
\]
} The numerator of this expression comes to
\[
=2\frac ep\sin\tfrac12(v''-v')\sin\tfrac12(v'-v)\sin\tfrac12(v''-v)\mathbin{.}\sin\omega
\]
\noindent 
and the denominator
\[
=2\frac ep\sin\tfrac12(v''-v')\sin\tfrac12(v'-v)\sin\tfrac12(v''-v)\mathbin{.}\cos\omega.
\]

A little thought also gives the following formulas, which are more convenient for calculation:
\[
2\frac{er'}p\sin\{\omega-\tfrac12(v+v'')\}\sin\tfrac12(v''-v)
=\frac{r'}r-\frac{r'}{r''}=A,
\]
\[
\begin{aligned}
&2\frac{er'}p\cos\{\omega-\tfrac12(v+v'')\}\sin\tfrac12(v''-v)\\
&\qquad=\left(\frac{r'}r-1\right)\operatorname{cotg}\tfrac12(v'-v)
-\left(1-\frac{r'}{r''}\right)\operatorname{cotg}\tfrac12(v''-v')=B
\end{aligned}
\]
\noindent 
from which we can find $\omega$ and $\frac ep$ at the same time. We can derive two more formulas like this one by interchanging $v'$ and $r'$ with $v''$ and $r''$, or with $v$ and $r$.
\par
\HistoricalHead{236}{L}{THEORETICAL ASTRONOMY. POSTHUMOUS PAPERS.}
\par\Needspace{4\baselineskip}\SourceLeaf{241}
\noindent{\small [p.~10]}\par\noindent Finally, we can find $p$ either from one of the following formulas
\[
\frac1p=\frac1r+\frac ep\cos(v-\omega)
=\frac1{r'}+\frac ep\cos(v'-\omega)
=\frac1{r''}+\frac ep\cos(v''-\omega)
\]
\noindent 
or directly from this one
\[
\frac1p=\frac{\frac1r\sin(v''-v')+\frac1{r''}\sin(v'-v)-\frac1{r'}\sin(v''-v)}
{4\sin\frac12(v'-v)\sin\frac12\sin(v''-v')\sin\frac12(v''-v)}.
\]
\noindent 
Setting $e=\sin\varphi$, we have $b=\dfrac p{\cos\varphi}\quad a=\dfrac p{\cos\varphi^2}$\textsuperscript{[*)]}.\begingroup\GaussNewcommand{\thefootnote}{[*)}\footnotetext{A slip of the pen has been corrected in these formulas.]}\endgroup
\begin{center}\textls[100]{Example.}\end{center}\nopagebreak[4]
\[

\] \[
\frac{r'}r=0{,}993\,144\,633\text{\textsuperscript{[**)]}}
\qquad
\frac{r'}{r''}=1{,}008\,237\,624\text{\textsuperscript{[**)]}}
\] \begingroup\GaussNewcommand{\thefootnote}{[**)}\footnotetext{According to p.~234, $\log\frac1{r'}=9{,}577\,2759$; the values of $\frac{r'}r$ and $\frac{r'}{r''}$ also show discrepancies.]}\endgroup \[
%
\] \par
\HistoricalHead{237}{R}{FURTHER MATERIAL ON ORBIT DETERMINATION.}
\par\Needspace{4\baselineskip}\SourceLeaf{242}
\noindent{\small [p.~11]} {\footnotesize\setlength{\arraycolsep}{3pt}
\[
%
\]
\par
\endgroup

%% ---- begin parts/elliptische_II_3_7_242b_245.tex (inlined; the line after its last line continues the line that input it)
\par
\begingroup
\HistoricalHead{237}{R}{FURTHER ON ORBIT DETERMINATION.}
\par\Needspace{7\baselineskip}\begin{center}
[3.]\par\medskip
\textls[100]{Rules}\\
 for using\\
 the eccentricity $=e=\sin\varphi$ and the true anomaly $=M$\\
 \textls[100]{to derive}\\
 the eccentric anomaly $=E$ and the mean anomaly $=N$
\end{center}\nopagebreak[4]
\[
%
\]

If the distance $r$ is also known, as well as $a,b,p$, the following formulas often come in handy:
\[
\sin E=\sin M\mathbin{.}\frac rb,
\]
\[
\cos E=\frac ra\cos M-e=\frac rp(\cos M-e)=\frac{\cos M-e}{1-e\cos M}.
\]
\noindent
{\small [p. 12]}\par\noindent The following formulas are also very useful:
\[
%
\]
\par
\HistoricalHead{238}{L}{THEORETICAL ASTRONOMY. POSTHUMOUS PAPERS.}
\par\Needspace{5\baselineskip}\SourceLeaf{243}
\[
%
\] \[
15\,899''978=4^0\,24'\,59''978\text{\textsuperscript{[*)]}}
\] \begingroup\GaussNewcommand{\thefootnote}{[*)}\footnotetext{This value is due to an oversight; it should read: $15\,889''978=4^0\,24'\,49''978$. It was not corrected because the example in the following No. [4.] was calculated with it.]}\endgroup
\begin{center}Check\end{center}
\[
%
\]
\par\Needspace{7\baselineskip}\begin{center}
[4.]\par\medskip
\textls[100]{Rule}\\
for determining the time in which a given mean motion takes place.
\end{center}\nopagebreak[4]
\noindent\hspace*{\parindent}We get the time in days by multiplying the mean motion by $a^{3/2}$ and dividing the product by the mean daily motion of the sun. The latter is $3548''19223$, $\log=3{,}550\,0071$.
\par
\HistoricalHead{239}{R}{FURTHER ON ORBIT DETERMINATION.}
\par\Needspace{10\baselineskip}\SourceLeaf{244}
\begin{center}\textls[100]{Examples.}\end{center}\nopagebreak[4]
\[

\]
\par\Needspace{7\baselineskip}\begin{center}[5.]\end{center}\nopagebreak[4]
\noindent{\small [p. 14]}\par
\noindent\hspace*{\parindent}Had we taken $\log\operatorname{tg}i=9{,}267\,1790$ in the examples above, we would have found the following results:
\[
%
\]
\noindent\hspace*{\parindent}
[The note breaks off here.]
\par\Needspace{7\baselineskip}\begin{center}[6.]\end{center}\nopagebreak[4]
\noindent{\small [p. 16]}\par
\noindent\hspace*{\parindent}All the foregoing examples concern the new planet that \textsc{Piazzi} discovered at Palermo at the beginning of this year, and specifically the following three observations: {\small
\setlength{\arraycolsep}{3pt}
\[
%
\]
}

The small differences in the values assumed above [from \textsc{Piazzi}’s figures] come from the \HistoricalHead{240}{L}{THEORETICAL ASTRONOMY. POSTHUMOUS PAPERS.}\SourceLeaf{245}corrections made for aberration and precession of the equinoxes. The following apparent daily motions were used to calculate the aberration: {\small
\setlength{\arraycolsep}{3pt}
\[
%
\]
}
\par\Needspace{7\baselineskip}\begin{center}[7.]\end{center}\nopagebreak[4]
\noindent\hspace*{\parindent}By interpolation [from the results found with three different hypotheses for $i$ and $\AstNode$], we then found the following elements, which fit the two outer observations exactly and the middle one with an error of $+1''84$ in longitude and $-2''36$ in latitude\textsuperscript{[*)]}.\begingroup\GaussNewcommand{\thefootnote}{[*)}\footnotetext{Cf. Werke VI, p. 200.]}\endgroup
\par\medskip\noindent{\small [p. 17]}
\[
%
\]
\[
\text{mean long. Jan.}\;2{,}360\,4699\;\text{. . .}\;78^0\,25'\,13''.
\]
\nopagebreak[4]\begin{center}\rule{.25\linewidth}{.3pt}\end{center}
\par
\endgroup

\let\[\GaussFitDisplay%% the edition's file hook (FitDisplays)
\par
\begingroup
\NoSourceHead
\HistoricalFoot{XI1.}{31}
\par\Needspace{13\baselineskip}\SourceLeaf{246}
\begin{center}
[III.]\par\medskip
{\large [ON THE DETERMINATION OF THE ORBIT OF CERES.]}\par\medskip
\rule{.44\linewidth}{.3pt}\\
{\small [From Scheda Ah, pp. 1–8, 10–13.]}\\
\rule{.44\linewidth}{.3pt}
\end{center}\nopagebreak[4]
\noindent{\small [p. 1]}\par
\begingroup\raggedright\noindent\hspace*{\parindent}\textls[100]{Calculation of the orbit of the new planet discovered by \textsc{Piazzi}, from the following three observations, already freed from the effects of aberration and precession of the equinoxes, and from the most probable errors of observation.}\par\endgroup
\begin{center}
\textls[100]{[Derivation of the III. elements by the second method of correction.]}
\end{center}\nopagebreak[4]
{\footnotesize
\setlength{\arraycolsep}{1.5pt}
\[
\begin{array}{rlllll}
&\left[\begin{gathered}\text{Mean}\\\text{solar time}\end{gathered}\right]
&\left[\begin{gathered}\text{Geocen-}\\\text{tric longitude}\end{gathered}\right]
&\left[\begin{gathered}\text{Geocentric}\\\text{latitude, south}\end{gathered}\right]
&\left[\begin{gathered}\text{Longitude of the Sun}\\+20''\text{ aberration}\end{gathered}\right]
&\left[\begin{gathered}\text{Log. distance of the}\\\text{Sun from the Earth}\end{gathered}\right]\\[3pt]
\text{January}&1{,}363\,4005&53^0\,22'\,59''9&3^0\;6'\,40''8&281^0\;1'\,30''90&9{,}992\,6156\\
&21{,}308\,3647&53\;34\;21''9&1\;46\;7''0&301\;20\;37''55&9{,}993\,1434\\
&42{,}258\,3125&56\;26\;37''9&0\;35\;56''5&322\;35\;5''76&9{,}994\,5823.
\end{array}
\]
} 
\noindent\hspace*{\parindent}\textbf{First hypothesis.}\quad Place of $\AstNode=81^0\,2'\,35''$; $i=10^0\,36'\,30''$\textsuperscript{[*)]}.\begingroup\GaussNewcommand{\thefootnote}{[*)}\footnotetext{These values correspond to the II. elements; cf. Werke VI, p. 200.]}\endgroup
\par\Needspace{8\baselineskip}\medskip
\noindent\hspace*{\parindent}\textbf{Calculation of the first observation.}
\par\medskip\noindent [Formulas:
\[
\frac R\Delta=\frac{\sin(\alpha-\AstNode)-\frac\theta g}{\sin(V-\AstNode)},
\]
\[
\frac r\Delta=\surd\left(1+\theta\theta+\frac{RR}{\Delta\Delta}-2\frac R\Delta\cos(V-\alpha)\right),
\]
\[
\operatorname{tang}(v-\AstNode)=\frac{\frac\theta{\sin i}\operatorname{tang}(V-\AstNode)}
{\frac\theta g-\frac{\sin(\alpha-V)}{\cos(V-\AstNode)}},
\]
\begin{center}\textbf{As a check:}\end{center}
\[
\sin(v-\AstNode)=\frac\Delta r\mathbin{.}\frac\theta{\sin i}],
\]
\par
\HistoricalHead{242}{L}{THEORETICAL ASTRONOMY. POSTHUMOUS PAPERS.}
\par\Needspace{6\baselineskip}\SourceLeaf{247}
\[

\]
\par
\HistoricalHead{243}{R}{ON THE DETERMINATION OF THE ORBIT OF CERES.}
\par\Needspace{4\baselineskip}\SourceLeaf{248}
\noindent\hspace*{\parindent} \textbf{[As a check:]}
\[
%
\quad\text{[The calculation yielded:]}\quad
%
\quad\text{[The calculation yielded:]}\quad
%
\]
\nopagebreak[4]\begin{center}\rule{.20\linewidth}{.3pt}\end{center}
\par
\endgroup
\let\[\GaussOrigLBr
\par
\begingroup
\HistoricalHead{243}{R}{ON THE DETERMINATION OF THE ORBIT OF CERES.}
\HistoricalFoot{}{31\textsuperscript{*}}
\noindent{\small [p. 2 u. 10]}
\begin{center}\textls[100]{Calculation of the orbit from the two outer observations.}\end{center}\nopagebreak[4]
{\footnotesize
\setlength{\arraycolsep}{2pt}
\[
%
\]
} \begingroup\GaussNewcommand{\thefootnote}{[*)}\footnotetext{Through a slip of the pen the manuscript has $78^0\,5'\,19''16$; at first \textsc{Gauss} carried out the calculation with this erroneous value. The correct calculation is on pp. 10~ff. of the scheda. All the numbers have been corrected using the latter calculation.]}\endgroup
\[
%
\]
\noindent 
[Formulas:
\[
\surd p=\tfrac12(rr+r''r'')\frac{v''-v}{U''-U},
\]
\[
p\text{ more accurately}=\left(\tfrac12(rr+r''r'')\frac{v''-v}{U''-U}\right)^2
\mathbin{.}\mathord{{}^{3}\!\surd}\left(\frac{2\mathfrak R\mathfrak R}{rr+r''r''}\right)^4,
\]
\[
\frac1{\mathfrak R}=\frac12\left(\frac1r+\frac1{r''}\right)
+\left(\frac12\left(\frac1r+\frac1{r''}\right)-\frac1p\right)
\frac{2\sin\frac14(v''-v)^2}{\cos\frac12(v''-v)},
\]
\par
\HistoricalHead{244}{L}{THEORETICAL ASTRONOMY. POSTHUMOUS PAPERS.}
\par\Needspace{5\baselineskip}\SourceLeaf{249}
\[
\frac ep\sin\left(\tfrac12(v''+v)-\omega\right)
=\frac{\frac12\left(\frac1{r''}-\frac1r\right)}{\sin\frac12(v''-v)},
\]
\[
\frac ep\cos\left(\tfrac12(v''+v)-\omega\right)
=\frac{\frac1p-\frac12\left(\frac1{r''}-\frac1r\right)}{\cos\frac12(v''-v)},
\]
\[
b=\frac p{\cos\varphi},\qquad a=\frac p{\cos\varphi^2},
\]
\[
\text{mean daily motion}=\frac{\text{mean daily motion of }\odot\text{ }}{a^{\frac32}},
\]
\[
M=v-\omega,\qquad M''=v''-\omega,
\]
\[
\begin{aligned}
\tfrac12(E-M)&=\operatorname{arc}\sin\left\{\sin M\sin\tfrac12\varphi\mathbin{.}\surd\frac rp\right\}\\[4pt]
\tfrac12(E''-M'')&=\operatorname{arc}\sin\left\{\sin M''\sin\tfrac12\varphi\mathbin{.}\surd\frac{r''}p\right\}
\end{aligned}
\]
\begin{center}as a check\end{center}
\[
\begin{aligned}
\operatorname{tg}\tfrac12E&=\operatorname{tg}\tfrac12M\;\operatorname{tg}(\tfrac12\varphi+45^0),\\
\operatorname{tg}\tfrac12E''&=\operatorname{tg}\tfrac12M''\;\operatorname{tg}(\tfrac12\varphi+45^0),
\end{aligned}
\] \[
N-E=\sin\varphi\sin M\mathbin{.}\frac rb,\qquad
N''-E''=\sin\varphi\sin M''\mathbin{.}\frac{r''}b,
\] \[
t''-t=\frac{N''-N}{\text{mean daily motion}}.]
\] \[

\] \begingroup\GaussNewcommand{\thefootnote}{[*)}\footnotetext{This value follows from the final approximation below for determining $p$; in the manuscript too, only this approximation is recorded, not the preceding ones; the first approximate value found for $p$ is denoted by $(p)$.]}\endgroup
\noindent\rule{\linewidth}{.3pt}
\[
%
\] \par
\HistoricalHead{245}{R}{ON THE DETERMINATION OF THE ORBIT OF CERES.}
\par\Needspace{6\baselineskip}\SourceLeaf{250} \[
%
\] \begingroup\GaussNewcommand{\thefootnote}{[*)}\footnotetext{Apparently calculated using the formula $\sin\dfrac12\varphi=\dfrac12\dfrac{\sin\varphi}{\cos\frac12\varphi}$.]}\endgroup \[
\varphi=4^0\,15'\,39''00\qquad\qquad\tfrac12\varphi=2\;7\;49''50
\] \[
%
\]
\par
\HistoricalHead{246}{L}{THEORETICAL ASTRONOMY. POSTHUMOUS PAPERS.}
\par\Needspace{11\baselineskip}\SourceLeaf{251}
\[
%
\]
\noindent\hspace*{\parindent}
[The calculated interval $T$ agrees with the observed interval, so there is no need to repeat the calculation with a better value of $p$, and the elements found fit the two outer observations exactly.]
\nopagebreak[4]\begin{center}\rule{.20\linewidth}{.3pt}\end{center}
\par
\endgroup

%% ---- begin parts/ceres_III_middle_251b_252a.tex (inlined; the line after its last line continues the line that input it)
\par
\begingroup
\HistoricalHead{246}{L}{THEORETICAL ASTRONOMY. POSTHUMOUS PAPERS.}
\begin{center}\textls[100]{Calculation for the middle observation.}\end{center}\nopagebreak[4]
\noindent{\small [pp. 3 and 11]}
\[

\]
\noindent\hspace*{\parindent}
[Using the formulas
\[
\begin{aligned}
E'&=N'-e\sin E',\\
r'&=a(1+e\cos E'),\\
\sin\tfrac12(E'-M')&=\sin E'\sin\tfrac12\varphi\surd\frac a{r'},\\
v'&=M'+\omega
\end{aligned}
\]
\par
\HistoricalHead{247}{R}{ON THE DETERMINATION OF THE ORBIT OF CERES.}
\par\Needspace{4\baselineskip}\SourceLeaf{252}
\noindent we then get:]
\[
%
\]
\noindent\rule{\linewidth}{.3pt}
\par
\endgroup

%% ---- begin parts/ceres_III_second_252b_253a.tex (inlined; the line after its last line continues the line that input it)
\par
\begingroup
\HistoricalHead{247}{R}{ON THE DETERMINATION OF THE ORBIT OF CERES.}
\noindent{\small [p. 4]}\par
\noindent\hspace*{\parindent}\textbf{Second hypothesis}\quad $\AstNode=80^0\,55'\,18''$\qquad $i=10^0\,39'\,26''$.
\begin{center}\textbf{First observation.}\end{center}
\[
%
\]
\noindent 
[The calculation gave:]
\[
%
\]
\noindent 
[The calculation gave:]
\[
%
\]
\noindent 
[The calculation gave:]
\[
%
\]
\par\Needspace{14\baselineskip}\begin{center}\textls[100]{Calculation of the orbit from the outer observations.}\end{center}\nopagebreak[4]
\noindent{\small [p. 5]}
\[
%
\]
\noindent\hspace*{\parindent}
[Here too the interval $T$ agrees with the observed interval.]
\par
\HistoricalHead{248}{L}{THEORETICAL ASTRONOMY. POSTHUMOUS PAPERS.}
\par\Needspace{10\baselineskip}\SourceLeaf{253}
\begin{center}\textls[100]{Calculation of the middle observation.}\end{center}\nopagebreak[4]
\noindent{\small [p. 6]}\par
\noindent\hspace*{\parindent}[The calculation gave]
\[
%
\]
\noindent\rule{\linewidth}{.3pt}
\par
\endgroup

%% ---- begin parts/ceres_III_third_fourth_253b_254a.tex (inlined; the line after its last line continues the line that input it)
\par
\begingroup
\HistoricalHead{248}{L}{THEORETICAL ASTRONOMY. POSTHUMOUS PAPERS.}
\noindent\hspace*{\parindent}\textbf{Third hypothesis}\quad $\AstNode=80^0\,55'\,18''$\qquad $i=10^0\,36'\,30''$.
\par\medskip\noindent\hspace*{\parindent}[The calculation gave:] {\small
\setlength{\arraycolsep}{4pt}
\[
%
\]
} {\small [p. 7]}\par
\noindent\hspace*{\parindent}[The] \textls[100]{calculation of the orbit from the outer observations} [and the calculation of the middle observation gave
\[
\text{Error in }\log r'=+6639\qquad\text{Error in }v'=-99''45.]
\]
\begin{center}\textls[100]{Errors of the three hypotheses.}\end{center}\nopagebreak[4]
\noindent{\small [pp. 8 and 11]}
\[
%
\]
\noindent\hspace*{\parindent}
[From the errors in hypotheses III and I we infer:
\[
\frac{\partial\Delta r}{\partial\AstNode}=-\frac{7785}{437}\qquad\text{and}\qquad
\frac{\partial\Delta v}{\partial\AstNode}=\frac{11750}{437}
\]
\noindent 
and from those in hypotheses III and II:
\[
\frac{\partial\Delta r}{\partial i}=-\frac{4598}{176}\qquad\text{and}\qquad
\frac{\partial\Delta v}{\partial i}=\frac{8407{,}5}{176}.
\]
\noindent\hspace*{\parindent}
If we then determine the corrections $\Delta i$ and $\Delta\AstNode$ to be made to hypothesis III from the equation
\[
\begin{aligned}
\Delta r&=-\frac{\partial\Delta r}{\partial\AstNode}\Delta\AstNode-\frac{\partial\Delta r}{\partial i}\Delta i,\\
\Delta v&=-\frac{\partial\Delta v}{\partial\AstNode}\Delta\AstNode-\frac{\partial\Delta v}{\partial i}\Delta i
\end{aligned}
\]
\par
\HistoricalHead{249}{R}{REMARKS.}
\par\Needspace{4\baselineskip}\SourceLeaf{254}
\noindent this equation becomes\textsuperscript{*)}] \begingroup\GaussNewcommand{\thefootnote}{[*)}\footnotetext{Cf. \textit{Theoria motus}, art. 120–122.]}\endgroup
\[
\begin{aligned}
6639&=7785x+4598y,\\
9945&=11750x+8407{,}5y,
\end{aligned}
\]
\noindent 
[where we have set $x=\dfrac{\Delta\AstNode}{437''}$ and $y=\dfrac{\Delta i}{176''}$.

Solving gives]
\[
\log x=9{,}946\,0893\qquad[\log y=8{,}7125n],
\]
\noindent 
[so
\[
\Delta\AstNode=]385''99\qquad[\Delta i=-9''08].
\]
\noindent 
[This gives]
\[
\begin{array}{rr}
&80^0\,55'\,18''\\
&6\;26\\\cline{2-2}
{}[\AstNode=]&81\;1\;44
\end{array}
\qquad
\begin{array}{rr}
&10^0\,36'\,30''\\
&-9''08\\\cline{2-2}
{}[i=]&10\;36\;20''92.
\end{array}
\]
\noindent
{\small [pp. 12 and 13]}\par
\noindent\hspace*{\parindent}[With these values as the] \textbf{Fourth hypothesis} [the] \textls[100]{calculation of the orbit} [was carried out again and the III. elements were found\textsuperscript{**)}.] \begingroup\GaussNewcommand{\thefootnote}{[**)}\footnotetext{Cf. Werke VI, p. 201.]}\endgroup
\par
\endgroup

%% ---- begin parts/ceres_bemerkungen_254b_257.tex (inlined; the line after its last line continues the line that input it)
\par
\begingroup
\HistoricalHead{249}{R}{REMARKS.}
\HistoricalFoot{XI1.}{32}
\makeatletter\tagsleft@true\let\veqno\leqno\makeatother
\par\Needspace{7\baselineskip}\begin{center}\textbf{REMARKS.}\end{center}\nopagebreak[4]
\noindent\hspace*{\parindent}The earliest of \textsc{Gauss}’s calculations and notes on orbit determination, particularly for Ceres, that survive among the posthumous papers are in the schedae Ag and Ah and in Notebook Bb: the first two contain chiefly numerical calculations, the last only derivations of formulas. They date from November 1801, so the very first investigations, from September and October (cf. the \textit{diary} Nos. 119 and 121, Werke X1, pp. 561, 563), are lost. In the note [I.], above, pp. 221~ff., which stands on the first pages of Notebook Bb under the heading ``First Memoir'', we may, however, see a trace of the ``very many formulas'' mentioned in diary entry No. 121.

Note [II.], above, pp. 232~ff., is in Scheda Ag. The numerical examples form the continuous calculation leading to the I. elements of Ceres that \textsc{Gauss} sent to von \textsc{Zach} (Werke VI, pp. 200~f.). The values assumed for $i$ and $\AstNode$ may have been taken from an even earlier original calculation that has been lost\textsuperscript{***)}\begingroup\GaussNewcommand{\thefootnote}{***)}\footnotetext{\textsc{Gauss} says in the introduction to the \textit{Theoria motus} (Werke VII, 1906, p. 8) that he first determined the orbit of Ceres in October 1801.}\endgroup; it is striking that \textsc{Gauss} later says in the \textit{Theoria motus}, art. 82 (cf. also art. 126), of the ``Third Method of Correction'' used here (see p. 229), that it ``will never allow the dimensions of the orbit to be found with great precision unless the three heliocentric places are separated from one another by considerable intervals''.
\par
\HistoricalHead{250}{L}{THEORETICAL ASTRONOMY. POSTHUMOUS PAPERS.}
\par\Needspace{4\baselineskip}\SourceLeaf{255}
Note [III.], above, pp. 241~ff., is in Scheda Ah; it is the original calculation of the III. elements of Ceres by correcting the II. elements. The numerical calculations have been abridged in print; in particular, where a calculation takes the same form for all three observations, it is printed in full only for the first.

As \textsc{Gauss} says not only in the introduction to the \textit{Theoria motus} but also in a letter to \textsc{Olbers} of 6 August 1802, and as is also clear from the note with which \textsc{von Lindenau} accompanied his publication of the manuscript \textit{Summarische Übersicht der zur Bestimmung der Bahnen der beiden neuen Hauptplaneten angewandten Methoden} that \textsc{Gauss} had given him (Monatl. Corresp., Sept. 1809 and Werke, vol. VI, p. 148), the methods of the \textit{Theoria motus} differ very substantially from \textsc{Gauss}’s earliest ways of calculating; according to diary entries Nos. 125–129 (Werke X1, pp. 564, 565), in fact, the former were not developed until 1805/06. Still, \textsc{Gauss} does mention some of the earlier methods from time to time in the \textit{Theoria motus}; the footnotes above point to the relevant parallel passages. \textsc{Gauss} had already compiled the \textit{Summarische Übersicht} mentioned above in 1802 and sent it to \textsc{Olbers} on 6 August (see \textsc{Wilhelm Olbers}, Sein Leben und seine Werke II, 1, 1900, p. 65).

In art. 124–129 of the \textit{Theoria motus}, \textsc{Gauss} discusses ten different methods of orbit determination; the reader will notice that notes [3]–[6] printed under [I.] correspond to the first of these methods, note [7] to the seventh (\textit{Theoria motus}, art. 129, No. II), and note [8] to the eighth (\textit{Theoria motus}, art. 129, No. III). Note [8], however, does not say that one is to interpolate to the improved values by comparing the calculated time intervals with the observed intervals. Note [II.] likewise corresponds to the eighth method and note [III.] to the seventh.

The material needed to derive the formulas can be found partly in the \textit{Summarische Übersicht} and partly in the \textit{Theoria motus}, at the places cited in the footnotes. Only for formulas a—d on pp. 222–223, which hold exactly, does a short derivation here seem not out of place:

If $x,y,z$ are the heliocentric coordinates of the planet, $X,Y,Z$ the coordinates of the sun relative to the earth, $U$, as in \textsc{Gauss}, the mean longitude of the sun, and $A$ the semi-major axis of the earth’s orbit, then we have
\begin{equation*}
\frac{d^2x}{dU^2}+\frac{A^3x}{r^3}=0,\qquad
\frac{d^2X}{dU^2}+\frac{A^3X}{R^3}=0.\tag*{(1)}
\end{equation*}
\noindent 
But since
\begin{equation*}
x=\Delta\cos\alpha-R\cos V,\quad X=R\cos V,\quad x+X=\Delta\cos\alpha\tag*{(2)}
\end{equation*}
\noindent 
the sum of equations (1) gives
\begin{equation*}
\begin{aligned}
\frac{d^2(\Delta\cos\alpha)}{dU^2}&=-A^3\left(\frac{x}{r^3}+\frac{X}{R^3}\right)\\
&=-\frac{A^3\Delta\cos\alpha}{r^3}-A^3R\cos V\left(\frac1{R^3}-\frac1{r^3}\right).
\end{aligned}\tag*{(3)}
\end{equation*}
\noindent 
In the same way, from the equations in $y,Y$ and $z,Z$ corresponding to (1), and from those corresponding to (2), namely
\[
\begin{array}{lll}
y=\Delta\sin\alpha-R\sin V,&Y=R\sin V,&y+Y=\Delta\sin\alpha,\\
z=\Delta\mathbin{.}\theta,&Z=0
\end{array}
\]
\noindent 
we get the following counterparts of (3):
\begin{equation*}
\frac{d^2(\Delta\sin\alpha)}{dU^2}=-\frac{A^3\Delta\sin\alpha}{r^3}-A^3R\sin V\left(\frac1{R^3}-\frac1{r^3}\right),\tag*{(4)}
\end{equation*}
\begin{equation*}
\frac{d^2(\Delta\mathbin{.}\theta)}{dU^2}=-\frac{A^3\Delta\mathbin{.}\theta}{r^3}.\tag*{(5)}
\end{equation*}
\par
\HistoricalHead{251}{R}{REMARKS.}
\par\Needspace{4\baselineskip}\SourceLeaf{256}
Differentiate the left sides of equations (3)–(5), multiply them, to eliminate $\dfrac{d^2\Delta}{dU^2}$ and $\dfrac{d\Delta}{dU}$, by
\[
\theta\frac{d\alpha}{dU}\cos\alpha-\frac{d\theta}{dU}\sin\alpha,\quad
\theta\frac{d\alpha}{dU}\sin\alpha+\frac{d\theta}{dU}\cos\alpha,\quad
-\frac{d\alpha}{dU}
\]
\noindent 
in that order, and add. This gives
\begin{equation*}
\begin{aligned}
&\Delta\frac{d^2\alpha}{dU^2}\frac{d\theta}{dU}-\Delta\frac{d\alpha}{dU}\frac{d^2\theta}{dU^2}-\Delta\mathbin{.}\theta\left(\frac{d\alpha}{dU}\right)^3\\
&\qquad=-A^3R\left(\frac1{R^3}-\frac1{r^3}\right)\left(\theta\frac{d\alpha}{dU}\cos(V-\alpha)+\frac{d\theta}{dU}\sin(V-\alpha)\right)
\end{aligned}\tag*{(6)}
\end{equation*}
\noindent 
which is equation (a) of the note from the posthumous papers; the only difference is that the note sets $A=1$. Cf. the letter from \textsc{Olbers} to \textsc{Gauss} of 11 September 1802 and \textsc{Laplace}, \textit{Mécanique céleste}, Part One, Book II, No. 31 (vol. I, p. 207 of the original edition of 1799).

To derive equation (b), similarly multiply equations (3)–(5) by $-\theta\sin V$, $\theta\cos V$, $\sin(V-\alpha)$ in that order, to eliminate $\dfrac{d^2\Delta}{dU^2}$ and $R$, and add.

Equations (a) and (b) can also be derived from I and II by passing to the limit $\lim\Delta U=0$, though one still has to prove that the terms neglected in I and II vanish in the limit.

To get equation (c), multiply equation (3) by $-\sin\alpha$ and equation (4) by $\cos\alpha$ and add. Finally, to get equation (d), multiply equations (3)–(5) in order by $-\theta\cos\alpha$, $-\theta\sin\alpha$, $+1$, and add.

The equations for $\log\Delta$ and $\log\Delta''$, p. 223, rest on the assumption that the logarithms of the distances from the earth change in proportion to the time intervals, so that
\[
\frac{\log\Delta''-\log\Delta'}{t''-t'}=\frac{\log\Delta'-\log\Delta}{t'-t}.
\]
\noindent\hspace*{\parindent}
\textsc{Gauss} worked on the ``problem'' mentioned on p. 229 in connection with the ``second method of correction'' on several occasions. There are notes on it in Notebook Bb, p. 15, and in Scheda Ah, p. 5 (with examples), and \textsc{Gauss} published this part of his investigations in Monatl. Corresp. June 1802 (vol. VI, p. 87); cf. also \textit{Theoria motus}, art. 74.

It may be helpful to derive here the formula for $p$ in the footnote on p. 225 from the preceding equation, since the derivation is not immediately apparent. The quantities $\delta$ and $\varphi$ are small, their cosines close to one; thus if we set
\[
\frac{\cos\frac12\delta}{\cos\varphi\left(1-\frac{2\sin\frac14\delta^2}{p\cos\varphi}\surd(rr'\cos2\varphi)\right)}=1+\xi,
\qquad\cos2\varphi=1+x
\]
\noindent 
we have approximately, neglecting the squares of $x$ and $\xi$:
\[
\begin{aligned}
m\surd p&=\frac{\delta rr'}3(1-x+2(1+x)(1+2\xi))\\
&=\delta rr'(1+\tfrac13x+\tfrac43\xi)\\
&=\delta rr'\mathord{{}^{3}\!\surd}(1+x+4\xi)\\
&=\delta rr'\mathord{{}^{3}\!\surd}(\cos2\varphi\mathbin{.}(1+\xi)^4).
\end{aligned}
\]
\noindent\hspace*{\parindent}
The value for the greatest equation of the center given by \textsc{Gauss} on p. 230 (last line) is an approximation of much the same kind as the one above; \textsc{Gauss} often used such approximate expressions: cf. Werke VII, 1906, pp. 330, 332, among others, especially p. 335. Expanding in powers of $e$ gives the series for the approximation:
\[
2e+\frac{11}{48}e^3+\frac{528}{5120}e^5+\mathinner{\cdotp\cdotp\cdotp}
\]
\HistoricalFoot{}{32\textsuperscript{*}}
\par
\HistoricalHead{252}{L}{THEORETICAL ASTRONOMY. POSTHUMOUS PAPERS.}
\par\Needspace{4\baselineskip}\SourceLeaf{257}
\noindent while the exact value is
\[
2e+\frac{11}{48}e^3+\frac{599}{5120}e^5+\mathinner{\cdotp\cdotp\cdotp}.
\]
\noindent\hspace*{\parindent}
Besides those noted above with the text, a few other minor slips of the pen were corrected for printing.

It seemed fitting to print above the earliest records of \textsc{Gauss}’s work in this field, even though many details can be found in the \textit{Summarische Übersicht} and the \textit{Theoria motus}.
\nopagebreak[4]\begin{flushright}\textsc{Brendel}.\end{flushright}
\nopagebreak[4]\begin{center}\rule{.24\linewidth}{.3pt}\end{center}
\par
\endgroup

%% ---- begin parts/kreisbahn_258_262.tex (inlined; the line after its last line continues the line that input it)
\par
\begingroup
\NoSourceHead
\makeatletter\tagsleft@true\let\veqno\leqno\makeatother
\par\Needspace{13\baselineskip}\SourceLeaf{258}
\begin{center}
{\large\bfseries GAUSS'S METHOD\\FOR CALCULATING A CIRCULAR ORBIT\textsuperscript{*)}.}\par\medskip
\rule{\linewidth}{.3pt}\\
{\small [From W. \textsc{Klinkerfues}, Theoretische Astronomie, 1. Aufl., Braunschweig 1871, p. 63,\\
3. Aufl., edited by H. \textsc{Buchholz}, Braunschweig 1912, p. 237.]}\\
\rule{\linewidth}{.3pt}
\end{center}\nopagebreak[4]
\begingroup\GaussNewcommand{\thefootnote}{*)}\footnotetext{The author [\textsc{Klinkerfues}] owes this method to \textsc{Gauss}, who explained it to him in person when the author was assigned to investigate the orbit of Eunomia.}\endgroup 
\noindent\hspace*{\parindent}\textsc{Gauss}'s method of fitting a circular orbit to two complete observations of a planet makes for a very convenient calculation with the ecliptic as reference.

We begin by picturing the position of the orbital plane relative to the ecliptic, as well as the conditions of the problem . . . . ., in [the accompanying] figure.
\begin{center}%% ---- begin parts/fig_kreisbahn_258.tex (inlined; the line after its last line continues the line that input it)
\GaussFigure{e-039}{\begin{tikzpicture}[x=.53in,y=.53in,line width=.55pt,line cap=round,line join=round]
\draw (0,0)--(9.8,0);
\draw (1.95,0) .. controls (3.05,.77) and (4.35,1.30) .. (5.5,1.55)
  .. controls (6.10,1.70) and (6.95,1.80) .. (7.6,1.80)
  .. controls (8.45,1.83) and (9.10,1.70) .. (9.8,1.55);
\draw (4.15,0) .. controls (4.55,.61) and (5.02,1.12) .. (5.5,1.55)
  .. controls (6.02,2.08) and (6.52,2.48) .. (7.1,2.85)
  .. controls (8.05,3.47) and (9.02,3.84) .. (9.8,4.10);
\draw (6.75,0) .. controls (6.95,.63) and (7.30,1.30) .. (7.6,1.80)
  .. controls (8.02,2.43) and (8.48,3.02) .. (8.9,3.48)
  .. controls (9.20,3.73) and (9.53,3.95) .. (9.8,4.10);
\draw (5.75,0) .. controls (6.00,1.20) and (6.53,2.12) .. (7.1,2.85);
\draw (7.92,0) .. controls (7.88,1.44) and (8.28,2.65) .. (8.9,3.48);
\draw (4.45,0) .. controls (4.45,.11) and (4.39,.19) .. (4.32,.26);
\draw (7.05,0) .. controls (7.06,.11) and (6.98,.21) .. (6.87,.28);
\draw (5.84,1.63) .. controls (5.82,1.71) and (5.76,1.78) .. (5.73,1.79);
\draw (7.94,1.81) .. controls (7.95,1.92) and (7.87,2.03) .. (7.78,2.06);
\draw (9.46,3.98) .. controls (9.47,3.94) and (9.49,3.92) .. (9.52,3.92);
\node[below] at (.45,0) {$E$};
\node[below] at (1.95,0) {$\AstNode$};
\node[below] at (4.15,0) {$T$};
\node[below] at (5.75,0) {$A$};
\node[below] at (6.75,0) {$T'$};
\node[below] at (7.92,0) {$A'$};
\node[below] at (9.8,0) {$C$};
\node[above left,inner sep=1pt] at (5.5,1.55) {$P$};
\node[above left,inner sep=1pt] at (7.6,1.80) {$P'$};
\node[above,inner sep=1pt] at (7.1,2.85) {$\Pi$};
\node[right,inner sep=2pt] at (8.9,3.48) {$\Pi'$};
\node[above right,inner sep=1pt] at (9.8,4.10) {$D$};
\node[right,inner sep=2pt] at (9.8,1.55) {$O$};
\node at (4.55,.13) {$\gamma$};
\node at (7.15,.13) {$\gamma'$};
\node at (5.89,1.66) {$\eta$};
\node at (7.96,1.94) {$\eta'$};
\node at (9.39,3.90) {$\varepsilon$};
\end{tikzpicture}}
\end{center}
\par
\HistoricalHead{254}{L}{THEORETICAL ASTRONOMY.}
\par\Needspace{4\baselineskip}\SourceLeaf{259}
Let $EC$ be the great circle of the celestial sphere that represents the ecliptic, and let $T$ and $T'$ be the places of the earth on it, that is, the points on the sphere toward which the earth's radius vectors are directed at the two observations. Each complete observation fully determines the direction, or a straight line on which the planet must lie at the time of the observation, and hence also the position of the plane that can be drawn through this line and the earth's radius vector at that observation. In the figure these planes for the first and second observations are represented by the great circles $TD$ and $T'D$, which intersect at $D$. Let $\AstNode PP'O$ be the orbital plane of the planet, with $\AstNode$ the ascending node on the ecliptic, and $P$ and $P'$ the heliocentric places of the planet at the two observations. The geocentric places, labeled $\Pi$ and $\Pi'$ in the figure, obviously also lie on the great circles $TD$ and $T'D$. It is also easy to see that the arc $TP$ is nothing other than the angle that the planet's radius vector makes with the earth's radius vector at the first observation, and $T'P'$ is the same for the second observation. These two arcs are not given at the outset, but the arcs $T\Pi$ and $T'\Pi'$ are, that is, the angles at the earth that the directions of observation make with the extensions of the earth's radius vectors at the two observations; these . . . we shall . . . denote by $\chi$ and $\chi'$ . . . If $z$ and $z'$ denote the angles at the planet in the triangle sun, earth, planet for the observation times $t$ and $t'$, then from what has just been said we have
\[
\begin{aligned}
TP&=\chi-z,\\
T'P'&=\chi'-z',\\
T\Pi&=\chi,\\
T'\Pi'&=\chi'.
\end{aligned}
\]
\noindent\hspace*{\parindent}
For brevity we also denote the spherical angle $TDT'$ by $\varepsilon$, $DTC$ by $\gamma$, and $DT'C$ by $\gamma'$. If we also draw through $\Pi$ and $\Pi'$ the arcs $\Pi A$ and $\Pi'A'$ perpendicular to the ecliptic, then, with the notation
\[
\begin{array}{rlll}
\lambda,\lambda'&\text{the geocentric}&\text{longitudes}&\text{of the planet,}\\
\beta,\beta'&\text{»}\quad\text{»}&\text{latitudes}&\text{»}\quad\text{»}\\
L,L'&\multicolumn{3}{l}{\text{denote the longitudes of the Earth,}},
\end{array}
\]
\par
\HistoricalHead{255}{R}{GAUSS'S METHOD FOR CALCULATING A CIRCULAR ORBIT.}
\par\Needspace{7\baselineskip}\SourceLeaf{260} we have
\[
\begin{aligned}
TA&=\lambda-L,\\
T'A'&=\lambda'-L',\\
\Pi A&=\beta,\\
\Pi'A'&=\beta',
\end{aligned}
\]
\noindent 
and hence, by the formulas for right spherical triangles,
\begin{equation*}\operatorname{tg}\gamma=\frac{\operatorname{tg}\beta}{\sin(\lambda-L)},\tag*{(1)}\end{equation*}
\begin{equation*}\sin\chi=\frac{\sin\beta}{\sin\gamma}.\tag*{(2)}\end{equation*}
\noindent\hspace*{\parindent}
The formula for $\chi$,
\[
\cos\chi=\cos\beta\cos(\lambda-L),
\]
\noindent 
can serve as a check on the calculation. For a newly discovered planet still near opposition, the angle $\chi$ is usually not large, so it is better to determine it by (1) and (2) than by the other formula.

For the second observation we have, similarly,
\begin{equation*}\operatorname{tg}\gamma'=\frac{\operatorname{tg}\beta'}{\sin(\lambda'-L')},\tag*{(3)}\end{equation*}
\begin{equation*}\sin\chi'=\frac{\sin\beta'}{\sin\gamma'}.\tag*{(4)}\end{equation*}
\noindent\hspace*{\parindent}
Once $\gamma$ and $\gamma'$ have been calculated, we can go straight on to solve the triangle $TDT'$, that is, to find its two sides $TD$, $T'D$ and the angle $TDT'$ or $\varepsilon$ from the angles $\gamma$, $(180^0-\gamma')$ and the included side $TT'$ or $L'-L$. \textsc{Gauss}'s triangle formulas give the equations
\begin{align*}
\sin\tfrac12\varepsilon\mathbin{.}\sin\tfrac12(TD+T'D)&=\sin\tfrac12(L'-L)\sin\tfrac12(\gamma'+\gamma),\tag*{(5)}\\
\sin\tfrac12\varepsilon\mathbin{.}\cos\tfrac12(TD+T'D)&=\cos\tfrac12(L'-L)\sin\tfrac12(\gamma'-\gamma),\tag*{(6)}\\
\cos\tfrac12\varepsilon\mathbin{.}\sin\tfrac12(TD-T'D)&=\sin\tfrac12(L'-L)\cos\tfrac12(\gamma'+\gamma),\tag*{(7)}\\
\cos\tfrac12\varepsilon\mathbin{.}\cos\tfrac12(TD-T'D)&=\cos\tfrac12(L'-L)\cos\tfrac12(\gamma'-\gamma).\tag*{(8)}
\end{align*}
\noindent\hspace*{\parindent}
Once these preliminary calculations are complete, any assumption about the value of $r$, or the planet's distance from the sun, gives the arcs $DP$ and $DP'$ at once. From these, in con\HistoricalHead{256}{L}{THEORETICAL ASTRONOMY.}\SourceLeaf{261}junction with the included angle $\varepsilon$, we can then determine the side $PP'$ of the triangle $PDP'$, that is, the heliocentric arc $PP'$, which, if the assumption is right, should be equal to $\dfrac{k(t'-t)}{r^{\frac32}}$. For a glance at the figure shows that
\begin{align*}
DP&=DT-PT=DT-(\chi-z),\tag*{(9)}\\
DP'&=DT'-P'T'=DT'-(\chi-z'),\tag*{(10)}
\end{align*}
\noindent 
while
\[
\sin z=\frac{R\sin\chi}{r},\qquad\sin z'=\frac{R'\sin\chi'}{r},
\]
\noindent 
with $R$ and $R'$ denoting the earth's radius vectors.

For brevity let us set
\[
\text{angle }DPO=\eta,\qquad\text{angle }DP'O=\eta'.
\]
\noindent 
Then \textsc{Gauss}'s trigonometric formulas again give us
\begin{align*}
\sin\tfrac12PP'\sin\tfrac12(\eta'+\eta)&=\sin\tfrac12\varepsilon\sin\tfrac12(DP+DP'),\tag*{(11)}\\
\cos\tfrac12PP'\sin\tfrac12(\eta'-\eta)&=\sin\tfrac12\varepsilon\cos\tfrac12(DP+DP'),\tag*{(12)}\\
\sin\tfrac12PP'\cos\tfrac12(\eta'+\eta)&=\cos\tfrac12\varepsilon\sin\tfrac12(DP-DP'),\tag*{(13)}\\
\cos\tfrac12PP'\cos\tfrac12(\eta'-\eta)&=\cos\tfrac12\varepsilon\cos\tfrac12(DP-DP'),\tag*{(14)}
\end{align*}
\noindent 
from which $PP'$, $\eta'$ and $\eta$ can be found. The last two quantities, $\eta$ and $\eta'$, are of interest only after we have found the final value of $r$, so it is better to eliminate them from the trial calculations. To do so, square both sides of (11) and (13) and add the equations, which gives
\begin{equation*}
\begin{aligned}
\sin\tfrac12PP'{}^2&=\sin\tfrac12\varepsilon^2\sin\tfrac12(DP+DP')^2\\
&\quad+\cos\tfrac12\varepsilon^2\sin\tfrac12(DP-DP')^2
\end{aligned}\tag*{(15)}
\end{equation*}
\noindent 
(though it hardly seems necessary to point out that the exponent 2 refers not to the arcs in parentheses, but to squaring the sine).

Once the final solution has been found, we calculate by formulas (9) and (12), so that $\eta$ and $\eta'$ are known as well. Another glance at [the] figure shows us how to find the three elements $\AstNode$, $i$, and the distance from the node at the first observation, or the argument of latitude $u$, \HistoricalHead{257}{R}{GAUSS'S METHOD FOR CALCULATING A CIRCULAR ORBIT.}\SourceLeaf{262}by solving the triangle $P\AstNode T$. In this triangle we obviously have
\[
\begin{aligned}
\text{angle }P\AstNode T&=i=\text{inclination of the orbital plane to the ecliptic,}\\
\AstNode P&=u,\\
\AstNode T&=L-\AstNode,
\end{aligned}
\]
\noindent 
and since we also have the angle $\AstNode PT=\eta$, $PT\AstNode=180^0-\gamma$, and $PT=\chi-z$, the triangle formulas give
\begin{align*}
\sin\tfrac12i\sin\tfrac12[u+(L-\AstNode)]&=\sin\tfrac12(\chi-z)\sin\tfrac12(\gamma+\eta),\tag*{(16)}\\
\sin\tfrac12i\cos\tfrac12[u+(L-\AstNode)]&=\cos\tfrac12(\chi-z)\sin\tfrac12(\gamma-\eta),\tag*{(17)}\\
\cos\tfrac12i\sin\tfrac12[u-(L-\AstNode)]&=\sin\tfrac12(\chi-z)\cos\tfrac12(\gamma+\eta),\tag*{(18)}\\
\cos\tfrac12i\cos\tfrac12[u-(L-\AstNode)]&=\cos\tfrac12(\chi-z)\cos\tfrac12(\gamma-\eta).\tag*{(19)}
\end{align*}
\noindent\hspace*{\parindent}
As a check on the calculation, the $i$, or inclination, found from (16) and (17) through $\sin\tfrac12i$ must agree with that found from (18) and (19) through $\cos\tfrac12i$.

As a further check, we can also use the triangle $\AstNode P'T'$ to determine the elements.

We then also have
\begin{align*}
\sin\tfrac12i\sin\tfrac12[u'+(L'-\AstNode)]&=\sin\tfrac12(\chi'-z')\sin\tfrac12(\gamma'+\eta'),\tag*{(20)}\\
\sin\tfrac12i\cos\tfrac12[u'+(L'-\AstNode)]&=\cos\tfrac12(\chi'-z')\sin\tfrac12(\gamma'-\eta'),\tag*{(21)}\\
\cos\tfrac12i\sin\tfrac12[u'-(L'-\AstNode)]&=\sin\tfrac12(\chi'-z')\cos\tfrac12(\gamma'+\eta'),\tag*{(22)}\\
\cos\tfrac12i\cos\tfrac12[u'-(L'-\AstNode)]&=\cos\tfrac12(\chi'-z')\cos\tfrac12(\gamma'-\eta').\tag*{(23)}
\end{align*}
\noindent\hspace*{\parindent}
The argument of latitude at the second observation, $u'$, must also satisfy the condition that $u'-u=PP'=\dfrac{k(t'-t)}{r^{\frac32}}$, which will always be the case if the calculation up to this point has been carried out accurately in every part.
\nopagebreak[4]\begin{center}\rule{.24\linewidth}{.3pt}\end{center}
\par
\endgroup

%% ---- begin parts/practical_astronomy_title_264.tex (inlined; the line after its last line continues the line that input it)
\clearpage\begingroup\NoSourceHead\pdfbookmark[0]{PRACTICAL AND SPHERICAL ASTRONOMY. SUPPLEMENTS TO VOLUME VI.}{en-div-264-0}\hypertarget{en-div-264-0}{}\zlabel{en-div-264-0}\SourceLeaf{264}
\HistoricalFoot{}{33\textsuperscript{*}}
\begin{center}
\vspace*{2.5in}
{\Large PRACTICAL AND SPHERICAL\\[.15in]ASTRONOMY.}\\[.45in]
{\large SUPPLEMENTS TO VOLUME VI.}
\end{center}
\par\endgroup

%% ---- begin parts/braunschweig_I_266_271a.tex (inlined; the line after its last line continues the line that input it)
\clearpage\begingroup\NoSourceHead\SourceLeaf{266}
\def\Bsec#1#2{#1\mathord{\overset{\mathrm{s}}{,}}#2}
\def\Barc#1#2{#1\mathord{\overset{\prime\prime}{,}}#2}
\begin{center}
{\Large\bfseries [ASTRONOMICAL OBSERVATIONS\\FROM THE BRAUNSCHWEIG PERIOD.]}\par\medskip
{\large\bfseries PUBLICATIONS AND CORRESPONDENCE.}\par\medskip
\textbf{[I.]}\par\smallskip
\textbf{[DETERMINATION OF LONGITUDE FOR BRAUNSCHWEIG, HELMSTÄDT AND\\WOLFENBÜTTEL.]}
\end{center}\nopagebreak[4]
\noindent\rule{\linewidth}{.35pt}
\begin{center}\small
[Monatliche Correspondenz. Volume X. pp. 302--307. 1804 October.\\
 From v. \textsc{Zach}'s report on the Royal Prussian trigonometric survey of Thüringen etc.]
\end{center}
\noindent\rule{\linewidth}{.35pt}
\begin{center}\textls[100]{\{1. Braunschweig.\}}\end{center}\nopagebreak[4]
\noindent\hspace*{\parindent}\{Privy Councillor Baron von \textsc{Ende} and Dr. \textsc{Gauss} in Braunschweig kindly agreed to observe our Brocken signals in Braunschweig, Helmstädt, and Wolfenbüttel. The privy councillor v. E. had his own \textsc{Arnold} chronometer, and I sent Dr. \textsc{Gauss} one like it for the purpose. The former observed at his residence on Steinstrasse, the latter on the south side of town in the merchant \textsc{Köppe}'s garden, about 400 Paris feet west and 3500 feet south of St. Andrew's tower. Baron von \textsc{Ende}'s residence is $\Bsec15$ east of \textsc{Köppe}'s garden. Since the weather was not the most favorable, we sometimes had to resort to single altitudes to determine the time, and this is probably also what accounts for the small differences in the determinations of the longitude of Braunschweig. The determinations, then, are as follows: \par\Needspace{10\baselineskip}\SourceLeaf{267}\HistoricalHead{262}{L}{PRACTICAL AND SPHERICAL ASTRONOMY. PUBLICATIONS AND CORRESPONDENCE.}
\begin{center}\small\setlength{\tabcolsep}{3pt}\GaussNewcommand{\arraystretch}{1.15}

\end{center}
\begingroup\GaussNewcommand{\thefootnote}{}\footnotetext{[Handwritten note by \textsc{Gauss} in his copy:]
\[
%
\]
}\endgroup
\par\Needspace{4\baselineskip}\SourceLeaf{268}\HistoricalHead{263}{R}{DETERMINATION OF LONGITUDE FOR BRAUNSCHWEIG, HELMSTÄDT AND WOLFENBÜTTEL.}
\noindent\hspace*{\parindent}According to these observations, Baron von \textsc{Ende}'s residence in Braunschweig is $32^{\mathrm m}\,\Bsec{47}{34}$ from Paris, or at a geographical longitude of $28^0\,11'\,50''$ from Ferro, and the merchant \textsc{Köppe}'s garden is $32^{\mathrm m}\,\Bsec{48}{84}$\textsuperscript{[*)]}, or $28^0\,12'\,\Barc{12}5$ from Ferro. \begingroup\GaussNewcommand{\thefootnote}{[*)}\footnotetext{Corrected by \textsc{Gauss} in his own hand in his copy to] $32^{\mathrm m}\,45^{\mathrm s}\,86$.}\endgroup

Here too we have the same check as at Magdeburg. For Dr. \textsc{Gauss} observed the moon's occultation of the same star $\varepsilon$ in Aries\textsuperscript{[**)]}. If we put together once more the true times of conjunction calculated by Canon \textsc{David} and derive the differences of longitude from them, then this observation gives the difference of longitude between Braunschweig and Paris from the observation \begingroup\GaussNewcommand{\thefootnote}{[**)}\footnotetext{In his letter to \textsc{Olbers} of 12 August 1803, \textsc{Gauss} writes:] On the $9^{\mathrm{th}}$ I also observed the emersion of $\varepsilon$ Arietis at $10^{\mathrm h}\,38^{\mathrm m}\,\Bsec{39}5$ mean time, I think \textls[120]{very} well; von \textsc{Ende} saw it $8^{\mathrm s}$ later with a telescope that was only very roughly set up, or rather hung up, and may also have been weaker to begin with. If you too [have] observed the emersion, please send me your observation. [Cf. also Monatl. Corresp., vol. VIII, p. 468.]}\endgroup
\begin{center}
\begin{tabular}{lr}
at Magdeburg&$32^{\mathrm m}\,\Bsec{45}5$\\
\phantom{at }Wien&$32\quad50{,}0$\\
\phantom{at }Prag&$32\quad40{,}5$\\
\phantom{at }Leipzig&$32\quad39{,}3$\\
\phantom{at }Danzig&$32\quad50{,}0$\\\cline{1-2}
\phantom{at }Mean&$32^{\mathrm m}\,\Bsec{45}1$
\end{tabular}
\end{center}
\noindent 
an astronomical determination that differs by $\Bsec2{99}$\textsuperscript{[***)]} from the terrestrial one. It is remarkable that the Braunschweig and Magdeburg observations of this occultation give the most accurate difference of longitude for both cities. Dr. \textsc{Gauss} made yet another check on this longitude: he had measured azimuths of the Brocken with his sextant in \textsc{Köppe}'s garden. Combining these with the altitude of the pole, $52^0\,15'\,30''$, he calculated a difference of longitude of $\Bsec{22}9$. Since Seeberg is $\Bsec{27}0$ east of the Brocken, this gives $\Bsec{49}9$ for Seeberg and Braunschweig. The terrestrial determination differs from this by $\Bsec23$. \begingroup\GaussNewcommand{\thefootnote}{[***)}\footnotetext{Corrected by \textsc{Gauss} in his own hand in his copy to] $\Bsec07$.}\endgroup

\begingroup\raggedright Baron v. E. determined the latitude of his residence from many circummeridian altitudes of the sun as follows: \par\endgroup
\par\Needspace{8\baselineskip}\SourceLeaf{269}\HistoricalHead{264}{L}{PRACTICAL AND SPHERICAL ASTRONOMY. PUBLICATIONS AND CORRESPONDENCE.}\vspace{-3pt}
\begin{center}
\begin{tabular}{rrrr}
1803&6.&Aug.&$52^0\,15'\,\Barc{47}6$\\
»&7.&»&$55{,}1$\\
»&16.&»&$55{,}2$\\\hline
\multicolumn{3}{l}{Mean}&$52^0\,15'\,\Barc{52}6$.
\end{tabular}
\end{center}
\noindent\hspace*{\parindent}
Last summer Dr. \textsc{Gauss} found the altitude of the pole in \textsc{Köppe}'s garden to be $52^0\,15'\,35''$; reducing the altitude of the pole at his previous residence gives almost the same result: he had found it to be $52^0\,16'\,5''$ there, and that residence lies $30''$ farther north. In September 1800 I observed this latitude at the Hotel d'Angleterre to be $52^0\,15'\,43''$ (M. C., vol. II, p. 562). From that, Dr. \textsc{Gauss}'s latitude would come out a little smaller, but a little larger from Baron v. E.'s determination above at his own residence.\}
\begin{center}\textls[100]{\{2. Helmstädt.\}}\end{center}\nopagebreak[4]
\noindent\hspace*{\parindent}\{On 18 August [1803] Privy Councillor von \textsc{Ende} and Dr. \textsc{Gauss} went to Helmstädt. After taking a dozen corresponding altitudes of the sun there in Court Councillor \textsc{Pfaff}'s garden, they observed the following Brocken signals on the evening of 19 August:
\begin{center}\small\setlength{\tabcolsep}{3pt}\GaussNewcommand{\arraystretch}{1.15}
\begin{tabular}{c|rrr|rrr|r}
\hline\hline
1803&\multicolumn{3}{c|}{\shortstack{Mean time\\at Seeberg}}&\multicolumn{3}{c|}{\shortstack{Mean time\\in Helmstädt}}&\shortstack{Longitude in time\\east of Seeberg}\\\hline\hline
19 August&$6^{\mathrm h}$&$0^{\mathrm m}$&$\Bsec{16}5$&$6^{\mathrm h}$&$1^{\mathrm m}$&$\Bsec{24}7$&$1^{\mathrm m}\quad\Bsec82$\\
&&20&$16{,}2$&&21&$24{,}9$&$8{,}7$\\
&&30&$16{,}2$&&31&$24{,}6$&$8{,}4$\\
&&40&$16{,}0$&&41&$25{,}1$&$9{,}1$\\
&&50&$16{,}5$&&51&$25{,}1$&$8{,}6$\\
&7&0&$16{,}7$&7&1&$25{,}2$&$8{,}5$\\
&9&10&$16{,}6$&9&11&$26{,}9$&$10{,}3$\\
&&20&$16{,}2$&&21&$26{,}8$&$10{,}6$\\
&&30&$16{,}6$&&31&$26{,}7$&$10{,}1$\\
&&40&$16{,}7$&&41&$26{,}9$&$10{,}2$\\
&&50&$17{,}1$&&51&$26{,}7$&$9{,}6$\\\hline
\multicolumn{4}{l}{Number of signals 11}&\multicolumn{4}{r}{Mean\quad$1^{\mathrm m}\quad\Bsec9{30}$}
\end{tabular}
\end{center}
\par\Needspace{4\baselineskip}\SourceLeaf{270}\HistoricalHead{265}{R}{DETERMINATION OF THE LONGITUDES OF BRAUNSCHWEIG, HELMSTÄDT AND WOLFENBÜTTEL.}
\noindent\hspace*{\parindent} On 21 August corresponding altitudes were taken at the Erbprinz inn, and then the following signals were observed:
\begin{center}\small\setlength{\tabcolsep}{3pt}\GaussNewcommand{\arraystretch}{1.15}
\begin{tabular}{c|rrr|rrr|r}
\hline\hline
1803&\multicolumn{3}{c|}{\shortstack{Mean time\\at Seeberg}}&\multicolumn{3}{c|}{\shortstack{Mean time\\in Helmstädt}}&\shortstack{Longitude in time\\east of Seeberg}\\\hline\hline
21 August&$9^{\mathrm h}$&$10^{\mathrm m}$&$\Bsec56$&$9^{\mathrm h}$&$11^{\mathrm m}$&$\Bsec{14}5$&$1^{\mathrm m}\quad\Bsec89$\\
&&20&$5{,}5$&&21&$14{,}2$&$8{,}7$\\
&&30&$5{,}6$&&31&$14{,}6$&$9{,}0$\\
&&40&$5{,}8$&&41&$14{,}3$&$8{,}5$\\
&&50&$6{,}0$&&51&$14{,}4$&$8{,}4$\\
&10&0&$5{,}5$&10&1&$14{,}5$&$9{,}0$\\\hline
\multicolumn{4}{l}{Number of signals 6}&\multicolumn{4}{r}{Mean\quad$1^{\mathrm m}\Bsec8{75}$}
\end{tabular}
\end{center}
\noindent\hspace*{\parindent}
Since Court Councillor \textsc{Pfaff}'s garden and the Erbprinz inn lie on approximately the same meridian, we can take the difference of longitude between Seeberg and Helmstädt to be $1^{\mathrm m}\Bsec9{03}$, which makes $34^{\mathrm m}\Bsec{44}{03}$ from Paris, or a longitude of $28^0\,41'\,\Barc0{45}$ from Ferro.

On 19 August, eight circummeridian altitudes of the sun were observed in Court Councillor \textsc{Pfaff}'s garden, giving $52^0\,13'\,\Barc{37}7$ for the altitude of the pole at that place. Eight such altitudes taken on 21 August at the Erbprinz inn gave an altitude of the pole of $52^0\,13'\,\Barc{51}5$. On my journey in the Harz in 1793 I took a few angular observations on the Brocken and found by interpolation, for the main church in Helmstädt, a latitude of $52^0\,12'\,58''$ and a longitude of $28^0\,40'\,10''$, which is still very accurate for the method by which I made and calculated these determinations (Berl. Astron. Jahrb., 1799, p. 141).\}
\par\Needspace{22\baselineskip}\begin{center}\textls[100]{\{3. Wolfenbüttel.\}}\end{center}\nopagebreak[4]
\noindent\hspace*{\parindent}\{In Wolfenbüttel on 25 August, in Bailiff von \textsc{Rodenberg}'s pavilion near the palace, sixteen pairs of corresponding altitudes of the sun were observed, followed by the following fire signals: \HistoricalFoot{XI\textsubscript{1}.}{34}
\par\Needspace{11\baselineskip}\SourceLeaf{271}\HistoricalHead{266}{L}{PRACTICAL AND SPHERICAL ASTRONOMY. PUBLICATIONS AND CORRESPONDENCE.}
\begin{center}\small\setlength{\tabcolsep}{3pt}\GaussNewcommand{\arraystretch}{1.15}
\begin{tabular}{c|rrr|rrr|r}
\hline\hline
1803&\multicolumn{3}{c|}{\shortstack{Mean time\\at Seeberg}}&\multicolumn{3}{c|}{\shortstack{Mean time\\in Wolfenbüttel}}&\shortstack{Longitude in time\\west of Seeberg}\\\hline\hline
25 August&$8^{\mathrm h}$&$59^{\mathrm m}$&$\Bsec{41}7$&$8^{\mathrm h}$&$58^{\mathrm m}$&$\Bsec{54}8$&$\Bsec{46}9$\\
&9&9&$41{,}6$&9&8&$53{,}9$&$47{,}6$\\
&&19&$41{,}5$&&18&$54{,}0$&$47{,}5$\\
&&29&$41{,}8$&&28&$54{,}1$&$47{,}7$\\
&&39&$41{,}9$&&38&$54{,}2$&$47{,}7$\\
&&49&$41{,}9$&&48&$54{,}6$&$47{,}3$\\
&&59&$42{,}1$&&58&$54{,}3$&$47{,}8$\\\hline
\multicolumn{4}{l}{Number of signals 7}&\multicolumn{4}{r}{Mean\quad$\Bsec{47}{50}$}
\end{tabular}
\end{center}
\noindent 
which give an east longitude of $32^{\mathrm m}\Bsec{47}5$ from Paris and a longitude of $28^0\,11'\,\Barc{52}5$ from Ferro. Ten meridian altitudes of the sun at Wolfenbüttel gave an altitude of the pole of $52^0\,9'\,29''$. My determination for Wolfenbüttel, made from the Brocken and interpolated from measured angles, gives latitude $52^0\,8'\,44''$, longitude $28^0\,11'\,39''$.\}
\par\endgroup

%% ---- begin parts/braunschweig_II_271b_273.tex (inlined; the line after its last line continues the line that input it)
\par\begingroup
\par\Needspace{11\baselineskip}\hypertarget{en-native-271-II}{}
\HistoricalHead{266}{L}{PRACTICAL AND SPHERICAL ASTRONOMY. PUBLICATIONS AND CORRESPONDENCE.}
\def\Bsec#1#2{#1\mathord{\overset{\mathrm{s}}{,}}#2}
\def\BCeres{\mathord{\tikz[baseline=-.2ex,x=1em,y=1em,line width=.045em]{
  \draw (.40,.47) .. controls (.30,.66) and (.02,.58) .. (.04,.36) .. controls (.06,.20) and (.25,.18) .. (.35,.29);
  \draw (.32,.34)--(.32,-.02);
  \draw (.19,.10)--(.46,.10);}}}
\def\BJuno{\mathord{\tikz[baseline=-.2ex,x=1em,y=1em,line width=.045em]{
  \draw (.23,.72)--(.23,-.04);
  \draw (.05,.63)--(.41,.39) (.05,.39)--(.41,.63);
  \draw (.06,.13)--(.40,.13);}}}
\par\Needspace{7\baselineskip}\begin{center}
[II.]\\[.6em]
[OBSERVATIONS OF PLANETS.]\\[.7em]
\textsc{Gauss} to \textsc{Olbers}.
\end{center}\nopagebreak[4]
\begin{center}\small
\rule{.94\linewidth}{.35pt}\\
{}[\textsc{Wilhelm Olbers}, Sein Leben und seine Werke, II\textsubscript{1}, 1900, pp. 201–202, 234, 236, 251.]\\
\rule{.94\linewidth}{.35pt}
\end{center}
\begin{center}Braunschweig, 7 September 1804. — [Observations of Ceres.]\end{center}
\noindent . . . . . . . . . . . .\par
\noindent\hspace*{\parindent}At last I too have had the pleasure of observing our $\BCeres$ here in Braunschweig for the first time. On 29 August at $11^{\mathrm h}18^{\mathrm m}2^{\mathrm s}$ it preceded 32 Ceti by $\Bsec{23}5$, on the average of 3 observations that agreed well, and at $11^{\mathrm h}31^{\mathrm m}11^{\mathrm s}$ it was $1'3''$ farther north. From this I find
\begin{center}\small\setlength{\tabcolsep}{6pt}
\begin{tabular}{rlrl}
&&&Difference from the ephemeris\\
$11^{\mathrm h}18^{\mathrm m}2^{\mathrm s}$ mean time&AR app.&$15^0\;0'\,32''$&$-7'\,32''$\\
&Decl. app.&$9^0\,55'\,23''$ S.&$+4'\;3''$.
\end{tabular}
\end{center}
\par\Needspace{4\baselineskip}\SourceLeaf{272}\HistoricalHead{267}{R}{OBSERVATIONS OF PLANETS IN BRAUNSCHWEIG.}
\noindent\hspace*{\parindent} . . . . . . The day before yesterday I observed $\BCeres$ again, but the observations were interrupted and did not agree well. According to one, it was
\begin{center}at $11^{\mathrm h}1^{\mathrm m}$ following 28 Ceti by $22^{\mathrm s}$ and preceding 30 by $78^{\mathrm s}$\end{center}
\noindent according to the $2^{\mathrm{nd}}$
\begin{center}at $11^{\mathrm h}16^{\mathrm m}$ following 28 Ceti by $19^{\mathrm s}$ and preceding $30:81^{\mathrm s}$.\end{center}
\noindent Mean declination from the two observations $10^0\,36'\,52''$. But this is even more doubtful, since the difference in declination happened to be very unfavorable given the diameter of the field of view. . . . . . .
\par\Needspace{7\baselineskip}\begin{center}Braunschweig, 23 November 1804. — [Observations of Juno.]\end{center}
\noindent . . . . . . . . . . . .\par
\noindent\hspace*{\parindent}I myself observed Juno again on the 16th, 18th, and 19th and compared it with the $\ast$ of 8th magnitude that followed it to the north. But none of the observations are very reliable, especially the declination
\begin{center}\small\setlength{\tabcolsep}{4pt}\GaussNewcommand{\arraystretch}{1.15}
\begin{tabular}{r rrr rrr rrr l}
&\multicolumn{3}{c}{M[ean] T[ime]}&&&&&&&\\
Nov. 16.&$6^{\mathrm h}$&$39^{\mathrm m}$&$56^{\mathrm s}$&$356^0$&$17'$&$58''$&$10^0$&$59'$&$25''$&\\
18.&6&21&6&356&33&56&10&58&41&\\
19.&6&4&43&356&42&47&10&58&34&probably too large
\end{tabular}
\end{center}
\noindent 
which rests on just one observation. . . . . . .
\par\Needspace{9\baselineskip}\begin{center}Braunschweig, 7 December 1804. — [Observation of Ceres.]\end{center}
\noindent . . . . . . . . . . . .\par
\noindent\hspace*{\parindent}I also observed Ceres on 4 December:
\begin{center}$7^{\mathrm h}10^{\mathrm m}\qquad 2^0\,48'\,9''\qquad 10^0\,57'\,45''.$\end{center}
\noindent 
So the ephemeris gives the right ascension $6'$ too small, the declination $3\tfrac34{}'$ too large. . . . .
\begin{center}Braunschweig, 7 December 1804. — [Observation of Juno.]\end{center}
\noindent\hspace*{\parindent}Since my last letter . . . no further observations of Juno from elsewhere have reached me at all; yours of 18 November and those from Seeberg of 6 November were therefore the last. But I wanted to send my friends in astronomy an improved ephemeris, so \HistoricalFoot{}{34\textsuperscript{*}}\HistoricalHead{268}{L}{PRACTICAL AND SPHERICAL ASTRONOMY. PUBLICATIONS AND CORRESPONDENCE.}\SourceLeaf{273}on 4 December I observed $\BJuno$ myself once more and compared it repeatedly with 17 Bode and the $\ast$ of 7th to 8th magnitude that follows it. I derived the positions of these stars myself from the \textit{Hist. Cél.} and from them found:
\begin{center}\small
Dec. 4.\quad $6^{\mathrm h}43^{\mathrm m}$ mean time\quad AR $359^0\,42'\,17''$\quad D. $10^0\,16'\,3''$.
\end{center}
\noindent The observations agreed fairly well, but any error there may be in the size of the field of view falls entirely on the declination . . . . . .
\begin{center}Braunschweig, 12 February 1805. — [Observations of Juno.]\end{center}
\noindent . . . . . . . . . . . .\par
\noindent\hspace*{\parindent}I myself observed Juno only twice more, on 26 January and 1 February; on the latter day I really only saw it, since 240 Ceti Bode, with which I compared it a couple of times, was too far north for me to derive a usable position from it.

The observation of 26 January is:
\begin{center}$1805\ \text{Jan.}\ 26.\qquad 7^{\mathrm h}1^{\mathrm m}47^{\mathrm s}\qquad 28^0\,43'\,5''\qquad 2^0\,50'\,53''.$\end{center}
\noindent 
I have not yet compared this observation, which is based on 5 comparisons with a $\ast$ of 8th magnitude at $17^0\,58'$, $3^0\,1'$, with the elements. . . . . . .
\par\Needspace{6\baselineskip}\begin{center}\small REMARKS.\end{center}\nopagebreak[4]
\begingroup\small
\noindent\hspace*{\parindent}On I. — The well-known and influential director of the Seeberg Observatory, von \textsc{Zach}, was commissioned by the King of Prussia to carry out an arc measurement that was to run from the Bavarian border by way of Seeberg near Gotha to Westphalia, and that he reports on in the 1804 volume of the Monatliche Correspondenz. Early in August 1803 he went up the Brocken, from which he gave gunpowder signals almost every day. These were observed from other places to determine longitudes. He had also asked \textsc{Gauss} to take part in these observations.

II brings together ring micrometer observations of planets made in Braunschweig that \textsc{Gauss} himself did not publish.
\nopagebreak[4]\begin{flushright}\textsc{Brendel}.\end{flushright}
\endgroup
\nopagebreak[4]\begin{center}\rule{.24\linewidth}{.5pt}\end{center}
\par\endgroup

%% ---- begin parts/goettingen_1_4_274_276a.tex (inlined; the line after its last line continues the line that input it)
\par\begingroup\NoSourceHead\par\Needspace{13\baselineskip}\SourceLeaf{274}
%% ---- begin parts/goettingen_symbols.tex (inlined; the line after its last line continues the line that input it)
\providecommand{\ObsSec}[2]{#1\mathord{\overset{\mathrm{s}}{,}}#2}
\providecommand{\ObsArc}[2]{#1\mathord{\overset{\prime\prime}{,}}#2}
\providecommand{\ObsJupiter}{\mathord{\tikz[baseline=-.1ex,x=1em,y=1em,line width=.045em]{
  \draw (.02,.48) .. controls (.04,.70) and (.33,.69) .. (.31,.46) .. controls (.29,.29) and (.14,.19) .. (.02,.13)--(.49,.13);
  \draw (.37,.64)--(.37,-.06);}}}
\providecommand{\ObsVesta}{\mathord{\tikz[baseline=-.1ex,x=1em,y=1em,line width=.045em]{
  \draw (.04,.02) rectangle (.40,.38);
  \draw (.22,.38)--(.22,.48) (.12,.63)--(.22,.48)--(.32,.63);}}}

\begin{center}
{\large [VARIOUS OBSERVATIONS\\IN GÖTTINGEN.]}\\[1em]
POSTHUMOUS PAPERS, PUBLICATIONS AND\\CORRESPONDENCE.
\end{center}\nopagebreak[4]
\begin{center}\small
\rule{.92\linewidth}{.35pt}\\
Diary of the astronomical observations at the Royal Observatory in Göttingen.\\
{}[First volume; Begun] November 1808.\\
\rule{.92\linewidth}{.35pt}
\end{center}
\noindent [Page 1] 12, 18 December 1808.

\{Emersion of satellite I of $\ObsJupiter$, observed by Professor \textsc{Gauss} with the 10-foot reflector, lowest magnification.
\begin{center}\small\setlength{\tabcolsep}{3pt}
\begin{tabular}{l lrrr}
\raisebox{-.5\normalbaselineskip}{at $22^{\mathrm h}29^{\mathrm m}58^{\mathrm s}$ by the Shelton\}\textsuperscript{[*)]} is in}&Sidereal time&$22^{\mathrm h}$&$31^{\mathrm m}$&$\ObsSec80$\\
&Mean time&4&42&$44{,}7$\textsuperscript{[**)]}.
\end{tabular}
\end{center}
\begingroup\GaussNewcommand{\thefootnote}{[*)}\footnotetext{In \textsc{Harding}'s handwriting.]}\endgroup \begingroup\GaussNewcommand{\thefootnote}{[**)}\footnotetext{In \textsc{Gauss}'s handwriting.]}\endgroup [Page 2] 55, 4 September 1809.

The immersion of $\lambda$ Geminorum took place below the horizon; the emersion was observed at the dark but visible limb of the moon
\begin{center}\small\setlength{\tabcolsep}{3pt}\GaussNewcommand{\arraystretch}{1.2}
\begin{tabular}{l r|l}
by Dr. \textsc{Schumacher} with&&thus in $\ast$-time $(1^{\mathrm m}\ObsSec{47}{18}+\text{clock time})$\\
\quad the Short&$0^{\mathrm h}28^{\mathrm m}\ObsSec{13}3$&$0^{\mathrm h}30^{\mathrm m}\ObsSec0{48}=13^{\mathrm h}35^{\mathrm m}\ObsSec86$ M. T.\\
by me with the Herschel&$28\;13{,}5$&$30\;0{,}68=13\;35\;8{,}8$\\
by Professor \textsc{Harding}&&\\
\quad with the large Dollond&$28\;14{,}0$&$30\;1{,}18=13\;35\;9{,}3$.
\end{tabular}
\end{center}
\noindent\hspace*{\parindent}
Very good observation\textsuperscript{[***)]}. \begingroup\GaussNewcommand{\thefootnote}{[***)}\footnotetext{Cf. also \textsc{Gauss}'s letter to \textsc{Olbers} of 12 September 1809 and his letter to \textsc{Bessel} of the same day.]}\endgroup
\par\Needspace{4\baselineskip}\SourceLeaf{275}\HistoricalHead{270}{L}{PRACTICAL AND SPHERICAL ASTRONOMY. POSTHUMOUS PAPERS.}
\noindent [Page 3] 58, 3 October 1809.

In fairly clear skies, though a thick fog spread later, Vesta was compared four times with a star from the \textit{Histoire Céleste}, $a$, p. 253, 17 February 1797
\begin{center}\begin{tabular}{c|c|c|c|c}
8&$6^{\mathrm h}56^{\mathrm m}\ObsSec{33}5$&$6^{\mathrm h}57^{\mathrm m}\ObsSec24$&—&$28^0\,57'\,20''$
\end{tabular}\end{center}
\noindent 
another unnamed star, $b$, [which] may have been about $15'$ farther north, was observed along with it. Vesta was of the 8th magnitude
\begin{center}\small\setlength{\tabcolsep}{3pt}\GaussNewcommand{\arraystretch}{1.2}
\begin{tabular}{r r l|r r|r r}
\multicolumn{3}{c}{$\ObsVesta$}&\multicolumn{2}{c}{$a$}&\multicolumn{2}{c}{$b$}\\\hline
$2^{\mathrm h}\;1^{\mathrm m}53^{\mathrm s}$&$4^{\mathrm m}37^{\mathrm s}$&S[outh]&$4^{\mathrm m}47^{\mathrm s}\mathord{:}\mathord{:}\mathord{:}$&$7^{\mathrm m}25^{\mathrm s}$&$6^{\mathrm m}\;\ObsSec55$&$8^{\mathrm m}\ObsSec{53}5$\\
$13\quad2$&$16\quad1$&&$15\quad50$&$18\quad50{,}5$&$17\quad51$&$19\quad38$\\
$29\quad19$&$30\quad36$&S&$32\quad16$&$33\quad17$&$32\quad41$&$35\quad38$\\
$40\quad25{,}5$&$43\quad23$&&$43\quad14$&$46\quad11$&$44\quad52$&$47\quad21$\\
$55\quad11$&$56\quad53{,}5$&N&$57\quad52$&$59\quad46$&—&—
\end{tabular}
\end{center}
\noindent 
Reduction of star $a$ from the \textit{Histoire Céleste} . . . $[\alpha]$ app. $104^0\,29'\,\ObsArc3{82}$ $[\delta\ \text{app.}]$ $19^0\,50'\,\ObsArc{17}{22}$.
\begin{center}\small
\begin{minipage}[t]{.49\linewidth}\centering
Thus $\ObsVesta$ preceded $a$:\\[.4em]
$\left.\begin{array}{lrrr}
\text{Clock time}&2^{\mathrm h}&28^{\mathrm m}&\ObsSec{12}9\\
\ast\ \mathrm Z.&2&33&16{,}9\\
\mathrm{M.\ Z.}&13&44&3
\end{array}\right\}\ \text{by}\ 2^{\mathrm m}\ObsSec{48}5$\\[.5em]
$[\alpha=]\ 103^0\,46'\,\ObsArc{56}3$
\end{minipage}\hfill
\begin{minipage}[t]{.49\linewidth}\centering
and was farther north than $a$:\\[.4em]
Clock time $2^{\mathrm h}42^{\mathrm m}\ObsSec{59}9:$ [by] $\ObsArc{54}1$\\[3.3em]
$[\delta=]\ 19^0\,51'\,\ObsArc{11}3$.
\end{minipage}
\end{center}
\noindent\hspace*{\parindent}
From the first observation, star $b$ $16'12''$ north of $\ObsVesta$; from the 2nd and 4th [observations], $b$ follows $a$ by $1^{\mathrm m}\ObsSec{24}1$.
\medskip\noindent [Page 4] 60, 4 October 1809.

Comparison of Vesta with yesterday's star $a$
\begin{center}\small\setlength{\tabcolsep}{3pt}\GaussNewcommand{\arraystretch}{1.2}
\begin{tabular}{r r l|r r l}
\multicolumn{3}{c}{$\ObsVesta$}&\multicolumn{2}{c}{$a$}&\\\cline{1-5}
$1^{\mathrm h}55^{\mathrm m}23^{\mathrm s}$&$58^{\mathrm m}20^{\mathrm s}$&N[orth]&$57^{\mathrm m}13^{\mathrm s}$&$60^{\mathrm m}10^{\mathrm s}$&\\
$2\quad2\quad8$&$2\quad49$&&$3\quad55$&$4\quad43$&\\
$6\quad30$&$9\quad29$&&$8\quad20$&$11\quad18{,}5$&\\
$15\quad48$&$16\quad43$&S&$17\quad40$&$18\quad30$&\\
$30\quad16$&$32\quad19$&N&$32\quad4$&$34\quad11$&[Obs.] Dr. \textsc{Schumacher}.
\end{tabular}
\end{center}
\par\Needspace{14\baselineskip}\SourceLeaf{276}\HistoricalHead{271}{R}{VARIOUS OBSERVATIONS IN GÖTTINGEN.}
\begin{center}\small
\begin{minipage}[t]{.49\linewidth}\centering
Thus $\ObsVesta$ precedes $a$\\[.4em]
\setlength{\tabcolsep}{2pt}\begin{tabular}{lrrrl}
Clock time&$2^{\mathrm h}$&$2^{\mathrm m}$&$\ObsSec{25}5$&[by] $1^{\mathrm m}\ObsSec{49}9$\\
$\ast$ time&2&7&$32{,}0$&\\
M. Z.&13&14&27&
\end{tabular}\\[.5em]
$[\alpha=]\ 104^0\,1'\,\ObsArc{35}6$
\end{minipage}\hfill
\begin{minipage}[t]{.49\linewidth}\centering
$\ObsVesta$ is farther north than $a$:\\[.4em]
\setlength{\tabcolsep}{2pt}\begin{tabular}{lrrrl}
{}[Clock time]&$2^{\mathrm h}$&$9^{\mathrm m}$&$\ObsSec{22}0$&[by] $\ObsArc{11}7$\\
{}[$\ast$ time]&2&14&$28{,}5$&
\end{tabular}\\[1.7em]
$[\delta=]\ 19^0\,50'\,\ObsArc{28}9$
\end{minipage}
\end{center}
\noindent\hspace*{\parindent}
Mira Ceti this evening, 5th to 6th magnitude.
\par\endgroup

%% ---- begin parts/goettingen_5_9_276b_277a.tex (inlined; the line after its last line continues the line that input it)
\par\begingroup
\providecommand{\ObsSec}[2]{#1\mathord{\overset{\mathrm{s}}{,}}#2}
\providecommand{\ObsArc}[2]{#1\mathord{\overset{\prime\prime}{,}}#2}
\providecommand{\ObsJupiter}{\mathord{\tikz[baseline=-.1ex,x=1em,y=1em,line width=.045em]{
  \draw (.02,.48) .. controls (.04,.70) and (.33,.69) .. (.31,.46) .. controls (.29,.29) and (.14,.19) .. (.02,.13)--(.49,.13);
  \draw (.37,.64)--(.37,-.06);}}}
\providecommand{\ObsVesta}{\mathord{\tikz[baseline=-.1ex,x=1em,y=1em,line width=.045em]{
  \draw (.04,.02) rectangle (.40,.38);
  \draw (.22,.38)--(.22,.48) (.12,.63)--(.22,.48)--(.32,.63);}}}

\par\Needspace{11\baselineskip}\hypertarget{en-native-276-5}{}
\HistoricalHead{271}{R}{VARIOUS OBSERVATIONS IN GÖTTINGEN.}
\def\ObsMoon{\mathord{\tikz[baseline=-.1ex,x=1em,y=1em,line width=.04em]{
  \draw (.42,.69) .. controls (-.06,.68) and (-.06,.05) .. (.42,.04);
  \draw (.42,.69) .. controls (.10,.59) and (.10,.14) .. (.42,.04);}}}
\def\ObsCeresR{\mathord{\tikz[baseline=-.1ex,x=1em,y=1em,line width=.045em]{
  \draw (.10,.52) .. controls (.22,.76) and (.47,.64) .. (.44,.43) .. controls (.42,.25) and (.23,.22) .. (.13,.33);
  \draw (.19,.34)--(.19,-.05);
  \draw (.05,.10)--(.33,.10);}}}
\noindent [Page 5] 98, 23 August 1810.

\{Emersion of No. 130 Tauri Flamst. at the dark limb of $\ObsMoon$
\begin{center}\begin{tabular}{rrrll}
$23^{\mathrm h}$&$32^{\mathrm m}$&$\ObsSec{37}5$&\textsc{Gauss}&10-foot Herschel\\
&32&$37{,}8$&\textsc{Harding}&5-foot Geffken
\end{tabular}\end{center}
\noindent 
in a perfectly clear sky. Very good observation.

\par\Needspace{21\baselineskip}At immersion at the bright limb of $\ObsMoon$, $\ObsMoon$ was shimmering so much in the haze near the horizon that the star disappeared just before immersion.
\begin{center}\begin{tabular}{rr rrr l}
True emersion in $\ast$ time&$=$&$23^{\mathrm h}$&$37^{\mathrm m}$&$\ObsSec{45}{36}$&[G]\\
Mean time&$=$&13&31&$10{,}46$&G\\
&&&&$10{,}8$&H\}\textsuperscript{[*)]}.
\end{tabular}\end{center}
\medskip\noindent 
[Page 6] 109, 18 September 1810.
\begin{center}\small\setlength{\tabcolsep}{3pt}
\begin{tabular}{lrll}
\{Immersion of $\alpha$ Tauri at the bright limb of the $\ObsMoon$&$22^{\mathrm h}19^{\mathrm m}\ObsSec{25}7$&H[\textsc{arding}]&5-foot reflector\\
&$26{,}2$&G[\textsc{auss}]&10-foot reflector
\end{tabular}
\end{center}
\noindent\hspace*{\parindent}
Emersion of $\alpha$ Tauri at the dark limb of $\ObsMoon$ $23^{\mathrm h}14^{\mathrm m}\ObsSec{49}0$ G. and H.\}\textsuperscript{[*)]}.
\begin{center}\small\setlength{\arraycolsep}{3pt}
$\begin{array}{lrrrl}
\text{Sidereal time of immersion}&22^{\mathrm h}&25^{\mathrm m}&\ObsSec{41}{07}&\text{\textsc{Harding}}\\
&&25&41{,}37&\text{\textsc{Gerling}}\\
&&25&41{,}57&\text{\textsc{Gauss}}\\
\hfill\text{Emersion}&23&21&4{,}51&\mathrm{H.\ G.\ G.}
\end{array}\quad
\left.\begin{array}{rrr}
10^{\mathrm h}&37^{\mathrm m}&\ObsSec43\\
&&4{,}6\\
&&4{,}8\\
11&32&18{,}7
\end{array}\right\}\begin{array}{l}
\text{\textsuperscript{[**)]}}\\
\mathrm{M.\ Z.}\\
\phantom{\mathrm{M.\ Z.}}\\
\phantom{\mathrm{M.\ Z.}}
\end{array}$
\end{center}
\begingroup\GaussNewcommand{\thefootnote}{[*)}\footnotetext{In \textsc{Harding}'s handwriting.]}\endgroup \begingroup\GaussNewcommand{\thefootnote}{[**)}\footnotetext{In \textsc{Gauss}'s handwriting.]}\endgroup
\medskip\noindent [Page 7] 126, 21 February 1811.

This evening Ceres was compared twice with two stars from the \textit{Hist. Cél.}, for which the observations on p. 65 read as follows: \par\Needspace{10\baselineskip}\SourceLeaf{277}\HistoricalHead{272}{L}{PRACTICAL AND SPHERICAL ASTRONOMY. POSTHUMOUS PAPERS AND CORRESPONDENCE.}
\begin{center}\small\setlength{\tabcolsep}{4pt}
\begin{tabular}{lr|c|c|rrr|c|rrr|}
1794 April 25&7&$a$&—&$10^{\mathrm h}$&$28^{\mathrm m}$&$\ObsSec{45}3$&$29'16''$&$22^0$&$3'$&$25''$\\
&9&$b$&&&29&$50{,}5$&&22&5&5
\end{tabular}.
\end{center}
\noindent 
My observations were as follows:
\begin{center}\small\setlength{\tabcolsep}{5pt}
\begin{tabular}{rr|rr|rr|}
\multicolumn{2}{c}{$a$}&\multicolumn{2}{c}{$\ObsCeresR$}&\multicolumn{2}{c}{$b$}\\
$5^{\mathrm h}47^{\mathrm m}21^{\mathrm s}$&$50^{\mathrm m}7^{\mathrm s}$&$5^{\mathrm h}48^{\mathrm m}30^{\mathrm s}$&$56^{\mathrm m}56^{\mathrm s}$&$48^{\mathrm m}24^{\mathrm s}$&$51^{\mathrm m}\ObsSec{14}8$\\
$51\quad58$&$55\quad4$&$52\quad55$&$56\quad5$&$53\quad8$&$56\quad6$
\end{tabular}.
\end{center}
\par\Needspace{20\baselineskip}\medskip\noindent 
[Page 8] 127, 1 March 1811\textsuperscript{[*)]}.

Emersion of $\alpha$ Tauri from behind the bright limb of the moon
\begin{center}\begin{tabular}{l lrrr}
$8^{\mathrm h}17^{\mathrm m}15^{\mathrm s}$ clock time&Sidereal time&$8^{\mathrm h}$&$22^{\mathrm m}$&$\ObsSec{19}{89}$\\
&M. Z.&9&47&$16{,}4$.
\end{tabular}\end{center}
\medskip\noindent 
[Page 9] 127, 7 March 1811\textsuperscript{[*)]}.
\begin{center}\small\setlength{\tabcolsep}{4pt}\GaussNewcommand{\arraystretch}{1.2}
\begin{tabular}{l|l|r|r|}
Immersion of o Leonis at the&&Sidereal time&M. T.\\
\quad dark limb&$10^{\mathrm h}36^{\mathrm m}41^{\mathrm s}$&$10^{\mathrm h}41^{\mathrm m}\ObsSec{45}{52}$&$11^{\mathrm h}42^{\mathrm m}\ObsSec{43}8$\\
Emersion&$11\quad47\quad7$ perhaps $1^{\mathrm s}$ too late&$11\quad52\quad11{,}52$&$12\quad52\quad58{,}2$
\end{tabular}
\end{center}
\begingroup\GaussNewcommand{\thefootnote}{[*)}\footnotetext{Cf. also \textsc{Gauss}'s letter to \textsc{Schumacher} of 10 March 1811 and his letter to \textsc{Olbers} of 12 March 1811; the latter was not discovered until 1921, in a book in the Kiev Observatory library, and was published by \textsc{Grawe} in the Jahresbericht der Neurussischen Naturforschenden Gesellschaft in 1921; it will also be printed in this volume in the section Varia.]}\endgroup
\par\endgroup

%% ---- begin parts/goettingen_10_13_277b_280a.tex (inlined; the line after its last line continues the line that input it)
\par\begingroup
\providecommand{\ObsSec}[2]{#1\mathord{\overset{\mathrm{s}}{,}}#2}
\providecommand{\ObsArc}[2]{#1\mathord{\overset{\prime\prime}{,}}#2}
\providecommand{\ObsJupiter}{\mathord{\tikz[baseline=-.1ex,x=1em,y=1em,line width=.045em]{
  \draw (.02,.48) .. controls (.04,.70) and (.33,.69) .. (.31,.46) .. controls (.29,.29) and (.14,.19) .. (.02,.13)--(.49,.13);
  \draw (.37,.64)--(.37,-.06);}}}
\providecommand{\ObsVesta}{\mathord{\tikz[baseline=-.1ex,x=1em,y=1em,line width=.045em]{
  \draw (.04,.02) rectangle (.40,.38);
  \draw (.22,.38)--(.22,.48) (.12,.63)--(.22,.48)--(.32,.63);}}}

\def\ObsJuno{\mathord{\tikz[baseline=-.2ex,x=1em,y=1em,line width=.045em]{
  \draw (.23,.72)--(.23,-.04);
  \draw (.05,.63)--(.41,.39) (.05,.39)--(.41,.63);
  \draw (.06,.13)--(.40,.13);}}}
\par\Needspace{11\baselineskip}\hypertarget{en-native-277-10}{}
\HistoricalHead{272}{L}{PRACTICAL AND SPHERICAL ASTRONOMY. POSTHUMOUS PAPERS AND CORRESPONDENCE.}
\noindent [Page 10] 134, 11 May 1811.

This evening, under a very clear sky, we looked for Vesta: a star of 7th magnitude $1^0$ east of the place given in the ephemeris calculated by Professor \textsc{Harding} was taken for it and compared with four stars from the \textit{Hist. Cél.}, listed there on p. 346 as follows:
\begin{center}\begin{tabular}{c|rrr|rrr}
$a$&$16^{\mathrm h}$&$21^{\mathrm m}$&$\ObsSec{14}{21}$&$60^0$&$46'$&$38''$\\
$b$&16&22&$15\;60$&61&8&58\\
$c$&16&22&$35\;90$&60&54&48\\
$d$&16&26&$37\;89$&60&14&24
\end{tabular}\end{center}
\begin{center}\fontsize{9}{11}\selectfont\setlength{\tabcolsep}{2pt}
\begin{tabular}{rr|rr|rr|rr|rr}
\multicolumn{2}{c}{$a$}&\multicolumn{2}{c}{$b$}&\multicolumn{2}{c}{$c$}&\multicolumn{2}{c}{$\ObsVesta$}&\multicolumn{2}{c}{$d$}\\
$1^{\mathrm h}16^{\mathrm m}26^{\mathrm s}$&—&$16^{\mathrm m}49^{\mathrm s}$&$19^{\mathrm m}24^{\mathrm s}$&$17^{\mathrm m}16^{\mathrm s}$&$19^{\mathrm m}39^{\mathrm s}$&$21^{\mathrm m}22^{\mathrm s}$&$23^{\mathrm m}41^{\mathrm s}$&&\\
&&$28\quad32$&$29\quad28$&&&$32\quad21{,}5$&$34\quad27$&&\\
&&&&&&$49\quad25$&$50\quad22$&$50^{\mathrm m}25^{\mathrm s}$&$52^{\mathrm m}30^{\mathrm s}$
\end{tabular}\end{center}
\par\Needspace{4\baselineskip}\SourceLeaf{278}\HistoricalHead{273}{R}{VARIOUS OBSERVATIONS IN GÖTTINGEN.}
\noindent From this, approximately
\begin{center}\begin{tabular}{r lrrr}
$\ObsVesta\;10^{\mathrm h}13^{\mathrm m}$ M. T.:&RA&$246^0$&$49'$&$21''$\\
&D&12&29&8.
\end{tabular}\end{center}
\par\Needspace{22\baselineskip}\medskip\noindent 
[Page 11] 165, 8 February 1812.

\{Professor \textsc{Gauss} had been unable to find any trace at all of Mira Ceti this evening with his comet seeker\}\textsuperscript{[*)]}.
\par\medskip\noindent [Page 12] 176, 3 June 1812.

This evening it was confirmed that the star taken for Juno on 1 June had only been a fixed star, as had already been noticed on 2 June. But I think I really did recognize Juno this evening, since the configuration of the stars had changed. On that basis I take the following estimated positions for Juno:
\begin{center}\begin{tabular}{lr rrrr}
Jun.&1.&$283^0$&$17'$&$-4^0$&$54'$\\
&2.&283&8&$-4$&52\\
&3.&282&59&$-4$&50.
\end{tabular}\end{center}
\noindent\hspace*{\parindent}
So the ephemeris gives the right ascension $14'$ too small and the declination right or just a little too far north.

What became of the star\textsuperscript{[**)]} seen on 5 May and missing afterward, which stood $16'$ farther north and had a right ascension a couple of minutes greater, I cannot explain. \begingroup\GaussNewcommand{\thefootnote}{[*)}\footnotetext{In \textsc{Harding}'s handwriting.]}\endgroup \begingroup\GaussNewcommand{\thefootnote}{[**)}\footnotetext{In the entry for 5 May there is a drawing of a] chart for finding Juno[, on which the star later found missing is marked in green.]}\endgroup
\begin{center}\small
\rule{.81\textwidth}{.35pt}\\[.2em]
Monatliche Correspondenz, Volume XXIII, pp. 510–511, 1811 May.\\[-.2em]
\rule{.81\textwidth}{.35pt}
\end{center}
\par\Needspace{7\baselineskip}\begin{center}
[13.]\quad Extract from two letters by Professor \textsc{Gauss}.\\[.4em]
Göttingen, on 25 Apr. and 12 May 1811.
\end{center}\nopagebreak[4]
\noindent\hspace*{\parindent}\mbox{. . . . . .} On 22 April I was fortunate enough actually to find Juno and observe it a couple of times; on the 23rd I had just enough opportunity to confirm my surmise, but yesterday I managed another couple of observations. Juno is scarcely of the tenth magnitude. \HistoricalFoot{XI\textsubscript{1}.}{35}\HistoricalHead{274}{L}{PRACTICAL AND SPHERICAL ASTRONOMY. CORRESPONDENCE.}\SourceLeaf{279}On 27 March I had certainly seen Juno too. Here are my observations:
\begin{center}\GaussNewcommand{\arraystretch}{1.15}
\begin{tabular}{lr|rrr|rrr|rrr}
\hline\hline
\multicolumn{2}{c|}{1811}&\multicolumn{3}{c|}{Mean T.}&\multicolumn{3}{c|}{RA. $\ObsJuno$}&\multicolumn{3}{c}{S. Decl.}\\\hline\hline
April&22&$9^{\mathrm h}$&$51^{\mathrm m}$&$35^{\mathrm s}$&$216^0$&$41'$&$50''$&$0^0$&$58'$&$16''$\\
&24&10&32&55&216&17&59&0&46&50
\end{tabular}\end{center}
\noindent\hspace*{\parindent}
So \textsc{Bode}'s ephemeris now gives the right ascension 7 minutes too large but the declinations right. My observed declinations are not quite accurate, since the stars were not conveniently placed. This evening Juno comes within $1'$ of a star of the ninth magnitude that is not in the \textit{Histoire céleste} and that I ask you to determine, since I may compare Juno with it this evening. Its apparent position, as well as I have been able to determine it, is:
\begin{center}
RA. $216^0\,6'\,59''$.\quad S. Decl. $0^0\,38'\,39''$.
\end{center}
\noindent Close by is a star from the \textit{Histoire céleste} whose position I would also like to have determined
\begin{center}
RA. $216^0\,16'\,52''$.\quad S. Decl. $0^0\,34'\,45''$.
\end{center}
\noindent\hspace*{\parindent}\mbox{. . . . . .} Since my last letter I have made the following further observations of Juno:
\begin{center}\GaussNewcommand{\arraystretch}{1.15}
\begin{tabular}{lr|rrr|rrr|rrr}
\hline\hline
\multicolumn{2}{c|}{1811}&\multicolumn{3}{c|}{Mean T.}&\multicolumn{3}{c|}{R. Asc.}&\multicolumn{3}{c}{S. Decl.}\\\hline\hline
April&25&$10^{\mathrm h}$&$19^{\mathrm m}$&$22^{\mathrm s}$&$216^0$&$6'$&$\ObsArc36$&$0^0$&$40'$&$\ObsArc36$\\
&26&10&17&30&215&54&$7{,}3$&0&33&$51{,}5$
\end{tabular}\end{center}
\noindent\hspace*{\parindent}
I have not had time so far to draw any results from them. Since the observations here may be the only ones this year, it would be extremely important to me to have the positions of the stars used for comparison as accurately as possible, especially those of the two I already pointed out to you last time, on which the last two declinations are based\textsuperscript{*)}. \begingroup\GaussNewcommand{\thefootnote}{*)}\footnotetext{From four days of observations with the transit instrument and quadrant, I found the apparent positions of these stars for 19 May 1811:
\begin{center}\setlength{\tabcolsep}{3pt}
\begin{tabular}{llllll|lllll}
No.&I&RA.&$216^0$&$6'$&$\ObsArc{48}3$&Decl.&S.&$0^0$&$38'$&$\ObsArc{13}0$\\
»&II&»&216&16&$48{,}5$&»&»&0&34&$21{,}6$.
\end{tabular}\end{center}
\noindent\hspace*{\parindent}
We are curious to learn whether any other astronomer has observed Juno. It was not visible a single time in our transit instrument, for all its light-gathering power, even when the wires were left completely unlit.\quad v. \textsc{Lindenau}.}\endgroup
\par\Needspace{4\baselineskip}\SourceLeaf{280}\HistoricalHead{275}{R}{VARIOUS OBSERVATIONS IN GÖTTINGEN.}
\noindent\hspace*{\parindent}I have not been able to look for the comet at all because of moonlight and bad weather. But I did observe Vesta yesterday and have just reduced the observation, though only roughly:
\begin{center}
1811 May 11.\quad $10^{\mathrm h}13^{\mathrm m}$ M. T.\quad $246^0\,49'$ RA.\quad $12^0\,29'$ S. Decl.
\end{center}
\noindent So \textsc{Harding}'s ephemeris is off by $1^0\,18'$, \textsc{Bode}'s by only $22'$ in right ascension. The planet, by the way, is easy to see, for it is of 6th to 7th magnitude.
\par\endgroup

%% ---- begin parts/goettingen_14_20_280b_283a.tex (inlined; the line after its last line continues the line that input it)
\par\begingroup
\providecommand{\ObsSec}[2]{#1\mathord{\overset{\mathrm{s}}{,}}#2}
\providecommand{\ObsArc}[2]{#1\mathord{\overset{\prime\prime}{,}}#2}
\providecommand{\ObsJupiter}{\mathord{\tikz[baseline=-.1ex,x=1em,y=1em,line width=.045em]{
  \draw (.02,.48) .. controls (.04,.70) and (.33,.69) .. (.31,.46) .. controls (.29,.29) and (.14,.19) .. (.02,.13)--(.49,.13);
  \draw (.37,.64)--(.37,-.06);}}}
\providecommand{\ObsVesta}{\mathord{\tikz[baseline=-.1ex,x=1em,y=1em,line width=.045em]{
  \draw (.04,.02) rectangle (.40,.38);
  \draw (.22,.38)--(.22,.48) (.12,.63)--(.22,.48)--(.32,.63);}}}

\par\Needspace{11\baselineskip}\hypertarget{en-native-280-14}{}
\HistoricalHead{275}{R}{VARIOUS OBSERVATIONS IN GÖTTINGEN.}
\begin{center}[14.]\quad \textsc{Gauss} to \textsc{Encke}, Göttingen, 1 December 1816.\end{center}\nopagebreak[4]
\noindent\hspace*{\parindent}\mbox{. . . . . .} I am already looking forward to your paper\textsuperscript{[*)]}\begingroup\GaussNewcommand{\thefootnote}{[*)}\footnotetext{\textsc{Lindenau} and \textsc{Bohnenberger}, Zeitschrift für Astronomie, vol. II, p. 377 (1816).]}\endgroup on the comet of 1812. I have looked in the journal [of the observatory]; there will not be much you can use. I observed it on just one night, on 8 September [1812] at $2^{\mathrm h}45^{\mathrm m}$ sidereal time, when I compared it with two stars from the \textit{Hist. céleste}
\begin{center}\begin{tabular}{llrrr}
A.&p. 52&$8^{\mathrm h}$&$31^{\mathrm m}$&$\ObsSec{52}5$\\
B.&p. 216&$8^{\mathrm h}$&$33^{\mathrm m}$&$\ObsSec8{5}$
\end{tabular}\end{center}
\noindent 
\begin{center}\begin{tabular}{llllrr}
after A&followed&the&comet&$4^{\mathrm m}$&$\ObsSec4{375}$\\
» B&»&»&»&$3^{\mathrm m}$&$\ObsSec9{75}$;
\end{tabular}\end{center}
\noindent 
I have not yet calculated the difference in declination\textsuperscript{[**)]}\begingroup\GaussNewcommand{\thefootnote}{[**)}\footnotetext{In the \textit{observatory's journal}, vol. II, p. 1, the result of the observation is given as follows:] 
\par\nobreak\smallskip{\centering
\begin{center}\begin{tabular}{llrrr}
$2^{\mathrm h}44^{\mathrm m}\ObsSec{49}9$ sidereal time&AR.&$129^0$&$12'$&$\ObsArc{30}5$\\
&Decl.&14&54&$42{,}1$.
\end{tabular}\end{center}
}}\endgroup. If you would kindly reduce these stars to their apparent positions, I will then determine the comet's places accurately for you, taking the value of each comparison into account. Professor \textsc{Harding} observed the comet on 13 and 14 September with the small Dollond. Unfortunately I have still not been able to find my observation notebook, in which its field of view is determined and which \HistoricalFoot{}{35\textsuperscript{*}}\HistoricalHead{276}{L}{PRACTICAL AND SPHERICAL ASTRONOMY. CORRESPONDENCE.}\SourceLeaf{281}got buried when I moved. If you would go ahead and reduce the stars in the meantime, I will calculate those observations too before long. Unfortunately they are simply teeming with slips of the pen, some of which will have to be sorted out by guesswork. \mbox{. . .}

\noindent [Details of \textsc{Harding}'s observations follow.]
\par\Needspace{7\baselineskip}\begin{center}[15.]\quad \textsc{Gauss} to \textsc{Encke}, Göttingen, 3 March 1817.\end{center}\nopagebreak[4]
\noindent\hspace*{\parindent}\mbox{. . . . . .} You will have received the reduction of the comet observations made here in 1812 from Mr. von \textsc{Lindenau} quite some time ago\textsuperscript{[*)]}. \mbox{. . . . . .} \begingroup\GaussNewcommand{\thefootnote}{[*)}\footnotetext{The communication in question to von \textsc{Lindenau}, apparently by letter, is not extant; the observations (cf. the preceding letter) have not been published.]}\endgroup
\par\Needspace{7\baselineskip}\begin{center}[16.]\quad \textsc{Gauss} to \textsc{Gerling}, Göttingen, 29 May 1818.\end{center}\nopagebreak[4]
\noindent\hspace*{\parindent}From now on, I hope, I will not let a single planetary opposition go unobserved. It was too late for Vesta this time. I hope you already have other good observations. I observed it only once. You might include my result in the comparison, though I put little weight on it, since the circle was still being adjusted at the time; it is as follows:
\begin{center}\begin{tabular}{llrrr}
1818 April 20.\quad $11^{\mathrm h}25^{\mathrm m}\ObsSec{38}4$ M. Z.&AR. $=$&$199^0$&$47'$&$\ObsArc{28}8$\\
&D. $=$&$+5$&20&$17{,}3$.
\end{tabular}\end{center}
\noindent\hspace*{\parindent}
As the circle was slightly off the meridian, you will find that the time of culmination differs a little from the right ascension converted to sidereal time. The circle is now in the meridian to within a couple of tenths of a second of time. In the next few days I will begin the observations for the opposition of Uranus.
\par\Needspace{7\baselineskip}\begin{center}[17.]\quad \textsc{Gauss} to \textsc{Encke}, Göttingen, 1819 Feb. 25.\end{center}\nopagebreak[4]
\noindent\hspace*{\parindent}\mbox{. . . . . .} I am not really satisfied with my observations [of Pallas], because I could not properly illuminate my wires, which were too fine, and only the \textls[120]{three complete ones} can be trusted\textsuperscript{[**)]} \begingroup\GaussNewcommand{\thefootnote}{[**)}\footnotetext{\textsc{Gauss} published the two observations of 31 August and 4 September in Astronomisches Jahrbuch für 1821, Werke VI, p. 416.]}\endgroup \par\Needspace{10\baselineskip}\SourceLeaf{282}\HistoricalHead{277}{R}{VARIOUS OBSERVATIONS IN GÖTTINGEN.}
\begin{center}\fontsize{10}{12}\selectfont\setlength{\tabcolsep}{3pt}
\begin{tabular}{llr l rrr rrr l}
{}[1818]&Aug.&31.&$12^{\mathrm h}25^{\mathrm m}\ObsSec8{7}$&$345^0$&$49'$&$\ObsArc{45}1$&$+2^0$&$23'$&$\ObsArc2{4}$&\\
&Sept.&1.&—&\multicolumn{3}{c}{—}&$+2$&10&$22{,}9$&$\mathord{:}\,\mathord{:}\,\mathord{:}$\\
&&4.&$12\quad6\quad26{,}8$&345&5&$5{,}8$&$+1$&32&$43{,}4$&\\
&&10.&—&\multicolumn{3}{c}{—}&$+0$&14&$9{,}2$&$\mathord{:}$\\
&&12.&—&\multicolumn{3}{c}{—}&$-0$&12&$33{,}3$&$\mathord{:}\,\mathord{:}$\\
&&13.&—&\multicolumn{3}{c}{—}&$-0$&25&$43{,}0$&$\mathord{:}\,\mathord{:}$\\
&&17.&$11\quad5\quad37{,}5$&342&39&$4{,}8$&$-1$&19&$29{,}5$.&
\end{tabular}\end{center}
\par\Needspace{7\baselineskip}\begin{center}[18.]\quad \textsc{Gauss} to \textsc{Olbers}; Göttingen, 9 October 1825.\end{center}\nopagebreak[4]
\begin{center}\small
\rule{.92\textwidth}{.35pt}\\[.2em]
\textsc{Wilhelm Olbers}, Sein Leben und seine Werke, II\textsubscript{2}, Berlin 1909, p. 428.\\[-.2em]
\rule{.92\textwidth}{.35pt}
\end{center}
\noindent\hspace*{\parindent}\mbox{. . . . . .} I tried twice to observe it [the comet 1825 IV] in the meridian, but the observations are not much good. For all its fine appearance to the naked eye now, it looks wretched even at the meridian circle's lowest magnification of 80 times and with the very slightest illumination, which blots it out altogether.

Here are the observations:
\begin{center}\begin{tabular}{lr rrr rrr}
1825 Oct.&4.&$38^0$&$0'$&$50''$&$-14^0$&$6'$&$18''$\\
&6.&34&3&$42$\textsuperscript{[*)]}&$-18$&16&57.
\end{tabular}\end{center}
\begingroup\GaussNewcommand{\thefootnote}{[*)}\footnotetext{This number has been corrected from the next letter, from \textsc{Olbers} to \textsc{Gauss}, dated 12 October; cf. also \textsc{Gauss}'s letter to \textsc{Schumacher} of 21 November.]}\endgroup
\par\Needspace{7\baselineskip}\begin{center}[19.]\quad \textsc{Gauss} to \textsc{Schumacher}, Göttingen, 25 June 1831.\end{center}\nopagebreak[4]
\begin{center}\small
\rule{.92\textwidth}{.35pt}\\[.2em]
Briefwechsel zwischen \textsc{Gauss} und \textsc{Schumacher}, Altona 1860–65, II, p. 264.\\[-.2em]
\rule{.92\textwidth}{.35pt}
\end{center}\nopagebreak[4]
\noindent\hspace*{\parindent}\mbox{. . . . . .} In the recent occultation I could not see the emersion because of clouds. But I observed the immersion very well:

Immersion of $\gamma$ Librae at the dark limb of the moon
\begin{center}1831 June 21.\quad $16^{\mathrm h}8^{\mathrm m}\ObsSec{23}4$\quad sidereal time.\end{center}
\par\Needspace{10\baselineskip}\SourceLeaf{283}\HistoricalHead{278}{L}{PRACTICAL AND SPHERICAL ASTRONOMY. CORRESPONDENCE.}
\begin{center}[20.]\quad \textsc{Gauss} to \textsc{Schumacher}, Göttingen, 27 September 1835.\end{center}\nopagebreak[4]
\begin{center}\small
\rule{.92\textwidth}{.35pt}\\[.2em]
Briefwechsel zwischen \textsc{Gauss} und \textsc{Schumacher}, Altona 1860–65, II, p. 421.\\[-.2em]
\rule{.92\textwidth}{.35pt}
\end{center}\nopagebreak[4]
\noindent\hspace*{\parindent}\mbox{. . . . . .} I observed the comet [1835 III Halley] again for the first time since the moonlight ended:
\begin{center}\small\setlength{\tabcolsep}{2pt}
\begin{tabular}{lrrr l lrrr}
1835 Sept. 21.&$11^{\mathrm h}$&$25^{\mathrm m}$&$26^{\mathrm s}$&M. Z.&Decl[ination] $=$&$30^0$&$33'$&$\ObsArc5{6}$\\
&11&29&25&&R[ight] A[scension] $=$&93&33&$20{,}0$
\end{tabular}\end{center}
\noindent 
without yet allowing for refraction in the reduction.
\par\endgroup

%% ---- begin parts/goettingen_21_283b.tex (inlined; the line after its last line continues the line that input it)
\par\begingroup
\par\Needspace{26\baselineskip}\hypertarget{en-native-283-21}{}
\HistoricalHead{278}{L}{PRACTICAL AND SPHERICAL ASTRONOMY. CORRESPONDENCE.}
\begin{center}[21.]\quad \textsc{Gauss} to \textsc{Olbers}, 11 November 1835.\end{center}\nopagebreak[4]
\begin{center}\small
\rule{.92\textwidth}{.35pt}\\[.2em]
\textsc{Wilhelm Olbers}, Sein Leben und seine Werke, II\textsubscript{2}, Berlin 1909, p. 628.\\[-.2em]
\rule{.92\textwidth}{.35pt}
\end{center}
\noindent\begin{minipage}[t]{.16\textwidth}
\vspace*{7\baselineskip}
\centering%% ---- begin parts/goettingen_21_comet_figure.tex (inlined; the line after its last line continues the line that input it)
\GaussFigure{e-040}{\begin{tikzpicture}[x=.167pt,y=-.167pt,line cap=round,line join=round]
\draw[line width=1.2pt] (0,560)
 .. controls (43,417) and (99,199) .. (161,63)
 .. controls (187,10) and (213,-6) .. (239,1)
 .. controls (295,10) and (329,68) .. (341,150)
 .. controls (353,249) and (345,359) .. (334,458);
\draw[line width=1.25pt] (237.7,132.3) ellipse[x radius=1.9pt,y radius=1.85pt];
\fill (235,89.3) ellipse[x radius=.80pt,y radius=.57pt];
\fill (251.3,88) ellipse[x radius=.66pt,y radius=.58pt];
\fill[rotate around={22:(268,91)}] (268,91) ellipse[x radius=1.03pt,y radius=.53pt];
\fill[rotate around={39:(218,93.3)}] (218,93.3) ellipse[x radius=.89pt,y radius=.66pt];
\fill[rotate around={28:(225.3,101.7)}] (225.3,101.7) ellipse[x radius=.87pt,y radius=.46pt];
\draw[line width=.28pt] (220,96)--(223.7,99.8);
\fill (201.3,102.3) ellipse[x radius=.83pt,y radius=.61pt];
\fill (211.7,105) ellipse[x radius=.43pt,y radius=.42pt];
\fill (244,99.7) ellipse[x radius=.76pt,y radius=.65pt];
\fill[rotate around={24:(259,102.7)}] (259,102.7) ellipse[x radius=1.00pt,y radius=.60pt];
\fill (221,111.7) ellipse[x radius=.59pt,y radius=.58pt];
\fill (236,110.7) ellipse[x radius=.55pt,y radius=.54pt];
\fill (252,114) ellipse[x radius=.82pt,y radius=.70pt];
\fill (190.7,114.3) ellipse[x radius=.80pt,y radius=.57pt];
\fill (205,116) ellipse[x radius=.75pt,y radius=.78pt];
\fill (185,127.7) ellipse[x radius=.91pt,y radius=.77pt];
\fill (200.3,129) ellipse[x radius=.81pt,y radius=.90pt];
\fill (214.7,129) ellipse[x radius=.67pt,y radius=.91pt];
\end{tikzpicture}}

\end{minipage}\hfill
\begin{minipage}[t]{.80\textwidth}
\setlength{\parindent}{1.2em}
\noindent\hspace*{\parindent}\mbox{. . . . . .} I was able to observe the comet [1835 III Halley] only a few times; during the favorable period too I saw it only once, when there was something very striking about its appearance. There was (I think it was on 12 October, but at the moment I am writing only from memory) a very bright and \textls[120]{very} small nucleus, which had a fan-shaped outgrowth toward the vertex of the parabolic tail, though not exactly in that direction but a little off to one side, rather like a circular sector of $120^0$, much brighter than the material of the tail but much fainter than the nucleus, and rather \textls[120]{reddish yellow}, while the nucleus was whitish yellow. Unfortunately I watched this for only a few minutes, as the weather stayed unfavorable and thwarted my plan to pay especially close attention to it on later evenings. So I have no idea what to make of it. Dr. \textsc{Goldschmidt} and my daughter saw it exactly as I did. The great brightness of the nucleus gave me hope of seeing the comet in \textls[120]{daylight}; I watched for it several times in the meridian, but always in vain, though the air was a little hazy each time as well.
\end{minipage}
\par\endgroup

%% ---- begin parts/goettingen_22_26_284_286.tex (inlined; the line after its last line continues the line that input it)
\par\begingroup
\providecommand{\ObsSec}[2]{#1\mathord{\overset{\mathrm{s}}{,}}#2}
\providecommand{\ObsArc}[2]{#1\mathord{\overset{\prime\prime}{,}}#2}
\providecommand{\ObsJupiter}{\mathord{\tikz[baseline=-.1ex,x=1em,y=1em,line width=.045em]{
  \draw (.02,.48) .. controls (.04,.70) and (.33,.69) .. (.31,.46) .. controls (.29,.29) and (.14,.19) .. (.02,.13)--(.49,.13);
  \draw (.37,.64)--(.37,-.06);}}}
\providecommand{\ObsVesta}{\mathord{\tikz[baseline=-.1ex,x=1em,y=1em,line width=.045em]{
  \draw (.04,.02) rectangle (.40,.38);
  \draw (.22,.38)--(.22,.48) (.12,.63)--(.22,.48)--(.32,.63);}}}

\par\Needspace{13\baselineskip}\SourceLeaf{284}\HistoricalHead{279}{R}{VARIOUS OBSERVATIONS IN GÖTTINGEN.}
\noindent [22.]
\begin{center}\small
\rule{.78\textwidth}{.35pt}\\[.2em]
Astronomische Nachrichten, Volume XV, No. 345, p. 167.\\[-.2em]
\rule{.78\textwidth}{.35pt}
\end{center}\nopagebreak[4]
\noindent\hspace*{\parindent}\{Occultation at Göttingen\textsuperscript{[*)]}\begingroup\GaussNewcommand{\thefootnote}{[*)}\footnotetext{Cf. the letter to \textsc{Schumacher} of 22 December 1837.]}\endgroup. — Court Councillor \textsc{Gauss} has sent me the following observation he made of the occultation of the star $57\,\delta$ Arietis:
\begin{center}\begin{tabular}{llrrrl}
1837 December 9.&Immersion&$5^{\mathrm h}$&$2^{\mathrm m}$&$\ObsSec{57}0$&M. Z.\\
&Emersion&5&20&$13{,}0$.&
\end{tabular}\end{center}
\noindent\hspace*{\parindent}
He considers the immersion very good and the emersion unreliable.\}
\begin{center}\small
\rule{.78\textwidth}{.35pt}\\[.2em]
Astronomische Nachrichten, Volume XXI, No. 494, p. 221.\\[-.2em]
\rule{.78\textwidth}{.35pt}
\end{center}\nopagebreak[4]
\begin{center}[23.]\quad (\textsc{Gauss} to \textsc{Schumacher}) Göttingen 1844 January 2.\end{center}\nopagebreak[4]
\noindent\hspace*{\parindent}I first saw the comet [1843 III] on 1 December and observed it with the ring micrometer on several of the following evenings; but I have not yet reduced the observations, since I have yet to determine the diameters of the micrometer rings accurately. I can report only the last observation, from 13 December, because the uncertainty that remains in those diameters has less effect on the determination of declination. For comparison I used a star of 9th magnitude from \textsc{Bessel}'s zone 47, whose apparent position for that evening Dr. \textsc{Goldschmidt} calculated to be
\begin{center}$78^0\,38'\,51''\,6\qquad+3^0\,40'\,12''\,2$\end{center}
\noindent 
The comet follows
\begin{center}at $9^{\mathrm h}43^{\mathrm m}13^{\mathrm s}\,7$ m. Z. by $\ObsSec{25}{86}$,\end{center}
\noindent so
\begin{center}AR $=78^0\,45'\,19''\,5$\end{center}
\noindent and was
\begin{center}at $9^{\mathrm h}35^{\mathrm m}50^{\mathrm s}\,9$ m. Z. farther south by $0'\,47''\,5$,\end{center}
\noindent so
\begin{center}Decl. $=+3^0\,39'\,24''\,7$\textsuperscript{[**)]}.\begingroup\GaussNewcommand{\thefootnote}{[**)}\footnotetext{For the more precise reduction of this observation see Astron. Nachr., vol. XXI, p. 238 (Werke VI, p. 465), but the reprint in Werke VI contains a misprint (1842 instead of 1843).]}\endgroup\end{center}
\par\Needspace{10\baselineskip}\SourceLeaf{285}\HistoricalHead{280}{L}{PRACTICAL AND SPHERICAL ASTRONOMY. CORRESPONDENCE.}
\begin{center}\small
\rule{.96\textwidth}{.35pt}\\[.2em]
Briefwechsel zwischen \textsc{Gauss} und \textsc{Schumacher}, Altona 1860–65, IV. p. 208, V. pp. 228, 247.\\[-.2em]
\rule{.96\textwidth}{.35pt}
\end{center}\nopagebreak[4]
\begin{center}[24.]\quad \textsc{Gauss} to \textsc{Schumacher}, Göttingen, 10 January 1844.\end{center}\nopagebreak[4]
\noindent\hspace*{\parindent}It was not until yesterday evening \mbox{. . . . .} that I saw the comet [1843 III] again, after nearly four full weeks of unbroken cloud. Even yesterday evening, though, that part of the sky was only occasionally visible between the clouds. I could make just one comparison with a star of 9th magnitude that followed about 8 minutes south of the comet. The transit was useless for declination: the right ascension came out at
\begin{center}1844 Jan. 9.\quad $8^{\mathrm h}57^{\mathrm m}19^{\mathrm s}$\quad AR. $=77^0\,5'\,\ObsArc{30}8$\end{center}
\noindent about $1\frac12$ minutes more than the elements give. After a full month since the last observations on which the elements are based, that is all one can expect. In declination too the elements will be off by at most a couple of minutes. The comet was \textls[120]{very} faint, perhaps in part because of the poor state of the air. \mbox{. . . . . .}
\par\Needspace{7\baselineskip}\begin{center}[25.]\quad \textsc{Gauss} to \textsc{Schumacher}, Göttingen, 4 November 1846.\end{center}\nopagebreak[4]
\noindent\hspace*{\parindent}I am sending you \mbox{. . . . .} another meridian observation of the trans-Uranian planet:
\begin{center}\begin{tabular}{llrrr}
1846 Nov. 3.\quad $7^{\mathrm h}0^{\mathrm m}\ObsSec{50}7$ M. Z.&G. A. $=$&$327^0$&$50'$&$\ObsArc3{5}$\\
&Declination $=$&$-13$&34&$13{,}1$.
\end{tabular}\end{center}
\noindent\hspace*{\parindent}
The observations still agree well with a circular orbit (radius $=29{,}932$); but nothing can yet be inferred from that about how small the ellipticity is.
\par\Needspace{7\baselineskip}\begin{center}[26.]\quad \textsc{Gauss} to \textsc{Schumacher}, Göttingen, 1 December 1846.\end{center}\nopagebreak[4]
\noindent\hspace*{\parindent}Here is \mbox{. . . . .} one more meridian observation of the new planet [Neptune], though it will probably not be quite as good as the earlier ones, since the planet was hard to see in the somewhat hazy air.
\begin{center}\begin{tabular}{llrrr}
1846 Nov. 30.\quad $5^{\mathrm h}15^{\mathrm m}\ObsSec{20}6$&G. A. $=$&$327^0$&$59'$&$\ObsArc8{7}$\\
&Declination $=$&$-13$&30&$52{,}4$.
\end{tabular}\end{center}
\par\Needspace{10\baselineskip}\SourceLeaf{286}\HistoricalHead{281}{R}{VARIOUS OBSERVATIONS IN GÖTTINGEN.}
\begin{center}\textbf{REMARKS.}\end{center}\nopagebreak[4]
\begingroup\small
\noindent\hspace*{\parindent}The \textit{observatory's journal} in the posthumous papers comprises two volumes and covers the periods from 3 November 1808 to 8 October 1818 and from 30 October 1820 to 15 April 1822, though with interruptions. It records the observations made at the observatory in Göttingen, fairly regularly at first and later more sporadically, often along with their reduction. The early observations were made chiefly by \textsc{Harding}, especially at the mural quadrant; the later ones chiefly by \textsc{Gauss}, with some also by \textsc{Gauss}'s students and guests. Only some of these have been reduced and published. Nos. 1–12 reproduce those as yet unpublished observations by \textsc{Gauss} from the \textit{journal} whose reduction could be taken from the book.

The entries are printed in their original form to give a sense of the character of the \textit{journal}. The following were left out: an observation of Ceres on 10 August 1809, an eclipse of Jupiter's first moon on 5 February 1810, an observation of the comet 1811 I, an occultation of a star in Taurus on 16 December 1812, and several others, especially at the mural quadrant, because the reductions were missing or incomplete. Cf. the paper on \textsc{Gauss}'s astronomical work, Werke XI\textsubscript{2}.

Notes 13–26 concern observations not previously printed in the Werke, especially ones from the correspondence that \textsc{Gauss} did not publish himself.
\nopagebreak[4]\begin{flushright}\textsc{Brendel}.\end{flushright}
\endgroup
\nopagebreak[4]\begin{center}\rule{.24\textwidth}{.35pt}\end{center}
\par\endgroup

%% ---- begin parts/reichenbach_287_289.tex (inlined; the line after its last line continues the line that input it)
\par\begingroup
\providecommand{\ObsSec}[2]{#1\mathord{\overset{\mathrm{s}}{,}}#2}
\providecommand{\ObsArc}[2]{#1\mathord{\overset{\prime\prime}{,}}#2}
\providecommand{\ObsJupiter}{\mathord{\tikz[baseline=-.1ex,x=1em,y=1em,line width=.045em]{
  \draw (.02,.48) .. controls (.04,.70) and (.33,.69) .. (.31,.46) .. controls (.29,.29) and (.14,.19) .. (.02,.13)--(.49,.13);
  \draw (.37,.64)--(.37,-.06);}}}
\providecommand{\ObsVesta}{\mathord{\tikz[baseline=-.1ex,x=1em,y=1em,line width=.045em]{
  \draw (.04,.02) rectangle (.40,.38);
  \draw (.22,.38)--(.22,.48) (.12,.63)--(.22,.48)--(.32,.63);}}}

\providecommand{\ReichenbachGreek}{}
\GaussNewcommand{\ReichenbachBeta}{\text{\ReichenbachGreek ϐ}}
\par\Needspace{13\baselineskip}\SourceLeaf{287}\NoSourceHead
\begin{center}\large
OBSERVATIONS WITH\\
A 12-INCH REICHENBACH\\
CIRCLE FOR DETERMINING THE ALTITUDE OF THE POLE\\
OF THE [OLD] GÖTTINGEN OBSERVATORY.
\end{center}\nopagebreak[4]
\begin{center}\small
\rule{.78\textwidth}{.35pt}\\[.2em]
Monatliche Correspondenz, Volume XXVII, pp. 481–484, 1813 May.\\[-.2em]
\rule{.78\textwidth}{.35pt}
\end{center}
\begin{center}\textls[120]{From a letter of Mr. Prof. \textsc{Gauss}.}\quad Göttingen, 18 May 1813.\end{center}\nopagebreak[4]
\noindent\hspace*{\parindent}You know, my dearest friend, what unforeseen obstacles kept us until the middle of March from beginning astronomical observations with the splendid \textsc{Reichenbach} circle that our observatory received toward the end of last year. I now have the pleasure of sharing with you the first fruits of my observations, which are meant to determine the altitude of the pole at the observatory. On the south side of the meridian, where I have not yet been able to set up the circle as firmly as it is now set up for the north side, no observations have yet been made.
\par\Needspace{16\baselineskip}\begin{center}
Zenith distances of the pole star at the lower culmination.
\par\nobreak\smallskip
\begingroup\fontsize{9.5}{12}\selectfont\setlength{\tabcolsep}{4pt}\GaussNewcommand{\arraystretch}{1.25}
\begin{tabular}{r|c|c|c|c|c}
\hline\hline
1813&\begin{tabular}{@{}c@{}}Apparent zenith distance\\at the lower culmin.\end{tabular}&\begin{tabular}{@{}c@{}}No. of\\obs.\end{tabular}&Barometer&\begin{tabular}{@{}c@{}}Thermo-\\meter\end{tabular}&\begin{tabular}{@{}c@{}}Re-\\fraction\end{tabular}\\
\hline\hline
March 20.&$40^0\,8'\,\ObsArc{35}{64}$&10&$27\,\mathrm Z\quad8\mathord{\overset{\mathrm l}{,}}9$&$+2\mathord{\overset{0}{,}}5$&$\ObsArc{49}{84}$\\
22.&$35{,}14$&18&$27\qquad8{,}3$&$+1{,}25$&$50{,}05$\\
26.&$33{,}67$&18&$28\qquad1{,}2$&$+0{,}5$&$51{,}01$\\
31.&$38{,}60$&18&$27\qquad5{,}7$&$+5{,}5$&$48{,}70$\\
April 3.&$38{,}05$&18&$27\qquad7{,}8$&$+1{,}75$&$49{,}86$\\
7.&$41{,}05$&32&$27\qquad10{,}3$&$+5{,}5$&$49{,}39$\\
8.&$39{,}94$&22&$27\qquad9{,}9$&$+8{,}25$&$48{,}65$
\end{tabular}\endgroup
\end{center}
\par\Needspace{4\baselineskip}\SourceLeaf{288}\HistoricalHead{283}{R}{OBSERVATIONS WITH A 12-INCH REICHENBACH CIRCLE.}
\noindent Hence:
\begin{center}\begingroup\fontsize{9.5}{12}\selectfont\setlength{\tabcolsep}{4pt}\GaussNewcommand{\arraystretch}{1.25}
\begin{tabular}{r|c|c|c}
\hline\hline
1813&\begin{tabular}{@{}c@{}}True zenith distance\\of the pole star\end{tabular}&\begin{tabular}{@{}c@{}}Apparent\textsuperscript{[*)]}\\polar distance\end{tabular}&Altitude of the pole\textsuperscript{[*)]}\\
\hline\hline
March 20.&$40^0\,9'\,\ObsArc{25}{48}$&$1^0\,41'\,\ObsArc{20}{34}\;(\ObsArc{19}{63})$&$51^0\,31'\,\ObsArc{54}{86}\;(\ObsArc{54}{15})$\\
22.&$25{,}19$&$20{,}92\;(20{,}24)$&$55{,}73\;(55{,}05)$\\
26.&$24{,}68$&$22{,}09\;(21{,}48)$&$57{,}41\;(56{,}80)$\\
31.&$27{,}33$&$23{,}58\;(23{,}02)$&$56{,}25\;(55{,}69)$\\
April 3.&$27{,}91$&$24{,}46\;(23{,}93)$&$56{,}55\;(56{,}02)$\\
7.&$30{,}44$&$25{,}64\;(25{,}16)$&$55{,}20\;(54{,}72)$\\
8.&$28{,}59$&$25{,}92\;(25{,}46)$&$57{,}33\;(56{,}87)$\\
\multicolumn{3}{l}{Mean of 136 observations}&$51^0\,31'\,\ObsArc{56}{20}\;(\ObsArc{55}{64})$.
\end{tabular}\endgroup\begingroup\GaussNewcommand{\thefootnote}{[*)}\footnotetext{The numbers in brackets were entered by hand by \textsc{Gauss} in his own copy.]}\endgroup
\end{center}
\noindent\hspace*{\parindent}
The calculation for these observations is based on the polar distance of $\alpha$ in Ursa Minor for the beginning of 1812
\[=1^0\,41'\,\ObsArc{41}{74}\]
\noindent 
\textsuperscript{**)}\begingroup\GaussNewcommand{\thefootnote}{**)}\footnotetext{As I had taken it from a combination of Mr. von \textsc{Zach}'s latest figure for 1810 and the determinations by \textsc{Méchain} and \textsc{Delambre}.}\endgroup. With the new \textsc{Troughton} circle at Greenwich, Mr. \textsc{Pond} found it to be, for the same epoch,
\begin{center}\begin{tabular}{ll}
from summer observations&$=1^0\,41'\,\ObsArc{41}{60}$\\
from winter observations&$=1\quad41\quad41{,}00$
\end{tabular}\end{center}
\noindent 
the Paris astronomers, using the three-foot \textsc{Reichenbach} circle, found
\[1^0\,41'\,\ObsArc{41}{19}.\]
\noindent\hspace*{\parindent}
Finally, the results Mr. von \textsc{Zach} calculated from \textsc{Oriani}'s observations and published in Mon. Corresp., vol. XXVII, p. 110, imply a decrease in the polar distance of $\ObsArc{0}{77}$ from von \textsc{Zach}'s own determination, hence for $1812=1^0\,41'\,\ObsArc{40}{97}$. The mean of the determinations by von \textsc{Zach}, \textsc{Pond}, \textsc{Oriani}, and the French astronomers would therefore be
\[1^0\,41'\,\ObsArc{41}{30},\]
\noindent 
in exact agreement with the mean of \textsc{Pond}'s results, so that the altitude of the pole above would have to be reduced by $\ObsArc{0}{44}$. The reduction to the center of the observatory amounts to a further $-\ObsArc{0}{16}$; so we have the altitude of the pole at the Göttingen \HistoricalFoot{}{$36^{*}$}\HistoricalHead{284}{L}{PRACTICAL AND SPHERICAL ASTRONOMY. PUBLICATIONS AND CORRESPONDENCE.}\SourceLeaf{289}Observatory $=51^0\,31'\,\ObsArc{56}{04}$ or $=51^0\,31'\,\ObsArc{55}{60}$ $(51^0\,31'\,\ObsArc{55}{48})$, depending on whether we take for the declination of the Pole Star Mr. von \textsc{Zach}'s determination alone or the mean from four astronomers. \textsc{Mayer}'s determination of this altitude of the pole would thus be too small by only $2''$ or $\ObsArc{1}{6}$.

I have not included the observations from three other evenings in this series, because these were my \textls[120]{very first} trials; they too agree beautifully, though, and here they are:
\begin{center}\begingroup\small\setlength{\tabcolsep}{3pt}
\begin{tabular}{rrrlr}
1813&March&14.&Four zenith distances of the pole star \textls[120]{outside}&\\
&&&\quad the culmination give altitude of the pole\quad\mbox{. . . . . .}&$51^0\,31'\,\ObsArc{56}{57}$\\[.3em]
»&»&15.&Zenith distance of $\ReichenbachBeta$ Cephei at the lower&\\
&&&\quad culmination 4 observations.\,\mbox{. . . . . . .}&$56{,}14$\\[.3em]
»&»&17.&Zenith distance of $\ReichenbachBeta$ Cephei at the lower&\\
&&&\quad culmination 6 observations.\,\mbox{. . . . . . .}&$54{,}77$\\[-.4em]
\multicolumn{5}{r}{\rule{1.35in}{.35pt}}\\[-.2em]
\multicolumn{4}{r}{Mean of 14 observations}&$51^0\,31'\,\ObsArc{55}{68}$.
\end{tabular}\endgroup\end{center}
\noindent\hspace*{\parindent}
The observations of the 14th were made at hour angles at which the declination had little effect on the calculation; I will explain the method of calculation in more detail on another occasion. The Pole Star is so well determined a point in the sky that one can use it at any hour to determine latitude with the same precision; indeed, I think that as far as \textls[120]{observing} goes, it would actually be better always to observe it at a considerable distance from the meridian. As is well known, the observer and the person setting the level always get a little in each other's way, and more so when the object being observed is at a constant or nearly constant altitude. When the altitude is rising or falling, on the other hand, once the level is right, the observer can get the \textls[120]{most precise} bisection by \textls[120]{waiting}. Observations at culmination have only the advantage of a shorter, simpler calculation and of being independent of the star's right ascension, but that is so well determined that the error arising from it may be taken as $0$; moreover, one can avoid that error by making two \textls[120]{Sets} of observations at roughly equal intervals before and after culmination. But more about that another time. The declination of $\ReichenbachBeta$ Cephei is taken from \textsc{Piazzi}.
\nopagebreak[4]\begin{center}\rule{.31\textwidth}{.35pt}\end{center}
\par\endgroup

%% ---- begin parts/kreismikrometer_first_290_291.tex (inlined; the line after its last line continues the line that input it)
\par\begingroup
\par\Needspace{13\baselineskip}\SourceLeaf{290}\NoSourceHead
\begin{center}\Large ON THE RING MICROMETER.\par\bigskip\large\textls[120]{CORRESPONDENCE.}\end{center}
\begin{center}\small
\rule{\textwidth}{.35pt}\\[.2em]
[\textsc{Wilhelm Olbers}, Sein Leben und seine Werke, II\textsubscript{1}, Berlin 1900, pp. 402. 409 and II\textsubscript{2}, Berlin 1909, p. 69.]\\[-.2em]
\rule{\textwidth}{.35pt}
\end{center}
\par\Needspace{7\baselineskip}\begin{center}\textsc{Gauss} to \textsc{Olbers}, Göttingen, 5 January 1808.\end{center}\nopagebreak[4]
\noindent\mbox{. . . . . . . . . . . . . . .}\par
\noindent\hspace*{\parindent}My method of reducing ring micrometer observations to allow for refraction is based on the fact that in the circular field of view one sees a patch of sky that can be taken as elliptical: the major axis of this ellipse lies in the vertical circle; this assumption departs from the truth by an imperceptible amount. Let
\begin{center}\begin{tabular}{rl}
$2r$&be the true radius of the field of view,\\
$2kr$&the major (vertical) axis of the ellipse,\\
$2hr$&the minor (horizontal) axis of the ellipse,
\end{tabular}\end{center}
\noindent 
then $h$, $k$ will be factors that depend on altitude and are slightly greater than $1$. If we take the true zenith distance of the star appearing at the center of the telescope to be $=z$ and the apparent one to be $=z'=z-\rho$, then we have (to a sufficient approximation)
\[
k=\frac{dz}{dz'}=\frac{1}{1-\dfrac{d\rho}{dz}},\qquad h=\frac{\sin z}{\sin z'}\mathpunct{\cdot}.
\]
\noindent\hspace*{\parindent}
If we now set $\surd\bigl(1-\frac{hh}{kk}\bigr)=\lambda$ (where $\lambda$ will be the eccentricity of the ellipse), we have the following formulas:
\begin{center}\begingroup\small\setlength{\tabcolsep}{3pt}
\begin{tabular}{@{}lr@{}}
Times of ingress and egress (in seconds)\quad\mbox{. . . . . . . . . . . . .}&$t,t'$\\
\multicolumn{2}{@{}l@{}}{Time at which the $\ast$ and the center of the telescope have the same hour-}\\
\quad angle\quad\mbox{. . . . . . . . . . . . . . . . . . . . . . . . . .}&$\Theta$\\
Declination of the cen[te]r\quad\mbox{. . . . . . . . . . . . . . . . . . . . . .}&$D$\\
\quad »\quad »\quad star\,\mbox{. . . . . . . . . . . . . . . . . . . . . . . .}&$\delta$\\
Position angle (positive westward)\,\mbox{. . . . . . . . . . . . . . . . . . . . .}&$p$
\end{tabular}\endgroup\end{center}
\[\frac{2rh}{15}=R.\]
\par\Needspace{4\baselineskip}\SourceLeaf{291}\HistoricalHead{286}{L}{PRACTICAL AND SPHERICAL ASTRONOMY. CORRESPONDENCE.}
\noindent\hspace*{\parindent} Set
\[\mathrm{I.}\quad\frac{(t'-t)\cos\delta}{R}\surd(1-\lambda\lambda\sin p^2)=\cos\psi;\]
\noindent 
then
\begingroup\small
\[\mathrm{II.}\quad\delta=D\pm kr\sin\psi\surd(1-\lambda\lambda\sin p^2)=D\pm\frac{k}{h}\cdot hr\sin\psi\surd(1-\lambda\lambda\sin p^2)\]
\[\mathrm{III.}\quad\Theta=\tfrac12(t+t')+\frac{\delta-D}{15\cos\delta}\cdot\frac{\lambda\lambda\sin p\cos p}{1-\lambda\lambda\sin p^2}\mathpunct{\cdot}.\]
\endgroup
\noindent 
We can take $h$ as constant for all altitudes; I find
\[\begin{array}{rclll}
\log h&=&0{,}00012&\text{from }z=0^0&\text{to }82^0\\
\log h&=&0{,}00011&\text{from }z=83^0&\text{to }85^0\\
\log h&=&0{,}00010&\text{for }z=86^0&\\
\log h&=&0{,}00009&\text{for }z=87^0.&
\end{array}\]
\noindent 
So the only table needed is one for $\frac{k}{h}$ and $\lambda$; here is one, calculated in haste:
\begin{center}\begingroup\fontsize{9.5}{12}\selectfont\setlength{\tabcolsep}{3pt}\GaussNewcommand{\arraystretch}{1.13}
\begin{tabular}{r|r|r||r|r|r||r|r|r||r|r|r}
\hline\hline
$z$&$\log\frac{k}{h}$&$\log\lambda$&$z$&$\log\frac{k}{h}$&$\log\lambda$&$z$&$\log\frac{k}{h}$&$\log\lambda$&$z$&$\log\frac{k}{h}$&$\log\lambda$\\[.2em]
\hline\hline
$0^0$&$0{,}00000$&$-\infty$&$22^0$&$0{,}00002$&$7{,}982$&$44^0$&$0{,}00011$&$8{,}360$&$66^0$&$0{,}00061$&$8{,}723$\\
1&&$6{,}618$&23&2&$8{,}003$&45&12&375&67&67&743\\
2&&$6{,}919$&24&2&024&46&13&390&68&73&764\\
3&&$7{,}095$&25&3&044&47&14&405&69&81&786\\
4&&220&26&3&064&48&15&420&70&$0{,}00090$&808\\
5&&317&27&3&083&49&16&435&71&$0{,}00100$&832\\
6&&397&28&3&101&50&17&451&72&112&856\\
7&&463&29&4&119&51&19&466&73&126&882\\
8&&523&30&4&137&52&20&481&74&143&908\\
9&&575&31&4&154&53&21&497&75&162&936\\
10&&622&32&5&171&54&23&513&76&186&966\\
11&$0{,}00000$&664&33&5&188&55&25&529&77&215&$8{,}997$\\
12&$0{,}00001$&703&34&6&204&56&27&545&78&251&$9{,}030$\\
13&&739&35&6&220&57&29&561&79&295&065\\
14&&772&36&6&236&58&31&578&80&353&104\\
15&&804&37&7&252&59&34&595&81&425&144\\
16&&833&38&7&268&60&36&612&82&519&187\\
17&&861&39&8&283&61&39&629&83&651&235\\
18&&887&40&9&299&62&43&647&84&$0{,}00836$&288\\
19&$0{,}00001$&912&41&$0{,}00009$&314&63&47&665&85&$0{,}01081$&$9{,}343$\\
20&$0{,}00002$&937&42&$0{,}00010$&329&64&51&684&&&\\
21&$0{,}00002$&$7{,}960$&43&$0{,}00011$&$8{,}345$&65&$0{,}00055$&$8{,}703$&&&
\end{tabular}\endgroup\end{center}
\par\endgroup

%% ---- begin parts/kreismikrometer_remaining_292_294.tex (inlined; the line after its last line continues the line that input it)
\par\begingroup
\providecommand{\ObsSec}[2]{#1\mathord{\overset{\mathrm{s}}{,}}#2}
\providecommand{\ObsArc}[2]{#1\mathord{\overset{\prime\prime}{,}}#2}
\providecommand{\ObsJupiter}{\mathord{\tikz[baseline=-.1ex,x=1em,y=1em,line width=.045em]{
  \draw (.02,.48) .. controls (.04,.70) and (.33,.69) .. (.31,.46) .. controls (.29,.29) and (.14,.19) .. (.02,.13)--(.49,.13);
  \draw (.37,.64)--(.37,-.06);}}}
\providecommand{\ObsVesta}{\mathord{\tikz[baseline=-.1ex,x=1em,y=1em,line width=.045em]{
  \draw (.04,.02) rectangle (.40,.38);
  \draw (.22,.38)--(.22,.48) (.12,.63)--(.22,.48)--(.32,.63);}}}

\par\Needspace{10\baselineskip}\SourceLeaf{292}\HistoricalHead{287}{R}{ON THE RING MICROMETER.}
\begin{center}\textsc{Gauss} to \textsc{Olbers}, Göttingen, 11 February 1808.\end{center}\nopagebreak[4]
\noindent\mbox{. . . . . . . . . . . . . . .}\par
\noindent\hspace*{\parindent}I do not know \textsc{Bessel}'s method\textsuperscript{[*)]}\begingroup\GaussNewcommand{\thefootnote}{[*)}\footnotetext{Monatl. Corresp, vol. XVII, March 1808 ]}\endgroup{} of reducing ring micrometer observations to allow for refraction, so I can make [no comparison] between his method and mine as to precision. Mine rests on two assumptions that are only approximately true: [1.] that refraction makes the circular field of view elliptical (if you will allow me the \textls[120]{phrase}); 2. that the ratio of the dimensions of the ellipse to those of the circle does not depend on the size of the field of view. One can dispense with the latter assumption by constructing a separate table for one's own telescope like mine, which strictly applies to an infinitely small field; but for a field of view that is not too large, the difference will be $=0$. I mean to look into the inaccuracy of the first assumption before long, but I doubt that it can have even as much effect, except perhaps at very low altitudes, as the usual treatment of ring micrometer observations does when we allow ourselves to take the parallel in the field of view as a straight line.\quad\mbox{. . . . . .}
\par\Needspace{7\baselineskip}\begin{center}\textsc{Gauss} to \textsc{Olbers}, Göttingen, 13 February 1821.\end{center}\nopagebreak[4]
\noindent\mbox{. . . . . . . . . . . . . . .}\par
\begingroup\raggedright \noindent\hspace*{\parindent}Allow me one more word about calculating ring micrometer observations on the principle of the calculus of probabilities. If $\dfrac{15\,\mathrm{mora}.\cos\delta}{2\,\mathrm{rad.}}=\cos\varphi$ for the star and $\varphi'$ denotes the corresponding angle for the comet, then the difference in declination $=r\sin\varphi\mp r\sin\varphi'$. The weight to be assigned to the difference in right ascension is then $\dfrac{2}{\dfrac{1}{\cos\varphi^2}+\dfrac{1}{\cos\varphi^{\prime 2}}}$ and the weight of the determination of declination is $\dfrac{2}{\dfrac{1}{\sin\varphi^2}+\dfrac{1}{\sin\varphi^{\prime 2}}}$.\par\endgroup

Of course, this allows only for the error of the eye and assumes that the $\ast$ and the comet are equally easy to observe. (The difference could easily be taken into account if we had numbers for it.) \HistoricalHead{288}{L}{PRACTICAL AND SPHERICAL ASTRONOMY. CORRESPONDENCE.}\SourceLeaf{293}The field of view is also taken to be known exactly. But even without allowing for these circumstances, it will still be much more accurate to calculate the observations using those weights than to treat all the results as equally accurate. I have done this with the comet observations. The calculation is extremely simple if one uses my little logarithm tables; for the first formula I enter column $A$ with the difference of the logarithms of $\cos\varphi^2$ and $\cos\varphi^{\prime 2}$ and always subtract $B$ from whichever logarithm is \textls[120]{smaller}, that of $2\cos\varphi^2$ or that of $2\cos\varphi^{\prime 2}$. Similarly for the other formula. On 10 February, for example, my individual results were\textsuperscript{[*)]}\begingroup\GaussNewcommand{\thefootnote}{[*)}\footnotetext{Beobachtungen des Kometen 1821, Berl. Astron. Jahrbuch für 1825, Werke VI, p. 439.]}\endgroup
\begin{center}\GaussNewcommand{\arraystretch}{1.15}\begin{tabular}{rlr|rlr}
\hline\hline
\multicolumn{3}{c|}{for Decl.-difference}&\multicolumn{3}{c}{for $AR$}\\
\hline\hline
$\ObsArc{135}{5}$&Weight&$0{,}666$&$\ObsArc{47}{25}$&Weight&$0{,}294$\\
$126{,}0$&»&$0{,}889$&$52{,}05$&»&$0{,}001$\\
$140{,}7$&»&$0{,}138$&$47{,}95$&»&$1{,}000$\\
$149{,}9$&»&$0{,}614$&$47{,}90$&»&$0{,}812$\\
$134{,}1$&»&$0{,}719$&$48{,}00$&»&$0{,}240$\\
&&&$48{,}25$&»&$1{,}000$\\
&&&$47{,}55$&»&$1{,}000$\\
&&&$48{,}25$&»&$0{,}116$
\end{tabular}\end{center}
\noindent\hspace*{\parindent}
So the weights are \textls[120]{very} unequal. For declination, the transits that took place very near the center must be discarded altogether, but none of the $AR$ need be excluded.

The weight of an $AR$ that is central for both $\ast$ and comet is taken here as the unit, as is the weight of a determination of declination in which $\ast$ and comet graze the very edge.
\par\Needspace{7\baselineskip}\begin{center}REMARKS.\end{center}\nopagebreak[4]
\begingroup\small
\noindent\hspace*{\parindent}On the letter of 5 January 1808. — If we assume that the ring micrometer cuts an ellipse out of the celestial sphere and that the ellipse can be taken as plane, we need to relate the length of the chord traced by the star to its distance from the center of the ellipse. Denote the former by $\mu$ and the latter by $d$, take a rectangular coordinate system along the two axes $a$ and $b$ of the ellipse, and call the angle at which the chord cuts the $x$-axis $\alpha$. \HistoricalHead{289}{R}{ON THE RING MICROMETER. REMARKS.}\SourceLeaf{294}Then the equations of the ellipse and the chord are
\[x^2(1-\lambda^2)+y^2=b^2,\qquad y\cos\alpha=x\sin\alpha+d,\]
\noindent 
so their points of intersection, corresponding to the ingress and egress of the star, are given by
\[x(1-\lambda^2\cos\alpha^2)=-d\sin\alpha\pm\surd\bigl\{(1-\lambda^2)(a^2(1-\lambda^2\cos\alpha^2)-d^2)\bigr\},\]
\noindent 
and for the length of the chord this gives
\[\frac14\mu^2=\frac14\left(\frac{x_2-x_1}{\cos\alpha}\right)^2=\frac{(1-\lambda^2)(a^2(1-\lambda^2\cos\alpha^2)-d^2)}{(1-\lambda^2\cos\alpha^2)^2}.\]
\noindent\hspace*{\parindent}
If we introduce the angle $\psi$ by setting
\[d^2=a^2\sin\psi^2(1-\lambda^2\cos\alpha^2),\]
\noindent 
we get
\[\frac14\mu^2=\frac{a^2(1-\lambda^2)\cos\psi^2}{1-\lambda^2\cos\alpha^2}.\]
\noindent\hspace*{\parindent}
Since
\[d=\delta-D,\qquad\mu=(t'-t)\cos\delta,\qquad p=90^0-\alpha,\]
\noindent 
\textsc{Gauss}'s two equations I and II follow from the two preceding ones. Further, for the abscissa of the midpoint of the chord we have
\[\frac12(x_2+x_1)=-\frac{d\sin\alpha}{1-\lambda^2\cos\alpha^2}.\]
\noindent 
The abscissa of the foot of the perpendicular from the center to the chord is
\[-d\sin\alpha.\]
\noindent 
The distance between the two is thus $=\dfrac{d\lambda^2\sin\alpha\cos\alpha}{1-\lambda^2\cos\alpha^2}$, in agreement with \textsc{Gauss}'s equation III.

At the time, the edge of the field of view served as the ring micrometer.

On the letter of 13 February 1821. — If $\varphi$ is the angle between the parallel and the radius of the field of view drawn to the point of ingress, then the duration of ingress, and with it the mean error in the time of ingress, is $=\dfrac{1}{\cos\varphi}$ when that error for perpendicular ingress is set $=1$. On this basis the mean square error of the difference in right ascension between star and object is $=\dfrac{1}{\cos\varphi^2}+\dfrac{1}{\cos\varphi^{\prime 2}}$, so the weight is as in the letter above. The weight of the determination of declination follows in the same way. The declination—the factor $\cos\delta$—has not been taken into account here.

By ``mora'' \textsc{Gauss} means the transit duration $t'-t$.
\nopagebreak[4]\begin{flushright}\textsc{Brendel}.\end{flushright}
\nopagebreak[4]\begin{center}\rule{.31\textwidth}{.35pt}\end{center}
\par\endgroup\endgroup

%% ---- begin parts/heliometer_295_298.tex (inlined; the line after its last line continues the line that input it)
\par\begingroup
\providecommand{\HeliometerGreek}{}
%%ITEM goettingen_symbols_8
\providecommand{\ObsSec}[2]{#1\mathord{\overset{\mathrm{s}}{,}}#2}
\providecommand{\ObsArc}[2]{#1\mathord{\overset{\prime\prime}{,}}#2}
\providecommand{\ObsJupiter}{\mathord{\tikz[baseline=-.1ex,x=1em,y=1em,line width=.045em]{
  \draw (.02,.48) .. controls (.04,.70) and (.33,.69) .. (.31,.46) .. controls (.29,.29) and (.14,.19) .. (.02,.13)--(.49,.13);
  \draw (.37,.64)--(.37,-.06);}}}
\providecommand{\ObsVesta}{\mathord{\tikz[baseline=-.1ex,x=1em,y=1em,line width=.045em]{
  \draw (.04,.02) rectangle (.40,.38);
  \draw (.22,.38)--(.22,.48) (.12,.63)--(.22,.48)--(.32,.63);}}}

\par\Needspace{13\baselineskip}\SourceLeaf{295}\NoSourceHead
\begin{center}{\Large [ON THE HELIOMETER.]}\par\bigskip
{\large\textls[140]{CORRESPONDENCE.}}\par\medskip
\textsc{Gauss} to \textsc{Gerling}, Göttingen, 17 June 1814.\end{center}\nopagebreak[4]
\noindent\hspace*{\parindent}\mbox{. . . . . .}\quad The way our heliometer carries out repetition is extremely simple. The main thing is that both halves of the objective can move independently; but only one half gives a fine reading: call it $A$ and the other $B$. Each half-objective makes one image of each object. Let the objects be 1, 2; then I have four images, $A_1$, $A_2$, $B_1$, $B_2$. First I bring $A_1$ into contact with $B_2$ (it does not matter how) and take a reading; then by moving $A$ I bring $A_2$ into contact with $B_1$ and read again, so the difference gives twice the angle. Now I leave $A$ fixed and move $B$ to bring $A_1$ into contact with $B_2$ again, then move $A$ to bring $A_2$ into contact with $B_1$ again and read once more; in this way I get four times the angle, etc. The two halves of the objective keep moving alternately in the same direction, and repetition can be carried as far as the extent of the scale (which depends on the width of the tube and is about $1^0 30'$ to $1^0 35'$) allows. Since the center of the eyepiece always has to form an isosceles triangle with the centers of $A$, $B$, the eyepiece itself can be moved and can always be set quickly and accurately with the help of a scale. But the observations will not have their full value until the heliometer has a better mount. I have ordered an \textls[120]{equatorial} mount in Munich, which will let me find bright and faint objects easily by night and by day and, I hope, \HistoricalHead{291}{R}{ON THE HELIOMETER.}\SourceLeaf{296}measure the position angle directly, an advantage one loses with the ordinary mount. I estimate the four magnifications at 50, 70, 100, and 150 times. For several days I have been observing a very small sunspot (only a couple of seconds across); I hope \textsc{Nicolai} will observe it at the same time with the transit instrument; then we will have good results. I meant to observe it at the same time with the quadrant, but it has been clear at noon only once, and the wretched telescope on it hardly showed the spot at all then; besides, there is scarcely enough time for a single observer to take both limbs and the spot and make six readings.\quad\mbox{. . . . . .}
\begin{center}\small\rule{.94\textwidth}{.35pt}\par
[\textsc{Wilhelm Olbers}, Sein Leben und seine Werke, II 1, Berlin 1900, pp. 555. 586. 592.]\par
\rule{.94\textwidth}{.35pt}\end{center}
\par\Needspace{7\baselineskip}\begin{center}\textsc{Gauss} to \textsc{Olbers}, Göttingen, 7 July 1814.\end{center}\nopagebreak[4]
\noindent\hspace*{\parindent}\mbox{. . . . . .}\quad My heliometer gives the rotation of the objectives in degrees only; but a practiced eye is not likely to be off by more than $3'$ in estimating it, and it is only at a distance of $19'$ that this gives an error of $1''$\mbox{. . . . . .}\quad Besides, I have another way in mind for determining declinations in future. I set the objectives so that they move in the direction of an hour circle (as they will have to with a wire too), separate them by about the difference in declination, and then use the field as a ring micrometer. Since I can then let both objects pass very close to the same edge, I get, as you know, the difference in declination, or rather the correction to the heliometer's direct reading, very precisely. — Of double stars I have observed only one so far, {\HeliometerGreek β} Scorpii, and that only once; I found the separation to be $\ObsArc{13}{6}$.\quad\mbox{. . . . . .}
\par\Needspace{7\baselineskip}\begin{center}\textsc{Gauss} to \textsc{Olbers}, Göttingen, 3 April 1815.\end{center}\nopagebreak[4]
\noindent\hspace*{\parindent}\mbox{. . . . . .}\quad The \textsc{Fraunhofer} heliometers will give rise to further investigations in theoretical dioptrics, with some quite particular difficulties to contend with. Since these instruments measure up to $1\frac23$ degrees \mbox{. . . .}, and since it will be very important to derive the value of the \HistoricalFoot{}{$37^{\ast}$}\HistoricalHead{292}{L}{PRACTICAL AND SPHERICAL ASTRONOMY. CORRESPONDENCE.}\SourceLeaf{297}scale from large angles, we have to consider that, strictly speaking, the displacement of the objective is not proportional to the angle. Should one then take the tangent of half the angle, the sine of half the angle, or something else again? By rights that ought to be decided by theory, but that is just where the difficulty lies. Where exactly is one to put the image of rays that are not parallel to the axis when they strike an objective? I imagine a principal ray that falls on the center of the objective $C$ (at an inclination to the axis). Let the plane through the ray and the axis pass through $CD$, and let $D$ be infinitely close to $C$. One can certainly determine the point where the parallel rays falling on $C$ and $D$ intersect, and if the objective has been made on sound principles, i.e. so that the so-called aberration due to the spherical shape has been removed, then all the other parallel rays incident in the same plane through $CD$ will meet very nearly at the same point.
\begin{center}%% ---- begin parts/figure_heliometer_circle.tex (inlined; the line after its last line continues the line that input it)
\GaussFigure{e-041}{\begin{tikzpicture}[x=1.1cm,y=1.1cm,line width=.55pt]
\draw (0,0) circle[radius=1];
\draw (0,1)--(0,.96) (0,.88)--(0,.77) (0,.69)--(0,.59)
 (0,.52)--(0,.40) (0,.30)--(0,.22) (0,.14)--(0,-.02)
 (0,-.13)--(0,-.24) (0,-.32)--(0,-.40) (0,-.48)--(0,-.65)
 (0,-.72)--(0,-.82) (0,-.90)--(0,-1);
\draw (-.055,.195)--(.055,.305) (-.055,.305)--(.055,.195);
\draw (-.055,-.055)--(.055,.055) (-.055,.055)--(.055,-.055);
\draw (-.435,-.055)--(-.325,.055) (-.435,.055)--(-.325,-.055);
\node[anchor=west,inner sep=2pt] at (.10,.25) {$D$};
\node[anchor=west,inner sep=2pt] at (.10,0) {$C$};
\node[anchor=east,inner sep=2pt] at (-.46,0) {$E$};
\end{tikzpicture}}
\end{center}
\noindent 
But the same cannot be said of the parallel rays that strike off to the side (at $E$); in short, the focus determined from $C$ and $D$ will differ from the one determined from $C$ and $E$. The difference will of course not be substantial, but generally speaking it will be of the same order as the difference between the arc and its sine. Perhaps we will have to calculate in 3 different ways according to the objects we bring together: one way when two points are to coincide (as with stars and small holes, etc.), another when two lines are to touch along their length (as with the limbs of the sun), and another when two lines are to touch only at their endpoints. Looking at it another way, though, it seems to me that one ought always to determine the focus from $C$ and $D$, without troubling about $E$. For this calculation I have asked \textsc{Fraunhofer} for the four radii of the glass surfaces.\quad\mbox{. . . . . .}
\par\Needspace{7\baselineskip}\begin{center}\textsc{Gauss} to \textsc{Olbers}, Göttingen, 29 May 1815.\end{center}\nopagebreak[4]
\noindent\hspace*{\parindent}\mbox{. . . . . .}\quad So my equatorial mount has finally arrived. It is a fine piece of workmanship, a little complicated, to be sure. It has given me a great deal of pleasure to de\HistoricalHead{293}{R}{ON THE HELIOMETER.}\SourceLeaf{298}vise methods for its various adjustments. So far, though, I have made only rough adjustments, since the new eyepiece must first be fitted with spider threads, which it has lacked until now.\quad\mbox{. . . . .}\quad But even with the earlier rough adjustment I found Venus at once in daylight. As a sample, look at the measurement of the diameter of Venus on the afternoon of 16 May:
\begin{center}\GaussNewcommand{\arraystretch}{1.15}\begin{tabular}{clrrc}
Starting point&Divisions&50&$56{,}4$&1-fold\\
2-fold&&50&$13{,}6$&$21{,}40=\ObsArc{12}{08}$\\
4-fold&&49&$71{,}1$&$21{,}32=12{,}04$\\
6-fold&&49&$30{,}0$&$21{,}07=11{,}90$\\
8-fold&&48&$88{,}6$&$20{,}97=11{,}84$\\
10-fold&&48&$47{,}6$&$20{,}88=11{,}79$.
\end{tabular}\end{center}
\noindent\hspace*{\parindent}
The theoretical difficulty I wrote to you about in my last letter matters in practice because I would like to determine the exact value of the scale from as large an angle as the instrument can take. For this I am thinking of using something like the following procedure in future. I have about 6 poles set out, $A$, $B$, $C$ etc.
\begin{center}%% ---- begin parts/figure_heliometer_rods.tex (inlined; the line after its last line continues the line that input it)
\GaussFigure{e-042}{\begin{tikzpicture}[x=.65cm,y=.65cm,line width=.35pt]
\draw (-.60,0)--(5.60,0);
\draw (0,.18)--(0,.30) (0,.36)--(0,.48);
\draw (2,.08)--(2,.22) (2,.53)--(2,.65) (2,.68)--(2,.76);
\draw (3,.10)--(3,.18) (3,.33)--(3,.48) (3,.60)--(3,.74);
\draw (4,.05)--(4,.74);
\draw (5,.07)--(5,.25) (5,.49)--(5,.73);
\node at (0,1.15) {$A$};\node at (1,1.15) {$B$};
\node at (2,1.15) {$C$};\node at (3,1.15) {$D$};
\node at (4,1.15) {$E$};\node at (5,1.15) {$F$};
\end{tikzpicture}}
\end{center}
\noindent 
so that $AB$, $BC$, $CD$ etc. are roughly equal to one another and make an angle of about $1\frac12$ degrees, and measure the distances separately with the heliometer and $AF$ as a whole with the circle by repetition. All I lack is a suitable spot visible from the observatory.\quad\mbox{. . . . . .}
\par\Needspace{7\baselineskip}\begin{center}REMARKS.\end{center}\nopagebreak[4]
\begingroup\small
\noindent\hspace*{\parindent}In June 1814 the Göttingen Observatory received a \textsc{Fraunhofer} heliometer, but \textsc{Gauss} did not use it often. The old observatory at first lacked a usable mount, and at the new observatory there was initially no suitable opportunity to set up the instrument. Later, \textsc{Gauss}'s time was taken up completely with other work. Further details are in the paper on \textsc{Gauss}'s astronomical work, Werke XI 2.
\nopagebreak[4]\begin{flushright}\textsc{Brendel}.\end{flushright}
\endgroup
\nopagebreak[4]\begin{center}\rule{.31\textwidth}{.35pt}\end{center}
\par\endgroup

%% ---- begin parts/instruments_I_299_307a.tex (inlined; the line after its last line continues the line that input it)
\par\begingroup
\providecommand{\InstrumentMoneyMark}{%
\begin{tikzpicture}[x=.024em,y=-.024em,baseline=-.72em,line width=.055em,line cap=round,line join=round]
\path[use as bounding box] (0,0) rectangle (37,43);
\draw (25,39) .. controls (25,28) and (26,12) .. (26,5)
 .. controls (26,-2) and (32,-1) .. (33,5)
 .. controls (35,12) and (33,17) .. (28,18);
\draw (26,8) .. controls (17,6) and (15,13) .. (20,18)
 .. controls (25,23) and (35,21) .. (36,15)
 .. controls (37,11) and (33,8) .. (29,8);
\draw (16,22) .. controls (21,31) and (31,32) .. (36,24);
\draw (26,38) .. controls (25,44) and (17,45) .. (16,38)
 .. controls (15,34) and (19,34) .. (19,38);
\draw (15,28) .. controls (12,23) and (8,19) .. (6,23)
 .. controls (3,28) and (7,33) .. (9,28)
 .. controls (10,22) and (5,21) .. (3,26)
 .. controls (0,29) and (1,32) .. (3,31);
\end{tikzpicture}}

\par\Needspace{13\baselineskip}\SourceLeaf{299}\NoSourceHead
\begin{center}{\Large [REPORTS AND PROPOSALS\par
ON THE ACQUISITION OF INSTRUMENTS\par
FOR THE GÖTTINGEN OBSERVATORY.]}\par\medskip
\rule{.80\textwidth}{.35pt}\par
{\small [From the records of the Board of Curators of the University of Göttingen.]}\par
\rule{.80\textwidth}{.35pt}\par\medskip
[I.]\end{center}\nopagebreak[4]
\noindent\hspace*{\parindent}Most humble memorandum\\
 on the acquisition of instruments for the\\
 new observatory in Göttingen.

With the main building of the new observatory now all but complete in its essentials, and with work on the wings to be pressed ahead next spring as the honorable Royal Board of Curators has resolved, the full completion of this institution, as important to the university as to science itself, draws ever nearer. Twelve years have already passed since it was first founded. The whole of Europe that takes an interest in astronomy is certainly looking ahead to the work it will do. It is most desirable that this work begin in a manner worthy of the institution as soon as construction is finished; but for that it is essential that the observatory have at least some of the principal instruments it has yet to acquire.

The whole layout of the new observatory, so far as the instruments it is designed to house are concerned, rests on a \textls[120]{very definite plan}. This makes specific provision for the instruments already on hand, for those expected shortly from \HistoricalHead{295}{R}{REPORTS AND PROPOSALS ON THE ACQUISITION OF INSTRUMENTS.}\SourceLeaf{300}Lilienthal, and finally for the [instruments] yet to be acquired. Since the principal instruments, especially among these last, need an extremely firm mounting, a separate foundation of solid squared stone blocks, 12 feet deep, was laid for each of them right at the outset. In the considerable time that has passed since then, instrumental astronomy has, to be sure, seen important improvements and changes in several respects that will call for some modifications to that plan as well; even so, those foundations will still serve essentially their original purpose.

Before we can judge which of the instruments still to be acquired will be needed first and most urgently, we must have at least a general survey of the needs of a first-rank observatory, which ours is to become. I will, however, avoid going into any lengthy detail.

In the present state of practical astronomy, the main needs of an observatory fall into three classes: clocks, viewing instruments, and measuring instruments; the last are divided in turn into portable and fixed instruments. Whatever else may be required, such as barometers, thermometers, and the like, is relatively minor, and I will not dwell on it here.

\textls[120]{Clocks.} The number of astronomical clocks an observatory needs depends on the size of its premises. At an observatory like our old one, which consists of a single room, a single principal clock was enough; the new observatory will need three, one in the western section, a second in the eastern section, and a third in the rotunda. The three pendulum clocks must be supplemented by a portable clock (chronometer) so that they can be compared with one another.

We already have a chronometer, only French, to be sure, but good enough for this purpose. The old observatory's principal pendulum clock, by \textsc{Shelton}, though it has been running there for over 40 years, is still very good and well deserves to be one of the three principal clocks at the new observatory. The old observatory does have a couple of other pendulum clocks besides it, but they are of little value and so do not count here. We must therefore add two pendulum clocks of the \HistoricalHead{296}{L}{PRACTICAL AND SPHERICAL ASTRONOMY.}\SourceLeaf{301}highest quality. They are not, however, among the most pressing needs. No clock is needed in the rotunda until the equatorial meant for it is there as well, just as the clocks in the two sections of the lower observatory must be there at the same time as the instruments to be installed in those sections. The observatory is also due to receive a pendulum clock from Lilienthal in due course, which I believe will serve as one of the principal clocks.

\textls[120]{Viewing instruments}, that is, achromatic telescopes and reflecting telescopes. The old observatory has several quite good instruments of this class, but in due course it will receive far more from Lilienthal, which, as is well known, has a great wealth of reflecting telescopes, some of them quite large. In this respect, then, there is little left to be desired.

\textls[120]{Portable measuring instruments.} Until quite recently the old observatory had little in this class that deserved a place in the new one. But with several instruments received in the past three years from the famous instrument maker \textsc{Reichenbach} in Munich, namely\par
\noindent\hspace*{\parindent}a 12-inch \textsc{Borda} circle,\\
\hspace*{\parindent} an\enspace 8-inch theodolite, and\\
\hspace*{\parindent} a $3\frac12$-foot heliometer, for which I expect any day now to receive the equatorial mounting I ordered last year, this gap has already been largely filled, so that the main thing still to be desired is a good reflecting circle of the kind made by the English instrument maker \textsc{Troughton} and others. This instrument, however, is no very large item, nor is acquiring one among the most pressing needs. The observatory already has a reflecting circle by a French maker which, though admittedly very poorly made and useless for actual observations, can still be used in teaching to show how this instrument, so important in navigation especially, is constructed.

In all the classes considered so far, then, we have not yet found any very pressing need; it is otherwise, however, with the\par
\noindent\hspace*{\parindent}\textls[120]{fixed measuring instruments}, almost all of which still have to be acquired. These will therefore need to be discussed in a little more detail.
\par\Needspace{4\baselineskip}\SourceLeaf{302}\HistoricalHead{297}{R}{REPORTS AND PROPOSALS ON THE ACQUISITION OF INSTRUMENTS.}
According to the plan drawn up at the outset, the new observatory is to house the following five fixed instruments, for which all the arrangements have already been worked out and made in advance.\par
\noindent\hspace*{\parindent}A. An equatorial, to be installed in the rotunda, where the revolving roof is designed to accommodate it.\par
\noindent\hspace*{\parindent}B. A large transit instrument, downstairs in the western section.\par
\noindent\hspace*{\parindent}C. A large meridian circle, in the same section.\par
\noindent\hspace*{\parindent}D. A smaller transit instrument, in the eastern section.\par
\noindent\hspace*{\parindent}E. In that same section, the mural quadrant that has now been at the old observatory for 60 years.

For instruments B, C, D, and E the foundations mentioned above have been laid, and the two slits through the building and the roof shutters have been provided.

I will need to indicate, at least in outline, what these instruments are used for.

For all large observatories, the chief scientific purpose must be ``to determine the motions and positions of celestial bodies on the celestial sphere with the highest precision''. These positions are determined by what are called right ascensions, in just the same way that places on earth are determined by latitude and longitude. It is best to make these determinations just when the celestial bodies are in the meridian plane, or, as we say, when they culminate. And this is precisely what instruments B, C, D, and E are for: the transit instruments B and D serve for right ascensions; the meridian circle C serves for distances from the pole. The mural quadrant E was formerly used for this purpose, but with the newer method of observing it is far less suitable than the meridian circle.

But there are cases in which it is impossible to observe a celestial body at the moment of culmination; then one is forced to observe it outside the meridian plane, and that is what the equatorial A is for: it gives both right ascension and distance from the pole at once. The equatorial is thus something of a stopgap where the meridian instruments do not suffice.
\HistoricalFoot{XI 1.}{38}
\par\Needspace{4\baselineskip}\SourceLeaf{303}\HistoricalHead{298}{L}{PRACTICAL AND SPHERICAL ASTRONOMY.}
This brief account already shows that instruments B and C must count as the most important in the whole observatory. If they are of the highest quality, it is these that really raise the observatory to the first rank. The registers of observations that the leading observatories, Greenwich for example, print every year contain hardly anything but the daily observations made with the meridian instruments, and most of present-day astronomy rests on these Greenwich observations, which have been printed for 50 or 60 years. Not until the Göttingen observatory has good meridian instruments will it be able to take its place alongside the observatories at Greenwich, Paris, Milan, and Palermo, and those now nearing completion at Buda and Naples.

I must add that under the plan, instruments D and E are intended chiefly for teaching, or for observations of lesser importance, for which we would not wish to disturb or interrupt observations with the principal instruments B and C. But if the mural quadrant, which has only a poor, nonachromatic telescope (it was made before achromatic telescopes were invented) and several of whose main parts have worn badly with long use, is really to do this work, it must have an entirely new achromatic telescope, a new pivot mechanism, and so on.

It follows that if the new observatory is not to stand idle for long after the building is fully finished, we must at least place the orders for the two principal instruments B and C soon, especially since there is always a wait of several years for larger instruments of this kind. But there is another important circumstance to consider here.

In itself there would be nothing to prevent us from ordering the transit instrument B, and the best course would be to order it from the famous and unrivaled instrument maker \textsc{Reichenbach}. These instruments now have a very definite design in essentials, and only the quality of the workmanship distinguishes one from another. It is otherwise with meridian circles. Some of the instruments that bear that name are of quite \HistoricalHead{299}{R}{REPORTS AND PROPOSALS FOR THE ACQUISITION OF INSTRUMENTS.}\SourceLeaf{304}different designs, and it is still not quite settled which design deserves first place.

The first meridian circle to mark an epoch in practical astronomy was the one the Palermo observatory received 20-odd years ago from the famous \textsc{Ramsden}, and no doubt a circle of that kind was in mind when our new observatory was planned. It cost a little over 3000 thalers at the time; it is 5 feet in diameter.

About 10 or 12 years ago, a remarkably skilled instrument maker in Hamburg, \textsc{Repsold}, completed a meridian circle nearly 4 feet in diameter, of a quite different and very ingenious design, with the further peculiarity that it incorporates the transit instrument as well. This instrument, of which I will have more to say later, was installed for a number of years in a small observatory built on the Hamburg ramparts (but taken down quite recently), and a number of excellent observations were made with it both by the maker himself and by Mr. \textsc{Schumacher}, now director of the Mannheim observatory.

Far more celebrated, however, are the 3-foot meridian circles that \textsc{Reichenbach} has been making for the past few years. They are again of an entirely different design and surpass in accuracy everything that had been achieved before. Many of the most famous observatories have been eager to acquire such circles (which used to cost about 2000 \InstrumentMoneyMark, though recently, I hear, the price has gone up considerably); the maker has built them for Milan, Marseille, Buda, Paris, Naples, and Munich.

For all the excellence of these three-foot \textsc{Reichenbach} circles, it almost seems that a new six-foot circle by the English instrument maker \textsc{Troughton}, which has been in place at Greenwich for a couple of years, surpasses them. This circle, called a mural circle to distinguish it from the others, is of yet another quite different design; but according to a private report it is said to have cost 1800 guineas. Word has come quite recently that \textsc{Reichenbach}, too, is said to have been considering further important \HistoricalFoot{}{$38^{\ast}$}\HistoricalHead{300}{L}{PRACTICAL AND SPHERICAL ASTRONOMY.}\SourceLeaf{305}alterations and improvements to his circles, which may give them a clear lead once more.

Given the relationship between the Kingdom of Hanover and England, we should probably not rule out the possibility that, despite the high price of such a mural circle, the Göttingen observatory too might yet enjoy that advantage, perhaps through some extraordinary generosity on the part of the Prince Regent. And since in any event the best design for meridian circles is still in dispute at present, it would be wisest \textls[120]{from this point of view} to put off the decision and the order a little longer, while on the other hand it is of the greatest importance for the new observatory to begin work in a manner worthy of it as soon as the building is finished. We could, of course, order the transit instrument B at once, but with that alone only incomplete observations can be made, and the observatory would still have no independence at all.

In these circumstances, a way out must be welcome that satisfies all our wishes and also lets us spread the cost of the instruments to be acquired more conveniently over several years. That way out is to buy the \textsc{Repsold} circle mentioned above at once. As I now know for certain, the maker is willing to part with it for 1300–1400 thalers (Hamburg currency), including several alterations I would like made to it.

It is not my plan to add this instrument to the five listed above; there would not even be room for it that way. Instead, the smaller transit instrument D would be dropped altogether, and the circle installed in the very place intended for D. The architect \textsc{Müller} assures me that the room which would then house the circle could be finished completely with little trouble, so that by next fall the instrument could already be installed and put to use.

The advantage of this would be quite plain. The \textsc{Repsold} circle will, of course, fall short of the latest \textsc{Reichenbach} and \textsc{Troughton} circles in perfection. But from my own inspection of the instrument, from the \HistoricalHead{301}{R}{REPORTS AND PROPOSALS FOR THE ACQUISITION OF INSTRUMENTS.}\SourceLeaf{306}reports of several of my astronomer friends\textsuperscript{*)}\begingroup\GaussNewcommand{\thefootnote}{*)}\footnotetext{Mr. von \textsc{Lindenau}, who saw the instrument later than I did, after a new telescope 8 feet long had been fitted to it, assured me that this telescope was among the finest he knew and was every bit as good as the 8-foot telescope on the transit instrument at the Seeberg observatory (by \textsc{Ramsden}).}\endgroup, and finally from examining many of the observations made with it, I am convinced that this instrument, which combines a circle and a transit instrument, is an excellent one, quite fit to serve as the principal instrument at the new observatory until instruments B and C are acquired.

The new observatory will thus be able to begin work in a worthy manner 2 or 3 years earlier than would otherwise be possible, and will already earn a very honorable place among the leading observatories. It will then be less urgent to order instruments B and C at once, which is a great advantage especially in the case of C. B, too, may then be ordered a year later than would otherwise be necessary, though it would still be good not to wait too long.

\par\Needspace{4\baselineskip}I still have two objections to answer:\par
\noindent\hspace*{\parindent}I. As for the increase in cost, on closer inspection there is practically none. The small transit instrument D, which would now be dropped, would cost at least 700 thalers, and the repairs to the mural quadrant mentioned above, \textls[120]{which we could then also do without}, would add about 600 \InstrumentMoneyMark. The mural quadrant was meant to serve the two purposes stated above; it is just as useful for teaching without the repairs, and for actual observations of scientific value it would be replaced by the \textsc{Repsold} circle, which can do incomparably more than the mural quadrant could even after all the repairs. So even if this should cost a little more than the original plan would have done, the difference will be more than made up for by being able to put off precisely the largest expenditures on instruments for another year or several years.\par
\noindent\hspace*{\parindent}II. As for teaching, dropping the smaller transit instrument, if the \textsc{Repsold} circle takes its place, is \HistoricalHead{302}{L}{PRACTICAL AND SPHERICAL ASTRONOMY.}\SourceLeaf{307}no loss at all, but a real gain. The smaller transit instrument D merely showed on a small scale what B shows on a large one, and students of practical astronomy will now have the chance to get to know an additional instrument of quite original design. The director must see to it that the important instrument B is not put at risk in the process, and I know from experience that this can be done; even instrument D could not have been entrusted to utterly unskilled hands.

Fortunately, the foundation for D is such that it can also be used for the \textsc{Repsold} circle with slight alterations.

Another important point deserves mention. I know that a certain other astronomer abroad has designs on this instrument too. I have made sure beforehand with Mr. \textsc{Repsold} that it is still available to us. But I would not venture to guarantee that it will still be so in a few months.

For all the reasons set out here, I now submit to the higher judgment of the honorable Royal Board of Curators the question whether the proposal I have made here merits its approval, and await its further directions with the deepest respect.

\par\Needspace{5\baselineskip}Göttingen, 9 February 1815.
\begin{flushright}C. F. \textsc{Gauss}.\end{flushright}
\par\endgroup

%% ---- begin parts/instruments_II_PM_307b_310a.tex (inlined; the line after its last line continues the line that input it)
\par\begingroup
\par\Needspace{11\baselineskip}\hypertarget{en-native-307-lower}{}\HistoricalHead{302}{L}{PRACTICAL AND SPHERICAL ASTRONOMY.}
\begin{center}[II.]\end{center}\nopagebreak[4]
\noindent\hspace*{\parindent}Most humble memorandum\\
 on ordering the astronomical\\
 instruments for the new observatory\\
 in Göttingen.

Now that work on our new observatory is resuming, and we may hope to see the building entirely finished this year, the time seems to have come to take steps to equip it with the instruments that alone will raise it to the rank it deserves. I will not go into lengthy detail here about these \HistoricalHead{303}{R}{REPORTS AND PROPOSALS FOR THE ACQUISITION OF INSTRUMENTS.}\SourceLeaf{308}instruments, since I can refer to an earlier humble memorandum on the subject. I will only say briefly that, now that the purchase of the \textsc{Repsold} instrument has been approved (it is to be delivered in the course of this summer), and now that most of the rich collection of viewing instruments from Lilienthal has already arrived here, our \textls[120]{principal needs} will be the fixed instruments I discussed more fully in that memorandum, namely
\begin{center}
\(\left.\begin{tabular}{@{}rl@{}}1)&a transit telescope\\2)&a meridian circle\end{tabular}\right\}\) both in the western observing room,\par\smallskip
\(\left.\begin{tabular}{@{}rp{.68\textwidth}@{}}3)&an equatorial, or\\&a large refractor to be mounted equatorially\end{tabular}\right\}\) in the rotunda.
\end{center}

Until the observatory has these instruments, especially the first two, it will still be unable to begin its work on a full scale and in a manner altogether worthy of it. It therefore seems all the more necessary to order them now, as soon as possible, since in any case a considerable time will pass between placing the order and having the instruments finished, delivered, and installed.

The first question, then, is which instrument maker we can expect to make these instruments to the highest standard. It seems to be generally acknowledged that no other living maker's work surpasses that of the great \textsc{Reichenbach} in Munich, and I therefore believe that our observatory may count itself fortunate if it is equipped by him. But it is not enough to ask a maker to produce an instrument of this or that name in a specified size. For No. 1, the transit instrument, which by its nature is the least complicated, this could be done if need be. But although the instruments that go by the name of meridian circle all have one and the same ultimate purpose, they have been built to such a variety of designs over the last 25 years, and each design has so many advantages peculiar to it, that astronomers have not yet settled which kind of circle deserves first place. The meridian circles used by \textsc{Piazzi} in Palermo, \textsc{Pond} in Greenwich, \textsc{Oriani} and \textsc{Bouvard} in Milan and \HistoricalHead{304}{L}{PRACTICAL AND SPHERICAL ASTRONOMY.}\SourceLeaf{309}Paris, and \textsc{Bessel} in Königsberg (the work, in that order, of \textsc{Ramsden}; \textsc{Troughton}; \textsc{Reichenbach}; \textsc{Carry}) are in a sense quite different instruments, and just now \textsc{Reichenbach} is at work on an entirely new type, to which he intends to build circles for Buda, Turin, Warsaw, and Munich. — A similar variety, though not quite so great, is found in No. 3, the equatorial.

In these circumstances, nothing, it seems, could be more desirable or more necessary than a discussion in person between the astronomer and the maker, in which the two can exchange ideas and weigh advantages against disadvantages, and in which the needs of the science, the objections that might be raised to this or that design, and the means the maker's genius can find to overcome the difficulties can all receive due consideration and be brought into balance. That is to say nothing of the enormous benefit that dealing with the maker in person must have, more generally, for the later installation, handling, and care of the instruments, once the astronomer has seen how they are built in the maker's own workshop.

In other similar cases this course has been thought useful as well. Before the Palermo observatory was built, for instance, the Neapolitan government sent \textsc{Piazzi} to England to order the instruments from \textsc{Ramsden}, and he even stayed there for several years to press for their completion (which, fortunately, will not be necessary with \textsc{Reichenbach} once he has undertaken to make them); in the same way, \textsc{Pasquich} was sent from Buda to Munich and \textsc{Tralles} from Berlin to Munich, and several more examples could be given if necessary.

If the Royal Board of Curators should approve of these views and see fit to honor me with the commission to travel to Munich and confer in person with Mr. \textsc{Reichenbach}, the approaching Easter recess seems to me the most convenient time, since, according to inquiries I have made, \textsc{Reichenbach} will then be in Munich. I would then seek to persuade this great instrument maker to undertake to make what we need, settle everything necessary with him, and on my return report to the Royal Board of Curators on the outcome of our \HistoricalHead{305}{R}{REPORTS AND PROPOSALS FOR THE ACQUISITION OF INSTRUMENTS.}\SourceLeaf{310}discussions, the terms on which the maker is willing to supply the instruments, and so on, so that the Royal Board of Curators can then direct that the final order be placed and our new observatory can look forward with certainty to competing honorably, as soon as possible, with the other observatories of the first rank.
\begin{flushright}Most humbly\end{flushright}
Göttingen, 24 March 1816.
\begin{flushright}\textsc{Carl Friedrich Gauss}.\end{flushright}
\par\endgroup

%% ---- begin parts/instruments_travel_310b_317.tex (inlined; the line after its last line continues the line that input it)
\par\begingroup
\par\Needspace{11\baselineskip}\hypertarget{en-native-310-lower}{}\HistoricalHead{305}{R}{REPORTS AND PROPOSALS FOR THE ACQUISITION OF INSTRUMENTS.}\HistoricalFoot{XI1.}{39}
\begin{center}Most humble report\par\smallskip
On my journey to Munich and Benedictbeurn\par
concerning the astronomical instruments.\end{center}

\noindent\hspace*{\parindent}Acting on the instructions issued to me on 28 March of this year [1816], I set out for Munich and Benedictbeurn on 18 April. I made myself thoroughly familiar with the establishments there for making astronomical instruments, and in particular had a provisional but detailed discussion with Saltworks Councillor \textsc{von Reichenbach} about the instruments the new observatory will need most urgently. I now have the honor to submit to the honorable Board of Curators my humble report on the essential points.

About 10 or 12 years ago, the institute for making astronomical instruments was formed in Munich. It has rightly become so famous, and has supplied nearly all the observatories on the Continent with instruments that experts rank with the best English ones and in more than one respect actually prefer. The soul of this institute was the then Royal Bavarian artillery captain and now Saltworks Councillor \textsc{von Reichenbach}, who combines great talent for mechanics with a fine grasp of theory and has also made himself known as a writer (on iron bridges). The highly ingenious new method of graduation he invented would by itself give all his instruments a decided advantage, even without the many other distinctive merits they have to recommend them. He was joined by Privy Councillor \textsc{von Utzschneider}, who used part of his \HistoricalHead{306}{L}{PRACTICAL AND SPHERICAL ASTRONOMY.}\SourceLeaf{311}considerable fortune to support the institute and established facilities on a very large scale for the optical work, particularly at the former abbey of Benedictbeurn (16 hours beyond Munich), which he owned. In the glassworks there, after long trials on which no expense was spared, both crown glass and flint glass are now made to a perfection never before attained. The lenses are worked by distinctive methods, and the achromatic telescopes made there now leave the English ones behind, as I will show in more detail below. Finally, a skilled mechanic in Munich by the name of \textsc{Liebherr} joined the enterprise and took particular charge of making the astronomical clocks. All these establishments formed a single whole, and all the instruments that came from them bear the firm's name: \textsc{Reichenbach, Utzschneider} and \textsc{Liebherr}.

This partnership was dissolved some years ago, to be sure, but the three workshops, though no longer under a single management, continue to do the same work and to support one another in doing it. Saltworks Councillor \textsc{von Reichenbach} has so many orders for larger and finer astronomical measuring instruments to be sent to all parts of Europe that his large workshop, with its many workers, can scarcely fill them. This is all the more so because he carries out the most delicate work himself and can devote only part of his time to it, since large-scale machine building at the Bavarian saltworks always keeps him very busy. — The optical institute in Benedictbeurn now stands on its own under the direct supervision of a very talented and energetic man, \textsc{Fraunhofer}, and supplies the telescopes as well as all astronomical instruments in which the telescope is the main thing. — \textsc{Liebherr}'s chief occupation is making astronomical clocks, in which he has recently introduced an ingenious improvement of his own.

After this general survey, I come to the needs of our new observatory. Here I may refer to my earlier humble reports, in which I explained in detail that, now that the \textsc{Repsold} instrument (about whose imminent delivery I expect definite \HistoricalHead{307}{R}{REPORTS AND PROPOSALS FOR THE ACQUISITION OF INSTRUMENTS.}\HistoricalFoot{}{39\textsuperscript{*}}\SourceLeaf{312}word by post any day) has taken the place of the smaller transit instrument and the overhaul of the mural quadrant, our essential needs, otherwise still entirely in keeping with the original plan of 1803, are the following:
\begin{center}\begingroup\fontsize{9.5}{12}\selectfont
\(\text{Fixed instruments}\left\{\begin{array}{@{}l@{\;}l@{}}
\begin{tabular}{@{}l@{}}in the western\\observing room\end{tabular}&\left\{\begin{tabular}{@{}rl@{}}I.&The meridian circle.\\II.&The transit instrument.\end{tabular}\right.\\[3pt]
\text{in the rotunda}&\begin{tabular}{@{}rp{.39\textwidth}@{}}III.&\textls[120]{Either} an equatorial \textls[120]{or} a large achromatic telescope to be mounted equatorially\end{tabular}
\end{array}\right.\)\par\smallskip
and in addition . . . . . . . . . . . . . . .\quad IV. Two astronomical pendulum clocks.
\par\endgroup\end{center}

I will now discuss these four items in detail.
\begin{center}\textls[120]{I. The meridian circle.}\end{center}\nopagebreak[4]
\noindent\hspace*{\parindent}In the present state of practical astronomy, we must count this instrument as in some sense the most important one at an observatory of the first rank. Since such circles have been built in all manner of designs over the last 30 years, one of the chief objects of my journey was to discuss the most advantageous design with \textsc{Reichenbach}. I already knew from letters from \textsc{Reichenbach} that he was now planning to give astronomical circles an entirely new design. In Munich I found four such new circles already in the works. Three had been ordered for the observatories at Buda, Turin, and Warsaw; the fourth was wanted for another observatory, though it had not yet been definitely ordered. Since, during my stay in Munich, I saw these circles being worked on daily, had the drawings constantly before me, and discussed their distinctive features with the maker, I can say with conviction that, in my opinion, a circle of this kind, when built by an instrument maker like \textsc{Reichenbach}, is second to none and indeed has substantial advantages all its own. The price of such a meridian circle is 3500 Bavarian gulden (24-gulden standard). The foundation for the meridian circle at the new observatory has been in place since 1803, and it does suggest that the intention then may have been to have a circle like the \textsc{Ramsden} circle with which \textsc{Piazzi} observes in Palermo. That circle cost 450 guineas and would probably now cost considerably \HistoricalHead{308}{L}{PRACTICAL AND SPHERICAL ASTRONOMY.}\SourceLeaf{313}more in England. But that foundation, as I have now verified by careful measurement, will serve just as well for a circle of the new \textsc{Reichenbach} design; and I am convinced that, with such a circle, the new observatory will be able to compete \textls[120]{with distinction} not only with the Palermo observatory but also with Greenwich, although the \textsc{Troughton} meridian circle at Greenwich cost 1800 guineas according to a private report.

I therefore ask to be allowed to order a meridian circle of the new design from Mr. \textsc{von Reichenbach} at once, in the hope that we can still secure the fourth circle, which is already fairly far along and has not been definitely ordered. Even in this favorable case, however, we will still have to wait at least a year for it to be finished, and much longer if the fourth has already been spoken for and a fifth has to be begun from scratch.
\begin{center}\textls[120]{II. The transit instrument.}\end{center}\nopagebreak[4]
\noindent\hspace*{\parindent}I had occasion to see two transit instruments by \textsc{Reichenbach} on my journey: a 6-foot one in Munich, belonging to the observatory there, and a smaller one at Father \textsc{Placidus Heinrich}'s observatory in Regensburg. In both, the workmanship is worthy of the master. The price of a six-foot transit instrument of the kind \textsc{Reichenbach} has also supplied to Buda, Milan, Naples, and Pisa is 2100 gulden, and I believe I can say that it will do as much as the 8-foot one by \textsc{Ramsden} at the Seeberg observatory, which I know well and which cost much more. I have also agreed with \textsc{Reichenbach} on several improvements of no small importance to be made to the transit instrument. \textsc{Reichenbach} said he was also willing to supply transit instruments larger than six feet on request, but for other important reasons he himself does not advise going beyond that size. Since a transit instrument of this kind likewise cannot be delivered in less than a year from the date of the order, I humbly ask permission to place the order now.
\par\Needspace{10\baselineskip}\SourceLeaf{314}\HistoricalHead{309}{R}{REPORTS AND PROPOSALS FOR THE ACQUISITION OF INSTRUMENTS.}
\begin{center}\textls[120]{III. Equatorial — or equatorially mounted achromatic}\par
\textls[120]{telescope.}\end{center}\nopagebreak[4]
\noindent\hspace*{\parindent}The new observatory is built so that only one \textls[120]{or} the other of these two instruments can be installed, and that in the rotunda with its revolving roof. Given the truly incomparable excellence of both kinds of instrument, \textsc{Reichenbach}'s equatorials and \textsc{Fraunhofer}'s large achromatic telescopes, it is indeed difficult to choose. Fortunately, the two instruments serve somewhat similar purposes, except that with the equatorial the emphasis is more on measuring, with the equatorially mounted achromatic telescope more on seeing. Our observatory would lack one of its chief ornaments if it had neither the one nor the other; but whichever is chosen, we will not miss the other too much. Both instruments, moreover, are among the most costly. If, on the other hand, we are to rank the instruments by urgency and not buy them all at once, there can be no doubt that No. III must come after the meridian circle and the transit instrument. I became thoroughly acquainted in Munich with the \textsc{Reichenbach} equatorial belonging to the observatory there: it is a masterpiece of instrument making. Mr. \textsc{von Reichenbach} has supplied similar instruments to Buda, Naples, and Pisa. The price, if I am not mistaken, is 3500 gulden. — The optical institute at Benedictbeurn supplied Naples with a large achromatic telescope with a focal length of 10 feet and an aperture of \(7\frac14\) inches, mounted equatorially and following the daily motion of the celestial bodies automatically by means of clockwork. It cost 4500 gulden; no refractor of this size had ever been made before. But since then they have gone further still. At Benedictbeurn I found that the lenses for a gigantic achromatic telescope, with a focal length of 15 feet and an aperture of 9 inches, were finished, but the instrument had not yet been mounted, so it was not yet possible to see how it performed on the sky. Privy Councillor \textsc{von Utzschneider} said he would be willing to send this truly unique instrument to our observatory for a time once it was completed, without any commitment on the observatory's part, \HistoricalHead{310}{L}{PRACTICAL AND SPHERICAL ASTRONOMY.}\SourceLeaf{315}but merely to test what the optical art could achieve. The aim of the institute at Benedictbeurn is to bring that art to the greatest possible perfection, without thought of profit.

As things stand, I would propose putting off for a while longer the order for the instrument to be installed in the rotunda, and even the choice between an equatorial and an equatorially mounted refractor, until experience in observing lets us judge more fully the value of the great improvements in optical instruments at Benedictbeurn.
\begin{center}\textls[120]{IV. Astronomical clocks.}\end{center}\nopagebreak[4]
\noindent\hspace*{\parindent}Given the size of the building, the new observatory needs three pendulum clocks, one for the western observing room, one for the eastern observing room, and one for the rotunda. Only two need be acquired, however, since the \textsc{Shelton} clock, although it has been at the old observatory for nearly half a century, is still a very good clock and fully adequate for second place at the new observatory. At least one of the two new clocks would have to be of the highest quality, while the other need not meet quite so high a standard. The mechanic \textsc{Liebherr}, who has supplied astronomical clocks to Naples and Buda and for the astronomical observations made in the great survey of Bavaria\begingroup\GaussNewcommand{\thefootnote}{*)}\footnote{Mr. \textsc{Soldner}, the astronomer, who has always used the last of these clocks in his observations, spoke very highly of it to me.}\endgroup, undertakes to deliver an astronomical pendulum clock of the highest quality about 6 months after it is ordered. The only thing that might give us pause is the extraordinarily low price he asks, namely 25 carolins, or 275 gulden, scarcely a quarter of what such a clock would cost in England — if we were not already used to finding all prices in Munich much lower than elsewhere. Since, moreover, the third clock will not be needed until there is an instrument in the rotunda, I humbly request permission to order just one astronomical clock from \textsc{Liebherr} for now. Even if it did leave \HistoricalHead{311}{R}{REPORTS AND PROPOSALS FOR THE ACQUISITION OF INSTRUMENTS.}\SourceLeaf{316}something to be desired (though I have no reason at all to expect it will), nothing would be lost even then; for I would not know where else to get even the third clock at so low a price\begingroup\GaussNewcommand{\thefootnote}{*)}\footnote{In the memorandum on the instruments needed for the new observatory, submitted at the beginning of 1815 [see above, p. 295], I said it might be possible to buy only one new clock, if, that is, there was one among the clocks expected from Lilienthal that was good enough to take third place. But I have since learned that this is not so: none of the clocks still to be delivered from Lilienthal is fitted with compensation, so they can be put only to secondary uses.}\endgroup.

\par\Needspace{9\baselineskip}To sum up the results of this report, then, my most humble proposal and request is as follows:\par
\hspace*{\parindent}that I be authorized to order at once
\begin{center}\begin{tabular}{@{}rp{.85\textwidth}@{}}
I.&the meridian circle from Saltworks Councillor \textsc{von Reichenbach}.\\
II.&A six-foot transit instrument from him as well.\\
IV.&One of the two clocks still needed, from \textsc{Liebherr}.
\end{tabular}\end{center}

and that, on the other hand, the choice and ordering of No. III, the instrument for the rotunda, as well as the order for the second clock still needed, be put off a little longer.

For substantial orders of instruments, makers usually ask for part of the price in advance. Although there is nothing unreasonable in itself about such a request, since few makers can advance such large sums out of their own funds, Saltworks Councillor \textsc{von Reichenbach} appears not to ask for an advance, but to expect payment only when the instruments are delivered.
\begin{center}\rule{.18\textwidth}{.35pt}\end{center}
\noindent\hspace*{\parindent}I have the honor to enclose an itemized account of the direct expenses of the journey. The journey actually took 36 days: 8 for the outward journey to Munich by way of Mühlhausen, Gotha, Meiningen, Würzburg, Ansbach, Nördlingen, and Augsburg; 12 for the stay in Munich, the trip to Benedictbeurn, the stay there, and the return to Munich; and 16 for the journey back from Munich by way of Reichenhall, Landshut, Regensburg, and Nuremberg. But since this detour on the way back and a few days at the Seeberg observatory were not necessary to the immediate purpose of the journey, \HistoricalHead{312}{L}{PRACTICAL AND SPHERICAL ASTRONOMY.}\SourceLeaf{317}I have reckoned the return by the same route as the outward journey, in which case the whole journey would have taken only 28 days.
\begin{flushright}Most humbly\end{flushright}
Göttingen, 5 June 1816.
\begin{flushright}C. F. \textsc{Gauss}.\end{flushright}
\bigskip
\par\Needspace{7\baselineskip}\begin{center}\textbf{REMARKS.}\end{center}\nopagebreak[4]
\begingroup\small
\noindent\hspace*{\parindent}Political circumstances had prolonged the construction of the new Göttingen observatory for many years, and the making of the new instruments to be installed there was delayed as well. The funds needed to acquire them also had to be spread over several years, so that \textsc{Gauss} did not get the instruments until comparatively late. The originals of the reports printed here are held by the Board of Curators of the University of Göttingen.
\nopagebreak[4]\begin{flushright}\textsc{Brendel}.\end{flushright}\par\endgroup
\nopagebreak[4]\begin{center}\rule{.24\textwidth}{.35pt}\end{center}
\par\endgroup

%% ---- begin parts/solar_diameter_318_319.tex (inlined; the line after its last line continues the line that input it)
\par\begingroup
\par\Needspace{42\baselineskip}\SourceLeaf{318}\NoSourceHead\HistoricalFoot{XI1.}{40}
\begin{center}
{\large [DETERMINATIONS OF THE SOLAR\\DIAMETER WITH THE TRANSIT TELESCOPE.]}\par\medskip
\textls[150]{CORRESPONDENCE.}\par\medskip
\rule{.64\textwidth}{.3pt}\par
{\small [Briefwechsel zwischen \textsc{Gauss} und \textsc{Bessel}, Leipzig 1880.]}\par
\rule{.64\textwidth}{.3pt}\par\medskip
\textsc{Gauss} to \textsc{Bessel}, Göttingen, 5 March 1820.
\end{center}\nopagebreak[4]

\noindent\hspace*{\parindent}Since with the \textsc{Reichenbach} meridian circle one can hardly observe more than one limb of the sun at noon each day, that is, the upper or the lower, without rushing things, I wanted to see what diameter a similar telescope gives for the sun and how well the results agree. So I recently calculated carefully all the solar diameters I had observed with the [\textsc{Reichenbach}] transit instrument and found the following:
\begin{center}
\begin{tabular}{@{}rlrrcc@{}}
&&&Wires&Transit time&Reduced result\\
1819&Aug.&29.&3&\(129\overset{\mathrm{s}}{,}17\)&\(128\overset{\mathrm{s}}{,}23\)\\
&Dec.&26.&5&\(142{,}52\)&\(128{,}21\)\\
1820&Jan.&1.&2&\(142{,}30\)&\(128{,}31\)\\
&&4.&7&\(141{,}91\)&\(128{,}22\)\\
&&12.&7&\(140{,}71\)&\(128{,}13\)\\
&&13.&7&\(140{,}46\)&\(128{,}06\)\\
&&14.&7&\(140{,}60\)&\(128{,}35\)\\
&&15.&7&\(140{,}59\)&\(128{,}49\)\\
&&24.&7&\(138{,}39\)&\(128{,}15\)\\
&Feb.&1.&7&\(136{,}44\)&\(128{,}01\)\\
&&9.&7&\(134{,}60\)&\(128{,}02\)\\
&&15.&7&\(133{,}56\)&\(128{,}28\)\\
&&16.&7&\(133{,}16\)&\(128{,}09\)\\
&&20.&7&\(132{,}53\)&\(128{,}27\)\\
&&22.&7&\(131{,}86\)&\(127{,}98\)\\
&&27.&7&\(131{,}17\)&\(128{,}16\)\\
&&28.&7&\(130{,}95\)&\(128{,}11\)\\
&&29.&7&\(130{,}71\)&\(128{,}02\)\\
&March&5.&7&\(130{,}10\)&\(128{,}11\)\\\cline{2-6}
&\multicolumn{4}{l}{Mean from 122 wires}&\(128{,}160.\)
\end{tabular}
\end{center}
\par\Needspace{4\baselineskip}\SourceLeaf{319}\HistoricalHead{314}{L}{PRACT. AND SPHER. ASTRONOMY. REICHENBACH TRANSIT INSTRUMENT.}
\noindent This agrees very closely with the value in \textsc{Carlini}'s tables. I have left out the fall observations, because the sun glass cracked at the beginning of September, and until I got a new one from \textsc{Reichenbach} I had to use another one, through which the sun looked red and its outline was not as sharp as through \textsc{Reichenbach}'s glasses. For that very reason, because I trusted them less, the observations are not numerous either,
\begin{center}21 wires give on average \(128\overset{\mathrm{s}}{,}213\).\end{center}
\noindent On the days when the difference from the mean is especially large, as on 14 and 15 January, the sun was boiling violently.

\par\Needspace{7\baselineskip}\begin{center}\textsc{Bessel} to \textsc{Gauss}, Königsberg, 20 November 1820.\end{center}\nopagebreak[4]
\noindent\hspace*{\parindent}. . . . . . \{The 65 solar observations listed above give me the mean semidiameter of the sun in right ascension \(=16'1\overset{\prime\prime}{,}245\) and in declination [\(=\)] \(16'1\overset{\prime\prime}{,}11\); the first number differs hardly at all from the one you once gave me.\}

\par\Needspace{7\baselineskip}\begin{center}\textsc{Gauss} to \textsc{Bessel}, Göttingen, 11 March 1821.\end{center}\nopagebreak[4]
\noindent\hspace*{\parindent}. . . . . . Of my own observations with the transit instrument, 271 appulses from January to July 1820 give the mean semidiameter [of the sun] as \(16'1\overset{\prime\prime}{,}01\).

\par\Needspace{7\baselineskip}\begin{center}REMARKS.\end{center}\nopagebreak[4]
\begingroup\small
\noindent\hspace*{\parindent}\textsc{Gauss} received the \textsc{Reichenbach} transit instrument in November 1818. The scanty notes preserved in his posthumous papers, which are not suitable for publication, cover observations of about 60 principal stars whose declinations \textsc{Harding} was determining at the same time with the \textsc{Repsold} meridian circle (cf. Werke IV, p. 426). The notes mainly point to a series of observations from 27 July to 29 August 1819, although the observations continued until at least March 1820, as the letter above shows. Only the occasional comparisons of planets with stars, however, have been published (Werke VI, pp. 423–424).

The transit instrument was also used in the years 1819–1822 to observe moon-culminating stars. Following the familiar method given by \textsc{Nicolai}, \textsc{Gauss} himself and, at his suggestion, \textsc{Nicolai} in Mannheim, \textsc{Soldner} in Bogenhausen, \textsc{Encke} at Seeberg, \textsc{Schumacher} in Altona, F. G. W. \textsc{Struve} in Dorpat, and \textsc{Bessel} in Königsberg referred the moon to these stars (cf. Werke VI, p. 441 and elsewhere).

See also the paper on \textsc{Gauss}'s astronomical work, Werke XI2.
\nopagebreak[4]\begin{flushright}\textsc{Brendel}.\end{flushright}
\nopagebreak[4]\begin{center}\rule{.24\textwidth}{.3pt}\end{center}
\par\endgroup
\par\endgroup

%% ---- begin parts/repsold_320_321.tex (inlined; the line after its last line continues the line that input it)
\par\begingroup
\par\Needspace{13\baselineskip}\SourceLeaf{320}\NoSourceHead\HistoricalFoot{}{40\textsuperscript{*}}
\begin{center}
{\large [ON THE\\REPSOLD MERIDIAN CIRCLE.]}\par\medskip
\textls[150]{CORRESPONDENCE.}\par\medskip
\textsc{Gauss} to \textsc{Gerling}, Göttingen, 25 August 1818.
\end{center}\nopagebreak[4]

\noindent\hspace*{\parindent}. . . . . . A few weeks ago I sent a short paper on the \textsc{Repsold} circle to the local Gelehrte Anzeigen\begingroup\GaussNewcommand{\thefootnote}{*)}\footnotemark\GaussNewcommand{\thefootnote}{[*)}\footnotetext{1818, p. 1257, Werke VI, p. 410.]}\endgroup. You have probably read it and seen there in more detail what an excellent instrument it is. The microscopes are attached not directly to the stone pier, but to the (sliding part of the) bearings, by arms that turn on two conical points, so that the microscopes can move a little in a direction perpendicular to the plane of the instrument. This is necessary because the circle is not perfectly flat; a little roller on the microscopes runs on the face of the circle and keeps them at exactly the same distance from it at all times. The microscopes are not set by the spirit level, but stay where they were once set. The instrument is leveled several times a day, however, or rather close to the time of each important observation, and the microscopes are \textls[120]{read} in the process (each twice, because the spirit level is also reversed each time). My experience has convinced me that this procedure is necessary. At first I leveled less often and observed more in \textsc{Pond}'s manner, referring the stars to the nearest culminations of the Pole Star. But in 12 hours the microscope readings often shift by 3 to 4 seconds, and always together, which seems to point to a rocking of the pier, a rotation about a horizontal axis running from east to west. I count it a fault in \textsc{Pond}'s circle that it has no safeguard like my splendid spirit level.

I will not be able to give a definitive result for the altitude of the pole for a year or more, when several circumpolar stars have been observed at both culminations \HistoricalHead{316}{L}{PRACTICAL AND SPHERICAL ASTRONOMY. REPSOLD MERIDIAN CIRCLE.}\SourceLeaf{321}often enough. It presumably lies between \(51^\circ31'49''\) and \(50''\). I am sending you some of the zenith distances reduced so far to the beginning of 1818; to these I have added \textsc{Pond}'s polar distances and the altitude of the pole that follows from them. Of course this procedure is unworthy of the \textsc{Repsold} circle. We will have to go the other way, and once the altitude of the pole has been derived from circumpolar stars, use it to deduce the declinations. For the time being, though, we can gather from this that my declinations will probably differ very little from \textsc{Pond}'s. For \(\alpha\) Librae the agreement with the others would be closer still if I had used the same refraction as \textsc{Pond} (I used \textsc{Bessel}'s table). I have not yet reduced the observations of several other stars. The number of observations is calculated by the formula \(\frac{4ab}{a+b}\), where \(a\) denotes the number of observations with the circle to the east, \(b\) the number with it to the west (in accordance with my theory of probability).

All observations in daylight
\begin{center}\begingroup\fontsize{9.5}{12}\selectfont\setlength{\tabcolsep}{2.4pt}
\begin{tabular}{@{}l|r|rrr|rrr|rrr@{}}\hline\hline
&Obs.&\multicolumn{3}{c|}{Z[enith] D[istance]}&\multicolumn{3}{c|}{\shortstack{\textsc{Pond}'s Pol[ar]\\Dist[ance]}}&\multicolumn{3}{c}{Latitude}\\\hline\hline
Polaris L. C.&\(16{,}5\)&\(-40^\circ\)&\(7'\)&\(53\overset{\prime\prime}{,}60\)&\(1^\circ\)&\(39'\)&\(44\overset{\prime\prime}{,}35\)&\(51^\circ\)&\(31'\)&\(50\overset{\prime\prime}{,}75\)\\
\(\beta\) Ursae min. U. C.&\(13{,}7\)&\(-23\)&22&\(7{,}18\)&15&6&\(2{,}50\)&&&\(50{,}32\)\\
Capella U. C.&\(8{,}9\)&\(+5\)&43&\(46{,}87\)&44&11&\(57{,}65\)&&&\(49{,}22\)\\
Arcturus&\(18{,}5\)&\(+31\)&23&\(43{,}25\)&69&51&\(53{,}95\)&&&\(49{,}30\)\\
\(\beta\) Leonis&14&\(+35\)&56&\(26{,}01\)&74&24&\(37{,}50\)&&&\(48{,}51\)\\
\(\alpha\) Orionis&\(8{,}9\)&\(+44\)&9&\(57{,}13\)&82&38&\(8{,}85\)&&&\(48{,}28\)\\
\(\alpha^2\) Librae&\(13{,}7\)&\(+66\)&48&\(30{,}11\)&105&16&\(38{,}70\)&&&\(51{,}41\)
\end{tabular}\par\endgroup\end{center}
\noindent 
. . . . . . . . . . . .

\par\Needspace{7\baselineskip}\begin{center}REMARKS.\end{center}\nopagebreak[4]
\begingroup\small
\noindent\hspace*{\parindent}The material in the posthumous papers on \textsc{Gauss}'s investigations with the \textsc{Repsold} meridian circle is extremely scanty and not suitable for publication. \textsc{Gauss} received the circle in April 1818 and, besides carefully examining the instrument, mainly carried out a long series of determinations of the declinations of circumpolar stars and a few determinations of right ascension, especially of the Pole Star. Observations with the instrument soon receded into the background, however, when \textsc{Gauss} received the \textsc{Reichenbach} meridian circle in August 1819 and turned his attention to it. Cf. the paper on \textsc{Gauss}'s astronomical work, Werke XI2.
\nopagebreak[4]\begin{flushright}\textsc{Brendel}.\end{flushright}
\nopagebreak[4]\begin{center}\rule{.24\textwidth}{.3pt}\end{center}
\par\endgroup
\par\endgroup

%% ---- begin parts/reichenbach_letters1_4_322_324.tex (inlined; the line after its last line continues the line that input it)
\par\begingroup
\providecommand{\ReichenbachSymbolFont}{}
\par\Needspace{13\baselineskip}\SourceLeaf{322}\NoSourceHead
\begin{center}
{\large [OBSERVATIONS WITH THE\\REICHENBACH MERIDIAN CIRCLE.]}\par\medskip
CORRESPONDENCE.\par\medskip
\rule{\textwidth}{.3pt}\par
{\small [\textsc{Wilhelm Olbers}, Sein Leben und seine Werke, II1, Berlin 1900 and II2, Berlin 1909. Briefwechsel zwischen \textsc{Gauss} und \textsc{Bessel}, Leipzig 1880. Briefwechsel zwischen \textsc{Olbers} und \textsc{Bessel}, 2 volumes, Leipzig 1852.]}\par
\rule{\textwidth}{.3pt}\par\medskip
\textsc{Gauss} to \textsc{Olbers}[, Göttingen, May 1819].
\end{center}\nopagebreak[4]

\noindent\hspace*{\parindent}. . . . . . No one has yet investigated the constant errors of instruments for measuring altitude, not even \textsc{Bessel}. My view is that in this respect every instrument is an individual, and that as yet we do not know the truth at all. From its construction, and also because of the \textls[120]{flexure} of its parts, every instrument will have errors of the form \(\alpha\sin z+\beta\cos z\) in the zenith distances it measures; the second term drops out with instruments that can be reversed, so not with \textsc{Pond}'s circle, but in all probability it is imperceptible. In my opinion, though, no amount of counterbalancing can be relied on to get rid of the first term, and I can see absolutely no way of investigating it except with the {\ReichenbachSymbolFont ☿} horizon[\begingroup\GaussNewcommand{\thefootnote}{*)}\footnotemark\GaussNewcommand{\thefootnote}{[*)}\footnotetext{{\ReichenbachSymbolFont ☿} \(=\) mercury.]}\endgroup]. Unfortunately these observations are very laborious, and so far I have made only a couple, which show that \(\alpha\) for \textsc{Repsold}'s circle can only be very small. If \textsc{Bessel}'s [\textsc{Cary}] circle were free of error, then, to judge from the results, we would have to take \(\alpha\) for \textsc{Pond}'s circle \HistoricalHead{318}{L}{PRACTICAL AND SPHERICAL ASTRONOMY. CORRESPONDENCE.}\SourceLeaf{323}as approximately \(=-3\overset{\prime\prime}{,}3\) and for \textsc{Repsold}'s circle \(=-4\overset{\prime\prime}{,}8\), which I find hard to accept; I would sooner grant that \textsc{Pond}'s circle is free of error, with \(\alpha=-1\overset{\prime\prime}{,}5\) in my case and \(=+3\overset{\prime\prime}{,}3\) in \textsc{Bessel}'s. . . . . . .

\par\Needspace{7\baselineskip}\begin{center}\textsc{Bessel} to \textsc{Gauss}, 20 March 1820.\end{center}\nopagebreak[4]
\noindent\hspace*{\parindent}\{. . . . . . As for the new instrument[, the \textsc{Reichenbach} meridian circle at Königsberg], its quality will depend chiefly on the constancy of its line of collimation. So far I have no experience on this point, because of the weather and some alterations to the reticle. To begin with, I will reverse the instrument very frequently to settle this point; later, once the flexure of the telescope has been investigated, it will be better to leave the circles untouched for a long time. — In the meantime, I have no doubt that continued observations will give us some hints on how to make good use of the instrument. — You are certainly right to advise using high magnifications, but practice and habit count for a great deal here too. If it turns out that the observation can be made just as accurately with the second eyepiece (the second weakest), it would have the advantage that we could then leave the telescope completely untouched, since this eyepiece gives an adequate view of all the wires. — If I was able earlier to get a fairly small error of observation (\(0\overset{\prime\prime}{,}1022\)) at 44-fold magnification with 3 thick metal wires, we can expect the magnification I am talking about, 5 fine wires, and a telescope that gives a brighter image to cut it in half. In that case I would still rate the convenience of this eyepiece \textls[120]{as highly} as the advantage the higher magnification might offer. As soon as we have a spell of clear weather, I mean to try the different eyepieces. . . . . . .

. . . . . . Four observations of the Pole Star, with the first 2 and the last 2 made in opposite positions, give me an altitude of the pole of \(54^\circ42'50''\,79\). Later I tried unsuccessfully to take this star's zenith distance from \textls[120]{oil}; the vessel was about 8 inches wide and 16 inches long, and yet the surface was not flat, \HistoricalHead{319}{R}{OBSERVATIONS WITH THE REICHENBACH MERIDIAN CIRCLE.}\SourceLeaf{324}as the blurred image of the star showed. I will try water now, which will probably work better. . . . . . .\} [\begingroup\GaussNewcommand{\thefootnote}{*)}\footnotemark\GaussNewcommand{\thefootnote}{[*)}\footnotetext{The curvature of the mercury horizon owing to capillarity was presumably why neither \textsc{Gauss} nor \textsc{Bessel} began using it regularly right away. Cf. the passage from a letter printed on page 342.]}\endgroup]

\par\Needspace{7\baselineskip}\begin{center}\textsc{Olbers} to \textsc{Bessel}, 20 April 1820.\end{center}\nopagebreak[4]
\noindent\hspace*{\parindent}\{. . . . . . I have not yet heard anything more definite about the results of either \textsc{Pond}'s or \textsc{Gauss}'s attempts to observe with a mercury horizon. . . . . . .\}

\par\Needspace{7\baselineskip}\begin{center}\textsc{Bessel} to \textsc{Gauss}, 30 April 1820.\end{center}\nopagebreak[4]
\noindent\hspace*{\parindent}\{. . . . . . On the altitude of the pole I have [with the new \textsc{Reichenbach} meridian circle] only a few results, since the weather is seldom calm enough. But these few agree well, and I am sending them to you, since you yourself know best what such one-sided determinations are worth. They are observations of the double altitude of the Pole Star from a \textls[120]{water} horizon, calculated using the declination from my tables. . . . . . .

. . . . . . On these results, the altitude of the pole will be close to \([54^\circ42']50''\), though we are still a long way from being able to say so to within \(0\overset{\prime\prime}{,}1\) or \(0\overset{\prime\prime}{,}2\). Direct observations would give about \(51\overset{\prime\prime}{,}6\), or, in other words, the flexure at the horizon would come out about \(=3''\). — If we had applied the rigorous test of observations from a horizon to the repeating circles, as I suggested earlier, perhaps with these too we would always have found the same absolute altitudes; for these instruments seem to me \textls[120]{far} more dangerous than our simpler meridian circles, especially since there is also the flexure of the circles and the error discovered by \textsc{Bohnenberger}[\begingroup\GaussNewcommand{\thefootnote}{**)}\footnotemark\GaussNewcommand{\thefootnote}{[**)}\footnotetext{Effect of gravity on the axis: \textsc{Bohnenberger}, \textit{Zusatz zu dem} — (printed in Werke VI, p. 393) — \textit{Schreiben des Herrn Hofrath Gauss}, Zeitschrift für Astronomie, vol. 4, p. 141, July–August 1817.]}\endgroup] to contend with. But my \textsc{Cary} circle is so built that flexure is out of the question; — if the new [\textsc{Reichenbach}] circle gives the same altitude of the pole, and the grounds for doubt are consequently either weakened or disappear altogether, there will be no need actually to carry out the long-planned series of observations of the Pole Star from a horizon. . . . . . . .\}
\par\endgroup

%% ---- begin parts/reichenbach_letters5_8_325_328a.tex (inlined; the line after its last line continues the line that input it)
\par\begingroup
\par\Needspace{10\baselineskip}\SourceLeaf{325}\HistoricalHead{320}{L}{PRACTICAL AND SPHERICAL ASTRONOMY. CORRESPONDENCE.}
\begin{center}\textsc{Bessel} to \textsc{Olbers}, 11 May 1820\begingroup\GaussNewcommand{\thefootnote}{*)}\footnotemark\GaussNewcommand{\thefootnote}{[*)}\footnotetext{The letters from \textsc{Bessel} to \textsc{Olbers} could not be compared with the originals at the time of printing, because their whereabouts, as well as those of \textsc{Olbers}'s posthumous papers as a whole, could not be ascertained.]}\endgroup.\end{center}\nopagebreak[4]
\noindent\hspace*{\parindent}\{. . . . . . I have several tests [with the \textsc{Reichenbach} meridian circle] under way, of which the one with the water horizon will take the longest, since it requires very still weather, and stars that culminate at suitable altitudes are not very common. In the meantime I have observed about 20 culminations, some to the south and some to the north, increasing the effect of flexure by observing a distance on opposite sides of the zenith, both directly and from the water horizon. As soon as I have enough observations, I will try to find the flexure and compare it with the value found in another way. I have begun a series of observations of the Pole Star that gives me its altitudes quite independently not only of flexure but also of several other, at least possible, errors, about which I will write to you another time. What I measure is its double altitude, or the distance of the reflected image from the star itself. This gives me the altitude of the pole, and comparing it with the altitude found by reversing the instrument gives the flexure. . . . . . .\}

\par\Needspace{7\baselineskip}\begin{center}\textsc{Gauss} to \textsc{Bessel}, 12 May 1820.\end{center}\nopagebreak[4]
\noindent\hspace*{\parindent}. . . . . . The collimation error[\begingroup\GaussNewcommand{\thefootnote}{**)}\footnotemark\GaussNewcommand{\thefootnote}{[**)}\footnotetext{Index error of the circle.]}\endgroup of the \textsc{Reichenbach} meridian circle] does not seem to be quite invariable after all. I have reversed the circle only twice since 21 February. In the first period the place of the pole was as good as constant, but in the third it was noticeably smaller at first, and now it seems rather larger (the mean in the first period was \(321^\circ29'31''\,87\)), as the following table shows. It includes all observations of one and the same star made 12 hours apart (and, pending a more accurate reduction, takes no account of the change in declination over 6 hours). (You can also see from it that I sometimes observe stars of the \(5^{\mathrm{th}}\) magnitude at midday.) \par\Needspace{12\baselineskip}\SourceLeaf{326}\HistoricalHead{321}{R}{OBSERVATIONS WITH REICHENBACH'S MERIDIAN CIRCLE.}\HistoricalFoot{XI1.}{41}
\begin{center}\begingroup\fontsize{9}{11}\selectfont\setlength{\tabcolsep}{2.3pt}
\begin{tabular}{@{}rlr|rlr@{}}
April 13.&\(\zeta\) Cephei&\(321^\circ29'29\overset{\prime\prime}{,}36\)&April 18.&\(\delta\) Cephei&\(321^\circ29'30\overset{\prime\prime}{,}23\)\\
&\(\gamma\) Cassiopeiae&\(30{,}42\)&&\(\iota\) Cephei&\(29{,}99\)\\
&North St[ar]&\(30{,}40\)&&\(\kappa\) Cassiopeiae&\(29{,}83\)\\
&\(\delta\) Cassiop[eiae]&\(29{,}53\)&&North Star&\(29{,}49\)\\
&\(\varepsilon\) Cassiop[eiae]&\(29{,}43\)&» 19.&\(\beta\) Cassiop[eiae]&\(31{,}25\)\\
&\(\beta\) Ursae min.&\(30{,}42\)&» 21.&North Star&\(30{,}21\)\\
&\(\zeta\) Cephei&\(28{,}74\)&» 22.&\(\gamma\) Cephei&\(30{,}40\)\\
&\(\iota\) Cephei&\(30{,}46\)&» 24.&\(\varepsilon\) Cephei&\(31{,}57\)\\
&\(\alpha\) Ursae mai.&\(29{,}67\)&» 25.&\(\alpha\) Ursae&\(31{,}23\)\\
» 15.&\(\kappa\) Draconis&\(30{,}27\)&» 26.&\(\iota\) Cephei&\(31{,}81\)\\
&\(\omega\) Cephei (5 mag.)&\(29{,}53\)&&\(\lambda\) Draconis&\(30{,}54\)\\
&North Star&\(31{,}17\)::&May 10.&\(\lambda\) Draconis\begingroup\GaussNewcommand{\thefootnote}{*)}\raisebox{.65ex}{\footnotemark}\endgroup&\(31{,}70\)\\
» 17.&\(\alpha\) Ursae mai.&\(30{,}53\)&&\(\gamma\) Cephei&\(31{,}79\)\\
&North Star&\(29{,}58\)&» 11.&\(\gamma^2\) Ursae min.&\(32{,}54\)\\
» 18.&North Star&\(30{,}82\)&&\(\beta\) Ursae min.&\(32{,}84\)
\end{tabular}\par\endgroup\end{center}
\begingroup\GaussNewcommand{\thefootnote}{*)}\footnotetext{In between, almost always unfavorable in the morning hours; also kept away by my tiresome lectures.}\endgroup

\noindent\hspace*{\parindent}I would like to know how you would handle the final reduction of the observations if you had a similar experience. If one reverses the circle quite often, making the periods very short, the best course would probably be to take the (proper) mean of all determinations in each period as the place of the pole; but that cannot always be done. If, in a longer period, the place of the pole appears to vary a little, but one cannot establish \textls[120]{when} a change occurred or to what extent it came about gradually, it hardly seems possible to avoid \textls[120]{some arbitrariness} in the reduction. . . . . . .

To compare the results from our circles, I would like you to send me a few observations of \textsc{Maskelyne}'s stars[\begingroup\GaussNewcommand{\thefootnote}{**)}\footnotemark\GaussNewcommand{\thefootnote}{[**)}\footnotetext{\textsc{Maskelyne} published his catalog of 36 fundamental stars in 1805. The cells in the following table give the numbers of observations of these 36 stars.]}\endgroup]. I would send you several straightaway if I knew which ones you had chiefly observed. So that you are not in the same position, I copy out the Poll[\begingroup\GaussNewcommand{\thefootnote}{***)}\footnotemark\GaussNewcommand{\thefootnote}{[***)}\footnotetext{English term for ``register''.]}\endgroup] here as it stands today: \par\Needspace{14\baselineskip}\SourceLeaf{327}\HistoricalHead{322}{L}{PRACTICAL AND SPHERICAL ASTRONOMY. CORRESPONDENCE.}
\begin{center}\begingroup\setlength{\tabcolsep}{5pt}
\begin{tabular}{r|r|r|r|r|r|r|r|r@{\qquad}lr}
4&12&18&6&4&—&—&—&5&i.e. \(\gamma\) Pegasi&4 times\\
3&4&11&6&2&1&—&—&—&\(\alpha\) Arietis&3 »\\
4&11&12&4&2&—&—&—&3&\(\alpha\) Ceti&4 »\\
10&9&11&2&1&—&2&2&4&\(\alpha\) Tauri&10 » etc.\\\cline{1-9}
\multicolumn{9}{l}{Total 153 obs[ervations].}&&
\end{tabular}\par\endgroup\end{center}

\noindent\hspace*{\parindent}I pick Procyon at random; apparent zenith distance corrected for refraction alone, from your tables:
\begin{center}\begingroup\setlength{\tabcolsep}{4pt}
\begin{tabular}{rlr}
\multicolumn{3}{c}{First period, position of the pole \(321^\circ29'31\overset{\prime\prime}{,}87\)}\\
52&i.e. February 22.&\(45^\circ48'49\overset{\prime\prime}{,}68\)\\
58&&\(\phantom{45^\circ48'}49{,}23\)\\[.7ex]
\multicolumn{3}{c}{Second period, position of the pole \(38^\circ25'53\overset{\prime\prime}{,}54\)}\\
85&&\(314^\circ\ 6'37\overset{\prime\prime}{,}10\)\\
88&&\(\phantom{314^\circ\ 6'}36{,}06\)\\
89&&\(\phantom{314^\circ\ 6'}37{,}29\)\\
90&&\(\phantom{314^\circ\ 6'}36{,}42\)\\[.7ex]
\multicolumn{3}{c}{Third period, (data for the det[ermination] of the pole: above)}\\
106&&\(45^\circ48'46\overset{\prime\prime}{,}61\)\\
107&&\(\phantom{45^\circ48'}46{,}32\)\\
108&&\(\phantom{45^\circ48'}47{,}42\)\\
109&&\(\phantom{45^\circ48'}47{,}93\)\\
117&&\(\phantom{45^\circ48'}47{,}19\)\\
130&&\(\phantom{45^\circ48'}46{,}59.\)
\end{tabular}\par\endgroup\end{center}

\noindent\hspace*{\parindent}I do not yet venture to give a figure for my altitude of the pole; if the places of the pole in the 1st and 2nd periods could be combined, it would be \(51^\circ31'49\overset{\prime\prime}{,}16\). But I have reason to believe that the collimation error changed a little in the first few days after the first reversal; the weather did not let me observe circumpolar stars straightaway. The weather was more favorable at the second reversal, and for 13 stars I had observed before it I caught the very next culmination, the opposite one (this seems to me in general the surest way). Unfortunately, though, in the interval the reticle had been slightly disturbed (perhaps an insect or something else had fallen on it); apart from that, these 13 stars gave a mean of almost exactly \HistoricalHead{323}{R}{OBSERVATIONS WITH REICHENBACH'S MERIDIAN CIRCLE.}\SourceLeaf{328}\(51^\circ31'48\overset{\prime\prime}{,}00\). It goes without saying that this still includes any flexure \textls[120]{or any other} effect of gravity. As far as such effects are concerned, \textls[120]{each} instrument must be treated as an individual, and the effect must be determined by direct observation (though there is no hurry about it). It was only recently, in fact the very evening before I received your letter, that I made my first observation of the Pole Star in a water horizon, and I mean to repeat it often in future. It gave
\begin{center}\begingroup\fontsize{8.5}{11}\selectfont\setlength{\tabcolsep}{2pt}
\begin{tabular}{@{}l@{\quad}l@{}}
May 10. or \(130^{\mathrm{d}}12^{\mathrm{h}}56^{\mathrm{m}}\)&\\
\raisebox{.5\normalbaselineskip}{\(\left.\begin{array}{@{}rrrr@{}}\text{direct}&319^\circ&50'&20\overset{\prime\prime}{,}51\\\text{reflect[ed]}&220&5&3{,}99\end{array}\right\}\)}&\begin{tabular}{@{}rrrrl@{}}T[rue] Z[enith]—D[istance]&\(40^\circ\)&\(7'\)&\(21\overset{\prime\prime}{,}74\)&(roughly\\Decl[ination]&88&20&\(51{,}05\)&calculated)\\\cline{1-4}Latitude&51&31&\(47{,}21\)&\(-d\delta.\)\end{tabular}
\end{tabular}\par\endgroup\end{center}

\par\Needspace{7\baselineskip}\begin{center}\textsc{Bessel} to \textsc{Olbers}, 5 June 1820.\end{center}\nopagebreak[4]
\noindent\hspace*{\parindent}\{. . . . . . My investigations of the altitude of the pole now give on average, assuming the declination of the Pole Star, \(50\overset{\prime\prime}{,}18\); without a water horizon, \(51\overset{\prime\prime}{,}9\) for the altitude of the pole. . . . . . .\}

\par\Needspace{7\baselineskip}\begin{center}\textsc{Bessel} to \textsc{Gauss}, 1 June 1820.\end{center}\nopagebreak[4]
\noindent\hspace*{\parindent}\{With my warmest thanks for the many instructive things you tell me in your letter of 12 May, I send you here some series of observations of \textsc{Maskelyne}'s stars, which will now show how our circles compare: . . . . . .\}

[Observations follow of \(\alpha\) Aurigae, \(\beta\) Tauri, \(\alpha\) Canis mai., \(\alpha\) Geminorum, \(\alpha\) Canis min., \(\beta\) Geminorum, from 6 March to 25 May.]\par\bigskip\par\endgroup

%% ---- begin parts/reichenbach_letter9_328b_331a.tex (inlined; the line after its last line continues the line that input it)
\begingroup
\par\Needspace{11\baselineskip}\hypertarget{en-native-328b}{}\HistoricalHead{323}{R}{OBSERVATIONS WITH THE REICHENBACH MERIDIAN CIRCLE.}\HistoricalFoot{}{41\textsuperscript{*}}
\begin{center}\textsc{Gauss} to \textsc{Bessel}, 28 June 1820.\end{center}\nopagebreak[4]
\noindent\hspace*{\parindent}. . . . . . I was very interested in your observations of 6 stars. I send you here my observations of the same stars. Most seem to agree closely with yours, and my observations seem to give polar distances only about \(1''\) larger, except for Sirius, for which they give a polar distance a good \(7''\) larger. \HistoricalHead{324}{L}{PRACTICAL AND SPHERICAL ASTRONOMY. CORRESPONDENCE.}\SourceLeaf{329}Here are my observations[\begingroup\GaussNewcommand{\thefootnote}{*)}\footnotemark\GaussNewcommand{\thefootnote}{[*)}\footnotetext{Apparent places.]}\endgroup]. The date is given by the sidereal day count, so that, for example, 53 means the culmination on 23 February.
\begin{center}\begingroup\fontsize{9}{11}\selectfont\setlength{\tabcolsep}{1.35pt}
\adjustbox{max width=\linewidth}{%
}\par\endgroup\end{center}

\noindent\hspace*{\parindent}I have also added the observations of \(\alpha\) Virginis to date, in the hope that this may help clear up the large difference for Sirius. The refractions are all calculated from your table (which I have put into a somewhat different form for my own use).

For the even periods I entered straightaway the complements to \(360^\circ\) of what the instrument gave. The apparent zenith distance of the pole is
\begin{center}\begingroup\setlength{\tabcolsep}{3pt}
%
\par\endgroup\end{center}
\begingroup\GaussNewcommand{\thefootnote}{**)}\footnotetext{Except for the last (IV), which rests on very few observations of circumpolar stars and may be about \(1''\) too small.}\endgroup
\par\Needspace{4\baselineskip}\SourceLeaf{330}\HistoricalHead{325}{R}{OBSERVATIONS WITH THE REICHENBACH MERIDIAN CIRCLE.}
\noindent\hspace*{\parindent}All the observations above, except those of Capella, were calculated from \textsc{Harding}'s auxiliary table. I give only the means here\begingroup\GaussNewcommand{\thefootnote}{*)}\footnotemark\footnotetext{Reduced to the beginning of 1820 \textls[120]{without allowing for proper motion}.}\endgroup:
\begin{center}\begingroup\fontsize{9}{11}\selectfont\setlength{\tabcolsep}{2pt}
\begin{tabular}{@{}c|c|c|}\hline\hline
\(\beta\) Tauri&Sirius\begingroup\GaussNewcommand{\thefootnote}{**)}\raisebox{-1.8pt}{\footnotemark}\endgroup&Preceding Castor\\\hline\hline
\begin{tabular}[t]{@{}lrr@{}}
I.&3&\(28^\circ26'41\overset{\prime\prime}{,}24\)\\
II.&4&\(41{,}75\)\\
III.&4&\(40{,}97\)\\[.8ex]
G[\textsc{auss}]&11&\(28^\circ26'41\overset{\prime\prime}{,}33\)\\
B[\textsc{essel}]&&\(42{,}55\)\\
Diff[erence]&&\(+1{,}22\)
\end{tabular}&
\begin{tabular}[t]{@{}lrr@{}}
I.&5&\(-16^\circ28'35\overset{\prime\prime}{,}91\)\\
II.&10&\(36{,}01\)\\
III.&4&\(35{,}93\)\\
IV.&1&\(34{,}71\)\\[.8ex]
G.&20&\(-16^\circ28'35\overset{\prime\prime}{,}90\)\\
B.&&\(28{,}90\)\\
Diff.&&\(+7{,}00\)
\end{tabular}&
\begin{tabular}[t]{@{}lrr@{}}
I.&1&\(32^\circ16'20\overset{\prime\prime}{,}50\)\\
II.&5&\(21{,}67\)\\
III.&6&\(22{,}28\)\\[.8ex]
G.&12&\(32^\circ16'21\overset{\prime\prime}{,}88\)\\
B.&&\(23{,}20\)\\
Diff.&&\(+1{,}32\)
\end{tabular}
\end{tabular}\par\endgroup\end{center}
\begingroup\GaussNewcommand{\thefootnote}{**)}\footnotetext{From my observations of Sirius I found the probable error of a single observation \(=0\overset{\prime\prime}{,}61\).}\endgroup
\begin{center}\begingroup\fontsize{9}{11}\selectfont\setlength{\tabcolsep}{2pt}
\begin{tabular}{@{}c|c|c@{}}\hline\hline
Procyon&Pollux&Spica\\\hline\hline
\begin{tabular}[t]{@{}lrr@{}}
I.&2&\(5^\circ40'41\overset{\prime\prime}{,}07\)\\
II.&4&\(42{,}45\)\\
III.&8&\(42{,}39\)\\
IV.&2&\(43{,}39\)\\[.8ex]
G.&16&\(5^\circ40'42\overset{\prime\prime}{,}36\)\\
B.&&\(43{,}00\)\\
Diff.&&\(+0{,}64\)
\end{tabular}&
\begin{tabular}[t]{@{}lrr@{}}
II.&4&\(28^\circ27'5\overset{\prime\prime}{,}80\)\\
III.&10&\(6{,}41\)\\[.8ex]
G.&14&\(28^\circ27'6\overset{\prime\prime}{,}24\)\\
B.&&\(7{,}10\)\\
Diff.&&\(+0{,}86\)
\end{tabular}&
\begin{tabular}[t]{@{}lrr@{}}
III.&6&\(-10^\circ13'6\overset{\prime\prime}{,}67\)\\
IV.&4&\(4{,}22\)\\[.8ex]
G.&10&\(-10^\circ13'5\overset{\prime\prime}{,}69\)
\end{tabular}
\end{tabular}\par\endgroup\end{center}

\noindent\hspace*{\parindent}The weather has been extremely bad throughout June; I have managed only a couple of observations of circumpolar stars. On the whole your climate must be \textls[120]{much} better than ours. If I relied on the Pole Star alone for the place of the pole, I would not have had a single determination in a month (hardly even a \textls[120]{one-sided} one). For me, a number of standard stars is a real necessity. In favorable weather, by the way, I have found it quite practicable to observe the Pole Star by day too, by reflection in water; you will have seen a complete observation of this kind, which I made on 13 May, in our Gelehrte Anzeigen[, Werke VI, p. 429]. — I have made only 29 observations of the sun with the circle since I opened the diary. Most of the observations made at the same time with the transit instrument have yet to be reduced (since one wire or another is so often missed for the sun or the comparison stars, I put off the reduction until I could get the wire intervals of the new reticle from 25 complete observations of the Pole Star, a tally I reached only yesterday; for that very reason most of the right ascensions from the circle have not yet been reduced either). Compared with the Milan ephemerides, my observations, with few exceptions, put the sun a little farther north up to the solstice; three observations near the solstice, on the other hand, give:\SourceLeaf{331}\HistoricalHead{326}{L}{PRACTICAL AND SPHERICAL ASTRONOMY. CORRESPONDENCE AND POSTHUMOUS PAPERS.}
\[
\left.\begin{array}{rr}\text{June }20&-1\overset{\prime\prime}{,}54\\25&+0{,}64\\27&+0{,}23\end{array}\right\}\quad\text{Mean }-0\overset{\prime\prime}{,}22.
\]

\noindent\hspace*{\parindent}It seems, then, that the epoch in the solar tables now needs to be increased; but I cannot yet judge by how much, until the observations have been carried on long enough after the solstice and examined more closely. I suspect, though, that the increase will be at least as large as the one implied by your increase in the right ascensions of the fundamental stars, if not larger. . . . . . .\par\bigskip\par\endgroup

%% ---- begin parts/reichenbach_letters10_12_331b_333a.tex (inlined; the line after its last line continues the line that input it)
\begingroup
\par\Needspace{11\baselineskip}\hypertarget{en-native-331b}{}\HistoricalHead{326}{L}{PRACTICAL AND SPHERICAL ASTRONOMY. CORRESPONDENCE AND POSTHUMOUS PAPERS.}
\begin{center}\textsc{Bessel} to \textsc{Gauss}, 10 July 1820.\end{center}\nopagebreak[4]
\noindent\hspace*{\parindent}\{Your kind letter of 28 June drew my attention to an error for Sirius. . . . . . . With this error corrected, 23 observations, accurately reduced, give \(106^\circ28'33\overset{\prime\prime}{,}57\); if one leaves out two of them, made on 7 and 11 March when the instrument was still not in good enough order, they give \(33\overset{\prime\prime}{,}15\). For \(\alpha\) Virginis I find from 16 observations \(100^\circ13'5\overset{\prime\prime}{,}50\); for \(\alpha\) Leonis from 13 observations \(77^\circ9'24\overset{\prime\prime}{,}01\); for \(\beta\) Leonis from 14 observations \(74^\circ25'18\overset{\prime\prime}{,}21\). — I am just now reducing several more stars, so you can and will have further points of comparison.

In the meantime, everything points to your polar distances coming out a little larger than mine. The reason will no doubt emerge; but I would point out that apart from flexure there may be another small source of difference, which might be worth removing altogether so that we agree \textls[120]{perfectly} before we reach the final result. It probably makes some difference where one hangs the outside thermometer. . . . . . .

I have used the unbroken spell of cloudy weather to reduce some observations, and in particular I have tried to find the flexure. But two series of observations do not agree well: one gives me the flexure at the horizon \(=2''\) and the other \(=1''\). I cannot yet say precisely how far this lies outside what is probable, but I am continuing the investigation and \HistoricalHead{327}{R}{OBSERVATIONS WITH THE REICHENBACH MERIDIAN CIRCLE.}\SourceLeaf{332}hope to get fairly close to the truth soon, if only the weather finally changes; being able to observe by reflection in water during the day will help. Since 23 June I have not been able to observe the Pole Star in this way, as there have been only 3 culminations in clear but unsettled weather. I think, incidentally, that I shall have to increase my altitude of the pole to \(50\overset{\prime\prime}{,}7\) and decrease the declination in my tables by \(0\overset{\prime\prime}{,}30\). I cannot yet say whether this last change is right, since some series point just as definitely to a larger decrease as others do to the correctness of the tables, or even to a slight increase. It almost seems to me that what sets the two groups apart is that the nighttime culmination became a daytime culmination. In any event, it will be very risky to draw definitive results before a year is out. . . . On the evidence of my investigations so far, you must find the flexure in your instrument very nearly \(=0\), unless refraction makes a small difference. I am very eager to hear what your investigations actually give; but perhaps I will find a preliminary result in the paper you mention in the Gelehrte Anzeigen\begingroup\GaussNewcommand{\thefootnote}{*)}\footnotemark\GaussNewcommand{\thefootnote}{[*)}\footnotetext{Göttingische Gelehrte Anzeigen, No. 91, 5 June 1820; Werke VI, p. 429.]}\endgroup, which has not reached me yet. . . . . . .\}

\par\Needspace{7\baselineskip}\begin{center}\textsc{Bessel} to \textsc{Olbers}, 3 August 1820.\end{center}\nopagebreak[4]
\noindent\hspace*{\parindent}\{. . . . . . As soon as I had found the flexure of my instrument provisionally \(=1\overset{\prime\prime}{,}5\) and compared the corrected polar distances with those sent to me from Göttingen, I realized that the Göttingen instrument must have far less flexure; but I hardly believe it can be quite imperceptible. . . . . . .\}

\par\Needspace{7\baselineskip}\begin{center}\textsc{Gauss} to \textsc{Bessel}, 17 August 1820.\end{center}\nopagebreak[4]
\noindent\hspace*{\parindent}. . . . . . For some time now I have been observing the zenith stars that \textsc{Schumacher} observed at Lauenburg last year. I have observed each star 3 times or more in both positions of the instrument. I have finished 13 stars now and hope to finish the remaining 5 or 6 soon as well. I have now reduced them to the beginning of 1820 (using \HistoricalHead{328}{L}{PRACTICAL AND SPHERICAL ASTRONOMY. CORRESPONDENCE.}\SourceLeaf{333}your elements throughout). I think \textsc{Schumacher} told me that he had asked you, too, to observe these stars. Perhaps, then, you already have the data for comparison. Here are my results:
\begin{center}\begingroup\fontsize{10}{12}\selectfont\setlength{\tabcolsep}{2pt}
\begin{tabular}{@{}lrrrllr@{}}
47 Draconis&\(7^\circ\)&\(38'\)&\(26\overset{\prime\prime}{,}35\)&N.&I[ndex] E[rror]&\(2'17\overset{\prime\prime}{,}19\)\\
Cephei 2 Hev.&6&50&\(16{,}06\)&&&\(16{,}96\)\\
48 Draconis&6&2&\(55{,}95\)&&&\(17{,}36\)\\
53 Draconis&5&1&\(32{,}34\)&&&\(17{,}06\)\\
33 Cygni&4&29&\(25{,}71\)&&&\(18{,}35\)\\
49 Draconis&3&52&\(25{,}79\)&&&\(17{,}18\)\\
46 Draconis&3&49&\(49{,}51\)&&&\(16{,}62\)\\
51 Draconis&1&35&\(38{,}56\)&&&\(16{,}96\)\\
\(\kappa\) Cygni&1&30&\(37{,}18\)&&&\(17{,}20\)\\
20 Cygni&1&0&\(18{,}21\)&&&\(17{,}54\)\\
\(\iota\) Cygni&0&10&\(46{,}28\)&S.&&\(17{,}06\)\\
\(\iota'\) Cygni prec.&1&25&\(6{,}27\)&&&\(18{,}03\)\\
\(\theta\) Cygni&1&43&\(15{,}97\)&&&\(17{,}79\)\\\cline{2-7}
&\multicolumn{5}{r}{Mean of the c[ollimation] e[rror]}&\(2'17\overset{\prime\prime}{,}33\)
\end{tabular}\par\endgroup\end{center}
\noindent 
at the usual magnification of the meridian telescope, namely 220 times.

\noindent\hspace*{\parindent}My observations of circumpolar stars at the same time gave for the place of the pole (as far as I have calculated them so far)
\begin{center}\begingroup\fontsize{10}{12}\selectfont\setlength{\tabcolsep}{2pt}
\begin{tabular}{@{}lllrrrlrrr@{}}
Circle&to the&East&\(321^\circ\)&\(29'\)&\(31\overset{\prime\prime}{,}46\)&hence p[olar] a[ltitude]&\(51^\circ\)&\(31'\)&\(48\overset{\prime\prime}{,}79\)\\
»&»&West&38&25&\(54{,}03\)&&&&\(48{,}64\)\\\cline{7-10}
\multicolumn{7}{r}{Mean}&\(51^\circ\)&\(31'\)&\(48\overset{\prime\prime}{,}71\)
\end{tabular}\par\endgroup\end{center}
\noindent 
which still includes the flexure. In any case, that altitude differs by only \(0\overset{\prime\prime}{,}31\) from the one I derived by combining observations from the water horizon with direct ones, and that is so small a quantity that with a non-repeating instrument with a vernier scale one can probably \textls[120]{never} settle it.\par\bigskip\par\endgroup

%% ---- begin parts/reichenbach_letter13_333b_336.tex (inlined; the line after its last line continues the line that input it)
\begingroup
\par\Needspace{11\baselineskip}\hypertarget{en-native-333b}{}\HistoricalHead{328}{L}{PRACTICAL AND SPHERICAL ASTRONOMY. CORRESPONDENCE.}
\begin{center}\textsc{Gauss} to \textsc{Bessel}, 7 December 1820.\end{center}\nopagebreak[4]
\noindent\hspace*{\parindent}. . . . . . In reducing the observations to polar distances, on the other hand, I take the place of the pole to be \HistoricalHead{329}{R}{OBSERVATIONS WITH THE REICHENBACH MERIDIAN CIRCLE.}\HistoricalFoot{XI1.}{42}\SourceLeaf{334}constant only from one reversal to the next, and determine it by taking together \textls[120]{all} the circumpolar stars (roughly from the zenith to the pole) observed at both culminations during that time. If one always follows this procedure strictly, there is at least no need to fear a constant error in the end. My observations from February to September thus fall into 7 periods, and until then I had determined the place of the pole definitively only for the first 4. For a long time after my return, with a host of duties, some of them tiresome, waiting for me, I could find no time to reduce the other 3. So to get what remained of the reduction out of the way, I have also made use of the last two nights, and I will give you my final results at once. . . . . . .
\begin{center}\begingroup\setlength{\tabcolsep}{5pt}
\par\endgroup\end{center}

\noindent\hspace*{\parindent}The individual determinations always agree very well and show no trace of a difference with declination, which proves how excellent your refraction table is; even stars farther south, such as \(\alpha\) Cygni and \(\alpha\) Aurigae, always agree well enough, though I have never included them. As an example, here is the fifth period:
\begin{center}\begingroup\setlength{\tabcolsep}{5pt}
%
\par\endgroup\end{center}

\noindent\hspace*{\parindent}I have reduced the stars as follows: if the \HistoricalHead{330}{L}{PRACTICAL AND SPHERICAL ASTRONOMY. CORRESPONDENCE.}\SourceLeaf{335}star was observed \(a\) times in a period and the weight of the determination of the pole was \(=b\), I assign the declination the weight \(\dfrac{ab}{a+b}\). For example, [Piazzi] XX, 222 was observed once in the fifth period, three times in the sixth, and three times in the seventh, giving
\begin{center}%
\end{center}

\noindent\hspace*{\parindent}Usually the results[\begingroup\GaussNewcommand{\thefootnote}{*)}\footnotemark\GaussNewcommand{\thefootnote}{[*)}\footnotetext{For the stars observed by \textsc{Schumacher} at Lauenburg; cf. the letter to \textsc{Bessel} of 17 August 1820, p. 327.]}\endgroup] from different periods agree quite well; only for a couple of stars (when the air was also quivering rather strongly) are they [the differences] larger, namely:
\begin{center}\begingroup\setlength{\tabcolsep}{4pt}
%
\par\endgroup\end{center}

\noindent\hspace*{\parindent}Here, then, are my final results[\begingroup\GaussNewcommand{\thefootnote}{*)}\footnotemark[\value{footnote}]\endgroup]; I have added the date for which the mean holds, as the proper motion has not yet been subtracted. I have also included \(\alpha\) Lyrae and \(\alpha\) Cygni:
\begin{center}\begingroup\fontsize{9.5}{12}\selectfont\setlength{\tabcolsep}{2pt}
%
\par\endgroup\end{center}

\noindent\hspace*{\parindent}For \(\alpha\) Cygni there are also two earlier determinations, which give
\begin{center}\(44^\circ38'30\overset{\prime\prime}{,}37\)\quad [Weight] \(2{,}0\)\quad Apr[il] 9.\end{center}
\noindent Earlier, too, \(\eta\) Cephei was observed as a circumpolar star in the first period:
\begin{center}Decl[ination] \(61^\circ8'31\overset{\prime\prime}{,}92\)\quad Weight \(=4{,}8\)\quad 29 Febr[uary].\end{center}
\noindent So were several of your other stars, \(\delta\), \(\varepsilon\), \(\zeta\) Cephei and \(c\) Lacertae, whose results I cannot put together in the same way today for lack of time. I will likewise leave the full results for \textsc{Maskelyne}'s stars to follow later. . . . . . .

I do not venture to say anything yet about the differences in our declinations; first we must compare many more observations. How fortunate we would have thought ourselves only a few years ago to have \textls[120]{such} agreement, especially with an instrument of such small dimensions, which does not repeat and whose weak point, after all, is still the reading. . . . . . .

. . . . . . To make it easier for you to check whether one of us may have made an error in reduction for Piazzi XXI. 32, which differs the most, I also set out the individual observations for it here. . . . . . .
\par\endgroup

%% ---- begin parts/reichenbach_letters14_18_337_338a.tex (inlined; the line after its last line continues the line that input it)
\par\begingroup
\par\Needspace{10\baselineskip}\SourceLeaf{337}\HistoricalHead{332}{L}{PRACTICAL AND SPHERICAL ASTRONOMY. CORRESPONDENCE.}
\begin{center}\textsc{Bessel} to \textsc{Olbers}, 8 February 1821.\end{center}\nopagebreak[4]
\noindent\hspace*{\parindent}\{. . . . . . I think you will be glad to know exactly how \textsc{Pond}'s polar distances compare with those my instrument gives. . . . . . .

. . . . . . There is not the slightest doubt, then, that \textsc{Pond}'s polar distances are all too small, since even mine still have to be increased by about \(1''\times(\cos\varphi+\sin\mathrm{ZD})\). . . . . . .\}

\par\Needspace{7\baselineskip}\begin{center}\textsc{Gauss} to \textsc{Bessel}, 11 March 1821.\end{center}\nopagebreak[4]
\noindent\hspace*{\parindent}I would have answered your . . . . . . letter of 28 December sooner if I had not wanted to include the results of my observations of the fundamental stars in 1820. \textsc{Harding} has only just finished the auxiliary table he began a year ago, and so I hasten to give you these results now, but for you alone, as I reserve the right to publish them shortly myself. In assigning the weights, I took into account the number of observations from which the place of the pole was determined in each period, taking the weight of a single zenith distance, as such, as the unit. The differences from the figures you sent me from your observations are so small, and anything constant shows through so faintly, that our instruments may be considered to be nearly in agreement. . . . . . .

[A table follows, whose figures are used in the compilation below on p. 346.]

\par\Needspace{7\baselineskip}\begin{center}\textsc{Bessel} to \textsc{Olbers}, 9 April 1821.\end{center}\nopagebreak[4]
\noindent\hspace*{\parindent}\{. . . . . . The constant difference between the declinations of southern stars observed here and in Göttingen now seems to have vanished altogether; at least the figures \textsc{Gauss} has now sent me for the fundamental stars agree almost perfectly with mine and differ only by a few tenths of a second \(+\) and \(-\). Repeating the observations will let us take this still further; but our chief attention must always be on the constant errors, since \HistoricalHead{333}{R}{OBSERVATIONS WITH THE REICHENBACH MERIDIAN CIRCLE.}\SourceLeaf{338}only knowing them can give the determination its interest and value. . . . . . .\}

\begin{center}\textsc{Bessel} to \textsc{Gauss}, 19 April 1821.\end{center}\nopagebreak[4]
\noindent\hspace*{\parindent}\{I was struck to see from your kind letter of 11 March that our declinations of the fundamental stars now agree, since they had seemed not to before. It shows, though, that it is always risky to base a result on a few observations all made in \textls[120]{one} season, even when the random errors of observation are very small. Time will have to tell how our joint observations of these stars can now be reconciled with the flexure, which does seem to differ between our instruments. Here are the differences for the stars I did not give you before: (observations from 1820)[\begingroup\GaussNewcommand{\thefootnote}{*)}\footnotemark\GaussNewcommand{\thefootnote}{[*)}\footnotetext{These are used on p. 346.]}\endgroup]. . . . . . .\}

\par\Needspace{7\baselineskip}\begin{center}\textsc{Olbers} to \textsc{Gauss}, 22 January 1824.\end{center}\nopagebreak[4]
\noindent\hspace*{\parindent}\{. . . . . . The small difference in the altitude of the pole at Munich, averaging \(1\overset{\prime\prime}{,}89\), reminded me that I once heard (I no longer remember from whom; it was not from \textsc{Bessel} himself) that \textsc{Bessel} thinks your altitude of the pole at Göttingen is \(1\tfrac{1}{2}''\) too large. If \textsc{Bessel} really believes this or has said it, it can surely only be because you had good reasons not to use \textsc{Bessel}'s refraction. . . . .\}\par\bigskip\par\endgroup

%% ---- begin parts/reichenbach_letters19_21_338b_342.tex (inlined; the line after its last line continues the line that input it)
\begingroup
\par\Needspace{11\baselineskip}\hypertarget{en-native-338b}{}\HistoricalHead{333}{R}{OBSERVATIONS WITH THE REICHENBACH MERIDIAN CIRCLE.}
\begin{center}\textsc{Gauss} to \textsc{Olbers}, 1 February 1824.\end{center}\nopagebreak[4]
\noindent\hspace*{\parindent}. . . . . . I was very much surprised by the passage in your next-to-last letter in which you say that \textsc{Bessel} is supposed to have said he thinks my altitude of the pole \(1\overset{\prime\prime}{,}5\) too large. You put it as though you doubt whether he really said it, and accept it only on the assumption that I had reasons not to use his refraction. But that assumption does \textls[120]{not} hold, and \textsc{Bessel} \textls[120]{knows} that I have \HistoricalHead{334}{L}{PRACTICAL AND SPHERICAL ASTRONOMY. CORRESPONDENCE.}\SourceLeaf{339}used his refraction, even though his reasons have by no means convinced me that it is necessary to take the \textls[120]{outside} temperature as the basis. For the sake of uniformity, however, that is what I have in fact done so far.

As for my altitude of the pole, it is of course hypothetical in that I have not yet investigated the flexure of the telescope sufficiently. If that flexure is neglected, I cannot take \textls[120]{anything} off my altitude of the pole on the evidence of the 1820 observations. I certainly do not think it unnecessary to investigate the flexure for myself; I have merely put it off until I have the \textls[120]{time} for it. If I have nevertheless set it \(=0\) so far, it was
\par\noindent\hspace*{\parindent}1) because the few observations from the water horizon show no perceptible flexure,
\par\noindent\hspace*{\parindent}2) because \textsc{Bessel}'s declinations of the southern stars (fundamental stars) agree very well with mine.

It is not \textls[120]{in itself} impossible that numerous observations might show a flexure that is not altogether imperceptible and perhaps give an altitude of the pole \(1''\) smaller than mine. But \textls[120]{then} \textls[120]{all my} determinations for the fundamental stars would lie farther south than \textsc{Bessel}'s, and I have absolutely no reason to think mine less accurate than \textsc{Bessel}'s.

In any case, I cannot see even the slightest reason to lower my altitude of the pole in the fact that transferring it to Munich by geodetic measurements gives \(1\overset{\prime\prime}{,}7\) more than the measurements there. . . . . . .

Besides, when you consider what an enormous amount of work it takes to reduce an uncertainty of \(1''\) to an uncertainty of \(\tfrac{1}{2}''\), and utterly mindless work in itself at that, you begin to doubt whether the end is worth as much as the means, and whether you can justify devoting a large part of the energies of a human life to it. . . .

\par\Needspace{7\baselineskip}\begin{center}\textsc{Gauss} to \textsc{Olbers}, 2 February 1824.\end{center}\nopagebreak[4]
\noindent\hspace*{\parindent}I really must . . . . . return today to the altitude of the pole at my observatory.
\par\Needspace{4\baselineskip}\SourceLeaf{340}\HistoricalHead{335}{R}{OBSERVATIONS WITH THE REICHENBACH MERIDIAN CIRCLE.}
Yesterday I wrote to you that, 1) \textls[120]{if my instrument has no flexure}, I cannot take anything off my altitude of the pole \(51^0\,31'\,48\overset{\prime\prime}{,}7\), 2) that I certainly do not think appreciable flexure impossible in itself, since the very few observations made so far from the water horizon (which, strictly speaking, did suggest a \textls[120]{small} flexure in the sense that the instrument gives zenith distances too small) fall far short of what is needed to decide the matter, 3) that if there were flexure, however (in the sense I have mentioned, a \textls[120]{negative} flexure), it would destroy the agreement of my declinations of the fundamental stars with \textsc{Bessel}'s and make mine come out farther south, and that for \textls[120]{this} reason I have always thought until now that the flexure cannot be appreciable, since I know that I made my own observations carefully and that they agree beautifully with one another.

As you see, one half of my argument rests on the very confidence I have in \textsc{Bessel}'s determinations.

But today things look quite different.

My declinations of the fundamental stars agreed beautifully with \textsc{Bessel}'s, without showing any tilt either way, according to the list of declinations that \textsc{Bessel} sent me about 3 years ago in a letter[\begingroup\GaussNewcommand{\thefootnote}{*)}\footnotemark\GaussNewcommand{\thefootnote}{[*)}\footnotetext{In the letter of 19 April 1821, p. 333.]}\endgroup]. I have always kept \textls[120]{that} in mind and never thought of comparing it with the list printed later. In fact, until now I had not even had vol. 7 of \textsc{Bessel}'s observations bound, as I had been content just to look through the introduction without comparing the figures with the letters.

But today I get this volume back from the binder and see that these declinations are all \textls[120]{quite different} from those in the letter. Of the 35 fundamental stars (I did not observe \(\alpha^2\) Capricorni at all), 34 are now farther north in my results, and only one, \(\alpha'\) Capricorni, which I observed only once, is \(0\overset{\prime\prime}{,}16\) farther south.

My argument falls away, then, and I now consider it, \textls[120]{again trusting \textsc{Bessel}'s determinations}\begingroup\GaussNewcommand{\thefootnote}{**)}\footnote{For my declinations, uncorrected for flexure, differ from \textsc{Bessel}'s in the same direction, though not by as much as those of \textls[120]{all the other} astronomers, \textsc{Piazzi}, \textsc{Brinkley}, \textsc{Oriani} and \textsc{Pond}.}\endgroup, \textls[120]{highly} \HistoricalHead{336}{L}{PRACTICAL AND SPHERICAL ASTRONOMY. CORRESPONDENCE.}\SourceLeaf{341} \textls[120]{probable} that all my zenith distances are too small and the altitude of the pole too large.

My circumpolar stars, too, all determined quite independently of the altitude of the pole from their upper and lower culminations, agree with this. In 1820 I determined 37 such polar distances; of these, 17 are ones \textsc{Bessel} also has, and of those there are 14 for which my polar distance is smaller than \textsc{Bessel}'s, as negative flexure in my instrument would require. The three for which my polar distance is \textls[120]{larger} are
\begin{center}\begin{tabular}{@{}lr@{}}
North Star & \(+0\overset{\prime\prime}{,}16\)\\
\(\zeta\) Ursae min. & \(+0{,}95\)\\
\(\beta\) Ursae min. & \(+0{,}64\)
\end{tabular}\end{center}
\noindent 
all still closer to the pole, where flexure cannot show that effect so distinctly. For the Pole Star the difference is nearly 0 anyway, and for \(\zeta\) Ursae min. I have only 2 observations (for \(\beta\), the weight of \(12{,}6\) observations).

For the time being I will try to derive the flexure by comparison with \textsc{Bessel}'s determination[\begingroup\GaussNewcommand{\thefootnote}{*)}\footnotemark\GaussNewcommand{\thefootnote}{[*)}\footnotetext{Cf. note 5 and the letter to \textsc{Bessel} of 14 March 1824, p. 338.]}\endgroup], until I have the time and opportunity to determine it directly myself.

\par\Needspace{18\baselineskip}If I were to adopt \textsc{Bessel}'s declinations for the zenith stars I observed in August 1820, those stars would give the following result for my altitude of the pole:
\begin{center}\begingroup\fontsize{9.5}{12}\selectfont\setlength{\tabcolsep}{5pt}
\begin{tabular}{@{}lr@{\hspace{15pt}}lr@{}}
\(\eta\) Cephei & \(51^0\,31'\,46\overset{\prime\prime}{,}82\) & P[\textsc{iazzi}] XX. 391 & \(51^0\,31'\,46\overset{\prime\prime}{,}73\)\\
P[\textsc{iazzi}] XX. 222 & \(47{,}56\) & 51 Drac[onis] & \(46{,}76\)\\
47 Drac[onis] & \(47{,}52\) & \(\kappa\) Cygni & \(46{,}82\)\\
Ceph[ei] 2 Hev. & \(47{,}65\) & P[\textsc{iazzi}] XXI. 32 & \(46{,}54\)\\
48 Drac[onis] & \(46{,}72\) & 20 Cygni & \(46{,}32\)\\
53 Dracon[is] & \(46{,}94\) & \(\iota\) Cygni & \(46{,}36\)\\
33 Cygni & \(46{,}60\) & \(c'\) Cygni pr[ec]. & \(47{,}01\)\\
49 Dracon[is] & \(46{,}77\) & \(\prime\prime\)\quad foll. & \(46{,}70\)\\
46 Dracon[is] & \(47{,}46\) & \(\theta\) Cygni & \(46{,}17\)\\
 & & \(\omega'\) Cygni & \(47{,}53\)\\\hline
\multicolumn{3}{@{}l}{Mean without regard to the num[ber] o[f] o[bservations]} & \(51^0\,31'\,46\overset{\prime\prime}{,}84\)
\end{tabular}\endgroup\end{center}
\par\Needspace{4\baselineskip}\SourceLeaf{342}\HistoricalHead{337}{R}{OBSERVATIONS WITH THE REICHENBACH MERIDIAN CIRCLE.}\HistoricalFoot{XI1.}{43}
Were \textsc{Bessel}'s declinations absolutely accurate, something this fine agreement can of course do \textls[120]{nothing at all} in itself to prove, the ``\textls[120]{mean}'' error to be feared in this final result would be \(=0\overset{\prime\prime}{,}104\), or the so-called probable error \(=0\overset{\prime\prime}{,}07\).

The Munich altitude of the pole would thus be in complete agreement. But I repeat that I can see \textls[120]{in that} absolutely \textls[120]{no grounds at all} for absolute correctness. . . . . . .

\par\Needspace{7\baselineskip}\begin{center}\textsc{Gauss} to \textsc{Olbers}, 28 February 1824[\begingroup\GaussNewcommand{\thefootnote}{*)}\footnotemark\GaussNewcommand{\thefootnote}{[*)}\footnotetext{Cf. Note 5, p.~348.]}\endgroup].\end{center}\nopagebreak[4]
\noindent\hspace*{\parindent}. . . . . . If I assume that \textsc{Bessel}'s determination of the flexure of the telescope on his meridian circle is correct, then by comparing 34 fundamental stars observed in 1820 I get for the flexure of the telescope on mine
\[
=1\overset{\prime\prime}{,}51\sin z,
\]
\noindent 
which is to be added to the observed zenith distance. For the altitude of the pole I then find from all the observations of circumpolar stars in 1820
\[
51^0\,31'\,47\overset{\prime\prime}{,}92\quad\text{or}\quad51^0\,31'\,48\overset{\prime\prime}{,}03,
\]
\noindent 
according as the number of observations in each period is or is not taken into account. I will therefore take \(51^0\,31'\,48\overset{\prime\prime}{,}0\) for the present, until I can make a completely independent determination of the flexure. No appreciable change can be made in this result without destroying the agreement between \textsc{Bessel}'s observations and mine in 1820. Since the \textsc{Repsold} circle is not set up in any case and is not likely to be set up again anytime soon, with the zenith sector in its place, I am now having an arrangement made to use the fine microscopes from that circle to check the graduations of the \textsc{Reichenbach} circle. For now, though, there will probably be no question of putting it to use before next winter. . . . . . .
\par\endgroup

%% ---- begin parts/reichenbach_letters22_27_343_347.tex (inlined; the line after its last line continues the line that input it)
\par\begingroup\setlength{\emergencystretch}{3em}\tolerance=1000
\par\Needspace{10\baselineskip}\SourceLeaf{343}\HistoricalHead{338}{L}{PRACTICAL AND SPHERICAL ASTRONOMY. CORRESPONDENCE.}
\begin{center}\textsc{Gauss} to \textsc{Bessel}, 14 March 1824.\end{center}\nopagebreak[4]
\noindent\hspace*{\parindent}. . . . . . I had so far taken the altitude of the pole at this observatory \(=51^0\,31'\,48\overset{\prime\prime}{,}7\). This figure rests on the entire body of the very numerous observations of circumpolar stars from 1820, which agree beautifully with one another, taking the flexure of the telescope \(=0\). What led me to that assumption, which in any case was only to be provisional, was

1) the few observations by reflection, which showed only quite insignificant flexure, but still more

2) the fine agreement of my declinations of the fundamental stars with yours \textls[120]{as given in an earlier letter}[\begingroup\GaussNewcommand{\thefootnote}{*)}\footnotemark\GaussNewcommand{\thefootnote}{[*)}\footnotetext{Of 19 April 1821, p. 333.]}\endgroup] \textls[120]{you sent me}.

What I had quite overlooked since then was that your printed declinations differ considerably from those and are all farther south than mine.

Lately, for lack of sufficient direct determinations of the flexure, I have tried to derive it by comparing my declinations with yours[\begingroup\GaussNewcommand{\thefootnote}{**)}\footnotemark\GaussNewcommand{\thefootnote}{[**)}\footnotetext{Cf. note 5, p. 348.]}\endgroup]. My altitude of the pole from all the observations of circumpolar stars is
\[
51^0\,31'\,48\overset{\prime\prime}{,}78-0\overset{\prime\prime}{,}570f
\]
\noindent 
or
\[
51\quad31\quad48{,}89-0{,}569f,
\]
\noindent 
according as I do or do not take the number of measurements in each period between reversals into account. \(f\) denotes the coefficient of flexure, so that the true zenith distance [is]
\[
=z\,\text{obs.}+f\sin z.
\]
\noindent 
The part that depends on \(\cos z\), if there is one at all, disappears almost entirely when the observations in both positions of the circle are combined.

Comparing 33 fundamental stars as determined by you and by me gives
\[
f=+1\overset{\prime\prime}{,}51
\]
\noindent 
and with it the altitude of the pole
\[
51^0\,31'\,47\overset{\prime\prime}{,}92\quad\text{or}\quad51^0\,31'\,48\overset{\prime\prime}{,}03.
\]
\par\Needspace{4\baselineskip}\SourceLeaf{344}\HistoricalHead{339}{R}{OBSERVATIONS AT THE REICHENBACH MERIDIAN CIRCLE.}\HistoricalFoot{}{43*}
Your declinations and mine are then in excellent agreement. The declinations of the circumpolar stars also agree very well then.

\textsc{Schumacher} writes to me that when you combined your observations of the zenith stars from January---February of this year with the altitude of the pole at Königsberg and compared them with my observations of the same stars, you found the altitude of the pole at Göttingen even more than \(2''\) smaller. I cannot make sense of that. The altitude of the pole \(51^0\,31'\,46''\) is decidedly incompatible with the observations of 1820 unless quite enormous differences are to emerge between the declinations of the fundamental stars. I would ask you, by the way, \textls[120]{for the purpose of determining the amplitude} between Göttingen and Königsberg, to refer the observations you made for it to the zenith alone as well, and to keep the place of the pole out of it altogether.

I have noticed a few other things about flexure that seem to call for a thorough look, but I am unlikely to get to them, if at all, before next winter. Then, before anything else, I will check the graduations carefully.

\par\Needspace{7\baselineskip}\begin{center}\textsc{Bessel} to \textsc{Olbers}, 25 March 1824.\end{center}\nopagebreak[4]
\noindent\hspace*{\parindent}\{. . . . . . You will know that the doubt about \textsc{Schumacher}'s altitude of the pole has now been completely cleared up. My observations in January give
\[
\begin{array}{llll}
\text{Göttingen} & 54^0\,42'\,50\overset{\prime\prime}{,}4 & -3^0\,11'\,4\overset{\prime\prime}{,}19 & =51^0\,31'\,46\overset{\prime\prime}{,}21\\
\text{Altona} & \qquad\text{»} & -1\ \ 10\ \ 5,48 & =53\ \ 32\ \ 44,92.
\end{array}
\]
The earlier joint observations with \textsc{Gauss} gave \(46\overset{\prime\prime}{,}88\) for Göttingen. But when \textsc{Gauss} reduces his observations of 1820 with the flexure he found by comparing my declinations, he gets about \(48''\), so there is still a difference, which is unexplained so far and presumably comes from the flexure not following quite regularly the law it would have to follow if it were of such a kind that it could be canceled everywhere by fixed counterweights. . . . . . .\}
\par\Needspace{10\baselineskip}\SourceLeaf{345}\HistoricalHead{340}{L}{PRACTICAL AND SPHERICAL ASTRONOMY. CORRESPONDENCE.}
\begin{center}\textsc{Gauss} to \textsc{Olbers}, 3 May 1824.\end{center}\nopagebreak[4]
\noindent\hspace*{\parindent}. . . . . . The fine weather that held for a while prompted me to observe the Pole Star at both culminations, both directly and in the \(\nabla\)-horizon[\begingroup\GaussNewcommand{\thefootnote}{*)}\footnotemark\GaussNewcommand{\thefootnote}{[*)}\footnotetext{\(\nabla=\) water.]}\endgroup]. The observations are already quite numerous. Yesterday the result stood as follows:
\begin{center}\small\setlength{\tabcolsep}{4pt}
\begin{tabular}{@{}cccccrcrc@{}}
Altitude of the pole & from & the & upper & culmination & \(51^0\,31'\,47\overset{\prime\prime}{,}812\), & weight & 30,1 & obs.\\
» & » & » & lower & » & \(51\phantom{^0}\,31\phantom{'}\,47{,}465\), & » & 27,4 & »\\
\hline
\multicolumn{5}{r}{Altitude of the pole} & \(51^0\,31'\,47\overset{\prime\prime}{,}638\), & weight & 57,4 & obs.
\end{tabular}
\end{center}
Correction to the declination in \textsc{Schumacher}'s auxiliary tables \(=-0\overset{\prime\prime}{,}173\), weight ditto.

But these measurements were all made in a single position of the circle, so (apart from the graduation errors) they still include the effect of \(y\), if we assume that the correction to the zenith distance \(z\) for flexure has the form
\[
x\sin z+y\cos z.
\]
\par\Needspace{14\baselineskip}But by the nature of the matter this \(y\), if it is anything at all, can only be a very small quantity. To eliminate it I reversed the circle yesterday, but now the weather has turned bad. --- The following table shows how well the individual results agree:

Altitude of the pole from the upper culmination:
\begin{center}
\(\left.\begin{array}{@{}lrrlr@{}}
\text{April} & 20. & 51^0\,31'\,47\overset{\prime\prime}{,}265, & \quad\text{weight} & 2{,}66\\
 & 21. & 47{,}925\phantom{,} & & 6{,}86\\
 & 27. & 47{,}765\phantom{,} & & 6{,}86\\
 & 28. & 47{,}688\phantom{,} & & 6{,}86\\
\text{May} & 1. & 48{,}173\phantom{,} & & 6{,}86
\end{array}\right\}\)\ \begin{tabular}{@{}l@{}}Correction for the\\ position of the water\\ vessel \(-0\overset{\prime\prime}{,}021\).\end{tabular}
\end{center}
\par\Needspace{8\baselineskip}From the lower culmination:
\begin{center}
\(\left.\begin{array}{@{}lrrlr@{}}
\text{April} & 21. & 51^0\,31'\,47\overset{\prime\prime}{,}185, & \quad\text{weight} & 6{,}86\\
 & 25. & 47{,}335\phantom{,} & & 6{,}86\\
 & 29. & 47{,}942\phantom{,} & & 6{,}86\\
\text{May} & 1. & 47{,}494\phantom{,} & & 6{,}86
\end{array}\right\}\)\ \begin{tabular}{@{}l@{}}Correction for the\\ position of the water\\ vessel \(-0\overset{\prime\prime}{,}024\).\end{tabular}
\end{center}
\par\Needspace{4\baselineskip}\SourceLeaf{346}\HistoricalHead{341}{R}{OBSERVATIONS AT THE REICHENBACH MERIDIAN CIRCLE.}
The principles of my \textit{Theoria} \textit{Combinationis} \textit{Errorum} would give from these observations a mean error of a single observation \(=0\overset{\prime\prime}{,}764\), and a mean error of the altitude of the pole (still leaving the graduation errors and \(y\) aside)
\[
=0\overset{\prime\prime}{,}101,
\]
\noindent 
or a probable error
\[
=0\overset{\prime\prime}{,}068.
\]
But there are not yet enough observations to determine the mean error of a single observation. I have had an apparatus made to check the graduations, but I will not now be able to use it before next fall.

\par\Needspace{7\baselineskip}\begin{center}\textsc{Bessel} to \textsc{Gauss}, 14 June 1824.\end{center}\nopagebreak[4]
\{. . . . . . I had the same thought myself, just after I sent my first communication to \textsc{Schumacher}: it would be better to reduce the zenith stars independently of the place of the pole. I sent on what I found that way by the next post, and you will have known it for some time. Heaven knows where the difference of \(1\overset{\prime\prime}{,}8\) comes from. Your earlier observations (of the Lauenburg stars) give only \(1\overset{\prime\prime}{,}1\), to be sure, but even that is too much. Could it be that the law that flexure follows the sine of the zenith distance is wrong? --- It is certainly possible, but what a new difficulty that would present! --- When you are back in Göttingen, I will be glad to make new corresponding observations. . . . . . .\}

\par\Needspace{22\baselineskip}\begin{center}\textsc{Gauss} to \textsc{Bessel}, 2 July 1828.\end{center}\nopagebreak[4]
To determine the absolute altitude of the pole, I made a new series of observations of the Pole Star this spring, more numerous than the earlier ones, with readings made by microscope and all 136 observations confined to 4 different pairs of graduation marks. The agreement of the observations with one another is extraordinarily satisfying; without taking the graduation errors into account, the final result will be \textls[120]{a little} (a few tenths of a second) \HistoricalHead{342}{L}{PRACTICAL AND SPHERICAL ASTRONOMY.\quad CORRESPONDENCE AND POSTHUMOUS PAPERS.}\SourceLeaf{347}\tolerance=9999\emergencystretch=6em\relax smaller than the one in the \textls[120]{announced} \textls[120]{memoir}[\begingroup\GaussNewcommand{\thefootnote}{*)}\footnotemark\GaussNewcommand{\thefootnote}{[*)}\footnotetext{\textit{Bestimmung des Breitenunterschiedes zwischen den Sternwarten von Göttingen und Altona}, Werke IX, p. 1.]}\endgroup], and if the graduation errors are calculated from the formula given there, a few tenths larger. At the moment the circle has been taken down because of a repair in the room; once it is set up again I will check the individual errors of those 4 diameters as carefully as possible, as well as the value of a turn for each microscope screw, so as to settle the altitude of the pole here definitively and bring the whole undertaking to a close.

The flexure of the telescope in the vertical position again comes out with the same sign as in the paper[\begingroup\GaussNewcommand{\thefootnote}{*)}\footnotemark\endgroup] and with nearly the same magnitude; the probable error still in it is much smaller than the error found, and since this determination is independent of the graduation errors, I take the result to be real. . . . .

\par\Needspace{15\baselineskip}\bigskip
\begin{center}\rule{0.8\linewidth}{0.4pt}\\[2pt]{\small [Correspondence between \textsc{Gauss} and \textsc{Schumacher}, second volume, Altona 1830.]}\\[-4pt]\rule{0.8\linewidth}{0.4pt}\end{center}\nopagebreak[4]

\begin{center}\textsc{Gauss} to \textsc{Schumacher} [Göttingen, July 1827].\end{center}\nopagebreak[4]
\noindent\rlap{\raisebox{-2.0cm}[0pt][0pt]{\GaussFigure{e-044}{\begin{tikzpicture}[x=0.65cm,y=0.65cm,line width=0.6pt]
\begin{scope}
\clip (2.10,1.63) -- (5.60,1.60) -- (6.25,1.32) -- (6.25,0.88) -- (1.43,0.92) -- (1.43,1.35) -- cycle;
\foreach \i in {0,0.09,...,6.5} {\draw[line width=0.3pt] (1.0+\i,0.6) -- ++(1.3,1.3);}
\end{scope}
\draw (2.10,1.63) -- (5.60,1.60);
\draw (2.35,2.35) -- (0.57,2.35) -- (0.57,0.38) -- (7.12,0.38) -- (7.12,2.32) -- (5.32,2.32) -- (5.32,1.85) -- (6.25,1.32) -- (6.25,0.88) -- (1.43,0.92) -- (1.43,1.35) -- (2.35,1.85) -- cycle;
\draw (2.63,0.38) -- (2.85,0.05) -- (4.80,0.03) -- (5.00,0.38);
\end{tikzpicture}}}}\parshape 7 0pt \linewidth 0.34\linewidth 0.66\linewidth 0.34\linewidth 0.66\linewidth 0.34\linewidth 0.66\linewidth 0.34\linewidth 0.66\linewidth 0.34\linewidth 0.66\linewidth 0pt \linewidth\hspace*{\parindent}. . . . . I have had a new vessel of this shape turned for the mercury for the nadir observations, in which the whole surface of the mercury stays wonderfully flat; the image of the reticle is considerably brighter and finer in it than in the previous one. . . . . . . .

\bigskip
\begin{center}\rule{0.25\linewidth}{0.4pt}\end{center}
\tolerance=1000\emergencystretch=3em
\par\endgroup

%% ---- begin parts/reichenbach_nachlass_I_348_355.tex (inlined; the line after its last line continues the line that input it)
\clearpage\begingroup\setlength{\emergencystretch}{3em}\tolerance=1000
\SourceLeaf{348}\NoSourceHead
\begin{center}
{\LARGE\bfseries\textls[200]{POSTHUMOUS PAPERS.}}

\smallskip
{\large [I.]}

\smallskip
{\large\bfseries RESULTS OF THE OBSERVATIONS WITH THE REICHENBACH CIRCLE FOR THE INDIVIDUAL STARS.}

\smallskip
\rule{.7\textwidth}{.4pt}\\[2pt]
{\small [Compiled from the observation book Pe (27) and a single slip of paper.]}\\[-2pt]
\rule{.7\textwidth}{.4pt}

\smallskip
{\large [1.]}

\smallskip
{\large [Declinations of circumpolar stars for the mean equinox 1820,0; overall result.]}
\end{center}\nopagebreak[4]

\begingroup\setlength{\tabcolsep}{1.65pt}\noindent\resizebox{\textwidth}{!}{%
}\par\endgroup

\begingroup\footnotesize\noindent\rule{.25\textwidth}{.4pt}

\noindent[*) Observed with the \textsc{Repsold} meridian circle.]\quad[**) 1817.]\quad[***) 1820 ?]\quad[\dag) 1813.]

\noindent[\(p=\) weight, \(E=\) epoch.]
\par\endgroup
\clearpage\SourceLeaf{349}\HistoricalHead{344}{L}{PRACTICAL AND SPHERICAL ASTRONOMY. POSTHUMOUS PAPERS.}
\begin{center}{\large [2.]}\\[4pt]{\large [Observations of the circumpolar stars in both culminations;}\end{center}\nopagebreak[4]
\begingroup\fontsize{8.4}{12}\selectfont\setlength{\tabcolsep}{1.35pt}\noindent\makebox[\linewidth][c]{\adjustbox{max width=\linewidth}{
}}\par\endgroup
\nobreak\smallskip
\noindent\rule{0.25\textwidth}{0.4pt}\par\smallskip
{\small\hspace*{\parindent}[$P$ = place of the pole, corresponding to the index error.]}
\clearpage\SourceLeaf{350}\HistoricalHead{345}{R}{RESULTS OF THE OBSERVATIONS WITH THE REICHENBACH CIRCLE.}\HistoricalFoot{XI1.}{44}
\begin{center}{\large [2.]}\\[4pt]{\large Declinations and place of the pole in the individual periods\begingroup\GaussNewcommand{\thefootnote}{*)}\footnotemark\GaussNewcommand{\thefootnote}{[*)}\footnotetext{The numbers printed in italics have been corrected on account of minor computational errors.]}\endgroup.]}\end{center}\nopagebreak[4]
\begingroup\fontsize{8.4}{12}\selectfont\setlength{\tabcolsep}{1.35pt}\def\TV{\hspace{\tabcolsep}\vrule width 1pt\hspace{\tabcolsep}}
\noindent\makebox[\linewidth][c]{\adjustbox{max width=\linewidth}{%
}}\par
\endgroup
\clearpage\SourceLeaf{351}\HistoricalHead{346}{L}{PRACTICAL AND SPHERICAL ASTRONOMY. POSTHUMOUS PAPERS.}
\begin{center}[3.]\end{center}\nopagebreak[4]

\begin{center}{\large [Declinations of the principal stars for the mean equinox 1820,0; overall result.]}\end{center}\nopagebreak[4]

\begin{center}
\setlength{\tabcolsep}{1.65pt}\resizebox{\textwidth}{!}{%
%
}
\end{center}

\vspace{2ex}\noindent\rule{.25\textwidth}{.4pt}

[\(p=\) weight, \(E=\) epoch.]
\begin{GPsheet}
\SourceLeaf{352}\HistoricalHead{347}{R}{RESULTS OF THE OBSERVATIONS WITH THE REICHENBACH CIRCLE.}
\noindent\begin{minipage}{\linewidth}
\centering\GaussFitTablesfalse
{\large [4.]\par}\smallskip
{\large [Declinations of the principal stars, arranged by the individual periods.]\par}\medskip
\begingroup\fontsize{8.8}{9.25}\selectfont\setlength{\tabcolsep}{1.05pt}%
\adjustbox{max width=\linewidth,max totalheight=.845\textheight}{%
}\par\endgroup\smallskip
{\raggedright \hspace*{3em}[$A$ = number of days of observation.]\par}
\end{minipage}\par
\end{GPsheet}
\SourceLeaf{353}\HistoricalHead{348}{L}{PRACTICAL AND SPHERICAL ASTRONOMY. POSTHUMOUS PAPERS.}
\begin{center}[5.]\\[.3ex]
{\large Correction for the flexure.}\end{center}\nopagebreak[4]

Let the correction to the zenith distance \(z\) read off the circle be
\[
=x\sin\,(z+c)+y\cos\,(z+c).
\]
\noindent 
The following table applies with the circle to the east; with it to the west, \(x\) in (1) and \(y\) in (2) change sign.

\par\nobreak\begin{center}[Table 1.]\end{center}\nopagebreak[4]
\begin{center}\small

\end{center}
\par\Needspace{16\baselineskip}\SourceLeaf{354}\HistoricalHead{349}{R}{RESULTS OF THE OBSERVATIONS WITH THE REICHENBACH CIRCLE.}
\noindent Thus the place of the pole in the 7 periods[\begingroup\GaussNewcommand{\thefootnote}{*)}\footnotemark\GaussNewcommand{\thefootnote}{[*)}\footnotetext{Minor errors in calculation were not corrected here; cf. the figures in note 2, where the corrected figures are given.]}\endgroup]:

\par\nobreak\begin{center}[Table 2.]\end{center}\nopagebreak[4]
\begin{center}\small
%
\end{tabular*} \begingroup\GaussNewcommand{\thefootnote}{[**)}\footnotetext{The determination of this value is made in what follows; see also the remarks on the correction of minor computational errors on p.~356.]}\endgroup

\begin{center}Equations of condition for determining \(x\) [without allowing for \(y\),]\\  from 33 stars[\begingroup\GaussNewcommand{\thefootnote}{***)}\footnotemark\GaussNewcommand{\thefootnote}{[***)}\footnotetext{Minor errors in calculation were not corrected here; see the remarks on this on p.~356].}\endgroup].\end{center}

\par\nobreak\begin{center}[Table 3.]\end{center}\nopagebreak[4]
\begin{center}\small

\end{center}
\par\Needspace{16\baselineskip}\SourceLeaf{355}\HistoricalHead{350}{L}{PRACTICAL AND SPHERICAL ASTRONOMY. POSTHUMOUS PAPERS.}
\par\nobreak\begin{center}[Table 3. (Continued.)]\end{center}\nopagebreak[4]
\begin{center}
\small
%
\end{center}
Hence the normal equation
\[
0=611{,}770-405{,}509\,x.
\]
\[
x=+1\overset{\prime\prime}{,}51
\]
\[
\Sigma pee=138{,}84
\]
\[
\sqrt{\tfrac{\Sigma pee}{32}}=2\overset{\prime\prime}{,}083\quad\text{Mean error of a sing[le] obs[ervation].}
\]
\nopagebreak[4]\begin{center}\rule{4cm}{0.4pt}\end{center}
\par\endgroup

%% ---- begin parts/reichenbach_nachlass_II_356_358.tex (inlined; the line after its last line continues the line that input it)
\par\begingroup\setlength{\emergencystretch}{3em}\tolerance=1000
\par\Needspace{13\baselineskip}\SourceLeaf{356}\NoSourceHead
\begin{center}
{\large [II.]}\par\medskip
{\large [ON THE CONSTANTS\\
OF THE REICHENBACH MERIDIAN CIRCLE.]}\par\medskip
\rule{.8\textwidth}{.4pt}\par\smallskip
{\small [From the observation book Pe (24), entitled:]\\
Observations at the \textsc{Reichenbach} meridian circle [1846–1851].}\par\smallskip
\rule{.8\textwidth}{.4pt}
\end{center}\nopagebreak[4]

For the distances of the wires from the middle wire, 19 transits of the Pole Star, from 7 March to 18 June 1846, gave the following values (in seconds of time):

\noindent\begin{minipage}[t]{.44\textwidth}
\begin{tabular}[t]{@{}l@{\ }c@{\quad}l@{\quad}r@{}}
17 & [transits] & I & \(41\overset{\prime\prime}{,}41023\)\\
19 & » & II & \(28{,}28178\)\\
19 & » & III & \(13{,}91125\)\\
17 & » & V & \(14{,}30670\)\\
17 & » & VI & \(29{,}05091\)\\
17 & » & VII & \(41{,}65672\)
\end{tabular}
\end{minipage}
\hfill
\begin{minipage}[t]{.54\textwidth}
\setlength{\parindent}{1.2em}\indent The wires are numbered here in the order in which the star reaches them at upper culmination with the circle to the west (the present position of the instrument). The points of entry and exit are thus at distances of \(58\overset{\prime\prime}{,}761\); \(58\overset{\prime\prime}{,}325\).
\end{minipage}

The individual results are in the 4\textsuperscript{to} notebook ``N'', Resultate der Beobachtungen am \textsc{Reichenbach}schen Kreise, p. 38 [\begingroup\GaussNewcommand{\thefootnote}{*)}\footnotemark\GaussNewcommand{\thefootnote}{[*)}\footnotetext{Designated in the posthumous papers as observation book Pe (27), from which the notes under I. are taken.]}\endgroup].

The mean distance between the horizontal wires, at the position of wire IV, was found by operations of 5 June 1846 recorded in the little blue book[\begingroup\GaussNewcommand{\thefootnote}{**)}\footnotemark\GaussNewcommand{\thefootnote}{[**)}\footnotetext{Designated in the posthumous papers as Notebook Ba (15).]}\endgroup{}, p. 229], and by others carried out on 15 June 1846 with a slat bearing horizontal lines \(11^{\mathrm{mm}}\) apart in the clear and \(1^{\mathrm{mm}}65\) thick, to be

\noindent\begin{minipage}[t]{.56\textwidth}
\begin{center}\(=10\overset{\prime\prime}{,}3\) in the clear.\end{center}
\noindent The thickness of the wires is taken to be
\begin{center}\(1\overset{\prime\prime}{,}8\).\end{center}
\end{minipage}\hfill
\begin{minipage}[t]{.40\textwidth}
\vspace{\abovedisplayskip}
\setlength{\parindent}{1.2em}\indent From the nadir determinations (through 11 May 1848), the distance between the wires from center to center is \(11\overset{\prime\prime}{,}56\).
\end{minipage}
\par\Needspace{4\baselineskip}\SourceLeaf{357}\HistoricalHead{352}{L}{PRACTICAL AND SPHERICAL ASTRONOMY.\quad POSTHUMOUS PAPERS.}
On the spirit level for the axis, one scale division corresponds to the inclination \(1\overset{\prime\prime}{,}84843 = 2''\times\frac{12}{13}\cdot\frac{812}{811}\). This refers to the displacement of the \textls[120]{whole} bubble. A change in the \textls[120]{sum} of the scale readings marking the two ends of the bubble thus corresponds to a change in inclination of \(0\overset{\prime\prime}{,}924215\). Let \(i\) be the inclination of the axis, positive when the east end is higher. From 12 reversals of the circle between 26 December 1819 and 15 May 1826, with leveling immediately before and after each reversal, it was found on average that \(i\) appears \(4\overset{\prime\prime}{,}12\) larger with the circle to the west than with it to the east. It follows that in the \textsc{Circle West} position the value of \(i\) found directly by leveling must be decreased by \(1\overset{\prime\prime}{,}03\) to get the inclination of the axis of rotation. The individual results are in the octavo notebook[\begingroup\GaussNewcommand{\thefootnote}{*)}\footnotemark\GaussNewcommand{\thefootnote}{[*)}\footnotetext{Designated in the posthumous papers as Pg (31 b)]}\endgroup p. 48].

The level measurements of 1829–1830 also gave the difference in the value of \(i\) according as the objective points north or south. In the former case, objective north, we find:

\noindent\hspace*{\parindent}
\quad mean \(0\overset{\prime\prime}{,}45\).

More recent results from leveling are collected in the book [N\begingroup\GaussNewcommand{\thefootnote}{**)}\footnotemark\GaussNewcommand{\thefootnote}{[**)}\footnotetext{See the first footnote on the preceding page.]}\endgroup], p. 39.

\noindent\hspace*{\parindent}%
\begingroup\GaussNewcommand{\thefootnote}{[***)}\footnotetext{The northern meridian mark consisted of two pillars (cf. the illustrations in the letters to \textsc{Bessel} of 10 May 1818 and to \textsc{Olbers} of 3 December 1820); the southern one had four pillars. The northern mark was removed a few years ago in the course of cultivating the field; the southern one is still there (1923), but is heavily overgrown by the woods.]}\endgroup

Thus the distances from the center are
\[
%
\]
\par\Needspace{4\baselineskip}\SourceLeaf{358}\HistoricalHead{353}{R}{ON THE CONSTANTS OF THE REICHENBACH MERIDIAN CIRCLE.}\HistoricalFoot{XI1.}{45}
According to the measurements of 1821 and 1823, the azimuth of the center is \(+2\overset{\prime\prime}{,}614\).

The \textsc{Repsold} spirit level has been in place since 1 September 1827. Value of half a scale division of bubble displacement, found to be:

\noindent\begin{minipage}[c]{.3\textwidth}%
\end{minipage}\hfill\begin{minipage}[c]{.68\textwidth}
To be understood as follows: spirit level readings \(a\) and \(b\). Correction to the circle reading
\[
=+(a+b-110).0\overset{\prime\prime}{,}5841=+(a+b-110).0\overset{\prime\prime}{,}6\times\frac{38}{39}.
\]
\end{minipage}

The length of the bubble bears an exact relation to the temperature indoors; if this temperature in degrees centigrade is \(=t\), then \(k(b-a)+t=C\) is constant.

For \(k=\frac{1}{2}\), 11 determinations from 1844 give \(C=31\overset{0}{,}764\), 10 from 1844 give \(C=31\overset{0}{,}650\).

[For] \(k=\frac{1}{2}\cdot\frac{44}{43}\) [11 determinations from 1844 give \(C=\)] \(32\overset{0}{,}327\), [10 from 1844 give \(C=\)] \(32\overset{0}{,}020\).

For the second spirit level, with \(k=\frac{1}{2}\cdot\frac{7}{6}\), \(C=44^0\,00\) from 5 [determinations from 1848 (between \(14\overset{0}{,}4\) and \(21\overset{0}{,}8\)).

On 5 June 1846 two \textsc{Meierstein} reading microscopes were installed. On the northern one the teeth are counted from bottom to top, on the southern one from top to bottom, with the three pierced ones numbered 5, 10, 15.

When the crosshairs are on 10, the sighting points are at \(A+42^0\,54'\,19''\) and \(A+222^0\,54'\,23''\) if the main index (north, at the bottom) is at \(A\). One hundredth of a turn is provisionally taken as
\begin{align*}
&=\frac{180''}{725{,}38}=\frac{1}{4}\cdot\frac{134}{135}\ \text{second on the northern}\\
&=\frac{180''}{708{,}97}=\frac{1}{4}\cdot\frac{65}{64}\ \ \text{second on the southern microscope.}
\end{align*}

One of the microscopes weighed \(1\,\frac{26}{175}=1{,}15\) pounds with its mounting.

The counterweight of the alidade weighed 11,875 pounds, but was brought up to 12,38 pounds by adding shot.

To point the transit instrument and the meridian circle toward one another, the latter must be set to \(87^0\,31'\) zenith distance; hence the rough reading (August 1848) \(95^0\,8'\,44''\).
\par\endgroup

%% ---- begin parts/reichenbach_bemerkungen_359_362.tex (inlined; the line after its last line continues the line that input it)
\par\begingroup\setlength{\emergencystretch}{3em}\tolerance=1000
\par\Needspace{10\baselineskip}\SourceLeaf{359}\HistoricalHead{354}{L}{PRACTICAL AND SPHERICAL ASTRONOMY.\quad REMARKS.}
\begin{center}REMARKS.\end{center}\nopagebreak[4]

\textsc{Gauss}'s first series of observations with the \textsc{Reichenbach} meridian circle covers the period from 21 February to 9 September 1820. In that time he observed 37 circumpolar stars at both culminations and 35 stars farther south. From the observations of the former he derived, besides the declinations, the index error, or, as he calls it, the place of the pole, on which he based his determination of the declinations of the stars farther south. The altitude of the pole, which comes from combining the two positions of the circle, is therefore left out of this procedure (on this, however, cf. the letters from \textsc{Gauss} to \textsc{Bessel} of 14 March 1824, above, p. 338, and from \textsc{Bessel} to \textsc{Gauss} of 14 June 1824, above, p. 341, as well as other passages from the letters). Nadir observations became customary only from 1826 on, at \textsc{Bohnenberger}'s suggestion, and were also made later by \textsc{Gauss}; for more on this see the paper on \textsc{Gauss}'s practical astronomical work, Werke XI 2.

In the summer of 1820 \textsc{Gauss} also observed a series of zenith stars that \textsc{Schumacher} had observed the year before, 1819, at Lauenburg in connection with the Danish arc measurement (cf. Werke VI, p. 434).

Six reversals of the circle divide the entire observing period into seven separate periods, namely
\begin{center}\begin{tabular}{r@{\quad}c@{\quad}l}
I. & Period & February 21 to March 19,\\
II. & » & March 20 to April 12,\\
III. & » & April 13 to May 27,\\
IV. & » & May 28 to July 16,\\
V. & » & July 21 to August 10,\\
VI. & » & August 11 to August 17,\\
VII. & » & August 20 to September 9.
\end{tabular}\end{center}

The odd-numbered periods correspond to the east position of the circle, the even-numbered ones to the west position. The epoch of the observations is counted in days from 1 January 1820, with that date taken as 0 (cf. the letter to \textsc{Bessel} of 12 May, p. 322).

\textit{On section} [I.] ``Results of the observations with the \textsc{Reichenbach} circle for the individual stars'':

Hardly anything survives in the posthumous papers apart from the material used in notes [1] to [5] and the investigations of graduation errors from 1826 (cf. Werke IX, p. 46). The actual observing records are entirely missing. Notes [1.]–[4.] were freely compiled, mainly from observation book Pe (27), entitled ``Resultate der Beobachtungen am \textsc{Reichenbach}schen Kreise für die einzelnen Sterne'', and supplemented from a slip of paper later found in the posthumous papers, since the form of the original manuscript did not allow it to be printed as it stood, and it would have been unintelligible. For each individual star the book gives the circle readings, already averaged over the verniers and corrected for refraction, the reduction to the beginning of the year and the further calculations, and finally a comparison with other observers and the proper motion derived from it.

Notes [1] and [2] give the results of the observations of the circumpolar stars. These are not all in book Pe: in particular, some from periods IV to VII are missing, and those from period VI are missing altogether. For example, comparison with the letter to \textsc{Bessel} of 7 December 1820 shows that the figures for period V for \(\delta\) Urs. min~, \(\varepsilon\) Urs. min., 10 Camelop., \(o'\) Urs. mai and \(\theta\) Urs. mai. agree with the book, but that those for the other three stars are missing there; observations of the Pole Star are not recorded in the book and are mentioned only in scant notes elsewhere in the posthumous papers as well. It proved possible, however, to supply the missing observations after the slip mentioned above turned up in the posthumous papers, with \textsc{Gauss}'s calculations of the ``place of the pole'' for \HistoricalHead{355}{R}{OBSERVATIONS WITH THE REICHENBACH MERIDIAN CIRCLE.}\HistoricalFoot{}{45*}\SourceLeaf{360}the seven periods. On this slip, \textsc{Gauss} gives for the Pole Star not the declination itself but presumably its difference from \textsc{Bessel}'s tables; at least the abbreviation ``B'' can hardly be taken any other way. The reduction of the observations was not checked for minor errors in calculation, since such work would be worthwhile only if the observations were reduced afresh, and for lack of the original observations that could only be done in part; see also what is said below about note [5]. Of the values derived from the mean of the observations, only those for the ``place of the pole'' at the end of note [2] were corrected where necessary; these are the figures set in italics.

Checking the calculation shows that \textsc{Gauss} derived the proper motion by comparing his observations with \textsc{Bradley}'s, or, for \textit{b} Camelop., with \textsc{Piazzi}'s. The declinations given in notes [1] and [2] make no allowance for proper motion; the epoch has therefore been added to the notes. How the weight was assigned can be seen from \textsc{Gauss}'s letter to \textsc{Bessel} of 7 December 1820, pp. 329, 330.

In the Göttingische Gelehrte Anzeigen of 5 June 1820 (Werke VI, p. 431), where \textsc{Gauss} describes the \textsc{Reichenbach} circle, he also gives a compilation of the place of the pole for period I. There, however, he gives for each star the observations from a single day on which that star was observed at both culminations, in full agreement otherwise with the entries in observation book Pe, whereas note [2] lists the overall result for the place of the pole in each period for each star.

Notes [3] and [4] give the observed declinations of the principal stars farther south. These were found in full in observation book Pe. The values for the place of the pole that \textsc{Gauss} used to determine the declinations of the stars farther south are: in period II \(38^0\,25'\,53\overset{\prime\prime}{,}58\), in period III \(321^0\,29'\,30\overset{\prime\prime}{,}78\), in period IV \(38^0\,25'\,53\overset{\prime\prime}{,}68\), and in the other periods as given in note [2]. The declinations in note [3] would therefore have to be corrected by very small quantities. Here too \textsc{Gauss} calculated the proper motion by comparison with \textsc{Bradley}, and unlike those in notes [1] and [2], \textsc{Gauss}'s declinations in note [3] are reduced to the beginning of the year allowing for proper motion, and so do not apply to the epoch set alongside them. This was done because \textsc{Gauss} gives these values in this form in his letter to \textsc{Bessel} of 11 March 1821, above, p. 332; that letter contains slips of the pen for Capella, \(\alpha^1\) and \(\alpha^2\) Librae, and in the signs of the proper motions of \(\alpha\) Cygni, \(\alpha\) Pegasi and \(\alpha\) Aquarii, which have been corrected here. \textsc{Bessel}'s places for 1820 are not given in the note in the posthumous papers, but were derived from the figures in the letter from \textsc{Bessel} to \textsc{Gauss} of 19 April 1821, above, p. 333, and those in \textsc{Gauss}'s letter just mentioned.

For note [5], likewise printed from observation book Pe, cf. the passages from the letters printed earlier on pp. 333–338. When \textsc{Gauss} noticed that \textsc{Bessel} had set his declinations farther south in the Berliner Astronomisches Jahrbuch for 1825 than in his letter of 19 April 1821, he tried to bring his own declinations into agreement with those by determining the flexure term, and so to correct his altitude of the pole as well. He calculated the expression for the flexure term for the circumpolar stars (table 1, p. 348), from it the correction to the place of the pole in the seven periods (table 2, p. 349), and from that the correction to the declinations of the stars farther south (table 3, p. 349). He brings the latter into agreement with \textsc{Bessel}'s new declinations in the Berliner astronomisches Jahrbuch for 1825 by determining the flexure \(x\) through a corresponding adjustment.

The formula \(x\sin(z+c)+y\cos(z+c)\) in table 1 applies to southern culmination with the circle to the east (odd-numbered periods) and to northern culmination with the circle to the west (even-numbered periods). With the circle in the opposite position, the second term is to be taken with a minus sign. The term in \(x\) corresponds to an \HistoricalHead{356}{L}{PRACTICAL AND SPHERICAL ASTRONOMY.\quad REMARKS.}\SourceLeaf{361}unequal distribution of mass between the objective and eyepiece ends, that in \(y\) to an unequal distribution in the perpendicular direction; the latter always affects the circle reading in the same sense. The expressions that apply to table 1 are
\[
\begin{aligned}
\text{correction of the place of the pole} &= -\tfrac{1}{2}\,x(\sin z_1+\sin z_2)+\tfrac{1}{2}\,y(\cos z_1+\cos z_2),\\
\text{»}\qquad\quad\text{of the declination}\qquad\; &= \phantom{-}\tfrac{1}{2}\,x(\sin z_1-\sin z_2)-\tfrac{1}{2}\,y(\cos z_1-\cos z_2),
\end{aligned}
\]
\noindent 
where \(z_1\) denotes the zenith distance at upper culmination and \(z_2\) at lower culmination. From these \textsc{Gauss} calculates the flexure term for the ``place of the pole in the seven periods'', neglecting \(y\), which ``can only be a very small quantity'' (cf. the letter to \textsc{Olbers} of 3 May 1824, p. 340), and from that the flexure term for the altitude of the pole. The coefficients of the quantities \(x\) and \(y\) were not checked.

In the equations of condition for determining \(x\) (table 3), the differences are ``\textsc{Gauss} minus \textsc{Bessel}'', from \textsc{Gauss}'s figures in note [3] and \textsc{Bessel}'s in the Berliner Jahrbuch for 1825; the term in \(x\) is
\[
-x\sin z\pm\text{correction of the place of the pole.}
\]

Checking the difference ``\textsc{Gauss} minus \textsc{Bessel}'' showed that four values contain minor slips of the pen, some corresponding to those in the letter to \textsc{Bessel} of 11 March 1821; the values one finds are, for Capella \(0\overset{\prime\prime}{,}36\), for \(\alpha\) Lyrae \(1\overset{\prime\prime}{,}75\), for Pollux \(0\overset{\prime\prime}{,}71\) and for \(\alpha^2\) Librae \(2\overset{\prime\prime}{,}74\).

Solving the equations of condition as they stand in the original manuscript and in the printing above also leads to the normal equation
\[
0=636{,}251-407{,}489\,x
\]
\noindent 
and hence to the value, not much different from \textsc{Gauss}'s,
\[
x=+1\overset{\prime\prime}{,}56.
\]

Apart from minor inaccuracies, the value of \(e\) for \(\alpha\) Coronae is entered with the opposite sign.

Further details can be found in the passages from the letters printed above, which show how lively the exchange of views between \textsc{Gauss} and \textsc{Bessel} was. The first letter printed, from May 1819, dates from before the \textsc{Reichenbach} circle was set up, when \textsc{Gauss} was still observing with the \textsc{Repsold} circle. The values of the index error in the seven periods also appear in the letter to \textsc{Bessel} of 7 December 1820 (p. 329), in the form \textsc{Gauss} presumably accepted as definitive when leaving flexure aside, and in agreement with the entries in observation book Pe. Preliminary values for the first three periods, differing very little, are in the letter to \textsc{Bessel} of 12 May 1820 (p. 322).

All this seems to indicate that the figures in the correspondence up to about June 1820 should be taken as preliminary. In the letter to \textsc{Bessel} of 28 June, the index error given for periods I and III agrees with the final value, while the one for periods II and IV differs from it by a few hundredths of a second. The figures in the later letters and the notes printed here may be taken as definitive, always leaving aside flexure and minor errors in calculation.

A second observation book, Pf (28), does bear the title ``Resultate aus den Beobachtungen am \textsc{Reichenbach}schen Meridiankreise und Mittagsfernrohr'', but apart from a few isolated entries on various instruments and a register of the \textsc{Repsold} clock from 21 February to 19 March 1820, it contains only a compilation of the index errors from the individual stars and the individual days of observation. The values given here differ from the final ones (cf. also Werke VI, p. 431) by a few hundredths of a second, so like those in the correspondence before June they are to be taken as preliminary. It is quite clear that the first part of the compilation in this book, \HistoricalHead{357}{R}{OBSERVATIONS AT THE REICHENBACH MERIDIAN CIRCLE.}\SourceLeaf{362}which covers the first three periods, was made earlier, around May or early June 1820, and that the second, perhaps excepting the fourth period, was made much later; this also agrees with the letter to \textsc{Bessel} of 7 December 1820, in which \textsc{Gauss} says that for a long time he could not get to the reduction of the last three periods. The long interruption came from \textsc{Gauss}'s work, then beginning, on the Hanoverian arc measurement, which also kept him from continuing and publishing his observations.

Apart from the two observation books Pe and Pf already discussed and book Pc, which is discussed next, \textsc{Gauss}'s observations with the fundamental instruments are represented in the posthumous papers only by a few scattered notes. The records in the posthumous papers of his observations with the \textsc{Repsold} meridian circle, set up in April 1818, and the \textsc{Reichenbach} transit instrument, set up in September 1818, are so incomplete and disconnected that nothing could be prepared from them. Only a few passages from the correspondence on the subject could be printed. Further details can be found in the paper on \textsc{Gauss}'s astronomical work, Werke XI 2.

\textit{On section} [II.] ``On the constants of the \textsc{Reichenbach} meridian circle''.

Book Pc (24), originally listed in the inventory of the posthumous papers as ``Tagebuch der Sternwarte III'', bears the title ``Beobachtungen am \textsc{Reichenbach}schen Kreise'' and contains records and observations from 1846 to 1851. In his old age \textsc{Gauss} made another long series of observations with the circle, extending over 5 years. The introductory words on the first pages of the book (p. 351) show that after a break of 20 years he brought together his most important records on the circle once again and redetermined the instrumental constants. The observations that follow in the book fill more than 20 pages. \textsc{Gauss} now observed almost all the principal stars he had observed before --- several of them 10 to 20 times and more --- and a few other stars. He also included Neptune and some newly discovered minor planets. The determinations cover right ascension and declination; they have not been completely reduced, and so are not printed here. \textsc{Gauss} did, however, publish the observations of the planets (Werke VI, pp. 471–478). It should be possible to reduce all these observations afresh.

\nopagebreak[4]\begin{flushright}\textsc{Brendel}.\end{flushright}

\nopagebreak[4]\begin{center}\rule{.3\textwidth}{.4pt}\end{center}
\par\endgroup

%% ---- begin parts/verschiedenes_1_363_365a.tex (inlined; the line after its last line continues the line that input it)
\par\begingroup\setlength{\emergencystretch}{3em}\tolerance=1000
\par\Needspace{13\baselineskip}\SourceLeaf{363}\NoSourceHead
\begin{center}
{\LARGE MISCELLANEA ON SPHERICAL AND\\ PRACTICAL ASTRONOMY.\par}
\vspace{1.5ex}
{\Large PUBLICATIONS, POSTHUMOUS PAPERS AND\\ CORRESPONDENCE.\par}
\vspace{1ex}
\rule{0.85\linewidth}{0.4pt}\\[0.3ex]
{\small [Sammlung von Hülfstafeln, published in the year 1822 by H. C. \textsc{Schumacher};\\ newly published and \textit{enlarged} by G. H. L. \textsc{Warnstorff}, Altona 1845, pp. 135 and 127.]\par}
\vspace{-0.5ex}
\rule{0.85\linewidth}{0.4pt}
\end{center}\nopagebreak[4]

\begin{center}[1.]\end{center}\nopagebreak[4]

\begin{center}\{Table for computing azimuth, altitude, and parallactic angle from the hour angle and declination for a given altitude of the pole.\}\end{center}

\{This table, whose arrangement is based on a communication kindly supplied by Court Councillor \textsc{Gauss}, makes the calculation so short that setting \textit{one} telescope equipped with an azimuth circle and an altitude quadrant on a star is \textit{almost} as easy as setting an equatorially mounted telescope on it. The table is given here, as an example, for the altitude of the pole at Altona.

The argument is the hour angle expressed in time, and the table is computed at one-minute intervals from \(0^{\mathrm{h}}\) to \(6^{\mathrm{h}}\), which, as will be shown later, suffices for every purpose. It contains 5 columns labeled \(A\), \(B\), \(\log C\), \(\log D\), and \(\log E\); the 5th, incidentally, follows directly from the 3rd and 4th (apart from a possible difference of one unit in the last digit), since \(C=DE\). The idea is not really that one should interpolate, but simply, to begin with, that one should be able to find any star easily, since the table tells one \HistoricalHead{359}{R}{SPHERICAL AND PRACTICAL ASTRONOMY. AUXILIARY TABLES.}\SourceLeaf{364}where the star is at each whole minute. One could therefore have been content to compute the table at intervals of 5 minutes. When, however, it is computed for every minute, as it is here, one can also use it with interpolation for special purposes, for example, in computing the effect of refraction on ring micrometer observations. This is still easy enough.

The following formulas were used to compute the table; in them \(t\) denotes the hour angle and \(\varphi\) the altitude of the pole.
\begin{flalign*}
&\text{1)} & \sin\varphi\,.\,\mathrm{tg}\,t &= \mathrm{tg}\,A &&\\
&\text{2)} & \mathrm{cotg}\,\varphi\,.\cos t &= \mathrm{tg}\,B &&\\
&\text{3)} & \sin B\,.\,\mathrm{tg}\,t &= \mathrm{cotg}\,\varphi\,.\sin A=E. &&
\end{flalign*}
First compute the angles \(A\) and \(B\) by formulas (1) and (2), then \(E\) by \textls[120]{one} of the two formulas (3). On putting
\[
E=\mathrm{tg}\,\theta,
\]
\noindent 
we then have
\[
\begin{gathered}
C=\sin\theta\\
D=\cos\theta.
\end{gathered}
\]
\noindent 

Here is how to use the table. Reckon the azimuth and the hour angle from the south point toward the side on which the star lies. Neither, therefore, can exceed \(180^0\). If we denote the declination by \(\delta\) and the altitude by \(h\), then
\begin{flalign*}
&\text{1)} & C\,.\,\mathrm{tg}\,(B+\delta) &= \mathrm{tg}\,u\qquad\qquad\text{azimuth}\;=A+u &&\\
&\text{2)} & D\,.\sin(B+\delta) &= \sin h. &&
\end{flalign*}
What one ordinarily wants can thus be found from the table by a short and convenient calculation. If the altitude is very great, which rarely happens in practice, it can be found more accurately from
\begin{flalign*}
&\text{3)} & \frac{\sin u}{E} &= \mathrm{tg}\,h. &&
\end{flalign*}
\noindent 
For the parallactic angle \((=p)\) we have
\begin{flalign*}
&\text{4)} & \frac{E}{\cos(B+\delta)} &= \mathrm{tg}\,p. &&
\end{flalign*}
\noindent 
If (as in refraction calculations) one does \textls[120]{not} need the azimuth but does need \(p\), so that formula (1) drops out, then for a more accurate com\HistoricalHead{360}{L}{SPHERICAL AND PRACTICAL ASTRONOMY.\ \ PUBLICATIONS.}\SourceLeaf{365}putation of \(h\),

\noindent\hspace*{2em}5)\hfill\(\cos p\,.\,\mathrm{tg}\,(B+\delta)=\mathrm{tg}\,h\)\hfill\null

\noindent can also be used.

For values of \(t\) beyond 6 hours one need only note that, just as to
\begin{center}
\begin{tabular}{r@{\quad}l@{\ }l@{\ }l@{\ }l@{\ }l}
\(t<6^{\mathrm{h}}\) belong: & \(A\), & \(B\), & \(C\), & \(D\), & \(E\)\\
to \(12^{\mathrm{h}}-t\) will belong: & \(180^0-A\), & \(-B\), & \(C\), & \(D\), & \(E\),
\end{tabular}
\end{center}
\noindent 
that is, one takes the supplement of \(A\) to \(180^0\), simply makes \(B\) negative, and leaves \(C\), \(D\), and \(E\) unchanged.

The table makes it just as easy to solve the inverse problem, when the azimuth and altitude are given and the hour angle and declination are sought. The argument is then not the hour angle as before, but the \textls[120]{azimuth converted into time}. With this argument take \(A\), \(B\), \(\log C\), \(\log D\), \(\log E\) as before. Then
\begin{alignat*}{2}
C\,.\,\mathrm{tg}\,(h-B)&=\mathrm{tg}\,u &\qquad\qquad\qquad t&=A-u\\
D\,.\,\sin\,(h-B)&=\sin\delta, &&
\end{alignat*}
\noindent 
or, for very large declinations,
\[
\frac{\sin u}{E}=\mathrm{tg}\,\delta.
\]
\noindent 
[The table for the altitude of the pole at Altona follows\begingroup\GaussNewcommand{\thefootnote}{*)}\footnotemark\GaussNewcommand{\thefootnote}{[*)}\footnotetext{Another table of the same kind, for the altitude of the pole at Göttingen, is in the posthumous papers (Lb 1).]}\endgroup.]\}

\bigskip\par\endgroup

%% ---- begin parts/verschiedenes_2_365b_367.tex (inlined; the line after its last line continues the line that input it)
\begingroup\setlength{\emergencystretch}{3em}\tolerance=1000
\par\Needspace{11\baselineskip}\hypertarget{en-native-365b}{}\HistoricalHead{360}{L}{SPHERICAL AND PRACTICAL ASTRONOMY.\ \ PUBLICATIONS.}
\begin{center}
[2.]

\textls[120]{Method of finding the latitude from the mean of several zenith distances of a star observed away from culmination.}

(Communicated by Court Councillor \textsc{Gauss}.)
\end{center}\nopagebreak[4]

1) Take the mean of the clock times in the series and subtract each individual clock time from it (without regard to sign). This gives the differences
\[
{}^{1}\tau,\ {}^{2}\tau,\ {}^{3}\tau,\ \ldots\ {}^{n}\tau,
\]
\noindent 
where \(n\) is the number of observations.
\par\Needspace{4\baselineskip}\SourceLeaf{366}\HistoricalHead{361}{R}{AUXILIARY TABLES.}\HistoricalFoot{XI1.}{46}
\noindent 2) With these \(\tau\), take the numbers \(m\left[=\frac{2\sin\frac12\tau^2}{\sin1^{\prime\prime}}\right]\) from the table on p. 39 [\begingroup\GaussNewcommand{\thefootnote}{*)}\footnotemark\GaussNewcommand{\thefootnote}{[*)}\footnotetext{On this and the following pages of \textsc{Warnstorff}'s auxiliary tables the quantities \(\frac{2\sin\frac12t^2}{\sin1^{\prime\prime}}\) and \(\frac{2\sin\frac12t^4}{\sin1^{\prime\prime}}\) are given.]}\endgroup]
\begin{center}with \({}^1\tau,\ {}^2\tau,\ {}^3\tau,\ \ldots\ {}^n\tau\)\\
the number \({}^1m,\ {}^2m,\ {}^3m,\ \ldots\ {}^nm.\)\end{center}
\noindent Then
\[
\frac{1}{n}\,({}^1m+{}^2m+{}^3m+\cdots+{}^nm)=M.
\]
3) If a star is observed and \(v\) denotes the daily gain of the clock on sidereal time (if the clock loses, take \(v\) to be negative), use
\[
\left(1-\frac{2v}{86\,400+v}\right)M
\]
\noindent 
to find, among the numbers \(m\) in the table on p. 39, the corresponding argument \(=T\).

4) Convert the mean of the clock times in the series into sidereal time \((=S)\); then, if \(A\) denotes the star's right ascension,
\[
\begin{gathered}
S-(A+T)=t\\
S-(A-T)=t'.
\end{gathered}
\]
5) Next, with \(t,\ t'\) and the assumed latitude \((=\varphi)\), compute the zenith distances \(z,\ z'\) from the formulas
\[
\begin{aligned}
\mathrm{tg}\,\theta&=\cos t\,.\,\mathrm{cotg}\,\delta, &\qquad \mathrm{tg}\,\theta'&=\cos t'\,.\,\mathrm{cotg}\,\delta,\\
\cos z&=\frac{\sin\delta}{\cos\theta}\cdot\sin\,(\varphi+\theta), &\qquad \cos z'&=\frac{\sin\delta}{\cos\theta'}\cdot\sin\,(\varphi+\theta').
\end{aligned}
\]
Now if \(Z\) denotes the mean of the observed zenith distances (\(+\) refraction), then for observations of the Pole Star, if the assumed latitude was right to within a couple of seconds, the correction to the assumed latitude given by the observed zenith distances is simply
\[
d\varphi=\tfrac12\,(z+z')-Z.
\]
6) If, in observations of the Pole Star, the assumed latitude differs by more than this from the latitude derived from the observations, then, as in general with stars farther from the pole, one must compute the quantities \(A,\ B\) using logarithms to 5 decimal places:\SourceLeaf{367}\HistoricalHead{362}{L}{SPHERICAL AND PRACTICAL ASTRONOMY. PUBLICATIONS.}
\[
A=\frac{\sin\delta}{\cos\theta}\,\frac{\cos(\varphi+\theta)}{\sin z},\qquad B=\frac{\sin\delta}{\cos\theta'}\,\frac{\cos(\varphi+\theta')}{\sin z'},
\]
\noindent 
where one already has \(\frac{\sin\delta}{\cos\theta}\), \(\frac{\sin\delta}{\cos\theta'}\) from the preceding calculations, or
\[
A=\mathrm{cotg}\,z\,.\,\mathrm{cotg}\,(\varphi+\theta),\qquad B=\mathrm{cotg}\,z'\,.\,\mathrm{cotg}\,(\varphi+\theta'),
\]
\noindent 
or finally
\[
\tfrac{1}{2}\,(A+B)=\frac{\cos\varphi\,.\,\sin\delta}{\sin Z}-\frac{\sin\varphi\cos\delta}{\sin Z}\cos\tfrac{1}{2}\,(t+t').
\]
\noindent 
Then
\[
d\varphi=\frac{\tfrac{1}{2}\,(z+z')-Z}{\tfrac{1}{2}\,(A+B)}.
\]
\noindent 
For the sun we would have
\begin{center}
\(v\) . . . gain of the clock on true solar time.\\
\begin{tabular}{@{}l@{\quad}l@{}}
(Mean of the clock times \(+\,T\)) & converted into true time \(=t\)\\
(Mean of the clock times \(-\,T\)) & converted into true time \(=t'\).
\end{tabular}
\end{center}

\bigskip
\par\Needspace{7\baselineskip}\begin{center}REMARKS ON THE NOTES [1] AND [2].\end{center}\nopagebreak[4]
\begingroup\small
\textsc{Schumacher} published a substantial series of ``\textit{Hülfstafeln}'', namely:

1) \textit{Hülfstafeln zu Zeit- und Breitenbestimmungen,} 1820, which contains \textsc{Gauss}'s ``\textit{Tafeln zur Berechnung der Aberration, Präcession, Lunar- und Solarnutation}'', reprinted below.

2) \textit{Sammlung von Hülfstafeln,} part I (1822), part II (1825). The first part contains \textsc{Gauss}'s refraction tables (Werke VI, p. 185).

3) \textit{Astronomische Hülfstafeln für 1821 bis 1829} (9 volumes).

\textsc{Warnstorff} describes the collection of tables he prepared in 1845 as a new edition of the ``\textit{Sammlung von Hülfstafeln, herausgegeben im Jahre 1822 von H. C. Schumacher}''. In the preface the author says: ``In this work Conference Councillor \textsc{Schumacher} has helped me with advice and practical assistance. The collection owes no less to the ready kindness of Court Councillor \textsc{Gauss}, who supplied several communications and allowed me to submit the entire work to him for review before it went to press . . . . . . This second edition differs substantially from the earlier one in content and form.''

In fact the new edition does not contain \textsc{Gauss}'s refraction tables. It does, however, contain the material reprinted above, as well as the ``\textit{Tafel für die Mittagsverbesserung}'' from the Monatliche Correspondenz (April 1811), reprinted in Werke VI, p. 166; the \textit{Tafeln zur Höhenbestimmung aus Barometerbeobachtungen} (Werke IX, p. 456) from the Berliner Astronomisches Jahrbuch for 1818; and finally the ``\textit{Interpolationsmethode}'', reprinted below under ``Varia''.

\textsc{Warnstorff}'s edition comes up very often in the correspondence between \textsc{Gauss} and \textsc{Schumacher} from September 1844 to February 1845, as \textsc{Schumacher} drew very extensively on \textsc{Gauss}'s advice for it.

\hfill\textsc{Brendel}.\par
\endgroup
\nopagebreak[4]\begin{center}\rule{.3\textwidth}{.4pt}\end{center}
\par\endgroup

%% ---- begin parts/verschiedenes_3_368_370a.tex (inlined; the line after its last line continues the line that input it)
\par\begingroup\setlength{\emergencystretch}{3em}\tolerance=1000
\par\Needspace{13\baselineskip}\SourceLeaf{368}\HistoricalHead{363}{R}{REDUCTION OF CIRCUMMERIDIAN ALTITUDES.}\HistoricalFoot{}{46*}
\medskip
\begin{center}[3.]\\[.3\baselineskip]{\large [ON THE REDUCTION OF CIRCUMMERIDIAN ALTITUDES.]}\end{center}\nopagebreak[4]
\noindent\rule{\textwidth}{.4pt}
\begin{center}\small [Handwritten entry in \textsc{Gauss}'s copy of \textsc{Bode}, \textit{Astronomisches Jahrbuch} für 1817.]\end{center}\nopagebreak[4]
\noindent\rule{\textwidth}{.4pt}
\begin{center}{\large [I.] \textls[120]{Simplest method of resolving the reduction of circummeridian altitudes into series.}}\end{center}\nopagebreak[4]
\noindent\hspace*{\parindent}[\(\zeta=\) zenith distance on the meridian,\\
 \(\zeta+x=\)\hspace{4em}``\hspace{4em}, corresponding to the hour angle \(h\),]
\[
\cos(\zeta+x)=\cos\zeta-2\sin\tfrac{1}{2}h^2\,.\cos\varphi\,.\cos\delta=\cos\zeta-B.
\]
Let
\[
x=Bu'+BBu''+B^3u'''+\text{etc.};
\]
\noindent 
then, if only \(B\) is treated as variable,
\[
\frac{dx}{dB}=u'+2Bu''+3BBu'''+4B^3u^{\mathrm{IV}}+\text{etc.}
\]
\noindent 
Now
\[
\frac{d\cos(\zeta+x)}{dB}=-\sin(\zeta+x)\cdot\frac{dx}{dB}=-1.
\]
\noindent 
Thus
\[
\frac{dx}{dB}=\frac{1}{{\surd}(1-(\cos\zeta-B)^2)}=\frac{1}{\sin\zeta}\left(1+\frac{2\cos\zeta}{\sin\zeta^2}B-\frac{BB}{\sin\zeta^2}\right)^{-\frac{1}{2}}.
\]
\noindent 
[Expanding in powers of \(B\) gives]
\[
\left[\frac{dx}{dB}\right]=\frac{1}{\sin\zeta}-\frac{\cos\zeta}{\sin\zeta^3}B+\left(\frac{1}{2\sin\zeta^3}+\frac{3\cos\zeta^2}{2\sin\zeta^5}\right)BB-\left(\frac{3\cos\zeta}{2\sin\zeta^5}+\frac{5\cos\zeta^3}{2\sin\zeta^7}\right)B^3
\]
\[
+\left(\frac{3}{8\sin\zeta^5}+\frac{15\cos\zeta^2}{4\sin\zeta^7}+\frac{35\cos\zeta^4}{8\sin\zeta^9}\right)B^4+\text{etc.}
\]
\[
\Bigg[+(-1)^n\,\frac{1.3.5\ldots(2n-1)}{1.2.3\ldots n}\Bigg\{\frac{\cos\zeta^n}{\sin\zeta^{n+1}}+\frac{n(n-1)}{2(2n-1)}\,\frac{\cos\zeta^{n-2}}{\sin\zeta^{n-1}}
\]
\[
\hspace*{10em}+\frac{n(n-1)(n-2)(n-3)}{2.4(2n-1)(2n-3)}\,\frac{\cos\zeta^{n-4}}{\sin\zeta^{n-3}}+\cdots\Bigg\}B^n+\cdots\Bigg].
\]
\par\Needspace{4\baselineskip}\SourceLeaf{369}\HistoricalHead{364}{L}{SPHERICAL AND PRACTICAL ASTRONOMY. POSTHUMOUS PAPERS.}
Hence [, if] \(\frac{B}{\sin\zeta}=C\) [is set,] {\small 
\begin{align*}
x={}&C-\tfrac{1}{2}\,\mathrm{cotg}\,\zeta\,.\,CC+(\tfrac{1}{2}\,\mathrm{cotg}\,\zeta^2+\tfrac{1}{6})\,C^3-(\tfrac{5}{8}\,\mathrm{cotg}\,\zeta^3+\tfrac{3}{8}\,\mathrm{cotg}\,\zeta)\,C^4\\
&+(\tfrac{7}{8}\,\mathrm{cotg}\,\zeta^4+\tfrac{3}{4}\,\mathrm{cotg}\,\zeta^2+\tfrac{3}{40})\,C^5-(\tfrac{21}{16}\,\mathrm{cotg}\,\zeta^5+\tfrac{35}{24}\,\mathrm{cotg}\,\zeta^3+\tfrac{5}{12}\,\mathrm{cotg}\,\zeta)\,C^6\\
&+(\tfrac{33}{16}\,\mathrm{cotg}\,\zeta^6+\tfrac{45}{16}\,\mathrm{cotg}\,\zeta^4+\tfrac{15}{16}\,\mathrm{cotg}\,\zeta^2+\tfrac{5}{112})\,C^7+\cdots\\
&-(-1)^n\,\frac{1.3.5\ldots(2n-3)}{1.2.3\ldots n}\Bigl(\mathrm{cotg}\,\zeta^{n-1}+\frac{(n-1)\,(n-2)}{2\,(2n-3)}\,\mathrm{cotg}\,\zeta^{n-3}\\
&\hspace{14em}+\frac{(n-1)\,(n-2)\,(n-3)\,(n-4)}{2\,.\,4\,(2n-3)\,(2n-5)}\,\mathrm{cotg}\,\zeta^{n-5}+\cdots\Bigr)\,C^n\pm\cdots.
\end{align*}
}
\begin{center}\rule{8em}{0.4pt}\end{center}

[II.] In general [the equation
\[
\cos z=\sin\varphi\,\sin\delta+\cos\varphi\,\cos\delta\,\cos h
\]
\noindent 
gives, on setting] \(\sin\tfrac{1}{2}\,\delta h=\eta\) and \(\Bigl[\frac{dz}{dh}=\Bigr]\,\frac{\cos\varphi\,\cos\delta\,\sin h}{\sin z}=M\) [and expanding in powers of \(\eta\):]
\begin{align*}
\delta z={}&M\delta h+(2M\,\mathrm{cotg}\,h-2MM\,\mathrm{cotg}\,z)\,\eta\eta\\
&+(-\tfrac{4}{3}M-4MM\,\mathrm{cotg}\,h\,\mathrm{cotg}\,z+\tfrac{4}{3}M^3(1+3\,\mathrm{cotg}\,z^2))\,\eta^3\\
&+(2MM\,\mathrm{cotg}\,z\,(1-\mathrm{cotg}\,h^2)+4\,M^3\,\mathrm{cotg}\,h\,(1+3\,\mathrm{cotg}\,z^2)\\
&\hspace{16em}-M^4\,\mathrm{cotg}\,z\,(6+10\,\mathrm{cotg}\,z^2))\,\eta^4+\cdots.
\end{align*}
\begin{center}\rule{8em}{0.4pt}\end{center}

\begin{center}\rule{\linewidth}{0.4pt}\\[2pt]{\small [Handwritten entry in \textsc{Gauss}'s copy of \textsc{Lalande}, \textit{Tables de Logarithmes}.]}\\[-4pt]\rule{\linewidth}{0.4pt}\end{center}

\noindent\hspace*{\parindent}\begin{tabular}{@{}l@{\qquad}r@{\enspace}l@{}}
[III.] & \(a\) & altitude near the culmination\\
 & \(a+x\) & altitude at the culmination\\
 & \(\delta\) & declination\\
 & \(\varphi\) & elevation of the pole \(=90^0+\delta-a-x\)\\
 & [\(h\) & hour angle.
\end{tabular}

Taking the difference of the two equations
\begin{align*}
\sin a&=\sin\varphi\,\sin\delta+\cos\varphi\,\cos\delta\,\cos h,\\
\sin(a+x)&=\sin\varphi\,\sin\delta+\cos\varphi\,\cos\delta
\end{align*}
\noindent 
gives] \SourceLeaf{370}\HistoricalHead{365}{R}{CIRCUMMERIDIAN ALTITUDES.\quad DURATION OF TWILIGHT.}
\[
\sin\tfrac{1}{2}x=\frac{\cos\delta\cos\varphi\sin\frac{1}{2}h^2}{\cos(a+\frac{1}{2}x)};
\]
\noindent
[and if we put] \(h\) in seconds of time \(=n\),

\noindent[then, to a very close approximation, we have:]
\[
x=\frac{112{,}5\,n^2\cos\delta\cos\varphi}{206\,265^2\sin(\varphi-\delta)}\cdot\frac{\sqrt[3]{\sec\frac{1}{2}x}}{\sqrt[3]{\sec\frac{1}{2}h^2}}\cdot\frac{\sin(\varphi-\delta)}{\sin(\varphi-\delta+\frac{1}{2}x)}.
\]

\vspace{1.7\baselineskip}\par\endgroup

%% ---- begin parts/verschiedenes_4_370b_373.tex (inlined; the line after its last line continues the line that input it)
\begingroup\setlength{\emergencystretch}{3em}\tolerance=1000
\par\Needspace{11\baselineskip}\hypertarget{en-native-370b}{}\HistoricalHead{365}{R}{CIRCUMMERIDIAN ALTITUDES.\quad DURATION OF TWILIGHT.}
\begin{center}
[4.]

\rule{.25\textwidth}{.4pt}\\
{\small [Loose slips, Lc 1.]}\\
\rule{.25\textwidth}{.4pt}
\end{center}\nopagebreak[4]

\begin{center}\textls[120]{Least interval of time between the passages through two given almucantars, purely analytically.}\end{center}\nopagebreak[4]

Altitudes \(a=A+\alpha\), \(a'=A-\alpha\)

Hour angles \(h=H-\varepsilon\), \(h'=H+\varepsilon\)

Altitude of the pole \(\varphi\)

Declination \(\delta\).

[For a given altitude of the pole \(\varphi\), we seek the declination \(\delta\) for which the stated interval of time \(h'-h=2\varepsilon\) is as short as possible.]
\begin{flalign*}
\text{1)}&& \sin a&=\sin\varphi\sin\delta+\cos\varphi\cos\delta\cos h&&\\
\text{2)}&& \sin a'&=\sin\varphi\sin\delta+\cos\varphi\cos\delta\cos h'&&
\end{flalign*}
\noindent 
The condition for a minimum is \(\frac{d(h'-h)}{d\delta}=0\), or \(\frac{dh}{d\delta}=\frac{dh'}{d\delta}\), hence
\begin{flalign*}
\text{3)}&& \frac{\sin\varphi\cos\delta-\cos\varphi\sin\delta\cos h}{\sin h}&=\frac{\sin\varphi\cos\delta-\cos\varphi\sin\delta\cos h'}{\sin h'}.&&
\end{flalign*}

Let us also put
\begin{flalign*}
\text{4)}&& F\cos a&=\sin\varphi\cos\delta-\cos\varphi\sin\delta\cos h&&\\
\text{5)}&& G\cos a&=\hphantom{\sin\varphi\cos\delta-\cos\varphi\sin\delta\cos h}\llap{$\cos\varphi\sin h$}&&\\
\text{6)}&& F'\cos a'&=\sin\varphi\cos\delta-\cos\varphi\sin\delta\cos h'&&\\
\text{7)}&& G'\cos a'&=\hphantom{\sin\varphi\cos\delta-\cos\varphi\sin\delta\cos h'}\llap{$\cos\varphi\sin h'$}.&&
\end{flalign*}
\noindent 
By squaring equations 1), 4), and 5) and adding, we get
\[
FF+GG=1,
\]
\par\Needspace{4\baselineskip}\SourceLeaf{371}\HistoricalHead{366}{L}{SHERICAL AND PRACTICAL ASTRONOMY. POSTHUMOUS PAPERS.}
\noindent and similarly from 2), 6), and 7) we get
\[
F'F'+G'G'=1.
\]
\noindent 
Equation 3) gives \(\frac{F}{G}=\frac{F'}{G'}\). It follows that either \(F'=F\), \(G'=G\) or \(F'=-F\), \(G'=-G\) must hold, which gives two different ways to satisfy equations 1), 2), and 3).

\begin{center}\textls[120]{First solution}: \(F'=F\), \(G'=G\).\end{center}\nopagebreak[4]

First note that by 5) and 7) the quantities \(\sin h\), \(\sin h'\) have the same sign, so the transits across the two almucantars must take place on one and the same side of the meridian, so long as \(a\) and \(a'\) remain between the bounds \(-90^0\) and \(+90^0\). Now, in equations 1), 2); 4), 6); 5), 7), replace \(a\), \(a'\), \(h\), \(h'\) by \(A\), \(\alpha\), \(H\), \(\varepsilon\). Adding and subtracting the equations in each pair then gives
\[
\begin{array}{@{}r@{\qquad}r@{\;=\;}l@{}}
\text{8)} & \sin A\cos\alpha & \sin\varphi\sin\delta+\cos\varphi\cos\delta\cos H\cos\varepsilon\\
\text{9)} & \cos A\sin\alpha & \phantom{\sin\varphi\sin\delta+{}}\cos\varphi\cos\delta\sin H\sin\varepsilon\\
\text{10)} & F\cos A\cos\alpha & \sin\varphi\cos\delta-\cos\varphi\sin\delta\cos H\cos\varepsilon\\
\text{11)} & F\sin A\sin\alpha & \phantom{\sin\varphi\cos\delta-{}}\cos\varphi\sin\delta\sin H\sin\varepsilon\\
\text{12)} & G\cos A\cos\alpha & \cos\varphi\sin H\cos\varepsilon\\
\text{13)} & G\sin A\sin\alpha & \cos\varphi\cos H\sin\varepsilon.
\end{array}
\]

It follows from \(10)\times13)-11)\times12)\) that
\[
\cos\varphi\sin\varphi\cos\delta\cos H\sin\varepsilon-\cos\varphi^2\sin\delta\cos\varepsilon\sin\varepsilon=0,
\]
\noindent 
or
\[
\begin{array}{@{}r@{\qquad}r@{\;=\;}l@{}}
\text{14)} & \tan\!\mathrm{g}\,\varphi\cos H & \tan\!\mathrm{g}\,\delta\cos\varepsilon.
\end{array}
\]
\noindent 
From \(9)^2+11)^2+13)^2\) we get \(\sin\alpha^2=\cos\varphi^2\sin\varepsilon^2\), or
\[
\begin{array}{@{}r@{\qquad}r@{\;=\;}l@{}}
\text{15)} & \sin\alpha & \pm\cos\varphi\sin\varepsilon,
\end{array}
\]
\noindent 
and hence, from 9), 11), 12), 13),
\[
\begin{array}{@{}r@{\qquad}r@{\;=\;}l@{}}
\text{16)} & \cos\;A & \pm\cos\delta\sin H\\
\text{17)} & F\sin A & \pm\sin\delta\sin H\qquad\text{unnecessary}\\[1ex]
\text{18)} & G\cos\alpha & \pm\dfrac{\cos\varphi\cos\varepsilon}{\cos\delta}\\[2ex]
\text{19)} & G\sin A & \pm\cos H
\end{array}
\]
\par\Needspace{4\baselineskip}\SourceLeaf{372}\HistoricalHead{367}{R}{DURATION OF TWILIGHT.}
\noindent and from 18), 19),
\begin{flalign*}
&\text{20)}&\cos\alpha\cos H\cos\delta&=\sin A\cos\varphi\cos\varepsilon;&&
\end{flalign*}
\noindent 
combining this with 14) gives
\begin{flalign*}
&\text{21)}&\cos\alpha\sin\delta&=\sin A\sin\varphi.&&
\end{flalign*}
\noindent 
Equations 15), 16), 21) give the solution to the problem [, with \(\varepsilon\) found from 15), \(\delta\) from 21), and then \(H\) from 16), the last more accurately and unambiguously from 14)].

\begin{center}\textls[120]{Second solution}: \(F'=-F\), \(G'=-G\).\end{center}\nopagebreak[4]
Here, by equations 5) and 7), the transits will lie on opposite sides of the meridian. Equations 1), 2), 4)–7) now take the form
\begin{flalign*}
&\text{22)}&\sin A\cos\alpha&=\phantom{-}\sin\varphi\sin\delta+\cos\varphi\cos\delta\cos H\cos\varepsilon&&\\
&\text{23)}&\cos A\sin\alpha&=\hphantom{-\sin\varphi\sin\delta+{}}\cos\varphi\cos\delta\sin H\sin\varepsilon&&\\
&\text{24)}&F\sin A\sin\alpha&=-\sin\varphi\cos\delta+\cos\varphi\sin\delta\cos H\cos\varepsilon&&\\
&\text{25)}&F\cos A\cos\alpha&=\hphantom{-\sin\varphi\cos\delta}-\cos\varphi\sin\delta\sin H\sin\varepsilon&&\\
&\text{26)}&G\sin A\sin\alpha&=\hphantom{-\sin\varphi\cos\delta}-\cos\varphi\sin H\cos\varepsilon&&\\
&\text{27)}&G\cos A\cos\alpha&=\hphantom{-\sin\varphi\cos\delta}-\cos\varphi\cos H\sin\varepsilon.&&
\end{flalign*}
Hence, by 24)~\(\times\)~27)~\(-\)~25)~\(\times\)~26),
\[
0=\cos\varphi\sin\varphi\cos\delta\cos H\sin\varepsilon-\cos\varphi^2\sin\delta\cos\varepsilon\sin\varepsilon,
\]
\noindent 
or
\begin{flalign*}
&\text{27[a])}&\operatorname{tang}\varphi\cos H&=\operatorname{tang}\delta\cos\varepsilon.&&
\end{flalign*}
Further, from 23)\(^2+{}\)25)\(^2+{}\)27)\(^2\): \(\cos A^2=\cos\varphi^2\sin\varepsilon^2\), or
\begin{flalign*}
&\text{28)}&\cos A&=\pm\cos\varphi\sin\varepsilon,&&
\end{flalign*}
\noindent 
and in conjunction with 23), 25), 27):
\begin{flalign*}
&\text{29)}&\sin\alpha&=\pm\cos\delta\sin H&&\\
&\text{30)}&F\cos\alpha&=\pm\sin\delta\sin H&&\\
&\text{31)}&G\cos\alpha&=\pm\cos H&&\\
&\text{32)}&G\sin A&=\pm\tfrac{\cos\varphi\cos\varepsilon}{\cos\delta}.&&
\end{flalign*}
\noindent 
Then from 31) and 32)
\par\Needspace{4\baselineskip}\SourceLeaf{373}\HistoricalHead{368}{L}{SPHERICAL AND PRACTICAL ASTRONOMY. POSTHUMOUS PAPERS.}
\noindent\hspace*{\parindent}33)\hfill\(\cos\alpha\cos\varphi\cos\varepsilon=\sin A\cos H\cos\delta\)\hfill\mbox{}

\noindent and combining this with 27[a]):

\noindent\hspace*{\parindent}34)\hfill\(\cos\alpha\sin\varphi=\sin A\sin\delta\)\hfill\mbox{}

\noindent where 28), 29), and 34) contain everything needed for the solution.

For the first solution, incidentally, in 15)–19) one must choose either only the upper or only the lower [signs], and likewise for the second solution in equations 28)–32).

\begin{center}\rule{4.5em}{0.4pt}\end{center}

Geometry gives the neatest solution if the construction is carried out on a celestial sphere on which the stars are fixed and the zenith moves. Instead of the prescribed altitudes \(a\), \(a'\), it is better to use the zenith distances \(90^0-a=t\), \(90^0-a'=t'\). Consider on that sphere the quadrilateral with \(PZ=PZ'=90^0-\varphi\), \(SZ=t\), \(SZ'=t'\). With these prescribed lengths for its sides, the

\begin{center}
\GaussFigure{e-045}{\begin{tikzpicture}[scale=0.8,line width=1.1pt]
% left figure
\coordinate (P1) at (3.78,3.25);
\coordinate (Z1) at (2.0,0.6);
\coordinate (Za) at (6.5,1.6);
\coordinate (S1) at (4.9,2.25);
\draw (Z1) to[bend left=15] (P1);
\draw (P1) to[bend left=18] (Za);
\draw (Z1) to[bend left=15] (S1);
\draw (S1) to[bend left=10] (Za);
\node[above] at (P1) {\(P\)};
\node[below] at (Z1) {\(Z\)};
\node[below right] at (Za) {\(Z'\)};
\node[below] at (S1) {\(S\)};
% right figure
\coordinate (P2) at (11.5,3.25);
\coordinate (Z2) at (10.15,0.45);
\coordinate (Zb) at (12.4,0.4);
\coordinate (S2) at (13.6,1.05);
\draw (Z2) to[bend left=15] (P2);
\draw (P2) to[bend left=18] (Zb);
\draw (Z2) to[bend left=15] (S2);
\draw (S2) to[bend right=5] (Zb);
\node[above] at (P2) {\(P\)};
\node[below] at (Z2) {\(Z\)};
\node[below] at (Zb) {\(Z'\)};
\node[right] at (S2) {\(S\)};
\end{tikzpicture}}
\end{center}

\noindent quadrilateral can be shifted into infinitely many different shapes, but in such a way that \(ZZ'\) can be no greater than \(t+t'\) and no less than \(t-t'\). At the same time, however, \(ZZ'\) can be no greater than \(2\,(90^0-\varphi)\). If \(t+t'<2\,(90^0-\varphi)\), both shapes (\(ZZ'=t-t'\) and \(ZZ'=t+t'\)) are possible, and the corresponding values of the angle \(P\) give the shortest and longest times for the passage from \(t\) to \(t'\). In the opposite case there is only a minimum, no maximum; for \(P\) can then reach \(180^0\) and, as the quadrilateral changes shape further, pass to reflex values.
\par\endgroup

%% ---- begin parts/verschiedenes_5_374_375.tex (inlined; the line after its last line continues the line that input it)
\par\begingroup\setlength{\emergencystretch}{3em}\tolerance=1000
\par\Needspace{10\baselineskip}\SourceLeaf{374}\HistoricalHead{369}{R}{DURATION OF TWILIGHT.}\HistoricalFoot{XI1.}{47}
\begin{center}
[5.]\\[8pt]
\rule{.27\textwidth}{.4pt}\\[2pt]
{\small [Loose slips, Lc 1.]}\\[-4pt]
\rule{.27\textwidth}{.4pt}
\end{center}\nopagebreak[4]
\begin{center}\textls[120]{Twilight [at] southern declination} \(=\delta\), \textls[120]{[whose] duration and that of equinoctial twilight} [\(\lambda\)] \textls[120]{[are] equal.}\quad \(D\) [\(=\)] \textls[120]{depression below the horizon at the end of twilight,} \(t=\) \textls[120]{hour angle at sunset.}\end{center}\nopagebreak[4]

\noindent\hspace*{2em}\makebox[3em][l]{1)}\hfill\(\sin D=\sin\varphi\sin\delta-\cos\varphi\cos\delta\cos(t+\lambda),\)\hfill\null

\noindent\hspace*{2em}\makebox[3em][l]{2)}\hfill\(\sin D=\cos\varphi\sin\lambda\)\hfill\null

\noindent[for the equinox, where \(\delta=0\), \(t=90^0\)]

\noindent\hspace*{2em}\makebox[3em][l]{3)}\hfill\(0=\sin\varphi\sin\delta-\cos\varphi\cos\delta\cos t.\)\hfill\null

\noindent\hspace*{4em}From 1) and 2):

\noindent\hspace*{2em}\makebox[3em][l]{[3 a]}\hfill\(\sin\lambda=\operatorname{tang}\varphi\sin\delta-\cos\delta\cos t\cos\lambda+\cos\delta\sin t\sin\lambda.\)\hfill\null

\noindent\hspace*{4em}[From] 1), 2), 3):

\noindent\hspace*{2em}\makebox[3em][l]{[3 b]}\hfill\(\sin\lambda=\cos\delta\cos t\,.\,(1-\cos\lambda)+\cos\delta\sin t\sin\lambda.\)\hfill\null

\noindent[The last two equations give
\[
0=\operatorname{tang}\varphi\sin\delta-\cos\delta\cos t,
\]
\noindent 
and from 3 b)
\[
1=\cos\delta\cos t\operatorname{tang}\tfrac{1}{2}\lambda+\cos\delta\sin t.].
\]
\noindent 
Thus

\noindent\hspace*{2em}\makebox[3em][l]{4)}\hfill\(1=\operatorname{tang}\varphi\sin\delta\operatorname{tang}\tfrac{1}{2}\lambda+\cos\delta\sin t\)\hfill\null

\noindent or, squaring,
\[
1-2\operatorname{tang}\varphi\sin\delta\operatorname{tang}\tfrac{1}{2}\lambda+\operatorname{tang}\varphi^2\sin\delta^2\operatorname{tang}\tfrac{1}{2}\lambda^2=\cos\delta^2-\operatorname{tang}\varphi^2\sin\delta^2
\]
\noindent 
and
\[
\sin\delta=\frac{2\operatorname{tang}\varphi\operatorname{tang}\tfrac{1}{2}\lambda}{1+\operatorname{tang}\varphi^2+\operatorname{tang}\varphi^2\operatorname{tang}\tfrac{1}{2}\lambda^2}=\frac{2\cos\varphi\sin\varphi\operatorname{tang}\tfrac{1}{2}\lambda}{1+\sin\varphi^2\operatorname{tang}\tfrac{1}{2}\lambda^2};
\]
\noindent 
or, putting
\[
\sin\varphi\operatorname{tang}\tfrac{1}{2}\lambda=\operatorname{tang}w
\]
\noindent 
[where \(\lambda\) can be determined from 2)]:
\[
\sin\delta=\frac{2\cos\varphi\operatorname{tang}w}{1+\operatorname{tang}w^2}=\cos\varphi\sin2w.
\]
\begin{center}Q. E. D.\end{center}
\par\Needspace{10\baselineskip}\SourceLeaf{375}\HistoricalHead{370}{L}{SPHERICAL AND PRACTICAL ASTRONOMY. CORRESPONDENCE.}
\begin{center}REMARKS.\end{center}\nopagebreak[4]
The slips of paper from which the preceding two notes are taken were found in \textsc{Gauss}'s copy of \textsc{Fontana}'s \textit{Disquisitiones physico-mathematicae}; they are now filed in the posthumous papers under Lc 1. In one chapter \textsc{Fontana} solves the problem of the shortest twilight, which \textsc{Gauss} treats in note [4]. Both this problem and the one solved in note [5] had been taken up at the time by others besides \textsc{Nonius}, whose name and formulas \textsc{Gauss} gives on one of the slips; cf. Berliner astronomisches Jahrbuch für 1783, p. 94, and Connaissance des Temps pour l'an 1818, p. 382.

The duration of the shortest twilight follows from the first note if we apply it to the sun. At small southern declinations of the sun, twilight is shorter than at the equinox and reaches a minimum; as the declination decreases further, it lengthens again, becomes equal to equinoctial twilight, and exceeds it.

For Göttingen (\(\varphi=51^0{,}530\)) one finds, for the shortest twilight, if one takes \(\mathrm{A}-\alpha=-18^0\), \(2\varepsilon=1^{\mathrm{h}}56^{\mathrm{m}}{,}5\), \(H=6^{\mathrm{h}}22^{\mathrm{m}}{,}1\), and \(\delta=-7^0{,}12\); and for the declination at which the duration of twilight equals that at the equinoxes (namely \(1^{\mathrm{h}}59^{\mathrm{m}}{,}1\)), \(\delta=-14^0{,}38\).
\nopagebreak[4]\begin{flushright}\textsc{Brendel}.\end{flushright}
\nopagebreak[4]\begin{center}\rule{.3\textwidth}{.4pt}\end{center}
\par\endgroup

%% ---- begin parts/verschiedenes_6_376_378.tex (inlined; the line after its last line continues the line that input it)
\par\begingroup\setlength{\emergencystretch}{3em}\tolerance=1000
\par\Needspace{13\baselineskip}\SourceLeaf{376}\HistoricalHead{371}{R}{LUNAR ECLIPSES.}\HistoricalFoot{}{47*}
\medskip
\begin{center}[6.]\\[2pt]{\large [ON THE COMPUTATION OF LUNAR ECLIPSES.]}\\[6pt]\textsc{Gauss} to \textsc{Gerling} [undated.]\end{center}\nopagebreak[4]

The solution to the problem of determining the beginning and end of the [lunar] eclipse on the earth, taking its spheroidal shape into account, is not quite right[\begingroup\GaussNewcommand{\thefootnote}{*)}\footnotemark\GaussNewcommand{\thefootnote}{[*)}\footnotetext{The purpose of the letter is clear from its closing words, which read:] ``Otherwise I found nothing substantial to object to in your exposition. Tomorrow I will give your manuscript to Mr. \textsc{Enke} to take with him.''}\endgroup]. Obviously, at the very beginning of the eclipse, the circle that is the projection of the moon and the ellipse that is the projection of the earth must touch. But the point of contact and the centers of the circle and ellipse no longer lie on one straight line, as you assumed they did even for the spheroidal earth. It seems to me that the simplest completely rigorous solution in this case might run as follows:

Let

\noindent\hangindent=4.5em\hangafter=1\makebox[4.5em][r]{\(\delta\) \dots\ }be the radius of the moon,

\noindent\hangindent=4.5em\hangafter=1\makebox[4.5em][r]{\(\xi\), \(\eta\) \dots\ }the coordinates of the moon's center at the beginning or end of the eclipse,

\noindent\hangindent=4.5em\hangafter=1\makebox[4.5em][r]{\(x, y\) \dots\ }the coordinates of the point on the projected outline of the earth where contact occurs,

\noindent\hangindent=4.5em\hangafter=1\makebox[4.5em][r]{\(a\), \(b\) \dots\ }the semi-axes of the projection of the earth's spheroid,

\noindent then we have

\noindent\hspace*{2em}1)\hfill\(\frac{xx}{aa}+\frac{yy}{bb}=1\)\hfill\hbox{}

\noindent\hspace*{2em}2)\hfill\((\xi-x)^2+(\eta-y)^2=\delta\delta\)\hfill\hbox{}

\noindent\hspace*{2em}3)\hfill\((\xi-x)\,dx+(\eta-y)\,dy=0.\)\hfill\hbox{}
\par\Needspace{4\baselineskip}\SourceLeaf{377}\HistoricalHead{372}{L}{SPHERICAL AND PRACTICAL ASTRONOMY. CORRESPONDENCE.}
\noindent This third equation follows from the condition for contact: of all points on the boundary of the earth's ellipse, the one with coordinates \(x, y\) must give the smallest \(\delta\) relative to the point with coordinates \(\xi, \eta\), which is to be taken as fixed. Thus 3) is found by differentiating 2) while treating only \(x\) and \(y\) as variables. --- Differentiating 1) gives
\begin{flalign*}
&\text{4)} && \frac{x\,dx}{aa}+\frac{y\,dy}{bb}=0, &&
\end{flalign*}
\noindent 
and combining 3) and 4) gives
\begin{flalign*}
&\text{5)} && aay\,(\xi-x)=bbx(\eta-y). &&
\end{flalign*}
\noindent 
To satisfy 2), put
\begin{flalign*}
&\text{6)} && \xi-x=\delta\cos\psi &&\\
&\text{7)} && \eta-y=\delta\sin\psi; &&
\end{flalign*}
\noindent 
then 5) becomes
\begin{flalign*}
&\text{8)} && \frac{aay}{bbx}=\mathrm{tg}\,\psi, &&
\end{flalign*}
\noindent 
and consequently, if we determine \(x\) and \(y\) from 1) and 8), it follows from 6) and 7) that
\begin{flalign*}
&\text{9)} && \xi=\left\{\frac{aa}{\sqrt{(aa\cos\psi^2+bb\sin\psi^2)}}+\delta\right\}\cos\psi &&\\
&\text{10)} && \eta=\left\{\frac{bb}{\sqrt{(aa\cos\psi^2+bb\sin\psi^2)}}+\delta\right\}\sin\psi. &&
\end{flalign*}
Now since \(\xi\) and \(\eta\) are functions of the time \(t\), we have two equations connecting \(t\) and \(\psi\), from which both quantities must be determined. The indirect method will be the most convenient for this. To get approximate values first, then, one may take \(b=a\) and assume that the moon moves in a straight line, with the distance it travels proportional to time. Thus \(\xi\) and \(\eta\) have the form

\noindent\(\left.\begin{array}{@{}l@{}}\xi\;=A+Bt\\ \eta=C+Dt\end{array}\right\}\)\ \parbox[c]{0.76\linewidth}{where for convenience one can also set \(A=0\),\\  if one counts time from the instant of \Conjunction{} in right ascension,}

\noindent so \(D\xi-B\eta=DA-BC\), or
\[
D(a+\delta)\cos\psi-B(a+\delta)\sin\psi=DA-BC,
\]
\noindent 
from which \(\psi\) follows easily, and with it \(t\). Once the approximate values have been found, \(\xi\) and \(\eta\) may be treated as linear in \(t\), or as having the form \(\xi=A'+B't\), \(\eta=C'+D't\), at least within the short interval between \HistoricalHead{373}{R}{LUNAR ECLIPSES.}\SourceLeaf{378}these approximate instants and the true ones. It is better now to count \(t\) from the approximate times of the beginning and end (it goes without saying that a separate calculation is needed \textls[120]{for each}); \(A'\) and \(C'\) are then equal to the first approximate values of \(\xi\) and \(\eta\), and \(B'\), \(D'\) are easily found to the utmost accuracy by interpolation or otherwise.

If one then substitutes the values of \(\xi\) and \(\eta\) from 9) and 10) in the equation \(D'\xi-B'\eta=D'A'-B'C'\), one gets an equation in which only \(\psi\) is unknown, and so can find it from that equation by a straightforward calculation. From \(\psi\) one can then readily find the altitude of the pole, the hour angle, \(\xi\), and \(t\), and from \(t\) and the hour angle the longitude of the place\begingroup\GaussNewcommand{\thefootnote}{*)}\footnote{Obviously \(\psi\) denotes the direction of the straight line from the point of contact to the center of the \MoonSign; the direction of the straight line from the center of the earth to the point of contact has tangent \(\frac{y}{x}\), while the former angle has tangent \(\frac{aay}{bbx}\).}\endgroup. . . .

\nopagebreak[4]\begin{center}\rule{1.6in}{0.4pt}\end{center}
\par\endgroup

\GaussFitTablestrue%% the edition's file hook (FitTables)
\par\begingroup\setlength{\emergencystretch}{3em}\tolerance=1000
\par\Needspace{13\baselineskip}\SourceLeaf{379}\HistoricalHead{374}{L}{SPHERICAL AND PRACTICAL ASTRONOMY. POSTHUMOUS PAPERS.}
\medskip
\begin{center}
{[}7.{]}\\[2pt]
{\large {[}DETERMINATION OF LONGITUDE FROM OCCULTATIONS OF STARS.{]}}\\[6pt]
\rule{.32\textwidth}{.4pt}\\[-2pt]
{\small {[}From Notebook Be ({\scriptsize 19}), page {\scriptsize 71}.{]}}\\[-6pt]
\rule{.32\textwidth}{.4pt}
\end{center}

\begin{center}
Occultation of Aldebaran 1812 Oct. 22.\\[4pt]
From the Connaissance des tems.
\end{center}

\begin{center}\small\setlength{\tabcolsep}{2pt}
\begin{tabular}{r@{\,}r@{\;}r|l@{\,}r@{\;}r|l@{\,}r@{\;}r|l@{\,}r@{\;}r|l@{\,}r@{\;}r|c|c}
\multicolumn{3}{c|}{T[rue] T.} & \multicolumn{3}{c|}{Sid[ereal]. T.} & \multicolumn{3}{c|}{Hour A.} & \multicolumn{3}{c|}{\shortstack{Longitude\\of the\,\MoonSign}} & \multicolumn{3}{c|}{\shortstack{Latitude\\of the \MoonSign}} & \shortstack{Eq.\,H.\\Par[allax]} & Semid[iameter]\\
\(10^{\mathrm{h}}\) & \(40^{\mathrm{m}}\) & \(0^{\mathrm{s}}\) & \(0^{\mathrm{h}}\) & \(29^{\mathrm{m}}\) & \(15\overset{\mathrm{s}}{,}1\) & \(20^{\mathrm{h}}\) & \(4^{\mathrm{m}}\) & \(3\overset{\mathrm{s}}{,}3\) & \(65^0\) & \(47'\) & \(27\overset{\prime\prime}{,}9\) & \(-\,5^0\) & \(0'\) & \(17\overset{\prime\prime}{,}3\) & \(3622\overset{\prime\prime}{,}56\) & \\
12 & 40 & 0 & 2 & 29 & 34,1 & 22 & 4 & 22,3 & 67 & 1 & 23,3 & \(-\,4\) & 59 & 12,5 & 3618,72 & \(993\overset{\prime\prime}{,}7\)\\
14 & 40 & 0 & 4 & 29 & 53,1 & 24 & 4 & 41,3 & 68 & 15 & 8,3 & \(-\,4\) & 57 & 59,6 & 3614,89 & \\
\end{tabular}
\end{center}

\begin{center}
\begin{tabular}{r@{\ }l@{\quad\enspace}l@{\ \ }l@{\quad\enspace}l@{\ \ }l}
Aldebaran :\ \ AR & \(=66^0\,17'\,56\overset{\prime\prime}{,}7\) & Longitude & \(67^0\,10'\,28\overset{\prime\prime}{,}2\) & Obl. Ecl. & \(23^0\,27'\,42\overset{\prime\prime}{,}4\)\\
D & \(=16\quad\ 7\ \,20,7\) & Latitude & \(-\,5\ \,28\ \,45,5\) & {[}\(p=\){]} & \(\phantom{0}9\ \,15\quad 5,9\)
\end{tabular}
\end{center}

\noindent\hspace*{3em}To compute the coordinates of the moon

\begin{center}
\begin{tabular}{l@{\qquad\quad}l}
Longitude of the moon \(\lambda\) & Longitude of the star \(l\)\\[2pt]
Latitude of the moon \(\beta\) & Latitude of the star \(b\)\\[2pt]
 & Position angle \(p\)
\end{tabular}
\end{center}

\noindent\makebox[3em][l]{[1]}\hfill\(\displaystyle\frac{\mathrm{tang}\,\beta}{\cos(\lambda-l)}=\mathrm{tang}\,\beta^*\qquad\beta^*=\beta+\frac{\sin2\beta\,.\,(\lambda-l)^2}{4\times206265}\)\hfill\null

\noindent\makebox[3em][l]{[2]}\hfill\(\displaystyle\frac{\mathrm{tang}(\lambda-l)\cos\beta^*}{\sin(\beta^*-b)}=\mathrm{tang}\,u\qquad\mathrm{tang}\,u=\frac{\lambda-l}{\beta^*-b}\cos\beta^*\sqrt[3]{\sec(\lambda-l)^2.\sec(\beta^*-b)}\)\hfill\null

\noindent\makebox[3em][l]{[3]}\hfill\(\displaystyle\frac{206265\sin(\lambda-l)\,.\cos\beta}{\sin u}\,\frac{\sin(\mathrm{par.\ hor.\ const.})}{\sin(\mathrm{par.\ hor.})}=A=\frac{(\lambda-l)\cos\beta\,.\sin(\mathrm{par.\ c.})}{\sqrt[3]{\sec(\lambda-l)}\,.\sin u\sin(\mathrm{par.})}\)\hfill\null

\noindent\makebox[3em][l]{[4]}\hfill\(\displaystyle\left.\begin{aligned}x&=A\sin(u-p)\\y&=A\cos(u-p)\end{aligned}\right\}\) with reference to the equator.\hfill\null
\par\Needspace{4\baselineskip}\SourceLeaf{380}\HistoricalHead{375}{R}{OCCULTATIONS OF STARS.}
[In the example, for the first and last places we get:]
\begin{center}
\begin{tabular}{r@{\qquad\qquad}r@{\qquad\qquad}r}
$\beta^*$ & $-\quad5^0\;\;0'\,22''$ & $-\quad4^0\,58'\;\;3''$\\[2pt]
$u$ & $108\;\;56\;\;30$ & $64\;\;\;30\;\;\mathit{58}$\\[2pt]
[log] $A$ & $3{,}71927\,n$ & $3{,}6321\mathit{0}$\\[2pt]
$x$ & $-\,5164\overset{\prime\prime}{,}5$ & $+\,3522\overset{\prime\prime}{,}6$\\[2pt]
$y$ & $+\;\;\;881{,}9$ & $+\,244\mathit{2}{,}\mathit{4}$
\end{tabular}
\end{center}
[Let the following be given for the]
\begin{center}
\begin{tabular}{c@{\qquad\qquad}c@{\qquad\qquad\qquad}c}
H[our] A[ngle] & \multicolumn{2}{c}{[the] coord[inates of the moon]}\\[2pt]
$T$ & $x$ & $y$\\[2pt]
$T+t$ & $x'$ & $y'$
\end{tabular}
\end{center}
\noindent\hspace*{2\parindent}
$\Theta$ time of conjunction, where abscissa $=0$, ordinate $=\eta$

\noindent\hspace*{2\parindent}$\zeta$ inclination of the orbit, $n$ motion in $1^{\mathrm{s}}$ of sidereal time.

\noindent[5]\hfill$\frac{y'-y}{x'-x}=\operatorname{tang}\zeta\qquad\frac{x'-x}{t\cos\zeta}=\frac{y'-y}{t\sin\zeta}=n$\hfill\mbox{}

\noindent[6]\hfill$y-x\operatorname{tang}\zeta=\eta$\hfill\mbox{}

\noindent[7]\hfill$\Theta=T-\frac{xt}{x'-x}$\hfill\mbox{}

\noindent[8]\hfill Time of conjunction in longitude $=\Theta-\frac{\eta\sin p}{n\cos(\zeta-p)}$.\hfill\mbox{}

[The calculation gives]
\begin{center}
$\zeta=10^0\,11'\,\mathit{0}''\qquad\log n=9{,}7862\mathit{7}\qquad\eta=+\,18\mathit{09}{,}\mathit{6}$\\[2pt]
[$\Theta=$] \Conjunction{} in AR $22^{\mathrm{h}}\,27^{\mathrm{m}}\,6\overset{\mathrm{s}}{,}\mathit{7}$\qquad \Conjunction{} in Long. $22^{\mathrm{h}}\,19^{\mathrm{m}}\,10\overset{\mathrm{s}}{,}\mathit{7}$
\end{center}
\noindent Coordinates of a point on the earth where the star's hour angle is $h$, the corrected altitude of the pole [$\varphi$], the corrected horizontal parallax $P$
\[
\text{I.}\qquad\left\{\begin{array}{l@{\qquad\qquad}l}
a=P\cos\varphi\sin h & =P\sin z\sin M\\
b=P\sin\varphi\cos\delta-P\cos\varphi\sin\delta\cos h & =P\sin z\cos M
\end{array}\right.
\]
\[
\text{II.}\qquad\left\{\begin{array}{r@{\;}l}
\text{Let}\;\;b-\eta & =q\sin\mu\\
a\qquad & =q\cos\mu
\end{array}\right.\qquad\text{Semidiameter [of the] }\Moon=\rho.
\]
At contact the direction of the line from the projection of the point on the earth to that of the moon's center $=\zeta+90^0+\nu$; time $=\Theta+\vartheta$, hence

\noindent[9]\hfill$\begin{array}{r@{}l}
n\vartheta\cos\zeta-q\cos\mu & {}=-\rho\sin(\nu+\zeta)\\
n\vartheta\sin\zeta-q\sin\mu & {}=\phantom{-}\;\rho\cos(\nu+\zeta).\ \ .
\end{array}$\hfill\mbox{}
\par\Needspace{4\baselineskip}\SourceLeaf{381}\HistoricalHead{376}{L}{SPHERICAL AND PRACTICAL ASTRONOMY. POSTHUMOUS PAPERS.}
\noindent From this,
\[
\begin{array}{@{}l@{\qquad}c@{}}
\text{III.} & \cos\nu=\dfrac{q\sin(\zeta-\mu)}{\rho}\\[2ex]
\text{IV.} & \vartheta=\dfrac{q}{\cos\nu}\cdot\dfrac{\cos(\zeta-\mu+\nu)}{n}=\dfrac{q}{n}\cos(\zeta-\mu)-\dfrac{\rho}{n}\sin\nu.
\end{array}
\]
\noindent 
Since II. gives two values for \(\nu\), the one for which \(\sin\nu\) is positive generally holds for an immersion, the other for an emersion.

The meaning of \(\mu\), \(\nu\), \(\zeta\) is easiest to see as follows:

In the projection there are three points
\begin{list}{}{\setlength{\leftmargin}{2.5em}\setlength{\labelwidth}{1.5em}\setlength{\labelsep}{.5em}\setlength{\itemsep}{0pt}\setlength{\parsep}{0pt}\setlength{\topsep}{0pt}}
\item[1.] Place of the moon's center at time \(\Theta\),
\item[2.] Place of the moon's center at time \(\Theta+\vartheta\),
\item[3.] Position of the observing site or of the point on the moon's limb where contact occurs,
\end{list}
\noindent\hspace*{1.5em}

Further, \(90^0-M\) is the direction of the line from the projection of the center of the earth to point 3.

\par\Needspace{9\baselineskip}The directions of great circles through the star are thus represented as follows

\noindent\hspace*{3em}%

We can then safely take the directions of great circles through the center of the moon's apparent place to be

\noindent\hspace*{3em}\(\left.%
\right\}\) as above\\
\hspace*{3em}\(\zeta-90^0+\nu\) . . toward the star [point 3],\\
 always reckoned from east toward north.
\par\Needspace{4\baselineskip}\SourceLeaf{382}\HistoricalHead{377}{R}{OCCULTATIONS OF STARS.}\HistoricalFoot{XI1.}{48}
The star thus appears, reckoning from the moon's southern limb,
\begin{center}%
\begin{center}[in the mean\qquad\(30^{\mathrm{m}}\,23\overset{\mathrm{s}}{,}1\)].\end{center}\nopagebreak[4]

\begin{center}\small REMARKS.\end{center}\nopagebreak[4]
{\small
\textsc{Gauss} takes three places from the lunar ephemeris and derives from their data the motion of the moon relative to the star. In the note above, however, he uses only the first and last places; presumably the third was meant to allow for the second differences of the moon's motion if necessary. Imagine a sphere drawn about the center of the earth and project the event onto the plane tangent to the sphere at the place of the star. \textsc{Gauss} takes the radius of the sphere, that is, the unit of length, to be the distance of the moon from the center of the earth at the middle place, and measures time by the hour angle of the star.

\par\Needspace{8\baselineskip}\textsc{Gauss} computes the arc between the star and the center of the moon from the triangle ``pole of the ecliptic — moon — star'' by introducing the auxiliary quantities

\hspace*{2em}\(\beta^*\) . . . latitude of the foot of the perpendicular dropped from the moon's place to the star's circle of latitude,

\hspace*{2em}\(u\)\enspace . . . angle at the star,

\noindent which give equations [{\footnotesize 1}] and [{\footnotesize 2}] and, for the sine of this arc,
\[
\sin\alpha=\frac{\sin(\lambda-l)\cos\beta}{\sin u}.
\]
\noindent 
The projection \(A\) of the moon's distance \(\Delta\) from the center of the earth onto the tangent plane is \(=\Delta\sin\alpha\); in the chosen unit of length and converted into seconds this is
\[
A=206\,265\,\frac{\sin\pi_0}{\sin\pi}\sin\alpha,
\]
\par\Needspace{4\baselineskip}\SourceLeaf{383}\HistoricalHead{378}{L}{SPHERICAL AND PRACTICAL ASTRONOMY. PUBLICATION.}
\noindent corresponding to equation [3], where \(\pi\) is the moon's parallax at the instant in question and \(\pi_0\) its parallax at the middle place. Now set up a rectangular coordinate system in the tangent plane through the star's place, with the \(y\)-axis toward the north pole of the equator and the \(x\)-axis toward the east. The polar coordinates of the moon's center in this plane are then \(A\) and \(u-p\), where \(p\) denotes the ``position angle'', that is, the angle at the star in the triangle ``pole of the ecliptic — pole of the equator — star''; the rectangular coordinates follow from these, as in equation [4].

Expressions [5] to [6] for the inclination \(\zeta\) of the moon's orbit and the ordinates \(\eta\) at the time of conjunction in right ascension follow readily. In general, the distance the moon covers in the time \(t_2-t_1\) is \(n(t_2-t_1)\), with components
\[
\begin{aligned}
x_2-x_1&=n\,(t_2-t_1)\cos\zeta\\
y_2-y_1&=n\,(t_2-t_1)\sin\zeta.
\end{aligned}
\]
\noindent 
For \(x_2=0\), \(x_1=x\), \(y_2=\eta\), \(y_1=y\), we get the value [7] of
\[
\Theta=T-\frac{x}{n\cos\zeta}=T-\frac{y-\eta}{n\sin\zeta}=T-\frac{x}{x'-x}\,t.
\]
\noindent 
If we count time from conjunction, then in general the coordinates \(X\), \(Y\) of the moon at time \(\tau\) are given by
\[
\begin{aligned}
X&=n\,(\tau-\Theta)\cos\zeta\\
Y-\eta&=n\,(\tau-\Theta)\sin\zeta.
\end{aligned}
\]
The abscissa of the moon's center at conjunction in longitude is equal to
\[
-\frac{\eta\cos\zeta\sin p}{\cos(\zeta-p)},
\]
\noindent 
from which expression [8] in the note follows.

The ``corrected'' horizontal parallax of the moon, that is, the radius of the observing site expressed in the chosen unit of length and in seconds, is
\[
P=\frac{206\,265\sin\pi_0}{R},
\]
\noindent 
where \(R\) is the radius of the observing site. The expressions I for the rectangular coordinates \(a\) and \(b\) of the projection of the observing site then follow.

If \(\zeta+\nu\) denotes the position angle for immersion and emersion, reckoned from the south point of the moon toward the east, then at the corresponding instant \((\Theta+\vartheta)\) the coordinates are, on the one hand,
\[
\begin{aligned}
X&=a-\rho\sin(\zeta+\nu)\\
Y&=b+\rho\cos(\zeta+\nu)
\end{aligned}
\]
\noindent 
and, on the other,
\[
\begin{aligned}
X&=n\vartheta\cos\zeta\\
Y-\eta&=n\vartheta\sin\zeta,
\end{aligned}
\]
\noindent 
from which equations [9] follow at once.

From the observed time, that is, the hour angle \(h\) of immersion or emersion, equations I to IV give the quantities \(\zeta+\nu\) and \(\vartheta\). \(\Theta+\vartheta\) is the time of contact for the prime meridian (Paris in the example), so \(\Theta+\vartheta-h\) is the difference of longitude.

Only the most important numbers from the numerical example in the manuscript have been printed, and a computational error in the last decimals has been corrected; the digits that were changed are in italics. The example appears to have been made up, since this occultation of Aldebaran was apparently not observed in Göttingen. In the original calculation, immersion and emersion give exactly the same result for the longitude, namely \(30^{\mathrm{m}}\,23\overset{\mathrm{s}}{,}0\), which would seem to confirm that conjecture. According to the latest determinations, the difference of longitude is \(30^{\mathrm{m}}\,35\overset{\mathrm{s}}{,}4\).

\nopagebreak[4]\begin{flushright}\textsc{Brendel}.\end{flushright}\par}

\nopagebreak[4]\begin{center}\rule{4cm}{0.4pt}\end{center}
\par\endgroup
\GaussFitTablesfalse
\par\begingroup\setlength{\emergencystretch}{3em}\tolerance=1000
\par\Needspace{13\baselineskip}\SourceLeaf{384}\HistoricalHead{379}{R}{TABLES FOR ABERRATION, PRECESSION, NUTATION.}\HistoricalFoot{}{48*}
\medskip
\begin{center}
[8.]\\[2pt]
{\large TABLES FOR COMPUTING THE ABERRATION, PRECESSION,\\
LUNAR AND SOLAR NUTATION, ARRANGED FOR SIDEREAL TIME.}
\end{center}\nopagebreak[4]

\noindent\rule{\textwidth}{0.4pt}\\
\noindent{\small\centering\textit{Hülfstafeln zu Zeit- und Breitbestimmungen}, edited by H. C. \textsc{Schumacher}, Copenhagen 1820.\par}
\noindent\rule{\textwidth}{0.4pt}

\{The . . . . . following tables for computing aberration, precession, and lunar and solar nutation are by \textsc{Gauss}, who kindly sent them to me. They require no ephemeris, and their real purpose is to reduce \textls[120]{groups of observations}, that is, several meridian observations made in one year, together, when only the mean result is wanted, not the individual results separately. For individual observations they will have no decided advantage over the tables already known.

The arguments for the tables are found as follows. Let

\noindent\begin{tabular}{@{\hspace{3em}}l@{\ \ }p{0.78\textwidth}@{}}
\(f\) . . . & be the date,\\
\(g\) . . . & the sidereal time in decimals of the day,\\
\(h\) . . . & the longitude of the place west of Göttingen, the whole circumference being taken as unit;
\end{tabular}

\noindent finally,
\[
\left.\begin{array}{@{}l@{\ \ }l@{}}
i=0 & \text{from the beginning of the year up to}\\
 & \text{the day on which AR}\;\odot=g\\
i=1 & \text{from then to the end of the year}
\end{array}\right\}\ \text{if }g<18^{\mathrm{h}}\,40^{\mathrm{m}},
\]
\[
\begin{array}{@{}l@{\ \ }l@{}}
 & \text{and correspondingly}\\
\multicolumn{2}{@{}l@{}}{i=-1\ \text{ or }\ 0\ \text{ if }g>18^{\mathrm{h}}\,40^{\mathrm{m}}},
\end{array}
\]
\noindent 
and
\begin{center}
\begin{tabular}{r|l}
1817 & \(k=+\,0{,}75847\)\\[2pt]
1818 & \(\phantom{k=+\,}0{,}51621\)\\[2pt]
1819 & \(\phantom{k=+\,}0{,}27395\)\\[2pt]
1820 & \(\phantom{k=+\,}0{,}03168\) (\(+\,1{,}03168\) after February)\\[2pt]
1821 & \(\phantom{k=+\,}0{,}78942\)
\end{tabular}
\end{center}
\par\Needspace{4\baselineskip}\SourceLeaf{385}\HistoricalHead{380}{L}{PRACTICAL AND SPHERICAL ASTRONOMY. PUBLICATION.}
\noindent then the argument for Table I is
\[
=f+g+h+i+k.
\]
Further, let \(f'\) be the date counted from the beginning of the year (that is, counting the 1\textsuperscript{st} of January as 1 in common years and as 0 in leap years), and
\begin{center}
\begin{tabular}{r|l}
1817 & \(k'=2189{,}25024\)\\
1818 & \(\phantom{k'={}}2555{,}25024\)\\
1819 & \(\phantom{k'={}}2921{,}25024\)\\
1820 & \(\phantom{k'={}}3288{,}25024\)\\
1821 & \(\phantom{k'={}}3654{,}25024\)\\
1822 & \(\phantom{k'={}}4020{,}25024\)\\
1823 & \(\phantom{k'={}}4386{,}25024\)
\end{tabular}

\&c.
\end{center}
\noindent 
then the argument for Table II is
\[
=f'+g+h+i+k'.
\]
With these arguments take \(A\), \(B\), \(C\), \(D\), \(E\), \(F\) from the tables.

Now let
\[
\begin{aligned}
\alpha &= \text{right ascension}\\
\varepsilon &= \text{obliquity of the ecliptic}\\
a &= \tfrac{\cos\alpha}{\cos\delta}\\
b &= \tfrac{\sin\alpha}{\cos\delta}\\
c &= 46\overset{\prime\prime}{,}0175+20\overset{\prime\prime}{,}044\,.\,\sin\alpha\operatorname{tang}\delta\\
d &= \operatorname{tang}\delta\,.\,\cos\alpha\\
a' &= \cos\delta\,.\,\operatorname{tang}\varepsilon-\sin\delta\,.\,\sin\alpha\\
b' &= \sin\delta\cos\alpha\\
c' &= 20\overset{\prime\prime}{,}044\,.\,\cos\alpha\\
d' &= -\sin\alpha.
\end{aligned}
\]
Then the
\begin{center}
Total of the aberration, precession, lunar and solar nunation
\end{center}
\[
\begin{aligned}
\text{for }\mathrm{AR} &= aA+bB+c(C+E)+d(D+F)\\
\text{for }\quad\delta\quad &= a'A+b'B+c'(C+E)+d'(D+F).
\end{aligned}
\]
\noindent 
The second table is not yet complete, but it extends much \HistoricalHead{381}{R}{TABLES FOR ABERRATION, PRECESSION, NUTATION.}\SourceLeaf{386}farther than its use this year requires. It is to appear in full in next year's issue[\begingroup\GaussNewcommand{\thefootnote}{*)}\footnotemark\GaussNewcommand{\thefootnote}{[*)}\footnotetext{No further annual issue of the auxiliary tables appeared; cf. the remarks on p. 362.]}\endgroup].

The first two parts give the aberration, using \textsc{Lindenau}'s constant (\(20\overset{\prime\prime}{,}61\)). Anyone who prefers \textsc{Delambre}'s constant has only to subtract 0,00755 from the logarithms of those parts.

The coefficients \(c\), \(c'\) are the annual precession, so one is free to choose the constants in them as one sees fit. In using this table, southern declinations are taken as negative.\}

[The tables follow, taking up 8 printed pages.]

\bigskip
\par\Needspace{7\baselineskip}\begin{center}REMARKS.\end{center}\nopagebreak[4]
\begingroup\small
In his copy of \textsc{Schumacher}'s auxiliary tables, in which the tables above were published, \textsc{Gauss} entered by hand a fairly long ``Note on the use of my special tables'', which suggests that he used these tables to reduce his observations. The earlier ``\textit{Allgemeinen Tafeln für Aberration und Nutation}'', published in 1808 in the Monatliche Correspondenz, have already been reprinted in Werke VI, pp. 123~f.

\hfill\textsc{Brendel}.
\endgroup

\nopagebreak[4]\begin{center}\rule{.3\textwidth}{.4pt}\end{center}
\par\endgroup

%% ---- begin parts/verschiedenes_9_387_392.tex (inlined; the line after its last line continues the line that input it)
\par\begingroup\setlength{\emergencystretch}{3em}\tolerance=1000
\par\Needspace{13\baselineskip}\SourceLeaf{387}\HistoricalHead{382}{L}{SPHERICAL AND PRACTICAL ASTRONOMY. POSTHUMOUS PAPERS.}
\medskip
\begin{center}
[9.]\\[2pt]
{\large [ON THE PRECESSION OF THE EQUINOXES.]}
\end{center}\nopagebreak[4]
\noindent\rule{\textwidth}{.4pt}
\begin{center}\small
[Handwritten entry in \textsc{Gauss}'s copy of \textsc{Bessel}'s prize essay\\
 ``\textit{Untersuchung der Grösse und des Einflusses des Vorrückens der Nachtgleichen}'', Berlin 1815.]
\end{center}
\noindent\rule{\textwidth}{.4pt}
\par\Needspace{7\baselineskip}\begin{center}[I.]\end{center}\nopagebreak[4]
The most convenient way of transferring right ascension and declination from one epoch to another seems to be the following:
\[
\text{[A]}\qquad\begin{alignedat}{2}
\sin\tfrac{1}{2}q\sin\tfrac{1}{2}(\lambda'+\lambda+r-p)&=\cos\tfrac{1}{2}(\Psi'-\Psi)\sin\tfrac{1}{2}(V'-V)&&=\sin x\sin y\\
\sin\tfrac{1}{2}q\cos\tfrac{1}{2}(\lambda'+\lambda+r-p)&=\sin\tfrac{1}{2}(\Psi'-\Psi)\sin\tfrac{1}{2}(V'+V)&&=\sin x\cos y\\
\cos\tfrac{1}{2}q\sin\tfrac{1}{2}(\lambda'-\lambda+r+p)&=\sin\tfrac{1}{2}(\Psi'-\Psi)\cos\tfrac{1}{2}(V'+V)&&=\cos x\sin z\\
\cos\tfrac{1}{2}q\cos\tfrac{1}{2}(\lambda'-\lambda+r+p)&=\cos\tfrac{1}{2}(\Psi'-\Psi)\cos\tfrac{1}{2}(V'-V)&&=\cos x\cos z.
\end{alignedat}
\]
\noindent 
Once \(p\), \(q\), \(r\) have been determined from these equations, we have
\begin{center}
\begin{tabular}{@{}c@{\quad}l@{\qquad}c@{}}
 & & As a check:\\[2pt]
 & 1)\qquad\(\frac{\mathrm{tg}\,\delta}{\cos(\alpha+p)}=\mathrm{tg}\,u\) & 4)\quad\(\sin(\alpha+p)\cos\delta=\sin(\alpha'-r)\cos\delta'\)\\[6pt]
[B] & 2)\quad\(\frac{\cos u}{\cos(u+q)}\,\mathrm{tg}\,(\alpha+p)=\mathrm{tg}\,(\alpha'-r)\) & or\\[6pt]
 & 3)\quad\(\cos(\alpha'-r)\,\mathrm{tg}\,(u+q)=\mathrm{tg}\,\delta'\) & \(\frac{\cos u}{\cos(u+q)}=\frac{\cos(\alpha+p)}{\cos(\alpha'-r)}\,\frac{\cos\delta}{\cos\delta'}\)
\end{tabular}
\end{center}
\begin{center}
\begin{tabular}{@{}l@{\qquad}c@{\quad}r@{\;}l@{}}
 & & \multicolumn{2}{c}{According to \textsc{Bessel}'s numbers}\\[4pt]
\(p=\lambda+z-y\) & & \(y\)&\(=0\overset{\prime\prime}{,}101251\,(t+t')\)\\
\(q=2x\) & [C] & \(z\)&\(=\{23\overset{\prime\prime}{,}08759-0\overset{\prime\prime}{,}00005585844\,(t+t')\}(t'-t)\)\\
\(r=-\lambda'+z+y\) & & \(q\)&\(=\{20\overset{\prime\prime}{,}05039-0\overset{\prime\prime}{,}0000485102\,(t+t')\}(t'-t)\)\\
 & & \(\lambda\)&\(=0\overset{\prime\prime}{,}17926\,(t'-t)-0\overset{\prime\prime}{,}0002660394\,(t'-t)^2.\)
\end{tabular}
\end{center}
\par\Needspace{10\baselineskip}\SourceLeaf{388}\HistoricalHead{383}{R}{PRECESSION.}
\begin{center}\rule{.62\textwidth}{.4pt}\\[2pt]{\small [Entries in Notebook Bf (21), pages 15 and 24.]}\\[-4pt]\rule{.62\textwidth}{.4pt}\end{center}

\begin{center}{\large [II.]}\end{center}\nopagebreak[4]

\begin{center}\textbf{Precession.}\end{center}

\begin{center}{\large [Method for determining the constants of precession.]}\end{center}\nopagebreak[4]

Let \(\alpha\) be the right ascension, \(\delta\) the declination, and
\[
\begin{aligned}
\frac{d\alpha}{dt}&=m+n\,\mathrm{tang}\,\delta\sin\alpha\\
\frac{d\delta}{dt}&=n\cos\alpha.
\end{aligned}
\]
\noindent 
The integral of these equations, if for brevity we [set] \(m=\Theta\cos\varepsilon\), \(n=\Theta\sin\varepsilon\) [and take these quantities to be constant], is
\[
\begin{aligned}
\sin\delta&=\cos A\sin\varepsilon\sin(B+\Theta t)+\sin A\cos\varepsilon\\
\cos\delta\sin\alpha&=\cos A\cos\varepsilon\sin(B+\Theta t)-\sin A\sin\varepsilon\\
\cos\delta\cos\alpha&=\cos A\cos(B+\Theta t).
\end{aligned}
\]

The values of the four constants \(A\), \(B\), \(\varepsilon\), \(\Theta\) can be determined from two places. We have, namely,
\[
\cos\tfrac{1}{2}(\delta'+\delta)\,.\,\sin\tfrac{1}{2}(\delta'-\delta)=\cos A\,.\,\cos(B+\tfrac{1}{2}\Theta(t+t'))\,.\,\sin\tfrac{1}{2}\Theta(t'-t)\,.\,\sin\varepsilon
\]
\begin{multline*}
\left.\begin{aligned}
&\cos\tfrac{1}{2}(\delta'+\delta)\,.\,\cos\tfrac{1}{2}(\delta'-\delta)\,.\,\cos\tfrac{1}{2}(\alpha'+\alpha)\,.\,\sin\tfrac{1}{2}(\alpha'-\alpha)\\
-&\sin\tfrac{1}{2}(\delta'+\delta)\,.\,\sin\tfrac{1}{2}(\delta'-\delta)\,.\,\sin\tfrac{1}{2}(\alpha'+\alpha)\,.\,\cos\tfrac{1}{2}(\alpha'-\alpha)
\end{aligned}\right\}=\\
\cos A\,.\,\cos(B+\tfrac{1}{2}\Theta(t+t'))\,.\,\sin\tfrac{1}{2}\Theta(t'-t)\,.\,\cos\varepsilon
\end{multline*}
\begin{multline*}
\left.\begin{aligned}
&\cos\tfrac{1}{2}(\delta'+\delta)\,.\,\cos\tfrac{1}{2}(\delta'-\delta)\,.\,\sin\tfrac{1}{2}(\alpha'+\alpha)\,.\,\sin\tfrac{1}{2}(\alpha'-\alpha)\\
+&\sin\tfrac{1}{2}(\delta'+\delta)\,.\,\sin\tfrac{1}{2}(\delta'-\delta)\,.\,\cos\tfrac{1}{2}(\alpha'+\alpha)\,.\,\cos\tfrac{1}{2}(\alpha'-\alpha)
\end{aligned}\right\}=\\
\cos A\,.\,\sin(B+\tfrac{1}{2}\Theta(t+t'))\,.\,\sin\tfrac{1}{2}\Theta(t'-t)
\end{multline*}
\begin{multline*}
\left.\begin{aligned}
&\cos\tfrac{1}{2}(\delta'+\delta)\,.\,\cos\tfrac{1}{2}(\delta'-\delta)\,.\,\cos\tfrac{1}{2}(\alpha'+\alpha)\,.\,\cos\tfrac{1}{2}(\alpha'-\alpha)\\
+&\sin\tfrac{1}{2}(\delta'+\delta)\,.\,\sin\tfrac{1}{2}(\delta'-\delta)\,.\,\sin\tfrac{1}{2}(\alpha'+\alpha)\,.\,\sin\tfrac{1}{2}(\alpha'-\alpha)
\end{aligned}\right\}=\\
\cos A\,.\,\cos(B+\tfrac{1}{2}\Theta(t+t'))\,.\,\cos\tfrac{1}{2}\Theta(t'-t).
\end{multline*}
\noindent 
Thus put
\[
\begin{aligned}
\mathrm{cotg}\,\tfrac{1}{2}(\delta'-\delta)\,.\,\cos\tfrac{1}{2}(\alpha'+\alpha)&=M\cos\psi\\
\mathrm{tang}\,\tfrac{1}{2}(\delta'+\delta)\,.\,\sin\tfrac{1}{2}(\alpha'+\alpha)&=M\sin\psi;
\end{aligned}
\]
\noindent 
then
\[
\begin{aligned}
\mathrm{cotg}\,\varepsilon&=M\sin(\tfrac{1}{2}(\alpha'-\alpha)-\psi)\\
\mathrm{tang}\,(\tfrac{1}{2}\Theta(t'-t))&=\tfrac{\mathrm{tang}\,(\frac{1}{2}(\alpha'-\alpha)-\psi)}{\cos\varepsilon}.
\end{aligned}
\]
\par\Needspace{4\baselineskip}\SourceLeaf{389}\HistoricalHead{384}{L}{SPHERICAL AND PRACTICAL ASTRONOMY. POSTHUMOUS PAPERS.}
\noindent Next [put]
\[
\frac{\mathrm{tang}\,\delta}{\sin\alpha}=\mathrm{tang}\,\omega,
\]
\noindent 
[which gives]
\[
\frac{\cos(\omega-\varepsilon)}{\cos\omega}\,\mathrm{tang}\,\alpha=\mathrm{tang}\,(B+\Theta t)
\]
\[
\mathrm{tang}\,(\omega-\varepsilon).\sin(B+\Theta t)=\mathrm{tang}\,A.
\]
\noindent 
For the Pole Star we take, for \(1750\colon\ \delta=87^0\,58'\,\phantom{0}2\overset{\prime\prime}{,}40\qquad\alpha=10^0\,41'\,\phantom{0}0\overset{\prime\prime}{,}10\)\\
\hspace*{\fill}\(1812\colon\ \delta'=88\phantom{^0}\,18\phantom{'}\,18,81\qquad\alpha'=13\phantom{^0}\,46\phantom{'}\,22,50.\)

\noindent From this
\[
\varepsilon=22^0\,22'\,56''\qquad31\,\Theta=27'\,14\overset{\prime\prime}{,}0\qquad\Theta=52\overset{\prime\prime}{,}71\qquad m=48\overset{\prime\prime}{,}738\qquad n=20\overset{\prime\prime}{,}071.
\]
\noindent 
\(A=67^0\,9'\,28''\qquad B\) for \(1781\ \ldots\ 85^0\,18'\,9''.\)

\par\Needspace{7\baselineskip}\begin{center}[III.]\end{center}\nopagebreak[4]
\begin{center}[Method for the reduction of the place of stars near the pole.]\end{center}\nopagebreak[4]
If we put \(87^0\,39'\,4\overset{\prime\prime}{,}67+26\overset{\prime\prime}{,}355\ (t-1781)=\Delta\) and
\[
\begin{array}{l@{\qquad}c@{\qquad}l}
(7,6034309)\sin\Delta=\sin\zeta\sin P & & \delta=90^0-2\zeta\\[-1ex]
 & \text{and} & \\[-1ex]
(9,5848893)\cos\Delta=\sin\zeta\cos P & & \alpha=P-Q\\
(9,9652617)\cos\Delta=\cos\zeta\sin Q, & &
\end{array}
\]
\noindent 
it follows at once that
\[
(9,9999965)\sin\Delta=\cos\zeta\cos Q.
\]
\noindent 
This gives [for the Pole Star]
\begin{center}
\begin{tabular}{r@{\qquad\quad}r@{\qquad\qquad\quad}r}
 & \(\alpha\)\hspace*{2.5em} & \(\delta\)\hspace*{2.5em}\\
1690 & \(8^0\,25'\,27\overset{\prime\prime}{,}67\) & \(87^0\,38'\,14\overset{\prime\prime}{,}74\)\\
1790 & \(12\phantom{^0}\,33\phantom{'}\,47,08\) & \(88\phantom{^0}\,11\phantom{'}\,\phantom{0}8,84\)\\
1800 & \(13\phantom{^0}\,\phantom{0}5\phantom{'}\,42,84\) & \(88\phantom{^0}\,14\phantom{'}\,24,54\)\\
1801 & \(13\phantom{^0}\,\phantom{0}9\phantom{'}\,57,91\) & \(88\phantom{^0}\,14\phantom{'}\,48,80\)\\
1804 & \(13\phantom{^0}\,18\phantom{'}\,58,42\) & \(88\phantom{^0}\,15\phantom{'}\,42,69\)\\
1754 & \(10\phantom{^0}\,51\phantom{'}\,20,75\) & \(87\phantom{^0}\,59\phantom{'}\,21,44.\)
\end{tabular}
\end{center}
\par\Needspace{7\baselineskip}\begin{center}[IV.]\end{center}\nopagebreak[4]
\begin{center}Addition to the method [note I] of computing the precession.\end{center}
Put
\[
\frac{\mathrm{tang}\,\frac{1}{2}(\alpha'-\alpha).\cos\frac{1}{2}(\delta'+\delta)}{\sin\frac{1}{2}(\delta'-\delta)}=\mathrm{tang}\,p,\quad\frac{\mathrm{tang}\,\frac{1}{2}(\alpha'+\alpha).\sin\frac{1}{2}(\delta'-\delta)}{\cos\frac{1}{2}(\delta'+\delta)}=\mathrm{tang}\,q
\]
\par\Needspace{4\baselineskip}\SourceLeaf{390}\HistoricalHead{385}{R}{PRECESSION.}\HistoricalFoot{XI1.}{49}
\noindent [and
\[
\begin{array}{r@{\;=\;}l@{\qquad\qquad}r@{\;=\;}l}
2M & 90^0-(A+\varepsilon) & 2u & 90^0+B+\Theta t\\
2N & 90^0-(A-\varepsilon) & 2u' & 90^0+B+\Theta t'.]
\end{array}
\]

Then \(M\), \(N\), \(u\), \(u'\) can be determined from the following equations, where \(\delta+\pi=\delta'+\pi'=90^0\):
\[
\begin{array}{r@{\;=\;}l@{\qquad}r@{\;=\;}l}
\sin M\sin u & \sin\tfrac12\pi\sin\tfrac12(p-q+\alpha) & \sin M\sin u' & \sin\tfrac12\pi'\sin\tfrac12(p+q+\alpha')\\
\sin N\cos u & \sin\tfrac12\pi\cos\tfrac12(p-q+\alpha) & \sin N\cos u' & \sin\tfrac12\pi'\cos\tfrac12(p+q+\alpha')\\
\cos N\cos u & \cos\tfrac12\pi\sin\tfrac12(p-q-\alpha) & \cos N\cos u' & \cos\tfrac12\pi'\sin\tfrac12(p+q-\alpha')\\
\cos M\sin u & \cos\tfrac12\pi\cos\tfrac12(p-q-\alpha) & \cos M\sin u' & \cos\tfrac12\pi'\cos\tfrac12(p+q-\alpha').
\end{array}
\]
\noindent 
For the Pole Star, using corrected data, we put
\[
\begin{array}{r@{\;=\;}l@{\qquad}r@{\;=\;}l@{\qquad}l}
\alpha & 10^0\,55'\,34\overset{\prime\prime}{,}380 & \delta & 87^0\,59'\,41\overset{\prime\prime}{,}12 & (1755)\\
\alpha' & 13\phantom{^0}\,57\phantom{'}\,\phantom{3}7{,}656 & \delta' & 88\phantom{^0}\,19\phantom{'}\,17{,}21 & (1815),
\end{array}
\]
\noindent
[from which we find]
\[
\begin{array}{r@{\;=\;}l@{\qquad}l@{\;}l@{\qquad}l@{\;}l}
p & 16^0\,34'\,55\overset{\prime\prime}{,}92 & [M=] & \phantom{2}0^0\,13'\,44\overset{\prime\prime}{,}56 & [u\phantom{'}=] & 87^0\,31'\,52\overset{\prime\prime}{,}93\\
q & \phantom{1}1\phantom{^0}\,\phantom{3}7\phantom{'}\,15{,}10 & [N=] & 23\phantom{^0}\,17\phantom{'}\,55{,}78 & [u'=] & 87\phantom{^0}\,57\phantom{'}\,29{,}41.
\end{array}
\]
\noindent 
Motion in 60 years [: \(60\Theta=\)] \(25'\,36\overset{\prime\prime}{,}48\).

\par\Needspace{7\baselineskip}\begin{center}REMARKS.\end{center}\nopagebreak[4]

The preceding notes were probably prompted by \textsc{Bessel}'s prize essay (1815); in particular, note I is entered on the flyleaf of \textsc{Gauss}'s copy of the essay.

\textit{On Note} I: The meaning of the notation chosen by \textsc{Gauss} is clear from the accompanying figure, which shows the view from the center of the celestial sphere. Let \(E_0\) be the fundamental plane of the fixed ecliptic at time \(t_0\), let \(E\) and \(E'\) be the positions of the ecliptic and \(A\) and \(A'\) those of the equator at times \(t\) and \(t'\), and let \(S\) be the place of a star. Then, in \textsc{Bessel}'s notation,

\begin{center}
\GaussFigure{e-046}{
}
\end{center}
\par\Needspace{9\baselineskip}\SourceLeaf{391}\HistoricalHead{386}{L}{SPHERICAL AND PRACTICAL ASTRONOMY. REMARKS.}
\[
%
\]
The formulas A) then follow in the triangle \(GQG'\), and the formulas B) in the right triangles \(SQN\) and \(SQN'\). For brevity \textsc{Gauss} also denotes
\[
\begin{gathered}
\tfrac{1}{2}q\ \text{by}\ x\\
\tfrac{1}{2}(\lambda'+\lambda+r-p)\ \text{by}\ y\\
\tfrac{1}{2}(\lambda'-\lambda+r+p\ \text{by}\ z.
\end{gathered}
\]
The numerical values C) follow from the numbers \textsc{Bessel} gives on p. 46 of his prize essay, as was confirmed by checking the calculation. The formulas can be used to allow for precession alone or for nutation as well.

\textit{On Note} III: It is not easy to see how \textsc{Gauss} introduces the quantities \(\zeta\), \(P\), \(Q\). If we put \(B+\Theta t=2\Delta-90^0\) and write
\[
\begin{aligned}
\cos\delta\sin\alpha&=-\cos A\cos\varepsilon\cos2\Delta-\sin A\sin\varepsilon=\cos(A+\varepsilon)\sin^2\Delta-\cos(A-\varepsilon)\cos^2\Delta\\
\cos\delta\cos\alpha&=\cos A\sin2\Delta=\left(\frac{\cos(A+\varepsilon)\cos(A-\varepsilon)}{\cos A+\sin\varepsilon}+\cos A+\sin\varepsilon\right)\sin\Delta\cos\Delta,
\end{aligned}
\]
\noindent 
and put further
\[
\begin{array}{@{}l@{}}
\tfrac{1}{2}\cos(A+\varepsilon)\sin\Delta=\sin\zeta\sin P\\[2pt]
\tfrac{1}{2}(\cos A+\sin\varepsilon)\cos\Delta=\sin\zeta\cos P\\[2pt]
\dfrac{\cos(A-\varepsilon)}{\cos A+\sin\varepsilon}\cos\Delta=\cos\zeta\sin Q\\[8pt]
\sin\Delta=\cos\zeta\cos Q,
\end{array}
\]
\noindent 
we get
\[
\begin{aligned}
\cos\delta\sin\alpha&=\sin2\zeta\sin(P-Q)\\
\cos\delta\cos\alpha&=\sin2\zeta\cos(P-Q)
\end{aligned}
\qquad\text{hence}\qquad
\begin{aligned}
\delta&=90^0-2\zeta\\
\alpha&=P-Q.
\end{aligned}
\]
\noindent 
The numerical calculation gives
\[
\begin{aligned}
\sin\zeta\sin P&=(7{,}6034274)\sin\Delta\\
\sin\zeta\cos P&=(9{,}5848857)\cos\Delta\\
\cos\zeta\sin Q&=(9{,}9652653)\cos\Delta\\
\cos\zeta\cos Q&=\sin\Delta,
\end{aligned}
\]
\noindent 
where the numbers in parentheses are logarithms.

The slightly different values given by \textsc{Gauss} are found by noting that the quantities \(\cos\zeta\sin Q\) and \(\cos\zeta\cos Q\) can be multiplied by a constant factor. For \textsc{Gauss}'s values, comparison with those above gives \HistoricalHead{387}{R}{PRECESSION.}\HistoricalFoot{}{49*}\SourceLeaf{392}9,9999965 as the logarithm of this factor; the factor may be the quantity \(\cos\frac{31}{2}\,\Theta\), which could have arisen in reducing the argument \(\Delta\) from 1781 to 1750. For
\[
2\Delta-90^0=B_{1781}+\Theta\,(t-1781)=B_{1750}+31\,\Theta+\Theta\,(t-1781)=B_{1781}-31\,\Theta+\Theta\,(t-1750).
\]

\textit{On Note} IV: To make the formulas easier to follow, here are some further ones:
\[\adjustbox{max width=\linewidth}{$\displaystyle 
\mathrm{tg}\,(p-q)=\frac{\sin\alpha'\cos\delta\cos\delta'+\sin\alpha\sin\delta\sin\delta'-\sin\alpha}{(\sin\delta'-\sin\delta)\cos\alpha}=\frac{\sin\alpha\cos\delta\cos\delta'+\sin\alpha'\sin\delta\sin\delta'-\sin\alpha'}{(\sin\delta-\sin\delta')\cos\alpha'}
$}\]
\[
\sin\,(N+M)\sin 2u=\cos\delta\cos\alpha\qquad\qquad\qquad\sin\,(N+M)\sin 2u'=\cos\delta'\cos\alpha'
\]
\[
\begin{aligned}
\frac{\cos\,(N+M)}{\sin\,(N-M)}&=\frac{\sin A}{\sin\varepsilon}=\frac{\sin\alpha'\sin\delta\cos\delta'-\sin\alpha\cos\delta\sin\delta'}{\sin\delta'-\sin\delta}\\
\frac{\cos\,(N+M)}{\cos\,(N-M)}&=\frac{\sin A}{\cos\varepsilon}=\frac{\sin\alpha'\sin\delta\cos\delta'-\sin\alpha\cos\delta\sin\delta'}{\cos\delta'\sin\alpha'-\cos\delta\sin\alpha}.
\end{aligned}
\]
\hfill\textsc{Brendel}.

\nopagebreak[4]\begin{center}\rule{4.5cm}{0.4pt}\end{center}
\par\endgroup

%% ---- begin parts/verschiedenes_10_393_394.tex (inlined; the line after its last line continues the line that input it)
\par\begingroup\setlength{\emergencystretch}{3em}\tolerance=1000
\par\Needspace{13\baselineskip}\SourceLeaf{393}\HistoricalHead{388}{L}{SPHERICAL AND PRACTICAL ASTRONOMY. CORRESPONDENCE.}
\medskip
\begin{center}[10.]\end{center}\nopagebreak[4]
\begin{center}{\large [ON THE ORDERS OF MAGNITUDE OF THE FIXED STARS.]}\end{center}\nopagebreak[4]
\begin{center}\rule{.72\linewidth}{.4pt}\\[2pt]{\small [\textsc{Wilhelm Olbers}, \textit{Sein Leben und seine Werke}, II\,2, Berlin 1909.}\\[-2pt]\rule{.72\linewidth}{.4pt}\end{center}
\par\Needspace{7\baselineskip}\begin{center}\textsc{Gauss} to \textsc{Olbers}, Göttingen, 18 March 1821.\end{center}\nopagebreak[4]
\noindent. . . . . . . . . . . .

As for the orders of magnitude of the fixed stars, I cannot deny that it has always seemed to me \textls[120]{most practical} to let the normal light of the successive orders decrease in geometric progression. For nature draws no lines between orders; that is entirely a matter of our own arbitrary choice. \textsc{Lalande} explicitly stated this \textls[120]{principle} too, taking the exponent \(=\tfrac{1}{4}\), which is probably a little too much, i.e., the denominator is too large, Connaissance des tems XV. p. 383. It also seems natural to me that those who first set up orders for [stars] visible to the naked eye probably did follow such a \textls[120]{principle}, even if they were not clearly aware of it. I gladly grant you, though, that the drop in brightness from stars of the 6th to the 7th magnitude is smaller than from the 1st to the 2nd, and all the more readily because in this I trust your more practiced eye more than my own. My own eye, too, would judge just the same if the brighter stars counted as first magnitude were included as well. On the other hand, I really would have thought the \textls[120]{average} ratio between stars of the 2nd and 3rd magnitudes, between those of the 3rd and 4th, etc., to be about the same as that between the 7th and 8th, since my idea of stars of the 7th and 8th magnitudes comes from the way they are designated in the \textit{histoire} \textit{céleste}, which was, so to speak, the lawgiver in this matter. It would certainly be very desirable to get a clearer idea of the relative brightness of the stars by actual pho\HistoricalHead{389}{R}{ORDERS OF MAGNITUDE OF THE FIXED STARS.}\SourceLeaf{394}tometric measurements, and I would then think it best, on putting
\[
\sqrt[4]{\frac{\text{Light of the stars that indisputably belong to the 2nd class}}{\text{Light of the stars that \textls[120]{are} counted in the 6th class}}}=\omega,
\]
\noindent 
to take the nearest integer to
\[
2+\frac{\log\dfrac{\text{Normal light of the 2nd class}}{\text{Light of a star}}}{\log\omega}
\]
\noindent 
as the order number, counting all those for which the value of this formula is \(<1\frac{1}{2}\) as first class. Subject to better judgment . . . . . . . . . . . . . .

\nopagebreak[4]\begin{center}\rule{1.5in}{0.4pt}\end{center}
\par\endgroup

%% ---- begin parts/verschiedenes_11_395_398.tex (inlined; the line after its last line continues the line that input it)
\par\begingroup\setlength{\emergencystretch}{3em}\tolerance=1000
\par\Needspace{13\baselineskip}\SourceLeaf{395}\HistoricalHead{390}{L}{SPHERICAL AND PRACTICAL ASTRONOMY.\quad POSTHUMOUS PAPERS.}
\medskip
\begin{center}[11.]\end{center}\nopagebreak[4]
\begin{center}\large [ON THE FREQUENCY OF OPTICAL DOUBLE STARS.]\end{center}\nopagebreak[4]
\begin{center}\rule{.6\textwidth}{.4pt}\\[2pt]{\small [Handwritten entry in Notebook Be (19), page 260.]}\\[-2pt]\rule{.6\textwidth}{.4pt}\end{center}
\begin{center}Double stars where the distance is not over \(\lambda\) seconds.\end{center}
On a portion of the celestial sphere of area \(=4\,\pi k\), \(k M\) stars are scattered at random.

The probability of finding among them
\[
\begin{array}{@{}l@{\qquad\qquad}c@{\qquad\quad}l@{}}
\text{double stars} & \text{is:} & \\[4pt]
\phantom{Dopp}0 & e^{-\omega} & \\[4pt]
\phantom{Dopp}1 & \omega e^{-\omega} & \\[4pt]
\phantom{Dopp}2 & {}^{1}\!/_{2}\,\omega\omega e^{-\omega} & \text{where}\quad \omega=\dfrac{\lambda\lambda MMk}{8.206\,265^{2}} \\[4pt]
\phantom{Dopp}3 & {}^{1}\!/_{6}\,\omega^{3}e^{-\omega} & \\[4pt]
\phantom{Dopp}4 & {}^{1}\!/_{24}\,\omega^{4}e^{-\omega} & \\[4pt]
\multicolumn{2}{@{}l}{\hspace{5em}\text{etc.}} &
\end{array}
\]
\noindent\hspace*{\parindent}
Mean number to be expected \(=\omega\).

\vspace{\baselineskip}
\par\Needspace{7\baselineskip}\begin{center}REMARKS.\end{center}\nopagebreak[4]
{\small If at first there is one star in the given region of the sky, then the probability that a second falls within a circle of radius \(\lambda\) about the first is \(\alpha=\frac{\lambda^{2}}{4k}\). To simplify the problem, assume further that stars less than \(\lambda\) apart coincide, and that each new star that is not a double star occupies an area of size \(\lambda^{2}\pi\). On this assumption, when a further star is added, the area occupied is taken to be too small if it is a double star, but too large if it is not. This error, however, is of no account if the given region of the sky is not extremely densely filled with stars, so that double stars are not excessively common. \textsc{Gauss}'s formulas make no claim to hold in that case. The probability that among \(i\) stars there is no double \HistoricalHead{391}{R}{FREQUENCY OF DOUBLE STARS.}\SourceLeaf{396}star is therefore
\[
W_0=(1-\alpha)(1-2\,\alpha)(1-3\,\alpha)\dots\Big\{1-(i-1)\,\alpha\Big\}.
\]
\noindent 
The probability, on the other hand, that all the stars coincide, so that there is an \(i\)-fold star counted as equivalent to \(i-1\) double stars, would be
\[
W_{i-1}=\alpha^{i-1},
\]
\noindent 
but for the reason given this formula does not hold up.

To derive the general expression, imagine the stars added one at a time. Then the probability that

\noindent\hspace*{6em}a) a third star forms a double star,\par
\noindent\hspace*{10em}1) and the first two coincide . . . . . . . \(\alpha^2\)\par
\noindent\hspace*{10em}2) and the first two do not coincide . . . \((1-\alpha)\,2\,\alpha\)\par
\noindent\hspace*{6em}b) the third star does not form a double star,\par
\noindent\hspace*{10em}1) and the first two coincide . . . . . . . \(\alpha\,(1-\alpha)\)\par
\noindent\hspace*{10em}2) and the first two do not coincide . . . \((1-\alpha)(1-2\,\alpha)\).

When a fourth star is added, the probability that it forms a double star is
\begin{center}

\end{center}
\noindent 
and the probability that it does not form a double star is
\begin{center}
%
\end{center}

Extending the argument to \(i\) stars, we find the probability that there is just one double star among them to be
\[\adjustbox{max width=\linewidth}{$\displaystyle 
%
$}\]

Continuing the expansion gives the probabilities of there being 2, 3, 4, . . . \(n\) double stars:
\[
%
\]
\noindent 
where the \(k_n^\nu\) denote combinations with repetition of the elements 1, 2, 3, . . . \((\nu-1)\), taken \(n\) at a time and understood as sums of products, thus\SourceLeaf{397}\HistoricalHead{392}{L}{SPHERICAL AND PRACTICAL ASTRONOMY.\quad REMARKS.}
\[
\begin{aligned}
k_1^\nu&=1+2+3+\cdots+(\nu-1)\\
k_2^\nu&=1\,.\,1+1\,.\,2+1\,.\,3+\cdots+1\,.\,(\nu-1)\\
&\hphantom{{}=1\,.\,1}+2\,.\,2+2\,.\,3+\cdots+2\,(\nu-1)\\
&\hphantom{{}=1\,.\,1+1\,.\,2}+3\,.\,3+\cdots+3\,(\nu-1)\\
&\hphantom{{}=1\,.\,1+1\,.\,2+1\,.\,3}+\;.\;\;.\;\;.\;\;.\;\;.\;\;.\;\;.\;\;.\\
&\hphantom{{}=1\,.\,1+1\,.\,2+1\,.\,3+\cdots}+(\nu-1)^2\\
\text{etc.}&
\end{aligned}
\]

The expressions above are exact under the assumptions made. But as \(i\) is meant to be a large number, they are unsuitable for computation and can be put into approximate form as follows, giving the formulas \textsc{Gauss} wrote down.

If \(s\alpha<1\), we have
\[
(1-\alpha)\,(1-2\,\alpha)\;\ldots\;(1-s\alpha)=e^{-\alpha R_1^{(s)}-\frac{1}{2}\alpha^2R_2^{(s)}-\frac{1}{3}\alpha^3R_3^{(s)}-\cdots},
\]
\noindent 
where \(R_i^{(s)}=\sum\limits_1^s n^i\) are the \textsc{Bernoulli} polynomials, so
\[
R_1^{(s)}=\frac{s\,(s+1)}{2},\quad R_2^{(s)}=\frac{s}{6}\,(2\,s^2+3\,s+1)\quad\text{etc.}
\]
\noindent 
The series in the exponent converges for \(s\alpha<1\), but becomes divergent (asymptotic) if it is arranged in powers of \(s\).

If \(s\alpha\) is small, then approximately
\[
(1-\alpha)(1-2\,\alpha)\;\ldots\;(1-s\,\alpha)=e^{-\frac{1}{2}s^2\alpha}.
\]

If, further, as assumed, \(\alpha\) is very small, \(i\) large but \(i\alpha\) small (\(i^2\alpha\) of finite order of magnitude), and \(n\) small compared with \(i\), one can put
\[
(1-\alpha)\,(1-2\,\alpha)\;\ldots\;\bigl\{1-(i-n-1)\,\alpha\bigr\}=e^{-\frac{1}{2}i^2\alpha}.
\]

In \textsc{Gauss}'s notation \(\frac{1}{2}i^2\alpha=\omega\), so
\[
W_0=e^{-\omega}
\]
\noindent 
and, to begin with,
\[
W_n=\alpha^n e^{-\omega}k_n^{i-n}.
\]

To expand the sums of products \(k_n^{i-n}\), one can consider the functions
\[
\begin{aligned}
f_1\,(m,\nu)&=m+(m+1)+(m+2)+\cdots+(\nu-1)\\
f_2\,(m,\nu)&=mf_1\,(m,\nu)+(m+1)\,f_1\,(m+1,\nu)+\cdots+(\nu-1)^2\\
f_3\,(m,\nu)&=mf_2\,(m,\nu)+(m+1)\,f_2\,(m+1,\nu)+\cdots+(\nu-1)^3\\
\text{etc.,}&
\end{aligned}
\]
\noindent 
so that
\[
f_1\,(m,\nu)=\frac{\nu\,(\nu-1)-m\,(m-1)}{2},
\]
\noindent 
and by \textsc{Euler}'s summation formula
\[
f_n\,(m,\nu)=\sum_m^{\nu-1}xf_{n-1}\,(x,\nu)=\int_m^\nu xf_{n-1}\,(x,\nu)\,dx-\Bigl|\tfrac{1}{2}\,y-\frac{B_1}{2\,!}\,y'+\frac{B_2}{4\,!}\,y'''-+\cdots\Bigr|_m^\nu,
\]
\noindent 
where we have put \(y=xf_{n-1}\,(x,\nu)\).

The exact expansion of these expressions gives in turn
\[\adjustbox{max width=\linewidth}{$\displaystyle 
\begin{aligned}
f_2\,(m,\nu)&=\tfrac{1}{24}\bigl\{3\,(\nu^2-m^2)^2-2\,(\nu-m)\,(\nu^2-2\,\nu m-5\,m^2)-3\,(\nu-m)\,(\nu+3\,m)+2\,(\nu-m)\bigr\}\\
f_3\,(m,\nu)&=\tfrac{1}{48}\bigl\{(\nu^2-m^2)^3+(\nu-m)\,(\nu^2-m^2)\,(\nu^2+4\,\nu m+7\,m^2)-(\nu-m)\,(3\,\nu^3+5\,\nu^2m-7\,\nu m^2-17\,m^3)\\
&\hphantom{{}=\tfrac{1}{48}\bigl\{(\nu^2-m^2)^3+(\nu-m)\,(\nu^2-m^2)}-(\nu-m)\,(\nu^2+6\,\nu m-17\,\nu^2)+2\,(\nu-m)\,(\nu+3\,m)\bigr\}\\
\text{etc.}&
\end{aligned}
$}\]
\par\Needspace{4\baselineskip}\SourceLeaf{398}\HistoricalHead{393}{R}{FREQUENCY OF DOUBLE STARS.}\HistoricalFoot{XI1.}{50}
If \(\nu\) is assumed to be very large, so that only the highest power in these expressions need be considered, then, since \(m<\nu\), one can put
\[
f_n(m,\nu)=\int\limits_m^\nu xf_{n-1}(x,\nu)\,dx,
\]
\noindent 
which gives the approximate values
\[
\begin{aligned}
f_1(m,\nu)&=\tfrac{1}{2}(\nu^2-m^2)\\
f_2(m,\nu)&=\frac{1}{2\,.\,4}(\nu^2-m^2)^2\\
&\phantom{=}\;.\;\;.\;\;.\;\;.\;\;.\;\;.\;\;.\;\;.\;\;.\\
f_n(m,\nu)&=\frac{1}{n!}\left(\frac{\nu^2-m^2}{2}\right)^n,
\end{aligned}
\]
\noindent 
and hence
\[
f_n(0,\nu)=\frac{1}{n!}\left(\frac{\nu^2}{2}\right)^n.
\]
\noindent 
Now since \(k_n^{i-n}=f_n(0,i-n-1)\), if \(n\) is again assumed small compared with \(i\), we have
\[
k_n^{i-n}=\frac{1}{n!}\left(\frac{i^2}{2}\right)^n,
\]
\noindent 
and so
\[
W_n=\frac{1}{n!}\,\omega^n e^{-\omega},
\]
\noindent 
which is \textsc{Gauss}'s formula.

\par\Needspace{18\baselineskip}For the ``mean number to be expected'', that is, the most probable number of double stars, corresponding to the maximum of \(W_n\), we get \(n=\omega\). Taking \(kM=100\,000\) stars, the calculation gives the following values in \textsc{Herschel}'s classes:
\begin{center}
\begin{tabular}{r@{\qquad\qquad}r}
\(\lambda\) & \(n\)\\[2pt]
\(1''\) & \(0{,}03\)\\
\(2''\) & \(0{,}12\)\\
\(4''\) & \(0{,}47\)\\
\(8''\) & \(1{,}88\)\\
\(12''\) & \(4{,}23\)\\
\(16''\) & \(7{,}52\)\\
\(24''\) & \(16{,}92\)\\
\(32''\) & \(30{,}09.\)
\end{tabular}
\end{center}
\nopagebreak[4]\begin{flushright}\textsc{Brendel}.\end{flushright}\par}
\nopagebreak[4]\begin{center}\rule{.3\textwidth}{.4pt}\end{center}
\par\endgroup

%% ---- begin parts/verschiedenes_12_399_401.tex (inlined; the line after its last line continues the line that input it)
\par\begingroup\setlength{\emergencystretch}{3em}\tolerance=1000
\par\Needspace{13\baselineskip}\SourceLeaf{399}\HistoricalHead{394}{L}{SPHERICAL AND PRACTICAL ASTRONOMY. CORRESPONDENCE.}
\medskip
\begin{center}[12.]\\[.6ex]
{\large [ON A MICROMETER\\
FOR OBSERVING COMETS WITH THE MERIDIAN CIRCLE.]}\\[1ex]
\rule{.8\textwidth}{.4pt}\\[-.2ex]
{\small [Briefwechsel zwischen \textsc{Gauss} und \textsc{Schumacher}, Volume IV. V., Altona 1862/63.]}\\[-1.2ex]
\rule{.8\textwidth}{.4pt}\end{center}\nopagebreak[4]

\begin{center}\textsc{Schumacher} to \textsc{Gauss}, Altona, 8 October 1844.\end{center}\nopagebreak[4]
\noindent\hspace*{\parindent}\{. . . . . . I must have forgotten to mention in my letter that it [an observation of comet 1844 I with the Altona meridian circle] was made at the last two wires, because the comet only then came into view. The other observations were not made at the wires, because in the moonlight the comet would not stand any illumination at all. They were made instead with a very small ring micrometer that the late \textsc{Repsold} put in the field of the meridian circle. It is visible even in the dark field, and the comet can be set accurately at its center to determine the declination. The right ascension is observed by timing entries and exits at the outer and inner edges, and so generally rests on 4 instants. I think these observations are considerably more reliable than \textsc{Rümker}'s. With his meridian circle he can no more see the comet \textls[120]{with} illumination than he can see the wires \textls[120]{without} it. He gets around this by alternately illuminating and darkening the field and referring the comet's image without illumination to the wires with illumination . . . . . .\}

\bigskip
\par\Needspace{7\baselineskip}\begin{center}\textsc{Gauss} to \textsc{Schumacher}, Göttingen, 14 October 1844.\end{center}\nopagebreak[4]
I thank you . . . . . for explaining how the comet observations are made in Altona. I hope you will give, in the article you have promised for the next issue of Astronomische Nachrichten, a \HistoricalHead{395}{R}{COMET EYEPIECE.}\HistoricalFoot{}{50*}\SourceLeaf{400}detailed account of \textls[120]{how} your ring micrometer is mounted, and of its dimensions; or, if you do not do so there, I hope you will send me such an account when you have a chance. If this micrometer is not to be entirely independent of the system of wires, it would be a little difficult with my meridian circle to mount it \textls[120]{in the same plane} as the wires, and the outermost wire would probably have to be removed to make room. I should think suitable dimensions would be about 1 millimeter for the width of the metal ring, and the same for its inner diameter. In my instrument 2 minutes of arc are represented by about \textsuperscript{7}/\textsubscript{8} of a millimeter. Still, I do not yet see how one can get good right ascensions this way. I can see that it is possible to judge very accurately whether the comet is at the center of a very small circle; but to do this as accurately as possible one has to make at least one adjustment when the comet is already inside the ring, so the first two contacts do not go with the 3rd and 4th. I thought I would rather mount two vertical strips, each 1 millimeter wide, in my instrument instead of a small circle, one before the first wire and the other after the last. This too would give 4 contacts for the right ascension, and it would not matter whether the instrument had already been set to the exact altitude or not. I should think it must also be possible to observe the declination of a bright comet without lamp illumination, since the comet itself ought to make the two horizontal wires (especially if they are \textls[120]{not too fine}) just visible \textls[120]{while it stays on them}. I will soon try to see whether this is the case with the present comet. In any event the pleasant thing would be that enough time is left between the separate operations that make up a complete observation, so that nothing need be rushed . . . . .

\par\Needspace{7\baselineskip}\begin{center}\textsc{Gauss} to \textsc{Schumacher}, Göttingen, 18 June 1845.\end{center}\nopagebreak[4]
\noindent . . . . . . . If by chance you have kept my letter, you will easily find the passage where I gave my idea for the comet eyepiece. It must have been written around or after the middle of October 1844. \HistoricalHead{396}{L}{SPHERICAL AND PRACTICAL ASTRONOMY. PUBLICATION.}\SourceLeaf{401}For your letter of 25 October refers to it when you say that you intend to have it made yourself soon. My device is nothing but a grid. The metal strips are \(1\,{}^{3}\!/_{4}\) minutes wide, the vertical gaps are \(2'\,50''\), and the horizontal gap is the same, so that there are 3 [\begingroup\GaussNewcommand{\thefootnote}{*)}\footnotemark\GaussNewcommand{\thefootnote}{[*)}\footnotetext{\textsc{Gauss} writes 4.]}\endgroup] square openings. In addition, a vertical and a horizontal spider thread run through the center. By day, or at night when the field is illuminated, one has 9 phases for right ascension. For comets, when the wires cannot be made out, 8. In that case one can still bring the comet onto the horizontal midline with quite sufficient accuracy, since even without illumination one can make out the little windows. With our comet I could just make out the wires too, although I used no illumination. I have already mentioned that I had a separate tube made for this device, fitted with everything it needs. It has the same \textls[120]{screw threads} as the original tube, though, so that besides the new eyepiece made by \textsc{Meyerstein}, I can screw in the 4 original ones at will. It is quite pleasant to observe with. If you would like to have a similar apparatus made for yourself, you can have the two horizontal metal strips made a little narrower than the vertical ones without any disadvantage. Otherwise I think the dimensions I chose are quite suitable. . . . . . .
\begin{center}
\GaussFigure{e-047}{\begin{tikzpicture}[scale=1.5]
\draw[line width=.5pt] (0,0) circle (1);
\begin{scope}
\clip (-1.01,-1.02) rectangle (1.01,1.02);
\draw[line width=1.6pt] (-0.19,-1.0) -- (-0.19,1.0);
\draw[line width=1.6pt] (0.19,-1.0) -- (0.19,1.0);
\draw[line width=.5pt] (-0.07,-1.0) -- (-0.07,1.0);
\draw[line width=.5pt] (0.07,-1.0) -- (0.07,1.0);
\draw[line width=.4pt,dash pattern=on 3pt off 1.5pt] (0,-1.0) -- (0,1.0);
\draw[line width=1.6pt] (-1.0,0.09) -- (1.0,0.09);
\draw[line width=1.6pt] (-1.0,-0.09) -- (1.0,-0.09);
\draw[line width=.5pt] (-1.0,0.03) -- (1.0,0.03);
\draw[line width=.5pt] (-1.0,-0.03) -- (1.0,-0.03);
\end{scope}
\end{tikzpicture}}
\end{center}
\nopagebreak[4]\begin{center}\rule{8em}{.4pt}\end{center}
\par\endgroup

%% ---- begin parts/schmidt_anzeige_402_406.tex (inlined; the line after its last line continues the line that input it)
\par\begingroup\setlength{\emergencystretch}{3em}\tolerance=1000
\par\Needspace{13\baselineskip}\SourceLeaf{402}\HistoricalHead{397}{R}{NOTICE.}
\medskip
\begin{center}\rule{.6\textwidth}{.4pt}\\[2pt]{\small Göttingische gelehrte Anzeigen, 45th issue, 17 March 1828.}\\[-2pt]\rule{.6\textwidth}{.4pt}\end{center}

From Vandenhoek \& Ruprecht: \textit{Theorie der astronomischen Strahlenbrechung} by Dr. J. C. \textsc{Eduard Schmidt}, private lecturer at the University of Göttingen. VI and 102 pages, in quarto. 1828.

Determining the true amount of refraction that a ray of light coming from a celestial body to the earth undergoes as it passes through the air is so important a part of reducing astronomical observations that astronomers will always welcome a contribution to the investigations that the most celebrated mathematicians have made on the subject. In the present work the author has aimed above all to derive the refractions solely from determinations that can be made without prior astronomical observations. For the constant of refraction that \textsc{Delambre} calculated from astronomical observations can likewise be derived, as \textsc{Biot} and \textsc{Arago} have done, from dioptric experiments.

Taking as his starting point the proposition that the refraction of light rays is caused by an attraction exerted on the light by the refracting matter, acting only at imperceptible distances, the author first proves that the sum of all the individual attractions of the separate parts of the refracting matter is always directed along the line that passes through the attracted particle of light and is perpendicular to the refracting surface. From this property he then derives the differential equation for the path of the particle of light in polar coordinates and the differential expression for the refraction. The latter can be integrated at once if the earth is assumed flat, since in that case the decrease in atmospheric density no longer comes into play.

But to integrate the differential formula for refraction in the case \HistoricalHead{398}{L}{SPHERICAL AND PRACTICAL ASTRONOMY.\quad PUBLICATION.}\SourceLeaf{403}that occurs in nature, one must determine the law by which the density decreases at different heights above the surface of the earth. This density depends on the temperature and pressure in the various layers of air, and the author takes as his expression for the temperature the formula
\[
\frac{1+0{,}00375\,t}{1+0{,}00375\,t'}=1-\frac{z}{b},
\]
\noindent 
where \(t\) is the temperature on the centigrade thermometer at distance \(z\) from the surface of the earth, \(t'\) the temperature at the surface itself, and \(b\) the height of the atmosphere. This formula agrees in general with all the observations made on the decrease of temperature in the higher layers of air, since the decrease is found to be uniform and is, moreover, slower when it is colder at ground level than at higher temperatures. Combining this law with the general laws of equilibrium of elastic fluids, the author finds the ratio, denoted by \(\omega\), of the density of the air at distance \(z\) from the surface of the earth to its density at the surface itself by the formula
\[
\log.\,\omega=m\log\cdot\frac{a(b-z)}{b(a+2z)}-\log\cdot\frac{b-z}{b},
\]
\noindent 
where \(a\) denotes the radius of the earth \(=6\,366\,198\) meters and we take
\[
m=\frac{6{,}063976}{1+0{,}00375\,t'}.
\]
\noindent 
The author finds the remaining unknown quantity \(b\) from \textsc{Gay-Lussac}'s barometer and thermometer observations during his balloon ascent
\[
=49\,100\ \text{meters},
\]
\noindent 
a number that expresses the height of the atmosphere. There follow some comparisons of the densities computed by this formula with those observed on the summits of various mountains, and in general the two results agree to within one part in 400. The only exception is the observation on Chimborazo, where the difference comes to \(\frac{1}{64}\). This mountain\HistoricalHead{399}{R}{NOTICE.}\SourceLeaf{404}, lying in the torrid zone, had to give a different height for the atmosphere than in the temperate zone, as one could readily have foreseen. For the hot regions the height is found to be \(57\,500\) meters, so it increases toward the equator.

The investigations in the following sections into how the height of the atmosphere can be derived from twilight give widely differing results, depending on which astronomers' determinations of the duration of twilight are used. From them the height of the atmosphere comes out between \(31\,900\) and \(67\,800\) meters, though their mean points back to the earlier height.

After treating terrestrial refraction, the author goes on to the derivation proper of the differential formula for astronomical refraction, setting it out from \S~\(13\) to \S~\(22\). We pass over the analytic transformations and integrations used there, which are carried out in full generality so that the resulting formulas can be applied to any height of the atmosphere. We mention only that in the case of horizontal refraction the series expressing the refraction can be given in terms of the remarkable function \(\Pi z\) introduced by Court Councillor \textsc{Gauss} in the memoir \textit{Disquisitiones gen. circa Seriem inf.} Commentt. recent. Soc. Gott. Vol. II[\begingroup\GaussNewcommand{\thefootnote}{*)}\footnotemark\GaussNewcommand{\thefootnote}{[*)}\footnotetext{Werke III, pp. 123~ff.]}\endgroup]. At a barometer reading of \(76\) centimeters and a temperature of \(+\,2^0\,8\) on the centigrade thermometer, the author finds a value for the refraction \(=36'\,4''\,8\).

The author now puts the general formulas obtained into numerical form by using the stated height of the atmosphere of \(49\,100\) meters. From them he computes a table at intervals of a degree up to a zenith distance of \(70^0\), of half a degree up to \(80^0\), and of ten minutes from there to \(90^0\). Two further tables have been added for correcting the refraction for the barometer and thermometer readings, and an example that follows explains how to use the tables. The observation used there was made at an apparent zenith distance of \(85^0\,59'\,41''\), at a temperature of \(-\,45^0\) Fahrenheit and a barometer reading of \(29''\,32\) in English measure. The observed refraction is \HistoricalHead{400}{L}{SPHERICAL AND PRACTICAL ASTRONOMY. PUBLICATION.}\SourceLeaf{405}\(14'\,56''\), while the proposed theory gives \(14'\,54''34\), so the difference is imperceptible. To show more clearly how the theory agrees with observation, the author tabulates a series of refractions observed by \textsc{Bradley} and \textsc{Groombridge} at large zenith distances. The differences, which alternate in sign, are always small.

The investigations in the following sections give a formula for the logarithms of the refraction in terms of the logarithms of the tangent of the apparent zenith distance and a correction to be added, along with a second formula that gives the refraction up to a fairly large zenith distance without regard to the law of the decrease in density. Next come general investigations into the changes in refraction brought about by changes in the height of the atmosphere. The author says it is necessary to compute a different table for each observing site, at least for refractions near the horizon.

The work closes with an analytic study of the changes in refraction when the layers of air follow the law of temperature found by \textsc{Pictet} and \textsc{Six}: after sunset the temperature at first increases at low heights above the surface of the earth and then decreases, so that at a height of 73 meters it is again the same as at the ground. The numerical example chosen by the author shows that if one takes the temperature at the surface and at a height of 73 meters to be \(=0\), and at a height of 36,5 meters to be \(=+2^0\), the horizontal refraction is \(7'\,8''\,1\) greater than in the ordinary state of the atmosphere, so that in the portion of the air from the surface of the earth up to a height of 73 meters there is a positive refraction of \(753''\,1\) and a negative one of \(102''2\). At greater altitudes above the horizon the difference is imperceptible.

\nobreak\smallskip
\par\Needspace{7\baselineskip}\begin{center}REMARKS.\end{center}\nopagebreak[4]
{\small The reviews of scientific publications that appeared in the Göttingische Gelehrte Anzeigen do not bear the reviewer's name. In editing the first six volumes of these Werke, \textsc{Schering} therefore had to establish \textsc{Gauss}'s authorship of the reviews he wrote from the account \HistoricalHead{401}{R}{NOTICE.}\HistoricalFoot{XI1.}{51}\SourceLeaf{406}books of the Royal Society of Sciences (Werke VI, p. 654). Since then a paper by F. \textsc{Wüstenfeld}, ``\textit{Die Mitarbeiter an den G. G. A. in den Jahren 1801 bis 1830}'', has appeared as a supplementary issue to the Society's Nachrichten for 1887, listing the authors of all the papers and reviews up to 1830. This list also credits \textsc{Gauss} with the review reprinted above, which was not included in vol. VI of the Werke; on the other hand, the review of \textsc{Zach}'s \textit{Tabulae speciales aberrationis et nutationis}, reprinted in Werke VI, p. 489, is credited not to \textsc{Gauss} but to \textsc{Harding}.

Still, it seems that errors in \textsc{Wüstenfeld}'s index cannot be ruled out altogether, since the reviews of \textsc{Oltmans}'s \textit{Conspectus longitudinum et latitudinum geographicarum} (G. G. A. 1808, p. 1928, Werke VI, p. 509) and of \textsc{Mollweide}'s \textit{De methodo ab Archimede adhibita etc.} (G. G. A. 1808, p. 49, Werke IV, p. 357), which also seem to be by \textsc{Gauss}, are both missing entirely.
\nopagebreak[4]\begin{flushright}\textsc{Brendel}.\end{flushright}\par}
\nopagebreak[4]\begin{center}\rule{.3\textwidth}{.4pt}\end{center}
\par\endgroup

\par\begingroup\NoSourceHead
\par\medskip\Needspace{7\baselineskip}\pdfbookmark[0]{Motion of the Solar System (omitted)}{en-div-410-0}\hypertarget{en-div-410-0}{}\zlabel{en-div-410-0}
\begin{center}\large Motion of the Solar System\end{center}
\noindent{\small\itshape [Otto Birck's section, including the letters, drawings and tables as arranged in the printed volume (pp.~405--506), is omitted from this selection.]}\par\endgroup

%% ---- begin parts/berichtigungen_512_513.tex (inlined; the line after its last line continues the line that input it)
\par\begingroup\setlength{\emergencystretch}{3em}\tolerance=1000
\par\Needspace{13\baselineskip}\pdfbookmark[0]{CORRECTIONS AND ADDITIONS.}{en-div-512-0}\hypertarget{en-div-512-0}{}\zlabel{en-div-512-0}\SourceLeaf{512}\NoSourceHead\HistoricalFoot{}{64*}
\begin{center}{\large\textbf{CORRECTIONS AND ADDITIONS.}}\end{center}\nopagebreak[4]

\noindent\hspace*{5em}\makebox[2.6em][l]{Page}\makebox[2em][r]{33,} last line: for Rendes read Rendus.\\
\hspace*{5em}\makebox[2.6em][l]{\ »}\makebox[2em][r]{52,}  line 11 from the bottom: for dloss read bloss.\\
\hspace*{5em}\makebox[2.6em][l]{\ »}\makebox[2em][r]{77,}  line 7: for millim. read milligr.\\
\hspace*{5em}\makebox[2.6em][l]{\ »}\makebox[2em][r]{154,}  last line: for \textsc{Plssöl}schen read \textsc{Plössl}schen.\\
\hspace*{5em}\makebox[2.6em][l]{\ »}\makebox[2em][r]{272}  Footnote, last line, should read: be printed in vol. XII of the Werke\\
\hspace*{5em}\makebox[4.6em]{}\quad among the supplements to the printed correspondence.\\
\hspace*{5em}\makebox[2.6em][l]{\ »}\makebox[2em][r]{314,}  line 10 from the bottom: for IV., p. 426 read VI., p. 426.\\
\hspace*{5em}\makebox[2.6em][l]{\ »}\makebox[2em][r]{406,}  last line: for pp. 452–453 read pp. 453–454.\\
\hspace*{5em}\makebox[2.6em][l]{\ »}\makebox[2em][r]{411,}  \quad``\quad ``\quad ``\quad ``\quad ``\quad ``\quad ``\quad ``.\\
\hspace*{5em}\makebox[2.6em][l]{\ »}\makebox[2em][r]{423,}  line 4 from the bottom: for p. 465 read p. 467.\\
\hspace*{5em}\makebox[2.6em][l]{\ »}\makebox[2em][r]{424,}  last line: for p. 465 read p. 467.\\
\hspace*{5em}\makebox[2.6em][l]{\ »}\makebox[2em][r]{440,}  line 7 from the bottom: delete the reference to note 39).\\
\hspace*{5em}\makebox[2.6em][l]{\ »}\makebox[2em][r]{444,}  line 3 from the bottom: for (part B III p. 4) read p. 479.\\
\hspace*{5em}\makebox[2.6em][l]{\ »}\makebox[2em][r]{456,}  last line: for 478–479 read 478.

\begin{center}\rule{8em}{0.4pt}\end{center}

\bigskip
After this volume had already been printed and was about to be closed, the previously missing ``\textit{diaries}'' of \textsc{Gauss}'s observations with the \textsc{Reichenbach} transit instrument and the two meridian circles by \textsc{Repsold} and \textsc{Reichenbach} were found among the old observation books of the Göttingen observatory. There are four volumes, with titles entered in \textsc{Gauss}'s own hand:

1) Calculations and notes concerning the observations with the meridian instruments.

2) Diary of observations with the \textsc{Repsold} meridian circle.

3) Diary of observations with the \textsc{Reichenbach} transit instrument.

4) Diary of observations with the \textsc{Reichenbach} meridian circle.

The remarks on pp. 314, 316, 354 to 357 of this volume therefore need to be supplemented; the paper \textit{Über Gauss' astronomische Arbeiten}, to appear in vol. XI 2, will take this into account. The volumes that have been found yield no substantially new material suitable for publication. The results of \textsc{Gauss}'s determinations of declination could already be covered in substance in this volume from the notes in the \textsc{Gauss} archive. His determinations of right ascension are hardly suitable for publication because the clocks \textsc{Gauss} had at his disposal usually kept time extremely poorly.

Moreover, the volumes that have been found do not contain the records made at the instruments at the time of observation, but a clean copy of them, arranged in gen\HistoricalHead{508}{L}{CORRECTIONS AND ADDITIONS.}\SourceLeaf{513}eral as follows: on the left-hand page, the clock times of the wire transits, the readings of the microscopes or verniers, the barometer reading, and the readings of two thermometers; on the right-hand page, the means of the transits reduced to the middle wire and other reductions.

The remarks on p. 314 of this volume about the transit instrument should be supplemented by noting that \textsc{Gauss} continued to observe with the \textsc{Reichenbach} transit instrument \textls[120]{after} \textit{July} 1820 (p. 314, line 9 from the bottom, has \textit{March} 1820 by mistake), up to the middle of December 1822.

The remarks on p. 316 about the \textsc{Repsold} circle are to be corrected to say that \textsc{Gauss} observed with the instrument on about 280 days from 1 May 1818 to January 1820.

The remarks on pp. 354/57 about the \textsc{Reichenbach} circle are to be supplemented as follows: the diary that has been found records about another 60 days of observation from November 1820 to May 1821, and scattered observations from January 1822 to January 1823 and from the years 1835, 1843, 1844, and 1846, on about 410 days in all.

Although, with very few exceptions, \textsc{Gauss} made the entries in the books that have been found in his own hand, it is not certain that the observations were also made by \textsc{Gauss} himself; in particular, there is one place where the name \textsc{Encke} is mentioned. A few entries, too, are not in \textsc{Gauss}'s hand, but probably in \textsc{Goldschmidt}'s.

\nopagebreak[4]\begin{flushright}\textsc{Brendel}.\end{flushright}

\nobreak\smallskip
\nopagebreak[4]\begin{center}\rule{.23\textwidth}{.4pt}\end{center}
\par\endgroup

%% ---- begin parts/bemerkungen_band_514.tex (inlined; the line after its last line continues the line that input it)
\par\begingroup\setlength{\emergencystretch}{3em}\tolerance=1000
\par\Needspace{27\baselineskip}\pdfbookmark[0]{REMARKS ON THE FIRST PART OF THE ELEVENTH VOLUME.}{en-div-514-0}\hypertarget{en-div-514-0}{}\zlabel{en-div-514-0}\SourceLeaf{514}\NoSourceHead
\begin{center}{\Large REMARKS ON THE FIRST PART\\OF THE ELEVENTH VOLUME.}\end{center}\nopagebreak[4]
\bigskip
This first part of the eleventh volume of \textsc{Gauss}'s Werke contains items from the posthumous papers, extracts from letters, and shorter publications in physics, chronology, and theoretical and practical astronomy that were not printed in the earlier volumes. The principles followed in editing the first part of the tenth volume (see the remarks on that part, Werke X, 1, pp. 576, 577) have continued to guide the editorial work.

The supplements on physics were prepared by \textsc{Cl. Schaefer}, chronology by A. \textsc{Loewy}, and theoretical and practical astronomy by M. \textsc{Brendel}, except for the part on the \textit{motion of the solar system}, which was prepared by O. \textsc{Birck}. The two undersigned were responsible for editing the volume. H. \textsc{Boegehold}, G. \textsc{Eberhard}, G. \textsc{Goldscheider}, P. \textsc{Kahle}, F. \textsc{Klein} (\textdagger), H. \textsc{Kobold}, M. \textsc{von Rohr}, and P. \textsc{Stäckel} (\textdagger) also gave advice and help in preparing individual parts.

The papers on \textsc{Gauss}'s scientific work in these fields form the second part of the eleventh volume. Shorter notes on miscellaneous subjects that could not be fitted into the grouping followed in the Werke, as well as supplements to the printed correspondence, are to appear in the twelfth volume.

\par\Needspace{6\baselineskip}\begin{flushright}M. \textsc{Brendel}.\qquad L. \textsc{Schlesinger}.\hspace*{2em}\end{flushright}
\nobreak\smallskip
\nopagebreak[4]\begin{center}\rule{12em}{0.4pt}\end{center}
\par\endgroup

%% ---- begin parts/inhalt_515_523.tex (inlined; the line after its last line continues the line that input it)
\clearpage\begingroup\setlength{\emergencystretch}{3em}\tolerance=1000
\pdfbookmark[0]{CONTENTS.}{en-div-515-0}\hypertarget{en-div-515-0}{}\zlabel{en-div-515-0}\SourceLeaf{515}\NoSourceHead
\begin{center}
{\LARGE\textls[300]{CONTENTS.}}\\[1.2ex]
{\large GAUSS WERKE VOLUME XI1.}\\[.6ex]
{\large SUPPLEMENTS TO PHYSICS, CHRONOLOGY AND ASTRONOMY.}\\[1.5ex]
\rule{6em}{.4pt}\\[2ex]
PHYSICS.\\[.3ex]
Supplements to Volume V.
\end{center}\nopagebreak[4]
\noindent\textbf{\textls[120]{Mechanics, Measure and Measurement.}}

\noindent\hspace*{1.5em}\textit{Official Reports.}

\noindent\hspace*{3em}I. Report on the Construction of the Hanoverian Standard Feet \dotfill\makebox[3em][c]{Page}\makebox[1.5em][r]{3}

\noindent\hspace*{3em}II. Report on the Manner in which the Hanoverian Standard Pounds Have Been Constructed \dotfill\makebox[3em][c]{---}\makebox[1.5em][r]{7}

\noindent\hspace*{4.5em}Remark \dotfill\makebox[3em][c]{---}\makebox[1.5em][r]{15}

\noindent\hspace*{1.5em}\textit{Correspondence.}

\noindent\hspace*{3em}A. Principles of Mechanics.

\noindent\hspace*{4.5em}1. \textsc{Gauss} to \textsc{Gerling}, 1834 January 27 \dotfill\makebox[3em][c]{---}\makebox[1.5em][r]{16}

\noindent\hspace*{4.5em}2. \textsc{Gauss} to \textsc{Möbius}, 1837 September 29 \dotfill\makebox[3em][c]{---}\makebox[1.5em][r]{17}

\noindent\hspace*{4.5em}3. \textsc{Gauss} to \textsc{Olbers}, 1829 January 31 \dotfill\makebox[3em][c]{---}\makebox[1.5em][r]{20}

\noindent\hspace*{3em}B. Measure and Measurement.

\noindent\hspace*{4.5em}1. \textsc{Gauss} to \textsc{Olbers}, 1817 December 8 \dotfill\makebox[3em][c]{---}\makebox[1.5em][r]{23}

\noindent\hspace*{4.5em}2. \textsc{Gauss} to \textsc{Bessel}, 1827 April 1 \dotfill\makebox[3em][c]{---}\makebox[1.5em][r]{24}

\noindent\hspace*{4.5em}3. \textsc{Gauss} to \textsc{Schumacher}, 1836 April 23 \dotfill\makebox[3em][c]{---}\makebox[1.5em][r]{24}

\noindent\hspace*{4.5em}4. \textsc{Gauss} to \textsc{Schumacher}, 1836 May 14 \dotfill\makebox[3em][c]{---}\makebox[1.5em][r]{26}

\noindent\hspace*{4.5em}5. \textsc{Gauss} to \textsc{Schumacher}, 1836 July 1 \dotfill\makebox[3em][c]{---}\makebox[1.5em][r]{27}

\noindent\hspace*{4.5em}6. \textsc{Gauss} to \textsc{Schumacher}, 1836 July 12 \dotfill\makebox[3em][c]{---}\makebox[1.5em][r]{29}

\noindent\hspace*{4.5em}7. \textsc{Gauss} to \textsc{Schumacher}, 1836 July 24 \dotfill\makebox[3em][c]{---}\makebox[1.5em][r]{30}

\noindent\hspace*{4.5em}8. \textsc{Gauss} to \textsc{Schumacher}, 1837 February 4 \dotfill\makebox[3em][c]{---}\makebox[1.5em][r]{30}

\noindent\hspace*{3em}C. Demonstration of the Earth's Rotation.

\noindent\hspace*{4.5em}1. \textsc{Gerling} to \textsc{Gauss}, 1851 December 31 \dotfill\makebox[3em][c]{---}\makebox[1.5em][r]{33}

\noindent\hspace*{4.5em}2. \textsc{Gauss} to \textsc{Gerling}, 1852 January 17 \dotfill\makebox[3em][c]{---}\makebox[1.5em][r]{35}

\noindent\hspace*{4.5em}3. \textsc{Gerling} to \textsc{Gauss}, 1852 February 15 . , \dotfill\makebox[3em][c]{---}\makebox[1.5em][r]{36}

\noindent\hspace*{4.5em}4. \textsc{Gauss} to \textsc{Gerling}, 1852 February 28 \dotfill\makebox[3em][c]{---}\makebox[1.5em][r]{36}

\noindent\hspace*{4.5em}5. \textsc{Gerling} to \textsc{Gauss}, 1852 October 6 \dotfill\makebox[3em][c]{---}\makebox[1.5em][r]{38}

\noindent\hspace*{4.5em}6. \textsc{Gauss} to \textsc{Gerling}, 1852 December 30 \dotfill\makebox[3em][c]{---}\makebox[1.5em][r]{39}

\noindent\hspace*{4.5em}7. \textsc{Gerling} to \textsc{Gauss}, 1853 January 28 \dotfill\makebox[3em][c]{---}\makebox[1.5em][r]{42}
\par\Needspace{3\baselineskip}\SourceLeaf{516}\HistoricalHead{511}{R}{CONTENTS.}
\noindent\hspace*{2.5em}\makebox[1.5em][r]{8.}\ \textsc{Gauss} to \textsc{Gerling}, 1853 April 21 \dotfill\makebox[4.5em][r]{Page\ 44}

\noindent\hspace*{2.5em}\makebox[1.5em][r]{9.}\ \textsc{Gauss} to \textsc{Alexander von Humboldt}, 1853 May 10 \dotfill\makebox[4.5em][r]{---\quad 44}

\noindent\hspace*{4.4em}Remark \dotfill\makebox[4.5em][r]{---\quad 45}

\noindent\hspace*{1.5em}D. Miscellaneous.

\noindent\hspace*{2.5em}\makebox[1.5em][r]{1.}\ \textsc{Gauss} to \textsc{Bessel}, 1829 January 27 \dotfill\makebox[4.5em][r]{---\quad 46}

\noindent\hspace*{2.5em}\makebox[1.5em][r]{2.}\ \textsc{Gauss} to \textsc{Olbers}, 1830 June 14 \dotfill\makebox[4.5em][r]{---\quad 48}

\noindent\hspace*{2.5em}\makebox[1.5em][r]{3.}\ \textsc{Encke} to \textsc{Gauss}, 1842 May 24 \dotfill\makebox[4.5em][r]{---\quad 49}

\noindent\hspace*{2.5em}\makebox[1.5em][r]{4.}\ \textsc{Gauss} to \textsc{Encke}, 1842 August 15 \dotfill\makebox[4.5em][r]{---\quad 52}

\noindent\hspace*{2.5em}\makebox[1.5em][r]{5.}\ \textsc{Gauss} to \textsc{Schumacher}, 1829 December \dotfill\makebox[4.5em][r]{---\quad 53}

\noindent\hspace*{2.5em}\makebox[1.5em][r]{6.}\ \textsc{Schumacher} to \textsc{Gauss}, 1829 December 30 \dotfill\makebox[4.5em][r]{---\quad 53}

\noindent\hspace*{2.5em}\makebox[1.5em][r]{7.}\ \textsc{Schumacher} to \textsc{Gauss}, 1830 January 5 \dotfill\makebox[4.5em][r]{---\quad 54}

\begin{center}\rule{6em}{.4pt}\end{center}

\noindent\textls[120]{Magnetism and Galvanism.}

\noindent\hspace*{1em}\textit{Official Report.}

\noindent\hspace*{2em}Submission by \textsc{Gauss} on Premises for Magnetic Observations \dotfill\makebox[4.5em][r]{---\quad 55}

\noindent\hspace*{2em}Calculation of Magnetic Forces.

\noindent\hspace*{1em}\textit{Posthumous Papers.}

\noindent\hspace*{1em}\makebox[1.5em][r]{1.}\ Elegant Construction for the Magnetic Deflection \dotfill\makebox[4.5em][r]{---\quad 59}

\noindent\hspace*{1em}\makebox[1.5em][r]{2.}\ Calculation for the Effect of a Magnet at a Great Distance \dotfill\makebox[4.5em][r]{---\quad 60}

\noindent\hspace*{2.9em}Remark \dotfill\makebox[4.5em][r]{---\quad 61}

\noindent\hspace*{1em}\makebox[1.5em][r]{3.}\ Condition between Declinations and Intensities \dotfill\makebox[4.5em][r]{---\quad 61}

\noindent\hspace*{2.9em}Remark \dotfill\makebox[4.5em][r]{---\quad 61}

\noindent\hspace*{1em}\makebox[1.5em][r]{4.}\ Strength of an Induction Impulse \dotfill\makebox[4.5em][r]{---\quad 62}

\noindent\hspace*{1em}\makebox[1.5em][r]{5.}\ Quiet Transfer to Another State of Equilibrium \dotfill\makebox[4.5em][r]{---\quad 62}

\noindent\hspace*{2.9em}Remark \dotfill\makebox[4.5em][r]{---\quad 63}

\noindent\hspace*{1em}\makebox[1.5em][r]{6.}\ Problem \dotfill\makebox[4.5em][r]{---\quad 63}

\noindent\hspace*{1em}\makebox[1.5em][r]{7.}\ Induced Mixed Motion \dotfill\makebox[4.5em][r]{---\quad 64}

\noindent\hspace*{2.9em}Remarks on 6. and 7. \dotfill\makebox[4.5em][r]{---\quad 65}

\noindent\hspace*{1em}\makebox[1.5em][r]{8.}\ Recoil Method \dotfill\makebox[4.5em][r]{---\quad 66}

\noindent\hspace*{2.9em}Remarks \dotfill\makebox[4.5em][r]{---\quad 67}

\noindent\hspace*{1em}\makebox[1.5em][r]{9.}\ Calculation of Damped Motions of the Magnetic Needle \dotfill\makebox[4.5em][r]{---\quad 67}

\noindent\hspace*{2.9em}Remark \dotfill\makebox[4.5em][r]{---\quad 68}

\noindent\hspace*{1em}\makebox[1.5em][r]{10.}\ Rotation Commutators with Three Tracks \dotfill\makebox[4.5em][r]{---\quad 68}

\noindent\hspace*{1em}\makebox[1.5em][r]{11.}\ Induction Experiments \dotfill\makebox[4.5em][r]{---\quad 68}

\noindent\hspace*{2.9em}Remarks \dotfill\makebox[4.5em][r]{---\quad 70}

\noindent\hspace*{1em}\makebox[1.5em][r]{12.}\ Theorem on Attraction \dotfill\makebox[4.5em][r]{---\quad 71}

\noindent\hspace*{2.9em}Remark \dotfill\makebox[4.5em][r]{---\quad 71}

\noindent\hspace*{1em}\textit{Correspondence.}

\noindent\hspace*{1em}\makebox[1.5em][r]{1.}\ \textsc{Gauss} to \textsc{Gerling}, 1832 February 14 \dotfill\makebox[4.5em][r]{---\quad 72}

\noindent\hspace*{1em}\makebox[1.5em][r]{2.}\ \textsc{Gauss} to \textsc{Olbers}, 1832 February 18 \dotfill\makebox[4.5em][r]{---\quad 72}

\noindent\hspace*{1em}\makebox[1.5em][r]{3.}\ \textsc{Gauss} to \textsc{Schumacher}, 1832 March 3 \dotfill\makebox[4.5em][r]{---\quad 73}

\noindent\hspace*{1em}\makebox[1.5em][r]{4.}\ \textsc{Gauss} to \textsc{Gerling}, 1832 April 2 \dotfill\makebox[4.5em][r]{---\quad 77}

\noindent\hspace*{1em}\makebox[1.5em][r]{5.}\ \textsc{Gauss} to \textsc{Encke}, 1832 May 12 \dotfill\makebox[4.5em][r]{---\quad 78}

\noindent\hspace*{1em}\makebox[1.5em][r]{6.}\ \textsc{Gauss} to \textsc{Gerling}, 1832 June 20 \dotfill\makebox[4.5em][r]{---\quad 78}

\noindent\hspace*{1em}\makebox[1.5em][r]{7.}\ \textsc{Gauss} to \textsc{Olbers}, 1832 August 2 \dotfill\makebox[4.5em][r]{---\quad 79}
\par\Needspace{3\baselineskip}\SourceLeaf{517}\HistoricalHead{512}{L}{CONTENTS.}\let\GaussDot\dotfill\def\dotfill{\unskip\nobreak\hskip.3em\GaussDot}
\noindent\hspace*{3em}\makebox[1.5em][r]{8.}\ \textsc{Gauss} to \textsc{Encke}, 1832 August 18\dotfill\makebox[3em][c]{Page}\makebox[2em][r]{83}\par
\noindent\hspace*{3em}\makebox[1.5em][r]{9.}\ \textsc{Gauss} to \textsc{Encke}, 1833 August 20\dotfill\makebox[3em][c]{---}\makebox[2em][r]{85}\par
\noindent\hspace*{3em}\makebox[1.5em][r]{10.}\ \textsc{Gauss} to \textsc{Encke}, 1834 March 21\dotfill\makebox[3em][c]{---}\makebox[2em][r]{86}\par
\noindent\hspace*{3em}\makebox[1.5em][r]{11.}\ \textsc{Gauss} to \textsc{Encke}, 1834 June 14\dotfill\makebox[3em][c]{---}\makebox[2em][r]{87}\par
\noindent\hspace*{3em}\makebox[1.5em][r]{12.}\ \textsc{Gauss} to \textsc{Encke}, 1834 August 8\dotfill\makebox[3em][c]{---}\makebox[2em][r]{92}\par
\noindent\hspace*{3em}\makebox[1.5em][r]{13.}\ \textsc{Gauss} to \textsc{Encke}, 1834 September 14\dotfill\makebox[3em][c]{---}\makebox[2em][r]{93}\par
\noindent\hspace*{3em}\makebox[1.5em][r]{14.}\ \textsc{Gauss} to \textsc{Encke}, 1834 October 13\dotfill\makebox[3em][c]{---}\makebox[2em][r]{94}\par
\noindent\hspace*{3em}\makebox[1.5em][r]{15.}\ \textsc{Gauss} to \textsc{Gerling}, 1834 December 4\dotfill\makebox[3em][c]{---}\makebox[2em][r]{96}\par
\noindent\hspace*{3em}\makebox[1.5em][r]{16.}\ \textsc{Gauss} to \textsc{Olbers}, 1835 February\dotfill\makebox[3em][c]{---}\makebox[2em][r]{97}\par
\noindent\hspace*{3em}\makebox[1.5em][r]{17.}\ \textsc{Gauss} to \textsc{Schumacher}, 1835 August 6\dotfill\makebox[3em][c]{---}\makebox[2em][r]{100}\par
\noindent\hspace*{3em}\makebox[1.5em][r]{18.}\ \textsc{Gauss} to \textsc{Gerling}, 1835 August 26\dotfill\makebox[3em][c]{---}\makebox[2em][r]{101}\par
\noindent\hspace*{3em}\makebox[1.5em][r]{19.}\ \textsc{Gauss} to \textsc{Encke}, 1836 January\dotfill\makebox[3em][c]{---}\makebox[2em][r]{102}\par
\noindent\hspace*{3em}\makebox[1.5em][r]{20.}\ \textsc{Gauss} to \textsc{Schumacher}, 1836 January 17\dotfill\makebox[3em][c]{---}\makebox[2em][r]{106}\par
\noindent\hspace*{3em}\makebox[1.5em][r]{21.}\ \textsc{Gauss} to \textsc{Olbers}, 1836 March 1\dotfill\makebox[3em][c]{---}\makebox[2em][r]{106}\par
\noindent\hspace*{3em}\makebox[1.5em][r]{22.}\ \textsc{Gauss} to \textsc{Olbers}, 1836 March 18\dotfill\makebox[3em][c]{---}\makebox[2em][r]{107}\par
\noindent\hspace*{3em}\makebox[1.5em][r]{23.}\ \textsc{Gauss} to \textsc{Schumacher}, 1836 June 24\dotfill\makebox[3em][c]{---}\makebox[2em][r]{109}\par
\noindent\hspace*{3em}\makebox[1.5em][r]{24.}\ \textsc{Gauss} to \textsc{Olbers}, 1836 July 23\dotfill\makebox[3em][c]{---}\makebox[2em][r]{110}\par
\noindent\hspace*{3em}\makebox[1.5em][r]{25.}\ \textsc{Gauss} to \textsc{Gerling}, 1836 December 19\dotfill\makebox[3em][c]{---}\makebox[2em][r]{111}\par
\noindent\hspace*{3em}\makebox[1.5em][r]{26.}\ \textsc{Gauss} to \textsc{Olbers}, 1837 September 2\dotfill\makebox[3em][c]{---}\makebox[2em][r]{111}\par
\noindent\hspace*{3em}\makebox[1.5em][r]{27.}\ \textsc{Gauss} to \textsc{Olbers}, 1838 November 20\dotfill\makebox[3em][c]{---}\makebox[2em][r]{113}\par
\noindent\hspace*{3em}\makebox[1.5em][r]{28.}\ \textsc{Gauss} to \textsc{Encke}, 1839 September 8\dotfill\makebox[3em][c]{---}\makebox[2em][r]{113}\par
\noindent\hspace*{3em}\makebox[1.5em][r]{29.}\ \textsc{Gauss} to \textsc{Herger}, 1845 February 11\dotfill\makebox[3em][c]{---}\makebox[2em][r]{114}\par
\noindent\hspace*{3em}\makebox[1.5em][r]{30.}\ \textsc{Gauss} to \textsc{Bessel}, 1831 December 31\dotfill\makebox[3em][c]{---}\makebox[2em][r]{116}\par
\noindent\textls[120]{Dioptrics.}\par
\noindent\hspace*{1.5em}\textit{Posthumous papers.}\par
\noindent\hspace*{3em}\makebox[1.5em][r]{I.}\ New algorithm\dotfill\makebox[3em][c]{---}\makebox[2em][r]{117}\par
\noindent\hspace*{3em}\makebox[1.5em][r]{II.}\ Analysis of telescopes\dotfill\makebox[3em][c]{---}\makebox[2em][r]{120}\par
\noindent\hspace*{3em}\makebox[1.5em][r]{III.}\ Dioptrics\dotfill\makebox[3em][c]{---}\makebox[2em][r]{126}\par
\noindent\hspace*{3em}\makebox[1.5em][r]{}\ Explanations of sections I. and III.\dotfill\makebox[3em][c]{---}\makebox[2em][r]{128}\par
\noindent\hspace*{3em}\makebox[1.5em][r]{IV.}\ Problem from dioptrics\dotfill\makebox[3em][c]{---}\makebox[2em][r]{131}\par
\noindent\hspace*{3em}\makebox[1.5em][r]{}\ Explanations\dotfill\makebox[3em][c]{---}\makebox[2em][r]{132}\par
\noindent\hspace*{3em}\makebox[1.5em][r]{V.}\ Achromatic double objectives, without regard to thickness and separation\dotfill\makebox[3em][c]{---}\makebox[2em][r]{135}\par
\noindent\hspace*{3em}\makebox[1.5em][r]{}\ Explanations\dotfill\makebox[3em][c]{---}\makebox[2em][r]{138}\par
\noindent\hspace*{3em}\makebox[1.5em][r]{VI.}\ Reflection from the rear surface of a lens\dotfill\makebox[3em][c]{---}\makebox[2em][r]{142}\par
\noindent\hspace*{3em}\makebox[1.5em][r]{}\ Explanations\dotfill\makebox[3em][c]{---}\makebox[2em][r]{144}\par
\noindent\hspace*{1.5em}\textit{Correspondence.}\par
\noindent\hspace*{3em}\makebox[1.5em][r]{1.}\ \textsc{Schumacher} to \textsc{Gauss}, 1810 June 10\dotfill\makebox[3em][c]{---}\makebox[2em][r]{145}\par
\noindent\hspace*{3em}\makebox[1.5em][r]{2.}\ \textsc{Gauss} to \textsc{Schumacher}, 1810 June 25\dotfill\makebox[3em][c]{---}\makebox[2em][r]{146}\par
\noindent\hspace*{3em}\makebox[1.5em][r]{3.}\ \textsc{Schumacher} to \textsc{Gauss}, 1810 September\dotfill\makebox[3em][c]{---}\makebox[2em][r]{147}\par
\noindent\hspace*{3em}\makebox[1.5em][r]{4.}\ \textsc{Gauss} to \textsc{Schumacher}, 1810 October 6\dotfill\makebox[3em][c]{---}\makebox[2em][r]{148}\par
\noindent\hspace*{3em}\makebox[1.5em][r]{5.}\ \textsc{Schumacher} to \textsc{Gauss}, 1810 November 10\dotfill\makebox[3em][c]{---}\makebox[2em][r]{148}\par
\noindent\hspace*{3em}\makebox[1.5em][r]{6.}\ \textsc{Gauss} to \textsc{Schumacher}, 1811 January 6\dotfill\makebox[3em][c]{---}\makebox[2em][r]{149}\par
\noindent\hspace*{3em}\makebox[1.5em][r]{7.}\ \textsc{Olbers} to \textsc{Gauss}, 1813 July 10\dotfill\makebox[3em][c]{---}\makebox[2em][r]{149}\par
\noindent\hspace*{3em}\makebox[1.5em][r]{8.}\ \textsc{Gauss} to \textsc{Olbers}, 1813 September 13\dotfill\makebox[3em][c]{---}\makebox[2em][r]{150}\par
\noindent\hspace*{3em}\makebox[1.5em][r]{9.}\ \textsc{Gauss} to \textsc{Schumacher}, 1836 June 7\dotfill\makebox[3em][c]{---}\makebox[2em][r]{151}
\par\Needspace{3\baselineskip}\SourceLeaf{518}\HistoricalHead{513}{R}{CONTENTS.}\HistoricalFoot{XI1.}{65}
\noindent\hspace*{2.5em}10. \textsc{Gauss} to \textsc{Encke}, 1836 June 3 \dotfill\ Page\ \makebox[1.6em][r]{151}\par
\noindent\hspace*{2.5em}11. \textsc{Gauss} to \textsc{Gerling}, 1840 January 19 \dotfill\quad ---\quad\makebox[1.6em][r]{152}\par
\noindent\hspace*{2.5em}12. \textsc{Gauss} to \textsc{Encke}, 1840 January 2 \dotfill\quad ---\quad\makebox[1.6em][r]{153}\par
\noindent\hspace*{2.5em}13. \textsc{Encke} to \textsc{Gauss}, 1840 January 12 \dotfill\quad ---\quad\makebox[1.6em][r]{154}\par
\noindent\hspace*{2.5em}14. \textsc{Gauss} to \textsc{Encke}, 1840 September 17 \dotfill\quad ---\quad\makebox[1.6em][r]{154}\par
\noindent\hspace*{2.5em}15. \textsc{Gauss} to \textsc{Schumacher}, 1840 October 9 \dotfill\quad ---\quad\makebox[1.6em][r]{158}\par
\noindent\hspace*{2.5em}16. \textsc{Schumacher} to \textsc{Gauss}, 1840 October 12 \dotfill\quad ---\quad\makebox[1.6em][r]{159}\par
\noindent\hspace*{2.5em}17. \textsc{Gauss} to \textsc{Gerling}, 1840 October 24 \dotfill\quad ---\quad\makebox[1.6em][r]{160}\par
\noindent\hspace*{2.5em}18. \textsc{Encke} to \textsc{Gauss}, 1840 October 30 \dotfill\quad ---\quad\makebox[1.6em][r]{160}\par
\noindent\hspace*{2.5em}19. \textsc{Gauss} to \textsc{Encke}, 1840 December 23 \dotfill\quad ---\quad\makebox[1.6em][r]{161}\par
\noindent\hspace*{2.5em}20. \textsc{Encke} to \textsc{Gauss}, 1840 December 31 \dotfill\quad ---\quad\makebox[1.6em][r]{163}\par
\noindent\hspace*{2.5em}21. \textsc{Gauss} to \textsc{Gerling}, 1841 May 12 \dotfill\quad ---\quad\makebox[1.6em][r]{163}\par
\noindent\hspace*{2.5em}22. \textsc{Gauss} to \textsc{Schumacher}, 1846 June 27 \dotfill\,:\,\dotfill\quad ---\quad\makebox[1.6em][r]{164}\par
\noindent\hspace*{2.5em}23. \textsc{Gauss} to \textsc{Olbers}, 1832 January 25 \dotfill\quad ---\quad\makebox[1.6em][r]{165}\par
\noindent\hspace*{2.5em}24. \textsc{Gauss} to \textsc{Olbers}, 1832 February 18 \dotfill\quad ---\quad\makebox[1.6em][r]{167}\par
\noindent\hspace*{4.2em}Appendix to 23: Prize question of the Royal Society of Sciences \dotfill\quad ---\quad\makebox[1.6em][r]{168}\par
\begin{center}\rule{6em}{0.4pt}\end{center}
\par\Needspace{4\baselineskip}\noindent\textls[120]{Miscellanea on physics.}\par
\noindent On acoustics.\par
\noindent\hspace*{1.5em}\textit{Correspondence.}\par
\noindent\hspace*{4.2em}\textsc{Gauss} to W. \textsc{Weber}, 1830 April 2 \dotfill\quad ---\quad\makebox[1.6em][r]{171}\par
\noindent Electricity and magnetism.\par
\noindent\hspace*{1.5em}\textit{Correspondence.}\par
\noindent\hspace*{3em}1. \textsc{Gauss} to W. \textsc{Weber}, 1835 July 16 \dotfill\quad ---\quad\makebox[1.6em][r]{173}\par
\noindent\hspace*{3em}2. \textsc{Gauss} to W. \textsc{Weber}, 1838 July 10 \dotfill\quad ---\quad\makebox[1.6em][r]{174}\par
\noindent\hspace*{3em}3. \textsc{Gauss} to W. \textsc{Weber}, 1844 January 27 \dotfill\quad ---\quad\makebox[1.6em][r]{174}\par
\noindent\hspace*{1.5em}\textit{Posthumous papers.}\par
\noindent\hspace*{3em}Reduction of the interactions between galvanic currents and magnetism\par
\noindent\hspace*{10em}to absolute measures \dotfill\quad ---\quad\makebox[1.6em][r]{178}\par
\noindent\hspace*{4.2em}Remark \dotfill\quad ---\quad\makebox[1.6em][r]{195}\par
\begin{center}\rule{6em}{0.4pt}\end{center}
\begin{center}CHRONOLOGY.\\ Addenda to Volume VI.\end{center}\nopagebreak[4]
\noindent\hspace*{1.5em}\textit{Publications.}\par
\noindent\hspace*{3em}I. An easy method for finding Easter Sunday \dotfill\quad ---\quad\makebox[1.6em][r]{199}\par
\noindent\hspace*{4em}Remark \dotfill\quad ---\quad\makebox[1.6em][r]{200}\par
\noindent\hspace*{2.6em}II. Correction to the essay: Berechnung des Osterfestes \dotfill\quad ---\quad\makebox[1.6em][r]{201}\par
\noindent\hspace*{4em}Remarks \dotfill\quad ---\quad\makebox[1.6em][r]{202}\par
\noindent\hspace*{2.2em}III. On the ecclesiastical calendar \dotfill\quad ---\quad\makebox[1.6em][r]{203}\par
\noindent\hspace*{4em}Remarks \dotfill\quad ---\quad\makebox[1.6em][r]{205}\par
\noindent\hspace*{1.5em}\textit{Posthumous papers.}\par
\noindent\hspace*{3em}I. To find the day of the week of January 1 of a year. Golden number. Epact. Paschal limit \hfill\quad ---\quad\makebox[1.6em][r]{206}\par
\noindent\hspace*{4em}Remarks \dotfill\quad ---\quad\makebox[1.6em][r]{207}\par
\noindent\hspace*{2.6em}II. Universal rules for computing the day of Easter of any given year according to\par
\noindent\hspace*{10em}the calendar, both the Gregorian and the Julian \dotfill\quad ---\quad\makebox[1.6em][r]{211}
\par\Needspace{3\baselineskip}\SourceLeaf{519}\HistoricalHead{514}{L}{CONTENTS.}
\noindent\hspace*{4em}Remarks\dotfill\makebox[3em][r]{Page}\makebox[2.5em][r]{212}\par
\noindent\makebox[4em][r]{III.\ }Calculation of the new moon of Tišri for every Jewish year\dotfill\makebox[3em][r]{---}\makebox[2.5em][r]{215}\par
\noindent\hspace*{4em}Remarks\dotfill\makebox[3em][r]{---}\makebox[2.5em][r]{216}\par
\par\Needspace{9\baselineskip}\begin{center}\rule{6em}{0.4pt}\end{center}
\begin{center}THEORETICAL ASTRONOMY.\\
Supplements to Volumes VI and VII.\end{center}\nopagebreak[4]
\noindent\textls[120]{Elliptic orbit determination.}\par
\noindent\hspace*{1.5em}\textit{Posthumous papers.}\par
\noindent\makebox[4em][r]{I.\ }Determination of the orbits of the heavenly bodies\dotfill\makebox[3em][r]{---}\makebox[2.5em][r]{221}\par
\noindent\makebox[4em][r]{II.\ }Further on orbit determination\dotfill\makebox[3em][r]{---}\makebox[2.5em][r]{232}\par
\noindent\makebox[4em][r]{III.\ }On the orbit determination of Ceres\dotfill\makebox[3em][r]{---}\makebox[2.5em][r]{241}\par
\noindent\hspace*{4em}Remarks\dotfill\makebox[3em][r]{---}\makebox[2.5em][r]{249}\par
\noindent\hspace*{3em}\textsc{Gauss}'s method for computing a circular orbit\dotfill\makebox[3em][r]{---}\makebox[2.5em][r]{253}\par
\begin{center}\rule{6em}{0.4pt}\end{center}
\begin{center}PRACTICAL AND SPHERICAL ASTRONOMY.\\
Supplements to Volume VI.\end{center}\nopagebreak[4]
\noindent\textls[120]{Astronomical observations} from the Braunschweig period.\par
\noindent\hspace*{1.5em}\textit{Publications and correspondence.}\par
\noindent\makebox[4em][r]{I.\ }Determination of the longitude of Braunschweig, Helmstädt and Wolfenbüttel\dotfill\makebox[3em][r]{---}\makebox[2.5em][r]{261}\par
\noindent\makebox[4em][r]{II.\ }Observations of planets\dotfill\makebox[3em][r]{---}\makebox[2.5em][r]{266}\par
\noindent\hspace*{4em}Observations of Ceres (\textsc{Gauss} to \textsc{Olbers} 1804 September 7)\dotfill\makebox[3em][r]{---}\makebox[2.5em][r]{266}\par
\noindent\hspace*{4em}Observations of Juno (\textsc{Gauss} to \textsc{Olbers} 1804 November 23)\dotfill\makebox[3em][r]{---}\makebox[2.5em][r]{267}\par
\noindent\hspace*{4em}Observations of Ceres and of Juno (\textsc{Gauss} to \textsc{Olbers} 1804 December 7)\dotfill\makebox[3em][r]{---}\makebox[2.5em][r]{267}\par
\noindent\hspace*{4em}Observations of Juno (\textsc{Gauss} to \textsc{Olbers}, 1805 February 12)\dotfill\makebox[3em][r]{---}\makebox[2.5em][r]{268}\par
\noindent\hspace*{4em}Remarks\dotfill\makebox[3em][r]{---}\makebox[2.5em][r]{268}\par
\par\Needspace{4\baselineskip}\noindent\textls[120]{Various observations} in Göttingen.\par
\noindent\hspace*{1.5em}\textit{Posthumous papers, publications and correspondence.}\par
\noindent\hspace*{3em}Eclipse of the I. satellite of Jupiter 1808, December 18\dotfill\makebox[3em][r]{---}\makebox[2.5em][r]{269}\par
\noindent\hspace*{3em}Occultation of \(\lambda\) Geminorum 1809 September 4\dotfill\makebox[3em][r]{---}\makebox[2.5em][r]{269}\par
\noindent\hspace*{3em}Observations of Vesta 1809 October 3–4\dotfill\makebox[3em][r]{---}\makebox[2.5em][r]{270}\par
\noindent\hspace*{3em}Estimate of the brightness of Mira Ceti\dotfill\makebox[3em][r]{---}\makebox[2.5em][r]{271}\par
\noindent\hspace*{3em}Occultation of 130 Tauri 1810 August 23\dotfill\makebox[3em][r]{---}\makebox[2.5em][r]{271}\par
\noindent\hspace*{3em}Occultation of \(\alpha\) Tauri 1810 September 18\dotfill\makebox[3em][r]{---}\makebox[2.5em][r]{271}\par
\noindent\hspace*{3em}Observations of Ceres 1811 February 21\dotfill\makebox[3em][r]{---}\makebox[2.5em][r]{271}\par
\noindent\hspace*{3em}Occultation of \(\alpha\) Tauri 1811 March 1\dotfill\makebox[3em][r]{---}\makebox[2.5em][r]{272}\par
\noindent\hspace*{3em}Occultation of 0 Leonis 1811 March 7\dotfill\makebox[3em][r]{---}\makebox[2.5em][r]{272}\par
\noindent\hspace*{3em}Observation of Vesta 1811 May 11\dotfill\makebox[3em][r]{---}\makebox[2.5em][r]{272}\par
\noindent\hspace*{3em}Brightness of Mira Ceti\dotfill\makebox[3em][r]{---}\makebox[2.5em][r]{273}\par
\noindent\hspace*{3em}Observation of an unknown moving object 1812 May\dotfill\makebox[3em][r]{---}\makebox[2.5em][r]{273}\par
\noindent\hspace*{3em}Observations of Juno 1812 June 3\dotfill\makebox[3em][r]{---}\makebox[2.5em][r]{273}\par
\noindent\hspace*{3em}Observations of Juno and of the comet 1811 April 22–26, May 5\dotfill\makebox[3em][r]{---}\makebox[2.5em][r]{274}\par
\noindent\hspace*{3em}Observations of the comet 1811 (\textsc{Gauss} to \textsc{Encke}, 1816 December 1 and 1817 March 3)\dotfill\makebox[3em][r]{---}\makebox[2.5em][r]{275}\par
\noindent\hspace*{3em}Observations of Vesta (\textsc{Gauss} to \textsc{Gerling} 1818 May 29)\dotfill\makebox[3em][r]{---}\makebox[2.5em][r]{276}\par
\noindent\hspace*{3em}Observations of Pallas (\textsc{Gauss} to \textsc{Encke} 1819 February 25)\dotfill\makebox[3em][r]{---}\makebox[2.5em][r]{276}
\par\Needspace{3\baselineskip}\SourceLeaf{520}\HistoricalHead{515}{R}{CONTENTS.}\HistoricalFoot{}{65\textsuperscript{*}}
\noindent\hspace*{1.2em}Observations of the comet 1825 IV (\textsc{Gauss} to \textsc{Olbers} 1825 October 9)\dotfill\makebox[3.2em][c]{Page}\makebox[2em][r]{277}\par
\noindent\hspace*{1.2em}Occultation of \(\gamma\) Librae (\textsc{Gauss} to \textsc{Schumacher}, 1831 June 25)\dotfill\makebox[3.2em][c]{—}\makebox[2em][r]{277}\par
\noindent\hspace*{1.2em}Observations of the comet 1835 III Halley (\textsc{Gauss} to \textsc{Schumacher} 1835 September 27)\dotfill\makebox[3.2em][c]{—}\makebox[2em][r]{278}\par
\noindent\hspace*{1.2em}Observations of the comet 1835 III Halley (\textsc{Gauss} to \textsc{Olbers}, 1835 November 11)\dotfill\makebox[3.2em][c]{—}\makebox[2em][r]{278}\par
\noindent\hspace*{1.2em}Occultation of 57 \(\delta\) Arietis 1837 December 9\dotfill\makebox[3.2em][c]{—}\makebox[2em][r]{279}\par
\noindent\hspace*{1.2em}Observations of the comet 1843 III, 1843 December 13\dotfill\makebox[3.2em][c]{—}\makebox[2em][r]{279}\par
\noindent\hspace*{1.2em}Observations of the comet 1843 III (\textsc{Gauss} to \textsc{Schumacher} 1844 January 10)\dotfill\makebox[3.2em][c]{—}\makebox[2em][r]{280}\par
\noindent\hspace*{1.2em}Observations of Neptune (\textsc{Gauss} to \textsc{Schumacher} 1846 November 4 and December 1)\dotfill\makebox[3.2em][c]{—}\makebox[2em][r]{280}\par
\noindent\hspace*{1.2em}Remarks\dotfill,\dotfill\makebox[3.2em][c]{—}\makebox[2em][r]{281}\par
\noindent\hangindent=10em\hspace*{1.2em}Observations with a 12\,inch \textsc{Reichenbach} circle for the determination of the altitude of the pole of the old Göttingen observatory\dotfill\makebox[3.2em][c]{—}\makebox[2em][r]{283}\par
\noindent\textls[120]{On the circular micrometer.}\par
\noindent\hspace*{1.2em}\textit{Correspondence.}\par
\noindent\hspace*{1.2em}\textsc{Gauss} to \textsc{Olbers}, 1808 January 5 and February 11\dotfill\makebox[3.2em][c]{—}\makebox[2em][r]{285}\par
\noindent\hspace*{1.2em}\textsc{Gauss} to \textsc{Olbers}, 1821 February 13\dotfill\makebox[3.2em][c]{—}\makebox[2em][r]{287}\par
\noindent\hspace*{1.2em}Remarks\dotfill\makebox[3.2em][c]{—}\makebox[2em][r]{288}\par
\noindent\textls[120]{On the heliometer.}\par
\noindent\hspace*{1.2em}\textit{Correspondence.}\par
\noindent\hspace*{1.2em}\textsc{Gauss} to \textsc{Gerling}, 1814 June 17\dotfill\makebox[3.2em][c]{—}\makebox[2em][r]{290}\par
\noindent\hspace*{1.2em}\textsc{Gauss} to \textsc{Olbers}, 1814 July 7 and 1815 April 3 May 29\dotfill\makebox[3.2em][c]{—}\makebox[2em][r]{291}\par
\noindent\hspace*{1.2em}Remarks\dotfill\makebox[3.2em][c]{—}\makebox[2em][r]{293}\par
\par\Needspace{4\baselineskip}\noindent\textls[120]{Reports and proposals} on the acquisition of instruments for the Göttingen observatory.\par
\noindent\hspace*{1.2em}\textit{Official reports.}\par
\noindent\hangindent=10em\hspace*{1.2em}Memorandum concerning the acquisition of the instruments for the new observatory in Göttingen\dotfill\makebox[3.2em][c]{—}\makebox[2em][r]{294}\par
\noindent\hangindent=10em\hspace*{1.2em}Memorandum concerning the ordering of the astronomical instruments for the new observatory in Göttingen\dotfill\makebox[3.2em][c]{—}\makebox[2em][r]{303}\par
\noindent\hangindent=10em\hspace*{1.2em}Report on my journey to Munich and Benedictbeuren on account of the astronomical instruments\dotfill\makebox[3.2em][c]{—}\makebox[2em][r]{305}\par
\noindent\hspace*{1.2em}Remarks\dotfill\makebox[3.2em][c]{—}\makebox[2em][r]{312}\par
\noindent\textls[120]{Determinations of the solar diameter} at the transit telescope.\par
\noindent\hspace*{1.2em}\textit{Correspondence.}\par
\noindent\hspace*{1.2em}\textsc{Gauss} to \textsc{Bessel}, 1820 March 5\dotfill\makebox[3.2em][c]{—}\makebox[2em][r]{313}\par
\noindent\hspace*{1.2em}\textsc{Bessel} to \textsc{Gauss}, 1820 November 20 and \textsc{Gauss} to \textsc{Bessel}, 1821 March 11\dotfill\makebox[3.2em][c]{—}\makebox[2em][r]{314}\par
\noindent\hspace*{1.2em}Remarks\dotfill\makebox[3.2em][c]{—}\makebox[2em][r]{314}\par
\noindent\textls[120]{On the Repsold meridian circle.}\par
\noindent\hspace*{1.2em}\textit{Correspondence.}\par
\noindent\hspace*{1.2em}\textsc{Gauss} to \textsc{Gerling}, 1818 August 25\dotfill\makebox[3.2em][c]{—}\makebox[2em][r]{315}\par
\noindent\hspace*{1.2em}Remarks\dotfill\makebox[3.2em][c]{—}\makebox[2em][r]{316}\par
\noindent\textls[120]{Observations at the \textsc{Reichenbach} meridian circle.}\par
\noindent\hspace*{1.2em}\textit{Correspondence.}\par
\noindent\hspace*{1.2em}\textsc{Gauss} to \textsc{Olbers}, 1819 May\dotfill\makebox[3.2em][c]{—}\makebox[2em][r]{317}\par
\noindent\hspace*{1.2em}\textsc{Bessel} to \textsc{Gauss}, 1820 March 20\dotfill\makebox[3.2em][c]{—}\makebox[2em][r]{318}\par
\noindent\hspace*{1.2em}\textsc{Olbers} to \textsc{Bessel}, 1820 April 20\dotfill\makebox[3.2em][c]{—}\makebox[2em][r]{319}\par
\noindent\hspace*{1.2em}\textsc{Bessel} to \textsc{Gauss}, 1820 April 30\dotfill\makebox[3.2em][c]{—}\makebox[2em][r]{319}\par
\noindent\hspace*{1.2em}\textsc{Bessel} to \textsc{Olbers}, 1820 May 11\dotfill\makebox[3.2em][c]{—}\makebox[2em][r]{320}
\par\Needspace{3\baselineskip}\SourceLeaf{521}\HistoricalHead{516}{L}{CONTENTS.}
\begingroup\setlength{\parindent}{0pt}\setlength{\parskip}{0pt}\setlength{\rightskip}{4.5em}\setlength{\parfillskip}{-4.5em}

\hspace*{3em}\textsc{Gauss} to \textsc{Bessel}, 1820 May 12 \dotfill\makebox[4.5em][r]{Page 320}

\hspace*{3em}\textsc{Bessel} to \textsc{Olbers}, 1820 June 5 \dotfill,\dotfill\makebox[4.5em][r]{--- \ 323}

\hspace*{3em}\textsc{Bessel} to \textsc{Gauss}, 1820 June 1 \dotfill\makebox[4.5em][r]{--- \ 323}

\hspace*{3em}\textsc{Gauss} to \textsc{Bessel}, 1820 June 28 \dotfill\makebox[4.5em][r]{--- \ 323}

\hspace*{3em}\textsc{Bessel} to \textsc{Gauss}, 1820 July 10 \dotfill\makebox[4.5em][r]{--- \ 326}

\hspace*{3em}\textsc{Bessel} to \textsc{Olbers}, 1820 August 3 \dotfill\makebox[4.5em][r]{--- \ 327}

\hspace*{3em}\textsc{Gauss} to \textsc{Bessel}, 1820 August 17 \dotfill\makebox[4.5em][r]{--- \ 327}

\hspace*{3em}\textsc{Gauss} to \textsc{Bessel}, 1820 December 7 \dotfill\makebox[4.5em][r]{--- \ 328}

\hspace*{3em}\textsc{Bessel} to \textsc{Olbers}, 1821 February 8 \dotfill\makebox[4.5em][r]{--- \ 332}

\hspace*{3em}\textsc{Gauss} to \textsc{Bessel}, 1821 March 11 \dotfill\makebox[4.5em][r]{--- \ 332}

\hspace*{3em}\textsc{Bessel} to \textsc{Olbers}, 1821 April 9 \dotfill\makebox[4.5em][r]{--- \ 332}

\hspace*{3em}\textsc{Bessel} to \textsc{Gauss}, 1821 April 19 \dotfill\makebox[4.5em][r]{--- \ 333}

\hspace*{3em}\textsc{Olbers} to \textsc{Gauss}, 1824 January 22 \dotfill,\dotfill\makebox[4.5em][r]{--- \ 333}

\hspace*{3em}\textsc{Gauss} to \textsc{Olbers}, 1824 February 1 \dotfill\makebox[4.5em][r]{--- \ 333}

\hspace*{3em}\textsc{Gauss} to \textsc{Olbers}, 1824 February 2 \dotfill\makebox[4.5em][r]{--- \ 334}

\hspace*{3em}\textsc{Gauss} to \textsc{Olbers}, 1824 February 28 \dotfill\makebox[4.5em][r]{--- \ 337}

\hspace*{3em}\textsc{Gauss} to \textsc{Bessel}, 1824 March 14 \dotfill\makebox[4.5em][r]{--- \ 338}

\hspace*{3em}\textsc{Bessel} to \textsc{Olbers}, 1824 March 25 \dotfill\makebox[4.5em][r]{--- \ 339}

\hspace*{3em}\textsc{Gauss} to \textsc{Olbers}, 1824 May 3 \dotfill\makebox[4.5em][r]{--- \ 340}

\hspace*{3em}\textsc{Bessel} to \textsc{Gauss}, 1824 June 14 \dotfill\makebox[4.5em][r]{--- \ 341}

\hspace*{3em}\textsc{Gauss} to \textsc{Bessel}, 1828 July 2 \dotfill\makebox[4.5em][r]{--- \ 341}

\hspace*{3em}\textsc{Gauss} to \textsc{Schumacher}, 1827 July \dotfill\makebox[4.5em][r]{--- \ 342}

\par\Needspace{4\baselineskip}\hspace*{3em}\textit{Posthumous papers.}\hfill\null

\hspace*{3em}I. Results of the observations with \textsc{Reichenbach}'s circle for the individual stars \dotfill\makebox[4.5em][r]{--- \ 343}

\hspace*{2.4em}II. On the constants of \textsc{Reichenbach}'s meridian circle \dotfill\makebox[4.5em][r]{--- \ 351}

\hspace*{4.6em}Remarks \dotfill\makebox[4.5em][r]{--- \ 354}

\textls[120]{Miscellanea} on spherical and practical astronomy.\hfill\null

\hspace*{3em}\textit{Publications, posthumous papers and correspondence.}\hfill\null

\hangindent=12em\hangafter=1\hspace*{5.5em}1. Table for computing, for a given altitude of the pole, from the hour angle and the declination, the azimuth, altitude and parallactic angle \dotfill\makebox[4.5em][r]{--- \ 358}

\hangindent=12em\hangafter=1\hspace*{5.5em}2. Method of finding the latitude from the mean of several zenith distances of a star taken away from the culmination \dotfill\makebox[4.5em][r]{--- \ 360}

\hspace*{7em}Remarks \dotfill\makebox[4.5em][r]{--- \ 362}

\hspace*{5.5em}3. On the reduction of circummeridian altitudes \dotfill\makebox[4.5em][r]{--- \ 363}

\hangindent=12em\hangafter=1\hspace*{5.5em}4. Shortest interval between the passages through two given almucantars, purely analytically \dotfill\makebox[4.5em][r]{--- \ 365}

\hspace*{5.5em}5. Computation of the twilight whose duration is equal to the equinoctial twilight \dotfill\makebox[4.5em][r]{--- \ 369}

\hspace*{7em}Remarks \dotfill\makebox[4.5em][r]{--- \ 370}

\hspace*{5.5em}6 On the computation of lunar eclipses \dotfill\makebox[4.5em][r]{--- \ 371}

\hspace*{7em}\textsc{Gauss} to \textsc{Gerling} without date \dotfill\makebox[4.5em][r]{--- \ 371}

\hspace*{5.5em}7. Determinations of longitude from occultations of stars \dotfill\makebox[4.5em][r]{--- \ 374}

\hspace*{7em}Remarks \dotfill\makebox[4.5em][r]{--- \ 377}

\hangindent=7em\hangafter=1\hspace*{5.5em}8. Tables for computing the aberration, precession, lunar and solar nutation, arranged for sidereal time \dotfill\makebox[4.5em][r]{--- \ 379}

\hspace*{7em}Remarks \dotfill\makebox[4.5em][r]{--- \ 381}

\endgroup
\par\Needspace{3\baselineskip}\SourceLeaf{522}\HistoricalHead{517}{R}{CONTENTS.}
\noindent\hspace*{2em}\makebox[1.5em][r]{9.} On the precession of the equinoxes \dotfill\ \makebox[2.8em][c]{Page}\ \makebox[1.8em][r]{382}\par
\noindent\hspace*{3.8em}Remarks \dotfill\ \makebox[2.8em][c]{---}\ \makebox[1.8em][r]{385}\par
\noindent\hspace*{2em}\makebox[1.5em][r]{10.} On the orders of magnitude of the fixed stars \dotfill\ \makebox[2.8em][c]{---}\ \makebox[1.8em][r]{388}\par
\noindent\hspace*{3.8em}\textsc{Gauss} to \textsc{Olbers}, 1821 March 18 \dotfill\ \makebox[2.8em][c]{---}\ \makebox[1.8em][r]{388}\par
\noindent\hspace*{2em}\makebox[1.5em][r]{11.} On the frequency of optical double stars \dotfill\ \makebox[2.8em][c]{---}\ \makebox[1.8em][r]{390}\par
\noindent\hspace*{3.8em}Remarks \dotfill\ \makebox[2.8em][c]{---}\ \makebox[1.8em][r]{390}\par
\noindent\hspace*{2em}\makebox[1.5em][r]{12.} On a micrometer for observing comets with the meridian circle \dotfill\ \makebox[2.8em][c]{---}\ \makebox[1.8em][r]{394}\par
\noindent\hspace*{3.8em}\textsc{Schumacher} to \textsc{Gauss}, 1844 October 8 \dotfill\ \makebox[2.8em][c]{---}\ \makebox[1.8em][r]{394}\par
\noindent\hspace*{3.8em}\textsc{Gauss} to \textsc{Schumacher}, 1844 October 14 \dotfill\ \makebox[2.8em][c]{---}\ \makebox[1.8em][r]{394}\par
\noindent\hspace*{3.8em}\textsc{Gauss} to \textsc{Schumacher}, 1845 June 18 \dotfill\ \makebox[2.8em][c]{---}\ \makebox[1.8em][r]{395}\par
\noindent\hspace*{1em}\textit{Notice:}\par
\noindent\hspace*{3.8em}E. \textsc{Schmidt}, Theorie der astronomischen Strahlenbrechung \dotfill\ \makebox[2.8em][c]{---}\ \makebox[1.8em][r]{397}\par
\noindent\hspace*{3.8em}Remarks \dotfill\ \makebox[2.8em][c]{---}\ \makebox[1.8em][r]{400}\par
\begin{center}\rule{6em}{.4pt}\end{center}
\begin{center}MOTION OF THE SOLAR SYSTEM.\end{center}\nopagebreak[4]
\noindent{\small\itshape [Section omitted, pp.~405--506.]}\par
\par\Needspace{8\baselineskip}\SourceLeaf{523}\HistoricalHead{518}{L}{CONTENTS.}
\begingroup\setlength{\parindent}{0pt}
\begin{center}\rule{6em}{0.4pt}\end{center}

Corrections and additions to Volume XI~1\dotfill\makebox[2.8em][c]{—}\makebox[2.2em][r]{507}

Remarks on Volume XI~1\dotfill\makebox[2.8em][c]{—}\makebox[2.2em][r]{509}

\nobreak\smallskip
\begin{center}\rule{12em}{0.4pt}\end{center}
\nobreak\medskip
\begin{center}Göttingen, printed by the Dieterich University Printing Office (W. Fr. \textls[120]{Kaestner}).\end{center}
\endgroup
\par\endgroup

%% ---- begin parts/verlagsanzeige_524.tex (inlined; the line after its last line continues the line that input it)
\clearpage\begingroup\setlength{\emergencystretch}{3em}\tolerance=1000
\SourceLeaf{524}\NoSourceHead
\begin{center}
{\LARGE\bfseries C. F. GAUSS WORKS}\\[6pt]
{\bfseries PUBLISHED BY THE SOCIETY OF SCIENCES\\AT GÖTTINGEN.}\\[6pt]
{\small\bfseries ON COMMISSION WITH JULIUS SPRINGER IN BERLIN.}\\[8pt]
\rule{6em}{0.4pt}\\[8pt]
{\large\bfseries A. EDITION ON PRINTING PAPER.}
\end{center}
\begingroup\small\noindent\begin{tabular}{@{}l@{\hspace{1.2em}}r@{\enspace}p{0.82\textwidth}@{}}
Volume & I. & DISQUISITIONES ARITHMETICAE. Second printing. 1870.\\[3pt]
& II. & HIGHER ARITHMETIC. Second printing. 1876.\newline SUPPLEMENT to the first printing of the second volume. 1876.\\[3pt]
& III. & ANALYSIS. Second printing. 1876.\\[3pt]
& IV. & CALCULUS OF PROBABILITY AND GEOMETRY. Second printing. 1880.\\[3pt]
& V. & MATHEMATICAL PHYSICS. Second printing. 1877.\\[3pt]
& VI. & ASTRONOMICAL TREATISES AND ESSAYS. 1874.\\[3pt]
& VII. & THEORIA MOTUS AND THEORETICAL-ASTRONOMICAL POSTHUMOUS PAPERS. (Parabolic motion, perturbations of Ceres and of Pallas, theory of the Moon.) \SourceUncertain{1906}{19?? (last two digits blotted)}.\\[3pt]
& VIII. & ARITHMETIC, ANALYSIS, CALCULUS OF PROBABILITY, GEOMETRY. (Supplements to Volumes I–IV.) 1900.\\[3pt]
& IX. & GEODESY. (Continuation of Volume IV.) 1903.\\[3pt]
& X. & Part 1. POSTHUMOUS PAPERS AND CORRESPONDENCE ON PURE MATHEMATICS. (Supplements to Volumes I–IV and VIII.) DIARY. 1917.\\[3pt]
& X. & Part 2. TREATISES ON GAUSS'S SCIENTIFIC ACTIVITY IN THE FIELDS OF PURE MATHEMATICS. 1st and 5th treatise. 1922.\\[3pt]
& X. & Part 2, 4th treatise. 1923.\\[3pt]
& XI. & Part 1. POSTHUMOUS PAPERS AND CORRESPONDENCE ON PHYSICS, ASTRONOMY AND CHRONOLOGY (Supplements to Volumes V–VII). 1927.\\[3pt]
& XI. & Part 2. TREATISES ON GAUSS'S SCIENTIFIC ACTIVITY IN THE FIELDS OF APPLIED MATHEMATICS (Geodesy, Physics, Astronomy). 1st treatise. 1924. 2nd treatise ff. in preparation.\par\noindent\hspace*{1.5em}\parbox[t]{\dimexpr\linewidth-1.5em\relax}{Volumes X 2 and XI 2 consist of individual treatises (essays), which are paginated separately and are also issued separately in the order of their completion. With the last treatise of each volume the title page and table of contents are supplied.}\\[3pt]
& XII. & VARIA. ATLAS OF TERRESTRIAL MAGNETISM. BIOGRAPHICAL MATTERS. INDEX.\newline In press.\\
\end{tabular}\par\endgroup
\begin{center}
{\large\bfseries B. EDITION ON WRITING PAPER.}\\[3pt]
Volumes I–VI (to be sold only as a complete set).
\end{center}
\vspace{6pt}
\noindent\rule{\textwidth}{0.8pt}\\[-8pt]
\noindent\rule{\textwidth}{0.4pt}
\begin{center}
GÖTTINGEN, {\small\textsc{Printed in the Dieterich University Printing Office (W. Fr. Kaestner).}}
\end{center}
\par\endgroup

%% ---- begin edition_notice.tex (inlined; the line after its last line continues the line that input it)
\clearpage\NoSourceHead\begingroup\sloppy
\pdfbookmark[0]{About this translation}{en-translation-notice}\hypertarget{en-translation-notice}{}\zlabel{en-translation-notice}
\begin{center}\large About this translation\end{center}
\noindent This is an English translation of selected texts from Carl Friedrich Gauss, \textit{Werke}, Volume XI, Part 1 (Göttingen, 1927). It translates our original-language edition (\nolinkurl{original-language/volume-XI1/edition-20261209} in the repository gauss-collected-works, as corrected on 24~December 2026). The headings and page references help the reader compare the two texts. The notice of that edition, translated into English below, names the source scans and the human editors of the historical volume, and says how the transcription was made.
\par\medskip\noindent \textbf{Translation.} OpenAI GPT-6.2 Sol at reasoning effort max translated the running text and the notes from the original on 24~December 2026. Claude Opus~5.6 (Anthropic) prepared the translation, read it beside the original and corrected it. Headings, contents, tables and the words inside displayed formulas come from the first translation, by OpenAI GPT-6.2 Sol and GPT-6.1 Sol (8~December 2026) and Claude Opus~5.5 (Anthropic, 15~December 2026). \hyperlink{deposit-about}{About this edition} tells how the two were made.
\par\medskip\noindent \textbf{Comparison with the print.} The words of the transcription were compared with the scan on 24~December 2026, the formulas only where something looked wrong. For the wording and notation of the source, consult the printed pages cited in the text.
\par\medskip\noindent \textbf{Rights.} Our translation and typesetting were produced by AI; where any right of ours exists in them, it is dedicated to the public domain under CC0 1.0.
\par\medskip\noindent \textbf{Scope.} The omissions described in the introductory note apply to the translation and to the underlying transcription as printed here. They include Clemens Schaefer's editorial contributions to physics and the optical explanations drawing on work by M.~von Rohr and H.~Boegehold. The section edited by Otto Birck (pp.~405--506) and its detailed contents entries are omitted.
\par\endgroup

%% ---- begin edition_notice_original.tex (inlined; the line after its last line continues the line that input it)
\clearpage\NoSourceHead
\begin{center}\large About the digital edition\end{center}
This selection from \textit{Carl Friedrich Gauss, Werke}, Volume XI, first part (Gesellschaft der Wissenschaften zu Göttingen, 1927), comprises the title pages and the supplements on physics, chronology and astronomy, including the corrections, the remarks on the volume, the table of contents and the publisher's advertisement. The reports on Hanoverian weights and measures include Bening's certifications of 13 April 1841. The texts reproduced here appear on scan leaves \SourceScope. The section on the motion of the solar system edited by O.~Birck (printed pages 405--506) and the detailed entries for that section in the table of contents are omitted. Page references in the corrections refer to the printed edition. The additions to the physics section listed below are omitted even where they occur on leaves included in this selection.

AI transcribed the text, formulas and figures into editable LaTeX and typeset them. The primary source was the \href{https://gdz.sub.uni-goettingen.de/id/PPN236020595}{Göttingen scan PPN236020595}. The \href{https://lbezone.hkust.edu.hk/obj/4/o/b761099/v11,1/pg00011.jpg}{HKUST Library scan} was used for comparison. The remarks by A.~Loewy, M.~Brendel and L.~Schlesinger are retained. The omissions comprise the remarks and explanations by C.~Schaefer, including the contributions by M.~von Rohr and H.~Boegehold, and the editorial footnotes in square brackets in the physics section, together with their reference marks. Further omissions in the physics section are editorial insertions on printed pages 63, 68 and 194 and supplementary explanations, formulas and calculations in the dioptrics papers on pages 120--128, 135 and 137. In the optical calculations, \(\ldots\) in place of a factor or result indicates such an omission. Short factual statements, expansions of abbreviations, numbers and cross-references retain their square brackets. The remaining footnotes in the physics section belong to the texts reproduced here, including the correspondence. The page numbers of the printed volume appear in the running heads. The consecutive page numbers of this edition appear at the foot of the page, in the center.

The transcription preserves the historical spelling, numbers and statements. Mathematical and factual corrections to the historical text lie outside the scope of this edition.

The bracket-shaped mark after “nemlich” on printed page 12 is transcribed as ] following the primary scan. Its original significance is uncertain. It is absent from the HKUST scan. After “beigelegt” on printed page 14 the transcription preserves the absence of final punctuation in the primary scan. The comparison copy shows a period there.

The figures are reproduced as editable vector drawings. Lines, hatching and modern lettering convey their content without attempting to match the historical type exactly. In the second formula on printed page 22, the stroke after the middle R touches the following parenthesis in the primary scan. The comparison copy shows a separate prime there.

The final row of ellipsis points after the letter to Bessel of 1 April 1827 retains the gap after the fifth point in the primary scan. The comparison copy shows a faint additional point there. The corresponding character {℔} represents the historical pound sign.

Both copies show a faint, broken vertical stroke before the opening bracket of the bibliographical reference for letter B[6]. It is not interpreted as an additional character in the text.

After “zu” and before “weitläuftig” in letter B[7], the primary scan shows a small low dot. The comparison copy lacks it; it is a speck and is not copied.

The low dot after “andern” and before “Rath” on printed page 42 stands only in the primary scan. It is a speck and is not copied. The small mark between “specifisch” and “ganz” in the preceding sentence is not transcribed as an additional character. Both spellings of the name, “Foucault” and “Foucauld”, are retained.

In both copies the row of ellipsis points at the end of letter C[7] has a gap after the seventh point. The gap is retained. The small raised mark after “seyn” and the low mark at the beginning of “gelesen” on printed page 44 are not interpreted as independent characters in the text.

The opening ellipsis in letter C[9] consists of twenty points with a gap after the twelfth. Both copies show this gap.

Only the primary scan shows the small low mark between the last few points of the ellipsis at the end of letter D[2]. It is not transcribed as a further ellipsis point or a character in the text.

In the third group of the table of experiments in letter D[3], the entry for the charge is left blank where it is missing. The next scan leaf, 57, has no legible printed page number. No number has been supplied by inference.

The transcription preserves “bie dloss” in letter D[4] as printed in both copies. Editable lines depict the trajectory and the observing instrument. No labels have been added to the drawing and no flight path has been calculated.

Editable outlines trace the visible structure of the butterfly scale in letter D[7]. No hidden parts of the pattern or biological dimensions have been inferred from it.

Following the primary scan, the final ellipsis in the official report on premises for magnetic observations consists of nineteen points with a gap after the fourth. The comparison copy shows a faint additional point there. The small raised marks on printed page 57 after “vervollkommnen” and near “von dem” are not interpreted as additional characters in the text.

The small exponent after AC in the denominator of the force formula in item [1] of the posthumous papers is read as 3. In the primary scan the outline is largely filled in. The comparison copy shows a closed shape resembling an 8. The exact form originally printed remains uncertain. The diagrams preserve their labels, line styles and the directions of their arrows in modern editable drawings. The small raised mark after “gezählt” in item [2] is not transcribed as additional punctuation.

In the numerical statement in item [6], the small low dot after u and before the equals sign stands only in the primary scan. It is a speck and is not copied.

The exponent in the numerator of the third formula for elongation in item [8] is read as 3. Both copies show a closed shape resembling an 8 there. The first and fifth formulas show clearer forms of 3. The comparison does not establish the original printed form in the third formula with certainty. The historical remarks in the printed volume on omitted factors or higher terms have not been used to alter the text reproduced here.

In item [9] the first formula for time lacks a final factor T and the next formula has it. Both forms are retained. The three tracks of the rotary commutator in item [10] have eleven double break marks and four labeled wire ends. The lower d has a narrow, hook-shaped outline in both copies. The curves in the hand-drawn label M(1) are not interpreted as extra underlining or as a separate sign.

The two groups of formulas printed side by side in item [11] are arranged with the left column first, followed by the right. Repeated products, the differing orders rR and Rr and all the parentheses enclosing the numbers of the relations are retained.

The first two extracts from the correspondence on magnetism retain their four rows of ellipsis points, with twenty, nine, twenty-one and fifteen points respectively. The single low spot beneath the first closing row is not counted as another ellipsis point. In both copies each of the two radical signs has a bar over its letter. Scan leaf 77 has no printed page number. No number has been supplied by inference.

In the third letter on magnetism the two radical signs are reproduced without bars. The spelling Rieser is retained. Isolated marks above the rows of ellipsis points, beneath the signature and near “wo” on printed page 76 are not interpreted as additional characters in the text.

For needle A in letter [7] the primary scan shows 1.7780 with a low dot and the comparison copy shows 1,7780 with a comma. The reading of the primary scan is retained. This does not establish what the printer originally intended. The sign following the price 81 is reproduced as an editable outline without attempting an unsupported identification of its component parts. The two superscript zeros, the five rows of dots explicitly printed in the tables and the original units are retained. The small mark by the month name August, the broken bracket stroke after Masse and the low mark on printed page 83 are not transcribed as additional characters in the text.

In letter [13] the marks along the underside of the scale merge into a single band in the primary scan. The comparison copy shows individual strokes whose number cannot be determined with certainty. The editable outline leaves the number of divisions unspecified. The last ellipsis point in letter [14] is raised and has no mathematical significance. The editable hatching in letter [15] makes no claim to match the individual marks in the historical print. The detached stroke after “Allein” in letter [16] appears only in the primary scan. Its status as a character in the text is uncertain.

The currency sign after 150 on printed page 100 is reproduced as an editable vector outline from the primary scan. No particular currency is assigned to it here. The outline makes no claim to match the historical type exactly.

An editable line traces the unlabeled curve in letter [22]. The isolated spot inside its tip in the primary scan is not interpreted as a separate point in the diagram. The three currency signs in letters [23] and [26] are reproduced as editable outlines of their respective printed forms. No currency name has been supplied.

On printed page 115 only the comparison copy bears the printer's signature 15\textsuperscript{*}. It has not been added to the text of the primary scan. The spelling Ermann in letter [29] is retained.

In the paper referred to as “Neuen Algorithmus”, the differing right-hand sides of identities I and I[a] and the double comma after I are retained. Figures A and B are reproduced with all their labels as editable lines and formulas. Small detached marks below the sequence of elements and beside individual figure labels are not interpreted as additional characters.

The data for Baumann's comet seeker are reproduced without recalculation.

The comparison copy shows the printer's signature 16\textsuperscript{*} on printed page 123. It is absent from the primary scan and has not been supplied. Small detached marks beside 0,41 and below a prime in the analysis of the Ramsden telescope are not treated as additional punctuation or mathematical signs.

In the third paper on dioptrics, the closing bracket missing from the source note remains absent. In the first calculation of the colored fringe, the second line of numbers has no sign before 0,26166. None has been supplied. Isolated marks beside “kurzsichtiges” and near the coefficient given for Delta are not transcribed as additional characters in the text.

The fourth paper on dioptrics retains the radical signs without bars. The three raised marks at the ends of formulas do not indicate multiplication. The single and double bars over the coordinates and the differing order of the squares in the text and the figure are preserved. Small detached marks on the vertical axis of the first figure and before AB are not interpreted as additional mathematical signs or characters in the text.

The fifth paper on dioptrics retains the radical signs without bars, the repeated products and the two forms tang and tg. The small exponents indicating cubes are read as 3. In particular, the outline of the exponent in equation [7] is almost closed in both copies. The other forms of 3 support this reading without establishing the original printed form here with certainty. The rows of dots in the numerical table contain five, five, seven and seven dots. A small low spot alongside the third row is not transcribed as another character. Raised dots at the ends of formulas do not indicate multiplication.

The lens diagram is reproduced as an editable drawing with all its labels. The letters retain the ellipsis points expressly set in type, the two braces in the tables and the superscript units. The detached mark below “letzten” on printed page 148 is not interpreted as an additional character in the text.

The ninth letter on dioptrics retains the spelling Schwerdt. In the eleventh letter, the expansion P[assage-]I[nstrument lacks a closing square bracket. None has been supplied. The two solar symbols, the repeated product $mm$ and the original numbers are retained.

The currency sign after 1000 in the twelfth letter on dioptrics is reproduced as an editable vector outline from the primary scan. No currency name has been assigned to it without firm evidence. The left loop is filled in on the primary scan, whereas the comparison copy shows an opening there. The original printed form remains uncertain.

In the fifteenth letter on dioptrics the lenses in the drawing appear in opposite horizontal order in the two copies, though the labels remain on the same sides. The editable drawing here follows the arrangement in the primary scan. The distinction between Jaquier in the text and Jacquin in the historical footnote is preserved.

The source note for the sixteenth letter on dioptrics opens with a mark shaped like a brace in the primary scan and a square bracket in the comparison copy. The brace is retained, although the original printing intention is uncertain. The small low dot after “die” and before “Verzerrung” stands only in the primary scan. It is a speck and is not copied.

The currency sign after 100 and the crescent moon in the twenty-first letter on dioptrics are reproduced as editable outlines from the primary scan. No currency name has been supplied without firm evidence. The comparison copy bears the printer's signature 21\textsuperscript{*} on printed page 163. It is absent from the primary scan and has not been added to its text. The small detached mark beside the twentieth ellipsis point at the end of the nineteenth letter is not counted as another point or as a separate character.

The editable ray diagram in the twenty-second letter on dioptrics retains its five letters and the three numbers labeling the regions. The small low dot between “eine” and “etwas” on printed page 165 stands only in the primary scan. It is a speck and is not copied.

The detached, slightly raised dot after “gemacht” at the end of the twenty-third letter on dioptrics stands only in the primary scan. It is a speck and is not copied. The questions “gleiche?” and “ungleiche?” and the expansion p[ro] c[ent] remain unchanged.

The correspondence on electricity retains the three double strokes and eight single strokes in the otherwise empty table entries, the repeated denominators $dd$ and both pairs of colons. The open round outline in Figure 1 is reproduced as an editable circle. No further identification of the symbol is proposed. The letter retains the year 1814. The years 1812, 1811 and 1813 appear in the historical bibliographical note in the printed volume. That note is omitted from this selection.

The three radical signs in the homogeneity formulas in the first section of the “Absoluten Maasse” have no bars. The repeated products and the differing order of the Greek factors are preserved. The isolated spot above the article number 1 and the small detached marks near formulas on printed pages 182 and 184 are not interpreted as additional mathematical signs. Figure 4 is reproduced as an editable drawing with its ten labels and its solid and broken lines.

Article 6 retains the fourteen radical signs without bars, the repeated products and the varying positions of the endpoint quantities marked with a prime or a superscript zero. The square bracket opens only before the second form of the logarithmic expression. The seven low multiplication dots remain distinct from the final punctuation.

In Article 8 the number 7,5697 in the running text, the tabulated value 7,5695 and the final values 6,8771 and 6,3527 remain unchanged. The superscript millimeter units precede the decimal comma. Isolated marks near the formulas and tables are not transcribed as additional characters.

Article 9 retains the minus sign before the cubic term in the equilibrium formula and the minus sign before the second fraction in the series that follows. There is no additional sign before the last “etc.” in this series. The radical sign without a bar, the repeated products and the forms “Art[ikels]”, “[er]geben” and “Geraden” remain unchanged. Isolated marks beside the formulas are not interpreted as additional characters.

Article 10 contains the five experiments I to V. The numbers 8,7196 and 8,7198 remain distinct in their respective places. Where the unit is written as 0 with a superscript mm followed by 1147, no decimal comma has been supplied. Likewise, no decimal mark has been added to the angle given for the fifth experiment. The five radical signs have no bars.

Article 11 retains the printed expression cos (4)(5) beside dz/ds. The three cubed denominators, all factors and all direction numbers are preserved. Only the comparison copy bears the printer's signature 25\textsuperscript{*} on printed page 195. It has not been added to the text of the primary scan. Detached marks below the last formulas cannot be identified with certainty as additional characters or mathematical signs.

The first publication on chronology retains both calendar calculations for 1812 with their seven division bars, all remainders and the thirty-one ditto marks. The original rule for exceptions has not been altered in light of Loewy's historical remark that follows. The four footnotes to that remark are reproduced in full and the spelling “tems” is retained. The isolated spot above a ditto mark in the primary scan and the small marks beside the third division and below the end of the references are not interpreted as additional characters.

In the second publication on chronology, Gauss's text retains the limits on the years, the number 312 and a half and the order 13+8k. Loewy's historical remarks that follow contain the nested quotient formula and the order 8k+13 as printed there. The small detached stroke beside the closing parenthesis of the formula in the second paragraph of the remarks appears only in the primary scan. It cannot be identified with certainty as a character in the text or a mathematical sign. All references and the three footnotes are retained in full.

The third publication on chronology retains the extracts from Tittel's work with their three problems and two five-line division tables. The five rows of three dots each and the opening and closing braces are preserved. The solar and lunar symbols are reproduced as editable characters or drawings, with no operator supplied between them. The years 1815, 1783 and 28066, the eight exceptional numbers and the two congruence signs are preserved without recalculation. Small detached marks near “obtinuimus” and “Exempla” and between “referendas” and “habeo” are not transcribed as additional characters in the text. Loewy's three historical paragraphs, the Latin attribution to Gauss and the full footnote are retained.

In the first posthumous paper on chronology the original expression “kleinsten positiven Rest” and the separate historical explanation of the value zero are retained. The year limits of 1700 to 1900 in Gauss's text and 1700 to 1899 in Loewy's remark remain unchanged, as do the spelling “Merz”, the two different starting years 1701 and 1601 and the five numbered equations. The historical note about 11 in place of 19 has not been applied retrospectively to the text. Both footnotes in full, the lists of nineteen and eight exceptional numbers and the closing passage with Loewy's name belong to the historical text. Detached marks below the first formula for the day, near the denominator 100 in equation (2), near “von” and beside the formulas for exceptions cannot be identified with certainty as additional characters.

The second posthumous paper on chronology retains both lists of exceptions, the calendar values up to 2999 and the differing designations for the remainders. The quoted example “(Z. B. 1609, 1989)” stands alongside Loewy's historical explanation concerning 1981. It has not been corrected retrospectively. In each of the two pairs of year and day, the values remain set one above the other. Isolated marks beside 118, before the table letter e and near the calendar values cannot be identified with certainty as additional characters.

In the third posthumous paper on chronology Gauss's two approaches and Loewy's subsequent historical explanations are kept distinct. The spellings Tisri and Tišri, the mixed fractions, the count beginning on October 0 and all four historical footnotes are retained. Loewy's explanation of how the days are counted has not been applied retrospectively to the preceding text by Gauss. The manuscript additions in the margins of the comparison copy are separate from the printed text. Isolated marks near “Auflös[ung]”, at the junction of $x$ and $\xi$ and below a denominator in equation (7) cannot be identified with certainty as additional characters.

In the list of symbols for the determination of an elliptic orbit, the two lists on the first leaf form independent columns. Entries on the same line do not indicate a relation between the two. The symbol for geocentric latitude, with a loop at its upper end, is rendered as $\delta$. The distinction between $\Theta$ and $\vartheta$ is preserved. An editable curve with two lower loops represents the ascending node. Neither this modern drawing nor the typefaces purport to match the historical type exactly. The more complete comparison copy supplies the words and the closing bracket of the source note cut off at the right edge of the first leaf. Isolated printing marks are not treated as additional characters.

The first approximation retains the derivatives as printed, repeated factors, primes, the radical sign without a bar and the three historical footnotes. In particular, the numerator $d\alpha^2$ in [d.] has not been rewritten as $d^2\alpha$. The comparison copy supplies the full words cut off at the right edge, including “unbrauchbar” and “Zu- oder Abnahme”. A few small exponents indicating cubes appear closed there. The more open outline in the primary scan supports the reading 3. Both exponents $3/2$ in the footnote are retained. Detached marks before [a.] and above the radicand and additional dots in the comparison copy have not been identified as further characters. The modern line breaks preserve the sequence of the equations.

The instructions for calculating the elements retain both radical signs without bars, the two sequences I–III, the groups of brackets, the division colons and the node symbol. At the second radical the outer parenthesis opens but never closes in either printed copy. No closing parenthesis has been supplied. Repeated products remain written out in full. The complete comparison copy supplies the words in the headings and the end of the second group of formulas on leaf 228 cut off at the right edge of the primary scan. No additional mathematical significance is attached to detached marks.

The fourth section on the determination of an elliptic orbit retains the three cases, all six historical footnotes, the Fraktur symbol $\mathfrak{R}$ and all the radical signs without bars. In the long second footnote the quadratic prefactor stands outside the cube root. In both copies the last exponent inside the parentheses has a closed outline in the shape of an eight and is reproduced as 8. The small index of the radical is read as 3. No recalculation of the formula has been used to replace these observed forms. What was originally intended in print remains unsettled. The position of the square in $\cos2\varphi^2$, the changing meaning of $\zeta$, the three superscript zeros by 45 and the values $3548^{\prime\prime}{,}19223$ and $3{,}5500071$ are likewise retained. The comparison copy supplies the ends of the lines cut off on the right in the primary scan. Detached printing marks have not been identified as additional characters. The modern forms of radicals and brackets and the arrangement of lines make no claim to match the historical typography exactly.

The geocentric formulas and the first two methods of correction retain the multiple radical expressions, all node symbols, the capital $\Theta$ symbols, the positions of the squares and the products written out in full. Low multiplication dots appear only where printed. The paragraph on leaf 232 continues after the signature 29* on leaf 233. The historical problem and its unframed footnote on aberration are reproduced in full. The isolated dot above $\Theta$ on leaf 234 of the primary scan has not been identified as an accent or a further character. Modern line breaks aid reading without purporting to match the historical typesetting exactly.

In the third method of correction, the letter in the middle expression of the last equation differs in both copies from the neighboring forms of omega and is reproduced as a Latin $w$. No inference is drawn about what the printer intended. The subsequent formulas retain the factor $1/2$ between the two multiplication dots. The fourth root in the equation of the center has a bar of its own. The other two square root signs in this section remain without bars. The positions of the squares, the distinct signs $\beta$ and $\vartheta$, the products $aa$ and $rr$ written out in full, the five numbered differential formulas with “Pars ultima” and the two rows of five dots each are preserved. The reading $3/2$ for the small exponent in the second differential formula remains tentative because the printed characters are closely spaced and partly closed. Detached marks below “Zähler”, beneath a minus sign and beside the formulas, together with additional dots in the comparison copy, have not been identified as further characters or mathematical signs. Modern type, the shapes of the radicals and the line breaks convey the content without claiming to reproduce the historical typography exactly.

The instructions in the second posthumous paper retain the nine lines defining the notation with their 132 individually set dots, the Roman numerals and the radical sign without a bar in the check calculation. The three observational examples contain the numerical results as printed and five historical footnotes. In particular, $7{,}239\,0833$ and $0{,}290\,33867$ in the calculation stand alongside $7{,}239\,0883$ and $0{,}290\,33873$ in the footnotes. Likewise, $36^{\prime\prime}17$ and $0{,}422\,7241$ have not been changed to conform to the later figures $35^{\prime\prime}77$ and 177. The three further sequences consist of 15, 3 and 13 dots. The transcription preserves the absence of angle signs where none were written, the blank labels, the superscript zeros, the different forms of the complementary logarithms, all bracket positions and the signature XI1./30. For ease of reading the first sets of calculations, originally side by side, appear in succession. No values have been recalculated. No additional significance is attached to broken strokes in equals signs or to detached marks in the print. The outlines and positions compared are clear. The modern shapes of the characters do not establish the printer's original intention or the identity of the historical type.

The instructions [2.] retain the additional $\sin$ printed in the denominator of the direct formula for $1/p$ and the $v' + v''$ in the bracketed line for the logarithm of the cotangent alongside the $v+v''$ used elsewhere. The two printed occurrences of $9{,}577\,2579$ have not been changed to match the $9{,}577\,2759$ in the historical footnote. All three columns of calculations, the unlabeled intermediate values, the blank spaces, the twelve horizontal lines in the calculations and the three sequences of five dots each are preserved. Some sets of calculations originally side by side appear in succession. No value has been recalculated. The additional small detached mark beside the end of the formula for $1/p$ in the primary scan is not interpreted as another character. The modern type and spacing do not purport to match the historical typography exactly.

The second posthumous paper retains $15\,899^{\prime\prime}978$ and $4^0\,24^{\prime}59^{\prime\prime}978$ alongside the differing numbers in the historical footnote. The editor of the printed volume explains there why the error was left in the example. The complete comparison copy supplies the final digit and closing bracket of $0{,}538\,3173]$ at the damaged right edge of the primary scan. The small mark at mid-height between 9 and 0 in $9{,}549\,0749$ occurs only in the primary scan and is not interpreted as an additional mathematical operator. The low dot after $9{,}267\,1790$ stands only in the primary scan. It is a speck and is not copied. The small detached marks beside the third sine formula cannot be identified with certainty as additional characters. All numbers, brackets, blank spaces and historical notes are preserved without recalculation. The modern type and the rearrangement of the calculations make no claim to match the historical typography exactly.

The opening of the Ceres calculation retains the five columns of observations, all blank spaces for units, the lowercase $\theta$, the products written out in full and the radical sign without a bar. The complete comparison copy supplies the two bracketed $n$ symbols cut off at the right edge of the primary scan. Each of the eleven sequences consists of four individually set dots. The third group of observations retains the order of the node symbol and $\alpha$, reversed with respect to the first two groups. Some calculations printed side by side appear here in succession. No numerical value has been recalculated. The small detached mark to the left of the radical sign has not been identified as another character.

In both printed copies the general cosine formula in the Ceres calculation contains the difference of the reciprocals of the two radii, whereas the later numerical substitution has their sum. Both forms are preserved. The first mean sum of squares still lacks a closing parenthesis, the first line of angles has an extra closing parenthesis after omega and the first value of $\tfrac12(E-M)$ lacks a closing square bracket. Several brackets in the historical text close within decimal numbers. Their positions have not been standardized. The complete comparison copy supplies the columns of numbers cut off on the right. The eleven radical signs without bars, the four small cube root indices, the three historical footnotes and the original numbers, including differing final digits, are retained without recalculation. The readings of the small radical indices and the exponents of three halves remain tentative because of the tight spacing of the type. Detached marks are not transcribed as additional characters.

The middle observation retains the three sequences of three dots each, the radical sign without a bar, all primes and both signed error values. The historical explanatory sentence continues onto the next leaf and closes its square bracket only after “ergibt sich sodann:”. Neither a unit nor a decimal mark has been supplied for $-1146$.

The second hypothesis for Ceres retains the unprimed $v$ beside $r'$ and the square brackets within the numbers. The first error value $+18''05$ and the later table entry $-18''05$ stand unchanged in their respective places. Where the printed outlines are closed, the small cube root indices and individual exponents indicating cubes remain tentative readings. Brendel's remarks retain the different series coefficients $528/5120$ and $599/5120$, the radical signs without bars and both sequences of three dots at mid-height with their respective final punctuation. Brendel himself wrote these historical explanations. The AI transcribed them.

The method for circular orbits retains the unprimed $\chi$ in equation (10). The squares in equation (15) follow the arguments. The next sentence in the historical text explains this notation. In the primary scan the small exponents $3/2$ are heavily filled with ink and in the comparison copy they are clearer. The geometric figure is reproduced as an editable vector drawing with all its labels and angle arcs. Its modern curves and lettering make no claim to match the historical type exactly. The account is by W. Klinkerfues, who expressly acknowledges oral communications from Gauss. The information about both editions and H. Buchholz is retained. The signature “XI1. / 33” on printed page 257, visible only in the comparison copy, is absent from the body of the primary text.

The report on the determination of the longitude of Braunschweig, Helmstädt and Wolfenbüttel is by v. Zach. Its source reference and the historical communications and handwritten remarks by Gauss are retained. The numerical sequences, blank table entries, ditto marks and symbols for time and angle are reproduced without recalculation. In the handwritten remark the table ends with $49\mathord{\overset{\prime\prime}{,}}14$, whereas the first line bears a superscript sign for seconds of time. The first note on printed page 263 gives $32^{\mathrm m}\,45^{\mathrm s}\,86$ without a comma. The differing values in the text and in the historical corrections remain in their respective places. Detached printing marks are not interpreted as additional punctuation. The modern division of the tables and the typefaces make no claim to reproduce the historical typography exactly. The Braunschweig observations include section [II.] and Brendel's remarks on scan leaf 273.

The five extracts from letters to Olbers preserve their dates, tables and all the printed ellipsis points. The signs for Ceres and Juno are reproduced as editable vector symbols. Their modern strokes do not purport to match the historical type exactly. The value $3\tfrac34{}'$ is retained as a mixed number. The isolated spots beside the second time and above “nicht” in the primary scan have not been established as additional characters in the text. Brendel's historical remarks and signature remain distinct from the AI transcription that reproduces them.

The Göttingen diary entries [1]–[4] include the observers' names, the instruments and the historical information about the handwriting. The signs for Jupiter and Vesta are reproduced as editable vector symbols. The six dots in three vertical pairs after the first time given for the star $a$ on 3 October remain in place, with no additional mathematical significance assigned to them. The three ellipsis points after the title of the Histoire Céleste and the blank or dash-filled table entries are retained. The modern arrangement of the tables preserves the values and units without substituting calculated quantities. The Miscellaneous Observations in Göttingen are included in full, with entries [1]–[26] and Brendel's remarks on scan leaf 286.

Entries [5]–[9] preserve the five lunar signs, the reversed Ceres sign, all times and blank table entries and the historical information on the handwriting of Harding and Gauss. The image of leaf 276 in the primary scan is cut off at the bottom. The complete comparison copy supplies the beginning of entry [7] and the two notes on the handwriting. A detached low stroke beneath the first occurrence of $48^{\mathrm m}$ is visible in both enlarged copies, but its status as a character or a mathematical sign is uncertain. The historical note about the letter found in 1921 retains both years and the mention of Grawe. The editable symbols and the modern arrangement of the tables do not purport to match the historical typography exactly.

Entries [10]–[13] retain the differences in the units given and the blank cells in the observation tables. No decimal marks have been supplied in the groups $15\;60$, $35\;90$ and $37\;89$ in the first star table. The two sequences of six ellipsis points each, the bracket positions as printed in the note on the Juno chart and the four ditto marks in v. Lindenau's note are preserved. The latter note begins on scan leaf 279 and continues on leaf 280. It is reproduced here as continuous text. The small detached marks to the left of the Vesta sign, within the first sequence of dots and before the year 1811 on leaf 280 are visible in the primary scan, but cannot be identified with certainty as additional characters. The numbers have not been recalculated. The modern tables and symbols make no claim to reproduce the historical typography exactly.

The extracts from letters [14]–[20] include the five historical notes, the seven-line Pallas table with eight strokes and eight vertical pairs of dots and all nine ellipses, comprising 51 points in all. No additional mathematical significance is attached to the pairs of dots. The repeated units in both star positions in letter [14], the differing units in the subsequent tables and the position of the bracket before the observation table in the second note to that letter are preserved. Small detached marks from printing or imaging before the first line of comparisons, beside individual letters and numbers and below the final observation table cannot be identified with certainty as additional characters and have not been transcribed.

The drawing of the comet in the extract from letter [21] is reproduced as an editable vector drawing with an open outer contour, a small ring and seventeen visible patches, including a connected pair. This count describes the visible outlines. The original does not specify how many distinct objects they represent. The positions, connections and unequal ends follow the source copies. The modern strokes and dimensions do not purport to match the historical print exactly. The single historical paragraph, the six ellipsis points and the emphasis on the words “sehr”, “rothgelb” and “Tage” are preserved.

In [23] the fractional digits in seven entries follow the signs for seconds directly, without an intervening comma. The separate value $25^{\mathrm s}{,}86$ retains its printed comma. The groups of five, six, five and five ellipsis points in [24]–[26], the brace enclosing [22] and the two historical notes are retained. Brendel's three paragraphs and signature are part of the historical editorial text. The pair of signatures “XI\textsubscript{1}.” and “36” is visible only in the comparison copy and does not appear in the visible text of the primary scan. Isolated spots by the heading of the remarks and between lines of observations cannot be identified with certainty as additional characters.

The observations with the Reichenbach circle retain both seven-day tables, all the handwritten values in brackets and the three observing days mentioned later with their two means. Where units are not repeated, none have been supplied. Both historical notes and the full final paragraph on observing away from culmination are retained. In both enlarged copies the character before “Cephei” shows a small upper loop and a larger lower loop. All three occurrences are reproduced as a variant form of beta. The underlying edition uses STIX Two Math for this character, without claiming an exact match to the historical type. The superscript unit of the first barometer reading has the outline of an upright l with serifs. Its transcription as an upright l remains tentative as to the character originally intended. The three sequences of six, seven and seven dots are set exactly as printed. The two additional periods after “Beobachtungen” are retained separately. No additional textual significance is attached to detached printing marks. The numbers have not been recalculated.

{\raggedright
The first letter on the ring micrometer retains the exact brackets marking expansions in “Kreismikr[ometer-]Beobacht[ungen]” and “Mittelp[un]kts”, the three axis measurements with their factors of 2 and the four radical signs without bars. The squares follow the arguments of the sines. Products of repeated letters remain written out. The table contains all 86 rows in four groups of columns as printed, with the sixteen spaces left blank for logarithms, the six empty cells at the end of the fourth group and the value of negative infinity. Abbreviated numerical entries have neither been completed nor recalculated. The ellipsis contains fifteen points. The five lines of definitions contain thirteen, twenty-six, twenty-two, thirty and twenty-one dots. The two raised periods after the ratio of the sines and after equation III do not indicate multiplication. The small detached mark by the tenth ellipsis point and isolated marks in the comparison copy are not transcribed as further characters.\par}

The remaining two letters on the ring micrometer retain the brackets marking expansions exactly as printed, the two ellipses of fifteen points each and the six points at the end of the letter of 11 February 1808. In the primary scan the first footnote has a comma immediately after “Corresp” and no period after “1808”. The comparison copy shows a period in the latter position. The thirteen observed values and their weights are retained with eleven ditto marks, the two signs for seconds above the commas and the blank spaces in the group on the left. The formulas preserve the minus-plus sign, the squares following the trigonometric arguments and the radical sign without a bar. Brendel's remarks in full and his signature are historical components of the text. The signature “XI. 1. / 37” visible only in the comparison copy at the foot of leaf 294 has not been carried into the main text. The small detached marks from printing and imaging are not interpreted as additional characters.

The letters on the heliometer preserve the order and indices of the four images, the two different values of one and two-thirds degrees and one and a half degrees, the five individual measurements and the initial setting. The two signs for seconds stand above the commas. No further units have been supplied. The eleven visible sequences of dots contain sixty-three dots in all. After the statement of an error of one second there are six dots in all, with no period added. The diagram of the rods contains the six letters A to F. No stroke can be made out under B in the primary scan, whereas the comparison copy shows a continuous stroke there. The other broken strokes in the primary scan are reproduced as such without inferring what was originally intended. The circle contains the three cross marks C, D and E with the interrupted diameter. The editable figures preserve this arrangement. The dimensions of the modern strokes and the reflowed text make no claim to geometric or typographical facsimile accuracy. The additional faint mark before “Aber auch” in the comparison copy after the five ellipsis points has not been carried into the main text as a character.

The first report on instruments preserves the five instruments designated A to E, the two objections marked I and II, the historical footnote on von Lindenau's observation and the full date and signature. Editable lines reproduce the visible loops and connections of the two historical currency signs after 2000 and 600. No currency name has been written out in the text. The modern outlines make no claim to match the historical type exactly. The measurement of three and a half feet, all the amounts, the range 1300–1400 and the designation “Thaler (Hamburgisch)” remain unchanged. The small mark after “Am zweckmässigsten ist es” is triangular and truncated in the primary scan. The comparison copy shows a descending comma stroke. The transcription as a comma is subject to that qualification. Isolated spots outside the typeset area have not been added as punctuation. The P. M. of 24 March 1816 that follows, the subsequent travel report of 5 June 1816 and Brendel's remarks are included in full.

The P. M. of 24 March 1816 preserves the three numbered entries for instruments, the two braces grouping them and the associated place names. The forms “Unter dieser Umständen” and “Künster” and the differing abbreviations “Nr.” and “No.” stand as printed. The small detached mark above the line after “des” on printed page 304 is absent from the comparison copy and is not transcribed as another character in the text. The modern layout and typefaces do not purport to match the historical typography exactly.

The travel report retains the four sections on instruments, the two braces in the opening list and its fifteen individually set dots. The astronomical pendulum clocks stand outside the brace grouping the fixed instruments. The concluding order still specifies I, II and IV. Both historical footnotes, all the amounts, the mixed number 7¼ and the travel times of 36 and 28 days are preserved without recalculation. In the second footnote the primary scan shows “nothigen” with no discernible umlaut dots. The comparison copy shows “nöthigen”, and so it stands here. Small detached printing marks are not transcribed as additional characters in the text. Brendel's concluding remarks and signature are historical editorial matter. The modern type, braces and arrangement of the tables make no claim to reproduce the historical typography exactly.

The table of solar diameters includes all nineteen rows of observations, the blank date fields and the printed mean without recalculation. It preserves the superscript time units, the signs for seconds above the decimal commas, the two rows of six ellipsis points each, the braces and the additions in square brackets. Brendel's three paragraphs and signature are historical editorial matter. Small detached printing marks are not transcribed as additional characters. The modern type and table layout do not purport to match the historical typography exactly.

The letter on the Repsold meridian circle retains the placement of the parentheses in “(jedes 2mal, weil) allemal die Libelle auch umgehängt wird)”, the observation counts written out in full and the formula for weighting them. The seven rows of the table, the blank spaces for angles, all signs and the three signs for seconds above the decimal commas are preserved without recalculation. The six opening and twelve closing ellipsis points are set individually. The square brackets around the historical additions and the footnote, together with Brendel's remarks and signature, are retained. No additional textual or mathematical significance is attached to small detached printing marks.

The section on the Reichenbach meridian circle opens with the twenty-one printed extracts from letters up to and including Gauss's letter to Olbers of 28 February 1824. The two earlier letters from Bessel of 5 June and 1 June 1820 appear in that order, as printed. The historical source note lists the three editions of the correspondence with their volume numbers, places and years of publication as printed. The mercury sign is set as an editable character. The printed value of the altitude of the pole retains the space after the sign for seconds and before 79. No decimal comma has been added. The other eight signs for seconds above decimal commas, the algebraic signs, all square brackets and braces and the rows of ellipsis points are retained. The final row contains seven individually set points after the period. The footnotes, including the reference to page 342 and the full title of Bohnenberger's work, belong to the historical text. Detached printing marks are not transcribed as additional characters.

The observation tables in the letter of 12 May 1820 include all thirty rows of stars, the four rows each containing nine observed values or dashes, the three periods and the direct and reflected observations of 10 May. Blank spaces for dates and units remain empty. The initial angle has no decimal comma before 87. The later table heading includes one. The two colons after 31,17, gamma squared, the five footnotes belonging to these letters, the seven rows of six ellipsis points each and the concluding list of six stars in square brackets are retained. The footnote reference beside the two Lambda Draconis rows remains raised between the lines. No mathematical significance is inferred from its position. Isolated printing marks beside the numbers are not transcribed as additional characters.

The letter of 28 June 1820 contains the seven star columns with 95 rows of observations, the six comparison columns with 34 rows, the four values for the position of the pole and the three solar observations with their printed mean. The star columns are set in two groups of four and three, the comparison columns in two groups of three. The numbers and their order are preserved. Missing units and comparison values have not been supplied. The brace beside the pole values covers only periods II–IV. The text includes four historical footnotes, the printer's signature 41 with a superscript star and two rows of six ellipsis points each. Some small digits have partly closed outlines, notably in the error value 0,61 and in the digits 3 and 6. The readings remain subject to uncertainty about the intended printed forms. Detached marks between “ich” and “den” in the Sirius footnote and beside the tables are not interpreted as additional characters or mathematical signs.

The letters of 10 July, 3 August and 17 August 1820 retain their six historical paragraphs, the two pairs of braces, six rows of six ellipsis points each, one row of three points and the historical footnote. In that footnote the primary scan shows “Gottingische” and the comparison copy “Göttingische”; so it stands here. The thirteen rows of stars with their indices and two indications of direction, the two observations of the pole and both printed means are preserved without recalculation. Missing units and labels have not been supplied. The comma in the final mean altitude of the pole is visible in the enlarged primary scan. The words “vollkommen” and “nie” retain their letterspacing. Isolated spots, including the spot in the blank area of the table in the comparison copy, are not interpreted as additional characters. The modern typefaces and arrangement of the tables make no claim to reproduce the historical typography exactly.

The letter of 7 December 1820 retains the seven periods, the eight stars of the fifth period, the three-line example of weighting with its result, both three-line columns of comparisons and all twenty-two final results with date, weight and comparison value. The three dashes in place of comparison values, all ditto marks, the two different bracket positions at Bessel's name and the printed mean are retained without recalculation. Two reference marks point to the footnote. The concluding paragraphs, the two additional determinations and the six rows of six ellipsis points each belong to the text. The comma in the first pole value is visible in the primary scan and indistinct in the comparison copy. A detached round dot at the upper right of the first c in the table is visible in the primary scan and absent from the comparison copy. It cannot be identified with certainty as a separate prime or as a sign with a textual function. The two c rows have not been standardized to match earlier star designations. An upright o represents the round letter before the stroke in the Ursa Major row. Its shape does not establish whether the letter belongs to the Latin or Greek alphabet. Other detached printing marks are not transcribed as additional characters.

The next five extracts from letters, from February 1821 to January 1824, preserve the complete refraction formula with its multiplication cross, the mixed number containing half an arcsecond, the four pairs of braces, the historical footnote and the separate editorial reference to the table on page 346. Ten rows of ellipsis points contain six points each. The last row contains four. The six historical paragraphs and the differences in spelling are retained. An irregular mark on the closing bracket after “nicht” in the letter to Olbers is not interpreted as an additional period. The modern type and reflowed text do not purport to match the historical typography exactly.

The three letters of February 1824 retain Gauss's changing assessments of the altitude of the pole, the three positive differences for the circumpolar stars, all nineteen stellar values and the printed mean. The number containing half an arcsecond, the distinct designations $\alpha^2$ and $\alpha'$, the explicit prime on $c'$, the ditto marks, the blank table entries, the two stated errors and the four historical footnotes are preserved. The ellipsis after “wenden.” has three points and the one after “Nothwendig” has five. A single low printing mark before “sein” after the second stated error on leaf 342 is absent from the comparison copy and is not interpreted as additional punctuation. Likewise, no further textual significance is attached to detached marks beside the text and above a star name. The modern type and reflowed text make no claim to reproduce the historical typography exactly.

Leaves 343 to 406 and 512 to 524 contain the remaining extracts from letters on the Reichenbach meridian circle, from March 1824 to 1828, together with the posthumous papers [I] and [II] and Brendel's remarks. They also contain Miscellanea on spherical and practical astronomy, [1] to [12], and the review of J.~C.~E.~Schmidt's \textit{Theorie der astronomischen Strahlenbrechung} from the Göttingische gelehrte Anzeigen of 17 March 1828. The volume closes with the corrections and additions, the remarks by M.~Brendel and L.~Schlesinger on the first part of the eleventh volume, the table of contents and the publisher's advertisement. Claude Opus 5.5 (Anthropic), at effort high, transcribed the general title page (leaf 4) and these leaves through the Message Batches API on 8 December 2026, with one request per scan leaf. Claude Opus 5.5 at effort max assembled and typeset them and checked selected leaves against the scans (CHECKED\_PAGES.tsv) on 9 December 2026. In the underlying edition the command \texttt{\textbackslash SourceUncertain} marks uncertain readings on these leaves in the source files. The typeset text shows the more probable reading. DOUBTS.tsv in that edition lists each such passage with the other readings the scan permits. Here too the transcription preserves the source's historical spelling, numbers and apparent misprints.

\par\medskip\noindent\textit{These transcription notes were AI-translated from German into English by Codex (OpenAI GPT-6.3 Astra, reasoning effort ultra).}\par

\clearpage
\endgroup
\clearpage
% Misprints and slips of the print. The same list as a table: misprints.tsv beside this file at https://github.com/KokunoYumeto/gauss-collected-works
\clearpage
\begingroup\markboth{}{}\thispagestyle{empty}
\pdfbookmark[-1]{Misprints and slips of the print}{misprints-mark}\gdef\GPedition{Misprints}\hypertarget{misprints}{}\zlabel{misprints}
\setlength{\parindent}{0pt}\setlength{\parskip}{0pt}\normalfont\normalsize
{\small\scshape Editorial appendix\par}\medskip
{\LARGE\bfseries Misprints and slips of the print\par}\medskip

The original text of this edition keeps what is printed. The English has what is meant where a word is misprinted and in a few plain cases of dates and numbers; its formulas, and most of its dates and numbers, are those of the print. This list says what stands in the print and, after the arrow, what is meant, with the reason where it is not plain at sight. The page number is that of the print and leads to the original; in the margin of the texts an \textbf{M} leads from a page to its entries here.\par\smallskip
The translator and the readers of the English marked these places. Each was looked up in the scan and worked out a second time, from the sentence, from the formulas around it or by a new calculation. This is the work of AI models: GPT-6.2 Sol (OpenAI) at reasoning effort max and Claude Opus~5.6 (Anthropic) at efforts high and max. No person has checked the list. Remarks on a few statements that need a condition or a further step stand in the file \texttt{remarks.tsv} beside this edition on GitHub.\par\bigskip
\rightskip=0pt plus 5em\emergencystretch=3em\tolerance=3000\hbadness=10000\relax
\providecommand{\GPmisrow}{}%
\renewcommand{\GPmisrow}[6]{\par\addvspace{4.5pt plus 1.5pt}\Needspace{2\baselineskip}\noindent\hangindent=3.1em\hangafter=1
  \makebox[3.1em][l]{\raisebox{.8\baselineskip}[0pt][0pt]{\if\relax\detokenize{#1}\relax\else\hypertarget{mis-#1}{}\fi}\hyperlink{orig-native-#2}{#3}}#4 {\color{black!60}$\longrightarrow$} #5%
  \if\relax\detokenize{#6}\relax\else\unskip\quad{\footnotesize\color{black!72}#6}\fi\par}
\GPmisrow{8}{8}{3}{verfertigen Yard}{verfertigten Yard}{the participle is needed}
\GPmisrow{15}{15}{10}{$238855\frac{1}{2}$}{$233855\frac{1}{2}$}{half of $467711$}
\GPmisrow{18}{18}{13}{F in Bruchtheilen von C}{F in Bruchtheilen von B}{F is then determined in parts of B, and C is not used again}
\GPmisrow{29}{29}{24}{$493^{l}{,}296$}{$443^{l}{,}296$}{the legal metre is 443,296 Paris lines}
\GPmisrow{54b}{54b}{49}{das Geschoss etwa 6 Caliber lang}{das Geschütz etwa 6 Caliber lang}{a round bomb is not 6 calibres long, the barrel is}
\GPmisrow{56}{56}{51}{bei der Elevation um $\frac{1}{50}$ der Ladung}{bei der Elevation und $\frac{1}{50}$ der Ladung}{two quantities are varied, the elevation and the charge}
\GPmisrow{57b}{57b}{52}{bie dloss}{die bloss}{b and d exchanged; the volume's own corrections (p. 507) give only bloss}
\GPmisrow{68a}{68a}{63}{$\cos(P+Q)=\frac{pp+qq-1}{2pq}$}{$\cos(P+Q)=\frac{1-pp-qq}{2pq}$}{square and add the two equations; $p=q=1$, $P=Q=60^\circ$ gives $-\frac12$}
\GPmisrow{}{68a}{63}{$p=10^{-\lambda P}$}{$p=10^{-\frac{\lambda P}{2R}}$}{as in the formula for $\log p$ above; the final equation needs it}
\GPmisrow{72a}{72a}{67}{correction added to $t$: $\left(\dots\left(\log\frac{a}{b}\right)^2\dots\right)$}{$\left(\dots\left(\log\frac{a}{b}\right)^2\dots\right)T$}{the factor $T$ is missing; the next formula (p. 68) has it}
\GPmisrow{76}{76}{71}{die Anziehung überall der Weite proportional}{die Anziehung überall der Weite umgekehrt proportional}{the flux through the tube is constant, so the attraction is inversely as the cross-section}
\GPmisrow{77a}{77a}{72}{eine Gewicht}{ein Gewicht}{}
\GPmisrow{80}{80}{75}{geben werden}{geben wird}{the subject is Berechnung}
\GPmisrow{81}{81}{76}{(doppelte Fallzeit}{(doppelter Fallraum}{$\sqrt{9812}=99$, and 9812 mm is twice the distance fallen in the first second}
\GPmisrow{83b}{83b}{78}{gelingen}{gelingt}{the subject is Zurückführung}
\GPmisrow{94}{94}{89}{zwischen Meinungen und Münnerstadt}{zwischen Meiningen und Münnerstadt}{the town}
\GPmisrow{141}{141}{136}{[11]: $\frac{2mM'-m'M-mm}{m-M}$}{$\frac{2mM'-m'M-mm'}{m-M}$}{follows from [1] to [4]; agrees with $e'$ on p.~137}
\GPmisrow{142}{142}{137}{$0{,}9974386$}{$0{,}9997381$}{computed from $m,m',M,M'$; Gauss went on with the wrong value. The coefficients $0{,}8859269$ and $1{,}1353112$ should likewise be $0{,}8857453$ and $1{,}1363860$; see the angles on p.~138}
\GPmisrow{}{142}{137}{$0{,}8974447$}{$0{,}8974748$}{computed from $m,m',M,M'$; only this gives the printed $1{,}8334367$}
\GPmisrow{143}{143}{138}{$\psi=321^0\,28'\,13''{,}40$, $\Psi=320^0\,16'\,8''{,}79$}{$\psi=51^0\,28'\,13''{,}40$, $\Psi=50^0\,16'\,8''{,}79$}{only these give the printed $1{,}8334367$ and $2{,}8200047$. With all coefficients of p.~137 corrected the solution becomes $\psi=47^0\,18'\,24''$, $\Psi=45^0\,56'\,16''$, with the ratios $1{,}6809512$ and $2{,}6756396$}
\GPmisrow{150}{150}{145}{$0{,}0051$}{$0{,}0052$}{Gauss's radii give $0{,}0640098:0{,}0369834=90:52$}
\GPmisrow{159}{159}{154}{Plssölschen}{Plösslschen}{corrected in the volume's own list (p. 507)}
\GPmisrow{163}{163}{158}{Jaquier}{Jaquin}{the same paper is given under Jaquin on p.~155}
\GPmisrow{170}{170}{165}{vom Object formirte Bild}{vom Objectiv formirte Bild}{p. 164 has “vom Objective dargestellte Bild”}
\GPmisrow{174}{174}{169}{dass Verhältniss}{das Verhältniss}{}
\GPmisrow{190}{190}{185}{$\log\frac{\delta+e'}{\delta+e^0}$}{$\log\left(\frac{\delta+e^0}{\delta+e'}\cdot\frac{\sqrt{\alpha\alpha+k'k'}}{\sqrt{\alpha\alpha+k^0k^0}}\right)$}{the integral above has a minus sign and the denominator $\sqrt{\alpha\alpha+kk}$, which depends on $k$; the two force formulas that follow and the table on p.~188 carry the slip on}
\GPmisrow{}{190}{185}{$\frac{\delta+e'}{\delta+e^0}\cdot\frac{\beta+f'}{\beta+f^0}\cdot\frac{\beta+g^0}{\beta+g'}\cdot\frac{\delta+h^0}{\delta+h'}$}{$\frac{\delta+e^0}{\delta+e'}\cdot\frac{\beta+f^0}{\beta+f'}\cdot\frac{\beta+g'}{\beta+g^0}\cdot\frac{\delta+h'}{\delta+h^0}\cdot\frac{(\alpha\alpha+k'k')(\gamma\gamma+k^0k^0)}{(\alpha\alpha+k^0k^0)(\gamma\gamma+k'k')}$}{derived from the integral on p.~185 and confirmed by numerical integration}
\GPmisrow{}{190}{185}{$\frac{\alpha+e^0}{\alpha+e'}\cdot\frac{\alpha+f'}{\alpha+f^0}\cdot\frac{\gamma+g'}{\gamma+g^0}\cdot\frac{\gamma+h^0}{\gamma+h'}$}{$\frac{\alpha+e'}{\alpha+e^0}\cdot\frac{\alpha+f^0}{\alpha+f'}\cdot\frac{\gamma+g^0}{\gamma+g'}\cdot\frac{\gamma+h'}{\gamma+h^0}\cdot\frac{(\beta\beta+k'k')(\delta\delta+k^0k^0)}{(\beta\beta+k^0k^0)(\delta\delta+k'k')}$}{derived in the same way}
\GPmisrow{192}{192}{187}{$3{,}8731$}{$3{,}7875$}{multiplied by $2\cos\theta$ this gives the printed $7{,}5697$}
\GPmisrow{193}{193}{188}{$0{,}3748$; $0{,}0282$; $11{,}4690$}{$1{,}5233$; $0{,}1146$; $11{,}5554$}{consequence of the slip in the second force formula, confirmed by numerical integration. The table on p.~188 rests on it and is wrong except at point 10; right values for points 0 to 20: 11,554; 9,974; 9,254; 8,857; 8,586; 8,373; 8,189; 8,021; 7,864; 7,714; 7,570; 7,431; 7,299; 7,174; 7,060; 6,961; 6,885; 6,845; 6,854; 6,867; 6,291}
\GPmisrow{195}{195}{190}{$\varphi=\frac{gv^0}{T}-\frac{g^3v^0v^0v'}{T^3}$}{$\varphi=\frac{gv^0}{T}+\frac{g^3v^0v^0v'}{T^3}$}{solve the equilibrium equation for $\varphi$; the term $\frac16\frac{g^3v^0v^0v^0}{T^3}$ of the same order is missing too}
\GPmisrow{}{195}{190}{$-\frac16T\varphi^3$}{$+\frac16T\varphi^3$}{the equation before has plus}
\GPmisrow{196}{196}{191}{von wenig Geraden}{von wenig Graden}{degrees are meant}
\GPmisrow{197}{197}{192}{$\frac{8{,}7198}{r}$}{$\frac{8{,}7196}{r}$}{$8{,}7196$ is the value found before and used in all results}
\GPmisrow{198}{198}{193}{$g=0{,}0005701\,rT=0{,}001015\sqrt{\frac{pr}{tt}}$}{$g=0{,}00006538\,rT=0{,}0001164\sqrt{\frac{pr}{tt}}$}{$0{,}0005701$ is $\tan\varphi$; it still has to be divided by $8{,}7196$}
\GPmisrow{199}{199}{194}{$\cos(4)(5)=\frac{dz}{ds}$}{$\cos(3)(5)=\frac{dz}{ds}$}{$dz$ belongs to axis (3); the formulas before have $\cos(3)(5)$}
\GPmisrow{235}{235}{230}{$\cos(v'-w)$}{$\cos(v'-\omega)$}{$\omega$ in the lines before and after}
\GPmisrow{239}{239}{234}{$8{,}474\,2601$}{$8{,}474\,2601n$}{southern latitude, as in I and II; the results below need the negative tangent}
\GPmisrow{241}{241}{236}{$\sin\frac12\sin(v''-v')$}{$\sin\frac12(v''-v')$}{one $\sin$ too many}
\GPmisrow{243}{243}{238}{$\sin(M'-M)\cdot\{-N'+N+E'-E\}$}{$\sin(M'-M)+\{-N'+N+E'-E\}$}{the bracket is an added term, as on p.~227}
\GPmisrow{}{243}{238}{$E=35^0\,40'\,56''{,}998$; $N=41^0\,48'\,39''{,}71$}{$E=35^0\,40'\,57''{,}89$; $N=41^0\,48'\,40''{,}61$}{recomputed with Gauss's constants, which give cases I and II exactly; the interval $21{,}982505$ becomes $21{,}98338$ days}
\GPmisrow{244}{244}{239}{$12^0\,0'\,17''{,}22$}{$-12^0\,0'\,17''{,}22$}{$69^0\,26'\,47''{,}40-81^0\,27'\,4''{,}62$}
\GPmisrow{249}{249}{244}{$\frac1p-\frac12\left(\frac1{r''}-\frac1r\right)$}{$\frac1p-\frac12\left(\frac1{r''}+\frac1r\right)$}{formula with $\cos\frac12(v''-v)$ in the denominator, p.~244; from $\frac1r=\frac1p-\frac ep\cos(v-\omega)$}
\GPmisrow{253}{253}{248}{$-18''{,}05$}{$+18''{,}05$}{as on p.~247; $18{,}05+99{,}45=117{,}50$}
\GPmisrow{261}{261}{256}{(10): $DT'-(\chi-z')$}{$DT'-(\chi'-z')$}{$T'P'=\chi'-z'$}
\GPmisrow{273}{273}{268}{$28^0\,43'\,5''$}{$18^0\,43'\,5''$}{the comparison star stands at $17^0\,58'$, and an orbit through the other places gives $18^0{,}6$ for this day}
\GPmisrow{280}{280}{275}{Lindemann und Bohnenberger}{Lindenau und Bohnenberger}{the editors of the Zeitschrift für Astronomie; so on p.~201}
\GPmisrow{290}{290}{285}{$2r$ wahrer Halbmesser}{$2r$ wahrer Durchmesser}{$2kr$ and $2hr$ are the full axes, and $R=\frac{2rh}{15}$}
\GPmisrow{294}{294}{289}{$-d\sin\alpha\pm\sqrt{\dots}$}{$-d\sin\alpha\pm\cos\alpha\sqrt{\dots}$}{solve the quadratic equation; the next formula divides the factor out again}
\GPmisrow{}{294}{289}{$\mu=(t'-t)\cos\delta$}{$\mu=15(t'-t)\cos\delta$}{the times are in seconds of time; equation I needs the factor}
\GPmisrow{309}{309}{304}{Carry}{Cary}{William Cary; so elsewhere in the volume}
\GPmisrow{}{309}{304}{Unter dieser Umständen}{Unter diesen Umständen}{}
\GPmisrow{}{309}{304}{Künster}{Künstler}{}
\GPmisrow{355}{355}{350}{$0=611{,}770-405{,}509x$}{$0=636{,}251-407{,}489x$}{from the printed equations of condition; so $x=1''{,}56$, as Brendel says on p.~356}
\GPmisrow{358}{358}{353}{$\frac{38}{39}$}{$\frac{37}{38}$}{$0{,}6\cdot\frac{37}{38}=0{,}5842$, nearest to the printed $0{,}5841$}
\GPmisrow{368}{368}{363}{$\sin\zeta^{n+1}$, $\sin\zeta^{n-1}$, $\sin\zeta^{n-3}$}{$\sin\zeta^{2n+1}$, $\sin\zeta^{2n-1}$, $\sin\zeta^{2n-3}$}{the coefficients for $n=1$ to 6 computed again}
\GPmisrow{369}{369}{364}{$\frac{5}{12}\,\mathrm{cotg}\,\zeta$ in the coefficient of $C^6$}{$\frac{5}{16}\,\mathrm{cotg}\,\zeta$}{series computed again; the general term gives $\frac{21}{16}\cdot\frac{5}{21}$}
\GPmisrow{372}{372}{367}{$\pm$ in 30), 31), 32)}{$\mp$}{from 25) to 27): the sign is opposite to that in 28) and 29), though p.~368 says to take all upper or all lower signs; 33) and 34) are not affected}
\GPmisrow{376}{376}{371}{[Mond-]Finsterniss auf der Erde}{[Sonnen-]Finsterniss auf der Erde}{the Moon's disk touches the projection of the Earth, and a place on the Earth is sought; the editor's title of the piece has the same slip}
\GPmisrow{381}{381}{376}{Da aus II. zwei Werthe}{Da aus III. zwei Werthe}{$\nu$ is found from its cosine in III.}
\GPmisrow{383}{383}{378}{$P=\frac{206265\sin\pi_0}{R}$}{$P=206265\,R\sin\pi_0$}{radius $R$ of the place (in radii of the Earth) over the Moon's mean distance}
\GPmisrow{390}{390}{385}{$[:60\Theta=]\;25'\,36''{,}48$}{$[:30\Theta=]\;25'\,36''{,}48$}{this is $u'-u$, and $2u'-2u=60\Theta$}
\GPmisrow{391}{391}{386}{$AG'E_0$}{$A'G'E_0$}{at the second epoch the equator is $A'$}
\GPmisrow{392}{392}{387}{$\mathrm{tg}(p-q)=\dots=\frac{\sin\alpha\cos\delta\cos\delta'+\sin\alpha'\sin\delta\sin\delta'-\sin\alpha'}{(\sin\delta-\sin\delta')\cos\alpha'}$}{$\mathrm{tg}(p+q)=\frac{\sin\alpha\cos\delta\cos\delta'+\sin\alpha'\sin\delta\sin\delta'-\sin\alpha'}{(\sin\delta-\sin\delta')\cos\alpha'}$}{with Gauss's numbers the first fraction is $0{,}27660=\mathrm{tg}(p-q)$, the second $0{,}31920=\mathrm{tg}(p+q)$}
\GPmisrow{396}{396}{391}{$(1-3a)$, $(1-2a)$}{$(1-3\alpha)$, $(1-2\alpha)$}{}
\GPmisrow{}{396}{391}{$k_2^{i+2}$}{$k_2^{i-2}$}{the general form is $k_n^{i-n}$}
\GPmisrow{}{396}{391}{Elemente $1,2,3,\dots(\nu-1)$}{Elemente $1,2,3,\dots\nu$}{also in the formulas on p.~392; $W_1$ needs $1+2+\dots+(i-1)=k_1^{i-1}$}
\GPmisrow{397}{397}{392}{$(\nu^2+6\nu m-17\nu^2)$}{$(\nu^2+6\nu m+17m^2)$}{sums computed directly; $f_3(1,2)$ must be 1}
\GPmisrow{398}{398}{393}{$k_n^{i-n}=f_n(0,i-n-1)$}{$k_n^{i-n}=f_n(0,i-n+1)$}{$f_n(0,\nu)$ ends with the element $\nu-1$, and the elements run to $i-n$}
\GPmisrow{406}{406}{401}{Besprechuug}{Besprechung}{}
\clearpage\endgroup

\begingroup\markboth{}{}\thispagestyle{empty}
\pdfbookmark[-1]{Terminology and notation}{reading-key}\gdef\GPedition{Glossary}\hypertarget{editorial-end}{}\zlabel{editorial-end}
\setlength{\parindent}{0pt}\setlength{\parskip}{0pt}\normalfont\normalsize\raggedright
{\small\scshape Editorial appendix\par}\medskip
{\LARGE\bfseries Terminology and notation\par}\medskip

The right ascension of a star may be printed in hours, minutes and seconds. One second of time then represents \(15\) seconds of arc along the celestial equator.\par\medskip
Each headword is followed by its English equivalent. Numbers link to sources. Italic links return to the terms.\par\smallskip
\smallskip\noindent\raisebox{.72\baselineskip}[0pt][0pt]{\hypertarget{gl-term-1}{}}\textbf{Magnetometer}\enspace{\footnotesize [\hyperlink{gl-ref-1}{1},~\hyperlink{gl-ref-2}{2}]}\par magnetometer\par
\smallskip\noindent\raisebox{.72\baselineskip}[0pt][0pt]{\hypertarget{gl-term-2}{}}\textbf{magnetische Intensität}\enspace{\footnotesize [\hyperlink{gl-ref-1}{1},~\hyperlink{gl-ref-2}{2}]}\par magnetic intensity\par
\smallskip\noindent\raisebox{.72\baselineskip}[0pt][0pt]{\hypertarget{gl-term-3}{}}\textbf{Rectascension}\enspace{\footnotesize [\hyperlink{gl-ref-3}{3},~\hyperlink{gl-ref-4}{4}]}\par right ascension\par
\smallskip\noindent\raisebox{.72\baselineskip}[0pt][0pt]{\hypertarget{gl-term-4}{}}\textbf{Normalgleichung}\enspace{\footnotesize [\hyperlink{gl-ref-5}{5},~\hyperlink{gl-ref-6}{6}]}\par normal equation\par
\medskip{\small\bfseries Reading the notation\par}\smallskip
\begingroup\small
The looped letter before \emph{Cephei} is a form of Greek \(\beta\). The entries for 15 and 17~March give four and six observations of that star at lower culmination. Together with four observations of the pole star, they enter the mean of fourteen observations.\par\smallskip
{\footnotesize Source. \hyperlink{orig-native-289}{Observations of March 1813, p.~284} in the original text.\par}
\endgroup
\medskip{\small\bfseries Further reading\par}\smallskip\footnotesize
\hangindent=1.7em\noindent\raisebox{.72\baselineskip}[0pt][0pt]{\hypertarget{gl-ref-1}{}}\makebox[1.7em][l]{[1]}\href{https://hgss.copernicus.org/articles/5/11/2014/hgss-5-11-2014.html}{C. F. Gauss, General Theory of Terrestrial Magnetism}\\*E. J. Sabine’s translation revised by K.-H. Glassmeier and B. T. Tsurutani (2014).\\*\hyperlink{gl-term-1}{\textit{magnetometer}}\enspace/\enspace \hyperlink{gl-term-2}{\textit{intensity}}\par\smallskip
\hangindent=1.7em\noindent\raisebox{.72\baselineskip}[0pt][0pt]{\hypertarget{gl-ref-2}{}}\makebox[1.7em][l]{[2]}\href{https://www.gfz.de/sektion/geomagnetismus/daten-produkte-dienste/haeufig-gestellte-fragen-zum-thema-erdmagnetismus}{GFZ, Erdmagnetismus}\hfill \hyperlink{gl-term-1}{\textit{magnetometer}}\enspace/\enspace \hyperlink{gl-term-2}{\textit{intensity}}\par\smallskip
\hangindent=1.7em\noindent\raisebox{.72\baselineskip}[0pt][0pt]{\hypertarget{gl-ref-3}{}}\makebox[1.7em][l]{[3]}\href{https://www.loc.gov/item/05031473/}{C. F. Gauss, Theory of the Motion of the Heavenly Bodies, trans. C. H. Davis (1857)}\\*\hyperlink{gl-term-3}{\textit{right ascension}}\par\smallskip
\hangindent=1.7em\noindent\raisebox{.72\baselineskip}[0pt][0pt]{\hypertarget{gl-ref-4}{}}\makebox[1.7em][l]{[4]}\href{https://www.spektrum.de/lexikon/physik/rektaszension/12299}{Spektrum, Rektaszension}\hfill \hyperlink{gl-term-3}{\textit{right ascension}}\par\smallskip
\hangindent=1.7em\noindent\raisebox{.72\baselineskip}[0pt][0pt]{\hypertarget{gl-ref-5}{}}\makebox[1.7em][l]{[5]}\href{https://encyclopediaofmath.org/wiki/Least_squares\%2C_method_of}{Encyclopedia of Mathematics, Least squares}\hfill \hyperlink{gl-term-4}{\textit{normal equation}}\par\smallskip
\hangindent=1.7em\noindent\raisebox{.72\baselineskip}[0pt][0pt]{\hypertarget{gl-ref-6}{}}\makebox[1.7em][l]{[6]}\href{https://cvg.cit.tum.de/_media/teaching/ws2016/numerics/in0019-04_qr.pdf}{TU München, Methode der kleinsten Quadrate}\hfill \hyperlink{gl-term-4}{\textit{normal equation}}\par\smallskip
\vfill\smallskip\footnotesize AI-produced editorial glossary, corrections and typesetting by Codex (OpenAI GPT-6.3 Astra, reasoning effort max). Additional source readings by Codex (OpenAI GPT-6.3 Astra, reasoning effort ultra).\par
\clearpage\endgroup
\end{document}